\documentclass[11pt,leqno]{article}
\usepackage[a4paper,left=23mm,right=23mm,top=23mm,bottom=22mm]{geometry}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsfonts,mathtools}
\usepackage{array,booktabs,longtable}
\usepackage{graphicx}
\usepackage[expansion=false,protrusion=true]{microtype}
\usepackage{xcolor}
\usepackage{xurl}

\definecolor{Ink}{HTML}{182D3E}
\definecolor{Slate}{HTML}{335767}
\definecolor{Bronze}{HTML}{84542B}
\definecolor{DWInk}{HTML}{182D3E}
\definecolor{DWSlate}{HTML}{335767}
\definecolor{DWBronze}{HTML}{84542B}
\definecolor{DWRuleGray}{HTML}{A8BBC0}

\definecolor{AppInk}{HTML}{1E3546}
\definecolor{AppTeal}{HTML}{185964}
\definecolor{AppRed}{HTML}{88471F}
\definecolor{AppLine}{HTML}{A8BBC0}

\allowdisplaybreaks

\makeatletter
\providecommand{\DWDocNS}{dirichlet-werke-II-bi}

\providecommand{\DWCurrentItem}{front}
\providecommand{\DWHeadLabel}{Volume II}
\providecommand{\DWContentsTarget}{contents-a}
\providecommand{\DWSidePrefix}{\DWDocNS-o-}
\newif\ifDWBilingual
\DWBilingualfalse

\newcommand{\dw@safe@target}[1]{%
  \@ifundefined{dw@tgt@#1}{\global\@namedef{dw@tgt@#1}{1}\hypertarget{#1}{}}{}%
}

\newcommand{\dw@disp@page}[1]{%
  \ifnum\pdfstrcmp{#1}{general-title}=0 Tit.\else
  \ifnum\pdfstrcmp{#1}{volume-title}=0 Vol.\,II\else
  \ifnum\pdfstrcmp{#1}{errata}=0 Err.\else
  #1\fi\fi\fi
}

\newcommand{\DWPage}[2]{%
  \Folio{p#2}{\DWHeadLabel}{\DWContentsTarget}{\PrintNumber{p#2}{\dw@disp@page{#2}}}%
}

\newcommand{\DWHistTo}[2]{\hyperlink{\DWSidePrefix item-#1}{\textcolor{Slate}{#2}}}

\newcommand{\DWCrossNote}[1]{%
  \par\vspace{-0.45em}\begin{center}{\footnotesize\sffamily\color{Ink!85}[#1]}\end{center}\vspace{0.45em}\noindent\ignorespaces
}

\newcommand{\DWDivTitle}[4]{%
  \par\Needspace{25\baselineskip}\addvspace{16pt}\nobreak
  \setcounter{footnote}{0}%
  \gdef\DWCurrentItem{#1}%
  \gdef\DWHeadLabel{Volume II}%
  \ifnum\pdfstrcmp{#1}{div1}=0 \gdef\DWContentsTarget{contents-a}\else \gdef\DWContentsTarget{contents-b}\fi
  \dw@safe@target{\DWSidePrefix#1}%
  \RecordPage{\DWSidePrefix#1}%
  \bookmark[dest=\DWSidePrefix#1,level=1]{#3}%
  \DWPage{II}{#2}%
  \nobreak
  \begin{center}
    {\Large\scshape\color{Bronze} #3\par}
    \if\relax\detokenize{#4}\relax\else
      \vspace{0.8em}{\large #4\par}
    \fi
  \end{center}
  \par\nobreak
}

\newcommand{\DWItemTitle}[6]{%
  \par\Needspace{16\baselineskip}\addvspace{16pt}\nobreak
  \setcounter{footnote}{0}%
  \gdef\DWCurrentItem{#1}%
  \if\relax\detokenize{#2}\relax
    \gdef\DWHeadLabel{Volume II\enspace / \enspace Errata}%
    \gdef\DWContentsTarget{contents-b}%
  \else
    \gdef\DWHeadLabel{Volume II\enspace / \enspace #2}%
    \ifnum\pdfstrcmp{#1}{23_monatsberichte}<0 \gdef\DWContentsTarget{contents-a}\else \gdef\DWContentsTarget{contents-b}\fi
  \fi
  \dw@safe@target{\DWSidePrefix item-#1}%
  \RecordPage{\DWSidePrefix item-#1}%
  \if\relax\detokenize{#2}\relax
    \bookmark[dest=\DWSidePrefix item-#1,level=1]{#6}%
  \else
    \bookmark[dest=\DWSidePrefix item-#1,level=1]{#2. #6}%
  \fi
  \DWPage{II}{#3}%
  \begin{center}
    \if\relax\detokenize{#2}\relax\else
      {\large\bfseries\color{Bronze} #2.\par}\vspace{0.45em}
    \fi
    {\Large\bfseries #4\par}
    \if\relax\detokenize{#5}\relax\else
      \vspace{0.55em}{\small\itshape #5\par}
    \fi
  \end{center}
  \nobreak\vspace{0.9em}\nobreak
  \noindent\ignorespaces
}

\newcommand{\DWItemInline}[6]{%
  \par\Needspace{13\baselineskip}\vspace{1.8em}
  \setcounter{footnote}{0}%
  \gdef\DWCurrentItem{#1}%
  \gdef\DWHeadLabel{Volume II\enspace / \enspace #2}%
  \gdef\DWContentsTarget{contents-b}%
  \dw@safe@target{\DWSidePrefix item-#1}%
  \RecordPage{\DWSidePrefix item-#1}%
  \bookmark[dest=\DWSidePrefix item-#1,level=1]{#2. #6}%
  \begin{center}
    {\large\bfseries\color{Bronze} #2.\par}\vspace{0.35em}
    {\large\bfseries #4\par}
    \if\relax\detokenize{#5}\relax\else
      \vspace{0.45em}{\small\itshape #5\par}
    \fi
  \end{center}
  \vspace{0.7em}
  \noindent\ignorespaces
}

\newcommand{\DWSection}[1]{%
  \par\addvspace{1.1em}\noindent
  \begin{center}\textbf{#1}\end{center}
  \nopagebreak\vspace{0.35em}\noindent\ignorespaces
}

\newcommand{\DWRule}[1][0.24\linewidth]{%
  \par\nopagebreak\medskip
  \begin{center}\rule{#1}{0.45pt}\end{center}
  \medskip
}

\newcommand{\DTitle}[2]{\noindent{\sffamily\small\color{Bronze}\textls[125]{#1}\par}\vspace{6pt}{\huge\color{Ink}#2\par}\vspace{9pt}{\color{Bronze}\hrule height .55pt}\vspace{11pt}}
\newcommand{\DSub}[1]{\par\addvspace{11pt}\noindent{\sffamily\bfseries\color{Slate}#1\par}\nobreak}
\newcommand{\Link}[2]{\hyperlink{#1}{\textcolor{Slate}{#2}}}
\newcommand{\Ext}[2]{\href{#1}{\textcolor{Slate}{#2}}}
\newcommand{\DReturn}{{\small\sffamily\Link{\DWDocNS-opening}{Title}\quad\Link{\DWDocNS-contents-a}{Papers I--XXII}\quad\Link{\DWDocNS-contents-b}{Papers XXIII--XXXXI}\quad\Link{\DWDocNS-glossary}{Glossary}\quad\Link{\DWDocNS-misprints}{Misprints}}}

\makeatother

\newcommand{\Dmod}[1]{\;(\mathrm{mod.}\,#1)}

\newcommand{\Dleg}[2]{\left(\frac{#1}{#2}\right)}
\newcommand{\Dsqleg}[2]{\left[\frac{#1}{#2}\right]}
\newcommand{\Dsum}{\mathop{\varSigma}}
\newcommand{\Dprod}{\mathop{\varPi}}
\providecommand{\pdot}{\mathbin{.}}
\providecommand{\arctg}{\operatorname{arctg}}

\providecommand{\floor}[1]{\left[#1\right]}
\providecommand{\scn}[1]{\textsc{#1}}
\newcommand{\SourceUncertain}[2]{%
  \ifmmode{#1}^{\dagger}\else#1\textsuperscript{\ensuremath{\dagger}}\fi
}

\providecommand{\DWWasy}[1]{\mbox{\fontencoding{U}\fontfamily{wasy}\selectfont\char#1}}
\providecommand{\DWSaturn}{\DWWasy{89}}
\providecommand{\DWJupiter}{\DWWasy{88}}
\providecommand{\DWMars}{\mbox{\lower0.2ex\hbox{\fontencoding{U}\fontfamily{wasy}\selectfont\char26}}}
\providecommand{\DWSun}{\mbox{$\odot$}}
\providecommand{\DWVenus}{\mbox{\raise0.2ex\hbox{\fontencoding{U}\fontfamily{wasy}\selectfont\char25}}}
\providecommand{\DWMercury}{\DWWasy{39}}
\providecommand{\DWMoon}{\DWWasy{36}}

\newcommand{\Ring}{\textcolor{Bronze}{\raisebox{.72ex}{\scalebox{.62}{$\circ$}}}}
\newcommand{\Sic}[1]{\mbox{\raisebox{14pt}[0pt][0pt]{\hypertarget{\DWSidePrefix sic-#1}{}}\hyperlink{\DWDocNS-mis-#1}{\Ring}}}
\newcommand{\Sig}[1]{\unskip\nobreak\hfil\penalty50\hskip1.2em\hbox{}\nobreak\hfil#1\parfillskip=0pt\finalhyphendemerits=0\par}
\makeatletter\newcommand{\DWHyph}[1]{\ifcsname l@#1\endcsname\language\csname l@#1\endcsname\relax\lefthyphenmin=2\relax\righthyphenmin=2\relax\fi\ignorespaces}\makeatother
\newcommand{\DWTab}[1]{#1}
\newcommand{\ConRow}[4]{\par\noindent\parbox[t]{.096\linewidth}{\strut\textcolor{Bronze}{\small #2}}%
  \parbox[t]{.745\linewidth}{\raggedright\strut\Link{\DWDocNS-e-item-#1}{\textcolor{Ink}{#3}}\enspace{\footnotesize\color{Ink!72}#4}\strut}\hfill
  \parbox[t]{.072\linewidth}{\raggedleft\strut\Link{\DWDocNS-o-item-#1}{\PageFor{\DWDocNS-o-item-#1}}}%
  \parbox[t]{.08\linewidth}{\raggedleft\strut\Link{\DWDocNS-e-item-#1}{\PageFor{\DWDocNS-e-item-#1}}}\par\vskip\ConSkip}
\newcommand{\ConHead}{\par\noindent{\sffamily\footnotesize\bfseries\makebox[.096\linewidth][l]{No.}\makebox[.745\linewidth][l]{Title}\hfill\makebox[.072\linewidth][r]{Original}\makebox[.08\linewidth][r]{English}}\par\vskip 3pt{\color{FlowRule}\hrule height .45pt}\vskip 5pt}
\newlength{\ConSkip}
\AtBeginDocument{{\DWHyph{german}\hyphenation{ab-ge-theilt ab-thei-le ab-thei-len Ab-thei-lung An-theil An-theil-nah-me be-kla-gens-wer-them be-mer-kens-wer-the be-mer-kens-wer-then
  be-mer-kens-wer-the-res be-mer-kens-wer-thes be-nei-dens-wer-then Be-stand-theil Be-stand-thei-le be-thei-ligt be-ur-thei-le be-ur-thei-len be-ur-theilt
  be-ur-theil-ten dan-kens-wer-ther dar-ge-than dar-zu-thun de-mü-thig de-mü-thi-ger ei-gen-thüm-lich ei-gen-thüm-li-che ei-gen-thüm-li-chen
  Ei-gen-thüm-lich-keit ein-wer-thig Ent-räths-ler er-mu-thi-gen Er-mu-thi-gung er-thei-le er-theil-te er-theil-ten er-wäh-nens-wer-the
  Ge-gen-theil Ge-heim-raths ge-theilt Grenz-wer-the gros-sen-theils grös-sten-theils Irr-thum Irr-thu-me Irr-thü-mer
  Kreis-thei-lung Kreis-thei-lungs-for-men Lehr-thä-tig-keit Mas-sen-ver-thei-lung Mit-ge-theilt mit-ge-theilt mit-ge-theil-ten mit-thei-le mit-thei-len
  Mit-thei-lung Mit-thei-lun-gen mit-zu-thei-len nach-thei-li-ge noth-wen-dig noth-wen-di-ge Noth-wen-dig-keit Nä-he-rungs-wer-the nö-thi-ge
  nö-thi-gen Po-ten-ti-al-wer-the Po-ten-ti-al-wer-then Räth-sel räth-sel-haf-te Räth-sels un-nö-thi-gen Un-ter-ab-thei-lun-gen un-ter-thä-nig-sten
  Ur-theil Ur-thei-le Ur-theils ver-hei-ra-thet ver-mu-the ver-mu-then ver-mu-thet Ver-muth-lich Ver-mu-thung
  ver-ra-then ver-thei-len ver-theilt ver-theil-te ver-theil-ten Ver-thei-lung Vor-theil Vor-thei-len vor-theil-haft
  vor-theil-haf-te-sten weh-mü-thig Werth-be-stim-mung Wer-then Wer-thes werth-voll Wohl-that wohl-thä-tig wün-schens-wer-ther
  Zah-len-wer-the Zeit-theil Zeit-thei-le zu-ge-mu-thet zwei-thei-li-gen Par-al-le-lo-gramm Par-al-le-lo-gramms Par-al-le-lo-gram-me Par-al-le-lo-gram-men
  Grund-par-al-le-lo-gramm Grund-par-al-le-lo-gramms Par-al-lel-ebe-ne Par-al-lel-ebe-nen Co-or-di-na-ten-axen Ae-qua-to-ri-al-axen}\DWHyph{latin}\hyphenation{sa-tis-fa-ci-en-tem}}}

\makeatletter
\newcommand{\ApxLink}[2]{\hyperlink{\DWDocNS-#1}{\textcolor{FlowBlue}{#2}}}
\newcommand{\ApxHead}{\vbox{\hbox to\textwidth{\normalfont\footnotesize\sffamily\hyperlink{\DWDocNS-opening}{\color{FlowBlue}\bfseries DIRICHLET}\hspace{11pt}\textcolor{FlowInk}{Appendix}\hfil
  \ApxLink{notation}{Notation}\enspace\ApxLink{glossary}{Glossary}\enspace\ApxLink{symbols}{Symbols}\enspace\ApxLink{misprints}{Misprints}\enspace\ApxLink{provenance}{Edition}\makebox[32pt][r]{\color{FlowInk}\thepage}}\vskip4.4pt{\color{FlowRule}\hrule height .45pt}}}
\def\ps@appendix{\let\@oddhead\ApxHead\let\@evenhead\ApxHead\let\@oddfoot\@empty\let\@evenfoot\@empty}
\makeatother
\newcommand{\ApxTitle}[3]{\clearpage\hypertarget{\DWDocNS-#1}{}\bookmark[dest=\DWDocNS-#1,level=1]{#2}\noindent{\LARGE\color{Ink}#3\par}\vspace{8pt}{\color{Bronze}\hrule height .55pt}\vspace{10pt}}
\newcommand{\PO}[1]{\Link{\DWDocNS-o-p#1}{#1}}

\newcommand{\GCols}[4]{\noindent\parbox[t]{.31\linewidth}{\raggedright\strut#1\strut}\hfill\parbox[t]{.325\linewidth}{\raggedright\strut#2\strut}\hfill\parbox[t]{.055\linewidth}{\raggedleft\strut#3\strut}\hfill\parbox[t]{.28\linewidth}{\raggedright\footnotesize\strut#4\strut}\par}
\newcommand{\GSec}[1]{\par\addvspace{10pt}\Needspace{6\baselineskip}\noindent{\sffamily\small\bfseries\color{Bronze}#1}\par\nobreak\vskip 2pt{\color{FlowRule}\hrule height .45pt}\nobreak\vskip 4pt}
\newcommand{\GLine}[4]{\GCols{\Link{\DWDocNS-o-p#3}{\textcolor{Ink}{#1}}}{\Link{\DWDocNS-e-p#3}{\textcolor{Ink}{#2}}}{\PO{#3}}{#4}\nobreak\vskip-1.5pt}
\newcommand{\GRem}[1]{\noindent\hspace*{.022\linewidth}\parbox[t]{.95\linewidth}{\raggedright\footnotesize\strut\color{Ink!80}#1\strut}\par}
\newcommand{\GEnd}{\vskip 2.6pt\goodbreak}
\newcommand{\SymPaper}[2]{\par\addvspace{10pt}\Needspace{4.6\baselineskip}\noindent{\sffamily\small\bfseries\color{Bronze}#1}\enspace{\small #2}\par\nobreak\vskip 2pt{\color{FlowRule}\hrule height .45pt}\nobreak\vskip 4pt}
\newcommand{\SymItem}[3]{\noindent\parbox[t]{.13\linewidth}{\raggedright\footnotesize\strut#1\strut}\hfill\parbox[t]{.25\linewidth}{\raggedright\small\strut#2\strut}\hfill\parbox[t]{.59\linewidth}{\raggedright\small\strut#3\strut}\par\vskip 2.2pt\goodbreak}
\newcommand{\MisCols}[5]{\noindent\parbox[t]{.04\linewidth}{\raggedright\small\sffamily\leavevmode\strut\textcolor{Bronze}{#1}}\hfill\parbox[t]{.055\linewidth}{\raggedright\small\sffamily\strut#2}\hfill\parbox[t]{.25\linewidth}{\raggedright\small\strut#3\strut}\hfill\parbox[t]{.25\linewidth}{\raggedright\small\strut#4\strut}\hfill\parbox[t]{.345\linewidth}{\raggedright\footnotesize\strut#5\strut}\par}
\newcommand{\MisItem}[6]{\MisCols{\raisebox{12pt}[0pt][0pt]{\hypertarget{\DWDocNS-mis-#1}{}}#1}{#2}{\Link{\DWDocNS-o-sic-#1}{#4}}{\Link{\DWDocNS-#3}{#5}}{#6}\vskip 3pt\goodbreak}

\usepackage[unicode,bookmarksopen=true,bookmarksnumbered=false,colorlinks=true,linkcolor=Slate,urlcolor=Slate,plainpages=false,pdfpagelabels,hypertexnames=false,hyperfootnotes=false,pageanchor=false,pdfpagemode=UseOutlines,bookmarksopenlevel=0]{hyperref}
\usepackage{bookmark}
\renewcommand{\DWDocNS}{dirichlet-werke-II-bi}
\ExplSyntaxOn
\makeatletter
\hook_gput_code:nnn {__hyp/target/setname} {dw}
  {
    \exp_args:Nee \tl_if_in:nnF { \@currentHref } { \DWDocNS- }
      { \tl_gset:Ne \@currentHref { \DWDocNS-\@currentHref } }
  }
\makeatother
\ExplSyntaxOff
\hypersetup{pdftitle={G. Lejeune Dirichlet, Works, Volume II (1897). AI-transcribed original German, French and Latin texts with an English AI translation},
pdfsubject={Papers I to XXXXI, correspondence and errata. Edited by Leopold Kronecker, continued by Lazarus Fuchs. Generated under the coordination of Floris Alderliefste.},
pdfauthor={G. Lejeune Dirichlet},pdfcreator={pdfLaTeX},pdfdisplaydoctitle=true,pdfstartview=FitH}
\pdftrailerid{}
\input{glyphtounicode}
\colorlet{FlowBlue}{Slate}\colorlet{FlowInk}{Ink}\colorlet{FlowRule}{Slate!42}
\input{flow.tex}
\DWBilingualtrue
\renewcommand*{\HyperDestNameFilter}[1]{\ifnum\pdfmatch{^Doc-Start}{#1}>0 \DWDocNS-\fi#1}
\begin{document}
\frenchspacing

\begingroup
\color{Ink}\parindent=0pt
\hypertarget{dirichlet-werke-II-bi-opening}{}\bookmark[dest=dirichlet-werke-II-bi-opening,level=0]{G. Lejeune Dirichlet, Works II}
\vspace*{6mm}
{\sffamily\color{Bronze}\small\textls[160]{BERLIN\quad 1897}\par}
\vspace{16pt}
{\fontsize{25}{28}\selectfont G. Lejeune Dirichlet\par}
\vspace{7pt}
{\fontsize{50}{55}\selectfont Works\par}
\vspace{5pt}
{\fontsize{27}{32}\selectfont Volume II\par}
\vspace{16pt}
{\color{Bronze}\hrule height .55pt}
\vspace{16pt}
{\Large Papers I--XXXXI, correspondence and errata\par}
\vspace{10pt}
{\large Edited by Leopold Kronecker, continued by Lazarus Fuchs\par}
{\large Berlin, Georg Reimer, 1897\par}
\vspace{22pt}
\newcommand{\Rule}{{\color{FlowRule}\hrule height .45pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Bronze}\textls[100]{#1}}}
\newcommand{\ReadingChoice}[4]{%
  \par\vskip 12pt\noindent
  \Link{#1}{\hbox to\linewidth{%
    \vbox{\hbox{\fontsize{20}{24}\selectfont #2}%
          \kern 5pt\hbox{\large\color{Ink}#3}}%
    \hfil\raisebox{10pt}{\large\sffamily PDF p.~#4\enspace{\Large\(\longrightarrow\)}}}}%
  \par\vskip 12pt\Rule}
\noindent\Series{READ THE TEXTS}\par\vskip 7pt\Rule
\ReadingChoice{dirichlet-werke-II-bi-o-pgeneral-title}{AI-transcribed original texts}
  {German, French and Latin}{\PageFor{dirichlet-werke-II-bi-o-pgeneral-title}}
\ReadingChoice{dirichlet-werke-II-bi-e-pgeneral-title}{English translations}
  {AI translations of the preface, papers, letters and notes}{\PageFor{dirichlet-werke-II-bi-e-pgeneral-title}}
\vskip 12pt
A page number in the margin leads to the same page of the print in the other language.\par
\vskip 22pt
\begin{minipage}[t]{.5\linewidth}\raggedright
\Series{CONTENTS}\par\medskip
\large\Link{dirichlet-werke-II-bi-contents-a}{Papers I--XXII}\par\smallskip
\Link{dirichlet-werke-II-bi-contents-b}{Papers XXIII--XXXXI and errata}\par\smallskip
\Link{dirichlet-werke-II-bi-about}{About this edition}
\end{minipage}\hfill
\begin{minipage}[t]{.44\linewidth}\raggedright
\Series{EDITORIAL APPENDIX}\par\medskip
\large\Link{dirichlet-werke-II-bi-notation}{Notation}\par\smallskip
\Link{dirichlet-werke-II-bi-glossary}{Glossary}\par\smallskip
\Link{dirichlet-werke-II-bi-symbols}{Symbols, paper by paper}\par\smallskip
\Link{dirichlet-werke-II-bi-misprints}{Misprints of the print}\par\smallskip
\Link{dirichlet-werke-II-bi-provenance}{How this edition was made}
\end{minipage}\par
\vfill
{\color{Bronze}\hrule height .55pt}\medskip
{\small Generated under the coordination of Floris Alderliefste\par}
\clearpage
\hypertarget{dirichlet-werke-II-bi-about}{}\bookmark[dest=dirichlet-werke-II-bi-about,level=0]{About this edition}
\DTitle{ABOUT THIS EDITION}{Volume, speakers and texts}
\parskip=5pt
\DSub{The Berlin volume}
The second volume of \emph{G.~Lejeune Dirichlet's Werke} was published in 1897 by Georg Reimer in Berlin, for the Royal Prussian Academy of Sciences. Leopold Kronecker had planned it and died when the first fifteen sheets were printed. Lazarus Fuchs finished it and explains his choice in the \Link{dirichlet-werke-II-bi-e-pV}{preface}. Notes signed K. are Kronecker's, notes signed F. are by Fuchs, and those signed E.~Sch. are by Ernst Schering, who had published the letters in~XXXVII.

\DSub{Who is speaking}
Most of the volume is Dirichlet's own. The other speakers are these.\par
\newcommand{\Spk}[2]{\par\noindent\parbox[t]{.29\linewidth}{\raggedright\strut #1\strut}\parbox[t]{.71\linewidth}{\raggedright\strut #2\strut}\par\vskip-\parskip}
\begingroup\small
\Spk{Jules Hoüel}{translated XIII into French, which is \Link{dirichlet-werke-II-bi-e-item-14_binary_pos_det_fr}{XIV}. The addition at its end and the letter are Dirichlet's own French.}
\Spk{Richard Dedekind}{completed \Link{dirichlet-werke-II-bi-e-item-25_hydro}{XXV} from Dirichlet's papers and wrote its foreword; \Link{dirichlet-werke-II-bi-e-item-39_dedekind_note}{XXXIX} is his too.}
\Spk{Joseph Liouville}{opens and closes \Link{dirichlet-werke-II-bi-e-item-26_abel}{XXVI}; the proof between is Dirichlet's.}
\Spk{Ernst Eduard Kummer}{gave the memorial address on Dirichlet, \Link{dirichlet-werke-II-bi-e-item-27_kummer}{XXVII}.}
\Spk{Johann Franz Encke}{reports a proof of Dirichlet's in \Link{dirichlet-werke-II-bi-e-item-35_probability}{XXXV}.}
\Spk{Carl Friedrich Gauss}{wrote letters II and IV in \Link{dirichlet-werke-II-bi-e-item-36_gauss}{XXXVI}.}
\Spk{Leopold Kronecker}{wrote letters II, III, IV, VII and X in \Link{dirichlet-werke-II-bi-e-item-37_kronecker}{XXXVII}.}
\Spk{Alexander von Humboldt}{wrote most of the letters in \Link{dirichlet-werke-II-bi-e-item-38_humboldt}{XXXVIII}, in French and German.}
\Spk{Heinrich Weber}{passes on a result of Gustav Kirchhoff's in \Link{dirichlet-werke-II-bi-e-item-40_weber}{XXXX}.}
\Spk{Lazarus Fuchs}{wrote the preface and the numbered remarks on Dirichlet's sketch \Link{dirichlet-werke-II-bi-e-item-31_bernoulli}{XXXI}.}
\endgroup

\DSub{The original texts}
The transcription follows the copy of the University of Michigan, and for pp.~420--422 and the errata leaf that of the \Ext{https://doi.org/10.3931/e-rara-17606}{ETH Library in Zurich}. It keeps the spelling, the signs and the misprints of 1897. A small circle\,\Ring\ marks each of the 43 misprints we noticed and leads to the \Link{dirichlet-werke-II-bi-misprints}{list with the reasons}. The English has the reading that is meant. Words that the print stresses by spacing their letters are set in italics. The notes in blue under some titles, which lead to another version of the same paper, are ours.

\DSub{The English}
All of it is an AI translation from the German, French or Latin. XIII and XIV, and likewise XV and XVI, say nearly the same in two languages, and each is translated from its own. Titles of journals stay in the original, so that they can be found. A Latin or French phrase used in passing stays too, and our English follows it in square brackets.

\DSub{Rights}
The volume is in the public domain in the European Union and in the United States; the last of its authors, Richard Dedekind, died in 1916. We dedicate our rights in the AI transcription, the AI translation, the appendix and the typesetting to the public domain under \Ext{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The edition is made for education and not for profit, and we claim no rights that we do not hold, none in the scans either.
\vfill
\DReturn
\clearpage
\endgroup
\begingroup\color{Ink}\parindent=0pt
\hypertarget{dirichlet-werke-II-bi-contents-a}{}\bookmark[dest=dirichlet-werke-II-bi-contents-a,level=0]{Contents, papers I--XXII}
\DTitle{CONTENTS}{Papers I--XXII}
Select a title or one of the two page numbers of this PDF. In the text, a page number in the margin leads to the same page of the print in the other language.\par\medskip
\ConHead
\ConRow{01_stability}{I}{On the stability of equilibrium}{German, 1846}
\ConRow{02_potential}{II}{On a general way of verifying the expression for the potential of any mass, homogeneous or heterogeneous}{French, 1846}
\ConRow{03_surface_potential}{III}{On the characteristic properties of the potential of a mass spread over one or more finite surfaces}{German, 1846}
\ConRow{04_ternary_report}{IV}{On the reduction of positive quadratic forms in three indeterminate integers}{German, 1848}
\ConRow{05_ternary_crelle}{V}{On the reduction of positive quadratic forms in three indeterminate integers}{German, 1850}
\ConRow{06_mean_values}{VI}{On the determination of mean values in the theory of numbers}{German, 1849}
\ConRow{07_spherical_shell}{VII}{On a new expression for finding the density of an infinitely thin spherical shell when the value of its potential is given at every point of its surface}{German, 1850}
\ConRow{08_three_squares}{VIII}{On the decomposability of numbers into three squares}{German, 1850}
\ConRow{09_division}{IX}{On a problem concerning division}{German, 1851}
\ConRow{10_binary_forms}{X}{On the composition of binary forms of the second degree}{Latin, 1851}
\ConRow{11_rigid_body}{XI}{On the motion of a rigid body in an incompressible fluid medium}{German, 1852}
\ConRow{12_gauss_recip}{XII}{On the first of Gauss's proofs of the law of reciprocity in the theory of quadratic residues}{German, 1854}
\ConRow{13_binary_pos_det}{XIII}{Simplification of the theory of binary quadratic forms of positive determinant}{German, 1854}
\ConRow{14_binary_pos_det_fr}{XIV}{Simplification of the theory of binary forms of the second degree of positive determinant}{French, 1857, translated by Jules Hoüel}
\ConRow{15_pos_det_property_de}{XV}{On a property of quadratic forms of positive determinant}{German, 1855}
\ConRow{16_pos_det_property_fr}{XVI}{On a property of quadratic forms of positive determinant}{French, 1856, his own version of XV}
\ConRow{17_series}{XVII}{On a theorem about series}{French, 1856}
\ConRow{18_four_squares}{XVIII}{On the equation $t^2 + u^2 + v^2 + w^2 = 4m$}{French, 1856, a letter to Liouville}
\ConRow{19_quad_forms_proof}{XIX}{New proof of a proposition in the theory of quadratic forms}{French, 1857}
\ConRow{20_hydrodyn_1857}{XX}{Investigations on a problem of hydrodynamics}{German, 1857, an extract from XXV}
\ConRow{21_jacobi_estate}{XXI}{A notice about the scientific papers Jacobi left}{German, 1851}
\ConRow{22_jacobi_memorial}{XXII}{Memorial address on Carl Gustav Jacob Jacobi}{German, 1852}
\vfill
{\color{Bronze}\hrule height .4pt}\medskip
{\small Front matter of the volume:\enspace\Link{dirichlet-werke-II-bi-o-pV}{preface} and \Link{dirichlet-werke-II-bi-o-pVII}{contents} in German,\enspace\Link{dirichlet-werke-II-bi-e-pV}{preface} and \Link{dirichlet-werke-II-bi-e-pVII}{contents} in English\par}
\medskip\DReturn
\clearpage\endgroup
\begingroup\color{Ink}\parindent=0pt\setlength{\ConSkip}{4pt}
\hypertarget{dirichlet-werke-II-bi-contents-b}{}\bookmark[dest=dirichlet-werke-II-bi-contents-b,level=0]{Contents, papers XXIII--XXXXI and errata}
\DTitle{CONTENTS}{Papers XXIII--XXXXI and errata}
\ConHead
\ConRow{23_monatsberichte}{XXIII}{Extracts from the Monthly Reports of the Academy of Sciences in Berlin}{German, 1837 to 1853}
\ConRow{24_biquad_zwei}{XXIV}{On the biquadratic character of the number ``two''}{German, 1860, a letter to Stern}
\ConRow{25_hydro}{XXV}{Investigations on a problem of hydrodynamics}{German, completed by Richard Dedekind, 1859}
\ConRow{26_abel}{XXVI}{Proof of a theorem of Abel}{French, 1862, communicated by Liouville}
\ConRow{27_kummer}{XXVII}{Memorial address on Gustav Peter Lejeune Dirichlet}{German, by Ernst Eduard Kummer, 1860}
\ConRow{28_hindous}{XXVIII}{Memoir on the geometry of the Hindus, by Mr.~Chasles}{German, a review of a French paper}
\ConRow{29_observations}{XXIX}{Remarks on the most suitable way to combine observations for finding unknown elements}{German}
\ConRow{30_indet}{XXX}{Note on a theorem of indeterminate analysis}{French}
\ConRow{31_bernoulli}{XXXI}{Proof of Bernoulli's theorem}{French and German}
\ConRow{32_preisfrage}{XXXII}{Prize question of the Physical-Mathematical Class of the Royal Prussian Academy of Sciences for the jubilee of the accession of King Frederick II, for the year 1844}{German, 1840}
\ConRow{33_quadratur}{XXXIII}{On squaring the circle}{German}
\ConRow{34_akadem_rede}{XXXIV}{Draft of an academic speech}{Latin}
\ConRow{35_probability}{XXXV}{On a proof from the calculus of probability that goes back to Lejeune Dirichlet}{German, by Johann Franz Encke, 1834}
\ConRow{36_gauss}{XXXVI}{Correspondence between Lejeune Dirichlet and Gauss}{German, 1826 to 1840}
\ConRow{37_kronecker}{XXXVII}{Correspondence between G.~Lejeune Dirichlet and Leopold Kronecker}{German, 1856 to 1858}
\ConRow{38_humboldt}{XXXVIII}{From the correspondence between Alexander von Humboldt and G.~Lejeune Dirichlet}{French and German}
\ConRow{39_dedekind_note}{XXXIX}{Remark on Dirichlet's Works, vol.~I, p.~348, line 7}{German, by Richard Dedekind}
\ConRow{40_weber}{XXXX}{Remark by Mr.~Heinrich Weber}{German, 1897}
\ConRow{41_translations}{XXXXI}{List of the translations of papers by Dirichlet that were not included in the Collected Works}{German}
\ConRow{42_errata_b1}{}{List of misprints in volume I}{German}
\vfill
{\color{Bronze}\hrule height .4pt}\medskip
{\small Front matter of the volume:\enspace\Link{dirichlet-werke-II-bi-o-pV}{preface} and \Link{dirichlet-werke-II-bi-o-pVII}{contents} in German,\enspace\Link{dirichlet-werke-II-bi-e-pV}{preface} and \Link{dirichlet-werke-II-bi-e-pVII}{contents} in English\par}
\medskip\DReturn
\clearpage\endgroup

\ReadBegin{23}%
\def\ThisPrefix{dirichlet-werke-II-bi-o-}%
\def\Twin{dirichlet-werke-II-bi-e-}%
\def\DWSidePrefix{dirichlet-werke-II-bi-o-}%
\def\BookName{DIRICHLET}%
\def\LangName{Original}%
\def\TwinName{English}%
\def\FrontKey{dirichlet-werke-II-bi-opening}%
\gdef\DWHeadLabel{Volume II}%
\gdef\DWContentsTarget{contents-a}%
\bookmark[dest=dirichlet-werke-II-bi-o-pgeneral-title,level=0]{Part I. AI-transcribed original texts}
\DWHyph{german}%
\DWPage{II}{general-title}%
\vspace*{0.12\textheight}
\begin{center}
  {\LARGE\bfseries G.~LEJEUNE DIRICHLET'S\par}
  \vspace{0.55em}
  {\LARGE\bfseries WERKE.\par}
  \vspace{1.4em}
  \rule{0.15\linewidth}{0.45pt}\par
  \vspace{1.4em}
  {\small HERAUSGEGEBEN AUF VERANLASSUNG\par}
  \vspace{0.45em}
  {\scriptsize DER\par}
  \vspace{0.45em}
  {\normalsize KÖNIGLICH PREUSSISCHEN AKADEMIE DER WISSENSCHAFTEN.\par}
  \vspace{1.4em}
  \rule{0.15\linewidth}{0.45pt}\par
  \vspace{4.2em}
  {\normalsize IN ZWEI BÄNDEN.\par}
  \vspace{5.5em}
  \rule{0.62\linewidth}{0.45pt}\par
  \vspace{0.9em}
  {\normalsize BERLIN.\par}
  \vspace{0.3em}
  {\footnotesize DRUCK UND VERLAG VON GEORG REIMER.\par}
  \vspace{0.25em}
  {\footnotesize 1897.\par}
\end{center}
\clearpage

\DWPage{II}{volume-title}%
\vspace*{0.10\textheight}
\begin{center}
  {\LARGE\bfseries G.~LEJEUNE DIRICHLET'S\par}
  \vspace{0.55em}
  {\LARGE\bfseries WERKE.\par}
  \vspace{1.2em}
  \rule{0.12\linewidth}{0.45pt}\par
  \vspace{1.2em}
  {\small HERAUSGEGEBEN AUF VERANLASSUNG\par}
  \vspace{0.4em}
  {\scriptsize DER\par}
  \vspace{0.4em}
  {\normalsize KÖNIGLICH PREUSSISCHEN AKADEMIE DER WISSENSCHAFTEN\par}
  \vspace{1.1em}
  {\scriptsize VON\par}
  \vspace{0.55em}
  {\normalsize\bfseries L.~KRONECKER.\par}
  \vspace{0.9em}
  {\scriptsize FORTGESETZT\par}
  \vspace{0.55em}
  {\scriptsize VON\par}
  \vspace{0.55em}
  {\normalsize\bfseries L.~FUCHS.\par}
  \vspace{1.2em}
  \rule{0.12\linewidth}{0.45pt}\par
  \vspace{2.2em}
  {\normalsize\bfseries ZWEITER BAND.\par}
  \vspace{3.8em}
  \rule{0.62\linewidth}{0.45pt}\par
  \vspace{0.9em}
  {\normalsize BERLIN.\par}
  \vspace{0.3em}
  {\footnotesize DRUCK UND VERLAG VON GEORG REIMER.\par}
  \vspace{0.25em}
  {\footnotesize 1897.\par}
\end{center}
\clearpage

\markboth{Vorwort.}{Vorwort.}
\DWPage{II}{V}%
\begin{center}
  {\Large\scshape Vorwort.\par}
  \vspace{0.5em}
  \rule{0.12\linewidth}{0.45pt}\par
\end{center}
\vspace{1.0em}

Der Herausgeber des ersten Bandes von \scn{Dirichlet}'s Werken, welcher zum Schmerz der mathematischen Welt und seiner Freunde aus voller Schaffensfreude jählings abgerufen worden, hatte mit grosser Liebe und Sorgfalt die Vorbereitungen für eine würdige Ausgabe der gesammelten Schriften \scn{Dirichlet}'s betrieben, wie jeder Leser des ersten Bandes der Werke schon selber zu erkennen Gelegenheit gehabt. Um so mehr ist es zu bedauern, dass es ihm nicht vergönnt war das Werk zu vollenden. Als die Königliche Akademie der Wissenschaften mich beauftragte die Fortsetzung der Herausgabe zu übernehmen, waren vom zweiten Bande die ersten fünfzehn Bogen bereits gedruckt, während für den Druck des Restes der ersten Abtheilung ein von \scn{Kronecker} verfasstes Programm vorlag. Dieses Programm hat in der Ausführung im Ganzen zur Richtschnur gedient, als wesentliche Abweichung von demselben ist hervorzuheben, dass nicht alle Uebersetzungen \scn{Dirichlet}'scher Abhandlungen --- wie es in dem Programm vorgesehen war --- sondern nur solche Aufnahme gefunden haben, welche von \scn{Dirichlet} selbst oder unter seiner Antheilnahme gemacht worden waren. Von den übrigen findet sich ein Verzeichniss am Schlusse dieses Bandes.

Ueber das Material, welches \scn{Kronecker} aus den nachgelassenen Schriften aufgenommen wissen wollte, fanden sich im Programm nur unvollständige Notizen vor. Von dem handschriftlichen Nachlass war nur ein Theil so beschaffen, dass eine Reconstruction des Inhaltes noch möglich war und in den Anhang mit aufgenommen werden konnte. Das Uebrige, aus unzusammenhängenden Notizen bestehend, musste als Material für einen späteren Enträthsler zurückgelassen werden. Zu spät, um noch in die erste Abtheilung aufgenommen zu werden, fand sich die Preisaufgabe über die \scn{Abel}'schen Functionen, welche ebenfalls \DWPage{II}{VI}im Anhang (\DWHistTo{32_preisfrage}{S.~358}) Platz gefunden hat. Gleichfalls im Anhang ist der Briefwechsel zwischen \scn{Dirichlet} und \scn{Gauss}, sowie zwischen \scn{Dirichlet} und \scn{Kronecker} zum Abdruck gekommen. Von der Correspondenz zwischen \scn{Dirichlet} und \scn{Alexander von Humboldt} konnte nur derjenige Theil Platz finden, welcher mit mathematischen Fragen in Zusammenhang steht.

Den Schluss des Anhanges bilden zwei Anmerkungen; die eine von Herrn \scn{Dedekind} enthält eine Berichtigung einer Stelle des ersten Bandes, die andere von Herrn \scn{H.~Weber} eine interessante Mittheilung von \scn{G.~Kirchhoff}.

Leider fanden sich in dem mir zu Gebote stehenden von \scn{Kronecker} hinterlassenen Material zum zweiten Bande nicht genügende Anhaltspunkte, um die im Vorwort zum ersten Bande von \scn{Kronecker} erörterte Frage über die redactionelle Abweichung der beiden im ersten Bande S.~1 und S.~21 abgedruckten denselben Gegenstand behandelnden Arbeiten \scn{Dirichlet}'s vollständig zu klären.

Es ist mir eine angenehme Pflicht, an dieser Stelle allen denjenigen Herren, welche der Herausgabe ihr wohlwollendes Interesse zugewendet haben, zu danken, insbesondere dem Herrn \scn{Hermite}, welcher auch im zweiten Bande die grosse Güte gehabt hat, die französischen Correcturbogen durchzusehen, in gleicher Weise den Herren \scn{Schering}, \scn{Frobenius}, \scn{Hensel} und \scn{Ludwig Schlesinger} für ihre gütige Antheilnahme an der Revision der Correcturbogen. Herrn \scn{Hettner} verdanke ich den Hinweis auf die \DWHistTo{35_probability}{S.~368} abgedruckte Mittheilung von \scn{Encke}. Herr \scn{Hirschfeld} hatte die Güte, die Note: Entwurf zu einer akademischen Rede (\DWHistTo{34_akadem_rede}{S.~364}), Herr \scn{M.~Cantor} die Arbeit: \emph{Mémoire sur la géométrie des Hindous} (\DWHistTo{28_hindous}{S.~345}) durchzusehen. Um die Sichtung des handschriftlichen Nachlasses, der in den Anhang aufgenommen worden ist, haben sich mein Sohn \scn{Richard} und Herr \scn{H.~Lemke} ganz besonders verdient gemacht. Den Druck hat mit dankenswerther Sorgfalt Herr \scn{E.~E.~Boehm} geleitet.

Vor allem aber drängt es mich Herrn \scn{Dedekind} meinen wärmsten Dank abzustatten, welcher nicht nur die Richtigstellung des Textes einer sorgfältigen Kritik unterwarf, sondern auch Dank seiner tiefen Kenntniss der \scn{Dirichlet}'schen Schriften und den Erinnerungen aus seinem persönlichen Umgange mit \scn{Dirichlet} mich in der Auswahl des handschriftlichen Nachlasses zu unterstützen in der Lage war.

\par\nopagebreak\medskip
\noindent\begin{minipage}{\linewidth}
\hspace*{2.2em}Berlin, Juli 1897.\par
\vspace{0.3em}
\hfill\scn{L.~Fuchs.}
\end{minipage}\par
\Needspace{16\baselineskip}\addvspace{16pt}

\markboth{Inhalts-Verzeichniss.}{Inhalts-Verzeichniss.}
\DWPage{II}{VII}%
\begin{center}
  {\Large\scshape Inhalts-Verzeichniss.\par}
  \vspace{0.5em}
  \rule{0.12\linewidth}{0.45pt}\par
\end{center}
\vspace{0.4em}

\begingroup
\parskip=2.2pt%
\noindent\hfill{\scriptsize Seite}\par

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{01_stability}{I.}\enspace}\DWHistTo{01_stability}{Ueber die Stabilität des Gleichgewichts.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{01_stability}{3}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Auszug aus einer am 22.~Januar 1846 in der Königl. Akademie der Wissenschaften gelesenen Abhandlung. \scn{Crelle}, Journal für die reine und angewandte Mathematik, Bd.~32, S.~85--88. (1846.)\par}

\DWHyph{french}%
\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{02_potential}{II.}\enspace}\DWHistTo{02_potential}{Sur un moyen général de vérifier l'expression du potentiel relatif à une masse quelconque, homogène ou hétérogène.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{02_potential}{9}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent \scn{Crelle}, Journal für die reine und angewandte Mathematik, Bd.~32, S.~80--84. (1846.)\par}

\DWHyph{german}%
\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{03_surface_potential}{III.}\enspace}\DWHistTo{03_surface_potential}{Ueber die charakteristischen Eigenschaften des Potentials einer auf einer oder mehreren endlichen Flächen vertheilten Masse.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{03_surface_potential}{17}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Bericht über die Verhandlungen der Königl. Preuss. Akademie der Wissenschaften. Jahrg.~1846, S.~211--212.\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{04_ternary_report}{IV.}\enspace}\DWHistTo{04_ternary_report}{Ueber die Reduction der positiven quadratischen Formen mit drei unbestimmten ganzen Zahlen.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{04_ternary_report}{21}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Bericht über die Verhandlungen der Königl. Preuss. Akademie der Wissenschaften. Jahrg.~1848, S.~285--288.\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{05_ternary_crelle}{V.}\enspace}\DWHistTo{05_ternary_crelle}{Ueber die Reduction der positiven quadratischen Formen mit drei unbestimmten ganzen Zahlen.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{05_ternary_crelle}{27}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Vorgetragen in der Sitzung der physikalisch-mathematischen Classe der Akademie am 31.~Juli 1848. \scn{Crelle}, Journal für die reine und angewandte Mathematik, Bd.~40, S.~209--227. (1850.)\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{06_mean_values}{VI.}\enspace}\DWHistTo{06_mean_values}{Ueber die Bestimmung der mittleren Werthe in der Zahlentheorie.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{06_mean_values}{49}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Abhandlungen der Königlich Preussischen Akademie von 1849, S.~69--83.\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{07_spherical_shell}{VII.}\enspace}\DWHistTo{07_spherical_shell}{Ueber einen neuen Ausdruck zur Bestimmung der Dichtigkeit einer unendlich dünnen Kugelschale, wenn der Werth des Potentials derselben in jedem Punkte ihrer Oberfläche gegeben ist.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{07_spherical_shell}{67}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Abhandlungen der Königlich Preussischen Akademie der Wissenschaften von 1850, S.~99--116.\par}

\DWPage{II}{VIII}%
\noindent\hfill{\scriptsize Seite}\par

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{08_three_squares}{VIII.}\enspace}\DWHistTo{08_three_squares}{Ueber die Zerlegbarkeit der Zahlen in drei Quadrate.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{08_three_squares}{89}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent \scn{Crelle}, Journal für die reine und angewandte Mathematik, Bd.~40, S.~228--232. (1850.)\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{09_division}{IX.}\enspace}\DWHistTo{09_division}{Ueber ein die Division betreffendes Problem.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{09_division}{97}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Bericht über die Verhandlungen der Königl. Preuss. Akademie der Wissenschaften. Jahrg.~1851, S.~20--25.\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{10_binary_forms}{X.}\enspace}\DWHistTo{10_binary_forms}{De formarum binariarum secundi gradus compositione.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{10_binary_forms}{105}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Commentatio qua ad audiendam orationem pro loco in facultate philosophica rite obtinendo die VI. mens. maii hor. XII. publice habendam invitat auctor \scn{P.~G.~Lejeune Dirichlet}, phil. doct. prof. publ. ord. design. Berolini typis academicis. (1851.)\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{11_rigid_body}{XI.}\enspace}\DWHistTo{11_rigid_body}{Ueber die Bewegung eines festen Körpers in einem incompressibeln flüssigen Medium.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{11_rigid_body}{115}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Bericht über die Verhandlungen der Königl. Preussischen Akademie der Wissenschaften. Jahrg.~1852, S.~12--17.\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{12_gauss_recip}{XII.}\enspace}\DWHistTo{12_gauss_recip}{Ueber den ersten der von \scn{Gauss} gegebenen Beweise des Reciprocitätsgesetzes in der Theorie der quadratischen Reste.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{12_gauss_recip}{121}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent \scn{Crelle}, Journal für die reine und angewandte Mathematik, Bd.~47, S.~139--150. (1857\Sic{1}.)\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{13_binary_pos_det}{XIII.}\enspace}\DWHistTo{13_binary_pos_det}{Vereinfachung der Theorie der binären quadratischen Formen von positiver Determinante.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{13_binary_pos_det}{139}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Abhandlungen der Königlich Preussischen Akademie der Wissenschaften von 1854, S.~99--115.\par}

\DWHyph{french}%
\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{14_binary_pos_det_fr}{XIV.}\enspace}\DWHistTo{14_binary_pos_det_fr}{Simplification de la théorie des formes binaires du second degré à déterminant positif.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{14_binary_pos_det_fr}{159}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Lu à l'Académie des Sciences de Berlin le 13 juillet 1854 [traduit de l'Allemand par M.~\scn{Jules Hoüel}]. \scn{Liouville}, Journal de Mathématiques, Sér.~II, Tome~II, p.~353--376.\par}

\DWHyph{german}%
\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{15_pos_det_property_de}{XV.}\enspace}\DWHistTo{15_pos_det_property_de}{Ueber eine Eigenschaft der quadratischen Formen von positiver Determinante.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{15_pos_det_property_de}{183}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Bericht über die Verhandlungen der Königl. Preussischen Akademie der Wissenschaften. Jahrg.~1855, S.~493--495.\par}

\DWHyph{french}%
\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{16_pos_det_property_fr}{XVI.}\enspace}\DWHistTo{16_pos_det_property_fr}{Sur une propriété des formes quadratiques à déterminant positif.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{16_pos_det_property_fr}{189}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Extrait des Comptes rendus de l'Académie de Berlin (juillet 1855), et librement traduit par l'auteur. \scn{Liouville}, Journal de Mathématiques, Sér.~II, Tome~I, p.~76--79. (1856.)\par}

\DWHyph{german}%
\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{17_series}{XVII.}\enspace}\DWHistTo{17_series}{Sur un théorème relatif aux séries}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{17_series}{195}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent \scn{Liouville}, Journal de Mathématiques, Sér.~II, Tome~I, p.~80--81. (1856.)\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{18_four_squares}{XVIII.}\enspace}\DWHistTo{18_four_squares}{Sur l'équation $t^2 + u^2 + v^2 + w^2 = 4m$.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{18_four_squares}{201}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Extrait d'une lettre de M.~\scn{Lejeune Dirichlet} à M.~\scn{Liouville}.\\
\scn{Liouville}, Journal de Mathématiques, Sér.~II, Tome~I, p.~210--214. (1856.)\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{19_quad_forms_proof}{XIX.}\enspace}\DWHistTo{19_quad_forms_proof}{Démonstration nouvelle d'une proposition relative à la théorie des formes quadratiques.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{19_quad_forms_proof}{209}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent \scn{Liouville}, Journal de Mathématiques, Sér.~II, Tome~I\Sic{2}, p.~273--276. (1857.)\par}

\DWPage{II}{IX}%
\noindent\hfill{\scriptsize Seite}\par

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{20_hydrodyn_1857}{XX.}\enspace}\DWHistTo{20_hydrodyn_1857}{Untersuchungen über ein Problem der Hydrodynamik.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{20_hydrodyn_1857}{215}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Nachrichten von der G.~A.~Universität und der Königl. Gesellschaft der Wissenschaften zu Göttingen, Jahrg.~1857, No.~14, August~10, S.~205--207.\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{21_jacobi_estate}{XXI.}\enspace}\DWHistTo{21_jacobi_estate}{Nachricht über \scn{Jacobi}'s wissenschaftlichen Nachlass.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{21_jacobi_estate}{219}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent \scn{Crelle}, Journal für die reine und angewandte Mathematik, Bd.~42, S.~91 u.~92. (1851.)\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{22_jacobi_memorial}{XXII.}\enspace}\DWHistTo{22_jacobi_memorial}{Gedächtnissrede auf \scn{Carl Gustav Jacob Jacobi}.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{22_jacobi_memorial}{225}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Abhandlungen der Königlich Preussischen Akademie der Wissenschaften von 1852, S.~1--27.\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{23_monatsberichte}{XXIII.}\enspace}\DWHistTo{23_monatsberichte}{Auszüge aus den Monatsberichten der Akademie der Wissenschaften zu Berlin.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{23_monatsberichte}{253}}\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{24_biquad_zwei}{XXIV.}\enspace}\DWHistTo{24_biquad_zwei}{Ueber den biquadratischen Charakter der Zahl \quotedblbase{}Zwei\textquotedblleft{}.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{24_biquad_zwei}{259}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Aus einem Briefe \scn{Dirichlet}'s an Herrn \scn{Stern} zu Göttingen. \scn{Crelle}'s Journal für die reine und angewandte Mathematik, Bd.~57, S.~187--188. (1860.)\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{25_hydro}{XXV.}\enspace}\DWHistTo{25_hydro}{Untersuchungen über ein Problem der Hydrodynamik.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{25_hydro}{263}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Aus dem Nachlass von \scn{G.~Lejeune Dirichlet} hergestellt von \scn{R.~Dedekind}.\\
Aus dem achten Bande der Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen.\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{26_abel}{XXVI.}\enspace}\DWHistTo{26_abel}{Démonstration d'un théorème d'\scn{Abel}.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{26_abel}{303}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Note de M.~\scn{Lejeune Dirichlet} communiquée par M.~\scn{Liouville}.\\
\scn{Liouville}, Journal de Mathématiques, Sér~II, Tome~VII, p.~253--255. (1863\Sic{3}.)\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{27_kummer}{XXVII.}\enspace}\DWHistTo{27_kummer}{Gedächtnissrede auf \scn{Gustav Peter Lejeune Dirichlet} von \scn{E.~E.~Kummer}.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{27_kummer}{309}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Aus den Abhandlungen der Königl. Akademie der Wissenschaften zu Berlin 1860.\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{28_hindous}{XXVIII.}\enspace}\DWHistTo{28_hindous}{Mémoire sur la géométrie des Hindous par M.~\scn{Chasles}.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{28_hindous}{345}}\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{29_observations}{XXIX.}\enspace}\DWHistTo{29_observations}{Bemerkungen über die zweckmässigste Art, Beobachtungen zur Bestimmung unbekannter Elemente zu verbinden.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{29_observations}{347}}\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{30_indet}{XXX.}\enspace}\DWHistTo{30_indet}{Note sur un théorème d'analyse indéterminée.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{30_indet}{352}}\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{31_bernoulli}{XXXI.}\enspace}\DWHistTo{31_bernoulli}{Démonstration du théorème de \scn{Bernoulli}.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{31_bernoulli}{354}}\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{32_preisfrage}{XXXII.}\enspace}\DWHistTo{32_preisfrage}{Preisfrage der physikalisch-mathematischen Klasse der Königlich-Preussischen Akademie der Wissenschaften zur Jubelfeier des Regierungsantritts Königs Friedrichs~II. auf das Jahr 1844.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{32_preisfrage}{358}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Bekannt gemacht am Jahrestage des Regierungs-Antritts Friedrichs~II. den 31.~Mai 1840.\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{33_quadratur}{XXXIII.}\enspace}\DWHistTo{33_quadratur}{Ueber die Quadratur des Kreises.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{33_quadratur}{361}}\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{34_akadem_rede}{XXXIV.}\enspace}\DWHistTo{34_akadem_rede}{Entwurf zu einer akademischen Rede.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{34_akadem_rede}{364}}\par}

\DWPage{II}{X}%
\noindent\hfill{\scriptsize Seite}\par

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{35_probability}{XXXV.}\enspace}\DWHistTo{35_probability}{Ueber einen von \scn{Lejeune Dirichlet} herrührenden Beweis aus der Wahrscheinlichkeitsrechnung.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{35_probability}{368}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Nach einer Mittheilung von \scn{J.~F.~Encke}.\\
Aus dem astronomischen Jahrbuch für 1834, S.~295--298.\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{36_gauss}{XXXVI.}\enspace}\DWHistTo{36_gauss}{Briefwechsel zwischen \scn{Lejeune Dirichlet} und \scn{Gauss}.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{36_gauss}{373}}\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{37_kronecker}{XXXVII.}\enspace}\DWHistTo{37_kronecker}{Briefwechsel zwischen \scn{Lejeune Dirichlet} und \scn{Kronecker}.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{37_kronecker}{388}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Mitgetheilt von Herrn \scn{E.~Schering}.\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{38_humboldt}{XXXVIII.}\enspace}\DWHistTo{38_humboldt}{Auszug aus dem Briefwechsel zwischen \scn{Alexander von Humboldt} und \scn{G.~Lejeune Dirichlet}.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{38_humboldt}{412}}\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{39_dedekind_note}{XXXIX.}\enspace}\DWHistTo{39_dedekind_note}{Bemerkung zu \scn{Dirichlet}'s Werken Bd.~I S.~348 Z.~7 von Herrn \scn{R.~Dedekind}.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{39_dedekind_note}{418}}\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{40_weber}{XXXX.}\enspace}\DWHistTo{40_weber}{Bemerkung des Herrn \scn{H.~Weber}.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{40_weber}{420}}\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{41_translations}{XXXXI.}\enspace}\DWHistTo{41_translations}{Verzeichniss der Uebersetzungen \scn{Dirichlet}'scher Abhandlungen, die nicht in die Gesammelten Werke aufgenommen worden sind.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{41_translations}{421}}\par}
\endgroup

\DWRule

\DWHyph{german}%
\DWDivTitle{div1}{1}{I. Abtheilung,}{%
  {\footnotesize ENTHALTEND}\\[0.9em]%
  DIE VON G.~LEJEUNE DIRICHLET SELBST VERÖFFENTLICHTEN ARBEITEN.\\[0.6em]%
  {\footnotesize (FORTSETZUNG.)}%
}

\DWHyph{german}%
\DWItemTitle{01_stability}{I}{3}{Über die Stabilität des Gleichgewichts.}{Von G.~Lejeune Dirichlet.\\ Crelle, Journal für die reine und angewandte Mathematik, Bd.~32 p.~85--88.}{Ueber die Stabilität des Gleichgewichts}

\begin{center}
\DWPage{II}{5}{\small [Auszug aus einer am 22.~Januar 1846 in der Königl.\ Akademie der Wissenschaften gelesenen Abhandlung.]\footnotemark\par}
\end{center}
\footnotetext{Im Jahrgang 1846 der Akademie-Berichte wird der Auszug auf S.~34 mit den Worten eingeleitet: Hr.\ Lejeune Dirichlet las \emph{über die Bedingungen der Stabilität des Gleichgewichts}. Für den Abdruck im Journal hat Dirichlet den Titel, so wie an einigen Stellen den Text etwas verändert und den ganzen Absatz am Schlusse neu hinzugefügt.\Sig{K.}}
\DWRule[0.18\linewidth]

Wenn auf ein System materieller Punkte anziehende oder abstossende, bloss von der Entfernung abhängige Kräfte wirken, die entweder nach festen Centren gerichtet sind, oder für die, wenn sie gegenseitig zwischen zwei Massen stattfinden, Wirkung und Gegenwirkung einander gleich sind, und überdies die Bedingungsgleichungen, welche die Coordinaten der Punkte unter einander verbinden, die Zeit nicht enthalten, so gilt immer das sogenannte Integral der lebendigen Kraft, welches in seiner ganzen Allgemeinheit zuerst von D.~\scn{Bernoulli} aufgestellt worden und in der Gleichung:
\[
  \Dsum m v^2 = f(x, y, z, x', \ldots) + C
\]
enthalten ist. Das Summenzeichen erstreckt sich auf alle Massen des Systems, von denen jede mit $m$, ihre Geschwindigkeit mit $v$ bezeichnet ist, und $C$ bedeutet die willkürliche Constante. Die Function der Coordinaten hängt bloss von der Natur der Kräfte ab und lässt sich immer durch eine bestimmte Anzahl unabhängiger Variabeln $\lambda, \mu, \nu, \ldots$ ausdrücken, wodurch die Gleichung in:
\[
  \Dsum m v^2 = \varphi(\lambda, \mu, \nu, \ldots) + C
\]
übergeht. Die Function $\varphi$ steht in inniger Beziehung zu den Gleichgewichtslagen des Systems, indem die Bedingung, dass für eine, bestimmten Werthen von $\lambda, \mu, \nu, \ldots$ entsprechende Lage Gleichgewicht stattfinde, mit der zusammenfällt, dass für diese Werthe das vollständige Differential von $\varphi$ verschwinde; so dass also im Allgemeinen für jede Gleichgewichtslage die Function ein Maximum oder Minimum sein wird. Findet wirklich das Maximum statt, so hat das Gleichgewicht den Charakter der Stabilität, d.~h.\ das System wird sich, wenn die Punkte aus einer solchen Lage nur wenig verrückt werden und kleine Anfangsgeschwindigkeiten erhalten, im Laufe der Zeit nie über gewisse enge Grenzen hinaus von derselben entfernen.

\DWPage{II}{6}Der eben erwähnte Satz gehört unstreitig zu den wichtigsten der ganzen Mechanik; auf ihm beruht namentlich die Theorie der kleinen Schwingungen, welche so viele interessante physikalische Anwendungen in sich begreift, und man muss sich in der That wundern, dass die Wahrheit desselben bisher nicht mit der nöthigen Strenge dargethan worden ist. Setzt man voraus, dass die Gleichgewichtslage oder das Maximum der Function $\varphi$ den Werthen $\lambda=0$, $\mu=0$, $\ldots$ entspricht, was immer geschehen kann, ohne der Allgemeinheit Abbruch zu thun, so besteht der von \scn{Lagrange}\footnote{Mécanique analytique, première partie, section III.} gegebene Beweis darin, dass die Entwickelung der Function nach Potenzen von $\lambda, \mu, \nu, \ldots$, welche mit den Gliedern zweiter Ordnung beginnt, auf diese beschränkt wird, und dass dann aus dem bekannten Kriterium für das Maximum, nach welchem die Glieder zweiter Ordnung als eine Summe von negativen Quadraten dargestellt werden können, Grenzen für $\lambda, \mu, \nu, \ldots$ abgeleitet werden, die sie nicht überschreiten können. Diese Schlussweise, welche auch bei anderen Fragen der Stabilität, und namentlich in der physischen Astronomie nicht selten in Anwendung gebracht wird, ermangelt aber offenbar der Beweiskraft, und es kann mit Recht gezweifelt werden, ob Grössen, für die man unter der \emph{Voraussetzung}, dass sie immer klein bleiben --- denn nur in dieser liegt die Befugniss, die höheren Glieder zu vernachlässigen ---, kleine Grenzen findet, nach einer beliebigen Zeit wirklich in diese oder überhaupt nur in enge Grenzen eingeschlossen sein werden.

Der oben erwähnte Beweis ist, so viel ich weiss, bisher ohne wesentliche Veränderung von allen Schriftstellern reproducirt worden, welche sich mit diesem Gegenstande beschäftigt haben, und was namentlich \scn{Poisson}\footnote{Traité de Mécanique, tome second, page 492.\textsuperscript{1)}\par\noindent\hspace*{1.2em}\textsuperscript{1)}\,Dieses Citat fehlt im Akademie-Bericht.\Sig{K.}} zu demselben hinzugefügt hat, um die Glieder höherer Ordnung zu berücksichtigen, beruht auf der ganz unhaltbaren Annahme, dass \emph{jedes} Glied zweiter Ordnung den Inbegriff aller höheren Glieder übertreffe. Aber selbst wenn die von \scn{Lagrange} angestellten Betrachtungen für den Fall, worauf sie sich beziehen, und wo sich das Maximum in den Gliedern zweiter Ordnung zu erkennen giebt, vervollständigt würden, wäre damit der fragliche Satz noch nicht in seinem ganzen Umfange bewiesen. Bekanntlich ist die Existenz eines Maximums mit dem Verschwinden der Glieder zweiter Ordnung verträglich; nur muss immer die niedrigste Ordnung, für welche nicht sämmtliche Glieder verschwinden, eine gerade sein und das Aggregat aller dieser Glieder immer negativ bleiben. Die \DWPage{II}{7}vollständigen Kriterien für diese letztere Bedingung sind bisher, selbst wenn es sich um die vierte Ordnung handelt, nicht aufgestellt worden (Théorie des fonctions, seconde partie, no.~57); sie wären daher vor Allem aufzusuchen; was nothwendig in den Beweis des mechanischen Satzes grosse Complication bringen würde.

Glücklicherweise lässt sich das Princip der Stabilität des Gleichgewichts unabhängig von diesen Kriterien und durch höchst einfache, unmittelbar an den Begriff des Maximums anknüpfende Betrachtungen nachweisen.

Indem wir die obige Voraussetzung beibehalten, dass die Gleichgewichtslage verschwindenden Werthen von $\lambda, \mu, \nu, \ldots$ entspricht, machen wir noch die zweite: dass der Werth von $\varphi(0, 0, 0, \ldots)$ ebenfalls Null ist; was wegen der willkürlichen Constante gestattet ist. Bestimmt man nun die Constante aus dem gegebenen Anfangszustande, für welchen $v, \lambda, \mu, \nu, \ldots$ mit $v_0, \lambda_0, \mu_0, \nu_0, \ldots$ bezeichnet werden sollen, so erhält man:
\[
  \Dsum m v^2 = \varphi(\lambda, \mu, \nu, \ldots) - \varphi(\lambda_0, \mu_0, \nu_0, \ldots) + \Dsum m v_0^2.
\]
Vermöge der Annahme, dass $\varphi(\lambda, \mu, \nu, \ldots)$ für $\lambda=0$, $\mu=0$, $\nu=0$, $\ldots$ ein Maximum ist, dessen Werth selbst verschwindet, lassen sich nun immer so kleine positive Grössen $l, m, n, \ldots$ angeben, dass für jedes System $\lambda, \mu, \nu, \ldots$, wenn die Zahlenwerthe dieser Variabeln respective nicht grösser als $l, m, n, \ldots$ sind, $\varphi(\lambda, \mu, \nu, \ldots)$ stets negativ ist; den einzigen Fall ausgenommen, wo $\lambda, \mu, \nu, \ldots$ gleichzeitig verschwinden. Dieser Fall wird ausgeschlossen, wenn wir nur solche Systeme betrachten, in welchen wenigstens eine der Variabeln $\lambda, \mu, \nu, \ldots$, abgesehen vom Zeichen, ihrer Grenze $l, m, n, \ldots$ gleich ist. Ist von allen diesen negativen Werthen der Function, $-p$, abgesehen vom Zeichen, der kleinste, so lässt sich leicht zeigen, dass, wenn $\lambda_0, \mu_0, \nu_0, \ldots$ numerisch kleiner als $l, m, n, \ldots$ genommen werden und zugleich der Bedingung:
\[
  -\varphi(\lambda_0, \mu_0, \nu_0, \ldots) + \Dsum m v_0^2 < p
\]
Genüge geschieht, jede der Variabeln $\lambda, \mu, \nu, \ldots$ im Laufe der Bewegung numerisch unter ihrer Grenze $l, m, n, \ldots$ bleiben wird. Fände das Gegentheil statt, so müsste, da die anfänglichen Werthe $\lambda_0, \mu_0, \nu_0, \ldots$ der Voraussetzung nach die eben ausgesprochene Bedingung erfüllen und bei der Stetigkeit der Variabeln $\lambda, \mu, \nu, \ldots$\footnote{Die Worte \quotedblbase{}und bei der Stetigkeit der Variabeln $\lambda, \mu, \nu, \ldots$\textquotedblleft{} fehlen im Akademie-Bericht.\Sig{K.}}, zu einer gewissen Zeit zuerst Gleichheit zwischen einem oder mehreren der Zahlenwerthe von $\lambda, \mu, \nu, \ldots$ und der entsprechenden Grenze $l, m, n, \ldots$ eintreten, ohne dass einer der übrigen diese noch überschritten hätte. Für diesen Zeitpunkt wäre der negative Werth von $\varphi(\lambda, \mu, \nu, \ldots)$ \DWPage{II}{8}numerisch nicht kleiner als $p$, und also die zweite Seite unserer Gleichung wegen der obigen auf den Anfangszustand sich beziehenden Ungleichheit negativ; was mit der Natur der ersten Seite in Widerspruch steht. Zugleich ist klar, dass auch die Geschwindigkeiten $v$ immer in Grenzen eingeschlossen bleiben werden, da stets:
\[
  \Dsum m v^2 \leqq \Dsum m v_0^2 - \varphi(\lambda_0, \mu_0, \nu_0, \ldots)
\]
sein wird, so wie auch, dass die Grenzen für jedes $v$, so wie für jede der die Lage des Systems bestimmenden Variabeln $\lambda, \mu, \nu, \ldots$, beliebig enge gemacht werden können, da $l, m, n, \ldots$ jedes Grades von Kleinheit fähig sind.\footnote{Hier schliesst der Auszug im Akademie-Bericht (vgl.\ S.~37 im Jahrgang 1846).\Sig{K.}}

Schliesslich wollen wir noch auf einen merkwürdigen, bei verschiedenen Schriftstellern vorkommenden Irrthum aufmerksam machen, welcher den eben besprochenen Gegenstand betrifft\footnote{Traité de Mécanique par \scn{Poisson}, tome second, page 491.}. Es wird behauptet, dass, wenn das System im Laufe der Bewegung durch mehrere Gleichgewichtslagen hindurch geht, diese abwechselnd Lagen des stabilen und unstabilen Gleichgewichts, d.~h.\ solche sind, denen ein Maximum oder Minimum der Function $\varphi(\lambda, \mu, \nu, \ldots)$ entspricht; und diese Behauptung wird darauf gegründet, dass $1^\circ$ ein Maximum oder Minimum diesen Charakter nicht verliert, wenn die früher als unabhängig betrachteten Variabeln $\lambda, \mu, \nu, \ldots$ die besonderen Werthe, für welche ein solches stattfindet, dadurch erhalten, dass sie Functionen von einer neuen Grösse $t$ werden, und dann $2^\circ$ darauf, dass bei einer Function einer einzigen Variabeln $t$ Maxima und Minima einander abwechselnd folgen. Beides ist richtig, berechtigt aber nicht zu der daraus gezogenen Folgerung; es wäre vielmehr erforderlich, dass das Erstere auch umgekehrt gültig bliebe, d.~h.\ dass die bloss von $t$ abhängige Function $\varphi(\lambda, \mu, \nu, \ldots)$, wenn sie für ein bestimmtes $t$ ein Maximum oder Minimum darbietet, dieselbe Eigenschaft behielte, wenn man die entsprechenden Werthe von $\lambda, \mu, \nu, \ldots$ als besondere Werthe der als unabhängige Variabeln betrachteten Grössen $\lambda, \mu, \nu, \ldots$ ansieht. Dies braucht aber nicht der Fall zu sein, selbst dann nicht, wenn nur \emph{eine} Grösse, z.~B.\ $\lambda$, vorkommt. So hat die Function $\lambda^2$ nur ein Minimum und gar kein Maximum, während für die Function $\sin^2 t$, in welche jene durch die Annahme $\lambda = \sin t$ übergeht, nicht nur unendlich viele Minima, welche einander und dem früheren gleich sind, sondern überdies unendlich viele Maxima stattfinden. Der Irrthum, in welchen man in dieser Beziehung verfallen ist, muss um so mehr befremden, als die Unrichtigkeit der aufgestellten Behauptung sich schon bei der gewöhnlichen Pendelbewegung zu erkennen giebt.

\DWRule

\DWHyph{french}%
\DWItemTitle{02_potential}{II}{9}{Sur un moyen général de vérifier l'expression du potentiel relatif à une masse quelconque, homogène ou hétérogène.}{Par M.~G.~Lejeune Dirichlet.\\ Crelle, Journal für die reine und angewandte Mathematik, Bd.~32 p.~80--84.}{Sur un moyen general de verifier l'expression du potentiel}

\DWPage{II}{11}Étant donnée une masse quelconque, limitée en tout sens, formant un tout continu ou composée de plusieurs parties séparées, et ayant en chacun de ses points une densité finie, si l'on fait la somme de tous les éléments de cette masse, divisés chacun par sa distance à un point quelconque $m$, on aura ce que les géomètres sont convenus d'appeler le potentiel de la masse par rapport à ce point. On sait que l'intégrale triple ainsi définie, qui est toujours une fonction déterminée des coordonnées rectangulaires $x, y, z$ du point $m$, jouit d'un grand nombre de propriétés importantes dont je ne rappellerai ici que celles sur lesquelles porte la remarque qui fait l'objet de cette note.

1) Le potentiel $v$ et ses coefficients différentiels du premier ordre:
\[
  \frac{\partial v}{\partial x},\quad \frac{\partial v}{\partial y},\quad \frac{\partial v}{\partial z},
\]
qui expriment les composantes de l'attraction exercée par la masse au point $m$, sont des fonctions finies et continues de $x, y, z$ dans toute l'étendue de l'espace.

2) Il existe toujours des limites déterminées que les produits:
\[
  xv,\quad yv,\quad zv,\quad x^2\frac{\partial v}{\partial x},\quad y^2\frac{\partial v}{\partial y},\quad z^2\frac{\partial v}{\partial z}
\]
ne sauraient dépasser en aucun point de l'espace.

3) Si l'on fait abstraction des points particuliers autour desquels la densité varie d'une manière brusque, chacune des trois dérivées:
\[
  \frac{\partial^2 v}{\partial x^2},\quad \frac{\partial^2 v}{\partial y^2},\quad \frac{\partial^2 v}{\partial z^2}
\]
aura toujours une valeur finie et unique, et ces valeurs simultanées seront \DWPage{II}{12}telles que:
\begin{equation}\tag{$a$}
  \frac{\partial^2 v}{\partial x^2} + \frac{\partial^2 v}{\partial y^2} + \frac{\partial^2 v}{\partial z^2} = -4\pi\varrho,
\end{equation}
$\varrho$ désignant la densité au point $(x, y, z)$, que l'on devra considérer comme nulle lorsque ce point se trouve en dehors de la masse. Pour les points que nous venons d'excepter et qui seront toujours situés sur certaines surfaces, parmi lesquelles se trouveront aussi comprises celles qui servent de limite à la masse ou du moins les parties de ces dernières où la densité n'est pas nulle, les fonctions:
\[
  \frac{\partial^2 v}{\partial x^2},\quad \frac{\partial^2 v}{\partial y^2},\quad \frac{\partial^2 v}{\partial z^2}
\]
auront généralement chacune deux valeurs distinctes, mais toujours finies, qui pour la première, par exemple, seront les deux limites du rapport:
\[
  \frac{\Delta\dfrac{\partial v}{\partial x}}{\Delta x},
\]
qui répondent à une valeur infiniment petite de $\Delta x$, positive ou négative. De la combinaison de ces doubles valeurs résulteront en général pour le trinôme $(a)$ huit valeurs différentes qu'il n'est pas nécessaire de considérer; il suffit pour notre objet de savoir qu'elles sont toutes finies.

Voici maintenant la remarque très simple à laquelle les propriétés que nous venons d'énoncer, donnent lieu et qui n'avait pas encore été faite, que je sache. C'est que ces propriétés caractérisent complètement le potentiel $v$, et qu'il n'existe aucune autre fonction $v'$ qui jouisse de toutes ces propriétés réunies.

Pour le prouver, admettons que le contraire ait lieu, et voyons ce qui en résultera pour la différence $v' - v = u$. D'après la nature des propriétés dont il s'agit, il est évident que la nouvelle fonction $u$ satisfera encore aux conditions (1) et (2), tandis que l'équation $(a)$ sera remplacée par celle-ci:
\[
  \frac{\partial^2 u}{\partial x^2} + \frac{\partial^2 u}{\partial y^2} + \frac{\partial^2 u}{\partial z^2} = 0.
\]
Il faut toutefois excepter les points mentionnés plus haut; nous savons seulement qu'à de tels points répondent des valeurs finies du trinôme. Ces valeurs finies --- inconnues pour le moment, mais qui sont effectivement toutes égales à zéro, puisque nous allons voir qu'on a $u = 0$ --- n'ayant lieu que le long de \DWPage{II}{13}certaines surfaces, seront sans aucune influence sur le résultat d'une triple intégration, et nous aurons rigoureusement:
\[
  \iiint u\left(\frac{\partial^2 u}{\partial x^2} + \frac{\partial^2 u}{\partial y^2} + \frac{\partial^2 u}{\partial z^2}\right) dx\,dy\,dz = 0,
\]
les limites étant quelconques. Étendons chacune des trois intégrations depuis $-a$ jusqu'à $+a$, et considérons en particulier l'intégrale du premier terme. Si nous commençons par l'opération relative à $x$, l'intégration par parties donnera:
\[
  \int_{-a}^{+a} u\frac{\partial^2 u}{\partial x^2}\,dx
  = \left(u\frac{\partial u}{\partial x}\right)_{-a}^{+a}
  - \int_{-a}^{+a}\left(\frac{\partial u}{\partial x}\right)^2 dx,
\]
les indices ajoutés au premier terme indiquant qu'il faut prendre la différence des deux valeurs qui répondent à $+a$ et à $-a$. C'est en effet à cette seule différence que se réduisent les termes que l'intégration par parties produit en dehors du signe, $u\frac{\partial u}{\partial x}$ étant une fonction continue de $x$. En opérant d'une manière analogue sur les deux autres intégrales, il viendra:
\begin{align*}
  &\iiint\left(\left(\frac{\partial u}{\partial x}\right)^2 + \left(\frac{\partial u}{\partial y}\right)^2 + \left(\frac{\partial u}{\partial z}\right)^2\right) dx\,dy\,dz \\
  &\quad = \iint\left(u\frac{\partial u}{\partial x}\right)_{-a}^{+a} dy\,dz
    + \iint\left(u\frac{\partial u}{\partial y}\right)_{-a}^{+a} dx\,dz
    + \iint\left(u\frac{\partial u}{\partial z}\right)_{-a}^{+a} dx\,dy.
\end{align*}

En vertu des conditions (2), la fonction de $y$ et $z$, qui se trouve sous le signe dans la première intégrale double, sera dans toute l'étendue de cette intégrale numériquement moindre que $\frac{k}{a^3}$, $k$ ne dépendant pas de $a$; l'intégrale est donc inférieure à $\frac{4k}{a}$, et s'évanouit pour $a = \infty$. La même chose ayant lieu relativement aux deux autres, il s'ensuit que l'intégrale triple, prise entre des limites infinies, est pareillement nulle. Or, la fonction soumise à la triple intégration, étant continue et ne pouvant jamais devenir négative, on conclut qu'elle est identiquement nulle, et par suite que $u$ a une valeur constante, qui ne saurait être que zéro, $u$ devant s'évanouir à l'infini, ce qu'il s'agissait de faire voir.

Le résultat que nous venons d'obtenir, fournit un moyen général de vérifier l'expression du potentiel, lorsque ce potentiel est donné dans toute l'étendue de l'espace. Il suffira pour cela de s'assurer que l'expression donnée satisfait à toutes les conditions énumérées plus haut.

\DWPage{II}{14}L'application de ce procédé aux formules connues qui se rapportent à un ellipsoïde homogène, offre peut-être le moyen le plus expéditif d'établir les théorèmes relatifs à cette question célèbre, si toutefois il ne s'agit que d'une simple vérification et si l'on n'a pas en vue une méthode qui conduise naturellement aux résultats supposés inconnus, en même temps qu'elle les démontre.

L'équation de l'ellipsoïde étant:
\[
  \frac{x^2}{\alpha^2} + \frac{y^2}{\beta^2} + \frac{z^2}{\gamma^2} = 1,
\]
le trinôme qui en forme le premier membre, sera inférieur ou supérieur à l'unité, selon que le point $(x, y, z)$ sera intérieur ou extérieur à l'ellipsoïde. Dans le second cas, l'équation:
\[
  \frac{x^2}{\alpha^2+\sigma} + \frac{y^2}{\beta^2+\sigma} + \frac{z^2}{\gamma^2+\sigma} = 1
\]
a une racine positive unique $\sigma$, qui varie d'une manière continue avec les variables $x, y$ et $z$. On le voit en remarquant que les dérivées:
\[
  \frac{\partial\sigma}{\partial x},\quad \frac{\partial\sigma}{\partial y},\quad \frac{\partial\sigma}{\partial z},
\]
données par les équations:
\begin{equation}\tag{$b$}
  l\frac{\partial\sigma}{\partial x} = \frac{2x}{\alpha^2+\sigma},\quad
  l\frac{\partial\sigma}{\partial y} = \frac{2y}{\beta^2+\sigma},\quad
  l\frac{\partial\sigma}{\partial z} = \frac{2z}{\gamma^2+\sigma},
\end{equation}
où:
\[
  l = \frac{x^2}{(\alpha^2+\sigma)^2} + \frac{y^2}{(\beta^2+\sigma)^2} + \frac{z^2}{(\gamma^2+\sigma)^2},
\]
ont des valeurs toujours finies. Cela posé, si nous faisons pour abréger:
\[
  D = \sqrt{\left(1+\frac{s}{\alpha^2}\right)\left(1+\frac{s}{\beta^2}\right)\left(1+\frac{s}{\gamma^2}\right)},
\]
il s'agira de prouver qu'on a:
\[
  v = \pi\int_0^\infty\left(1 - \frac{x^2}{\alpha^2+s} - \frac{y^2}{\beta^2+s} - \frac{z^2}{\gamma^2+s}\right)\frac{ds}{D},
\]
ou:
\[
  v = \pi\int_\sigma^\infty\left(1 - \frac{x^2}{\alpha^2+s} - \frac{y^2}{\beta^2+s} - \frac{z^2}{\gamma^2+s}\right)\frac{ds}{D},
\]
\DWPage{II}{15}selon que le point $(x, y, z)$ se trouve dans l'intérieur ou en dehors de la masse, dont la densité est supposée égale à l'unité. La différentiation donne:
\[
  \frac{\partial v}{\partial x} = -2\pi x\int_0^\infty\frac{ds}{(\alpha^2+s)D},
\]
ou:
\[
  \frac{\partial v}{\partial x} = -2\pi x\int_\sigma^\infty\frac{ds}{(\alpha^2+s)D},
\]
le terme provenant de la variabilité de la limite $\sigma$ dans le second cas, s'évanouissant en vertu de l'équation dont $\sigma$ est racine. Il est manifeste que les premières expressions de $v$ et de $\frac{\partial v}{\partial x}$ et les expressions analogues pour $\frac{\partial v}{\partial y}$, $\frac{\partial v}{\partial z}$ varient d'une manière continue avec les coordonnées $x, y, z$, et qu'il en est de même de celles qui répondent à un point extérieur; et l'on voit également que la continuité n'est pas non plus rompue à la surface où l'on a $\sigma = 0$, ce qui fait coïncider les expressions correspondantes.

Les conditions (2) ont évidemment lieu pour un point intérieur, et sont déjà comprises pour ce cas dans les conditions (1). Pour les vérifier en dehors de l'ellipsoïde, soit $\lambda$ le plus petit des demi-axes $\alpha, \beta, \gamma$; on aura évidemment, en observant que le facteur de $\frac{ds}{D}$ dans la seconde expression de $v$ est moindre que l'unité, et en n'ayant égard qu'aux valeurs numériques:
\[
  v < \frac{2\pi\alpha\beta\gamma}{(\lambda^2+\sigma)^{\frac{1}{2}}},\quad
  \frac{1}{x}\cdot\frac{\partial v}{\partial x} < \frac{4\pi\alpha\beta\gamma}{3(\lambda^2+\sigma)^{\frac{3}{2}}}.
\]
Comme d'un autre côté, l'équation en $\sigma$ donne, abstraction faite du signe, $x < (\alpha^2+\sigma)^{\frac{1}{2}}$, on en conclut:
\[
  xv < 2\pi\alpha\beta\gamma\left(\frac{\alpha^2+\sigma}{\lambda^2+\sigma}\right)^{\frac{1}{2}},\quad
  x^2\frac{\partial v}{\partial x} < \frac{4}{3}\pi\alpha\beta\gamma\left(\frac{\alpha^2+\sigma}{\lambda^2+\sigma}\right)^{\frac{3}{2}},
\]
inégalités dont les seconds membres restent finis, lorsque $\sigma$ croît depuis zéro jusqu'à l'infini.

Passons aux dérivées du second ordre. On trouve:
\[
  \frac{\partial^2 v}{\partial x^2} = -2\pi\int_0^\infty\frac{ds}{(\alpha^2+s)D}
\]
ou:
\[
  \frac{\partial^2 v}{\partial x^2} = \frac{2\pi x}{(\alpha^2+\sigma)\Delta}\cdot\frac{\partial\sigma}{\partial x} - 2\pi\int_\sigma^\infty\frac{ds}{(\alpha^2+s)D},
\]
\DWPage{II}{16}$\Delta$ désignant la valeur de $D$ qui répond à $s = \sigma$. Ces expressions sont encore finies et déterminées, mais ne coïncident plus à la surface. Si nous ajoutons maintenant à chacune de ces équations les deux équations analogues, et que nous observions qu'on a indéfiniment:
\[
  \int\left(\frac{1}{\alpha^2+s} + \frac{1}{\beta^2+s} + \frac{1}{\gamma^2+s}\right)\frac{ds}{D} = -\frac{2}{D} + \mathrm{const.},
\]
il viendra selon les deux cas:
\[
  \frac{\partial^2 v}{\partial x^2} + \frac{\partial^2 v}{\partial y^2} + \frac{\partial^2 v}{\partial z^2} = -4\pi,
\]
ou:
\[
  \frac{\partial^2 v}{\partial x^2} + \frac{\partial^2 v}{\partial y^2} + \frac{\partial^2 v}{\partial z^2}
  = \left(\frac{2x}{\alpha^2+\sigma}\cdot\frac{\partial\sigma}{\partial x}
    + \frac{2y}{\beta^2+\sigma}\cdot\frac{\partial\sigma}{\partial y}
    + \frac{2z}{\gamma^2+\sigma}\cdot\frac{\partial\sigma}{\partial z} - 4\right)\frac{\pi}{\Delta}.
\]
La première de ces deux équations s'accorde déjà avec la condition $(a)$, et pour s'assurer qu'il en est de même de la seconde, il suffira de faire la somme des trois équations $(b)$, multipliées chacune par son second membre, et de supprimer ensuite le facteur commun $l$, évidemment différent de zéro. On reconnaît ainsi que le second membre de la dernière équation s'évanouit, comme cela doit être pour un point extérieur.

Nous avons supposé jusqu'à présent que la masse donnée présentait trois dimensions; lorsque cette masse n'en aura que deux et sera distribuée sur une ou sur plusieurs surfaces, le mode de vérification que nous venons d'exposer, devra subir certaines modifications qui résultent toutefois trop simplement des théorèmes connus qui se rapportent à ce cas, pour qu'il soit nécessaire d'entrer dans de nouveaux détails à cet égard.\footnote{\DWHyph{german}Vgl.\ den unmittelbar folgenden Aufsatz.\Sig{K.}}

\DWRule

\DWHyph{german}%
\DWItemTitle{03_surface_potential}{III}{17}{Über die charakteristischen Eigenschaften des Potentials einer auf einer oder mehreren endlichen Flächen vertheilten Masse.}{Von G.~Lejeune Dirichlet.\\ Bericht über die Verhandlungen der Königl.\ Preuss.\ Akademie der Wissenschaften.\ Jahrg.~1846, S.~211--212.}{Ueber die charakteristischen Eigenschaften des Potentials (Flächen)}

\DWPage{II}{19}Wie schon in einer früheren Abhandlung\footnote{\scn{Crelle}'s Journal, Band 32, Seite 80.\textsuperscript{1)}\par\noindent\hspace*{1.2em}\textsuperscript{1)}\,S.~9 des II.~Bandes dieser Ausgabe von G.~Lejeune Dirichlet's Werken. Die Bemerkung findet sich am Schlusse der Abhandlung auf S.~16.\Sig{K.}} bemerkt worden, lässt sich die dort für den Fall einer nach drei Dimensionen ausgedehnten Masse entwickelte Methode auch auf die eben erwähnte Frage anwenden und ergiebt, dass für eine auf Flächen vertheilte Masse die charakteristischen Eigenschaften des Potentials, d.~h.\ diejenigen, welche den Ausdruck desselben vollständig bestimmen, die folgenden sind:

1) Das Potential $v$ ist für den ganzen Raum eine endliche und stetige Function der rechtwinkligen Coordinaten $x, y, z$.

2) Die drei nach den Coordinaten genommenen partiellen Differentialquotienten des Potentials sind ebenfalls überall ausserhalb der Flächen stetig; für einen auf diesen liegenden Punkt hingegen findet eine Unterbrechung der Stetigkeit statt, welche darin besteht, dass, wenn man das Potential für einen solchen und die auf der Normale nach beiden Seiten in der Entfernung $\varepsilon$ liegenden Punkte mit $v, v', v''$ bezeichnet, der Quotient $\frac{v'+v''-2v}{\varepsilon}$ für ein unendlich kleines positives $\varepsilon$ den Ausdruck $-4\pi\varrho$ zur Grenze hat, wo $\varrho$ die im Punkte der Fläche stattfindende Dichtigkeit bedeutet.

3) Ueberall ausserhalb der Flächen gilt die Gleichung:
\[
  \frac{\partial^2 v}{\partial x^2} + \frac{\partial^2 v}{\partial y^2} + \frac{\partial^2 v}{\partial z^2} = 0.
\]

4) In unendlicher Entfernung von den Flächen sind dieselben Bedingungen wie für eine nach drei Dimensionen ausgedehnte Masse erfüllt.

\DWPage{II}{20}Ausser dem Nutzen, den der Beweis, dass die eben angeführten Eigenschaften das Potential vollständig charakterisiren, gewähren kann, um den irgendwoher bekannten Ausdruck des Potentials zu verificiren, bietet derselbe noch ein anderes wesentlicheres Interesse dar. Es geht nämlich daraus hervor, dass der wichtige von \scn{Gauss} aufgestellte Satz, nach welchem immer eine Masse so auf gegebenen Flächen vertheilt werden kann, dass das dieser Vertheilung entsprechende Potential in jedem Punkte der Flächen einen beliebig gegebenen, nach der Stetigkeit sich ändernden Werth erhalte, ganz identisch mit der Aussage ist, dass in einer den ganzen Raum erfüllenden homogenen Masse, wenn nur ursprünglich in unendlicher Entfernung verschwindende Temperaturen stattfinden, sich immer unter dem Einflusse von constanten auf Flächen vertheilten Wärmequellen nach unendlicher Zeit überall eine feste Temperatur einstellen wird. Die Identität beider Sätze und die dadurch begründete neue Beziehung zwischen zwei schon so grosse Verwandtschaft darbietenden Zweigen der mathematischen Physik erhellt augenblicklich aus dem oben Gesagten, indem die bekannten Bedingungen, welche den permanenten Wärmezustand bestimmen, ganz mit denen zusammenfallen, wodurch das der verlangten Massenvertheilung entsprechende Potential charakterisirt wird.

\DWRule

\DWHyph{german}%
\DWItemTitle{04_ternary_report}{IV}{21}{Über die Reduction der positiven quadratischen Formen mit drei unbestimmten ganzen Zahlen.}{Von G.~Lejeune Dirichlet.\\ Bericht über die Verhandlungen der Königl.\ Preuss.\ Akademie der Wissenschaften.\ Jahrg.~1848, S.~285--288.}{Ueber die Reduction der positiven quadratischen Formen (1848)}

\DWPage{II}{23}Bekanntlich hat \scn{Lagrange} zuerst gezeigt, dass jede binäre quadratische Form reducirt werden d.~h.\ in eine andere verwandelt werden kann, deren Coefficienten gewisse Ungleichheitsbedingungen erfüllen, und hat zugleich nachgewiesen, dass in jeder Classe positiver Formen immer nur eine einzige solche Form existirt, so dass für diesen Fall die verschiedenen einer gegebenen Determinante entsprechenden reducirten Formen als die Repräsentanten der verschiedenen Classen dienen können. Nachdem später in den \emph{Disquisitiones arithmeticae} die ternären Formen aus einem allgemeinen Gesichtspunkt betrachtet worden waren, wurde es für die weitere Ausbildung dieser Theorie erforderlich, die von \scn{Lagrange} ausgeführte Untersuchung auf die positiven Formen dieser Art auszudehnen, d.~h.\ solche Ungleichheitsbedingungen zwischen den Coefficienten aufzufinden, dass dieselben in jeder Classe von einer und nur von einer Form erfüllt werden. Diese mit grossen Schwierigkeiten verbundene Erweiterung ist von \scn{Seeber} in einem speciell den positiven ternären Formen gewidmeten Werke geleistet worden, dessen Hauptinhalt sie ausmacht. Die grosse Complication der von \scn{Seeber} befolgten Methode liess einen einfacheren zu denselben Resultaten führenden Weg wünschenswerth erscheinen, der jedoch erst nach manchen fruchtlosen Versuchen hat aufgefunden werden können.

Zu leichterer Bezeichnung dieses neuen Verfahrens von überraschender Einfachheit wird es zweckmässig sein, die Sache in ein geometrisches Gewand \DWPage{II}{24}zu kleiden, indem wir dabei die interessante geometrische Construction benutzen, durch welche \scn{Gauss} in einem kleinen Aufsatz, worin er das \scn{Seeber}sche Werk bespricht\footnote{\scn{Crelle}'s Journal, Band 20, Seite 312.\textsuperscript{1)}\par\noindent\hspace*{1.2em}\textsuperscript{1)}\,Gauss' Werke, Bd.~II S.~188.\Sig{K.}}, die Haupteigenschaften der positiven binären und ternären Formen darstellt. Nach dieser geometrischen Darstellung entspricht jeder positiven ternären Form ein unendliches System parallelepipedisch geordneter Punkte, und die verschiedenen Unterformationen\Sic{4} der Form sind nichts Anderes als veränderte Anordnungen desselben Systems, nach einem andern Elementarparallelepipedon. In dieser Sprache ausgedrückt, bestehen die \scn{Seeber}schen Resultate wesentlich in Folgendem.

\begin{enumerate}
  \item Jedes System parallelepipedisch geordneter Punkte lässt sich immer so abtheilen, dass bei dem entsprechenden Elementarparallelepipedon weder die Seiten der Flächen grösser sind als die Diagonalen derselben, noch die Kanten des Parallelepipedons grösser als die Diagonalen des Parallelepipedons.
  \item Eine solche Anordnung kann bei einem gegebenen System im Allgemeinen nur auf eine Weise bewerkstelligt werden.
\end{enumerate}

Von der Richtigkeit des ersten dieser Sätze überzeugt man sich leicht durch folgende höchst einfache Betrachtung.

Es sei $(0)$ ein beliebiger Punkt des Systems. Die übrigen Punkte desselben liegen offenbar immer paarweise in gleicher Entfernung und entgegengesetzter Richtung von $(0)$. Es sei $(1)$ einer der Punkte des Paares, für welche\Sic{5} die Entfernung von $(0)$ kleiner ist als für jedes andere Paar. Findet dieselbe kleinste Entfernung für mehrere Paare statt, so wähle man $(1)$ nach Belieben in irgend einem derselben. Legt man jetzt durch die Gerade $(01)$ und irgend einen Punkt des Systems ausserhalb derselben eine unendliche Ebene, so werden alle in diese Ebene fallenden Punkte ein parallelogrammatisches System bilden. In einer der beiden nächsten Parallellinien dieses Systems nehme man den am nächsten bei $(0)$ liegenden Punkt, oder nach Belieben einen derselben, falls dieselbe kürzeste Entfernung für zwei Punkte dieser Linie stattfindet. Unter allen Ebenen, welche auf die angegebene Weise durch $(01)$ gelegt werden können, wird diese kürzeste Entfernung bei einer oder bei einigen kleiner sein als bei allen übrigen. Diese Ebene, oder eine derselben, wenn dieselbe kürzeste Entfernung mehreren gemeinsam sein sollte, \DWPage{II}{25}und den Punkt in ihr, den wir mit $(2)$ bezeichnen wollen, halte man fest. Man hat dann offenbar:
\[
  (02) \geqq (01),
\]
und eben so leicht sieht man, dass in dem durch die Seiten $(01)$ und $(02)$ bestimmten Parallelogramm die beiden Diagonalen nicht kleiner als diese Seiten sind. Nachdem auf diese Weise die Ebene $(012)$ fixirt worden, bemerke man, dass das gesammte Punktensystem in der Ebene $(012)$ und anderen mit dieser parallelen und untereinander aequidistanten Ebenen liegt. Nun nehme man in einer der beiden der Ebene $(012)$ benachbarten Ebenen den bei $(0)$ nächsten Punkt, oder einen der nächsten, wenn dieselbe kürzeste Entfernung bei mehreren stattfinden sollte. Nennt man diesen Punkt $(3)$, so hat man offenbar:
\[
  (03) \geqq (02),
\]
und das durch die Kanten $(01)$, $(02)$ und $(03)$ bestimmte Grundparallelepipedon wird die verlangten Eigenschaften haben.

Nach dem, was oben über das Parallelogramm mit den Seiten $(01)$ und $(02)$ bemerkt worden ist, haben wir noch zu zeigen, dass sowohl bei den Parallelogrammen $(013)$, $(023)$ als bei dem Parallelepipedon die Seiten und Kanten nicht grösser als die Diagonalen sind. Dies kommt wegen der zwei Ungleichheiten:
\[
  (03) \geqq (02) \geqq (01)
\]
offenbar darauf hinaus, nachzuweisen, dass $(03)$ weder grösser ist als eine der 4 Diagonalen der genannten Parallelogramme, noch grösser als eine der 4 Diagonalen des Parallelepipedons. Nun fallen aber offenbar diese 8 Diagonalen der Länge nach mit den 8 Geraden zusammen, welche von $(0)$ nach den 8 Parallelogramm-Ecken gezogen werden können, die in der mit $(012)$ parallelen, durch $(3)$ gehenden Ebene um $(3)$ herum liegen. Dass aber von diesen 8 Verbindungslinien keine kleiner als $(03)$ ist, folgt unmittelbar aus der Bedingung, nach welcher der Punkt $(3)$ gewählt worden.

Sind bei der eben angedeuteten Construction $(1)$, $(2)$ und $(3)$ völlig bestimmte Punkte (von der immer stattfindenden Möglichkeit abgesehen, dass man für jeden derselben auch den Punkt nehmen kann, welcher in Bezug auf $(0)$ in gleicher Entfernung und entgegengesetzter Richtung liegt), so werden die Kanten $(01)$, $(02)$ und $(03)$ des erhaltenen Grundparallelepipedons ungleich und die Diagonalen wirklich grösser als die Seiten und Kanten sein, von denen sie im Allgemeinen nicht übertroffen werden sollen. Für diesen Fall beweist man \DWPage{II}{26}dann leicht, dass dem System nur dieses einzige Elementarparallelepipedon mit den verlangten Eigenschaften entspricht.

Etwas anders gestaltet sich die Sache, wenn bei unserer Construction zwischen verschiedenen nicht entgegengesetzten Lagen für die Punkte $(1)$, $(2)$ und $(3)$ gewählt werden kann; in solchen singulären Fällen können für das System mehrere nicht congruente Grundparallelepipeda existiren, welche die verlangten Eigenschaften besitzen. Alle diese Parallelepipeda lassen sich jedoch ohne Schwierigkeit vollständig aufzählen, und man kann immer eines derselben durch gewisse Nebenbedingungen von den übrigen trennen, so dass durch das Hinzutreten dieser secundären Bedingungen der Satz, dass jede Classe nur eine reducirte Form enthält, seine Gültigkeit nicht verliert. Etwas Ähnliches findet bekanntlich auch schon in der Theorie der positiven binären Formen statt, wo man in zwei besondern Fällen für den mittleren Coefficienten ein bestimmtes Zeichen vorschreiben muss, wenn man in jeder Classe nur eine reducirte Form behalten will.

\DWRule

\DWHyph{german}%
\DWItemTitle{05_ternary_crelle}{V}{27}{Über die Reduction der positiven quadratischen Formen mit drei unbestimmten ganzen Zahlen.}{Von G.~Lejeune Dirichlet.\\ Crelle, Journal für die reine und angewandte Mathematik, Bd.~40 p.~209--227.}{Reduction der positiven ternären quadratischen Formen (Crelle)}

\begin{center}
\DWPage{II}{29}{\small [Vorgetragen in der Sitzung der physikalisch-mathematischen Classe der Akademie\\
am 31.~Juli 1848\footnotemark.]\par}
\end{center}
\footnotetext{Von dieser Abhandlung ist bereits ein Auszug im Monatsbericht der Akademie gegeben worden, worin das Princip dieser neuen Behandlung der Reduction der positiven ternären Formen, die Betrachtung successiver Minima, angedeutet und der Beweis des ersten der beiden \scn{Seeber}'schen Resultate nach diesem Princip vollständig durchgeführt ist.\footnotemark}%
\footnotetext{S.~21 des II.~Bandes dieser Ausgabe von G.~Lejeune Dirichlet's Werken.\Sig{K.}}
\DWRule[0.18\linewidth]

Bekanntlich hat \scn{Lagrange} zuerst gezeigt, dass jede binäre quadratische Form reducirt, d.~h.\ in eine andere äquivalente verwandelt werden kann, deren Coefficienten gewisse Ungleichheitsbedingungen erfüllen, und zugleich nachgewiesen, dass in jeder Classe positiver Formen immer nur eine einzige solche Form existirt, so dass für diesen Fall die verschiedenen, einer gegebenen Determinante entsprechenden reducirten Formen als die Repräsentanten der verschiedenen Classen dienen können. Nachdem später in den \quotedblbase{}\emph{Disquisitiones arithmeticae}\textquotedblleft{} die ternären Formen aus einem allgemeinen Gesichtspunkt betrachtet worden waren, wurde es für die weitere Ausbildung dieser Theorie erforderlich, die von \scn{Lagrange} für die positiven binären Formen ausgeführte Untersuchung auf die ternären derselben Art auszudehnen, d.~h.\ solche Ungleichheitsbedingungen zwischen den Coefficienten aufzufinden, dass dieselben in jeder Classe von einer und nur von einer Form erfüllt werden.

Diese mit grossen Schwierigkeiten verbundene Erweiterung ist von \scn{Seeber} in einem speciell den positiven ternären Formen gewidmeten Werke geleistet worden, dessen Hauptinhalt sie ausmacht und welches \scn{Gauss} in einer höchst \DWPage{II}{30}interessanten Anzeige\footnote{\scn{Crelle}'s Journal, Band 20, pag.~312.\footnotemark}\footnotetext{Gauss' Werke, Bd.~II, S.~191.\Sig{K.}} wie folgt charakterisirt:

\begin{quote}
\quotedblbase{}Dem Geiste der Gründlichkeit, womit diese Gegenstände\footnote{Die Auflösung der Aufgabe nämlich, in jeder Classe eine reducirte Form zu finden, und der Beweis, dass es in jeder nur eine giebt.} durchgeführt sind, müssen wir volle Gerechtigkeit widerfahren lassen, und wenn wir es dabei bedauern müssen, dass damit eine grosse und vielleicht manchen abschreckende Weitläuftigkeit verbunden gewesen ist, da die Auflösung des Problems 41 Seiten und der Beweis des Theorems 91 Seiten einnimmt, so wollen wir dies doch keineswegs als einen Tadel angesehen wissen. Wenn ein schwieriges Problem oder Theorem aufzulösen oder zu beweisen vorliegt, so ist allezeit der erste und mit gebührendem Danke zu erkennende Schritt, dass überhaupt eine Auflösung oder ein Beweis gefunden werde, und die Frage, ob dies nicht auf eine leichtere und einfachere Art hätte geschehen können, bleibt so lange eine müssige, als die Möglichkeit nicht zugleich durch die That entschieden wird. Wir halten es daher für unzeitig, hier bei dieser Frage zu verweilen.\textquotedblleft{}
\end{quote}

Die grosse Complication der \scn{Seeber}schen Methode hat mich schon vor längerer Zeit zu dem Versuche gereizt, die Theorie der reducirten ternären Formen auf eine einfachere Weise zu begründen. Indem ich jetzt der Classe das Resultat meiner dahin gerichteten Bemühungen mitzutheilen mir erlaube, glaube ich im Interesse der Kürze und, wenn ich so sagen darf, der Durchsichtigkeit der Darstellung, die geometrische Form beibehalten zu müssen, worin ich die Untersuchung geführt habe, der ich die merkwürdigen Beziehungen zu Grunde gelegt habe, welche zwischen den quadratischen Formen mit zwei oder drei Elementen und gewissen räumlichen Gebilden stattfinden. Ich beginne mit der Ausführung der schon von \scn{Gauss} in der erwähnten Anzeige über diese Beziehungen gegebenen Andeutungen.

\par\Needspace{7\baselineskip}%
\DWSection{\S.~1.}

Die ternäre Form:
\begin{equation*}
\tag{1}
ax^2 + by^2 + cz^2 + 2a'yz + 2b'xz + 2c'xy = \varphi,
\end{equation*}
in welcher wir $x, y, z$ als erstes, zweites, drittes Element betrachten, heisst \DWPage{II}{31}positiv, wenn $\varphi$ für reelle Werthe dieser Elemente nie negativ wird; in einer solchen Form sind die Coefficienten:
\[
a, \quad b, \quad c
\]
immer positiv, während die Coefficientenverbindungen:
\begin{equation*}
\tag{2}
a'^2 - bc, \quad b'^2 - ac, \quad c'^2 - ab, \quad aa'^2 + bb'^2 + cc'^2 - abc - 2a'b'c' = -D,
\end{equation*}
deren letzte $-D$ die Determinante der Form heisst, negativ sind\footnote{Disquisitiones arithmeticae, art.~271.}. Vermöge dieser Bedingungen giebt es immer drei durch die Gleichungen:
\[
\cos\lambda = \frac{a'}{\sqrt{bc}}, \qquad \cos\mu = \frac{b'}{\sqrt{ac}}, \qquad \cos\nu = \frac{c'}{\sqrt{ab}}
\]
völlig bestimmte spitze oder stumpfe Winkel $\lambda, \mu, \nu$, aus denen eine dreikantige Ecke gebildet werden kann, da die hierzu erforderliche Bedingung:
\[
\cos^2\lambda + \cos^2\mu + \cos^2\nu - 2\cos\lambda\cos\mu\cos\nu < 1
\]
mit $D > 0$ zusammenfällt. Da jedoch mit denselben Winkeln $\lambda, \mu, \nu$ zwei zu einander symmetrische Ecken gebildet werden können, so wollen wir übereinkommen, immer diejenige von diesen beiden Ecken zu wählen, bei welcher die Kanten, wie sie diesen Winkeln der Reihe nach gegenüber liegen, in Bezug auf eine vom Scheitel $0$ nach dem Innern der Ecke gerichtete und als nach oben gehend gedachte Gerade einander von der Rechten zur Linken folgen. Betrachten wir nun die drei Kanten als die positiven Axen eines Coordinatensystems, so können wir den ganzen unendlichen Raum auf unsere Form beziehen, indem wir die Producte $x\sqrt{a}$, $y\sqrt{b}$, $z\sqrt{c}$ als die Coordinaten eines beliebigen Punktes desselben ansehen, und $\varphi$ drückt dann das Quadrat der Entfernung dieses Punktes vom Scheitel aus, oder noch allgemeiner das Quadrat der Entfernung zweier Punkte, deren gleichnamige Coordinaten jene Producte zu Differenzen haben.

Bildet man jetzt mit drei neuen unbestimmten Elementen $x', y', z'$ die linearen Ausdrücke:
\begin{equation*}
\tag{3}
x = \alpha x' + \beta y' + \gamma z', \quad y = \alpha' x' + \beta' y' + \gamma' z', \quad z = \alpha'' x' + \beta'' y' + \gamma'' z',
\end{equation*}
wobei nur die eine Beschränkung stattfinden soll, dass die aus den 9 Coefficienten $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \alpha',\allowbreak \beta',\allowbreak \gamma',\allowbreak \alpha'',\allowbreak \beta'',\allowbreak \gamma''$ gebildete Determinante:
\begin{equation*}
\tag{4}
\alpha\beta'\gamma'' + \beta\gamma'\alpha'' + \gamma\alpha'\beta'' - \gamma\beta'\alpha'' - \alpha\gamma'\beta'' - \beta\alpha'\gamma'' = E
\end{equation*}
nicht Null ist, so geht $\varphi$ in eine neue Form $\varphi'$ über, in Bezug auf welche alles \DWPage{II}{32}Entsprechende mit den accentuirten Buchstaben bezeichnet werden soll\footnote{Die \emph{hierdurch} bestimmte Bedeutung ist es, in welcher die accentuirten Buchstaben $a', b', c'$ nachher gebraucht werden; sie ist also in diesem zweiten Absatz des \S.~1 eine wesentlich andere als im ersten.\Sig{K.}}. Lässt man der neuen Form wieder einen unendlichen Raum entsprechen, so sind dadurch zwei unendliche Räume Punkt für Punkt auf einander bezogen, indem je zwei Punkte einander entsprechen, wenn in den Ausdrücken ihrer Coordinaten:
\[
x\sqrt{a},\quad y\sqrt{b},\quad z\sqrt{c}; \qquad x'\sqrt{a'},\quad y'\sqrt{b'},\quad z'\sqrt{c'}
\]
die Elemente $x, y, z$ und $x', y', z'$ durch die Gleichungen (3) mit einander verbunden sind. Sind die eben geschriebenen Ausdrücke die Coordinatendifferenzen für zwei Paare correspondirender Punkte, so finden offenbar noch dieselben Beziehungen zwischen $x, y, \ldots$ statt, woraus nach Obigem und wegen $\varphi = \varphi'$ sogleich folgt, dass die Entfernung je zweier Punkte des einen Raumes der Entfernung der entsprechenden des andern gleich ist. Die beiden punktweise auf einander bezogenen Räume sind also entweder congruent oder symmetrisch, d.~h.\ sie lassen sich, indem die Anfangspunkte $0$ und $0'$ auf einander gelegt werden, in eine solche Lage bringen, dass entweder jeder Punkt auf seinen entsprechenden oder auf den Gegenpunkt des letzteren fällt, wenn wir zur Abkürzung zwei Punkte desselben Raumes, die vom Anfangspunkte aus in gleicher Entfernung und entgegengesetzter Richtung liegen, Gegenpunkte nennen. Um zu entscheiden, welcher von diesen beiden Fällen stattfindet, hat man in dem einen Raume vom Scheitel aus nach drei beliebigen Punkten Linien zu ziehen und dann zu untersuchen, ob die im andern von seinem Scheitel aus nach den entsprechenden Punkten gezogenen Geraden eine übereinstimmende oder die entgegengesetzte Aufeinanderfolge darbieten. Nimmt man z.~B.\ im zweiten Raume die nach den Punkten mit den Coordinaten:
\[
\sqrt{a'},\quad 0,\quad 0; \qquad 0,\quad \sqrt{b'},\quad 0; \qquad 0,\quad 0,\quad \sqrt{c'}
\]
gezogenen, auf die positiven Axen des zweiten Raumes fallenden Linien, so folgen diese nach der oben getroffenen Uebereinkunft einander von der Rechten zur Linken. Für die entsprechenden Punkte im ersten Raume hat man die Coordinaten:
\[
\alpha\sqrt{a'},\ \alpha'\sqrt{a'},\ \alpha''\sqrt{a'}; \quad \beta\sqrt{b'},\ \beta'\sqrt{b'},\ \beta''\sqrt{b'}; \quad \gamma\sqrt{c'},\ \gamma'\sqrt{c'},\ \gamma''\sqrt{c'}\Sic{6}.
\]
Um auszumitteln, ob die nach diesen Punkten gerichteten Linien einander von der Rechten zur Linken, d.~h.\ wie die Axen des ersten Raumes, oder in umgekehrter Ordnung folgen, kann man sich des bekannten oder wenigstens aus \DWPage{II}{33}bekannten Eigenschaften leicht ableitbaren Satzes\footnote{Disquisitiones generales circa superficies curvas auctore C.~F.~\scn{Gauss}. \S.~2. VII.\footnotemark}\footnotetext{Gauss' Werke, Bd.~IV, S.~221.\Sig{K.}} bedienen, nach welchem die nach den drei Punkten $(\xi, \eta, \zeta)$, $(\xi', \eta', \zeta')$, $(\xi'', \eta'', \zeta'')$ gezogenen Geraden dieselbe Aufeinanderfolge wie die Axen der $\xi, \eta, \zeta$ oder die entgegengesetzte darbieten, je nachdem die aus den 9 Coordinaten gebildete Determinante, wenn man darin dem Gliede $\xi\eta'\zeta''$ das positive Zeichen giebt, positiv oder negativ ist. Für unseren Fall wird diese Determinante $E\sqrt{a'b'c'}$\Sic{7}; es findet also Congruenz oder Symmetrie statt, je nachdem $E$ positiv oder negativ ist.

Bisher hatten die Elemente $x, y, z$ beliebige Werthe. Lässt man sie jetzt nur noch ganze Zahlen bedeuten, so haben wir statt des ganzen Raumes ein unendliches System parallelepipedisch geordneter Punkte, d.~h.\ ein Punktensystem, welches durch die Durchschnitte dreier Reihen paralleler äquidistanter Ebenen gebildet wird. Nehmen wir nun noch an, dass auch die Substitutionscoefficienten $\alpha, \beta, \gamma, \ldots$ ganze Zahlen sind und $E$ den Werth $\pm 1$ hat, so wird jeder ganzzahligen Verbindung $x, y, z$ eine ganzzahlige Verbindung $x', y', z'$ und umgekehrt entsprechen. Die so auf einander bezogenen parallelepipedischen Systeme können nach Obigem in solche Lage gebracht werden, dass das eine entweder mit dem anderen oder mit den Gegenpunkten des letzteren zusammenfällt. Doch sind, da die Gegenpunkte der Punkte eines solchen Systems wieder dasselbe System bilden, die beiden Fälle nicht von einander verschieden, und dies erhellt auch aus dem Umstande, dass $\varphi'$ ungeändert bleibt, wenn man $\alpha, \beta, \gamma, \ldots$ mit entgegengesetzten Zeichen nimmt, wodurch $E$ in $-E$ übergeht. Die beiden Systeme sind also immer congruent, und man sieht, dass Systeme, welche zwei äquivalenten ternären Formen $\varphi$ und $\varphi'$ entsprechen, dasselbe räumliche Gebilde in zwei verschiedenen Anordnungen sind. Umgekehrt entsprechen irgend zwei verschiedenen parallelepipedischen Anordnungen desselben Systems äquivalente Formen. Nimmt man nämlich irgend einen Punkt des Systems zum gemeinschaftlichen Anfangspunkt, so hat man zwischen den auf die beiden Axensysteme bezüglichen Coordinaten und also auch zwischen den ihnen proportionalen Elementen $x, y, z, x', y', z'$ lineare Gleichungen ohne constantes Glied, d.~h.\ Gleichungen von der Form (3), und da nach unserer Voraussetzung, wenn $x, y, z$ ganze Zahlen sind, auch $x', y', z'$ dieselbe Eigenschaft haben müssen und umgekehrt, so folgt, dass $\alpha, \beta, \gamma, \ldots$ ebenfalls ganze \DWPage{II}{34}Zahlen sind und dass $E = \pm 1$ ist. Andererseits hat man für zusammengehörige ganze Werthe der Elemente die Gleichung $\varphi = \varphi'$, welche daher auch \emph{identisch} stattfindet, w.~z.~b.~w.

Aehnliche Beziehungen finden zwischen einer positiven binären Form:
\[
lx^2 + 2mxy + ny^2
\]
und einem System parallelogrammatisch geordneter Punkte statt. Nimmt man hier zwei unter dem durch die Gleichung $m = \sqrt{ln}\cos\theta$ bestimmten Winkel $\theta$ gegen einander geneigte Axen, indem man bei der Unterscheidung dieser Axen immer gleichförmig verfährt und z.~B.\ die zweite links von der ersten wählt, nachdem eine bestimmte Seite der Ebene als die obere bezeichnet worden, und betrachtet $x\sqrt{l}$, $y\sqrt{n}$ als Coordinaten, so erhält man ein durch die quadratische Form völlig bestimmtes System von Punkten, welche als die Durchschnitte von zwei Reihen äquidistanter Parallellinien betrachtet werden können. Findet dann zwischen zwei Formen die sogenannte eigentliche Aequivalenz statt, so dass $\alpha\delta - \beta\gamma$ in den Substitutionsgleichungen $x = \alpha x' + \beta y'$, $y = \gamma x' + \delta y'$ der positiven Einheit gleich ist, so lassen sich die entsprechenden Systeme durch Bewegung in der Ebene zum Coïncidiren bringen, während im anderen Falle, wo $\alpha\delta - \beta\gamma = -1$ ist, allgemein zu reden, eines der Systeme zu diesem Zwecke umgelegt werden muss.

\par\Needspace{7\baselineskip}%
\DWSection{\S.~2.}

Nachdem wir im Vorhergehenden den Zusammenhang zwischen den quadratischen Formen und gewissen geometrischen Gebilden festgestellt haben, sind einige weitere Eigenschaften dieser Gebilde zu entwickeln, wobei wir zur Abkürzung ein System parallelogrammatisch oder parallelepipedisch geordneter Punkte ein \emph{System zweiter} oder \emph{dritter Ordnung}, und eine unendliche Reihe äquidistanter Punkte in gerader Linie ein \emph{System erster Ordnung} nennen werden.

Der gemeinsame Charakter aller drei Gattungen von Systemen besteht offenbar darin, dass, wenn ein solches System durch eine Bewegung ohne Drehung, die wir eine Verschiebung nennen wollen, so in eine andere Lage gebracht wird, dass ein Punkt desselben in die anfänglich von einem anderen eingenommene Stelle übergeht, dasselbe für alle Punkte stattfindet, so dass das System in seiner neuen Lage mit dem System in der ursprünglichen Lage vollständig coïncidirt. Es lässt sich leicht nachweisen, dass die eben besprochene Verschiebbarkeit alle drei Gattungen von Systemen vollständig charakterisirt, \DWPage{II}{35}und dass ein mit diesem Charakter begabtes System, wenn es in einer Geraden liegt und zwei Punkte enthält, wenn es in einer Ebene liegt und drei nicht in einer Geraden liegende Punkte enthält, so wie endlich ein System, welches wenigstens vier nicht in einer Ebene befindliche Punkte enthält, respective ein System erster, zweiter oder dritter Ordnung sein wird.

Hat man z.~B.\ ein System von Punkten, die sämmtlich in derselben Geraden liegen, und sind $a$ und $a'$ zwei benachbarte Punkte desselben, so wird durch eine Verschiebung, durch welche $a$ nach $a'$ gelangt, $a'$ nach einem Punkte $a''$ gelangen, welcher von $a'$ ebenso weit wie $a'$ von $a$ entfernt ist; der Punkt $a''$ gehört daher ebenfalls zum System, und dasselbe hat keinen Punkt zwischen $a'$ und $a''$, da ein solcher vor der Bewegung zwischen $a$ und $a'$ gewesen wäre. Da sich diese Betrachtung nach beiden Seiten ins Unbestimmte fortsetzen lässt, so ist die Behauptung bewiesen.

Es seien jetzt in einem ebenen Systeme mit dem Charakter der Verschiebbarkeit zwei benachbarte Punkte $a$ und $a'$, so dass in der Linie $aa'$ zwischen $a$ und $a'$ kein Punkt des Systems sich befindet. Da durch die Verschiebung von $a$ nach $a'$ die unendliche Gerade $aa'$ sich in sich selbst fortbewegt, so folgt, dass sämmtliche Punkte des Systems in dieser Geraden ein System erster Ordnung $\ldots {''}a {'}a a a' a'' \ldots$ bilden. Da nun das System nach der Voraussetzung noch wenigstens einen Punkt ausserhalb dieser Geraden hat, so sei $b$ einer der dieser Geraden nächsten Punkte. Tritt jetzt eine Verschiebung ein, durch welche $a$ nach $b$ gelangt, so geht das System erster Ordnung in die neue Lage $\ldots {''}b {'}b b b' b'' \ldots$ über und gehört in dieser dem ursprünglichen Systeme an; zugleich ist klar, dass weder zwischen den Punkten $\ldots {''}b, {'}b, b, b', b'', \ldots$ noch zwischen den Geraden $\ldots {'}b b b' \ldots$, $\ldots {'}a a a' \ldots$ sich ein Punkt des Systems befinden kann. Schliesst man so fort, so sieht man, dass das gesammte System parallelogrammatisch angeordnet werden kann, und dass man $aa'b'b$ zu einem Grundparallelogramm desselben wählen kann. Wir fügen noch hinzu, dass durch die angegebene Construction offenbar alle parallelogrammatischen Anordnungen, deren das System fähig ist, erhalten werden können. Es folgt dies daraus, dass die Wahl von $a'$ bis auf die offenbar nothwendige Beschränkung, dass zwischen $a$ und $a'$ kein Punkt liege, ganz beliebig ist, und dass dann $b$ in der nächsten Parallellinie beliebig angenommen werden kann.

Hat man endlich ein System mit dem Charakter der Verschiebbarkeit, welches wenigstens vier nicht in derselben Ebene liegende Punkte enthält, so \DWPage{II}{36}lege man durch irgend drei nicht in einer Geraden liegende Punkte desselben eine Ebene. Da durch jede parallel mit dieser Ebene bewirkte Verschiebung diese sich in sich selbst bewegt, so bilden nach dem Vorigen die in dieser befindlichen Punkte ein System der zweiten Ordnung. Nachdem man dieses auf irgend eine Art parallelogrammatisch abgetheilt hat, nehme man einen der übrigen Punkte des räumlichen Systems, welche der Ebene am nächsten liegen, und ertheile dem System eine Verschiebung, durch welche ein beliebiger Punkt in der Ebene nach dem schon ausserhalb derselben gewählten Punkte gelangt. Durch wiederholte Anwendung derselben und der dieser entgegengesetzten Bewegung erhält man offenbar eine parallelepipedische Anordnung des gegebenen Systems, und zugleich ist klar, dass die angegebene Construction die gehörige Allgemeinheit hat, da die Wahl der ersten Ebene, die Anordnung des Systems zweiter Ordnung in dieser und endlich die Wahl des Punktes in der nächsten Ebene nach Belieben geschehen kann.

Zum Schlusse dieses Paragraphen wollen wir noch zeigen, dass, wie man dasselbe System zweiter oder dritter Ordnung auch abtheile, das der jedesmaligen Abtheilung zu Grunde liegende Parallelogramm oder Parallelepipedon immer denselben Inhalt behält, was die geometrische Bedeutung des Satzes ist, dass äquivalente Formen gleiche Determinanten haben. Denkt man sich nämlich in der Ebene eines Systems zweiter Ordnung eine in sich zurückkehrende Linie, z.~B.\ eine Kreislinie, bezeichnet mit $z$ den von ihr eingeschlossenen Flächenraum und mit $s$ die Anzahl der Punkte im Innern der Linie, wobei es gleichgültig ist, ob man die Punkte auf dem Umfang mitzählen will oder nicht, so hat offenbar der Quotient $\frac{z}{s}$ bei wachsendem Radius den Inhalt eines Grundparallelogramms zur Grenze, woraus, da $s$ und $z$ von der Art der Anordnung des Systems unabhängig sind, der Satz für Systeme zweiter Ordnung erhellt. Ganz auf dieselbe Weise folgt die Richtigkeit der Behauptung für räumliche Systeme.

\par\Needspace{7\baselineskip}%
\DWSection{\S.~3.}

Wir wollen jetzt zeigen, dass ein System zweiter Ordnung sich immer nach einem Grundparallelogramm abtheilen lässt, dessen Seiten nicht grösser sind als seine Diagonalen.

I. Es sei $o$ ein beliebiger Punkt des Systems. Die übrigen Punkte desselben liegen immer paarweise in gleicher Entfernung und entgegengesetzter \DWPage{II}{37}Richtung von $o$. Es sei nun $p$ einer der Punkte des Paares, für welches die Entfernung von $o$ kleiner als für jedes andere Paar ist. Findet dieselbe kürzeste Entfernung für mehr als ein Paar statt, so wähle man $p$ nach Belieben in einem derselben. Das gegebene System besteht aus einer unendlichen Anzahl unter einander congruenter und äquidistanter Systeme erster Ordnung, deren eines dasjenige ist, wozu $o$ und $p$ gehören. In einem der beiden diesem letzteren benachbarten nehme man den Punkt $q$, welcher $o$ am nächsten ist, oder, falls dieselbe kürzeste Entfernung für zwei Punkte stattfinden sollte, einen derselben nach Belieben. Das so erhaltene Parallelogramm $poqr$ hat die verlangten Eigenschaften, da nach der Construction $op \leqq oq$, $oq \leqq or$, $oq \leqq os = pq$. Ein Grundparallelogramm, welches diese Bedingungen erfüllt, soll fortan ein \emph{reducirtes} heissen.

\begin{center}
\setlength{\unitlength}{1mm}
\begin{picture}(92,56)
  \linethickness{0.45pt}
  \qbezier(3.0,49.4)(46.0,49.4)(89.0,49.4)
  \qbezier(3.0,4.6)(46.0,4.6)(89.0,4.6)
  \qbezier(26.0,27.0)(46.0,27.0)(66.0,27.0)
  \qbezier(33.2,49.4)(26.0,27.0)(18.8,4.6)
  \qbezier(53.2,49.4)(46.0,27.0)(38.8,4.6)
  \qbezier(73.2,49.4)(66.0,27.0)(58.8,4.6)
  \qbezier(33.2,49.4)(46.0,27.0)(58.8,4.6)
  \qbezier(53.2,49.4)(59.6,38.2)(66.0,27.0)
  \qbezier(26.0,27.0)(32.4,15.8)(38.8,4.6)
  \linethickness{0.55pt}
  \qbezier(56.00,36.14)(49.60,38.20)(43.20,40.26)
  \qbezier(43.20,40.26)(39.60,38.20)(36.00,36.14)
  \qbezier(36.00,36.14)(36.00,27.00)(36.00,17.86)
  \qbezier(36.00,17.86)(42.40,15.80)(48.80,13.74)
  \qbezier(48.80,13.74)(52.40,15.80)(56.00,17.86)
  \qbezier(56.00,17.86)(56.00,27.00)(56.00,36.14)
  \put(12.2,51.0){\makebox(0,0)[b]{$t$}}
  \put(33.2,51.0){\makebox(0,0)[b]{$s$}}
  \put(53.2,51.0){\makebox(0,0)[b]{$q$}}
  \put(73.2,51.0){\makebox(0,0)[b]{$r$}}
  \put(24.5,26.6){\makebox(0,0)[r]{$p'$}}
  \put(47.4,28.1){\makebox(0,0)[bl]{$o$}}
  \put(67.6,26.6){\makebox(0,0)[l]{$p$}}
  \put(18.0,2.8){\makebox(0,0)[t]{$r'$}}
  \put(38.0,2.8){\makebox(0,0)[t]{$q'$}}
  \put(58.8,2.8){\makebox(0,0)[t]{$s'$}}
  \put(57.2,36.1){\makebox(0,0)[l]{$\alpha$}}
  \put(43.0,41.6){\makebox(0,0)[b]{$\beta$}}
  \put(34.6,36.0){\makebox(0,0)[r]{$\gamma$}}
  \put(35.3,18.4){\makebox(0,0)[r]{$\alpha'$}}
  \put(49.0,12.2){\makebox(0,0)[t]{$\beta'$}}
  \put(57.2,17.4){\makebox(0,0)[l]{$\gamma'$}}
\end{picture}
\end{center}

II. Wir haben jetzt die Beziehungen zwischen einem solchen Parallelogramm und dem ebenen System, dem es angehört, festzustellen. Ist $poqr$ ein reducirtes Parallelogramm, so können wir, ohne der Allgemeinheit zu schaden, den Winkel $poq$ als nicht stumpf voraussetzen, da im entgegengesetzten Falle der Winkel bei $o$ für das anliegende zu derselben Anordnung gehörige Parallelogramm ein spitzer ist, und ebenso können wir $op \leqq oq$ annehmen. Alsdann ist offenbar $or > oq$, und wir haben nur noch die Bedingung $pq \geqq oq$ zu berücksichtigen. Dies vorausgesetzt und wenn wir zur Abkürzung $op = \sqrt{l}$, $oq = \sqrt{n}$ setzen, so dass also $l \leqq n$, lässt sich die Beziehung unseres Parallelogramms zum gesammten Punktensystem dahin aussprechen, dass das Minimum der Entfernung irgend eines Punktes des Systems von $o$ gleich $\sqrt{l}$ ist, und dass, nachdem man einen Punkt in dieser Entfernung gewählt, in allen noch übrigen Richtungen, d.~h.\ ausserhalb der von $o$ nach dem ersteren gezogenen Geraden, das zweite Minimum gleich $\sqrt{n}$ ist. Das eben Gesagte gilt ganz allgemein; was wir jetzt hinzufügen, dass nämlich das erste Minimum nur für den Punkt $p$ (wenn wir von zwei Gegenpunkten immer nur einen erwähnen), das zweite nur für $q$ stattfindet, gilt mit folgenden Ausnahmen:
\begin{enumerate}
\item[1\textsuperscript{o}.] Ist $op < oq$, $oq = pq = os$, so findet das erste Minimum nur für $p$, das zweite für $q$ und $s$ statt.
\item[2\textsuperscript{o}.] \DWPage{II}{38}Ist $op = oq$, $oq < pq = os$, so sind die Minima gleich, und man kann $p$ und $q$ mit einander vertauschen.
\item[3\textsuperscript{o}.] Ist endlich $op = oq = pq = os$, so kann man einen der Punkte $p, q, s$ als ersten Punkt und dann einen der übrigen als zweiten wählen.
\end{enumerate}
\noindent Um das eben Behauptete zu beweisen, haben wir offenbar, da Gegenpunkte immer gleich weit von $o$ entfernt sind, nur zu zeigen, dass $q$ näher bei $o$ liegt, \emph{erstens} als alle übrigen Punkte in der Geraden $sqr$, mit Ausnahme des Punktes $s$, dessen Entfernung von $o$, nach der Voraussetzung gleich $os = pq \geqq oq$ ist, und \emph{zweitens} als alle Punkte der folgenden Parallellinien.

Da $pq \geqq op$, $pq \geqq oq$ und Winkel $poq$ nicht stumpf ist, so hat das Dreieck $opq$ und also auch das mit ihm congruente $oqs$ keinen stumpfen Winkel; es fällt daher das von $o$ auf $qs$ herabgelassene Perpendikel zwischen $s$ und $q$ (incl.), womit der erste Punkt erledigt ist.

Setzt man:
\[
\cos poq = \frac{m}{\sqrt{ln}},
\]
wo also $m$ nicht negativ ist, so hat man:
\[
\overline{pq}^2 = l - 2m + n \geqq \overline{oq}^2 = n,
\]
und folglich:
\[
2m \leqq l, \qquad 2m \leqq n, \qquad 4m^2 \leqq ln.
\]
Setzt man noch das Quadrat der Höhe unseres Parallelogramms ($op = \sqrt{l}$ als Grundlinie betrachtet) gleich $k$, so erhält man für das Quadrat $\varDelta$ seines Inhalts:
\[
\varDelta = lk = ln - m^2 \geqq \frac{3}{4}ln,
\]
und folglich:
\[
\sqrt{k} \geqq \frac{1}{2}\sqrt{3n}.
\]
Hiernach ist schon die zweite Parallellinie wenigstens um $\sqrt{3n} = oq\sqrt{3}$ entfernt, und es ist also auch der zweite Punkt bewiesen.

III. Da die successiven Minima $\sqrt{l}$, $\sqrt{n}$ durch das System an sich und unabhängig von jeder bestimmten Anordnung desselben bestimmt sind und andererseits, wie wir so eben gesehen haben, der Grösse nach mit den Seiten des reducirten Parallelogramms übereinstimmen, so sieht man, dass, wenn das System verschiedene Anordnungen dieser Art gestattet, die Seiten der reducirten Parallelogramme immer die Werthe $\sqrt{l}$ und $\sqrt{n}$ behalten werden. Man wird daher nothwendig alle möglichen Grundparallelogramme erhalten, wenn man \DWPage{II}{39}von $o$ aus nach allen nächsten Punkten (immer mit Ausschluss der Gegenpunkte) Linien zieht und dann in einer der jedesmaligen nächsten Parallellinien den nächsten oder die beiden nächsten Punkte nimmt; und da nach dem so eben (II.) Bewiesenen dieser nächste oder diese nächsten Punkte näher bei $o$ liegen als alle Punkte der folgenden Parallellinien, so kann man von der Bedingung absehen, dass die zweiten Punkte in der ersten Parallellinie zu nehmen sind. Es werden sich daher alle möglichen Anordnungen des Systems ergeben, wenn man $o$ nach einander mit allen Punktenpaaren verbindet, für welche die successiven Minima stattfinden, woraus mit Berücksichtigung von (II.) sogleich folgt, dass es im Allgemeinen und in dem zweiten der dort erwähnten singulären Fälle nur eine solche Anordnung, im ersten und dritten Ausnahmefalle dagegen resp.\ zwei und drei Anordnungen des Systems giebt.

In unseren jetzigen Zeichen entsprechen die eben erwähnten singulären Fälle den Voraussetzungen $2m = l < n$, $2m < l = n$, $2m = l = n$.

\par\Needspace{7\baselineskip}%
\DWSection{\S.~4.}

Wir haben bisher nur Eigenschaften der geometrischen Gebilde behandelt, welche als die constructive Repräsentation bekannter Sätze aus der Theorie der Formen anzusehen und schon in dem in der Einleitung angeführten Aufsatz angedeutet sind. Es ist jetzt noch eine Aufgabe anderer Art zu lösen, die Aufgabe nämlich, wenn ein System zweiter Ordnung gegeben und ein bestimmter Punkt $o$ desselben bezeichnet ist, den Theil der Ebene zu bestimmen, innerhalb dessen jeder Punkt näher bei $o$ als bei irgend einem anderen Punkte des Systems liegt. Da die Bedingung, dass ein Punkt nicht weiter von $o$ als von einem anderen $v$ liege, darin besteht, dass der Punkt mit $o$ auf derselben Seite des in der Mitte von $ov$ errichteten Perpendikels sich befinde, so werden wir also $o$ mit allen übrigen Punkten des Systems zu combiniren und das von allen entsprechenden Perpendikeln gebildete convexe Vieleck zu construiren haben. Aber von diesen Perpendikeln in unendlicher Anzahl kommt nur eine beschränkte Anzahl in Betracht, indem die übrigen das durch diese bestimmte Vieleck nicht treffen. Wir behalten alle obigen Annahmen bei, so dass also in dem reducirten Parallelogramm $(poqr)$ $op \leqq oq$, der Winkel $poq$ nicht stumpf ist und $opq$, $oqp$ spitz sind. Dies vorausgesetzt, ist leicht zu beweisen, dass man nur die sechs Eckpunkte $p, q, s, p', q', s'$ der vier in $o$ zusammenstossenden Parallelogramme zu \DWPage{II}{40}berücksichtigen hat, und dass selbst die $s$ und $s'$ entsprechenden Perpendikel die zu bildende Figur in dem besonderen Falle, wenn $poq$ ein Rechter ist, nur streifen, wo dann aber dasselbe von den $r$ und $r'$ entsprechenden Perpendikeln geschieht. Zieht man die Geraden $pq, os, p'q', os'$, so erhält man die congruenten Dreiecke:
\[
poq, \quad qos, \quad sop', \quad p'oq', \quad q'os', \quad s'op.
\]
Berücksichtigt man nur die Punkte $p, q, s, p', q', s'$, so hat man in den Mitten der von $o$ nach diesen gehenden Geraden Perpendikel zu errichten, d.~h.\ dieselbe Construction zu machen, als wenn man für die genannten Dreiecke die Mittelpunkte der umgeschriebenen Kreise finden wollte. Da in den Dreiecken kein stumpfer Winkel vorkommt, so werden sich je zwei aufeinanderfolgende Perpendikel nicht ausserhalb des entsprechenden Dreiecks schneiden. Man erhält so das Sechseck $\alpha\beta\gamma\alpha'\beta'\gamma'$ mit dem Mittelpunkt $o$ und gleichen gegenüberliegenden Winkeln und Seiten als den Raum, innerhalb dessen jeder Punkt weniger weit von $o$ entfernt ist, als von einem der Punkte $p, q, s, p', q', s'$, und man überzeugt sich leicht, dass, mit Ausnahme von $r$ und $r'$, die den übrigen Punkten entsprechenden Perpendikel unser Sechseck nicht treffen. Dies braucht, wegen der Symmetrie, nur für die Punkte in und über der Geraden $pop'$ nachgewiesen zu werden. Für die ersteren ist es klar; für die letzteren wird es daraus erhellen, dass ihre Entfernung von $o$ grösser ist als der Durchmesser des um das Sechseck beschriebenen Kreises. Nennt man das Quadrat seines Radius $\varrho$, so ist:
\[
4\varrho\varDelta = ln(l - 2m + n),
\]
woraus wegen $2m \leqq l$, $2m \leqq n$, $\varDelta \geqq \frac{3}{4}ln$, folgt:
\[
4\varrho \leqq \frac{4}{3}(l - 2m + n) \leqq \frac{8}{3}n.
\]
Da nun für die Punkte der zweiten und der folgenden Parallellinien, wie schon bemerkt, das Quadrat ihrer Entfernung von $o$ wenigstens $3n$ beträgt, so bleiben bloss noch die Punkte in $tsqr$ ausser $s, q, r$ zu betrachten. Von allen diesen ist aber keiner näher bei $o$ als $t$, für den das Quadrat der Entfernung gleich $4l - 4m + n$ ist, und dass dies grösser als $4\varrho$ ist, sieht man sogleich, wenn man mit $\varDelta$ multiplicirt und dann die Ungleichheiten $2m \leqq l \leqq n$ berücksichtigt\footnote{Die Differenz $4l - 4m + n - 4\varrho$, multiplicirt mit $\varDelta$, lässt sich durch den Ausdruck darstellen:
\[
4m^3 + n(l^2 - m^2) + ln(l - 2m) + l(ln - 4m^2),
\]
in welchem die beiden ersten Glieder positiv, die beiden letzten nicht negativ sind.\Sig{K.}}. Was den Punkt $r$ betrifft, so überzeugt man sich auf dieselbe Weise, dass das Quadrat seiner Entfernung von $o$ gleich $l + 2m + n > 4\varrho$ ist, den einzigen Fall \DWPage{II}{41}ausgenommen, wo $m = 0$, in welchem das entsprechende Perpendikel streift. Es ist also bewiesen, dass jeder Punkt im Innern des Sechsecks $\alpha\beta\gamma\alpha'\beta'\gamma'$, und nur ein solcher, dem Punkte $o$ näher liegt als irgend einem anderen des Systems. Auf jeder Seite wird die Entfernung von $o$ der Entfernung von einem zweiten Punkte gleich, welcher z.~B.\ für $\alpha\beta$ der Punkt $q$ ist, und jeder Eckpunkt der Figur ist in gleicher Entfernung von $o$ und noch zwei anderen Punkten des Systems. Die letztere Aussage erleidet nur in dem besonderen Falle eine Modification, wenn der Winkel $poq$ ein rechter ist; alsdann fallen $\beta$ und $\gamma$ sowie $\beta'$ und $\gamma'$ zusammen, und das Sechseck wird zu einem Rechteck, dessen Ecken von $o$ und noch drei anderen Punkten des Systems gleich weit entfernt sind.

Es versteht sich von selbst, dass man immer dasselbe Sechseck erhalten wird, welches reducirte Parallelogramm man auch in den singulären Fällen, wo mehr als eines existirt, der Construction zu Grunde lege, so wie auch, dass die allen Punkten des Systems entsprechenden Sechsecke oder Vierecke congruent sind und die ganze Ebene desselben bedecken.

Wir bemerken noch, dass, wie man sich leicht überzeugt, der Ausdruck:
\[
\varrho = \frac{ln(l - 2m + n)}{4(ln - m^2)}
\]
abnimmt, wenn man darin, $l$ und $n$ constant voraussetzend, $m$ von Null bis zu seiner Grenze $\frac{1}{2}l$ wachsen lässt, so dass also:
\begin{equation*}
\tag{1}
\varrho \leqq \frac{1}{4}(l + n) \leqq \frac{1}{2}n.
\end{equation*}
Auch findet noch die folgende Ungleichheit statt:
\begin{equation*}
\tag{2}
2\varDelta(n - \varrho) \geqq ln^2,
\end{equation*}
deren Richtigkeit sogleich erhellt, wenn man mit $2$ multiplicirt, alles auf eine Seite bringt und dann $\varDelta = ln - m^2$, $4\varDelta\varrho = ln(l - 2m + n)$ einsetzt, wodurch sie in $ln(l - 2m) + 2mn(n - l)\Sic{8} \geqq 0$ übergeht.

\par\Needspace{7\baselineskip}%
\DWSection{\S.~5.}

Wir kommen nun zu unserem eigentlichen Gegenstande und haben nachzuweisen, dass sich jedes System dritter Ordnung nach einem Parallelepipedon anordnen lässt, dessen Flächen reducirte Parallelogramme sind, und dessen Kanten, von denen je vier einander gleich sind, seine Diagonalen nicht übertreffen.

Nachdem man einen beliebigen Punkt $(0)$ des Systems fixirt hat, wähle man in dem Paare von Gegenpunkten, für welche die Entfernung von $(0)$ \DWPage{II}{42}ein Minimum ist, oder, wenn das Minimum der Entfernung für mehrere Paare stattfindet, nach Belieben in einem dieser Paare einen Punkt $(1)$. Von allen Punkten ausserhalb der Geraden $(01)$ wähle man wieder einen der beiden nächsten $(2)$, wobei wieder die Wahl unter verschiedenen Paaren, für welche dieselbe kürzeste Entfernung stattfindet, nach Belieben geschehen kann. Da im ganzen System, mit Ausnahme der Punkte in $(01)$, kein Punkt näher bei $(0)$ liegt als $(2)$, so gilt dasselbe auch von der Ebene $(102)$, und für das in dieser enthaltene System ist $(102)$ ein reducirtes Parallelogramm (\S.~3, III.). Nimmt man nun in einer der beiden nächsten Parallelebenen den bei $(0)$ nächsten Punkt oder, wenn das Minimum für mehr als einen stattfindet, einen der nächsten und verbindet $(0)$ mit dem gewählten Punkt $(3)$, so wird das Parallelepipedon mit den Kanten $(01)$, $(02)$, $(03)$, wie leicht zu sehen, der Forderung genügen. Zunächst folgt aus der Construction: $(01) \leqq (02) \leqq (03)$. Da für die Grundflächen des Parallelepipedon (als solche werden wir immer diejenigen einander gegenüberliegenden Flächen bezeichnen, in denen die beiden die dritte an Grösse nicht übertreffenden Kanten vorkommen, und die Benennung Seitenflächen auf die vier übrigen anwenden) schon bewiesen ist, dass sie reducirte sind, so haben wir vermöge der eben bemerkten doppelten Ungleichheit nur noch zu zeigen, dass die vier Diagonalen der Seitenflächen, so wie die vier Diagonalen des Körpers nicht kleiner als $(03)$ sind. Nun stimmen aber die acht genannten Diagonalen, wie man sogleich sieht, der Grösse nach mit den acht Verbindungslinien überein, welche von $(0)$ nach den in der Ebene der oberen Grundfläche um $(3)$ herumliegenden acht Punkten gezogen werden können, wenn wir so der Bequemlichkeit wegen die acht Eckpunkte der in $(3)$ zusammenstossenden vier Parallelogramme bezeichnen. Dass aber von den genannten Verbindungslinien keine kleiner als $(03)$ ist, folgt aus der Bedingung, nach welcher $(3)$ gewählt worden ist.

Nachdem wir uns überzeugt haben, dass ein System dritter Ordnung immer nach einem reducirten Parallelepipedon abgetheilt werden kann, haben wir nun die Beziehungen zwischen einem solchen und dem System festzustellen und namentlich die Entfernungen der Punkte des Systems von $(0)$ mit einander zu vergleichen. Wir setzen $(01) = \sqrt{a}$, $(02) = \sqrt{b}$, $(03) = \sqrt{c}$ und halten immer die Voraussetzung $a \leqq b \leqq c$ fest.

1\textsuperscript{o}. In der Ebene der Grundfläche finden die oben (\S.~3, II.) besprochenen Verhältnisse statt, so dass also die successiven Minima der Entfernung \DWPage{II}{43}der Grösse nach hier immer $\sqrt{a}$, $\sqrt{b}$ sind, wobei dann in den dort erwähnten singulären Fällen eine Willkür in der Wahl der Punkte stattfindet.

2\textsuperscript{o}. Betrachten wir jetzt die Punkte ausserhalb der Ebene der unteren Grundfläche und zwar zunächst die in der Ebene der oberen Grundfläche. Da nach der Voraussetzung, dass unser Parallelepipedon ein reducirtes ist, die Linie $(03)$ nicht grösser ist als eine der von $(0)$ nach den acht um $(3)$ herumliegenden Punkten gezogenen Geraden, so wird also der Fusspunkt des von $(0)$ auf die Ebene der oberen Grundfläche herabgelassenen Perpendikels nicht weiter von $(3)$ entfernt sein als von einem der genannten acht Punkte. Dieser Fusspunkt fällt also nicht ausserhalb des im vorigen Paragraphen construirten zu $(3)$ gehörigen Sechsecks oder Vierecks. Von jenen acht Punkten kann ausnahmsweise, wenn der Fusspunkt auf eine Seite fällt, einer, oder es können, wenn der Fusspunkt mit einem Eckpunkt zusammenfällt, zwei (drei, wenn das Vieleck ein Rechteck wird,) dem Fusspunkt ebenso nahe liegen als der Punkt $(3)$, während alle übrigen Punkte der Ebene von demselben weiter entfernt sind. Es folgt daraus, dass die ($\sqrt{c}$ betragende) kürzeste Entfernung von $(0)$ nach einem Punkte in der oberen Grundfläche im Allgemeinen nur für den Punkt $(3)$ gilt, aber ausnahmsweise noch für einen, zwei oder gar drei andere Punkte stattfinden kann.

3\textsuperscript{o}. Für die Betrachtung der folgenden Parallelebenen haben wir eine Grenze für das Quadrat $h$ des schon erwähnten Perpendikels zu bestimmen. Da der Fusspunkt desselben nicht ausserhalb des zu $(3)$ gehörigen Sechsecks fällt, so ist, wenn $\varrho$ das Quadrat des Radius des umgeschriebenen Kreises bezeichnet:
\[
h \geqq c - \varrho.
\]
Nun ist aber auch nach \S.~4: $\varrho \leqq \frac{1}{2}b \leqq \frac{1}{2}c$, folglich $h \geqq \frac{1}{2}c$. Da mithin schon die zweite Parallelebene wenigstens um $\sqrt{2c}$ entfernt ist, so giebt es über der oberen Grundfläche nur Punkte, deren Entfernung von $(0)$ grösser als $\sqrt{c}$ ist.

Fasst man das Gesagte zusammen, so sieht man, dass das Minimum der Entfernung für das ganze System den Werth $\sqrt{a}$ hat, dass, nachdem ein Punkt in dieser Entfernung gewählt ist, das Minimum in den noch übrigen Richtungen $\sqrt{b}$ beträgt, und dass endlich, nachdem auch der zweite Punkt fixirt worden, für alle Punkte ausserhalb der Ebene, welche durch $(0)$ und die beiden ersten Punkte bestimmt wird, die kleinste Entfernung von $(0)$ sich auf $\sqrt{c}$ reducirt. Sind aber auch die successiven Minima $\sqrt{a}, \sqrt{b}, \sqrt{c}$ der Grösse nach immer völlig bestimmt, so gilt dasselbe in örtlicher Beziehung nicht ohne einige leicht aufzuzählende \DWPage{II}{44}Ausnahmen. Ist z.~B.\ $a \leqq b$, $b < c$, so sind die beiden ersten Punkte in der unteren Grundfläche zu wählen, wobei die in \S.~3, II.\ erwähnten singulären Fälle stattfinden können, während der dritte Punkt in der oberen Grundfläche liegt, dort im Allgemeinen eine bestimmte Lage hat, in singulären Fällen jedoch zwei, drei oder vier verschiedene Stellen einnehmen kann. Eben so leicht übersieht man, welche Varietäten in den beiden anderen Fällen, wo $a < b = c$ oder $a = b = c$ ist, eintreten können.

Da aus der Voraussetzung eines reducirten Parallelepipedon mit den Kanten $\sqrt{a} \leqq \sqrt{b} \leqq \sqrt{c}$ die Längen dieser Kanten sich als die successiven Minima des Systems ergeben haben, so folgt sogleich, dass, wenn mehrere reducirte Parallelepipeda existiren, nach welchen das System angeordnet werden kann, diese hinsichtlich der Länge ihrer Kanten alle unter einander übereinstimmen werden, und es lässt sich auch leicht zeigen, dass drei von $(0)$ nach Punkten des Systems gerichtete Linien von den Längen $\sqrt{a}, \sqrt{b}, \sqrt{c}$, wenn sie nur nicht in einer Ebene liegen, immer die Kanten eines reducirten Parallelepipedon sind. Es bedarf dazu nur der einfachen schon in einem ähnlichen Falle (\S.~3, III.) angewandten Betrachtung. Da hiernach sämmtliche reducirte Parallelepipeda des Systems erhalten werden, wenn man die successiven Minima auf alle möglichen Arten construirt, so erhellt, dass, wenn dies nur auf \emph{eine} Weise geschehen kann (wohin wir auch den Fall rechnen, wo bei der Gleichheit von zweien der Grössen $\sqrt{a}, \sqrt{b}, \sqrt{c}$, oder bei der Gleichheit von allen dreien, die drei Linien örtlich völlig bestimmt sind und nur eine Vertauschung zwischen zweien oder allen dreien stattfinden kann), das räumliche System nur \emph{eine} Anordnung nach einem reducirten Parallelepipedon zulässt. In allen anderen Fällen giebt es mehrere solche Anordnungen, denen Parallelepipeda zu Grunde liegen, die entweder alle von einander verschieden oder zum Theil oder sogar alle unter einander congruent sein können. (Ähnlicher Weise waren in den zwei oben erwähnten singulären Fällen eines Systems zweiter Ordnung die den zwei oder drei verschiedenen Anordnungen zu Grunde liegenden reducirten Parallelogramme unter einander congruent.)

Zur Entscheidung der Frage, ob ein System dritter Ordnung nur eine einzige oder mehr als eine Anordnung nach einem reducirten Parallelepipedon gestattet, wird es somit nur der Kenntniss einer einzigen Anordnung des Systems bedürfen, und der erste Fall wird immer und ausschliesslich dann stattfinden, \DWPage{II}{45}wenn das durch diese Anordnung gegebene reducirte Parallelepipedon von solcher Beschaffenheit ist, dass alle Linien, welche von anderen nicht übertroffen werden dürfen, diese wirklich übertreffen, d.~h.\ wenn alle Diagonalen der Flächen grösser als die Seiten derselben, und ebenso alle Diagonalen des Parallelepipedon grösser als die Kanten des Körpers sind.

\par\Needspace{7\baselineskip}%
\DWSection{\S.~6.}

Indem wir jetzt die Resultate des vorigen Paragraphen auf die ternären Formen übertragen, soll der Gleichförmigkeit wegen und zur Vermeidung unnützer Unterscheidungen vorausgesetzt werden, dass man jeder ternären Form:
\begin{equation*}
\tag{1}
ax^2 + by^2 + cz^2 + 2a'yz + 2b'xz + 2c'xy
\end{equation*}
durch Vertauschung oder Zeichenänderung der unbestimmten Elemente, wodurch die Form nicht aufhört derselben Classe anzugehören, eine solche Gestalt gegeben habe, dass erstens $a \leqq b \leqq c$ sei, dass zweitens unter den Coefficienten $a', b', c'$, wenn sie nicht alle drei von Null verschieden und negativ sind, keiner das negative Zeichen habe, und dass drittens, wenn $b = c$ ist, $c'$ abgesehen vom Zeichen nicht grösser als $b'$, wenn $a = b$ ist, $b'$ nicht grösser als $a'$, und wenn endlich $a = b = c$ ist, weder $c'$ grösser als $b'$, noch $b'$ grösser als $a'$ sei. Wie leicht zu sehen, lässt sich diesen Bedingungen immer nur auf eine Weise genügen, und die Einführung derselben gewährt den Vortheil, dass, wie schon ohne diese Bedingungen jeder ternären Form ein völlig bestimmtes Parallelepipedon entspricht, nun auch zu jedem Parallelepipedon ein analytischer Ausdruck gehört, dessen Coefficienten auch hinsichtlich ihrer Aufeinanderfolge und ihrer Zeichen völlig bestimmt sind. Dies vorausgesetzt, nennen wir die Form (1), in der also $a \leqq b \leqq c$ ist, eine \emph{reducirte}, wenn sie einem reducirten Parallelepipedon entspricht. Da die Diagonalen der Flächen nicht kleiner als die Seiten derselben sein dürfen, so hat man:
\[
a \pm 2c' + b \geqq b, \qquad a \pm 2b' + c \geqq c, \qquad b \pm 2a' + c \geqq c.
\]
Setzt man $\sigma = -1$, wenn $a', b', c'$ alle drei negativ sind, sonst $\sigma = 1$, so sind diese Bedingungen gleichbedeutend mit:
\begin{equation*}
\tag{2}
a \geqq 2c'\sigma, \qquad a \geqq 2b'\sigma, \qquad b \geqq 2a'\sigma,
\end{equation*}
und nur, wenn das Gleichheitszeichen stattfindet, wird in dem entsprechenden Parallelogramm die eine der Diagonalen einer Seite gleich sein. Die Bedingungen hinsichtlich der Diagonalen des Parallelepipedon ergeben:
\[
a + b + c + 2a'\varepsilon + 2b'\delta + 2c'\delta\varepsilon \geqq c \qquad (\delta = \pm 1,\ \varepsilon = \pm 1),
\]
\DWPage{II}{46}wo die Zeichen in $\delta = \pm 1$, $\varepsilon = \pm 1$ beliebig sind. Betrachtet man zunächst den Fall, wo keiner der Coefficienten $a', b', c'$ negativ ist, und berücksichtigt die vier Zeichencombinationen, sowie dass, wenn $a$ und $b$ einander gleich sind, $b' \leqq a'$ ist, so sieht man sogleich, dass unsere Ungleichheit vermöge der schon erhaltenen Bedingungen immer von selbst erfüllt ist, und dass der Grenzfall der Gleichheit, in welchem die Diagonale der Kante $\sqrt{c}$ gleich wird, nur einmal und nur dann eintreten kann, wenn eine der Grössen $b', c'$ gleich Null ist, und wenn zugleich von den Bedingungen (2) die auf die andere der beiden Grössen $b', c'$ bezügliche, sowie diejenige, welche $a'$ enthält, den Grenzfall der Gleichheit darbietet. Sind $a', b', c'$ negativ, so ist unsere Ungleichheit immer und zwar so erfüllt, dass der Grenzfall nicht stattfinden kann, ausser wenn $\delta = \varepsilon = 1$, so dass also die neue Bedingung aufzustellen ist:
\begin{equation*}
\tag{3}
a + b + 2a' + 2b' + 2c' \geqq 0,
\end{equation*}
wo wieder das untere Zeichen sich auf das Gleichwerden einer Diagonale mit der Kante $\sqrt{c}$ bezieht.

Sind die eben entwickelten Bedingungen (2) und, wenn $a', b', c'$ negativ sind, überdies (3) so erfüllt, dass in keiner der Ungleichheiten der Grenzfall der Gleichheit stattfindet, so wird es in der Classe, zu welcher die Form gehört, nicht noch eine zweite von dieser verschiedene mit oder ohne Gleichheitszeichen in den Definitionsbedingungen geben, da nach dem am Ende des vorigen Paragraphen Bemerkten das entsprechende Punktensystem nur nach \emph{einem} reducirten Parallelepipedon abgetheilt werden kann. Anders verhält sich die Sache, wenn nicht in allen Bedingungen die oberen Zeichen stattfinden; es können alsdann in derselben Classe mehrere reducirte Formen vorkommen, die sich dann aus einer gegebenen ableiten lassen. Es wird genügen, dies für einen Hauptfall zu zeigen. Wir wählen dazu den Fall, wo $b < c$ ist.

Setzt man zunächst $a > 2c'\sigma$ voraus, so kann nur die Richtung der Kante $\sqrt{c}$ verändert werden, wenn es nämlich in der Ebene der oberen Grundfläche noch einen oder mehrere Punkte giebt, deren Entfernung vom Scheitel $\sqrt{c}$ beträgt. Sind $\xi, \eta, 1$ die einem solchen Punkte entsprechenden Werthe der Elemente, so werden, wenn die dritte Kante nach demselben gerichtet wird, alle Coefficienten bis auf $a', b'$ ungeändert bleiben, diese aber resp.\ in $a' + c'\xi + b\eta$, $b' + a\xi + c'\eta$ übergehen, wie man sich leicht und fast ohne Rechnung überzeugt. Nun sind aber nach der vorher gemachten Aufzählung die Werthe von $\xi, \eta$, \DWPage{II}{47}welche die Bedingung erfüllen, wenn $a = 2b'\sigma$ ist:
\[
\xi = -\sigma, \qquad \eta = 0;
\]
wenn $b = 2a'\sigma$ ist:
\[
\xi = 0, \qquad \eta = -\sigma;
\]
wenn gleichzeitig $a = 2b'$, $b = 2a'$, $c' = 0$ ist:
\[
\xi = -1, \qquad \eta = -1;
\]
und wenn $a', b', c'$ negativ sind und die Gleichung $a + b + 2a' + 2b' + 2c' = 0$ erfüllen:
\[
\xi = 1, \qquad \eta = 1.
\]
Diesen vier Voraussetzungen entsprechend hat man also $a', b'$ in:
\[
a' - c'\sigma,\ b' - a\sigma(= -b'); \quad -a',\ b' - c'\sigma; \quad -a',\ -b'; \quad a' + b + c',\ a + b' + c'
\]
zu verwandeln. Von dem dritten Falle und überhaupt von der Annahme $c' = 0$ kann man absehen, da dieser eine neue Form entspricht, welche, nachdem man in derselben die zu Anfang dieses Paragraphen vorgeschriebenen Zeichenänderungen vorgenommen hat, offenbar mit der Form, von welcher man ausgegangen ist, identisch wird. In jeder der drei übrigen Voraussetzungen erhält man nach Anwendung der erforderlichen Zeichenänderungen eine derselben Classe angehörige neue reducirte Form (falls sie nicht mit der ursprünglichen coïncidirt), und man erhält zwei solche Formen, wenn zwei unserer Voraussetzungen zugleich bestehen. Damit ist dann die Aufzählung der Formen beendigt, da offenbar die Gleichzeitigkeit von allen drei Voraussetzungen nicht stattfinden kann. Wäre, immer unter der Voraussetzung $b < c$, $a = 2c'\sigma$ gewesen, so hätte man, falls $a < b$, die zweite Kante in der Grundfläche drehen, für $a = b$ auch noch die erste Kante in die ursprüngliche Lage der zweiten übergehen lassen und diese neue oder diese beiden neuen Lagen der zwei ersten Kanten mit allen Richtungen der dritten, die ursprüngliche nicht ausgenommen, in Verbindung bringen müssen.

Man kann dem Übelstande, dass sich in singulären Fällen mehrere reducirte Formen in derselben Classe befinden können, leicht abhelfen und diese Ausnahmen dadurch entfernen, dass man für solche singuläre Fälle in die allgemeine Definition noch gewisse secundäre Bedingungen aufnimmt, die sich leicht ergeben, wenn man z.~B.\ die Forderung aufstellt, dass der letzte Coëfficient $c'$, falls er nicht völlig bestimmt ist, den kleinsten numerischen Werth erhalte, dessen er in den reducirten Formen der Classe fähig ist, und dann eben so in Bezug auf $b'$ verfährt. Um dies an einem Beispiel zu zeigen, wollen wir unter den vorher behandelten singulären Fällen den betrachten, wo $b < c$ ist, von den drei Bedingungen (2) keine mit dem unteren Zeichen gilt, dagegen die drei negativen \DWPage{II}{48}Werthe $a', b', c'$ die Gleichung:
\[
a + b + 2a' + 2b' + 2c' = 0
\]
erfüllen. Nach dem vorher Bemerkten ist $c'$ bestimmt, und giebt es für diesen Fall nur zwei reducirte Formen. Sind $a'$ und $b'$ die Werthe des vierten und fünften Coefficienten in einer derselben, so sind sie in der anderen $a' + b + c'$, $a + b' + c'$, oder, da diese letzteren Werthe offenbar positiv sind, $c'$ aber negativ und folglich, um der Zeichenvorschrift zu genügen, $z$ in $-z$ zu verwandeln ist, vielmehr $-(a' + b + c')$, $-(a + b' + c')$. Wie es in der Natur der Sache liegt, genügen diese Werthe, wenn man sie für $a', b'$ substituirt, wieder der Gleichung:
\[
a + b + 2a' + 2b' + 2c' = 0,
\]
und aus ihnen gehen die Werthe $a', b'$ auf dieselbe Weise hervor, wie sie selbst aus $a', b'$ entstanden sind. Da hiernach der fünfte Coëfficient nur die beiden negativen Werthe $b'$ und $-(a + b' + c')$ zulässt, deren Summe gleich $-a - c'$ ist, so sieht man, dass, wenn man zu den Definitionsbedingungen noch:
\[
-b' \leqq \frac{1}{2}(a + c')
\]
hinzufügt, die Classe nur \emph{eine} reducirte Form enthalten wird.

Indem wir die Abhandlung beschliessen, wollen wir noch aus unseren Principien einen schönen, von \scn{Seeber} durch Induction gefundenen und von \scn{Gauss} in der schon oft erwähnten Anzeige bewiesenen Satz ableiten. Nach diesem Satze ist in einer reducirten Form das Product der drei ersten Coefficienten nicht grösser als der doppelte absolute Werth der Determinante.

Da der absolute Werth der Determinante dem Quadrate des Rauminhaltes des der Form entsprechenden Parallelepipedon gleich ist, so ist also, nach der in \S.~5, 3\textsuperscript{o} gebrauchten Bezeichnung, die zu beweisende Ungleichheit:
\[
abc \leqq 2\varDelta h,
\]
worin $\varDelta$ das Quadrat der Grundfläche bedeutet. Setzt man:
\[
c = b + t,
\]
wo also $t$ nicht negativ ist, zieht von der in \S.~5, 3\textsuperscript{o} erhaltenen Ungleichheit:
\[
h \geqq c - \varrho = b - \varrho + t,
\]
nachdem man sie mit $2\varDelta$ multiplicirt hat, die Gleichung ab:
\[
abc = ab^2 + abt,
\]
so erhält man:
\[
2\varDelta h - abc \geqq 2\varDelta(b - \varrho) - ab^2 + (2\varDelta - ab)t.
\]
Da nun nach der am Ende von \S.~4 bewiesenen Ungleichheit $2\varDelta(b - \varrho) - ab^2$ nicht negativ und $2\varDelta - ab \geqq \frac{1}{2}ab$ positiv ist, so erhellt die Wahrheit des Satzes.

\DWRule

\DWHyph{german}%
\DWItemTitle{06_mean_values}{VI}{49}{Über die Bestimmung der mittleren Werthe in der Zahlentheorie.}{Von G.~Lejeune Dirichlet.\\ Abhandlungen der Königlich Preussischen Akademie der Wissenschaften von 1849, S.~69--83.}{Bestimmung der mittleren Werthe in der Zahlentheorie}

\begin{center}
\DWPage{II}{51}{\large\bfseries Über die Bestimmung der mittleren Werthe in der Zahlentheorie.\par}\vspace{0.35em}
{\small [Gelesen in der Akademie der Wissenschaften am 9.~August 1849\footnotemark.]}
\end{center}
\footnotetext{Die darauf bezügliche Mittheilung im Akademie-Bericht von 1849, S.~218 lautet: \quotedblbase{}Hr.~Dirichlet las \emph{über die Bestimmung der mittleren Werthe} in der Zahlentheorie\textquotedblleft{}.\Sig{K.}}

Obgleich die Functionen, welche in der Theorie der Zahlen betrachtet werden, fast nie durch analytische Ausdrücke darstellbar sind und scheinbar ganz regellos fortschreiten, so tritt doch in den mittleren Werthen derselben eine um so grössere Gesetzmässigkeit hervor, je weiter man die Reihe derselben verfolgt, d.~h.\ es giebt bestimmte einfache Ausdrücke, welche den Fortgang der mittleren Werthe mit unaufhörlich wachsender Genauigkeit und gerade so darstellen, wie eine Curve sich dem Laufe einer anderen immer näher anschliesst, deren Asymptote sie ist. Man findet namentlich gegen das Ende der fünften Section der \emph{Disquisitiones arithmeticae} mehrere höchst merkwürdige Ausdrücke dieser Art, welche sich auf die Theorie der quadratischen Formen beziehen. Da weder diese interessanten Resultate, welche dort nur beiläufig und ohne Begründung mitgetheilt werden, bisher bewiesen worden sind, noch überhaupt Methoden zur Behandlung ähnlicher Fragen bekannt sind, so habe ich mich schon vor mehreren Jahren mit der Aufsuchung dazu geeigneter Mittel beschäftigt. Ich habe jedoch von meiner damaligen Arbeit ausser einigen neuen Resultaten nichts der Öffentlichkeit übergeben\footnote{Vgl.\ S.~351 und S.~372 des I.~Bandes dieser Ausgabe von G.~Lejeune Dirichlet's Werken.\Sig{K.}}, da sich mir die Aussicht darbot, durch fortgesetzte Bemühungen die Behandlung solcher Probleme noch wesentlich zu vereinfachen und namentlich von der Integralrechnung unabhängig zu machen. Andere Untersuchungen haben mich dann längere Zeit von diesem Gegenstande abgezogen. Nachdem ich denselben später wieder aufgenommen, habe ich mich überzeugt, dass man in vielen Fällen durch ganz elementare, auf \DWPage{II}{52}eine höchst einfache Reihenumformung gegründete Betrachtungen zum asymptotischen Ausdruck des mittleren Werthes gelangt. Ich beschränke mich für jetzt auf eine Reihe von Aufgaben, für welche das angeführte Mittel allein ausreicht. In einer folgenden Abhandlung werde ich mich mit schwierigeren Problemen beschäftigen, deren Lösung die Verbindung der eben erwähnten Transformation mit anderen Hülfsmitteln erfordert.

\par\Needspace{7\baselineskip}%
\DWSection{1.}

Um die Transformation, auf welcher die Lösung der in dieser Abhandlung behandelten Aufgaben hauptsächlich beruht, in das rechte Licht zu setzen, scheint es zweckmässig, sogleich mit einer der einfachsten Fragen zu beginnen, die Lösung derselben so weit zu führen, als es ohne jene Umformung geschehen kann, und sie dann mit Hülfe derselben zu vervollständigen.

Es bezeichne $f(n)$ die Anzahl der Divisoren der ganzen Zahl $n$, und man stelle sich die Aufgabe, das sogenannte summatorische Glied dieser Function, d.~h.\ die Summe:
\[
  f(1) + f(2) + \cdots + f(n) = F(n),
\]
zu bestimmen. Ist $s$ eine ganze Zahl $\leqq n$, so wird sich in so vielen Gliedern unserer Summe eine dem Divisor $s$ entsprechende Einheit befinden, als es unter den Zahlen $1, 2, \ldots, n$ Vielfache von $s$ giebt. Nun ist aber die Anzahl dieser Vielfachen $\floor{\frac{n}{s}}$, wenn wir uns, wie überall in der Folge, der eckigen Klammern zur Bezeichnung der grössten ganzen Zahl bedienen, welche in dem eingeklammerten Werthe enthalten ist. Es folgt daraus:
\[
  F(n) = \Dsum_{1}^{n}\floor{\frac{n}{s}},
\]
wo sich das Summenzeichen auf $s$ erstreckt. Aus dieser Gleichung ergiebt sich sogleich eine angenäherte Bestimmung, d.~h.\ ein asymptotischer Ausdruck für $F(n)$. Da nämlich $\frac{n}{s}$ die ganze Zahl $\floor{\frac{n}{s}}$ um weniger als eine Einheit übertrifft, so hat man bis auf einen Fehler, der die Grenze $n$ nicht übersteigen kann:
\[
  F(n) = n\Dsum_{1}^{n}\frac{1}{s}.
\]
Nun ist aber:
\[
  \Dsum_{1}^{n}\frac{1}{s} = \log n + C + \frac{1}{2n} + \cdots,
\]
\DWPage{II}{53}wo $C = 0{,}5772156\ldots$ ist. Da jedoch der letzte Ausdruck für $F(n)$ schon mit einem Fehler der Ordnung $n$ behaftet ist, so ist von der unendlichen Reihe nur das erste Glied beizubehalten, und man sieht, dass die Gleichung:
\[
  F(n) = n\log n
\]
nur bis auf einen Fehler erster Ordnung genau ist, für welchen sich übrigens leicht eine Grenze angeben lässt, die er nicht überschreiten kann. Ob die Function, die von der Ordnung $n\log n$ ist, in ihrem asymptotischen Ausdruck ein Glied der Ordnung $n$ mit constantem Coefficienten enthält, oder mit anderen Worten, ob $\frac{1}{n}F(n) - \log n$ sich für wachsende Werthe von $n$ einer festen Grenze nähert, lässt sich auf diesem Wege nicht entscheiden.

\par\Needspace{7\baselineskip}%
\DWSection{2.}

Die schon erwähnte Umformung, mit welcher wir uns jetzt beschäftigen wollen, beruht auf der einfachen Bemerkung, dass, während die Glieder der Reihe:
\[
  \floor{\frac{n}{1}},\quad \floor{\frac{n}{2}},\quad \ldots,\quad \floor{\frac{n}{s}},\quad \ldots,
\]
welche mit dem $n^{\text{ten}}$ Gliede abbricht, anfangs sehr rasch abnehmen, von einer gewissen Stelle ab jedes Glied dem folgenden entweder gleich ist oder dasselbe um eine Einheit übertrifft. Es wird dies offenbar der Fall sein, sobald der Unterschied:
\[
  \frac{n}{s} - \frac{n}{s+1} = \frac{n}{s(s+1)}
\]
der Einheit oder einem ächten Bruche gleich geworden ist. Bestimmt man also die kleinste ganze Zahl $\mu$, welche der Bedingung $\mu(\mu+1)\geqq n$ entspricht, so wird die erwähnte Eigenschaft spätestens vom $\mu^{\text{ten}}$ Gliede incl.\ ab stattfinden. Da es jedoch für unseren Zweck ganz unwesentlich ist, ob in die beabsichtigte Umformung ein Glied mehr oder weniger hineingezogen wird, so werden wir der grösseren Einfachheit wegen für $\mu$ die ganze Zahl wählen, welche entweder der Wurzel $\sqrt{n}$ gleich ist oder, im Falle der Irrationalität derselben, unmittelbar darüber liegt. Man hat also:
\[
  \mu^2 \geqq n
\]
und folglich $\mu(\mu+1) > n$. Setzt man nun:
\[
  \floor{\frac{n}{\mu}} = \nu,
\]
\DWPage{II}{54}wo, wie leicht zu sehen ist, $\nu$ höchstens um 2 Einheiten von $\mu$ verschieden sein kann, und bezeichnet mit $t$ irgend eine der Zahlen $\nu, \nu-1, \ldots, 2, 1$, so lässt sich leicht der Zeiger $s$ des vom Anfange entferntesten Gliedes $\floor{\frac{n}{s}}$ bestimmen, welchem der Werth $t$ zukommt, und auf welches daher ein Glied mit dem Werthe $t-1$ folgt. Der gesuchte Zeiger wird durch die doppelte Bedingung gegeben:
\[
  \frac{n}{s} \geqq t, \qquad \frac{n}{s+1} < t,
\]
woraus sogleich folgt:
\[
  s \leqq \frac{n}{t}, \qquad s+1 > \frac{n}{t}, \qquad \text{d.~h.}\quad s = \floor{\frac{n}{t}}.
\]

Betrachten wir jetzt die Summe:
\[
  \floor{\frac{n}{1}}\varphi(1) + \floor{\frac{n}{2}}\varphi(2) + \cdots + \floor{\frac{n}{p}}\varphi(p),
\]
wo $p$, wie sich von selbst versteht, grösser als $\mu$ und nicht grösser als $n$ angenommen wird, oder vielmehr nur denjenigen Theil der Summe, welcher sich vom $\mu^{\text{ten}}$ Gliede ab erstreckt:
\[
  \floor{\frac{n}{\mu}}\varphi(\mu) + \cdots + \floor{\frac{n}{s}}\varphi(s) + \cdots + \floor{\frac{n}{p}}\varphi(p),
\]
so können wir diesen dadurch umformen, dass wir die Glieder, für welche $\floor{\frac{n}{s}}$ denselben Werth hat, in Partialsummen vereinigen und dann alle Partialsummen addiren.

Lassen wir der grösseren Gleichförmigkeit wegen aus der ersten Partialsumme das $s=\mu$ entsprechende Glied weg, ziehen dasselbe zu den schon abgesonderten $\mu-1$ ersten Gliedern und setzen:
\[
  \floor{\frac{n}{p}} = q,
\]
so erstrecken sich die Partialsummen nach Obigem respective von

\[
\hbox{\small\setlength{\arraycolsep}{2.5pt}$\begin{array}{lcclcccccccll}
  s=\mu & \text{excl.} & \text{bis} & s=\floor{\frac{n}{\nu}} & \text{incl.,} & \text{und} & \text{der} & \text{entsprechende} & \text{Werth} & \text{von} & \floor{\frac{n}{s}} & \text{ist} & \nu,\\[0.5em]
  s=\floor{\frac{n}{\nu}} & \text{\quotedblbase{}} & \text{\quotedblbase{}} & s=\floor{\frac{n}{\nu-1}} & \text{\quotedblbase{}} & \text{\quotedblbase{}} & \text{\quotedblbase{}} & \text{\quotedblbase{}} & \text{\quotedblbase{}} & \text{\quotedblbase{}} & \floor{\frac{n}{s}} & \text{\quotedblbase{}} & \nu-1,\\[0.5em]
  s=\floor{\frac{n}{\nu-1}} & \text{\quotedblbase{}} & \text{\quotedblbase{}} & s=\floor{\frac{n}{\nu-2}} & \text{\quotedblbase{}} & \text{\quotedblbase{}} & \text{\quotedblbase{}} & \text{\quotedblbase{}} & \text{\quotedblbase{}} & \text{\quotedblbase{}} & \floor{\frac{n}{s}} & \text{\quotedblbase{}} & \nu-2,\\[0.3em]
  \multicolumn{13}{c}{\dotfill}\\[0.3em]
  s=\floor{\frac{n}{q+1}} & \text{\quotedblbase{}} & \text{\quotedblbase{}} & s=p & \text{\quotedblbase{}} & \text{\quotedblbase{}} & \text{\quotedblbase{}} & \text{\quotedblbase{}} & \text{\quotedblbase{}} & \text{\quotedblbase{}} & \floor{\frac{n}{s}} & \text{\quotedblbase{}} & q.
\end{array}$}
\]
\noindent\DWPage{II}{55}Bezeichnet nun $\psi(s)$ das summatorische Glied der Function $\varphi(s)$, ist also:
\[
  \psi(s) = \sum_{h=1}^{h=s}\varphi(h),
\]
so sind die Werthe der Partialsummen:
\begin{gather*}
  \nu\left(\psi\floor{\frac{n}{\nu}} - \psi(\mu)\right),\qquad
  (\nu-1)\left(\psi\floor{\frac{n}{\nu-1}} - \psi\floor{\frac{n}{\nu}}\right),\\[0.3em]
  (\nu-2)\left(\psi\floor{\frac{n}{\nu-2}} - \psi\floor{\frac{n}{\nu-1}}\right),\quad
  \ldots,\quad
  q\left(\psi(p) - \psi\floor{\frac{n}{q+1}}\right),
\end{gather*}
deren Vereinigung den Ausdruck:
\[
  -\nu\psi(\mu) + \psi\floor{\frac{n}{\nu}} + \psi\floor{\frac{n}{\nu-1}} + \cdots + \psi\floor{\frac{n}{q+1}} + q\psi(p)
\]
ergiebt. Wir erhalten so die allgemeine Transformationsgleichung:
\begin{equation}
  \Dsum_{1}^{p}\floor{\frac{n}{s}}\varphi(s)
  = q\psi(p) - \nu\psi(\mu) + \Dsum_{1}^{\mu}\floor{\frac{n}{s}}\varphi(s)
  + \Dsum_{q+1}^{\nu}\psi\floor{\frac{n}{s}}.
  \tag{$a$}
\end{equation}

Der bei der Anwendung dieser Gleichung am häufigsten vorkommende Fall ist der, wo $p=n$ und folglich $q=1$ ist. Man erhält bei dieser Voraussetzung:
\begin{equation}
  \Dsum_{1}^{n}\floor{\frac{n}{s}}\varphi(s)
  = -\nu\psi(\mu) + \Dsum_{1}^{\mu}\floor{\frac{n}{s}}\varphi(s)
  + \Dsum_{1}^{\nu}\psi\floor{\frac{n}{s}}.
  \tag{$b$}
\end{equation}
Wie man sieht, besteht der Vortheil dieser Umformung darin, dass durch dieselbe eine Reihe, deren Gliederzahl $n$ ist, und die in jedem Gliede einen Ausdruck der Form $\floor{\frac{n}{s}}$ enthält, auf zwei andere zurückgeführt wird, in denen die Anzahl der ebenfalls $\floor{\frac{n}{s}}$ enthaltenden Glieder sich auf die Ordnung $\sqrt{n}$ erniedrigt. Eine ähnliche Umformung bleibt noch ausführbar, wenn an die Stelle des Nenners $s$ in dem Ausdruck $\floor{\frac{n}{s}}$ eine mit $s$ wachsende Function von $s$ tritt. Da jedoch eine solche Allgemeinheit für unseren gegenwärtigen Zweck überflüssig ist, so beschränken wir uns auf die eben betrachtete speciellere Reihenform.

\par\Needspace{7\baselineskip}%
\DWSection{3.}

Nehmen wir jetzt die in Art.~1 behandelte Aufgabe wieder auf, so erhalten wir, wenn in der Gleichung $(b)$ $\varphi(s)=1$ und folglich $\psi(s)=s$ gesetzt wird:
\[
  F(n) = \Dsum_{1}^{n}\floor{\frac{n}{s}}
  = -\mu\nu + \Dsum_{1}^{\mu}\floor{\frac{n}{s}} + \Dsum_{1}^{\nu}\floor{\frac{n}{s}}.
\]
\DWPage{II}{56}Setzt man in den beiden Summen $\frac{n}{s}$ statt $\floor{\frac{n}{s}}$, so ist der Fehler nur von der Ordnung $\sqrt{n}$, und da ebenso:
\[
  n\Dsum_{1}^{\mu}\frac{1}{s} = n\Dsum_{1}^{\nu}\frac{1}{s} = \tfrac{1}{2}n\log n + Cn,\qquad \mu\nu = n,
\]
so folgt bis auf einen Fehler der Ordnung $\sqrt{n}$ genau:
\[
  F(n) = n\log n + (2C-1)n.
\]

Aus dem eben gefundenen asymptotischen Ausdruck für die Function $F(n)$ lässt sich nun leicht ein Ausdruck für den mittleren Werth der Divisorenanzahl ableiten. Schreibt man die Gleichung zur grösseren Deutlichkeit in der Form:
\[
  F(n) = n\log n + (2C-1)n + \zeta\sqrt{n},
\]
wo $\zeta$ zwar unbekannt ist aber für ein noch so grosses $n$ numerisch unter einer bestimmten Grenze, die leicht anzugeben wäre, bleiben wird, verwandelt $n$ in $n+s$, wobei $\zeta$ in $\zeta'$ übergehe, und dividirt die Differenz beider Gleichungen durch $s$, so erhält man für das arithmetische Mittel der den $s$ Zahlen $n+1, n+2, \ldots, n+s$ entsprechenden Factorenanzahlen:
\[
  \log(n+s) + 2C - 1 + \frac{n}{s}\log\left(1+\frac{s}{n}\right)
  + \frac{\zeta'\sqrt{n+s}-\zeta\sqrt{n}}{s}.
\]
Denkt man sich nun $\frac{s}{\sqrt{n}}$ über jede Grenze hinaus wachsend, so nähert sich das letzte Glied der Null, d.~h.\ der Unterschied zwischen dem erwähnten arithmetischen Mittel und dem aus den übrigen Gliedern gebildeten Ausdruck wird kleiner als jede angebbare Grösse. Verbindet man mit der schon gemachten Annahme noch die, dass auch $\frac{n}{s}$ jede Grenze überschreite, so erhält man für das dieser doppelten Voraussetzung entsprechende Mittel den höchst einfachen asymptotischen Werth:
\[
  \log n + 2C,
\]
der, wie leicht zu sehen, auch dann noch gilt, wenn $n$, statt die der Reihe von $s$ Zahlen, in Bezug auf welche das Mittel genommen wird, unmittelbar vorhergehende Zahl zu bezeichnen, mit einer dieser Zahlen selbst zusammenfällt. Ist nämlich $m$ eine derselben, so hat man $n+t=m$, wo $t\leqq s$, und der Unterschied $\log m - \log n$ nähert sich in Folge obiger Voraussetzung der Null.

\par\Needspace{7\baselineskip}%
\DWSection{4.}

\DWPage{II}{57}Die oben erhaltene Gleichung:
\[
  \Dsum_{1}^{n}\floor{\frac{n}{s}} = n\log n + (2C-1)n,
\]
in welcher der Fehler von der Ordnung $\sqrt{n}$ ist, giebt zu einer Bemerkung Veranlassung, bei welcher wir einen Augenblick verweilen wollen. Da andererseits:
\[
  \Dsum_{1}^{n}\frac{n}{s} = n\log n + Cn
\]
ist, wo der Fehler für jedes $n$ eine feste Grenze nicht überschreitet, so hat man mit einem Fehler der Ordnung $\sqrt{n}$:
\[
  \Dsum_{1}^{n}\left(\frac{n}{s} - \floor{\frac{n}{s}}\right) = (1-C)n.
\]
Da hiernach das arithmetische Mittel aus den Werthen der Differenz:
\[
  \frac{n}{s} - \floor{\frac{n}{s}},
\]
welche $s = 1, 2, \ldots, n$ entsprechen, gleich $1-C$, also kleiner als $\tfrac{1}{2}$ ist, so lässt sich vermuthen, dass, wenn man $n$ der Reihe nach durch die genannten Zahlen dividirt, der Fall öfter vorkommen wird, wo der Rest unter dem halben Divisor liegt, als der entgegengesetzte, wo er demselben gleich ist oder ihn übertrifft. Wir wollen die Richtigkeit dieser Vermuthung zu prüfen und das Verhältniss, nach welchem die Zahlen $1, 2, \ldots, n$ sich in dieser Beziehung in zwei Gruppen vertheilen, zu bestimmen suchen.

Die Zahl $s$ wird den ersten oder den zweiten Fall darbieten, je nachdem:
\[
  \frac{n}{s} - \floor{\frac{n}{s}} < \tfrac{1}{2} \qquad \text{oder} \qquad \geqq \tfrac{1}{2}
\]
ist. Da hiernach respective:
\[
  \floor{\frac{2n}{s}} - 2\floor{\frac{n}{s}} = 0 \qquad \text{oder} \qquad \floor{\frac{2n}{s}} - 2\floor{\frac{n}{s}} = 1
\]
ist, so wird die Anzahl der in der zweiten Gruppe enthaltenen Zahlen durch den Ausdruck:
\[
  \Dsum_{1}^{n}\floor{\frac{2n}{s}} - 2\Dsum_{1}^{n}\floor{\frac{n}{s}}
\]
gegeben, dessen zweites Glied oben schon bestimmt worden ist. Zur \DWPage{II}{58}Bestimmung des ersten dient die Gleichung $(a)$, in welcher $n$ in $2n$ zu verwandeln und $p=n$, $q=2$, $\varphi(s)=1$, $\psi(s)=s$ zu setzen ist. Man erhält so:
\[
  \Dsum_{1}^{n}\floor{\frac{2n}{s}}
  = 2n - \mu\nu + \Dsum_{1}^{\mu}\floor{\frac{2n}{s}} + \Dsum_{3}^{\nu}\floor{\frac{2n}{s}}.
\]

Da $\mu$ die unmittelbar über $\sqrt{2n}$ liegende ganze Zahl und $\nu = \floor{\frac{2n}{\mu}}$ ist, so ist $\mu\nu$ von $2n$ nur um eine Grösse der Ordnung $\sqrt{n}$ verschieden, und die beiden ersten Glieder heben sich auf. Der Werth der ersten Summe wird, immer mit Vernachlässigung der Ordnung $\sqrt{n}$, durch die Gleichung gegeben:
\[
  \Dsum_{1}^{\mu}\floor{\frac{2n}{s}} = 2n\Dsum_{1}^{\mu}\frac{1}{s} = 2n(\log\mu + C) = n\log 2n + 2Cn.
\]
Derselbe Werth würde auch für die zweite Summe gelten, wenn darin nicht die beiden, $s=1$ und $s=2$ entsprechenden Glieder fehlten. Man hat also, um $\Dsum_{1}^{n}\floor{\frac{2n}{s}}$ zu erhalten, den eben gefundenen Ausdruck zu verdoppeln und $\floor{\frac{2n}{1}} + \floor{\frac{2n}{2}} = 3n$ abzuziehen. Man findet so für die Zahlen der zweiten Gruppe die Anzahl:
\[
  (\log 4 - 1)n
\]
und also für die Zahlen der ersten Gruppe:
\[
  (2 - \log 4)n.
\]
Für ein grosses $n$ verhält sich daher die Anzahl der Divisoren, denen die erste Eigenschaft entspricht, zu der Anzahl derjenigen, welchen die zweite zukommt, wie $2-\log 4$ zu $\log 4-1$.

\par\Needspace{7\baselineskip}%
\DWSection{5.}

Betrachten wir jetzt die Function $f(n)$, welche die Summe der Divisoren von $n$ ausdrückt, oder vielmehr zunächst wieder, wie in No.~1, die daraus gebildete Summe:
\[
  F(n) = f(1) + f(2) + \cdots + f(n).
\]
Durch Betrachtungen, welche denen ganz ähnlich sind, die wir dort angestellt haben, erhält man:
\[
  F(n) = \Dsum_{1}^{n} s\floor{\frac{n}{s}}.
\]
Durch Anwendung der Gleichung $(b)$ ergiebt sich hieraus:
\[
  F(n) = -\tfrac{1}{2}(\mu^2+\mu)\nu + \Dsum_{1}^{\mu} s\floor{\frac{n}{s}}
  + \tfrac{1}{2}\Dsum_{1}^{\nu}\left(\floor{\frac{n}{s}}^2 + \floor{\frac{n}{s}}\right).
\]

\DWPage{II}{59}Um zu übersehen, von welcher Ordnung die Grössen sind, welche man als nicht vollständig bestimmbar vernachlässigen muss, betrachte man zunächst den ersten Theil der letzten Summe. Setzt man:
\[
  \floor{\frac{n}{s}} = \frac{n}{s} - \varepsilon,
\]
wo $\varepsilon$ ein von $n$ und $s$ abhängiger positiver ächter Bruch ist, so erhält man:
\[
  \Dsum_{1}^{\nu}\floor{\frac{n}{s}}^2
  = \Dsum_{1}^{\nu}\frac{n^2}{s^2} - 2\Dsum_{1}^{\nu}\frac{n}{s}\varepsilon + \Dsum_{1}^{\nu}\varepsilon^2,
\]
wo das zweite und dritte Glied, welche resp.\ die Ordnung $n\log n$ und $\sqrt{n}$ nicht überschreiten können, wegen des darin vorkommenden, analytisch nicht ausdrückbaren Bruchs $\varepsilon$ wegzulassen sind. Es ist daher auch der zweite Theil der Summe, nämlich $\Dsum_{1}^{\nu}\floor{\frac{n}{s}}$, den wir schon oben bestimmt haben, und welcher von der Ordnung $n\log n$ ist, nicht zu berücksichtigen, obgleich dieser Theil bis auf die erste Ordnung incl.\ genau angebbar ist. Ferner ist mit Vernachlässigung der ersten Ordnung:
\[
  (\mu^2+\mu)\nu = n^{\frac{3}{2}},\qquad \Dsum_{1}^{\mu} s\floor{\frac{n}{s}} = n^{\frac{3}{2}};
\]
es ergiebt sich daher, bis auf einen Fehler der Ordnung $n\log n$ genau:
\[
  F(n) = \tfrac{1}{2}n^{\frac{3}{2}} + \tfrac{1}{2}n^2\Dsum_{1}^{\nu}\frac{1}{s^2}.
\]
Da nun andererseits nach einer bekannten Formel:
\[
  \Dsum_{1}^{\nu}\frac{1}{s^2} = \frac{\pi^2}{6} - \frac{1}{\nu} + \frac{1}{2\nu^2} - \cdots,
\]
also bis auf die erste Ordnung exclusive:
\[
  \tfrac{1}{2}n^2\Dsum_{1}^{\nu}\frac{1}{s^2} = \frac{\pi^2}{12}n^2 - \tfrac{1}{2}n^{\frac{3}{2}},
\]
so erhält man schliesslich die Gleichung:
\[
  F(n) = \frac{\pi^2}{12}n^2,
\]
in welcher der Fehler die Ordnung $n\log n$ nicht überschreitet.

Bestimmt man mit Hülfe des eben gefundenen Ausdrucks den mittleren Werth von $f(n)$, so findet man für diesen mittleren Werth, nämlich für:
\[
  \frac{1}{s}\bigl(f(n+1) + \cdots + f(n+s)\bigr),
\]
\DWPage{II}{60}den asymptotischen Ausdruck:
\[
  \frac{\pi^2}{6}n,
\]
vorausgesetzt, dass man sich das gleichzeitige Wachsen von $s$ und $n$ so denke, dass dabei:
\[
  \frac{n}{s} \qquad \text{und} \qquad \frac{s}{\log n}
\]
jede endliche Grenze überschreiten. Dieses Resultat hat jedoch, wie leicht zu sehen, eine wesentlich andere Bedeutung als das am Ende von No.~3 gefundene. Während dort der Unterschied zwischen dem wahren mittleren Werth und seinem asymptotischen Ausdruck kleiner als jede gegebene Grösse wurde, gilt dies hier nur von dem Verhältniss dieses Unterschiedes zum wahren oder genäherten mittleren Werthe.

\par\Needspace{7\baselineskip}%
\DWSection{6.}

In den bisher behandelten Aufgaben, zu denen andere auf ganz ähnliche Weise zu lösende hinzuzufügen überflüssig scheint, hatte die näherungsweise zu bestimmende Function unmittelbar die Form der Reihe $(a)$. In anderen Fällen wird diese Function durch eine Gleichung gegeben, welche eine solche Reihe enthält, in deren allgemeinem Gliede die zu bestimmende Function vorkommt, so dass man also nur eine recurrirende Beziehung zwischen auf einander folgenden Werthen der Function kennt. Das einfachste Beispiel dieser Art bietet die Function $\varphi(n)$ dar, welche die Anzahl der in der Reihe $1, 2, \ldots, n$ enthaltenen relativen Primzahlen zu $n$ ausdrückt und welche in der Theorie der Zahlen eine so grosse Rolle spielt. Bekanntlich ist der Ausdruck für diese Function:
\[
  \varphi(n) = n\left(1-\frac{1}{a}\right)\left(1-\frac{1}{b}\right)\left(1-\frac{1}{c}\right)\cdots,
\]
wo $a, b, c, \ldots$ die verschiedenen in $n$ aufgehenden Primzahlen bezeichnen. Diese Formel ist jedoch für unsere Untersuchung nicht geeignet, und wir müssen für dieselbe einen anderen Ausgangspunkt wählen. Wir gehen von der bekannten Gleichung aus:
\[
  \Dsum \varphi(\delta) = n,
\]
in welcher sich das Summenzeichen auf sämmtliche Divisoren $\delta$ von $n$ bezieht. Addirt man diese Gleichung und die ähnlichen für $n-1, n-2, \ldots, 1$ geltenden, so wird auf der linken Seite das Glied $\varphi(s)$, in welchem $s\leqq n$ ist, \DWPage{II}{61}so oft vorkommen, als es in der Reihe $1, 2, \ldots, n$ Vielfache von $s$ giebt, d.~h.\ $\floor{\frac{n}{s}}$\,mal. Man erhält also:
\[
  \Dsum_{1}^{n}\floor{\frac{n}{s}}\varphi(s) = \tfrac{1}{2}n^2 + \tfrac{1}{2}n.
\]

Ehe wir weiter gehen, wollen wir einen Augenblick auf die Formel $(b)$ zurückkommen und die Bemerkung machen, dass es für manche Aufgaben, zu denen auch die in No.~5 behandelte gehört, eine Abkürzung gewährt, wenn die Umformung die ganze Reihe umfasst, obgleich dadurch der in anderen Fällen unentbehrliche Vortheil verloren geht, die Anzahl der Glieder auf eine niedrigere Ordnung zu bringen. Um die so modificirte Formel zu erhalten, erwäge man, dass der Werth $t$, wenn $t$ ganz allgemein eine der Zahlen $1, 2, 3, \ldots, n$ bedeutet, sich zwar nicht immer unter den Gliedern:
\[
  \floor{\frac{n}{1}},\quad \floor{\frac{n}{2}},\quad \ldots,\quad \floor{\frac{n}{s}},\quad \ldots,\quad \floor{\frac{n}{n}}
\]
finden wird, da diese Glieder im Anfange der Reihe sehr rasch abnehmen, dass es aber immer ein und nur ein Glied geben wird, welches nicht grösser\Sic{9} als $t$ ist, und auf welches ein anderes folgt, dessen Werth kleiner als $t$ ist. Der Zeiger $s$ dieses Gliedes muss, wie oben, die Ungleichheiten erfüllen:
\[
  \frac{n}{s} \geqq t, \qquad \frac{n}{s+1} < t,
\]
aus welchen folgt:
\[
  s = \floor{\frac{n}{t}}.
\]
Hiernach ist allgemein $\floor{\frac{n}{s}} = t$, von $s = \floor{\frac{n}{t+1}}$ excl.\ bis $s = \floor{\frac{n}{t}}$ incl., und die Summe aller Glieder, in denen $\floor{\frac{n}{s}}$ den Werth $t$ hat, ist gleich:
\[
  \left(\psi\floor{\frac{n}{t}} - \psi\floor{\frac{n}{t+1}}\right)t,
\]
welcher Ausdruck verschwindet und richtig bleibt, wenn keine solche Glieder existiren, d.~h.\ wenn $\floor{\frac{n}{t}} = \floor{\frac{n}{t+1}}$ wird. Vereinigt man die Werthe des Ausdrucks für $t = 1, 2, \ldots, n$ und bemerkt, dass für $t=n$ das Glied $\psi\floor{\frac{n}{t+1}}$ offenbar auf Null zu reduciren ist, so erhält man:
\begin{equation}
  \Dsum_{1}^{n}\floor{\frac{n}{s}}\varphi(s) = \Dsum_{1}^{n}\psi\floor{\frac{n}{s}},
  \tag{$c$}
\end{equation}
\DWPage{II}{62}und diese Umformung ist es, von welcher wir nun in unserer Aufgabe Gebrauch machen wollen. Unsere obige Gleichung wird mit Hülfe derselben:
\[
  \Dsum_{1}^{n}\psi\floor{\frac{n}{s}} = \tfrac{1}{2}n^2 + \tfrac{1}{2}n.
\]
Man übersieht bald, dass der asymptotische Ausdruck für $\psi(n)$ die Form $\alpha n^2$ haben wird, wo $\alpha$ eine Constante ist. Man könnte diese Constante in dem folgenden Beweise zunächst unbestimmt lassen, wo sich dann im Laufe der Entwickelung der Werth $\alpha = \frac{3}{\pi^2}$ herausstellen würde. Da jedoch dieser Werth ebenfalls leicht vorherzusehen ist, so werden wir der Kürze wegen sogleich den Ausdruck $\frac{3}{\pi^2}n^2$ betrachten. Wie auch die noch unbekannte Function $\psi(n)$ beschaffen sein möge, so können wir allgemein setzen:
\[
  \psi(n) = \frac{3}{\pi^2}n^2 + \zeta\chi(n),
\]
wo auch $\zeta$ von $n$ abhängt und die Function $\chi(n)$ beliebig und nur mit der Beschränkung gewählt werden soll, dass sie immer positiv bleibe, mit dem Argumente wachse und für den Werth $n=1$ desselben nicht verschwinde. Denkt man sich $\chi(n)$ auf die angegebene Weise gewählt und dann in unsere Gleichung für $n$ alle Werthe von $n=1$ bis $n=N$ eingesetzt, so werden die entsprechenden Werthe von $\zeta$ alle endlich sein. Es sei nun $A$ der grösste der so für $\zeta$ erhaltenen numerischen Werthe. Dies vorausgesetzt, bringen wir unsere Gleichung in die Form:
\[
  \psi(n) = -\Dsum_{2}^{n}\psi\floor{\frac{n}{s}} + \tfrac{1}{2}n^2 + \tfrac{1}{2}n
\]
und betrachten nun die Werthe von $n$, welche zwischen $n=N+1$ und $n=2N$ liegen. Da $\floor{\frac{n}{s}}$ in der Summe die Grenze $N$ nicht überschreitet, so sieht man, dass derjenige Theil unserer Summe, welcher aus dem Einsetzen des zweiten Gliedes des oben für $\psi(n)$ angenommenen Ausdrucks entsteht, numerisch kleiner ist als:
\[
  A\Dsum_{2}^{n}\chi\left(\frac{n}{s}\right).
\]
Der vom ersten Gliede herrührende Theil, nämlich:
\[
  \frac{3}{\pi^2}\Dsum_{2}^{n}\floor{\frac{n}{s}}^2,
\]
\DWPage{II}{63}geht, wenn man wieder $\floor{\frac{n}{s}} = \frac{n}{s} - \varepsilon$ setzt, über in:
\[
  \frac{3n^2}{\pi^2}\Dsum_{2}^{n}\frac{1}{s^2}
  - \frac{6n}{\pi^2}\Dsum_{2}^{n}\frac{\varepsilon}{s}
  + \frac{3}{\pi^2}\Dsum_{2}^{n}\varepsilon^2.
\]
Da nun:
\[
  \Dsum_{2}^{n}\frac{1}{s^2} = \frac{\pi^2}{6} - 1 + \tau,
\]
wo $\tau$ von der Ordnung $\frac{1}{n}$ ist, und die beiden anderen Summen resp.\ die Ordnung $\log n$ und $n$ nicht überschreiten können, so erhält man eine Gleichung:
\[
  \psi(n) = \frac{3}{\pi^2}n^2 + \xi,
\]
in welcher $\xi$ numerisch kleiner ist als:
\[
  Pn\log n + A\Dsum_{2}^{n}\chi\left(\frac{n}{s}\right),
\]
wo $P$ eine hinlänglich grosse von $N$ unabhängige Constante ist. Vergleicht man dieses von $n=N+1$ bis $n=2N$ geltende Resultat mit dem oben für $\psi(n)$ angenommenen Ausdruck:
\[
  \frac{3}{\pi^2}n^2 + \zeta\chi(n),
\]
so ergiebt sich, dass für dieses neue Intervall der grösste Zahlenwerth von $\zeta$ das Maximum der in dem genannten Intervall stattfindenden Werthe des Ausdrucks:
\[
  \frac{Pn\log n}{\chi(n)} + \frac{A}{\chi(n)}\Dsum_{2}^{n}\chi\left(\frac{n}{s}\right)
\]
nicht überschreitet. Giebt man jetzt der bisher unbestimmt gelassenen Function $\chi(n)$ die Form einer positiven Potenz $n^{\delta}$, so erhält man für den in $A$ multiplicirten Ausdruck:
\[
  \Dsum_{2}^{n}\frac{1}{s^{\delta}} < \Dsum_{2}^{\infty}\frac{1}{s^{\delta}} = q,
\]
und $\delta$ lässt sich so zwischen $1$ und $2$ wählen, dass die Constante $q$ ein ächter Bruch wird. Andererseits kann man $N$ so gross wählen, dass für $n\geqq N$:
\[
  \frac{Pn\log n}{n^{\delta}} < k
\]
wird, wo die Constante $k$ beliebig klein ist. Bezeichnet man mit $A'$ den grössten zwischen $n=N+1$ und $n=2N$ vorkommenden Zahlenwerth von $\zeta$, so hat man:
\[
  A' < Aq + k.
\]
\DWPage{II}{64}Da nun $k$ für ein wachsendes $N$ beliebig klein werden kann, $A$ nicht abnimmt, $q$ aber constant bleibt, so ist für ein hinlänglich grosses $N$:
\[
  A' < A,
\]
d.~h.\ das ursprünglich bis $n=N$ geltende Maximum $A$ gilt auch bis $2N$, aus demselben Grunde aber auch bis $4N, 8N, \ldots$, oder ganz allgemein.

Es ist also:
\[
  \psi(n) = \frac{3}{\pi^2}n^2
\]
mit einem Fehler, der die Ordnung $n^{\delta}$ nicht überschreiten kann, wo die Constante $\delta$ den durch die Gleichung:
\[
  \Dsum_{2}^{\infty}\frac{1}{s^{\gamma}} = 1
\]
gegebenen Werth $\gamma$, wenn auch noch so wenig, übersteigt. Für den mittleren Werth von $\varphi(n)$ ergiebt sich hiernach der Ausdruck:
\[
  \frac{6}{\pi^2}n,
\]
dessen Bedeutung aus Obigem klar ist.

\par\Needspace{7\baselineskip}%
\DWSection{7.}

Als letztes Beispiel wählen wir die Function $\varphi(n)$, welche die Anzahl aller möglichen Zerfällungen von $n$ in zwei Factoren ohne gemeinschaftlichen Theiler bezeichnet und bekanntlich die Potenz $2^{\varrho}$ zum Ausdruck hat, wenn man unter $\varrho$ die Anzahl der verschiedenen in $n$ aufgehenden Primzahlen versteht. Setzt man wieder:
\[
  \Dsum_{1}^{n}\varphi(s) = \psi(n),
\]
so wird $\psi(n)$ in einem einfachen Zusammenhang mit der in Art.~1 und 3 behandelten Function $F(n)$ stehen. $F(n)$ drückt nämlich offenbar die Anzahl der Zahlenpaare $x, y$ aus, welche der Bedingung $xy\leqq n$ genügen, während $\psi(n)$ die Anzahl der Paare der zu einander relativen Primzahlen $\xi, \eta$ bezeichnet, für welche ebenfalls $\xi\eta\leqq n$ ist. Theilt man nun die Paare $x, y$ in Gruppen, deren $s^{\text{te}}$ diejenigen Paare $x, y$ enthält, für welche $s$ der grösste gemeinschaftliche Theiler ist, so dass also, wenn $x=\xi s$, $y=\eta s$ gesetzt wird, $\xi$ und $\eta$ relative Primzahlen sind, und dividirt die Ungleichheit durch $s^2$, so kommt:
\[
  \xi\eta \leqq \frac{n}{s^2} \qquad \text{oder} \qquad \xi\eta \leqq \floor{\frac{n}{s^2}}.
\]
\DWPage{II}{65}Da nun auch umgekehrt je zwei relative Primzahlen $\xi, \eta$, welche dieser Bedingung entsprechen, durch Multiplication mit $s$ zwei Zahlen $x, y$ mit dem grössten gemeinschaftlichen Theiler $s$ ergeben, für welche $xy\leqq n$ ist, so folgt, dass die Anzahl der in der $s^{\text{ten}}$ Gruppe enthaltenen Paare durch $\psi\floor{\frac{n}{s^2}}$ ausgedrückt wird. Man erhält so die Gleichung:
\[
  \Dsum \psi\floor{\frac{n}{s^2}} = F(n) = n\log n + (2C-1)n,
\]
wo sich die Summe von $s=1$ bis $s=\floor{\sqrt{n}}$ erstreckt, und nach Obigem das vernachlässigte Glied die Ordnung $\sqrt{n}$ nicht überschreitet. Es ist hiernach leicht zu übersehen, dass der asymptotische Ausdruck für $\psi(n)$ die Form:
\[
  \alpha n\log n + \beta n
\]
haben wird, wo $\alpha$ und $\beta$ zwei noch zu bestimmende Constanten bezeichnen. Setzt man nämlich, wie im vorigen Artikel, in unserer Gleichung:
\[
  \psi(n) = \alpha n\log n + \beta n + \zeta n^{\delta},
\]
wählt $\alpha$ und $\beta$ so, dass sich die Glieder der Ordnung $n\log n$ und $n$ aufheben, nämlich:
\[
  \alpha = \frac{6}{\pi^2},\qquad
  \beta = \frac{6}{\pi^2}\left(\frac{12C'}{\pi^2} + 2C - 1\right),
\]
wo $C$ die frühere Bedeutung hat und $C' = \Dsum_{2}^{\infty}\frac{\log s}{s^2}$ ist, so findet man durch Schlüsse, welche den im vorigen Artikel entwickelten ganz analog sind, dass $\zeta$ für ein beliebig grosses $n$ unter einer festen Grenze bleibt, wenn nur $\delta > \tfrac{1}{2}\gamma$ ist, $\gamma$ in der obigen Bedeutung genommen. Aus dem so gefundenen Ausdruck für $\psi(n)$:
\[
  \alpha n\log n + \beta n
\]
folgt dann für $\varphi(n)$, in einem durch das eben Gesagte bestimmten Sinne, der mittlere Werth:
\[
  \frac{6}{\pi^2}\left(\log n + \frac{12C'}{\pi^2} + 2C\right).
\]

Mit der eben behandelten Frage hängt der im Art.~301 der \emph{Disquisitiones arithmeticae} gegebene mittlere Werth für die Anzahl der \emph{genera} zusammen, welche einer negativen Determinante $-n$ entsprechen. Der Ausdruck für die Anzahl der \emph{genera} ist nämlich nach bekannten Sätzen, den 5 Linearformen:
\[
  n = 8h,\qquad n = 8h+4,\qquad n = 4h+2,\qquad n = 4h+1,\qquad n = 4h+3
\]
\DWPage{II}{66}entsprechend:
\[
  \varphi(n),\qquad \tfrac{1}{2}\varphi(n),\qquad \tfrac{1}{2}\varphi(n),\qquad
  \varphi(n),\qquad \tfrac{1}{2}\varphi(n).
\]

Andererseits lässt sich durch nahe liegende, an die vorher angestellten Betrachtungen anzubringende Modificationen, deren Ausführung wir dem Leser überlassen, der genäherte Werth von $\psi(n)$ bestimmen, wenn $n$ eine vorgeschriebene Linearform hat, und die Summe $\Dsum \varphi(s) = \psi(n)$ nicht mehr über alle Zahlen $1, 2, \ldots, n$, sondern nur über die in dieser Reihe enthaltenen Zahlen dieser Form erstreckt wird, und dann daraus der mittlere Werth von $\varphi(n)$ ableiten. Man findet so für die oben angegebenen Linearformen:
\[
  n = 8h,\qquad n = 8h+4,\qquad n = 4h+2,\qquad n = 4h+1,\qquad n = 4h+3
\]
als mittleren Werth von $\varphi(n)$, wenn man zur Abkürzung:
\[
  \log n + \frac{12C'}{\pi^2} + 2C = \varDelta
\]
setzt:
\begin{gather*}
  \frac{8}{\pi^2}\left(\varDelta - \tfrac{8}{3}\log 2\right),\qquad
  \frac{8}{\pi^2}\left(\varDelta - \tfrac{2}{3}\log 2\right),\qquad
  \frac{8}{\pi^2}\left(\varDelta + \tfrac{1}{3}\log 2\right),\\[0.3em]
  \frac{4}{\pi^2}\left(\varDelta + \tfrac{4}{3}\log 2\right),\qquad
  \frac{4}{\pi^2}\left(\varDelta + \tfrac{4}{3}\log 2\right).
\end{gather*}
Nach Obigem ergeben diese Ausdrücke, resp.\ mit $1, \tfrac{1}{2}, \tfrac{1}{2}, 1, \tfrac{1}{2}$ multiplicirt, die mittleren Anzahlen der \emph{genera} der Determinante $-n$ für die vorher aufgezählten Linearformen, und da von je 8 aufeinander folgenden Zahlen resp.\ $1, 1, 2, 2, 2$ in diesen Formen enthalten sind, so ist die Summe unserer der Reihe nach mit:
\[
  1\cdot\tfrac{1}{8},\qquad \tfrac{1}{2}\cdot\tfrac{1}{8},\qquad \tfrac{1}{2}\cdot\tfrac{2}{8},\qquad
  1\cdot\tfrac{2}{8},\qquad \tfrac{1}{2}\cdot\tfrac{2}{8}
\]
multiplicirten Ausdrücke, d.~h.:
\[
  \frac{4}{\pi^2}\left(\varDelta - \tfrac{1}{6}\log 2\right),
\]
die gesuchte mittlere Anzahl der \emph{genera}, welche der Determinante $-n$ entsprechen, wenn diese allgemein, d.~h.\ nicht mehr auf eine besondere Linearform beschränkt, gedacht wird, was mit dem am angeführten Orte gegebenen Resultat übereinstimmt. Dass übrigens derselbe Ausdruck auch für die positive Determinante $n$ gilt, folgt leicht daraus, dass die den Linearformen $4h+1, 4h+3$ entsprechenden mittleren Werthe von $\varphi(n)$ zusammenfallen, und dass andererseits die bei den quadratischen Determinanten eintretenden Ausnahmen offenbar ohne Einfluss auf das Endresultat sind.
\DWRule

\DWHyph{german}%
\DWItemTitle{07_spherical_shell}{VII}{67}{Über einen neuen Ausdruck zur Bestimmung der Dichtigkeit einer unendlich dünnen Kugelschale, wenn der Werth des Potentials derselben in jedem Punkte ihrer Oberfläche gegeben ist.}{Von G.~Lejeune Dirichlet.\\ Abhandlungen der Königlich Preussischen Akademie der Wissenschaften von 1850, S.~99--116.}{Ueber die Dichtigkeit einer unendlich dünnen Kugelschale}

\begin{center}
\DWPage{II}{69}{\large\bfseries Über einen neuen Ausdruck zur Bestimmung der Dichtigkeit einer unendlich dünnen Kugelschale, wenn der Werth des Potentials derselben in jedem Punkte ihrer Oberfläche gegeben ist.\par}
\vspace{0.35em}
{\small [Gelesen in der Akademie der Wissenschaften am 28.~November 1850.\footnotemark]\par}
\end{center}
\footnotetext{Im Akademie-Bericht von 1850 wird auf S.~464 darüber mitgetheilt: \quotedblbase{}Hr.~Dirichlet hielt einen Vortrag über einen neuen Ausdruck der Massen-Vertheilung auf einer Kugelfläche, wenn das Potential in jedem Punkte der Fläche einen beliebig gegebenen Werth erhalten soll.\textquotedblleft{}\Sig{K.}}

Nach einem schönen, von \scn{Gauss} zuerst aufgestellten und bewiesenen Satze\footnote{Allgemeine Lehrsätze in Beziehung auf die im verkehrten Verhältnisse des Quadrats der Entfernung wirkenden Anziehungs- und Abstossungs-Kräfte von C.~F.~\scn{Gauss}.\footnotemark}\footnotetext{Gauss' Werke, Bd.~V, S.~195.\Sig{K.}} lässt sich jede Fläche mit einer unendlich dünnen Massenschicht belegen, deren Potential in jedem Punkte der Fläche einen beliebig gegebenen Werth erhält, vorausgesetzt dass dieser Werth im ganzen Umfange der Fläche sich nach der Stetigkeit ändere. Die wirkliche Ausmittelung aber der dies leistenden Massenvertheilung ist im gegenwärtigen Zustande der Wissenschaft nur für einige besondere Flächen ausführbar, zu welchen, wie \scn{Gauss} schon bemerkt hat, die ganze Kugelfläche gehört.

Bezeichnet $R$ den Kugelradius, $r$ die Entfernung jedes Punktes im Raume vom Mittelpunkte, $\theta$ den Winkel zwischen $r$ und einer festen Geraden und $\varphi$ den Flächenwinkel zwischen der durch diese und $r$ gelegten Ebene und einer festen Ebene, so kann man den auf der ganzen Fläche gegebenen durch $\theta$ und $\varphi$ ausgedrückten Potentialwerth $V$ nach den bekannten Kugelfunctionen entwickeln. Es sei:
\[
V = \Dsum X_n
\]
diese Entwickelung, wo sich das Summenzeichen von $n = 0$ bis $n = \infty$ \DWPage{II}{70}erstreckt, und:
\[
\varrho = \Dsum Y_n
\]
die ähnliche Entwickelung der zu bestimmenden Dichtigkeit $\varrho$. Mit Hülfe dieser letzteren lässt sich das Potential $v$ für jeden Punkt im Raume darstellen\footnote{Mécanique céleste. Livre III, No.~13.}. Von den beiden Ausdrücken desselben, von welchen der eine im inneren, der andere im äusseren Raume gilt und jeder zu unserem Zwecke genügt, ist der erstere:
\[
v = 4\pi R\Dsum \frac{1}{2n+1}\left(\frac{r}{R}\right)^n Y_n.
\]
Da dieser Ausdruck bis $r = R$ gültig bleibt, für welchen Fall $v$ in $V$ übergeht, und dieselbe Function nur \emph{einer} Entwickelung nach Kugelfunctionen fähig ist, so ergiebt die Vergleichung mit der ersten Reihe $Y_n = \frac{2n+1}{4\pi R} X_n$, und daher:
\[
\varrho = \frac{1}{4\pi R}\Dsum (2n+1) X_n.
\]

In einer früheren Abhandlung\footnote{Sur les séries dont le terme général dépend de deux angles, et qui servent à exprimer des fonctions arbitraires entre des limites données. \scn{Crelle}'s Journal Band XVII.\footnotemark}\footnotetext{Bd.~I, S.~283 dieser Ausgabe von G.~Lejeune Dirichlet's Werken.\Sig{K.}} ist gezeigt worden, dass jede für die ganze Kugelfläche, d.~h.\ von $\theta = 0$, $\varphi = 0$ bis $\theta = \pi$, $\varphi = 2\pi$, beliebig gegebene Function, wenn sie nur nirgends unendlich wird, convergirend nach Kugelfunctionen entwickelt werden kann. Die Convergenz der Reihe für $V$, welche den Ausgangspunkt der eben entwickelten Lösung bildet, ist daher unzweifelhaft. Anders verhält es sich aber mit der für die Dichtigkeit $\varrho$ angenommenen und dann durch Vergleichung mit jener bestimmten Reihe $\Dsum Y_n$. Da es mit der Existenz einer völlig bestimmten Massenvertheilung, welcher der gegebene Potentialwerth $V$ entspricht, verträglich ist, dass die Dichtigkeit in einzelnen Punkten oder Linien unendlich werde, so bleibt es für alle solche Fälle völlig ungewiss, ob die Reihe an allen Stellen, wo die Dichtigkeit endlich bleibt, ihre Convergenz behält und die Dichtigkeit wirklich darstellt. Es schien mir nicht uninteressant, diese Frage einer näheren Erörterung zu unterwerfen, wozu meine frühere Abhandlung die nöthigen Hülfsmittel darbot, um so mehr als sich von dieser Untersuchung eine Vereinfachung des eben für $\varrho$ gefundenen Ausdrucks erwarten liess. Dieser Ausdruck involvirt eine vierfache unendliche Operation, eine doppelte Summation und eine ebenfalls doppelte Integration. Dass die \DWPage{II}{71}letztere nicht aus dem Ausdrucke entfernt werden kann, leuchtet ein, da die Dichtigkeit für jeden Punkt von sämmtlichen im ganzen Umfange der Fläche bis auf die Stetigkeit als beliebig vorauszusetzenden Potentialwerthen abhängen muss. Dagegen hat sich ergeben, dass die Dichtigkeit immer ohne Reihen durch ein doppeltes Integral dargestellt werden kann, welches sogar in vielen Fällen auf ein einfaches zurückführbar ist.

\par\Needspace{7\baselineskip}%
\DWSection{1.}

Setzt man:
\[
V = f(\theta, \varphi),
\]
so hat man bekanntlich für das allgemeine Glied $X_n$:
\[
\frac{2n+1}{4\pi}\iint f(\theta', \varphi') P_n(\cos\omega)\sin\theta'\,d\theta'\,d\varphi',
\]
wo:
\[
\cos\omega = \cos\theta\cos\theta' + \sin\theta\sin\theta'\cos(\varphi - \varphi')
\]
gesetzt ist, $P_n(\cos\omega)$ den Coefficienten von $\alpha^n$ in dem entwickelten Radical:
\[
\frac{1}{\sqrt{1 - 2\alpha\cos\omega + \alpha^2}}
\]
bezeichnet und sich die doppelte Integration von:
\[
\theta' = 0, \qquad \varphi' = 0
\]
bis:
\[
\theta' = \pi, \qquad \varphi' = 2\pi
\]
erstreckt. Lässt man den Divisor $R$ weg oder, was dasselbe ist, setzt den Kugelradius der Einheit gleich, so wird das allgemeine Glied der $\varrho$ darstellenden Reihe:
\[
\frac{(2n+1)^2}{(4\pi)^2}\iint f(\theta', \varphi') P_n(\cos\omega)\sin\theta'\,d\theta'\,d\varphi'.
\]

Es wird offenbar genügen, diese Reihe für den Fall zu untersuchen, wo $\theta = 0$ gesetzt wird, d.~h.\ für den Pol $p$ der sphärischen Polarcoordinaten $\theta$, $\varphi$, da sich, wie in der früheren Abhandlung, das für den Punkt $p$ gefundene Resultat unmittelbar auf jeden anderen Punkt $m$ der Fläche übertragen lässt. Man hat dann:
\[
\cos\omega = \cos\theta',
\]
und $P_n(\cos\omega)$ wird von $\varphi'$ unabhängig. Setzt man:
\[
\frac{1}{2\pi}\int_0^{2\pi} f(\theta', \varphi')\,d\varphi' = F(\theta'),
\]
\DWPage{II}{72}so dass also $F(\theta')$ den mittleren Werth des Potentials $V$ auf dem von $p$ als Mittelpunkt mit dem sphärischen Radius $\theta'$ beschriebenen Kreise bedeutet, und schreibt $\gamma$ statt $\theta'$ zur Uebereinstimmung mit der Bezeichnung in der früheren Abhandlung, auf die wir uns häufig zu beziehen haben, so wird das allgemeine Glied:
\[
\frac{(2n+1)^2}{8\pi}\int_0^\pi F(\gamma) P_n(\cos\gamma)\sin\gamma\,d\gamma.
\]

Zerlegt man $(2n+1)^2$ in seine Bestandtheile $4n^2$, $4n$, $1$, so zerfällt das allgemeine Glied in drei andere und folglich die Reihe selbst in drei Partialreihen. Da die Convergenz der zweiten und dritten dieser Reihen schon in der früheren Abhandlung gezeigt worden ist, so haben wir es nur mit der ersten zu thun, deren allgemeines Glied:
\[
\frac{1}{2\pi} n^2 \int_0^\pi F(\gamma) P_n(\cos\gamma)\sin\gamma\,d\gamma.
\]

Nimmt man die Summe der $n+1$ ersten Glieder, drückt $P_n(\cos\gamma)$ nach Gleichung (3) der früheren Abhandlung\footnote{Bd.~I, S.~291 dieser Ausgabe von G.~Lejeune Dirichlet's Werken.\Sig{K.}} durch ein bestimmtes Integral aus und kehrt die Ordnung der beiden Integrationen um, so erhält man:
\[
\frac{1}{\pi^2}\int_0^\pi (\cos\psi + 4\cos 2\psi + \cdots + n^2\cos n\psi)\,\Pi(\psi)\,d\psi,
\]
wo wie früher:
\begin{gather*}
\Pi(\psi) = \sin\frac{1}{2}\psi \int_0^\psi F(\gamma)\sin\gamma\,\frac{d\gamma}{\Delta} + \cos\frac{1}{2}\psi \int_\psi^\pi F(\gamma)\sin\gamma\,\frac{d\gamma}{E},\\
\Delta = \sqrt{2(\cos\gamma - \cos\psi)}, \qquad E = \sqrt{2(\cos\psi - \cos\gamma)}
\end{gather*}
gesetzt ist. Da die in $\Pi(\psi)$ enthaltenen Integrale (nach \S.~3 der früheren Abhandlung) Functionen von $\psi$ sind, welche von $\psi = 0$ bis $\psi = \pi$ stetig bleiben, so kommt dieselbe Eigenschaft auch der Function $\Pi(\psi)$ zu.

Unsere gegenwärtige Untersuchung erfordert überdies die Discussion des Differentialquotienten $\Pi'(\psi)$, zu dessen Bildung, wegen der in den Integralen enthaltenen Nenner $\Delta$ und $E$, eine vorgängige Umformung durch theilweise Integration erforderlich ist. Berücksichtigt man, dass $F(\gamma)$, nach seinem Ursprunge aus dem stetigen Potentialwerthe $f(\theta, \varphi)$, selbst stetig ist, so ergiebt diese doppelte Operation:\DWPage{II}{73}
\begin{align*}
\Pi'(\psi) &= (F(0) - F(\pi))\sin\psi + \frac{1}{2}\cos\frac{1}{2}\psi \int_0^\psi F'(\gamma)\Delta\,d\gamma + \frac{1}{2}\sin\frac{1}{2}\psi \int_\psi^\pi F'(\gamma) E\,d\gamma \\
&\quad + \sin\frac{1}{2}\psi \sin\psi \int_0^\psi F'(\gamma)\frac{d\gamma}{\Delta} + \cos\frac{1}{2}\psi \sin\psi \int_\psi^\pi F'(\gamma)\frac{d\gamma}{E}.
\end{align*}
Wir machen nun die Annahme, dass $F'(\gamma)$ von $\gamma = 0$ bis $\gamma = \pi$ überall endlich bleibt. Alsdann werden sämmtliche Bestandtheile von $\Pi'(\psi)$, und also auch $\Pi'(\psi)$ selbst, von $\psi = 0$ bis $\psi = \pi$ endlich und stetig sein. Für die drei ersten Glieder ist dies einleuchtend, und hinsichtlich der beiden letzten überzeugt man sich durch Betrachtungen, welche den oben citirten ganz ähnlich sind, dass die in ihnen enthaltenen Integrale diese doppelte Eigenschaft so lange behalten, als im ersten $\psi < \pi$ und im zweiten $\psi > 0$ vorausgesetzt wird. Für $\psi = \pi$ und $\psi = 0$ können zwar diese Integrale beziehungsweise unendlich grosse Werthe erhalten, die aber, wie leicht zu sehen, resp.\ die Ordnung:
\[
\log\left(\frac{1}{\cos\frac{1}{2}\psi}\right) \qquad\text{und}\qquad \log\left(\frac{1}{\sin\frac{1}{2}\psi}\right)
\]
nicht überschreiten können, so dass die Glieder selbst Null werden.

Für das Folgende ist noch die Kenntniss der zweiten Derivirten $\Pi''(\psi)$ für den besonderen Werth $\psi = 0$ erforderlich. Bemerkt man, dass $\Pi'(0) = 0$ ist, so lässt sich der gesuchte Werth am leichtesten dadurch finden, dass man $\psi$ in dem Quotienten $\frac{1}{\psi}\Pi'(\psi)$ unendlich klein werden lässt. Man erhält so:
\[
\Pi''(0) = F(0) - F(\pi) + \frac{1}{2}\int_0^\pi F'(\gamma)\sin\frac{1}{2}\gamma\,d\gamma + \frac{1}{2}\int_0^\pi \frac{F'(\gamma)\,d\gamma}{\sin\frac{1}{2}\gamma},
\]
oder, wenn man das dritte Glied theilweise integrirt:
\[
\Pi''(0) = F(0) - \frac{1}{2} F(\pi) - \frac{1}{4}\int_0^\pi F(\gamma)\cos\frac{1}{2}\gamma\,d\gamma + \frac{1}{2}\int_0^\pi \frac{F'(\gamma)\,d\gamma}{\sin\frac{1}{2}\gamma}.
\]

Findet nun ausser der vorhin angenommenen Endlichkeit von $F'(\gamma)$ und der daraus folgenden Stetigkeit von $\Pi'(\psi)$ noch ein bestimmter endlicher Werth für $\Pi''(0)$ statt, oder, was dasselbe ist, hat das zweite Integral einen solchen Werth, so wird unsere Reihe immer convergiren und die Summe derselben leicht anzugeben sein. Setzt man nämlich zur Abkürzung:
\[
X(\psi) = \frac{\sin(2n+1)\frac{1}{2}\psi}{2\sin\frac{1}{2}\psi} = \frac{1}{2} + \cos\psi + \cos 2\psi + \cdots + \cos n\psi,
\]
\DWPage{II}{74}so wird obiger Ausdruck für die Summe der $n+1$ ersten Glieder:
\[
-\frac{1}{\pi^2}\int_0^\pi \Pi(\psi) X''(\psi)\,d\psi.
\]
Da das bei zweimaliger theilweiser Integration heraustretende Glied:
\[
\Pi(\psi) X'(\psi) - \Pi'(\psi) X(\psi)
\]
stetig ist und an beiden Grenzen verschwindet, so kommt durch diese Operation:
\[
-\frac{1}{\pi^2}\int_0^\pi \Pi''(\psi)\frac{\sin(2n+1)\frac{1}{2}\psi}{2\sin\frac{1}{2}\psi}\,d\psi,
\]
und dieser Ausdruck nähert sich nach einem bekannten Satze, selbst dann, wenn $\Pi''(\psi)$ für einen oder mehrere von Null verschiedene Werthe von $\psi$ unendlich wird, bei wachsendem $n$ der Grenze:
\begin{align*}
-\frac{1}{2\pi}\Pi''(0) &= -\frac{1}{2\pi} F(0) + \frac{1}{4\pi} F(\pi) + \frac{1}{8\pi}\int_0^\pi F(\gamma)\cos\frac{1}{2}\gamma\,d\gamma \\
&\quad - \frac{1}{4\pi}\int_0^\pi \frac{F'(\gamma)\,d\gamma}{\sin\frac{1}{2}\gamma}.
\end{align*}
Addirt man zu diesem Werthe die der beiden anderen Reihen, wie sie in der früheren Abhandlung gefunden worden, so erhält man für die Dichtigkeit in $p$:
\[
\varrho = \frac{1}{4\pi}\left[F(\pi) - \int_0^\pi \frac{F'(\gamma)}{\sin\frac{1}{2}\gamma}\,d\gamma\right].
\]

Es bliebe nun noch zu untersuchen, wie es sich mit der die Dichtigkeit ausdrückenden Reihe rücksichtlich ihrer Convergenz in dem Falle verhält, wo zwar das Integral:
\[
\int_0^\pi \frac{F'(\gamma)}{\sin\frac{1}{2}\gamma}\,d\gamma
\]
und also auch der eben gefundene Ausdruck für $\varrho$ einen bestimmten endlichen Werth behält, die Function $F'(\gamma)$ aber für einen oder mehrere von Null verschiedene Werthe von $\gamma$ unendlich wird. Die Bedingung für die Convergenz besteht alsdann nach Obigem lediglich darin, dass die aus $F'(\gamma)$ abgeleitete Function $\Pi'(\psi)$ von $\psi = 0$ bis $\psi = \pi$ endlich und stetig bleibe. Eine genauere Betrachtung der Bildungsweise von $\Pi'(\psi)$ ergiebt nun, dass, wenn das Unendlichwerden von $F'(\gamma)$ so erfolgt, dass für jeden Werth $c$, für den $F'(\gamma)$ einen unendlich grossen Werth erhält, $\sqrt{\varepsilon}\,F'(c \pm \varepsilon)$ für ein unendlich kleines $\varepsilon$ selbst unendlich klein wird, die Continuität von $\Pi'(\psi)$ ebenso stattfindet wie in dem vorhin untersuchten Falle einer überall endlichen Function $F'(\gamma)$ und mit ihr \DWPage{II}{75}die Convergenz der Reihe, welche die Dichtigkeit darstellt, dass hingegen im Allgemeinen Divergenz eintritt, wenn die eben ausgesprochene Bedingung nicht mehr erfüllt ist. Obgleich die Begründung des erwähnten Resultates keine wesentlichen Schwierigkeiten darbietet, so erfordert sie doch andererseits zu viel Raum und gewährt zu wenig Interesse, um dieselbe hier durchzuführen. Es genügt für den sicheren Gebrauch der Reihe, durch das Obige die Fälle zu kennen, in denen \emph{allein} die Convergenz der Reihe aufhören kann. Uebrigens wird sich weiter unten Gelegenheit finden, die in einem solchen Falle wirklich eintretende Divergenz an einem höchst einfachen Beispiele nachzuweisen.

\par\Needspace{7\baselineskip}%
\DWSection{2.}

Da die vorige Ableitung des für $\varrho$ gefundenen endlichen Ausdrucks ihre Gültigkeit verliert, wenn die Reihe zu convergiren aufhört, so bedarf es noch eines auf alle Fälle anwendbaren Beweises dieses Ausdrucks.

Nach einem bekannten Satze nähert sich der Differentialquotient $\frac{\partial v}{\partial r}$, wenn darin $\theta$ und $\varphi$ als constant, $r$ aber der Einheit sich nähernd gedacht werden, zwei verschiedenen Grenzen, je nachdem dabei immerfort $r < 1$ oder $r > 1$ vorausgesetzt wird. Nennt man diese Grenzwerthe beziehungsweise $K$ und $L$, so wird die Dichtigkeit im entsprechenden Punkte der Fläche durch die Gleichung:
\[
\varrho = \frac{1}{4\pi}(K - L)
\]
bestimmt. Zwischen den Grenzen $K$, $L$ und dem Potentialwerth $V$ auf der Fläche findet ein einfacher Zusammenhang statt, so dass man es nur mit der Ausmittelung eines der Grenzwerthe zu thun hat. Sind nämlich $v$ und $v_1$ die Potentialwerthe für zwei Punkte auf demselben Radiusvector, deren Entfernungen vom Mittelpunkt, $r$ und $r_1$, der Gleichung:
\[
r r_1 = 1
\]
genügen, so hat man, wie leicht ersichtlich:
\[
v_1 = \frac{1}{r_1} v
\]
und folglich:
\[
\frac{\partial v_1}{\partial r_1} = -\frac{1}{r_1^2} v + \frac{1}{r_1}\cdot\frac{\partial v}{\partial r}\cdot\frac{\partial r}{\partial r_1} = -\frac{1}{r_1^2} v - \frac{1}{r_1^3}\cdot\frac{\partial v}{\partial r}.
\]

\DWPage{II}{76}Man sieht also, dass:
\[
L = -V - K
\]
und:
\[
\varrho = \frac{1}{4\pi}(V + 2K)
\]
ist. Zur Bestimmung von $K$ bedarf es nur des für den inneren Raum geltenden Ausdrucks von $v$:
\[
v = \frac{(1 - r^2)}{4\pi}\iint \frac{f(\theta', \varphi')\sin\theta'\,d\theta'\,d\varphi'}{(1 - 2r\cos\omega + r^2)^{\frac{3}{2}}},
\]
welcher leicht ohne Reihenentwickelung bewiesen wird. Es genügt dazu die Bemerkung, dass der Ausdruck, wenn in demselben $r$ sich seiner oberen Grenze $1$ nähert, nach einem bekannten vielfach behandelten Satze in $f(\theta, \varphi) = V$ übergeht, und dass derselbe andererseits der zuerst von \scn{Laplace} für $v$ aufgestellten partiellen Differentialgleichung genügt, da:
\[
\frac{(1 - r^2)}{(1 - 2r\cos\omega + r^2)^{\frac{3}{2}}},
\]
als Function der Polarcoordinaten $r$, $\theta$, $\varphi$ betrachtet, ein particuläres Integral dieser Gleichung darstellt. Für den Fall, wo $\theta = 0$ ist, nimmt der Ausdruck, wenn wieder $\gamma$ statt $\theta'$ geschrieben und die frühere Bezeichnung beibehalten wird, die einfache Form an:
\[
v = \frac{1}{2}(1 - r^2)\int_0^\pi \frac{F(\gamma)\sin\gamma\,d\gamma}{(1 - 2r\cos\gamma + r^2)^{\frac{3}{2}}}.
\]
Differentiirte man den Ausdruck in dieser Gestalt, so würde sich der Grenzwerth von $\frac{\partial v}{\partial r}$ schwer bestimmen lassen, und es ist zweckmässig, vorher eine theilweise Integration mit demselben vorzunehmen. Man erhält so:
\[
2v = \left(\frac{1}{r} + 1\right) F(0) - \left(\frac{1}{r} - 1\right) F(\pi) + \left(\frac{1}{r} - r\right)\int_0^\pi \frac{F'(\gamma)\,d\gamma}{(1 - 2r\cos\gamma + r^2)^{\frac{1}{2}}},
\]
wo jetzt der Uebergang zur Grenze nach vorher geschehener Differentiation keine Schwierigkeiten mehr darbietet und das Resultat ergiebt:
\[
K = -\frac{1}{2} F(0) + \frac{1}{2} F(\pi) - \frac{1}{2}\int_0^\pi \frac{F'(\gamma)}{\sin\frac{1}{2}\gamma}\,d\gamma.
\]
Hieraus folgt mit Berücksichtigung, dass für den Punkt $p$:
\[
V = F(0)
\]
\DWPage{II}{77}ist, die Gleichung:
\[
\varrho = \frac{1}{4\pi}\left[F(\pi) - \int_0^\pi \frac{F'(\gamma)}{\sin\frac{1}{2}\gamma}\,d\gamma\right],
\]
welche mit der aus der Reihe abgeleiteten übereinstimmt.

\par\Needspace{7\baselineskip}%
\DWSection{3.}

Wird das Resultat, welches für den $\theta = 0$ entsprechenden Punkt gefunden worden ist, auf einen beliebigen Punkt $m$ übertragen, so ergiebt sich zur Bestimmung der Dichtigkeit die folgende allgemeine Regel.

Man suche durch eine erste Integration für den von $m$ als Mittelpunkt mit dem beliebigen sphärischen Radius $\lambda$ auf der Fläche beschriebenen Kreis den mittleren Werth des gegebenen Potentials $V$. Bezeichnet man diesen mit $\varphi(\lambda)$, so wird die gesuchte Dichtigkeit $\varrho$ durch die Gleichung gegeben:
\[
\varrho = \frac{1}{4\pi}\left[\varphi(\pi) - \int_0^\pi \frac{\varphi'(\lambda)}{\sin\frac{1}{2}\lambda}\,d\lambda\right].
\]

Man kann noch bemerken, dass, nach der Bedeutung der Function $\varphi(\lambda)$, der besondere Werth $\varphi(\pi)$ den Potentialwerth für den Gegenpunkt des Punktes $m$ bezeichnet, und es bedarf kaum der Erwähnung, dass die Function $\varphi(\lambda)$ für jeden Punkt $m$ eine andere sein, oder mit anderen Worten, dass $\varphi(\lambda)$ ausser $\lambda$ noch die beiden Grössen enthalten wird, durch welche die Lage von $m$ auf der Fläche bestimmt wird.

Dagegen ist es vielleicht nicht überflüssig, einem Irrthum vorzubeugen, welcher bei unaufmerksamer Betrachtung des eben ausgesprochenen Resultats leicht entstehen kann. Man ist auf den ersten Blick wegen des unter dem Integralzeichen vorkommenden, an der unteren Grenze verschwindenden Divisors versucht zu vermuthen, dass das Integral nur für besondere Lagen des Punktes $m$ endlich bleibt, im Allgemeinen aber unendlich wird, während gerade das umgekehrte Verhältniss stattfindet. Zunächst ist in Folge der Stetigkeit von $\varphi(\lambda)$ leicht einzusehen, dass der Theil des Integrals, welcher sich von einem noch so kleinen positiven Werthe $\delta$ bis zur oberen Grenze $\pi$ erstreckt, immer bestimmt und endlich bleibt, wie oft auch $\varphi'(\lambda)$ selbst in diesem Intervalle unendlich werde. Dass aber auch für den von $0$ bis $\delta$ sich erstreckenden Theil \DWPage{II}{78}des Integrals, singuläre Fälle ausgenommen, dasselbe gilt, hat seinen Grund darin, dass $\varphi'(\lambda)$ für kleine Werthe von $\lambda$ im Allgemeinen wie der Nenner von der ersten Ordnung ist. Stellt man den Potentialwerth $V$ als Function $\chi(\lambda, \psi)$ der sphärischen Polarcoordinaten $\lambda$, $\psi$ dar, deren Pol der Punkt $m$ ist, wo dann:
\[
\varphi(\lambda) = \frac{1}{2\pi}\int_0^{2\pi} \chi(\lambda, \psi)\,d\psi
\]
wird, so tritt die erwähnte Eigenschaft nur deshalb nicht hervor, weil die Function $\chi(\lambda, \psi)$ keine beliebige ist sondern die besonderen Bedingungen erfüllen muss, in Bezug auf $\psi$ periodisch zu sein und für $\lambda = 0$ von $\psi$ unabhängig zu werden. Man überzeugt sich dagegen sogleich von dem vorhin Behaupteten, wenn man die Kugelfläche auf eine beliebige Ebene projicirt, deren Punkte auf zwei rechtwinklige Axen der $t$ und $u$ bezogen sind, und dann $V$ für jeden Punkt durch die Coordinaten $t$, $u$ seiner Projection ausdrückt. Es hat diese Darstellungsweise allerdings den Uebelstand, dass man, um die ganze Fläche zu umfassen, zwei Functionen von $t$ und $u$ zu betrachten hat; dieser Uebelstand fällt aber für unseren Zweck weg, der nur die Berücksichtigung eines beliebig kleinen, den Punkt $m$ einschliessenden Flächenstücks erfordert. Nimmt man die an $m$ gelegte Tangentialebene zur Projectionsebene, $m$ zum Anfangspunkt der Coordinaten und setzt $V = \chi(t, u)$, so hat diese neue Function keine andere Bedingung als die der Stetigkeit zu erfüllen. Da nun offenbar:
\[
t = \sin\lambda\cos\psi, \qquad u = \sin\lambda\sin\psi
\]
angenommen werden kann, so erhält $\varphi(\lambda)$ die Form:
\[
\varphi(\lambda) = \frac{1}{2\pi}\int_0^{2\pi} \chi(\sin\lambda\cos\psi, \sin\lambda\sin\psi)\,d\psi,
\]
in welcher das Stattfinden der oben erwähnten Eigenschaft einleuchtet, wenn anders die Differentialquotienten von $\chi(t, u)$ bis zur zweiten Ordnung incl.\ für den Fall, wo gleichzeitig $t = 0$ und $u = 0$ ist, bestimmte endliche Werthe behalten. Übrigens ist es für die Endlichkeit von $\varrho$ nicht einmal erforderlich, dass $\varphi'(\lambda)$ für kleine Werthe der Veränderlichen von der ersten Ordnung sei; es genügt, dass die Ordnung von $\varphi'(\lambda)$ mit der irgend einer positiven Potenz von $\lambda$ übereinstimme.

Ähnlich wie mit dem Unendlichwerden von $\varrho$ und der daraus folgenden Divergenz der Reihe verhält es sich mit dem Falle, wo die Reihe bei endlich \DWPage{II}{79}bleibender Dichtigkeit zu convergiren aufhört. Dieser Fall hat sogar noch weniger Umfang als der eben besprochene, wie man sich bei näherer Erwägung der Bedingungen, von denen er abhängt, sehr leicht überzeugen wird.

\par\Needspace{7\baselineskip}%
\DWSection{4.}

Um das wirkliche Stattfinden der Divergenz der Reihe für $\varrho$ in den oben bezeichneten Ausnahmefällen durch ein einfaches Beispiel zu erläutern, machen wir die Voraussetzung, dass der Potentialwerth $V$ den Winkel $\varphi$ nicht enthält und durch $f(\theta)$ dargestellt wird. Es tritt dann bekanntlich eine einfachere Form für die Kugelfunctionreihen\Sic{10} ein, und man hat:
\[
V = \frac{1}{2}\Dsum (2n+1) A_n P_n(\cos\theta) \quad\text{und}\quad \varrho = \frac{1}{8\pi}\Dsum (2n+1)^2 A_n P_n(\cos\theta),
\]
wo der allgemeine Coefficient $A_n$ durch die Gleichung:
\[
A_n = \int_0^\pi f(\theta) P_n(\cos\theta)\sin\theta\,d\theta
\]
gegeben wird. Setzt man:
\[
f(\theta) = \sqrt{\cos\theta},
\]
so lange $\theta < \frac{1}{2}\pi$, und:
\[
f(\theta) = 0,
\]
wenn $\theta$ zwischen $\frac{1}{2}\pi$ und $\pi$ liegt, so wird der Forderung der Continuität genügt, und man hat das Integral:
\[
A_n = \int_0^{\frac{1}{2}\pi} P_n(\cos\theta)\sqrt{\cos\theta}\sin\theta\,d\theta
\]
zu bestimmen. Da die Ausmittelung desselben mit Hülfe der bekannten Ausdrücke für $P_n(\cos\theta)$ das Resultat nicht unmittelbar in der einfachsten Form ergiebt, so ist der folgende Weg vorzuziehen.

In Folge der Gleichung:
\[
\Dsum P_n(\cos\theta)\alpha^n = \frac{1}{\sqrt{1 - 2\alpha\cos\theta + \alpha^2}}
\]
ist das gesuchte Integral der Coefficient von $\alpha^n$ in dem entwickelten Ausdrucke:
\[
\int_0^{\frac{1}{2}\pi} \frac{\sqrt{\cos\theta}\sin\theta\,d\theta}{\sqrt{1 - 2\alpha\cos\theta + \alpha^2}},
\]
in welchem der ächte Bruch $\alpha$ als positiv betrachtet werden kann. Durch die \DWPage{II}{80}Substitution $t = \sqrt{\cos\theta}$ und Ausführung der Integration erhält man:
\[
2\int_0^1 \frac{t^2\,dt}{\sqrt{1 - 2\alpha t^2 + \alpha^2}} = \sqrt{\frac{1}{8\alpha^3}}\left((1 + \alpha^2)\arcsin\sqrt{\frac{2\alpha}{1 + \alpha^2}} - (1 - \alpha)\sqrt{2\alpha}\right).
\]
Setzt man zur Erleichterung der Entwickelung:
\[
z = \arcsin\sqrt{\frac{2\alpha}{1 + \alpha^2}}
\]
und differentiirt, so kommt:
\[
\frac{dz}{d\alpha} = \frac{1 + \alpha}{1 + \alpha^2}\sqrt{\frac{1}{2\alpha}} = \frac{1}{\sqrt{2}}\left(\alpha^{-\frac{1}{2}} + \alpha^{\frac{1}{2}} - \alpha^{\frac{3}{2}} - \alpha^{\frac{5}{2}} + \cdots\right),
\]
und wenn man integrirt und bemerkt, dass $z$ mit $\alpha$ verschwindet:
\[
\arcsin\sqrt{\frac{2\alpha}{1 + \alpha^2}} = \sqrt{2}\left(\alpha^{\frac{1}{2}} + \frac{1}{3}\alpha^{\frac{3}{2}} - \frac{1}{5}\alpha^{\frac{5}{2}} - \frac{1}{7}\alpha^{\frac{7}{2}} + \cdots\right).
\]
Setzt man ein, so erhält man für die gesuchte Entwickelung:
\[
-\frac{1}{2}\left(\left(\frac{1}{-1} - \frac{1}{3}\right) - \left(\frac{1}{1} - \frac{1}{5}\right)\alpha - \left(\frac{1}{3} - \frac{1}{7}\right)\alpha^2 + \left(\frac{1}{5} - \frac{1}{9}\right)\alpha^3 + \cdots\right),
\]
wo die Vorzeichen innerhalb der Klammer die viergliedrige Periode:
\[
+\; -\; -\; +
\]
bilden, welche durch $(-1)^{\frac{1}{2}n(n+1)}$ dargestellt werden kann. Es ist also:
\[
A_n = -(-1)^{\frac{1}{2}n(n+1)}\frac{2}{(2n - 1)(2n + 3)},
\]
und obige Reihen erhalten die Form:
\begin{align*}
V &= -\Dsum (-1)^{\frac{1}{2}n(n+1)}\frac{2n + 1}{(2n - 1)(2n + 3)} P_n(\cos\theta),\\
\varrho &= -\frac{1}{4\pi}\Dsum (-1)^{\frac{1}{2}n(n+1)}\frac{(2n + 1)^2}{(2n - 1)(2n + 3)} P_n(\cos\theta).
\end{align*}

Nach dem im vorigen Artikel Bemerkten sieht man in unserem Falle ohne Schwierigkeit, dass der Differentialquotient $\varphi'(\lambda)$ nur dann, und zwar für $\lambda = \frac{1}{2}\pi$, so unendlich wird, dass die am Ende von Art.~1 ausgesprochene Bedingung nicht erfüllt ist, wenn der Punkt $m$ dem Werthe $\theta = 0$ oder $\theta = \pi$ entspricht, in welchen Fällen jedoch $\varphi'(\lambda)$ für kleine Werthe von $\lambda$ die Ordnung $\lambda$ und also $\varrho$ einen bestimmten endlichen Werth behält, so wie auch dass die Dichtigkeit nur am Äquator oder für $\theta = \frac{1}{2}\pi$ unendlich wird, indem alsdann $\varphi'(\lambda)$ für ein kleines $\lambda$ von der Ordnung $\lambda^{-\frac{1}{2}}$ ist. In diesen drei Fällen wird also die Reihe \DWPage{II}{81}zu convergiren aufhören, wovon man sich sogleich überzeugt, wenn man berücksichtigt, dass $P_n(\cos\theta)$ für $\theta = 0$ und $\theta = \pi$ beziehungsweise die Werthe $1$ und $(-1)^n$ hat, für $\theta = \frac{1}{2}\pi$ aber, wenn $n$ ungerade ist, verschwindet und, wenn $n$ gerade ist, dem Ausdrucke:
\[
\frac{1\cdot 3\cdot 5\cdots(n - 1)}{2\cdot 4\cdot 6\cdots n}(-1)^{\frac{1}{2}n}
\]
gleich wird, welcher bekanntlich für grosse Werthe von $n$ von der Ordnung $n^{-\frac{1}{2}}$ ist.

In den beiden ersten Fällen, wo $\varrho$ einen bestimmten endlichen Werth behält, hat die Reihe den Charakter einer oscillirenden, indem ihre Glieder, von denen unter je vier auf einander folgenden zwei das positive und zwei das negative Zeichen haben, sich der Einheit als Grenze nähern, während im dritten Falle alle Glieder dasselbe Vorzeichen erhalten und eine unendlich grosse Summe ergeben.

\par\Needspace{7\baselineskip}%
\DWSection{5.}

Obgleich die Methode, durch welche wir vorhin den Coefficienten $A_n$ bestimmt haben, nicht mehr anwendbar ist, wenn man, unter Beibehaltung der Voraussetzung $f(\theta) = 0$ für den zweiten Theil des Intervalls, im ersten $f(\theta) = \cos^k\theta$ annimmt, wo $k$ eine beliebige positive Constante bezeichnet, so lässt die höchst einfache Form des für den besonderen Werth $k = \frac{1}{2}$ gefundenen Resultats etwas Ähnliches für den allgemeineren Fall erwarten. Da der einfachste Ausdruck von $A_n$ jedoch etwas versteckt ist, so wollen wir uns einen Augenblick bei dessen Ausmittelung aufhalten. \scn{Poisson}, welcher in einer seiner Abhandlungen\footnote{Connaissance des temps pour l'an 1829.} die eben definirte Function als Beispiel der Entwickelung nach Kugelfunctionen gewählt hat, lässt dem Coefficienten $A_n$ die Form:
\begin{multline*}
\frac{1\cdot 3\cdots(2n - 1)}{1\cdot 2\cdots n}\cdot\left(\frac{1}{k + n + 1} - \frac{n(n - 1)}{2(2n - 1)}\cdot\frac{1}{k + n - 1}\right.\\
\left.{}+ \frac{n(n - 1)(n - 2)(n - 3)}{2\cdot 4\cdot(2n - 1)(2n - 3)}\cdot\frac{1}{k + n - 3} - \cdots\right),
\end{multline*}
in welcher sich derselbe unmittelbar darstellt, wenn man bei der Entwickelung den gewöhnlichen Ausdruck von $P_n(\cos\theta)$ zu Grunde legt, ohne die grosse Vereinfachung zu bemerken, deren diese Form fähig ist, und welche man in der That nicht leicht vermuthet, wenn man nicht durch einen besonderen Fall, wie der obige, darauf aufmerksam gemacht wird. Zu dem einfachsten Ausdruck für $A_n$ führt der folgende sehr kurze, wenn auch nicht elementare Weg.

\DWPage{II}{82}Da nach \S.~1 der früheren Abhandlung\footnote{Bd.~I, S.~292--294 dieser Ausgabe von G.~Lejeune Dirichlet's Werken.\Sig{K.}} die beiden Integrale:
\[
\frac{2}{\pi}\int_0^\gamma \frac{\cos n\psi\cos\frac{1}{2}\psi}{\sqrt{2(\cos\psi - \cos\gamma)}}\,d\psi, \qquad -\frac{2}{\pi}\int_0^\gamma \frac{\sin n\psi\sin\frac{1}{2}\psi}{\sqrt{2(\cos\psi - \cos\gamma)}}\,d\psi
\]
resp.\ den Coefficienten von $\alpha^n$ in den Entwickelungen von:
\[
\frac{1}{2} + \frac{1}{2}\frac{1 + \alpha}{\sqrt{1 - 2\alpha\cos\gamma + \alpha^2}}, \qquad -\frac{1}{2} + \frac{1}{2}\frac{1 - \alpha}{\sqrt{1 - 2\alpha\cos\gamma + \alpha^2}}
\]
gleich sind, so erhält man durch Addition:
\[
P_n(\cos\gamma) = \frac{2}{\pi}\int_0^\gamma \frac{\cos\left(n + \frac{1}{2}\right)\psi}{\sqrt{2(\cos\psi - \cos\gamma)}}\,d\psi.
\]
Wird diese Gleichung mit $\cos^k\gamma\sin\gamma\,d\gamma$ multiplicirt, alsdann von $\gamma = 0$ bis $\gamma = \frac{1}{2}\pi$ integrirt, und die Ordnung der Integrationen auf der zweiten Seite umgekehrt, so ergiebt sich:
\[
A_n = \frac{2}{\pi}\int_0^{\frac{1}{2}\pi} d\psi\,\cos\left(n + \frac{1}{2}\right)\psi \int_\psi^{\frac{1}{2}\pi} \frac{\cos^k\gamma\sin\gamma}{\sqrt{2(\cos\psi - \cos\gamma)}}\,d\gamma,
\]
oder, wenn man für $\gamma$ durch die Gleichung $\cos\gamma = t\cos\psi$ eine neue Veränderliche $t$ einführt, wodurch sich die beiden Integrationen von einander trennen:
\[
A_n = \frac{\sqrt{2}}{\pi}\int_0^1 \frac{t^k}{\sqrt{1 - t}}\,dt \cdot \int_0^{\frac{1}{2}\pi} \cos^{k+\frac{1}{2}}\psi\cos\left(n + \frac{1}{2}\right)\psi\,d\psi.
\]
Nun ist nach einer bekannten Formel:
\[
\int_0^{\frac{1}{2}\pi} \cos^{p-1}\psi\cos q\psi\,d\psi = \frac{\Gamma(p)}{\Gamma\left(\frac{1}{2}(1 + p + q)\right)\Gamma\left(\frac{1}{2}(1 + p - q)\right)}\cdot\frac{\pi}{2^p},
\]
in welcher die Constante $p$ positiv sein muss und die Transcendente $\Gamma(l)$, wenn das Argument $l$ negativ wird, nach der Relation $\Gamma(l + 1) = l\Gamma(l)$, oder, was dasselbe ist, nach der von \scn{Gauss} gegebenen Definition zu verstehen ist, welche positive und negative Argumente gleichmässig umfasst. Vermittelst dieser Formel und der bekannten Darstellung eines \scn{Eulerschen} Integrals der ersten Gattung \DWPage{II}{83}durch drei der zweiten, wird unsere Gleichung:
\[
A_n = \frac{\Gamma(k + 1)}{\Gamma\left(\frac{1}{2}(k + n - 3)\right)\Sic{11}\Gamma\left(\frac{1}{2}(k - n + 2)\right)}\cdot\frac{\sqrt{\pi}}{2^{k+1}}
\]
oder:
\begin{multline*}
A_n = \frac{k(k - 1)(k - 2)\cdots(k - n + 1)}{\frac{1}{2}(k + n + 1)\cdot\left(\frac{1}{2}(k + n + 1) - 1\right)\cdots\left(\frac{1}{2}(k + n + 1) - n\right)}\\
{}\cdot\frac{\Gamma(k - n + 1)}{\Gamma\left(\frac{1}{2}(k - n + 1)\right)\Gamma\left(\frac{1}{2}(k - n + 2)\right)}\cdot\frac{\sqrt{\pi}}{2^{k+1}},
\end{multline*}
und wenn man für den zweiten Factor seinen bekannten Werth $2^{k-n}\pi^{-\frac{1}{2}}$ setzt:
\[
A_n = \frac{k(k - 1)(k - 2)\cdots(k - n + 1)}{(k + n + 1)(k + n - 1)(k + n - 3)\cdots(k - n + 1)},
\]
wo die Factoren im Nenner um zwei Einheiten abnehmen.

Es bedarf kaum der Erwähnung, dass dieser einfache Ausdruck mit der grössten Leichtigkeit verificirt werden kann. Man darf denselben z.~B.\ nur in Partialbrüche zerlegen, um die Übereinstimmung mit dem oben erwähnten zu erkennen. Will man letzteren zu dieser Verification nicht benutzen, so kann man sich dazu der Gleichung:
\[
(n + 1) A_{n+1, k} = (2n + 1) A_{n, k+1} - n A_{n-1, k}
\]
bedienen, die unmittelbar aus der Relation folgt, welche zwischen je drei aufeinander folgenden der Entwickelungscoefficienten $P_n(\cos\gamma)$ stattfindet.

Um den gefundenen Ausdruck noch weiter zu vereinfachen, hat man zu unterscheiden, ob $n$ gerade oder ungerade ist, und erhält beziehungsweise:
\[
A_n = \frac{k(k - 2)\cdots(k - n + 2)}{(k + 1)(k + 3)\cdots(k + n + 1)}, \qquad A_n = \frac{(k - 1)(k - 3)\cdots(k - n + 2)}{(k + 2)(k + 4)\cdots(k + n + 1)}.
\]
Mit Hülfe dieser Ausdrücke und der bekannten Formeln, welche die genäherten Werthe von Facultäten sehr grosser Factorenanzahl ergeben, kann man sich leicht überzeugen, dass der oben speciell untersuchte Fall $k = \frac{1}{2}$ hinsichtlich der bei $\theta = 0$ und $\theta = \pi$ stattfindenden Divergenz der Reihe gerade der Grenzfall ist, und dass die Divergenz aufhört, sobald $k > \frac{1}{2}$ ist. Anders verhält es sich dagegen mit dem Werthe $\theta = \frac{1}{2}\pi$; an dieser Stelle besteht die Divergenz und der unendlich grosse Werth der Dichtigkeit so lange fort, als nicht $k > 1$ angenommen wird.

\par\Needspace{7\baselineskip}%
\DWPage{II}{84}\DWSection{6.}

Wir wollen nun noch von dem für die Dichtigkeit gefundenen endlichen Ausdruck eine Anwendung auf einen speciellen Fall machen. Wird wieder $V$ als eine blosse Function von $\theta$ betrachtet, die wir in die Form $f(\cos\theta)$ bringen können, so wird auch $\varrho$ nur von der sphärischen Entfernung $\theta$ des Punktes $m$ vom Pol $p$ abhängen. Auf dem von $m$ als Mittelpunkt mit dem sphärischen Radius $\lambda$ beschriebenen Kreise ist dann in Folge der Grundformel der Trigonometrie:
\[
V = f(\cos\theta\cos\lambda + \sin\theta\sin\lambda\cos\psi),
\]
wo $\psi$ den Winkel zwischen einem beliebigen Radius $\lambda$ und dem von $m$ nach $p$ gerichteten bezeichnet. Da dieser Ausdruck für $\psi$ und $-\psi$ denselben Werth hat, so kann man das den mittleren Werth $\varphi(\lambda)$ ausdrückende Integral von $\psi = 0$ bis $\psi = \pi$ nehmen und dann verdoppeln. Man erhält so:
\[
\varphi(\lambda) = \frac{1}{\pi}\int_0^\pi f(\cos\theta\cos\lambda + \sin\theta\sin\lambda\cos\psi)\,d\psi.
\]
So oft sich $\varphi'(\lambda)$ ohne Integralzeichen darstellen lässt, was namentlich der Fall ist, wenn $f(z)$ oder noch allgemeiner $f'(z)$ eine rationale Function von $z$ ist, mag nun die Form dieser Function für das ganze Intervall zwischen $z = -1$ und $z = +1$ dieselbe bleiben oder sich stellenweise so ändern, dass die Stetigkeit nicht verletzt wird, wird $\varrho$ auf ein einfaches Integral zurückgeführt oder selbst ohne Integralzeichen ausgedrückt werden können\footnote{Im allgemeinen Falle, wo $V$ beide Winkel $\theta$, $\varphi$ enthält, findet die Zurückführung von $\varrho$ auf eine einfache Quadratur immer statt, wenn man, $x = \cos\theta$, $y = \sin\theta\cos\varphi$, $z = \sin\theta\sin\varphi$ setzend, $V$ durch eine Function $f(x, y, z)$ der Grössen $x, y, z$ darstellen kann, deren drei Differentialquotienten erster Ordnung rationale, ganze oder gebrochene Functionen von $x, y, z$ sind, wobei wieder die Form von $f(x, y, z)$ in verschiedenen Theilen der Fläche eine andere sein kann, was ein durch seinen grossen Umfang bemerkenswerthes Resultat ist.}.

Wir behandeln unter den hierher gehörigen Fällen nur den, wo:
\[
f(\cos\theta) = \cos\theta,
\]
so lange $\theta < \frac{1}{2}\pi$, und:
\[
f(\cos\theta) = 0,
\]
wenn $\theta > \frac{1}{2}\pi$ angenommen wird. Das Integral wird sich dann nur über den \DWPage{II}{85}Theil des Intervalls zwischen $\psi = 0$ und $\psi = \pi$ erstrecken, innerhalb dessen:
\[
\cos\theta\cos\lambda + \sin\theta\sin\lambda\cos\psi
\]
positive Werthe erhält. Setzt man $\theta < \frac{1}{2}\pi$ voraus, auf welchen Fall der, wo $\theta > \frac{1}{2}\pi$ ist, leicht zurückgeführt wird, so findet man durch eine einfache Discussion des vorigen Ausdrucks, dass, so lange $\lambda$ unter $\frac{1}{2}\pi - \theta$ liegt, das Integral von $\psi = 0$ bis $\psi = \pi$ zu nehmen ist, dass für die Werthe von $\lambda$, welche zwischen $\frac{1}{2}\pi - \theta$ und $\frac{1}{2}\pi + \theta$ liegen, die Grenzen des Integrals $0$ und der durch die Gleichung:
\[
\cos\theta\cos\lambda + \sin\theta\sin\lambda\cos\psi_1 = 0
\]
bestimmte, zwischen $0$ und $\pi$ liegende Winkel $\psi_1$ sind, und dass endlich für $\lambda > \frac{1}{2}\pi + \theta$ das Integral verschwindet, indem der obige Ausdruck immerfort negativ ist. Die Function $\varphi(\lambda)$ ist also nach den drei eben unterschiedenen Intervallen:
\[
\cos\theta\cos\lambda, \qquad \frac{1}{\pi}\int_0^{\psi_1} (\cos\theta\cos\lambda + \sin\theta\sin\lambda\cos\psi)\,d\psi, \qquad 0,
\]
wo im zweiten Falle die Ausführung der Integration zur Abkürzung der Rechnung bis nach der Differentiation aufgeschoben ist. Bei dieser verschwindet das von der Veränderlichkeit der oberen Grenze $\psi_1$ herrührende Glied in Folge der $\psi_1$ bestimmenden Gleichung, und man erhält für $\varphi'(\lambda)$ die drei Ausdrücke:
\[
-\cos\theta\sin\lambda, \qquad \frac{1}{\pi}(-\psi_1\cos\theta\sin\lambda + \sin\psi_1\sin\theta\cos\lambda), \qquad 0,
\]
an welchen man sich im Vorbeigehen überzeugen kann, dass, wenigstens so lange $m$ auf der Halbkugel bleibt, für welche sie gelten, $\varphi'(\lambda)$ nicht unendlich wird und für ein kleines $\lambda$, für welches die erste Formel gilt, von der ersten Ordnung bleibt. Es findet in letzterer Beziehung nur für $\theta = \frac{1}{2}\pi$ eine Ausnahme statt, in welchem Falle, da die beiden äusseren Intervalle verschwinden, $\varphi'(\lambda)$ überall den Ausdruck $\frac{1}{\pi}\cos\lambda$ erhält, welcher für kleine Werthe von $\lambda$ von der Ordnung Null ist, so dass also am Äquator eine unendlich grosse Dichtigkeit stattfindet.

Nach den für $\varphi'(\lambda)$ gefundenen Ausdrücken zerfällt das im allgemeinen Ausdrucke für $\varrho$ enthaltene Integral in zwei andere, welche sich beziehungsweise von $0$ bis $\frac{1}{2}\pi - \theta$ und von $\frac{1}{2}\pi - \theta$ bis $\frac{1}{2}\pi + \theta$ erstrecken, und deren erstes den \DWPage{II}{86}einfachen Werth:
\[
-4\cos\theta\sin\left(\frac{1}{4}\pi - \frac{1}{2}\theta\right)
\]
erhält. Das zweite, welches aus zwei Theilen besteht, ist, wenn man zunächst die Grenzen nicht berücksichtigt:
\[
\frac{\sin\theta}{\pi}\int \frac{\sin\psi_1\cos\lambda}{\sin\frac{1}{2}\lambda}\,d\lambda - \frac{2\cos\theta}{\pi}\int \psi_1\cos\frac{1}{2}\lambda\,d\lambda,
\]
und erhält durch theilweise Integration des letzten Theils die Form:
\[
\frac{\sin\theta}{\pi}\int \frac{\sin\psi_1\cos\lambda}{\sin\frac{1}{2}\lambda}\,d\lambda + \frac{4\cos\theta}{\pi}\int \frac{\partial\psi_1}{\partial\lambda}\sin\frac{1}{2}\lambda\,d\lambda - \frac{4}{\pi}\psi_1\cos\theta\sin\frac{1}{2}\lambda.
\]
Bemerkt man, dass nach der $\psi_1$ bestimmenden Gleichung an den Grenzen resp.\ $\psi_1 = \pi$ und $\psi_1 = 0$ ist, so erhält man beim Übergange zu den Grenzen aus dem vom Integralzeichen freien Gliede einen Werth, welcher dem oben für das erste Integral gefundenen entgegengesetzt ist. Es bleiben daher nur die beiden ersten Glieder, welche durch Substitution der aus der Gleichung für $\psi_1$ sich ergebenden Ausdrücke:
\begin{gather*}
\sin\psi_1 = \frac{\sqrt{\sin^2\theta - \cos^2\lambda}}{\sin\theta\sin\lambda},\\
\frac{\partial\psi_1}{\partial\lambda} = -\frac{\cos\theta}{\sin\lambda}\frac{1}{\sqrt{\sin^2\theta - \cos^2\lambda}}
\end{gather*}
die Form erhalten:
\[
\frac{1}{\pi}\int \frac{\cos\lambda}{\sin\lambda\sin\frac{1}{2}\lambda}\sqrt{\sin^2\theta - \cos^2\lambda}\,d\lambda - \frac{4\cos^2\theta}{\pi}\int \frac{\sin\frac{1}{2}\lambda}{\sin\lambda}\cdot\frac{d\lambda}{\sqrt{\sin^2\theta - \cos^2\lambda}},
\]
in welcher die Integrale von $\lambda = \frac{1}{2}\pi - \theta$ bis $\lambda = \frac{1}{2}\pi + \theta$ zu nehmen sind. Führt man als neue Veränderliche $z = \frac{\cos\lambda}{\sin\theta}$ ein, so werden die Grenzen für diese $+1$ und $-1$, oder wenn man das Vorzeichen ändert, $-1$ und $+1$, und man erhält, wenn man in den Ausdruck für $\varrho$ einsetzt und zugleich berücksichtigt, dass $\varphi(\pi)$ verschwindet:
\[
\varrho = \frac{1}{2\sqrt{2}\,\pi^2}\int_{-1}^{+1}\left(\frac{2 - z\sin\theta}{1 - z^2\sin^2\theta}\cos^2\theta - z\sin\theta\right)\frac{dz}{\sqrt{(1 - z^2)(1 - z\sin\theta)}}.
\]

\DWPage{II}{87}Dieses Resultat enthält nur scheinbar einen von den elliptischen Integralen der dritten Gattung abhängigen Bestandtheil. Da nämlich die Grenzen zwei der aufeinander folgenden Werthe sind, für welche das Radical verschwindet, so wird der Ausdruck, auf die gewöhnliche Form gebracht, nur sogenannte vollständige elliptische Integrale enthalten\footnote{Fundamenta nova theoriae functionum ellipticarum, auctore C.~G.~J.~\scn{Jacobi}, p.~14.\footnotemark}\footnotetext{C.~G.~J.~Jacobi's gesammelte Werke, Bd.~I, S.~67.\Sig{K.}} und folglich nach einem schönen von \scn{Legendre} herrührenden Satze auf die erste und zweite Gattung zurückgeführt werden können.

Zum Schluss wollen wir noch bemerken, wie der in der oben erwähnten Abhandlung behandelte Fall des Problems für eine Fläche, welche nur wenig von der Kugelfläche abweicht, ohne Reihenentwickelung auf den Fall der Kugel zurückgeführt werden kann.

Es sei $r = 1 + \gamma z$ die Gleichung der Fläche, worin $\gamma$ eine kleine Constante, deren höhere Potenzen vernachlässigt werden sollen, und $z$ eine Function von $\theta$ und $\varphi$ bezeichnet. Kommt man überein, den Werth, welchen eine Function von $\theta$, $\varphi$ erhält, wenn darin $\theta$, $\varphi$ in $\theta'$, $\varphi'$ verwandelt werden, durch einen hinzugefügten Accent zu bezeichnen, nennt $ds'$ das zu $\theta'$, $\varphi'$ gehörige Element der Fläche, und $p$ die Entfernung der den Coordinatenverbindungen $\theta$, $\varphi$ und $\theta'$, $\varphi'$ entsprechenden Punkte derselben, so erfordert die Aufgabe, dass der Gleichung:
\[
V = \int \frac{\varrho'\,ds'}{p},
\]
worin sich die doppelte Integration über die ganze Fläche, oder von $\theta' = 0$, $\varphi' = 0$ bis $\theta' = \pi$, $\varphi' = 2\pi$ erstreckt, für alle Werthe von $\theta$, $\varphi$ in demselben Umfange genügt werde. Ist $d\sigma'$ das dem Elemente $ds'$ entsprechende Element der Kugelfläche, welches von denselben Radienvectoren wie dieses ausgeschieden wird, und $q$ die Entfernung der auf der Kugelfläche zu $\theta$, $\varphi$ und $\theta'$, $\varphi'$ gehörigen Punkte, so hat man sogleich durch die einfachsten geometrischen Betrachtungen:
\[
ds' = (1 + 2\gamma z')\,d\sigma'
\]
und
\[
p = q\left(1 + \frac{1}{2}\gamma(z + z')\right).
\]
\DWPage{II}{88}Setzt man diese Ausdrücke ein, so wird unsere Gleichung:
\[
V = \int \varrho'\left(1 + \gamma\left(\frac{3}{2}z' - \frac{1}{2}z\right)\right)\frac{d\sigma'}{q}
\]
oder:
\[
V + \frac{1}{2}\gamma z\int \frac{\varrho'\,d\sigma'}{q} = \int \varrho'\left(1 + \frac{3}{2}\gamma z'\right)\frac{d\sigma'}{q}.
\]
Da in Folge der vorletzten Gleichung das in der letzten mit $\gamma$ multiplicirte Integral von $V$ nur um eine Grösse der Ordnung $\gamma$ verschieden ist, so kann $V$ für dasselbe gesetzt werden, und man erhält die Gleichung:
\[
\left(1 + \frac{1}{2}\gamma z\right) V = \int \varrho'\left(1 + \frac{3}{2}\gamma z'\right)\frac{d\sigma'}{q},
\]
durch welche die Aufgabe auf den Fall der Kugelfläche zurückgeführt ist. Man sieht, dass man den gegebenen Potentialwerth, mit $1 + \frac{1}{2}\gamma z$ multiplicirt, als für die Kugelfläche geltend zu betrachten und dann die für diese Voraussetzung bestimmte Dichtigkeit durch $1 + \frac{3}{2}\gamma z$ zu dividiren hat.
\DWRule

\DWHyph{german}%
\DWItemTitle{08_three_squares}{VIII}{89}{Über die Zerlegbarkeit der Zahlen in drei Quadrate.}{Von G.~Lejeune Dirichlet.\\ Crelle, Journal für die reine und angewandte Mathematik, Bd.~40 p.~228--232.}{Ueber die Zerlegbarkeit der Zahlen in drei Quadrate}

\DWPage{II}{91}Die Theorie der Zerlegung der ganzen Zahlen $n$, welche nicht eine der Formen $4k$, $8k+7$ haben, in drei Quadrate ohne gemeinschaftlichen Theiler, gehört zu den complicirteren der höheren Arithmetik, wenn man diese Theorie vollständig entwickeln, d.~h.\ nicht bloss die Zerlegbarkeit nachweisen, sondern zugleich die Anzahl aller möglichen Zerlegungen bestimmen will, welche entweder durch die der binären Formen für die Determinante $-n$, wie es \scn{Gauss} zuerst gezeigt hat\footnote{Disquisitiones arithmeticae art.~229\Sic{12}.}, oder auch unabhängig von dieser letzteren ausgedrückt werden kann\footnote{\scn{Crelle}'s Journal Band 21, Seite 155.\textsuperscript{1)}\par\noindent\textsuperscript{1)} S.~496 des I.~Bandes dieser Ausgabe von G.~Lejeune Dirichlet's Werken.\Sig{K.}}. Da es jedoch Fälle giebt, in denen nur die Zerlegbarkeit vorauszusetzen ist, wie denn namentlich der von \scn{Cauchy} gegebene\footnote{Exercices de Mathématiques par \scn{Cauchy}, année 1826, page 265.\textsuperscript{2)}\par\noindent\textsuperscript{2)} Oeuvres complètes d'Augustin Cauchy, II.~Série, Tome~VI, p.~320.\Sig{K.}}, später von \scn{Legendre} vereinfachte Beweis des \scn{Fermat}'schen Satzes über die Polygonalzahlen lediglich darauf beruht, dass jede Zahl, mit Ausnahme der vorher ausgeschlossenen, die Summe von drei Quadraten ist, so scheint ein einfacher Beweis für die Zerlegbarkeit nicht ganz ohne Interesse zu sein. Ein solcher soll in diesem Aufsatz mitgetheilt werden.

Zunächst bedarf man dazu des bekannten Satzes, dass jede positive ternäre Form von der Determinante $-1$, d.~h.\ jeder Ausdruck:
\begin{equation}\tag{1}
  ax^2+by^2+cz^2+2a'yz+2b'xz+2c'xy,
\end{equation}
\DWPage{II}{92}dessen ganzzahlige Coefficienten der Gleichung:
\begin{equation}\tag{2}
  aa'^2+bb'^2+cc'^2-abc-2a'b'c'=-1
\end{equation}
genügen und überdies die Bedingungen erfüllen, dass:
\[
  a,\quad b,\quad c,\quad bc-a'^2,\quad ac-b'^2,\quad ab-c'^2
\]
positiv sind (von welchen Bedingungen übrigens die erste und vierte die übrigen involviren), mit der Form:
\begin{equation}\tag{3}
  x^2+y^2+z^2
\end{equation}
äquivalent ist. Zum Beweise dieses Satzes genügt es, sich zu überzeugen, dass für die Determinante $-1$ der Ausdruck (3) die einzige reducirte positive Form ist.

Soll die Form (1) eine reducirte sein, so darf nach dem am Ende der vorhergehenden Abhandlung\footnote{Bd.~II, S.~48 dieser Ausgabe von G.~Lejeune Dirichlet's Werken. Die citirte Abhandlung \quotedblbase{}Über die Reduction der positiven quadratischen Formen mit drei unbestimmten ganzen Zahlen\textquotedblleft{} ist im 40.~Bande des Crelle'schen Journals unmittelbar vor diesem Aufsatze abgedruckt.\Sig{K.}} bewiesenen Satze $abc$ nicht grösser als $2$ sein, woraus, wenn man $a\leqq b\leqq c$ voraussetzt, sogleich:
\[
  a=b=1
\]
folgt. Da nun aber andererseits nach der Definition der reducirten Formen sowohl $2c'$ als auch $2b'$, abgesehen vom Zeichen, nicht grösser als $a$ sein darf und $2a'$ nicht grösser als $b$, so erhält man:
\[
  a'=b'=c'=0
\]
und dann aus (2):
\[
  c=1.
\]

Dies vorausgesetzt, wird die Zerlegbarkeit der positiven Zahl $a$ dargethan sein, sobald man eine positive ternäre Form (1) von der Determinante $-1$ gefunden hat, deren erster Coefficient $a$ ist. Da nämlich eine solche Form mit der Form (3) äquivalent ist, so kann letztere in sie transformirt werden, und man erhält:
\[
  a=\alpha^2+\alpha'^2+\alpha''^2,
\]
wo $\alpha$, $\alpha'$, $\alpha''$ drei der neun Substitutionscoefficienten sind und keinen gemeinschaftlichen Theiler haben können, da jedes Glied der aus diesen neun \DWPage{II}{93}Coefficienten gebildeten Determinante entweder $\alpha$, oder $\alpha'$, oder $\alpha''$ zum Factor hat, und diese Determinante der Einheit gleich ist.

Alles kommt also darauf hinaus, $a$ als gegeben angenommen, der Gleichung (2) durch fünf ganze Zahlen $b$, $c$, $a'$, $b'$, $c'$ zu genügen, wobei nur noch die einzige Bedingung zu erfüllen ist, dass $bc-a'^2$ positiv werden muss. Nimmt man $b'=1$, $c'=0$, so wird die Gleichung:
\[
  b=a\Delta-1,
\]
wo:
\[
  \Delta=bc-a'^2
\]
gesetzt ist, und man hat nur zu zeigen, dass man die positive Zahl $\Delta$ so wählen kann, dass $-\Delta$ quadratischer Rest von $b=a\Delta-1$ wird, indem unter dieser Voraussetzung $c$ und $a'$ sich so bestimmen lassen, dass $a'^2-bc=-\Delta$ wird. Es soll nun nachgewiesen werden, dass der eben ausgesprochenen Bedingung immer durch einen ungeraden Werth $\Delta$ genügt werden kann, für den, wenn $a$ die Form $4k+2$ hat, $b=a\Delta-1$ einer ungeraden Primzahl $p$ und, wenn $a$ ungerade aber nicht von der Form $8k+7$ ist, dem Doppelten einer solchen Primzahl $p$ gleich wird.

Beginnen wir mit dem zweiten Fall, so haben wir die Gleichung:
\[
  2p=a\Delta-1,
\]
worin wir zunächst $p$ noch nicht als Primzahl, sondern bloss ungerade voraussetzen. Setzt man $\Delta=8t+\varepsilon$, wo $\varepsilon$ einer der Zahlen $1$, $3$, $5$, $7$ gleich ist, so sieht man sogleich, dass in jedem der vier Fälle, welche $a$ in Bezug auf den Divisor $8$ darbieten kann, $\Delta$ zwei Formen nach diesem Divisor oder $\varepsilon$ zwei Werthe zulässt, wenn $p$, wie wir verlangen, ungerade sein soll. Für jeden der sich so ergebenden acht Fälle wende man in der aus $2p=a\Delta-1$ folgenden Gleichung:
\[
  \Dleg{p}{\Delta}=\Dleg{-2}{\Delta}
\]
(worin das \scn{Legendre}'sche Zeichen in der von \scn{Jacobi} eingeführten erweiterten Bedeutung gebraucht ist) auf die erste Seite das Reciprocitätsgesetz an, setze für $\Dleg{-2}{\Delta}$ seinen bekannten Werth und multiplicire dann mit $\Dleg{-1}{p}=\pm 1$, wo $\pm 1$ ebenfalls nach der jedesmaligen Linearform von $p$ bekannt sein wird. Man erhält so die Resultate:\DWPage{II}{94}
\[
\begin{array}{r@{\quad}l}
  a=8k+1, &
  \begin{cases}
    \Delta=8t+3,\quad p=4s+1,\quad \Dleg{-\Delta}{p}=+1,\\[0.35em]
    \Delta=8t+7,\quad p=4s+3,\quad \Dleg{-\Delta}{p}=-1,
  \end{cases}\\[1.6em]
  a=8k+3, &
  \begin{cases}
    \Delta=8t+1,\quad p=4s+1,\quad \Dleg{-\Delta}{p}=+1,\\[0.35em]
    \Delta=8t+5,\quad p=4s+3,\quad \Dleg{-\Delta}{p}=+1,
  \end{cases}\\[1.6em]
  a=8k+5, &
  \begin{cases}
    \Delta=8t+3,\quad p=4s+3,\quad \Dleg{-\Delta}{p}=+1,\\[0.35em]
    \Delta=8t+7,\quad p=4s+1,\quad \Dleg{-\Delta}{p}=-1,
  \end{cases}\\[1.6em]
  a=8k+7, &
  \begin{cases}
    \Delta=8t+1,\quad p=4s+3,\quad \Dleg{-\Delta}{p}=-1,\\[0.35em]
    \Delta=8t+5,\quad p=4s+1,\quad \Dleg{-\Delta}{p}=-1.
  \end{cases}
\end{array}
\]
Man sieht, dass wenn, wie vorausgesetzt worden, $a$ nicht von der Form $8k+7$ ist, der Bedingung $\Dleg{-\Delta}{p}=1$ immer genügt werden kann. Dass aber auch in allen acht Fällen $p$ eine Primzahl werden kann, erhellt aus dem Ausdruck:
\[
  p=\tfrac{1}{2}(a\Delta-1)=4at+\tfrac{1}{2}(a\varepsilon-1),
\]
in welchem $\tfrac{1}{2}(a\varepsilon-1)$ nach der Wahl von $\varepsilon$ ungerade und überdies ohne gemeinschaftlichen Theiler mit $a$ ist. Dieser Ausdruck ist also das allgemeine Glied einer arithmetischen Reihe, welche nothwendig Primzahlen enthält. Hat man nun eine Primzahl $p$, für welche $\Dleg{-\Delta}{p}=1$, so ist $-\Delta$ quadratischer Rest von $p$ und folglich auch von $2p$, w.~z.\ b.\ w.

Im Falle eines geraden $a$ setzen wir sogleich $a=4k+2$, da man im voraus weiss, dass für $a=4k$ die Bedingung sich nicht erfüllen lässt. Da wir in der Gleichung:
\[
  p=a\Delta-1
\]
$\Delta$ ungerade voraussetzen, so hat $p$ die Form $4s+1$, und man erhält:
\[
  \Dleg{-1}{\Delta}=\Dleg{p}{\Delta}=\Dleg{\Delta}{p}=\Dleg{-\Delta}{p}.
\]
Man muss also $\Delta$ die Form $4t+1$ geben, damit $\Dleg{-\Delta}{p}=1$ werde. Man erhält so:
\[
  p=4at+a-1,
\]
und dieser Ausdruck kann wieder eine Primzahl werden, von welcher dann $-\Delta$ quadratischer Rest ist.

\DWPage{II}{95}Die Anwendung des eben entwickelten Verfahrens ist nicht auf den Fall der Determinante $-1$ beschränkt, und wir wollen noch ein zweites Beispiel für die Determinante $-3$ hinzufügen.

Sucht man wieder, wie oben, die reducirten Formen für diese Determinante, so giebt die Bedingung:
\[
  abc\leqq 6,
\]
unter der Voraussetzung $a\leqq b\leqq c$, für $a$ den Werth $1$, während $b$ gleich $1$ oder $2$ sein kann. Es folgt dann, da $2c'$ und $2b'$ numerisch nicht grösser als $a=1$ sein dürfen:
\[
  b'=c'=0,
\]
und die Gleichung, durch welche die Determinante bestimmt wird, reducirt sich auf:
\[
  a'^2-bc=-3.
\]
Da nun auch $2a'$ numerisch nicht grösser als $b$ sein darf, so hat man, wenn $b=1$ ist, $a'=0$, und folglich $c=3$. Ist dagegen $b=2$, so hat man $2a'=0$ oder $2a'=\pm 2$. Der erste Werth genügt obiger Gleichung nicht, in welcher $bc\geqq 4$ ist. Es bleibt also nur $a'=\pm 1$ zu setzen, woraus sich $c=2$ ergiebt. Vernachlässigt man das untere Zeichen, was auf eine blosse Zeichenänderung von $z$ hinauskommt, so erhält man demnach die beiden reducirten Formen:
\begin{equation}\tag{4}
  x^2+y^2+3z^2,\qquad x^2+2y^2+2z^2+2yz,
\end{equation}
so dass also jede positive ternäre Form (1) von der Determinante $-3$, d.~h.\ in welcher die Coefficienten die Gleichung:
\begin{equation}\tag{5}
  aa'^2+bb'^2+cc'^2-abc-2a'b'c'=-3
\end{equation}
befriedigen, einer dieser Formen (4) äquivalent sein wird. Untersucht man nun die Reste nach dem Divisor $8$, welche die Ausdrücke (4) lassen, wenn man in denselben den Elementen $x$, $y$, $z$ alle Combinationen gerader und ungerader Werthe beilegt, wobei nur die Gleichzeitigkeit von drei geraden Werthen auszuschliessen ist, da die Elemente immer ohne gemeinschaftlichen Theiler vorauszusetzen sind, so findet man, dass die erste der Formen (4) alle möglichen Reste nach dem Modul $8$ darbietet, während der zweite Ausdruck für keine Combination eine der Formen $8k+5$, $4k$ annimmt. Erwägt man nun ferner, dass zwei äquivalente Formen immer dieselben Zahlen darstellen, so wird man für eine Form der Determinante $-3$, die eine Zahl $8k+5$ oder $4k$ darstellt (was namentlich immer der Fall ist, wenn einer ihrer drei ersten Coefficienten, z.~B.\ $b$, eine solche Zahl ist), sogleich schliessen können, dass sie nicht mit der zweiten, und folglich, dass sie mit der ersten der Formen (4) äquivalent ist.

\DWPage{II}{96}Soll nun bewiesen werden, dass die gegebene Zahl $a$ durch die erste der Formen (4) darstellbar ist, so haben wir nach unserer obigen Betrachtungsweise, und indem wir in (5) wieder:
\[
  b'=1,\qquad c'=0,\qquad \Delta=bc-a'^2
\]
setzen, nur darzuthun, dass die positive Zahl $\Delta$ so bestimmt werden kann, dass $b=a\Delta-3$ die Form $8k+5$ oder $4k$ erhält und $-\Delta$ zugleich quadratischer Rest von $b$ wird. Wir beschränken uns dabei auf die Zahlen $a$, welche mit der Determinante keinen gemeinschaftlichen Theiler haben, d.~h.\ nicht durch $3$ theilbar sind. Setzt man:
\[
  \Delta=8\Delta',
\]
wo $\Delta'$ ungerade und nicht durch $3$ theilbar sein soll, so wird $b$ relative Primzahl zu $\Delta'$ sein und die Form $8k+5$ erhalten, und wir haben nur noch die andere Bedingung zu erfüllen. Aus der Gleichung $b=8a\Delta'-3$ folgt sogleich:
\[
  \Dleg{b}{\Delta'}=\Dleg{-3}{\Delta'},
\]
oder, wenn man die Congruenz $b\equiv 1\Dmod{4}$ berücksichtigt und bekannte Sätze anwendet:
\[
  \Dleg{b}{\Delta'}=\Dleg{\Delta'}{b}=\Dleg{-\Delta'}{b}=\Dleg{-3}{\Delta'}.
\]
Durch Multiplication mit $\Dleg{8}{b}=\Dleg{2}{b}=-1$ ergiebt sich hieraus:
\[
  \Dleg{-\Delta}{b}=-\Dleg{-3}{\Delta'},
\]
und man sieht, dass die Bedingung $\Dleg{-\Delta}{b}=1$ erfüllt ist, wenn:
\[
  \Delta'=6t-1
\]
und folglich:
\[
  b=48at-8a-3
\]
gesetzt wird. Da dieser letztere Ausdruck offenbar einer Primzahl gleich werden kann, so ist bewiesen, dass jede nicht durch $3$ theilbare Zahl durch die Form:
\[
  x^2+y^2+3z^2
\]
so ausgedrückt werden kann, dass $x$, $y$, $z$ keinen gemeinschaftlichen Theiler erhalten. Ähnliche Betrachtungen lassen sich auf die durch $3$ theilbaren Zahlen, zu deren Darstellbarkeit eine sich leicht ergebende Bedingung erforderlich ist, so wie auch auf die durch die zweite der Formen (4) ausdrückbaren Zahlen anwenden.

\medskip
\noindent\hspace*{2em}Berlin, im Juni 1850.

\DWHyph{german}%
\DWItemTitle{09_division}{IX}{97}{Über ein die Division betreffendes Problem.}{Von G.~Lejeune Dirichlet.\\ Bericht über die Verhandlungen der Königl.\ Preuss.\ Akademie der Wissenschaften. Jahrg.~1851, S.~20--25.}{Ueber ein die Division betreffendes Problem}

\begin{center}
\DWPage{II}{99}{\small [Mitgetheilt in der Sitzung der physikalisch-mathematischen Classe\\
der Akademie der Wissenschaften am 20.~Januar 1851.\footnotemark]\par}
\end{center}
\footnotetext{Im Jahrgang 1851 der Akademie-Berichte wird die Mittheilung auf S.~20 mit den Worten eingeleitet: Hr.\ Lejeune Dirichlet legte folgende Note \emph{über ein die Theorie der Division betreffendes Problem} vor.\par Beim Abdruck auf Seite 151 bis 154 des 47.~Bandes des Crelle'schen Journals (1854) hat Dirichlet Titel und Text etwas verändert. Ich habe hier fast durchweg diese spätere Fassung benutzt.\Sig{K.}}
\DWRule[0.18\linewidth]

In einer Abhandlung\footnote{Über die Bestimmung der mittleren Werthe in der Zahlentheorie.\textsuperscript{1)}\par\noindent\textsuperscript{1)} Bd.~II, S.~49 dieser Ausgabe von G.~Lejeune Dirichlet's Werken. Die angeführte Bemerkung findet sich auf S.~57.\Sig{K.}}, welche sich unter denen des Jahres 1849 befindet, ist beiläufig bemerkt worden, dass bei der Division einer ganzen Zahl $n$ durch alle nicht grösseren der Fall häufiger vorkommt, dass der Rest unter dem halben Divisor liegt, als der entgegengesetzte, wo er denselben übertrifft oder ihm gleich ist, und es ist dort zugleich gezeigt worden, dass das Verhältniss der Anzahl der Divisoren, bei welchen der erste Fall eintritt, zu ihrer Gesammtanzahl $n$ für ein wachsendes $n$ sich der Grenze $2-\log 4=0{,}61370\ldots$ nähert. Es scheint einiges Interesse darzubieten, die Untersuchung zu verallgemeinern und die Anzahl $h$ derjenigen der Divisoren $1,2,\ldots,p$, wo $p\leqq n$, zu bestimmen, denen ein Rest entspricht, dessen Verhältniss zum Divisor unter einem gegebenen echten Bruche $\alpha$ liegt. Bedient man sich der eckigen Klammern zur Bezeichnung der grössten ganzen Zahl, welche der eingeklammerte Werth enthält, so dass also $x-[x]$ immer Null oder ein positiver echter Bruch ist, so ist leicht zu sehen, dass der Divisor $s$ die verlangte Eigenschaft haben oder nicht haben wird, je nachdem die Differenz $\floor{\frac{n}{s}}-\floor{\frac{n}{s}-\alpha}$ der \DWPage{II}{100}positiven Einheit oder der Null gleich ist. Man hat also:
\[
  h=\sum_{1}^{p}\left(\floor{\frac{n}{s}}-\floor{\frac{n}{s}-\alpha}\right)
   =\sum_{1}^{p}\floor{\frac{n}{s}}-\sum_{1}^{p}\floor{\frac{n}{s}-\alpha},
\]
wo sich das Summenzeichen, wie überall im Folgenden, auf $s$ bezieht. In dieser Form ist der Ausdruck für $h$ weder zur numerischen Rechnung geeignet, noch lässt sich daraus erkennen, wie $h$ für wachsende Werthe von $n$ und $p$ sich ändert. Eine diesem doppelten Zweck entsprechende Gestalt erhält derselbe durch die folgende auch in vielen anderen Fällen anwendbare Umformung.

Es sei $y=f(x)$ eine Function, welche, wenn die Veränderliche $x$ von $x=\mu$ bis $x=p$ wächst, immerfort abnimmt. Die durch Umkehrung daraus entstehende Function $x=F(y)$ wird offenbar denselben Charakter haben und ebenfalls immer kleiner werden, während die Veränderliche $y$ von $y=f(p)$ bis $y=f(\mu)$ zunimmt. Versteht man unter den Constanten $\mu$ und $p$ ganze Zahlen, setzt zur Abkürzung:
\[
  [f(\mu)]=\nu,\qquad [f(p)]=q,
\]
und bildet die Reihe:
\[
  [f(\mu)],\quad [f(\mu+1)],\quad \ldots,\quad [f(s)],\quad \ldots,\quad [f(p)],
\]
in welcher jedes Glied dem folgenden gleich ist oder dasselbe übertrifft, so soll nun ausgemittelt werden, welche Glieder dieser Reihe einer beliebigen zwischen $q$ und $\nu$ liegenden ganzen Zahl $t$ gleich sind.

Hierzu suche man zunächst den völlig bestimmten Zeiger $s$ desjenigen Gliedes, dessen Werth $\geqq t$, während das folgende $<t$ ist. Man hat also:
\[
  [f(s)]\geqq t,\qquad [f(s+1)]<t,
\]
oder, was dasselbe ist:
\[
  f(s)\geqq t,\qquad f(s+1)<t,
\]
und hieraus folgt nach der über die Function $f(x)$ gemachten Voraussetzung:
\[
  s\leqq F(t),\qquad s+1>F(t),
\]
also:
\[
  s=[F(t)].
\]
Wendet man dieses Resultat auf $t$ und $t+1$ an, so sieht man, dass der Werth $t$ \DWPage{II}{101}nur denjenigen Gliedern zukommt, deren Zeiger $s$ die doppelte Bedingung:
\[
  s>[F(t+1)],\qquad s\leqq [F(t)]
\]
erfüllen. Dieses Resultat erleidet, wegen des gegebenen Anfangs und Endes der Reihe, für $t=\nu$ die Modification, dass alsdann die erste Bedingung $s\geqq\mu$ wird, und für $t=q$ die, dass statt der zweiten $s\leqq p$ zu setzen ist.

Mit Berücksichtigung dieses Resultates ist es nun leicht, die Summe:
\[
  \sum_{\mu+1}^{p}[f(s)]\varphi(s),
\]
in welcher $\varphi(s)$ eine ganz beliebige Function bedeutet, dadurch zu transformiren, dass man zuerst alle Glieder vereinigt, in denen $[f(s)]$ einen und denselben Werth hat, und dann alle so erhaltenen Partialsummen addirt. Setzt man:
\[
  \sum_{1}^{s}\varphi(s)=\Psi(s),
\]
so erhält man für die Partialsumme, in welcher $[f(s)]$ den Werth $t$ hat:
\[
\begin{array}{ll}
  t\bigl(\Psi[F(t)]-\Psi[F(t+1)]\bigr), & \text{wenn } q<t<\nu \text{ ist},\\[0.3em]
  \nu\bigl(\Psi[F(\nu)]-\Psi(\mu)\bigr), & \text{wenn } t=\nu \text{ ist},\\[0.3em]
  q\bigl(\Psi(p)-\Psi[F(q+1)]\bigr), & \text{wenn } t=q \text{ ist},
\end{array}
\]
und also:
\[
  \sum_{\mu+1}^{p}[f(s)]\varphi(s)
  =q\Psi(p)-\nu\Psi(\mu)+\sum_{q+1}^{\nu}\Psi[F(s)].
\]

Sondert man jetzt in jeder der beiden Summen, welche der oben für $h$ gegebene Ausdruck enthält, die $\mu$ ersten Glieder ab und wendet die eben gefundene Formel auf die übrigen Glieder an, so ergiebt sich:
\[
  \sum_{\mu+1}^{p}\floor{\frac{n}{s}}=\sum_{q+1}^{\nu}\floor{\frac{n}{s}}+pq-\mu\nu,
\]
wo $\floor{\frac{n}{\mu}}=\nu$ und $\floor{\frac{n}{p}}=q$ ist, und:
\[
  \sum_{\mu+1}^{p}\floor{\frac{n}{s}-\alpha}=\sum_{q'+1}^{\nu'}\floor{\frac{n}{s+\alpha}}+pq'-\mu\nu',
\]
wo $\floor{\frac{n}{\mu}-\alpha}=\nu'$, $\floor{\frac{n}{p}-\alpha}=q'$ gesetzt ist.

\DWPage{II}{102}Bezeichnet man zur Abkürzung $\nu-\nu'$ mit $\delta$ und $q-q'$ mit $\varepsilon$, so dass $\delta$ und $\varepsilon$ nur die Werthe $0$ oder $1$ haben können, bringt die letzte Summe in die Form:
\[
  \sum_{q'+1}^{\nu'}\floor{\frac{n}{s+\alpha}}
  =\sum_{q+1}^{\nu}\floor{\frac{n}{s+\alpha}}
  +\varepsilon\floor{\frac{n}{q+\alpha}}
  -\delta\floor{\frac{n}{\nu+\alpha}}
\]
und substituirt, so kommt:
\[
\begin{aligned}
  h={}&\sum_{1}^{\mu}\left(\floor{\frac{n}{s}}-\floor{\frac{n}{s}-\alpha}\right)
  +\sum_{q+1}^{\nu}\left(\floor{\frac{n}{s}}-\floor{\frac{n}{s+\alpha}}\right) \\
  &+\left(p-\floor{\frac{n}{q+\alpha}}\right)\varepsilon
  -\left(\mu-\floor{\frac{n}{\nu+\alpha}}\right)\delta.
\end{aligned}
\]

Die eben bewirkte Umformung, obgleich für alle Werthe von $p$ gültig, ist nur in dem Falle vortheilhaft, wenn $p$ grösser als $\sqrt{n}$ ist, und wird bei dieser Voraussetzung am vortheilhaftesten, wenn man, wie es im Folgenden geschehen soll, für die bisher beliebig gelassene Zahl $\mu$ eine der ganzen Zahlen wählt, welche $\sqrt{n}$ benachbart sind. Wie leicht zu übersehen, beträgt alsdann die Anzahl der zur genauen Bestimmung von $h$ nöthigen Divisionen ungefähr:
\[
  2\sqrt{n}-\frac{n}{p},
\]
während der ursprüngliche Ausdruck $p$ Divisionen erforderte.

Wir wollen nun unter der Voraussetzung, dass $p$ von einer höheren Ordnung als $\sqrt{n}$ ist, d.~h.\ dass $\frac{p}{\sqrt{n}}$ mit $n$ über jede Grenze hinaus wächst, den Grenzwerth des Verhältnisses $\frac{h}{p}$ der Anzahl der Divisoren, welchen die verlangte Eigenschaft zukommt, zu deren Gesammtzahl $p$ zu bestimmen suchen. Bei dieser Untersuchung kann man in dem Ausdrucke für $h$ alle Glieder, deren Ordnung niedriger als die von $p$ ist, vernachlässigen. Lässt man das erste weg, dessen Ordnung $\sqrt{n}$ nicht überschreiten\Sic{13}, so wie das vierte, welches nur eine beschränkte Anzahl Einheiten enthalten kann, so kommt:
\[
  h=\sum_{q+1}^{\nu}\left(\floor{\frac{n}{s}}-\floor{\frac{n}{s+\alpha}}\right)
  +\left(p-\floor{\frac{n}{q+\alpha}}\right)\varepsilon,
\]
oder auch, wenn man die eckigen Klammern weglässt, was offenbar nur eine Änderung, welche die Ordnung $\sqrt{n}$ nicht übersteigt, zur Folge hat:
\[
  h=n\sum_{q+1}^{\nu}\left(\frac{1}{s}-\frac{1}{s+\alpha}\right)+\left(p-\frac{n}{q+\alpha}\right)\varepsilon.
\]

\DWPage{II}{103}Verwandelt man die obere Grenze $\nu$ in $\infty$, so erhält die Summe den Zuwachs:
\[
  \frac{1}{\nu+1}-\frac{1}{\nu+1+\alpha}
  +\frac{1}{\nu+2}-\frac{1}{\nu+2+\alpha}+\cdots<\frac{1}{\nu+1},
\]
dessen Werth, mit $n$ multiplicirt, die Ordnung $\sqrt{n}$ ebenfalls nicht übersteigt. Man erhält so:
\[
  \lim\frac{h}{p}=\frac{n}{p}\sum_{q+1}^{\infty}\left(\frac{1}{s}-\frac{1}{s+\alpha}\right)
  +\left(p-\frac{n}{q+\alpha}\right)\frac{\varepsilon}{p}.
\]

Man muss jetzt den Fall, wo der Quotient $\frac{n}{p}$, welcher der Voraussetzung nach $\geqq 1$ ist, über jede Grenze hinaus wächst, und denjenigen, wo dieser Quotient endlich bleibt, von einander unterscheiden.

Im ersten Falle nähert sich das zweite Glied der Null, während das Verhältniss der im ersten enthaltenen Summe zu $\frac{\alpha}{q}$ die Einheit zur Grenze hat, so dass also die Grenze von $\frac{h}{p}$ mit der von $\frac{n}{pq}\alpha$, d.~h.\ mit $\alpha$ zusammenfällt.

Im zweiten Falle, wo $\frac{n}{p}$ und also auch $q=\floor{\frac{n}{p}}$ endlich bleibt, ist es zweckmässig, den unmittelbar durch die letzte Gleichung gegebenen Grenzwerth von $\frac{h}{p}$ in eine andere Form zu bringen, indem man statt der Summe die Differenz von zwei anderen einführt, welche von $s=1$ bis resp.\ $s=\infty$ und $s=q$ genommen sind, und dann die erste durch ein Integral ausdrückt. Unsere Gleichung wird so:
\[
  \lim\frac{h}{p}=\frac{n}{p}\int_{0}^{1}\frac{1-\varphi^{\alpha}}{1-\varphi}\,d\varphi
  -\frac{n}{p}\sum_{1}^{q}\left(\frac{1}{s}-\frac{1}{s+\alpha}\right)
  +\left(1-\frac{n}{p}\,\frac{1}{q+\alpha}\right)\varepsilon,
\]
wo das Integral, welches für jeden rationalen Werth von $\alpha$ durch Logarithmen und Kreisfunctionen darstellbar ist, eine bekannte vielfach untersuchte Transcendente ist. Setzt man speciell $p=n$, so wird $q=1$, $q'=0$, $\varepsilon=1$, und der Grenzausdruck geht über in:
\[
  \lim\frac{h}{n}=\int_{0}^{1}\frac{1-\varphi^{\alpha}}{1-\varphi}\,d\varphi.
\]

\DWPage{II}{104}Mit Hülfe der in der Abhandlung \emph{Disquisitiones generales circa seriem infinitam}\ldots{} von \scn{Gauss} gegebenen Tafel dieser Transcendenten\footnote{Gauss' Werke, Bd.~III, S.~161.\Sig{K.}} kann man leicht den Werth von $\alpha$ bestimmen, dem ein gegebener Werth des Integrals entspricht, und man findet z.~B., dass, wenn für die halbe Anzahl der Divisoren $1,2,\ldots,n$ das Verhältniss des Restes zum Divisor unter $\alpha$ liegen soll, $\alpha=0{,}384686\ldots$ sein muss.
\DWRule

\DWHyph{latin}%
\DWItemTitle{10_binary_forms}{X}{105}{De formarum binariarum secundi gradus compositione.\footnotemark}{Commentatio qua ad audiendam orationem pro loco in facultate philosophica rite obtinendo die VI.\ mens.\ Maii hor.\ XII.\ publice habendam invitat auctor P.~G.~Lejeune Dirichlet, phil.\ doct.\ prof.\ publ.\ ord.\ design.\\ Berolini, typis academicis, MDCCCLI.}{De formarum binariarum secundi gradus compositione}%
\footnotetext{\DWHyph{german}Bei dem Abdrucke auf Seite 155 bis 160 des 47.~Bandes des Crelle'schen Journals (1854) hat Dirichlet an einigen Stellen den Text etwas verändert. Ich habe hier fast durchweg diese spätere Fassung benutzt.\Sig{K.}}%

\DWPage{II}{107}Plures abhinc iam annos cum esset propositum quaestionem de numero classium formarum secundi gradus, quae determinanti dato respondent, ad theoriam numerorum complexorum transferre, elementa doctrinae de formis ab integro mihi fuerunt exponenda, quippe quae nonnisi in casu, ubi de integris realibus agitur, ante erant evoluta. Quam elementorum expositionem paucis pagellis absolvere mihi successit quibusdam adiuto considerationibus in hac doctrina nondum adhibitis, quae integris tam realibus quam complexis aeque sunt accommodatae\footnote{Recherches sur les formes quadratiques à coefficients et à indéterminées complexes, in Diarii Crelliani tomo XXIV\footnotemark{}.}\footnotetext{\DWHyph{german}Bd.~I, S.~533 dieser Ausgabe von G.~Lejeune Dirichlet's Werken.\Sig{K.}}. Disquisitionem illo loco ad proprietates restrinxi, quae ad formarum aequivalentiam et transmutationem numerorumque per formas repraesentationem spectant, et quae solae ad quaestionem, cui illa commentatio erat dicata, requirebantur. De formarum compositione tunc non egi, quod argumentum ab illustrissimo \scn{Gauss} in \quotedblbase{}Disquisitionum arithmeticarum\textquotedblleft{} sectione quinta maxima quidem generalitate sed per calculos tam prolixos tractatum esse constat, ut perpauci compositionis naturam percipere valuerint, eo magis quod summus geometra, ut ipse monuit, brevitati consulens theorematum difficiliorum demonstrationes synthetice adornavit, suppressa analysi per quam erant eruta. Quare confidere posse mihi videor, huius argumenti expositionem novam et plane elementarem artis analyticae cultoribus non fore ingratam.

\par\Needspace{7\baselineskip}%
\DWSection{I.}

Antequam formarum compositionem aggrediamur, pauca, quae vel nota sunt vel ex notis facile deducuntur, sunt praemittenda.

\DWPage{II}{108}Valores datos $\zeta,\zeta',\zeta'',\ldots$, qui congruentiae:
\[
  u^2\equiv D
\]
secundum modulos $m,m',m'',\ldots$ resp.\ satisfaciunt, inter se concordantes vocabimus, si radix $Z$ eiusdem congruentiae ad modulum $mm'm''\ldots$ relatae inveniri poterit ita comparata, ut habeatur:
\[
  \zeta\equiv Z\Dmod{m},\qquad \zeta'\equiv Z\Dmod{m'},\qquad \zeta''\equiv Z\Dmod{m''},\quad \ldots.
\]

Sufficiet considerare casum, ubi moduli $m,m',m'',\ldots$ sunt impares et ad ipsum $D$ primi.

Facile perspicitur, congruentiis propositis satisfieri non posse, nisi respectu singulorum numerorum primorum, duos pluresve ipsorum $m,m',m'',\ldots$ metientium, valores respondentes $\zeta,\zeta',\zeta'',\ldots$ inter se sint congrui. Quae conditio si locum habet, ex valoribus datis $\zeta,\zeta',\zeta'',\ldots$ cognoscentur residua $\pi,\pi',\pi'',\ldots$ ipsius $Z$ respectu singulorum numerorum primorum inaequalium $p,p',p'',\ldots$, productum $mm'm''\ldots$ metientium. Cum vero residua $\pi,\pi',\pi'',\ldots$ sint manifesto radices congruentiae nostrae secundum modulos $p,p',p'',\ldots$ resp., ex notis de congruentiis doctrinae elementis colligitur, exstare radicem et quidem unicam $Z$ congruentiae secundum modulum $mm'm''\ldots$ satisfacientem ipsisque $\pi,\pi',\pi'',\ldots$ secundum modulos $p,p',p'',\ldots$ congruam, simulque nullo negotio perspicitur fore:
\[
  Z\equiv\zeta\Dmod{m},\qquad Z\equiv\zeta'\Dmod{m'},\qquad Z\equiv\zeta''\Dmod{m''},\quad \ldots.
\]

Cum terminus constans $D$ in congruentia nostra contentus in sequentibus semper eundem valorem servare debeat, brevitatis gratia radicem datam $\zeta$, modulo $m$ respondentem, per notationem $(m,\zeta)$ designabimus. Qua notatione introducta, radicem $Z$ ex datis $\zeta,\zeta',\zeta'',\ldots$ inter se concordantibus modo indicato deducendam, quam ex his compositam dicemus, commode hoc modo designare possumus:
\[
  (m,\zeta)(m',\zeta')(m'',\zeta'')\cdots=(mm'm''\ldots,Z).
\]
Caeterum observamus, radices $\zeta,\zeta',\zeta'',\ldots$ semper inter se concordare, si $m,m',m'',\ldots$ inter se sint primi, et hoc etiam valere in casu, quem exclusimus et ubi $m,m',m'',\ldots$ ad $2D$ non sunt primi. Patet enim, tum $Z$ jam plene definiri respectu moduli $mm'm''\ldots$ per congruentias:
\[
  Z\equiv\zeta\Dmod{m},\qquad Z\equiv\zeta'\Dmod{m'},\qquad Z\equiv\zeta''\Dmod{m''},\quad \ldots
\]
simulque fore:
\[
  Z^2\equiv D\Dmod{mm'm''\ldots}.
\]

\par\Needspace{7\baselineskip}%
\DWPage{II}{109}\DWSection{II.}

In formis secundi gradus hic considerandis:
\[
  ax^2+2bxy+cy^2,
\]
quarum determinans $D=b^2-ac$, coefficientes $a,b,c$ a divisore communi liberos supponemus, quippe ad quem casum reliqui facile reducuntur. Constat formas conditioni enunciatae satisfacientes duos constituere ordines, prout coefficientium externorum $a,c$ alteruter saltem est impar aut uterque par. Casum posteriorem brevitatis causa hic excludemus, cum ratiocinia ad priorem applicanda mutatis mutandis in altero quoque valeant.

Si in forma data indeterminatis $x,y$ valores determinati inter se primi (id quod semper erit subintelligendum) tribuuntur, ita ut habeatur:
\[
  ax^2+2bxy+cy^2=m,
\]
numerum $m$ (qui semper ad $2D$ primus erit supponendus) per formam repraesentari dicemus. Acceptis integris $\xi,\eta$ talibus ut sit $x\eta-y\xi=1$, notum est facileque demonstratur, expressionem:
\[
  \zeta=(ax+by)\xi+(bx+cy)\eta
\]
fore radicem congruentiae $u^2\equiv D\Dmod{m}$, semperque hoc modo eandem radicem esse prodituram, quomodocunque ipsi $\xi,\eta$ varientur. Radix $(m,\zeta)$, ad quam repraesentationem datam pertinere dicemus, alio modo definiri potest, ad propositum nostrum accommodatiore. Si in aequatione, per quam $\zeta$ exhibuimus, per $y$ multiplicata, $x\eta-1$ loco producti $y\xi$ ponis, perspicitur esse:
\begin{equation}\tag{1}
  ax+by\equiv -y\zeta\Dmod{m},
\end{equation}
qua congruentia $\zeta$ plene definitur, dummodo $y$ ad modulum $m$ sit primus. Sin autem ipsi $y$ cum modulo est divisor communis maximus $\delta$, unitate maior, quem etiam ipsum $a$ metiri patet, congruentia nostra nihil aliud docet quam haec:
\[
  \frac{ax+by}{\delta}\equiv -\frac{y}{\delta}\zeta\Dmod{\frac{m}{\delta}},
\]
ita ut respectu divisorum primorum ipsius $\delta$, si qui sunt, ipsum $\frac{m}{\delta}$ non metientium, residua ipsius $\zeta$ hoc modo cognosci non possint. Cui incommodo facile medeberis, si attenderis, ex aequationibus supra datis sequi:
\[
  \zeta\equiv bx\eta,\qquad x\eta\equiv 1\Dmod{\delta}
\]
\DWPage{II}{110}ideoque:
\begin{equation}\tag{2}
  \zeta\equiv b\Dmod{\delta},
\end{equation}
qua formula cum superiore iuncta, residua ipsius $\zeta$ respectu singulorum divisorum ipsius $m$ iam plene erunt nota. Observamus, si $\varepsilon$ sit divisor communis ipsorum $x$ et $m$, simili modo haberi:
\begin{equation}\tag{3}
  \zeta\equiv -b\Dmod{\varepsilon}.
\end{equation}

His addimus sequentia, quae quamquam abunde sunt nota, hic in conspectum produxisse e re erit.

1\textsuperscript{o}. Si duae formae sunt aequivalentes (proprie, id quod semper subintelligemus) et prior in posteriorem transit ope substitutionis:
\[
  x=\alpha x'+\beta y',\qquad y=\gamma x'+\delta y',
\]
ubi $\alpha\delta-\beta\gamma=1$, patet numerum $m$ per alteram repraesentabilem etiam per alteram repraesentari posse facileque demonstratur, binas eiusdem numeri repraesentationes, ope aequationum praecedentium inter se connexas, ad eandem radicem $(m,\zeta)$ pertinere. Quare repraesentationes, ad expressionem datam $(m,\zeta)$ pertinentes, ad classem integram erunt referendae, quae erit unica.

2\textsuperscript{o}. Vice versa enim demonstrari potest, ex duabus eiusdem numeri $m$ per duas formas eiusdem determinantis repraesentationibus, quae ad eandem radicem $(m,\zeta)$ pertineant, sequi formarum aequivalentiam.

3\textsuperscript{o}. Denique patet, data radice qualibet $(m,\zeta)$, exstare classem per cuius formas $m$ ita repraesentari possit, ut radix his repraesentationibus respondens sit $(m,\zeta)$. Manifesto enim $m$ per formam:
\[
  \left(m,\zeta,\frac{\zeta^2-D}{m}\right),
\]
cuius coefficientes a divisore communi sunt liberi et in qua $m$ est impar, repraesentatur ponendo:
\[
  x=1,\qquad y=0,
\]
quam repraesentationem ad $(m,\zeta)$ pertinere elucet.

\par\Needspace{7\baselineskip}%
\DWSection{III.}

His praemissis propositum aggrediamur. Datis duabus formis $\varphi$ et $\varphi'$ eiusdem determinantis $D$, sint $m$ et $m'$ bini quilibet integri impares et ad $D$ primi tali modo per $\varphi$ et $\varphi'$ resp.\ repraesentabiles, ut radices $(m,\zeta)$, $(m',\zeta')$, \DWPage{II}{111}ad quas hae repraesentationes pertineant, inter sese sint concordantes. Quibus suppositis, totius rei cardo in eo vertitur, ut demonstretur, repraesentationes ipsius $mm'$, ad expressionem $(m,\zeta)(m',\zeta')$ pertinentes, semper per eandem formam effectum iri sive potius ad eandem classem esse referendas, quocunque modo ipsi $m,m'$ varientur. Quod est theorema in hac doctrina fundamentale.

Supponamus formas datas $(a,b,c)$, $(a',b',c')$ ita praeparatas esse, ut expressiones $(a,b)$, $(a',b')$ inter se concordent, id quod exempli gratia efficitur, formarum alterutram transmutando in aequivalentem, cuius coefficiens primus cum alterius coefficiente primo divisorem communem non habeat. At probe notandum est, analysin in sequentibus evolvendam nihil requirere, nisi ut $(a,b)$ et $(a',b')$ inter sese sint concordantes, sed neque opus esse, ut $a$ et $a'$ inter se, neque magis, ut ad $2D$ sint primi. Designando per $(aa',B)$ expressionem ex compositione ipsarum $(a,b)$ et $(a',b')$ oriundam, ita ut habeatur:
\[
  B\equiv b\Dmod{a},\qquad B\equiv b'\Dmod{a'},\qquad D=B^2-aa'C,
\]
ubi $C$ est integer, patet formas cum his ipsis aequivalentibus:
\[
  ax^2+2Bxy+a'Cy^2=\varphi,\qquad a'x'^2+2Bx'y'+aCy'^2=\varphi'
\]
commutari posse, quibus primo per $a$ et $a'$ resp., dein inter sese multiplicatis prodibunt aequationes:
\begin{gather*}
  (ax+By)^2-Dy^2=a\varphi,\qquad (a'x'+By')^2-Dy'^2=a'\varphi',\\[0.3em]
  \begin{aligned}
    \bigl((ax+By)(a'x'+By')+Dyy'\bigr)^2
    &- D\bigl((ax+By)y'+(a'x'+By')y\bigr)^2 \\
    &= aa'\varphi\varphi'.
  \end{aligned}
\end{gather*}
Si iam observamus, propter $D=B^2-aa'C$, haberi:
\begin{equation}\tag{4}
  (ax+By)(a'x'+By')+Dyy'=aa'X+BY,
\end{equation}
ubi positum est:
\begin{equation}\tag{5}
  X=xx'-Cyy',\qquad Y=(ax+By)y'+(a'x'+By')y=axy'+a'x'y+2Byy',
\end{equation}
aequatio ultima, per $aa'$ divisa, induet formam:
\begin{equation}\tag{6}
  aa'X^2+2BXY+CY^2=\varphi\varphi'=\psi.
\end{equation}

Postquam productum formarum $\varphi$ et $\varphi'$ per formam $\psi$ eiusdem determinantis $D$ indefinite exhibuimus, tum ipsis $x,y$ tum ipsis $x',y'$ valores determinatos inter se primos tribui supponamus, pro quibus $\varphi=m$, $\varphi'=m'$ evadat, et qui conditionibus supra indicatis satisfaciant. Quo facto, demonstrandum erit, 1\textsuperscript{o} repraesentationem ipsius $mm'$ per formam $\psi$, quam aequationibus (5) et (6) \DWPage{II}{112}praeberi videmus, fore propriam, sive $X$ et $Y$ a divisore communi fore liberos, et 2\textsuperscript{o} radicem, ad quam haec repraesentatio pertinet et quae sit $(mm',Z)$, revera ex radicibus $(m,\zeta)$, $(m',\zeta')$, ad quas repraesentationes ipsorum $m$ et $m'$ pertinere supponemus, fore compositam.

1\textsuperscript{o}. Ut evincatur, ipsos $X$ et $Y$ divisorem communem non habere, proficiscamur a suppositione, numerum primum $p$ ambos metiri et quae hinc sequantur videamus. Cum $p$ alterutrum ipsorum $m,m'$ metiri debeat, ponamus id quod licet, $m$ ipsius $p$ esse multiplum. Iam dico, etiam ipsum $m'$ per $p$ divisibilem esse supponendum. Cum enim $X$ et $Y$ per $p$ sint divisibiles, patet, multiplicando aequationum (5) priorem per $-ay'$ posteriorem per $x'$ et addendo, proditurum esse integrum per $p$ divisibilem:
\[
  (a'x'^2+2Bx'y'+aCy'^2)y=m'y.
\]
Si iam ipsum $m'$ per $p$ divisibilem non esse supponere velis, ipse $y$ et proin etiam $a$ ipsius $p$ erunt multipla. Tum autem propter:
\[
  xx'-Cyy'=X\equiv 0\Dmod{p},
\]
et ex eo, quod $x$ ad ipsum $y$ est primus, colligitur $x'\equiv 0$, unde tandem:
\[
  m'=a'x'^2+2Bx'y'+aCy'^2
\]
ipsius $p$ esse multiplum perspicitur. Cum $p$ ambos $m$ et $m'$ metiatur, erit per aequationem (1):
\[
  ax+By\equiv -y\zeta,\qquad a'x'+By'\equiv -y'\zeta'\Dmod{p},
\]
quarum formularum substitutione secunda aequationum (5) transit in congruentiam:
\[
  (\zeta+\zeta')yy'\equiv 0\Dmod{p}.
\]
Si $\zeta+\zeta'\equiv 0$ esset, sequeretur $\zeta'\equiv -\zeta$ contra hypothesin, radices $\zeta$ et $\zeta'$ inter se concordare sive $\zeta'\equiv\zeta$ esse. Restat ut videamus, quid ex alterutra suppositionum $y\equiv 0$, $y'\equiv 0$, quae plane inter se sunt similes, sequatur. Si $y$ ideoque propter congruentiam $xx'-Cyy'\equiv 0$ etiam $x'$ per $p$ esset divisibilis, haberemus per aequationes (2) et (3):
\[
  \zeta\equiv B,\qquad \zeta'\equiv -B\Dmod{p},
\]
et perinde ut supra:
\[
  \zeta+\zeta'\equiv 0\Dmod{p}.
\]
Evictum est igitur, ipsos $X$ et $Y$ inter se esse primos.

\DWPage{II}{113}2\textsuperscript{o}. Ut iam probemus, radicem, ad quam repraesentatio ipsius $mm'$ pertinet et quam per $(mm',Z)$ designavimus, revera ex ipsis $(m,\zeta)$, $(m',\zeta')$ esse compositam, propter symmetriam ostendere sufficiet, esse $Z\equiv\zeta$ respectu cuiuslibet divisoris primi $p$ ipsius $m$. Cum per aequationem (1) habeatur:
\[
  ax+By\equiv -\zeta y\Dmod{p},
\]
ex aequatione (4) et secunda aequationum (5) facile deducuntur congruentiae:
\[
  \bigl(-\zeta(a'x'+By')+Dy'\bigr)y\equiv aa'X+BY,\qquad (-\zeta y'+a'x'+By')y\equiv Y\Dmod{p},
\]
unde, posteriore per $\zeta$ multiplicata ad priorem addita, et ratione habita formulae $\zeta^2\equiv D\Dmod{m}$, sequitur:
\[
  aa'X+BY\equiv -Y\zeta\Dmod{p},
\]
qua congruentia comparata cum hac:
\[
  aa'X+BY\equiv -YZ\Dmod{p},
\]
vides esse:
\[
  Z\equiv\zeta\Dmod{p},
\]
si $p$ ipsum $Y$ non metiatur. Restat ut consideremus casum, ubi $Y$ per $p$ est divisibilis, in quo casu erit per aequationem (2) $Z\equiv B\Dmod{p}$. Si iam etiam $y$ ipsius $p$ est multiplum, erit simili modo $\zeta\equiv B\Dmod{p}$ et proinde:
\[
  Z\equiv\zeta\Dmod{p}.
\]
Si vero $y$ per $p$ non est divisibilis, e congruentia, quam supra nacti eramus, concluditur esse:
\[
  a'x'+By'-\zeta y'\equiv 0\Dmod{p},
\]
unde facile deducitur, ipsum $p$ producti $a'm'$ esse factorem. Est enim:
\[
  a'm'=(a'x'+By')^2-Dy'^2\equiv(a'x'+By')^2-\zeta^2 y'^2\equiv 0\Dmod{p}.
\]
Iam duo casus sunt distinguendi. Supponamus primo, ipsum $a'$ per $p$ non esse divisibilem. Quo casu cum $m'$ per $p$ sit divisibilis, habetur:
\[
  a'x'+By'+\zeta' y'\equiv 0\Dmod{p},
\]
qua formula cum superiore collata sequitur:
\[
  (\zeta+\zeta')y'\equiv 0\Dmod{p},
\]
\DWPage{II}{114}quae congruentia ad conclusionem absurdam deducit. Nam cum $\zeta+\zeta'$ multiplum ipsius $p$ esse non possit, sequeretur $y'\equiv 0\Dmod{p}$, ideoque propter aequationem:
\[
  m'=a'x'^2+2Bx'y'+aCy'^2,
\]
$a'\equiv 0\Dmod{p}$ contra hypothesin. Quare hic casus locum habere non potest. In casu posteriore, ubi $a'$ per $p$ est divisibilis, e congruentia:
\[
  a'x'+By'-\zeta y'\equiv 0\Dmod{p},
\]
deducitur:
\[
  (B-\zeta)y'\equiv 0\Dmod{p}.
\]
Si iam $p$ ipsum $y'$ non metitur, habetur:
\[
  \zeta\equiv B\Dmod{p},
\]
id quod cum congruentia $Z\equiv B\Dmod{p}$ convenit. Si vero $p$ ipsius $y'$ ideoque etiam ipsius $m'$ est divisor, habetur per aequationem (2):
\[
  \zeta'\equiv B\Dmod{p},
\]
unde ut supra esse $\zeta\equiv B\Dmod{p}$ colliges, si radices $\zeta$ et $\zeta'$ inter se concordantes esse attenderis.
\DWRule

\DWHyph{german}%
\DWItemTitle{11_rigid_body}{XI}{115}{Über die Bewegung eines festen Körpers in einem incompressibeln flüssigen Medium.\footnotemark}{Von G.~Lejeune Dirichlet.\\ Bericht über die Verhandlungen der Königl.\ Preuss.\ Akademie der Wissenschaften. Jahrg.~1852, S.~12--17.}{Ueber die Bewegung eines festen Körpers in einem flüssigen Medium}%
\footnotetext{Im Jahrgang 1852 der Akademie-Berichte wird die Mittheilung auf S.~12 mit den Worten eingeleitet: Hr.\ Lejeune Dirichlet las über einige Fälle, in welchen sich die Bewegung eines festen Körpers in einem incompressibeln flüssigen Medium theoretisch bestimmen lässt.\Sig{K.}}%

\DWPage{II}{117}Wie es scheint, ist bis jetzt für keinen noch so einfachen Fall der Widerstand, den ein in einer ruhenden Flüssigkeit fortbewegter fester Körper von dieser erleidet, aus den seit \scn{Euler} bekannten allgemeinen Gleichungen der Hydrodynamik abgeleitet worden, oder, was im Grunde auf dasselbe hinauskommt, giebt es kein Beispiel einer rein theoretischen Bestimmung der Modificationen, welche ein im Innern einer Flüssigkeit befindlicher unbeweglicher fester Körper in der fortschreitenden Bewegung derselben hervorbringt. Ein namhafter und in Untersuchungen dieser Art sehr geübter Mathematiker\footnote{Résumé des leçons de Mécanique données à l'Ecole Polytechnique par M.~\scn{Navier}, page 480.} ist daher zu der Meinung veranlasst worden, dass für das erwähnte Problem selbst in dem Falle, wo die Flüssigkeit von unendlicher Ausdehnung ist und man dem festen Körper die einfachste Gestalt giebt, die bekannten Integrationsmethoden nicht ausreichen. Diese Meinung ist jedoch ohne Grund, und das Problem lässt sich vollständig behandeln, wenn der feste Körper die Gestalt einer Kugel oder auch die eines Ellipsoides hat. Von diesen beiden Fällen soll nur der erstere als der einfachere in dieser Anzeige besprochen werden.

Um das Problem zunächst in der zweiten der oben erwähnten Formen zu behandeln, sei $c$ der Radius der unbeweglichen Kugel und der Mittelpunkt derselben der Anfangspunkt der rechtwinkligen Axen der $x,y,z$. Auf die anfänglich ruhende homogene Flüssigkeit, deren Dichtigkeit mit $\varrho$ bezeichnet werden soll, wirke eine beschleunigende Kraft $\sigma$, die zu derselben Zeit $t$ überall dieselbe Intensität und Richtung habe, sich aber mit der Zeit beliebig ändern kann, so dass die Componenten $\alpha,\beta,\gamma$ derselben gegebene Functionen von $t$ sind. Bezeichnet man nun mit $p$ den im Punkte $(x,y,z)$ nach der Zeit $t$ stattfindenden Druck, mit $u,v,w$ die drei Componenten der Geschwindigkeit, setzt ferner zur Abkürzung:\DWPage{II}{118}
\begin{gather*}
  r=\sqrt{x^2+y^2+z^2},\\
  \lambda=\int_{0}^{t}\alpha\,dt,\qquad
  \mu=\int_{0}^{t}\beta\,dt,\qquad
  \nu=\int_{0}^{t}\gamma\,dt,\\
  \varphi=\left(1+\frac{c^3}{2r^3}\right)(\lambda x+\mu y+\nu z),
\end{gather*}
so hat man zur Bestimmung von $p,u,v,w$:
\begin{align*}
  u&=\frac{\partial\varphi}{\partial x}
   =\left(1+\frac{c^3}{2r^3}\right)\lambda
   -\frac{3c^3x}{2r^5}(\lambda x+\mu y+\nu z),\\
  v&=\frac{\partial\varphi}{\partial y}
   =\left(1+\frac{c^3}{2r^3}\right)\mu
   -\frac{3c^3y}{2r^5}(\lambda x+\mu y+\nu z),\\
  w&=\frac{\partial\varphi}{\partial z}
   =\left(1+\frac{c^3}{2r^3}\right)\nu
   -\frac{3c^3z}{2r^5}(\lambda x+\mu y+\nu z),\\
  \frac{1}{\varrho}p
  &=T-\frac{c^3}{2r^3}(\alpha x+\beta y+\gamma z)-\tfrac{1}{2}(u^2+v^2+w^2),
\end{align*}
wo $T$ eine willkürliche bloss von $t$ abhängige Grösse bedeutet, die, wie schon \scn{Euler} bemerkt hat, in jedem Problem der Hydrodynamik so lange unbestimmt bleibt, als man sich nicht den Druck für jeden Augenblick an einem Punkte der Oberfläche der Flüssigkeit gegeben denkt. Diese Unbestimmtheit im Ausdrucke von $p$ hat jedoch offenbar keinen Einfluss auf das Resultat, welches man erhält, wenn man alle gegen eine geschlossene Fläche wirkenden elementaren Druckkräfte in eine einzelne Kraft und ein Kräftepaar vereinigt. Für die Oberfläche unserer Kugel haben alle diese Elementarkräfte eine einzige Resultante, welche durch den Mittelpunkt geht, und für deren Componenten man durch eine sehr einfache Rechnung die Werthe:
\[
  \frac{2\pi}{3}c^3\alpha\varrho,\qquad
  \frac{2\pi}{3}c^3\beta\varrho,\qquad
  \frac{2\pi}{3}c^3\gamma\varrho
\]
findet, woraus sich für die Resultante der Ausdruck:
\[
  \frac{2\pi}{3}c^3\varrho\sigma
\]
ergiebt und zugleich erhellt, dass diese der Kraft $\sigma$ parallel ist. Man sieht also, dass in unserem Falle der von der bewegten Flüssigkeit gegen die Oberfläche des festen Körpers ausgeübte Druck nur von der jeden Augenblick wirkenden beschleunigenden Kraft, nicht aber von der Geschwindigkeit der Flüssigkeit abhängt. Hört die beschleunigende Kraft zu wirken auf, so verschwindet auch der Druck, $\lambda,\mu,\nu$ werden constant, und die Bewegung wird sogleich zu einer permanenten, bei welcher $u,v,w$ nicht mehr von $t$ abhängen. Die so eintretende permanente Bewegung ist immer von derselben Art, insofern man nämlich nur auf die Verhältnisse der Geschwindigkeiten Rücksicht nimmt und \DWPage{II}{119}bei den von den Theilchen der Flüssigkeit beschriebenen Bahnen nur die relative Lage dieser Curven, nicht aber ihre absolute Lage im Raume betrachtet. Diese Curven sind sämmtlich eben, und die Ebenen aller gehen immer durch eine bestimmte Gerade, die man als Axe des Systems der Curven ansehen kann, und um welche diese symmetrisch so herumliegen, dass die in einer Ebene befindlichen Curven durch Umdrehung um die Axe alle übrigen erzeugen. Die Richtung der Axe, welche durch den Mittelpunkt der Kugel geht, wird durch die drei Winkel bestimmt, welche sie mit den Coordinatenaxen bildet, und deren Cosinus den Ausdrücken:
\[
  \frac{\lambda}{\sqrt{\lambda^2+\mu^2+\nu^2}},\qquad
  \frac{\mu}{\sqrt{\lambda^2+\mu^2+\nu^2}},\qquad
  \frac{\nu}{\sqrt{\lambda^2+\mu^2+\nu^2}}
\]
gleich sind, wo unter $\lambda,\mu,\nu$ die Werthe dieser constant gewordenen Grössen zu verstehen sind. Die Gleichungen der erwähnten Curven erhalten eine sehr einfache Form, wenn man Polarcoordinaten einführt. Legt man durch die Axe eine beliebige Ebene, und bezeichnet mit $\theta$ den Winkel zwischen der Axe und dem nach jedem Punkte in der Ebene gerichteten Radiusvector $r$, so sind sämmtliche Curven in der Gleichung:
\[
  (r^3-c^3)\sin^2\theta=\varepsilon r
\]
enthalten, wo der Parameter $\varepsilon$ das Intervall von $0$ bis $\infty$ durchlaufen muss, damit die Gleichung alle in der Ebene befindlichen Curven darstelle. Man sieht ohne Schwierigkeit, dass diese Curven für ein grosses $\varepsilon$ immer mehr die Gestalt von geraden mit der Axe parallelen Linien annehmen, während die Form einer solchen Curve für ein abnehmendes $\varepsilon$ sich immerfort einem Halbkreise nähert, der sich in seinen beiden Endpunkten im verlängerten Durchmesser fortsetzt.

Um aus den eben angedeuteten Resultaten den einfachsten Fall der Bewegung eines festen Körpers in einer ruhenden Flüssigkeit abzuleiten, denke man sich die Kugel homogen oder setze wenigstens voraus, dass der Schwerpunkt derselben mit dem Mittelpunkt coincidirt. Bezeichnet $\varrho'$ die mittlere Dichtigkeit der Kugel, und lässt man auf alle Theile derselben eine beschleunigende Kraft wirken, deren Componenten:
\[
  -\frac{\varrho}{2\varrho'}\alpha,\qquad
  -\frac{\varrho}{2\varrho'}\beta,\qquad
  -\frac{\varrho}{2\varrho'}\gamma
\]
sind, so wird der von der Flüssigkeit ausgeübte Druck jeden Augenblick aufgehoben, und man kann die Kugel beweglich voraussetzen, ohne dass sie zu ruhen aufhört, und ohne dass die vorhin bestimmte Bewegung der Flüssigkeit \DWPage{II}{120}modificirt wird. Wird jetzt auf das ganze von der Kugel und der Flüssigkeit gebildete mechanische System, welches den Charakter eines sogenannten freien hat, überall die beschleunigende Kraft als wirkend gedacht, deren Componenten $-\alpha,-\beta,-\gamma$ sind, so erhält man durch Zusammensetzung die in unserem anfänglich in Ruhe befindlichen System eintretende Bewegung für den Fall, wo auf die Kugel eine beschleunigende Kraft wirkt, deren Componenten die Werthe:
\[
  -\left(1+\frac{\varrho}{2\varrho'}\right)\alpha,\qquad
  -\left(1+\frac{\varrho}{2\varrho'}\right)\beta,\qquad
  -\left(1+\frac{\varrho}{2\varrho'}\right)\gamma
\]
haben, während die Flüssigkeit von keiner Kraft getrieben wird. Bei dieser Bewegung sind die Componenten der Geschwindigkeit zur Zeit $t$ für alle Theile der Kugel $-\lambda,-\mu,-\nu$, wogegen in der Flüssigkeit zu derselben Zeit an der durch die Coordinaten:
\[
  x-\int_{0}^{t}\lambda\,dt,\qquad
  y-\int_{0}^{t}\mu\,dt,\qquad
  z-\int_{0}^{t}\nu\,dt
\]
bestimmten Stelle die Geschwindigkeitscomponenten die Werthe:
\[
  u-\lambda,\qquad v-\mu,\qquad w-\nu
\]
haben. Man sieht, dass die Kugel unter Einwirkung der nach Richtung und Intensität beliebig veränderlichen beschleunigenden Kraft $\left(1+\frac{\varrho}{2\varrho'}\right)\sigma$ sich im widerstehenden Mittel gerade so bewegt, wie sie sich im leeren Raume bewegen würde, wenn die Kraft jeden Augenblick mit Beibehaltung der Richtung im Verhältniss von $2\varrho'+\varrho$ zu $2\varrho'$ verkleinert würde. Die Zusatzkraft $\frac{\varrho}{2\varrho'}\sigma$ wird also zur Überwindung des Widerstandes der Flüssigkeit verwandt. Aber dieser Widerstand entspricht nicht der Vorstellung, welche man sich von der Wirkung eines flüssigen Mediums auf einen in ihm bewegten festen Körper zu machen pflegt, und nach welcher ein Widerstand auch dann schon vorhanden und zu überwinden ist, wenn die in einem Zeitmomente stattfindende Bewegung für den nächsten Zeittheil nicht alterirt werden soll, wogegen nach Obigem in unserem Falle die Bewegung des festen Körpers augenblicklich in eine geradlinige und gleichförmige übergeht, sobald die beschleunigende Kraft zu wirken aufhört. Der Widerstand hängt hier gar nicht von der vorhandenen Bewegung, sondern lediglich von der im nächsten Zeittheile hervorzubringenden \emph{Änderung} der Bewegung ab und ist immer demselben aliquoten Theile der Kraft gleich, welche dieselbe Änderung im leeren Raume hervorbringen würde, und dieser gerade entgegengerichtet, was man für den Fall, wo die Geschwindigkeit vermindert werden soll, kaum hätte erwarten können.
\DWRule

\DWHyph{german}%
\DWItemTitle{12_gauss_recip}{XII}{121}{Über den ersten der von Gauss gegebenen Beweise des Reciprocitätsgesetzes in der Theorie der quadratischen Reste.}{Von G.~Lejeune Dirichlet.\\ Crelle, Journal für die reine und angewandte Mathematik, Bd.~47 p.~139--150.}{Ueber den ersten Gauss'schen Beweis des Reciprocitätsgesetzes}

\DWPage{II}{123}Unter den zahlreichen Beweisen des Fundamentaltheorems der Lehre von den quadratischen Congruenzen hat mir der früheste, von \scn{Gauss} schon im Jahre 1796 gefundene und in den \emph{Disquisitiones arithmeticae (Sectio IV)} bekannt gemachte\footnote{Gauss' Werke, Bd.~I, S.~104--111.\Sig{K.}} immer besonders merkwürdig geschienen, sowohl wegen des so einfachen Gedankens, welcher demselben zu Grunde liegt, als auch deshalb, weil dieser Beweis, so viel ich weiss, der einzige ist, in welchem die Betrachtung das Gebiet der Congruenzen zweiten Grades, welchem der Satz wesentlich angehört, nirgends verlässt, wogegen die übrigen Begründungsarten auf Principien beruhen, die diesem Gebiete mehr oder weniger fremd zu sein scheinen\footnote{\scn{Gauss} selbst beurtheilt seinen ersten Beweis in einer späteren Abhandlung (\emph{Comment.\ soc.\ Gott.\ vol.\ XVI pag.\ 70})\footnotemark{} wie folgt: \quotedblbase{}\emph{Sed omnes hae demonstrationes, etiamsi respectu rigoris nihil desiderandum relinquere videantur, e principiis nimis heterogeneis derivatae sunt, prima forsan excepta, quae tamen per ratiocinia magis laboriosa procedit, operationibusque prolixioribus premitur.}\textquotedblleft{}}\footnotetext{Gauss' Werke, Bd.~II, S.~4.\Sig{K.}}. Wenn aber dieser schöne Beweis die Kürze vermissen lässt, welche einige der späteren in so hohem Grade auszeichnet, so liegt dieser Mangel nicht im Wesen der Methode und hat vielmehr seinen Grund in dem zufälligen Umstande, dass zur Darstellung gewisser Beziehungen, welche bei dieser Behandlungsweise häufig wiederkehren, kein zur Rechnung geeignetes Zeichen benutzt ist, wodurch es nöthig geworden ist, acht verschiedene Fälle zu unterscheiden, von denen jeder wieder in mehrere Unterabtheilungen zerfällt. Durch Einführung des zuerst von \scn{Legendre} gebrauchten Zeichens in der allgemeineren Bedeutung, welche \scn{Jacobi} demselben später gegeben hat, und durch einige andere Vereinfachungen, welche jedoch das Wesen des Beweises eben so wenig ändern, zieht sich dieser in \DWPage{II}{124}solchem Grade zusammen, dass er kaum noch hinter einem der übrigen hinsichtlich der Kürze zurückzustehen scheint, insofern man nämlich nicht unberücksichtigt lässt, dass ein Theil der in demselben vorkommenden Entwickelungen für die Theorie der quadratischen Reste auch dann unentbehrlich bleibt, wenn man für das Reciprocitätsgesetz eine andere Beweismethode wählt. Ich habe einer auf die angegebene Weise vereinfachten neuen Darstellung dieses Gegenstandes um so mehr einige Seiten widmen zu dürfen geglaubt, als mir die Erfahrung wiederholt gezeigt hat, wie sehr angehenden Mathematikern das Verständniss der früheren durch die grosse Anzahl der darin unterschiedenen Fälle erschwert wird.

\par\Needspace{7\baselineskip}%
\DWSection{\S.~1.}

In diesem ersten Paragraphen sollen einige für das Folgende unentbehrliche Elementarsätze und Definitionen angeführt werden.

Je nachdem die Congruenz:
\[
  x^2 \equiv k \Dmod{m},
\]
in welcher $k$ eine positive oder negative ganze Zahl bedeutet, möglich oder nicht möglich ist, heisst $k$ quadratischer Rest oder Nichtrest des Moduls $m$, dessen Zeichen natürlich gleichgültig ist. Es ist zu unserem Zwecke gestattet, $k$ und $m$ immer ohne gemeinschaftlichen Theiler vorauszusetzen. Für den besonders wichtigen Fall, wo $m$ eine ungerade Primzahl $p$ ist, soll das Zeichen:
\[
  \Dleg{k}{p}
\]
die positive oder negative Einheit bedeuten, je nachdem $k$ quadratischer Rest oder Nichtrest von $p$ ist.

Der bekannte Satz, dass das Product $k'k''\ldots$ quadratischer Rest oder Nichtrest von $p$ ist, je nachdem diejenigen der Factoren $k', k'', \ldots$, die quadratische Nichtreste von $p$ sind, in gerader oder ungerader Anzahl vorhanden sind, wird mit Hülfe unseres Zeichens durch die Gleichung:
\[
  \Dleg{k'k''\ldots}{p} = \Dleg{k'}{p}\Dleg{k''}{p}\cdots
\]
ausgedrückt.

Für die Möglichkeit der Congruenz:
\[
  x^2 \equiv k \Dmod{p^\varpi},
\]
worin $\varpi > 1$, ist offenbar die Bedingung:
\[
  \Dleg{k}{p} = 1
\]
\DWPage{II}{125}erforderlich, und man beweist auch leicht, dass, sobald diese Bedingung erfüllt ist, die Congruenz für jeden Werth von $\varpi$ lösbar ist.

Anders verhält es sich mit der Congruenz:
\[
  x^2 \equiv k \Dmod{2^\varpi}.
\]
Für $\varpi = 1$ hat die ungerade Zahl $k$ keine Bedingung zu erfüllen; ist:
\[
  \varpi = 2 \quad\text{oder}\quad \varpi \geqq 3,
\]
so besteht die zur Lösbarkeit der Congruenz nöthige und auch ausreichende Bedingung resp.\ darin, dass $k$ die Form:
\[
  4\mu + 1 \quad\text{oder}\quad 8\mu + 1
\]
habe.

Ist der Modul in unserer Congruenz das Product von Potenzen verschiedener Primzahlen, so ist es für die Möglichkeit derselben nöthig und ausreichend, dass sie nach den verschiedenen Primzahlpotenzen lösbar sei.

Wir wollen jetzt dem Zeichen $\Dleg{k}{p}$, welches oben für den Fall definirt worden ist, dass $p$ eine ungerade Primzahl bezeichnet, die in der positiven oder negativen Zahl $k$ nicht aufgeht, eine allgemeinere Bedeutung geben, und in der Voraussetzung, dass die ungerade Zahl $m$, deren Zeichen gleichgültig ist, mit $k$ keinen gemeinschaftlichen Theiler habe und in ihre gleichen oder ungleichen Primfactoren $p', p'', p''', \ldots$ zerlegt sei, so dass also $m = p'p''p'''\ldots$, unter dem Zeichen $\Dleg{k}{m}$ das Product:
\[
  \Dleg{k}{p'}\Dleg{k}{p''}\Dleg{k}{p'''}\cdots
\]
verstehen. Wie leicht zu sehen, kann in einem solchen Symbol statt $k$ eine nach dem Modul $m$ mit $k$ congruente Zahl gesetzt werden und gelten für solche Symbole die beiden Gleichungen:
\[
  \Dleg{k}{m}\Dleg{l}{m} = \Dleg{kl}{m}, \qquad \Dleg{k}{m}\Dleg{k}{n} = \Dleg{k}{mn}.
\]
Es ist aber nicht zu übersehen, dass $\Dleg{k}{m}$ zur Congruenz:
\[
  x^2 \equiv k \Dmod{m}
\]
jetzt nicht mehr dieselbe Beziehung hat wie früher, wo $m$ eine Primzahl war. Ist die Congruenz lösbar, so folgt zwar noch, dass $\Dleg{k}{m} = 1$ sein muss, da alsdann nach Obigem alle Factoren, als deren Product wir $\Dleg{k}{m}$ definirt haben, der \DWPage{II}{126}positiven Einheit gleich sind, aber man kann offenbar nicht umgekehrt von der Bedingung $\Dleg{k}{m} = 1$ auf die Möglichkeit der Congruenz schliessen.

Schliesslich soll noch bemerkt werden, dass, $m$ immer ungerade vorausgesetzt, die Möglichkeit der Congruenz:
\[
  lx^2 \equiv k \Dmod{m},
\]
wenn darin $k$ und $l$ relative Primzahlen zu $m$ sind, die Gleichung:
\[
  \Dleg{kl}{m} = 1
\]
zur Folge hat, wie sogleich erhellt, wenn man die Congruenz in die Form:
\[
  (lx)^2 \equiv kl \Dmod{m}
\]
bringt.

\par\Needspace{7\baselineskip}%
\DWSection{\S.~2.}

Wir kommen nun zu dem eigentlichen Gegenstande dieser Abhandlung, zu den Kriterien, durch welche für eine gegebene positive oder negative Zahl $k$ die einfachen ungeraden Moduln $p$, deren quadratischer Rest $k$ ist, von denjenigen unterschieden werden, zu denen $k$ das entgegengesetzte Verhalten hat.

Da nach dem oben angeführten Satze die verlangte Unterscheidung auf die ähnliche hinsichtlich der Primfactoren von $k$ zurückkommt, so haben wir nur die drei Fälle zu untersuchen, wo $k$ einer der Zahlen $-1$, $2$ oder einer positiven ungeraden Primzahl $q$ gleich ist. Für diese drei Fälle sind die gewünschten Kriterien in den folgenden Gleichungen enthalten, in denen die ungerade Primzahl $p$ als von $q$ verschieden und, wie $q$, als positiv vorausgesetzt ist:
\begin{gather}
  \Dleg{-1}{p} = (-1)^{\frac{1}{2}(p-1)}, \tag{$a$} \\
  \Dleg{2}{p} = (-1)^{\frac{1}{8}(p^2-1)}, \tag{$b$} \\
  \Dleg{q}{p}\Dleg{p}{q} = (-1)^{\frac{1}{2}(p-1)\cdot\frac{1}{2}(q-1)}. \tag{$c$}
\end{gather}
Nach der ersten dieser Gleichungen ist:
\[
  \Dleg{-1}{p} = +1 \quad\text{oder}\quad \Dleg{-1}{p} = -1,
\]
je nachdem $p$ in der Form $4\mu+1$ oder $4\mu+3$ enthalten ist; nach der zweiten \DWPage{II}{127}hat man:
\[
  \Dleg{2}{p} = 1 \quad\text{für}\quad p = 8\mu+1,\; 8\mu+7,
\]
dagegen:
\[
  \Dleg{2}{p} = -1 \quad\text{für}\quad p = 8\mu+3,\; 8\mu+5,
\]
und nach der dritten ist immer:
\[
  \Dleg{q}{p} = \Dleg{p}{q},
\]
ausgenommen wenn beide Primzahlen $p, q$ die Form $4\mu+3$ haben, in welchem Falle:
\[
  \Dleg{q}{p} = -\Dleg{p}{q}
\]
ist.

Die Gleichungen $(a)$ und $(b)$ sind für gewisse besondere Fälle leicht zu beweisen; für die erstere in dem Falle, wo $p$ die Form $4\mu+3$ hat, und also $\Dleg{-1}{p} = -1$ sein muss. Fände dies nämlich nicht für alle Primzahlen $4\mu+3$ statt, so sei $p$ die kleinste, für welche $\Dleg{-1}{p} = 1$ ist. Dann kann man setzen:
\[
  e^2 + 1 = ph,
\]
und wenn man, wie es immer geschehen kann, $e < p$ und zugleich gerade wählt, wird auch $h < p$ und in der Form $4\mu+3$ enthalten sein. Die Zahl $h$ hat also einen Primfactor $r < p$ von derselben Form $4\mu+3$, für welchen aus der Gleichung $e^2+1 = ph$ die Gleichung:
\[
  \Dleg{-1}{r} = 1
\]
folgt, was unserer Voraussetzung widerspricht.

Um zweitens zu beweisen, dass immer:
\[
  \Dleg{2}{p} = -1
\]
ist, wenn $p$ in einer der Formen $8\mu+3$, $8\mu+5$ enthalten ist, nehme man an, es gebe Primzahlen von einer dieser Formen, für welche der Satz nicht stattfindet, und bezeichne mit $p$ die kleinste derselben. Man kann dann wieder setzen:
\[
  e^2 - 2 = ph,
\]
und wenn man $e$ ungerade und zugleich kleiner als $p$ wählt, wird wegen:
\[
  e^2 - 2 = 8\mu + 7
\]
\DWPage{II}{128}$h$ der Form $8\mu+3$, $8\mu+5$ von $p$ entsprechend die Form $8\mu+5$, $8\mu+3$ haben und überdies kleiner als $p$ sein. Da nun aus Primfactoren, die sämmtlich in einer der Formen $8\mu+1$, $8\mu+7$ enthalten sind, keine Zahl von der Form $8\mu+3$ oder $8\mu+5$ entstehen kann, so giebt es also einen Primfactor $r$ von $h$, welcher die Form $8\mu+3$ oder $8\mu+5$ hat, und für den nach obiger Gleichung, unserer Voraussetzung zuwider, $\Dleg{2}{r} = 1$ wäre.

Den in ganz ähnlicher Weise zu führenden Beweis, dass $\Dleg{-2}{p} = -1$ ist, wenn $p$ eine der Formen $8\mu+5$, $8\mu+7$ hat, werden wir der Kürze wegen übergehen. Bringt man dieses letztere Resultat für den Fall, wo $p = 8\mu+7$ ist, in die Form:
\[
  \Dleg{2}{p}\Dleg{-1}{p} = -1,
\]
und bemerkt, dass nach Obigem, da die Form $8\mu+7$ ein besonderer Fall der Form $4\mu+3$ ist:
\[
  \Dleg{-1}{p} = -1
\]
ist, so erhält man für die Primzahlen $p = 8\mu+7$:
\[
  \Dleg{2}{p} = 1,
\]
so dass also jetzt der Satz $(b)$ für alle Primzahlen bewiesen ist, die nicht in der Form $8\mu+1$ enthalten sind.

\par\Needspace{7\baselineskip}%
\DWSection{\S.~3.}

Ehe wir die in dem vorigen Paragraphen aufgestellten Gleichungen allgemein zu beweisen unternehmen können, sind aus diesen als richtig vorausgesetzten Gleichungen einige Folgerungen zu ziehen, denen wir folgende Bemerkung vorausschicken.

Will man für ein Product ungerader Factoren $r$:
\[
  R = \Dprod r
\]
den Rest nach dem Divisor $4$ bestimmen und bringt jeden Factor $r$ in die Form $(r-1)+1$, so kann man bei der Multiplication alle Glieder weglassen, in denen erste Theile dieser Binomien in einander multiplicirt vorkommen. Es ist also:
\[
  R \equiv 1 + \Dsum (r-1) \Dmod{4},
\]
oder: $\frac{1}{2}(R-1)$ und $\Dsum\frac{1}{2}(r-1)$ sind \emph{gleichartig}, d.~h.\ entweder beide gerade oder beide ungerade.

\DWPage{II}{129}Auf dieselbe Weise folgt aus $R^2 = \Dprod r^2$, da jedes ungerade Quadrat $r^2$ die Form $8\mu+1$ hat:
\[
  R^2 \equiv 1 + \Dsum (r^2-1) \Dmod{64}
\]
und daraus wieder die Gleichartigkeit der Zahlen $\frac{1}{8}(R^2-1)$ und $\Dsum\frac{1}{8}(r^2-1)$.

Mit Hülfe dieser Bemerkung ist es nun leicht, aus den obigen Gleichungen die folgenden allgemeineren von gleicher Form abzuleiten, in welchen $P$ und $Q$ irgend zwei positive ungerade Zahlen bezeichnen, die keinen gemeinschaftlichen Theiler haben:
\begin{gather}
  \Dleg{-1}{P} = (-1)^{\frac{1}{2}(P-1)}, \tag{$a'$} \\
  \Dleg{2}{P} = (-1)^{\frac{1}{8}(P^2-1)}, \tag{$b'$} \\
  \Dleg{Q}{P}\Dleg{P}{Q} = (-1)^{\frac{1}{2}(P-1)\cdot\frac{1}{2}(Q-1)}. \tag{$c'$}
\end{gather}

Setzt man $P = \Dprod p$, wo $p$ jeden der gleichen oder ungleichen in $P$ enthaltenen Primfactoren bezeichnet, wendet auf jedes $p$ den Satz $(a)$ an und multiplicirt alle so entstehenden Gleichungen mit einander, so erhält man das Resultat:
\[
  \Dleg{-1}{P} = (-1)^{\Dsum\frac{1}{2}(p-1)},
\]
welches in die Gleichung $(a')$ übergeht, wenn man den Exponenten durch die mit ihm gleichartige Zahl $\frac{1}{2}(P-1)$ ersetzt. Auf dieselbe Weise erhellt die Richtigkeit des Satzes $(b')$.

Zum Beweise der Gleichung $(c')$ zerlege man auch $Q$ in seine einfachen Factoren $q$; die linke Seite kann dann als ein Product von Ausdrücken der Form $\Dleg{q}{p}\Dleg{p}{q}$ dargestellt werden, wo jedes $p$ mit jedem $q$ zu combiniren ist. Setzt man für jeden solchen Ausdruck seinen durch die Formel $(c)$ gegebenen Werth, so ergiebt sich:
\[
  \Dleg{Q}{P}\Dleg{P}{Q} = (-1)^{\Dsum\frac{1}{2}(p-1)\cdot\frac{1}{2}(q-1)},
\]
wo das Summenzeichen alle Combinationen $p, q$ umfasst. Die Summe ist daher das Product der Factoren:
\[
  \Dsum\frac{1}{2}(p-1) \quad\text{und}\quad \Dsum\frac{1}{2}(q-1),
\]
für welche man die mit diesen gleichartigen Zahlen:
\[
  \frac{1}{2}(P-1) \quad\text{und}\quad \frac{1}{2}(Q-1)
\]
substituiren kann, und man erhält so die Gleichung $(c')$.

\DWPage{II}{130}Durch Multiplication der Gleichungen $(a')$ und $(c')$ erhält man:
\[
  \Dleg{-Q}{P}\Dleg{P}{Q} = (-1)^{\frac{1}{2}(P-1)\cdot\frac{1}{2}(Q+1)} \quad\text{oder}\quad \Dleg{-Q}{P}\Dleg{P}{-Q} = (-1)^{\frac{1}{2}(P-1)\cdot\frac{1}{2}(-Q-1)}.
\]
Man sieht also, dass die Gleichung $(c')$ noch richtig bleibt, wenn man sie auf die positive Zahl $P$ und die negative $-Q$ anwendet, und dass sie für diesen Fall eine Folge von $(a')$ und der ursprünglichen Gleichung $(c')$ ist. Ebenso ist diese letztere offenbar eine Folge von $(a')$ und der auf die Combination $P, -Q$ angewandten Gleichung $(c')$, und dieselbe Bemerkung findet natürlich auch auf die Gleichungen $(a)$ und $(c)$ Anwendung, die in unseren gegenwärtigen enthalten sind.

\par\Needspace{7\baselineskip}%
\DWSection{\S.~4.}

Um nun die Sätze $(a)$ und $(c)$ allgemein zu beweisen, gehen wir von der Voraussetzung aus, dass beide bis zu einer beliebigen positiven ungeraden Primzahl $q$ ausschliesslich gelten, d.~h.\ dass der erste für jede positive ungerade Primzahl, welche kleiner als $q$ ist, der zweite für je zwei solche Primzahlen stattfindet. Lässt sich dann aus dieser Voraussetzung ableiten, dass die Gleichung $(a)$ für $q$ gilt, und die Gleichung $(c)$ für jede Combination $p, q$, wenn nur die positive ungerade Primzahl $p$ kleiner als $q$ ist, so sind beide Sätze, da sie für die ersten Primzahlen offenbar richtig sind, allgemein dargethan.

Es ist leicht einzusehen, dass der zu gebende Nachweis sich auf die Erledigung von folgenden zwei Punkten reducirt.

Erstens ist zu zeigen, dass, wenn für ein in $\varpi = \pm p$ gehörig gewähltes Zeichen:
\[
  \Dleg{\varpi}{q} = 1
\]
ist, gemäss der Gleichung $(c)$, auf die Combination $q, \varpi$ angewandt:
\[
  \Dleg{q}{\varpi} = \Dleg{\varpi}{q}(-1)^{\frac{1}{2}(q-1)\cdot\frac{1}{2}(\varpi-1)} = (-1)^{\frac{1}{2}(q-1)\cdot\frac{1}{2}(\varpi-1)}
\]
sein muss.

Zweitens ist, wenn $q$ die Form $4\mu+1$ hat und $\Dleg{p}{q} = -1$ ist, daraus die Gleichung $\Dleg{q}{p} = -1$ abzuleiten und zugleich zu zeigen, dass dieser zweite Fall für jedes $q$ der Form $4\mu+1$ stattfindet, d.~h.\ dass es unter den Primzahlen $p$, welche kleiner als $q$ sind, immer wenigstens eine giebt, welche quadratischer Nichtrest von $q$ ist.

\DWPage{II}{131}Hat nämlich $q$ die Form $4\mu+3$, so ist die Gleichung $(a)$ für $q$ schon bewiesen, und es ist daher nach dem am Ende des vorigen Paragraphen Bemerkten gleichgültig, für welche der Combinationen $p, q$ und $-p, q$ man die Richtigkeit der Gleichung $(c)$ zeigt. Aus:
\[
  \Dleg{-1}{q} = -1
\]
folgt aber:
\[
  \Dleg{-p}{q} = -\Dleg{p}{q},
\]
d.~h.\ eine dieser Combinationen ist immer unter dem ersten Falle enthalten.

Ist dagegen $q$ von der Form $4\mu+1$, so folgt aus der Annahme:
\[
  \Dleg{p}{q} = 1
\]
nach dem ersten Falle (wenn man $\varpi = p$ setzt):
\[
  \Dleg{q}{p} = 1,
\]
aus der Annahme:
\[
  \Dleg{p}{q} = -1
\]
nach dem zweiten:
\[
  \Dleg{q}{p} = -1,
\]
wie es sein muss; dass aber auch:
\[
  \Dleg{-1}{q} = 1
\]
ist, erhellt wie folgt. Für eine zum zweiten Falle gehörige Primzahl $p$ hat man:
\[
  \Dleg{p}{q} = -1, \qquad \Dleg{q}{p} = -1.
\]
Wäre nun:
\[
  \Dleg{-1}{q} = -1
\]
und folglich:
\[
  \Dleg{-p}{q} = 1,
\]
so würde sich aus dem ersten Falle das Resultat:
\[
  \Dleg{q}{p} = 1
\]
ergeben, welches dem aus dem zweiten Falle abgeleiteten Resultate widerspricht.

\DWPage{II}{132}Ehe wir dazu schreiten, die vorhin näher bezeichneten zwei Punkte zu erledigen, muss bemerkt werden, dass die zu Anfang dieses Paragraphen gemachte Voraussetzung, nach der im vorigen gegebenen Ableitung der Gleichungen $(a')$ und $(c')$ aus den Gleichungen $(a)$ und $(c)$, offenbar die Richtigkeit der Gleichung $(c')$ für je zwei ungerade relative Primzahlen involvirt, wofern diese nicht beide negativ sind und die in ihnen enthaltenen Primfactoren sämmtlich kleiner als $q$ sind.

\par\Needspace{7\baselineskip}%
\DWSection{\S.~5.}

Nach der im ersten Falle geltenden Bedingung:
\[
  \Dleg{\varpi}{q} = 1
\]
kann man setzen:
\[
  e^2 - \varpi = qf.
\]
Nimmt man in dieser Gleichung, wie es immer geschehen kann, $e$ gerade und zugleich kleiner als $q$ an, so wird $f$ ungerade, positiv\footnote{Im Folgenden bezeichnen die lateinischen Buchstaben wesentlich positive Zahlen, die griechischen dagegen solche, die positiv oder negativ sein können.} (da der numerische Werth $p$ von $\varpi$ kleiner als $q$ ist) und ebenfalls kleiner als $q$ sein. Unsere Gleichung erfordert nun eine gesonderte Behandlung, je nachdem $f$ durch $\varpi$ theilbar oder nicht durch $\varpi$ theilbar ist.

I. Ist $f$ nicht durch $\varpi$ theilbar, so hat man nach \S.~1:
\[
  \Dleg{\varpi}{f} = 1, \qquad \Dleg{qf}{\varpi} = \Dleg{q}{\varpi}\Dleg{f}{\varpi} = 1,
\]
und hieraus durch Multiplication und Anwendung der Gleichung $(c')$ auf die Combination $f, \varpi$:
\[
  \Dleg{q}{\varpi} = (-1)^{\frac{1}{2}(f-1)\cdot\frac{1}{2}(\varpi-1)}.
\]
Andererseits folgt aus obiger Gleichung, in welcher $e$ gerade ist, dass:
\[
  \frac{1}{2}(f-1) \quad\text{und}\quad \frac{1}{2}(q-1) + \frac{1}{2}(\varpi+1)
\]
gleichartige Zahlen sind; substituirt man also im Exponenten die letztere statt der ersteren und lässt $\frac{1}{4}(\varpi^2-1)$ als gerade weg, so erhält man, wie es sein muss:
\[
  \Dleg{q}{\varpi} = (-1)^{\frac{1}{2}(q-1)\cdot\frac{1}{2}(\varpi-1)}.
\]

\DWPage{II}{133}II. Enthält $f$ den Factor $\varpi$, so setze man:
\[
  e = \varpi\varepsilon, \qquad f = \varpi\varphi,
\]
so dass $\varpi$ und $\varphi$ gleiche Zeichen haben. Aus der so entstehenden Gleichung:
\[
  \varpi\varepsilon^2 - 1 = q\varphi
\]
folgt dann:
\[
  \Dleg{\varpi}{\varphi} = 1, \qquad \Dleg{-q\varphi}{\varpi} = \Dleg{q}{\varpi}\Dleg{-\varphi}{\varpi} = 1,
\]
und hieraus durch Multiplication und Anwendung von $(c')$ auf die Zahlen $\varpi, -\varphi$, von denen nur eine negativ ist:
\[
  \Dleg{q}{\varpi} = (-1)^{\frac{1}{2}(\varpi-1)\cdot\frac{1}{2}(\varphi+1)},
\]
oder da $\frac{1}{2}(q-1)$ und $\frac{1}{2}(\varphi+1)$ offenbar gleichartig sind:
\[
  \Dleg{q}{\varpi} = (-1)^{\frac{1}{2}(q-1)\cdot\frac{1}{2}(\varpi-1)}.
\]

\par\Needspace{7\baselineskip}%
\DWSection{\S.~6.}

Die für den zweiten Fall stattfindende Voraussetzung:
\[
  \Dleg{p}{q} = -1, \qquad q = 4\mu + 1,
\]
erlaubt nicht unmittelbar, wie im ersten, eine Gleichung anzusetzen. Es ist vorher die Existenz einer Hülfsprimzahl $p'$ nachzuweisen, welche kleiner als $q$ ist und die Bedingung $\Dleg{q}{p'} = -1$ erfüllt. Hat $q$ die Form $8\mu+5$, so bietet dieser Nachweis keine Schwierigkeit dar; $q-2$ hat nämlich alsdann die Form $8\mu+3$ und folglich einen Primfactor $p'$ von einer der Formen $8\mu+3$, $8\mu+5$, welcher kleiner als $q$ ist und für welchen $q \equiv 2 \Dmod{p'}$, folglich $\Dleg{q}{p'} = \Dleg{2}{p'}$ oder, nach \S.~2, $\Dleg{q}{p'} = -1$ ist.

Nicht so leicht ist es, die Existenz von $p'$ zu zeigen, wenn $q$ von der Form $8\mu+1$ ist. In der Nothwendigkeit, den Nachweis auch für diesen Fall zu liefern, lag vielleicht die grösste Schwierigkeit, welche \scn{Gauss} bei der ersten Begründung des Reciprocitätssatzes zu überwinden hatte. Er gelangte dazu durch eine ungemein scharfsinnige Betrachtung, welche im Wesentlichen auf die folgende zurückkommt.

Es sei $2m+1 < q$, und man nehme an, $q$ sei quadratischer Rest von allen ungeraden Primzahlen, welche nicht grösser als $2m+1$ sind. Dann ist \DWPage{II}{134}nach \S.~1 und weil $q = 8\mu+1$ ist, die Congruenz $x^2 \equiv q$ für jeden Modul lösbar, der ausser einer beliebigen Potenz von $2$ nur ungerade, $2m+1$ nicht übertreffende Primfactoren enthält. Diese Bedingungen erfüllt aber das Product:
\[
  1 \pdot 2 \pdot 3 \ldots (2m+1) = M,
\]
und man kann also setzen:
\[
  k^2 \equiv q \Dmod{M},
\]
wo $k$ positiv gewählt sei. Man hat dann:
\[
  (q-1^2)(q-2^2)\ldots(q-m^2) \equiv (k^2-1^2)(k^2-2^2)\ldots(k^2-m^2) \Dmod{M}.
\]
Nun lässt sich die rechte Seite, wenn man sie mit dem Factor $k$ multiplicirt, welcher relative Primzahl zu $M$ ist, als continuirliches Product:
\[
  (k+m)(k+m-1)\ldots(k-m)
\]
schreiben, und dieses Product ist ein Vielfaches von $M$, wie sich leicht rein arithmetisch zeigen lässt, und wie dies auch daraus folgt, dass dasselbe, durch $M$ dividirt, eine Combinationsanzahl darstellt. Es muss also auch die linke Seite durch $M$ getheilt werden können. Giebt man dem Quotienten dieser Division die Form:
\[
  \frac{1}{m+1} \cdot \frac{q-1^2}{(m+1)^2-1^2} \cdot \frac{q-2^2}{(m+1)^2-2^2} \cdots \frac{q-m^2}{(m+1)^2-m^2},
\]
so stellt sich offenbar ein Widerspruch heraus, wenn man für $m$ diejenige ganze Zahl wählt, welche unmittelbar unter $\sqrt{q}$ liegt, indem dann der Quotient ein Product echter Brüche wird. Es ist dabei stillschweigend angenommen, dass diese Wahl der Zahl $m$ der Bedingung $2m+1 < q$, die unserer Deduction zu Grunde liegt, gemäss ist, was wirklich der Fall ist, da $2m+1 < 2\sqrt{q}+1$ ist und $2\sqrt{q}+1$ augenscheinlich für alle Primzahlen $8\mu+1$, deren kleinste $17$ ist, kleiner als $q$ ist. Es ist somit bewiesen, dass es immer eine Primzahl $p'$ giebt, welche kleiner als $2m+1$ und daher kleiner als $q$ ist, und für welche $\Dleg{q}{p'} = -1$ ist.

Man bemerke noch, dass für unsere Hülfsprimzahl $p'$:
\[
  \Dleg{p'}{q} = -1
\]
ist, da aus der Annahme $\Dleg{p'}{q} = 1$, nach dem vorigen Paragraphen, $\Dleg{q}{p'} = 1$ folgen würde.

\DWPage{II}{135}Indem wir jetzt dazu übergehen nachzuweisen, dass aus:
\[
  \Dleg{p}{q} = -1,
\]
wo $q = 4\mu+1$ ist, immer:
\[
  \Dleg{q}{p} = -1
\]
folgt, können wir $p$ als von der Hülfsprimzahl $p'$ verschieden betrachten, da für diese die Gleichzeitigkeit der Gleichungen:
\[
  \Dleg{p'}{q} = -1, \qquad \Dleg{q}{p'} = -1
\]
schon feststeht, mit deren Benutzung wir unsere Voraussetzung durch die Gleichung:
\[
  \Dleg{pp'}{q} = 1,
\]
und die daraus zu ziehende Folgerung durch die Gleichung:
\[
  \Dleg{q}{pp'} = 1
\]
darstellen können. Nach der ersten dieser Gleichungen kann also gesetzt werden:
\[
  e^2 - pp' = q\varphi,
\]
wo $e$ gerade und kleiner als $q$ sein soll. Alsdann wird $\varphi$ ungerade und, wegen $p < q$, $p' < q$, numerisch kleiner als $q$ sein. Es sind nun drei Fälle zu unterscheiden, je nachdem $\varphi$ durch keine der Primzahlen $p, p'$, durch eine einzige von ihnen, oder endlich durch beide zugleich theilbar ist. Da die obige Gleichung und die daraus abzuleitende:
\[
  \Dleg{q}{pp'} = 1
\]
in Beziehung auf $p$ und $p'$ symmetrisch sind, so macht es für die Behandlung des zweiten Falles keinen Unterschied, ob man $p$ oder $p'$ als Factor von $\varphi$ betrachtet.

I. Wenn $\varphi$ weder durch $p$ noch durch $p'$ theilbar ist, so folgt aus unserer Gleichung $e^2-pp' = q\varphi$:
\[
  \Dleg{pp'}{\varphi} = 1, \qquad \Dleg{q\varphi}{pp'} = \Dleg{q}{pp'}\Dleg{\varphi}{pp'} = 1,
\]
und hieraus durch Multiplication und Anwendung von $(c')$:
\[
  \Dleg{q}{pp'} = (-1)^{\frac{1}{2}(pp'-1)\cdot\frac{1}{2}(\varphi-1)}.
\]

\DWPage{II}{136}Nach obiger Gleichung, in welcher $q = 4\mu+1$ ist, sind aber die Zahlen $\frac{1}{2}(pp'-1)$, $\frac{1}{2}(\varphi-1)$ ungleichartig, d.~h.\ die eine ist gerade, so dass also:
\[
  \Dleg{q}{pp'} = 1
\]
sein muss.

II. Wegen der oben schon bemerkten Symmetrie können wir $\varphi$ als durch $p'$ theilbar betrachten. Setzt man:
\[
  \varphi = p'\psi, \qquad e = p'g,
\]
so geht unsere Gleichung $e^2-pp' = q\varphi$ über in:
\[
  p'g^2 - p = q\psi,
\]
wo $\psi$ weder durch $p$ noch durch $p'$ theilbar ist. Aus dieser letzteren erhält man:
\[
  \Dleg{pp'}{\psi} = 1, \qquad \Dleg{p'q\psi}{p} = 1, \qquad \Dleg{-pq\psi}{p'} = 1,
\]
und hieraus durch Multiplication:
\[
  \Dleg{q}{pp'} = \Dleg{pp'}{\psi}\Dleg{\psi}{pp'}\Dleg{p'}{p}\Dleg{-p}{p'},
\]
oder, wenn man die Gleichung $(c')$ auf die beiden Combinationen $pp', \psi$ und $p', -p$ anwendet:
\[
  \Dleg{q}{pp'} = (-1)^{\frac{1}{2}(pp'-1)\cdot\frac{1}{2}(\psi-1)+\frac{1}{2}(p+1)\cdot\frac{1}{2}(p'-1)}.
\]
Setzt man statt $\frac{1}{2}(\psi-1)$ die Zahl $\frac{1}{2}(p+1)$, welche nach obiger Gleichung mit $\frac{1}{2}(\psi-1)$ gleichartig ist, und $\frac{1}{2}(p-1)+\frac{1}{2}(p'-1)$ statt $\frac{1}{2}(pp'-1)$, so erhält der Exponent den Werth:
\[
  \frac{1}{2}(p+1)(p'-1) + \frac{1}{4}(p^2-1),
\]
welcher offenbar gerade ist. Es ist also:
\[
  \Dleg{q}{pp'} = 1.
\]

III. Setzt man im dritten Falle:
\[
  \varphi = pp'\psi, \qquad e = pp'g,
\]
so geht die Gleichung $e^2-pp' = q\varphi$ über in:
\[
  pp'g^2 - 1 = q\psi,
\]
woraus:
\[
  \Dleg{pp'}{\psi} = 1, \qquad \Dleg{-q\psi}{pp'} = \Dleg{q}{pp'}\Dleg{-\psi}{pp'} = 1,
\]
\DWPage{II}{137}und dann:
\[
  \Dleg{q}{pp'} = (-1)^{\frac{1}{2}(pp'-1)\cdot\frac{1}{2}(\psi+1)}
\]
folgt. Da nun $\frac{1}{2}(\psi+1)$ offenbar gerade ist, so kommt schliesslich:
\[
  \Dleg{q}{pp'} = 1.
\]

Die Gleichungen $(a)$ und $(c)$ und die daraus abgeleiteten $(a')$ und $(c')$ sind somit allgemein bewiesen.

\par\Needspace{7\baselineskip}%
\DWSection{\S.~7.}

Es ist nun noch übrig, den oben unerledigt gebliebenen Fall des Satzes $(b)$ für die Primzahlen der Form $8\mu+1$ nachzuholen.

Man bezeichne mit $q$ eine beliebige Primzahl dieser Form und nehme an, der Satz sei für alle Primzahlen derselben Form, welche kleiner als $q$ sind, oder, was nach dem in \S.~2 schon Bewiesenen ganz dasselbe ist, für \emph{alle} Primzahlen, die kleiner als $q$ sind, gültig. Lässt sich aus dieser Voraussetzung die Gleichung $\Dleg{2}{q} = 1$ deduciren, so wird der Satz ohne Beschränkung gelten. Die Richtigkeit dieser Gleichung soll nun dadurch gezeigt werden, dass aus der Annahme $\Dleg{2}{q} = -1$ ein Widerspruch abgeleitet wird.

Wählt man eine Hülfsprimzahl $p$, welche kleiner als $q$ und von solcher Beschaffenheit ist, dass $\Dleg{p}{q} = -1$ wird, so hat man nach der eben gemachten Annahme:
\[
  \Dleg{2p}{q} = 1,
\]
und kann folglich setzen:
\[
  e^2 - 2p = q\varphi,
\]
wo, $e$ ungerade und kleiner als $q$ vorausgesetzt, $\varphi$ ebenfalls ungerade und, abgesehen vom Zeichen, kleiner als $q$ sein wird. Es ist jetzt zu unterscheiden, ob $\varphi$ durch $p$ nicht theilbar oder theilbar ist.

I. Im ersten Falle ergiebt sich sogleich:
\[
  \Dleg{2p}{q\varphi} = \Dleg{2}{q}\Dleg{2}{\varphi}\Dleg{p}{q\varphi} = 1, \qquad \Dleg{q\varphi}{p} = 1,
\]
und dann:
\[
  \Dleg{2}{q} = \Dleg{2}{\varphi}\Dleg{p}{q\varphi}\Dleg{q\varphi}{p} = \Dleg{2}{\varphi}(-1)^{\frac{1}{2}(p-1)\cdot\frac{1}{2}(q\varphi-1)}.
\]
Nun ist die Gleichung $(b')$, in welcher das Zeichen von $P$ gleichgültig ist, und \DWPage{II}{138}welche eine Folge von $(b)$ ist, offenbar auf die Zahl $\varphi$ anwendbar, deren sämmtliche Primfactoren der Gleichung $(b)$ genügen. Da hiernach:
\[
  \Dleg{2}{\varphi} = (-1)^{\frac{1}{8}(\varphi^2-1)}
\]
ist, so kann man der letzten Gleichung, wegen der Annahme $\Dleg{2}{q} = -1$, die Form geben:
\[
  -1 = (-1)^{\frac{1}{8}[2(p-1)(q\varphi-1)+\varphi^2-1]}.
\]
Der eingeklammerte Ausdruck ändert sich offenbar um ein Vielfaches von $16$, wenn man darin für $q\varphi-1$ und $\varphi$ andere Zahlen setzt, welche diesen \emph{modulo} $8$ congruent sind. Nun folgt aber aus obiger Gleichung $e^2-2p = q\varphi$, wegen:
\[
  e^2 \equiv 1, \qquad q \equiv 1 \Dmod{8},
\]
sogleich:
\[
  q\varphi - 1 \equiv -2p, \qquad \varphi \equiv 1 - 2p \Dmod{8},
\]
so dass also unser Ausdruck \emph{modulo} $16$ congruent:
\[
  -4p(p-1) + (1-2p)^2 - 1,
\]
also congruent Null und folglich die rechte Seite unserer Gleichung im Widerspruch mit der linken der positiven Einheit gleich ist.

II. Ist $\varphi$ durch $p$ theilbar, so setze man:
\[
  \varphi = p\psi, \qquad e = pg,
\]
so dass die obige Gleichung $e^2-2p = q\varphi$ in folgende übergeht:
\[
  pg^2 - 2 = q\psi.
\]
In Folge dieser letzteren Gleichung und wegen der Annahme $\Dleg{2}{q} = -1$ hat man:
\[
  \Dleg{2p}{q\psi} = -\Dleg{2}{\psi}\Dleg{p}{q\psi} = 1, \qquad \Dleg{-2q\psi}{p} = \Dleg{2}{p}\Dleg{-q\psi}{p} = 1,
\]
und dann, wie oben:
\[
  -1 = (-1)^{\frac{1}{8}[2(p-1)(q\psi+1)+p^2+\psi^2-2]}.
\]
Setzt man wieder statt der Zahlen $q\psi+1$ und $\psi$ die diesen in Folge obiger Gleichung nach dem Modul $8$ congruenten Zahlen $p-1$ und $p-2$, so sieht man, dass der eingeklammerte Ausdruck im Exponenten \emph{modulo} $16$ congruent:
\[
  2(p-1)^2 + p^2 + (p-2)^2 - 2 = 4(p-1)^2,
\]
also congruent Null ist, woraus sich derselbe Widerspruch wie oben ergiebt.
\DWRule

\DWHyph{german}%
\DWItemTitle{13_binary_pos_det}{XIII}{139}{Vereinfachung der Theorie der binären quadratischen Formen von positiver Determinante.}{Von G.~Lejeune Dirichlet.\\ Abhandlungen der Königlich Preussischen Akademie der Wissenschaften von 1854, S.~99--115.}{Vereinfachung der Theorie der binären quadratischen Formen}
\DWCrossNote{Zeitgenössische französische Übersetzung von J.~Hoüel mit Zusatz Dirichlets: \DWHistTo{14_binary_pos_det_fr}{XIV, S.~159}.}

\begin{center}
\DWPage{II}{141}{\large\bfseries Vereinfachung der Theorie der binären quadratischen Formen von positiver Determinante.\par}\vspace{0.35em}
{\small [Gelesen in der Akademie der Wissenschaften am 13.~Juli 1854.\footnotemark]}
\end{center}
\footnotetext{Die darauf bezügliche Mittheilung im Akademie-Bericht von 1854, S.~384 lautet: \quotedblbase{}Hr.~Dirichlet las: \emph{Ueber eine Eigenschaft der Kettenbrüche und deren Gebrauch zur Vereinfachung der Theorie der quadratischen Formen von positiver Determinante}.\textquotedblleft{}\Sig{K.}}
\DWRule[0.18\linewidth]

Je grösser der Umfang ist, welchen die höhere Arithmetik durch das Epoche machende Werk von \scn{Gauss} und andere spätere Arbeiten gewonnen hat, um so wünschenswerther erscheint es, dass der Zugang zu diesem schönen Zweige der Analysis durch Vereinfachung des elementaren Theiles desselben so viel als möglich erleichtert werde. In solcher Absicht habe ich schon in mehreren früheren Abhandlungen meinen Untersuchungen die dazu erforderlichen bekannten Sätze mit neuer Begründung vorausgeschickt: eine ähnliche Vereinfachung bezweckt der gegenwärtige Aufsatz, welcher der Theorie der quadratischen Formen von positiver Determinante gewidmet ist. Bekanntlich erfordert diese Lehre in ihrer bisherigen Gestalt sehr ins Einzelne gehende Betrachtungen, die sich, wie die folgende Darstellung zeigen wird, daraus entfernen lassen.

Ich beginne mit einigen Bemerkungen über Kettenbrüche, die, obgleich ihrem wesentlichen Inhalte nach nicht neu, in der für die hier davon zu machende Anwendung geeigneten Form vorauszuschicken sind.

\par\Needspace{7\baselineskip}%
\DWSection{\S.~1.}

Ein endlicher oder unendlicher Kettenbruch wie:
\[
  \alpha + \cfrac[l]{1}{\beta + \cfrac[l]{1}{\gamma + \ddots}}
\]
soll im Folgenden durch:
\[
  (\alpha, \beta, \gamma, \ldots)
\]
bezeichnet werden, und wir bemerken sogleich, dass wir nur Kettenbrüche zu \DWPage{II}{142}betrachten haben, deren sämmtliche Glieder ganze Zahlen sind, natürlich mit Ausnahme des letzten für den Fall, wo die Entwickelung nicht zu Ende geführt ist, und wo dieses Glied als ein sogenannter vollständiger Quotient jeden anderen Werth haben kann. Von besonderer Wichtigkeit für arithmetische Untersuchungen sind diejenigen Kettenbrüche, deren Glieder bis auf das erste, für welches auch der Werth Null zulässig ist, positiv sind. Durch einen solchen Kettenbruch lässt sich eine positive Irrationalgrösse $\omega$ nur auf \emph{eine} Weise ausdrücken, und wir wollen die Darstellung von $\omega$ in dieser Form, oder, wenn $\omega$ negativ ist, die Darstellung ihres absoluten Werthes mit vorgesetztem negativen Zeichen die normale Kettenbruch-Entwickelung von $\omega$ nennen.

Wir haben nun zunächst die Aufgabe zu behandeln, aus einem Kettenbruche wie:
\[
  \omega = (\alpha, \beta, \ldots, \mu, \nu, p, q, r, \ldots, u, v, \ldots),
\]
in welchem die Glieder erst von $p$ ab, und zwar $p$ eingeschlossen, sämmtlich positiv sind, die normale Entwickelung der Irrationalgrösse $\omega$ abzuleiten. Es wird sich leicht zeigen lassen, dass dies durch eine Reihe von Umformungen bewerkstelligt werden kann, bei welchen die Glieder, die auf ein hinlänglich entferntes $u$ folgen, unberührt bleiben, und dass die Anzahl der neuen Glieder, welche schliesslich an die Stelle von $\alpha, \beta, \ldots, u$ getreten sind, von der Anzahl der letzteren um eine gerade oder ungerade Zahl verschieden sein wird, je nachdem $\omega$ positiv oder negativ ist.

Um sich hiervon zu überzeugen, betrachte man zunächst den Fall, wo $\nu$ nicht das erste Glied ist. Unter dieser Voraussetzung kann man $\mu, \nu$ und einige der unmittelbar folgenden Glieder, während alle übrigen ungeändert bleiben, durch neue Glieder ersetzen, deren Anzahl von der Anzahl jener um eine gerade Zahl verschieden ist, und welche mit Ausnahme des ersten, welches Null oder negativ sein kann, sämmtlich positiv sind, so dass die Unregelmässigkeit in der gegebenen Entwickelung wenigstens um eine Stelle zurücktritt. Bei dieser partiellen Umformung hat man zu unterscheiden, ob $\nu$ Null ist oder einen negativen Werth $-n$ hat. Im ersteren Falle sind die drei Glieder $\mu, 0, p$ durch das einzige Glied $\mu + p$ zu ersetzen, wogegen der andere Fall in die drei Unterabtheilungen zerfällt:
\[
  n > 1;\qquad n = 1,\quad p > 1;\qquad n = 1,\quad p = 1;
\]
denen entsprechend eine der folgenden Gleichungen, welche sich leicht verificiren \DWPage{II}{143}lassen, in Anwendung zu bringen ist:
\begin{align*}
  (\mu, -n, p, q, \ldots\ldots) &= (\mu-1, 1, n-2, 1, p-1, q, \ldots),\footnotemark \\
  (\mu, -1, p, q, \ldots\ldots) &= (\mu-2, 1, p-2, q, \ldots), \\
  (\mu, -1, 1, q, r, s, \ldots) &= (\mu-q-2, 1, r-1, s, \ldots).
\end{align*}
\footnotetext{Dass sich die negativen Glieder aus einem Kettenbruche entfernen lassen, hat schon \scn{Lagrange} bemerkt (Mém.\ de l'Acad.\ de Berlin, année 1768, p.~152)\textsuperscript{1)}; aber die von ihm zu diesem Zwecke gegebene Gleichung, welche mit der ersten der obigen zusammenfällt, reicht nicht aus, da sie für den Fall $n = 1$ ein neues negatives Glied einführt. Will man dieses durch abermalige Anwendung derselben Gleichung beseitigen, so wird man zu dem ursprünglichen Kettenbruche zurückgeführt.\par\noindent\hspace*{1.2em}\textsuperscript{1)}\,Oeuvres de \scn{Lagrange}, t.~2 p.~624.\Sig{F.}}\par\vspace{-\baselineskip}

Wie man sieht, beträgt die durch eine solche partielle Umformung hervorgebrachte Änderung in der Gliederzahl beziehungsweise $2, 0, -2$ Einheiten, und es bedarf kaum der Erwähnung, dass, wenn eine der Differenzen:
\[
  n-2,\quad p-1,\quad p-2,\quad r-1,
\]
die nach unseren Voraussetzungen nicht negativ werden können, sich auf Null reducirt, für die Null und die beiden benachbarten positiven Glieder ein einziges der Summe der letzteren gleiches Glied zu setzen ist.

Durch wiederholte Anwendung desselben Verfahrens lässt es sich bewirken, dass alle Glieder, vom zweiten (einschliesslich) ab, positiv werden. Ist dann zugleich das erste nicht negativ, so ist die Operation geschlossen und das Resultat dem oben Gesagten gemäss, indem alle nach und nach in der Gliederzahl eingetretenen Änderungen durch gerade Zahlen ausgedrückt sind. Hat hingegen das erste Glied einen negativen Werth $-a$, und folglich der Kettenbruch die Form:
\[
  \omega = (-a, b, c, d, \ldots),
\]
so hat man für denselben, je nachdem $b > 1$ oder $b = 1$ ist:
\[
  \omega = -(a-1, 1, b-1, c, \ldots) \quad \text{oder} \quad \omega = -(a-1, c+1, d, \ldots)
\]
zu setzen, so dass das Resultat wieder mit dem früher Behaupteten übereinstimmt.

\par\Needspace{7\baselineskip}%
\DWSection{\S.~2.}

I. Finden zwischen zwei Grössen $\omega, \Omega$ und den ganzen Zahlen $\alpha, \beta, \gamma, \delta$, deren erste nicht Null ist, die Relationen statt:
\[
  \omega = \frac{\gamma + \delta\Omega}{\alpha + \beta\Omega},\qquad \alpha\delta - \beta\gamma = 1,
\]
so lässt sich immer eine Gleichung der Form:
\[
  \omega = (\lambda, m, \ldots, r, \sigma, \Omega)
\]
\DWPage{II}{144}bilden, in welcher von den ganzen Zahlen $\lambda, m, \ldots, r, \sigma$ nur die erste und letzte Null oder negativ sein können, die Zwischenglieder aber, wenn sie nicht ganz fehlen, positiv und in gerader Anzahl sind.

Da man nach der Form der vorausgesetzten Gleichungen die Zeichen von $\alpha, \beta, \gamma, \delta$ gleichzeitig ändern kann, so darf $\alpha$ positiv angenommen werden. Ist nun $\alpha = 1$, so hat man sogleich:
\[
  \omega = \frac{\gamma + (\beta\gamma + 1)\Omega}{1 + \beta\Omega} = (\gamma, \beta, \Omega).
\]
Ist hingegen $\alpha > 1$, so verwandle man $\frac{\gamma}{\alpha}$ auf die gewöhnliche Weise in einen Kettenbruch, indem man alle Divisionsreste positiv wählt. Man erhält so den Kettenbruch:
\[
  \frac{\gamma}{\alpha} = (\lambda, m, \ldots, r),
\]
in welchem nur $\lambda$ Null oder negativ sein kann, und die Anzahl der Glieder $m, \ldots, r$ gerade vorausgesetzt werden kann, da sich das Glied $r$, für welches man zunächst einen Werth, der grösser als Eins ist, erhält, nöthigen Falles in $(r-1, 1)$ auflösen lässt. Da die zu diesem Kettenbruche gehörigen Näherungsbrüche:
\[
  \frac{\lambda}{1},\quad \frac{\lambda m + 1}{m},\quad \ldots,\quad \frac{\varphi}{f},\quad \frac{\gamma}{\alpha}
\]
irreductibel sind und positive Nenner haben, so wird der letzte derselben, wie im Werthe, so auch in der Form mit $\frac{\gamma}{\alpha}$ zusammenfallen. Da ferner nach einem bekannten Satze:
\[
  \alpha\varphi - \gamma f = 1
\]
ist, so ergiebt die Vergleichung mit der zwischen $\alpha, \beta, \gamma, \delta$ stattfindenden Relation:
\[
  \beta = \alpha\sigma + f,\qquad \delta = \gamma\sigma + \varphi,
\]
wo $\sigma$ eine ganze Zahl ist. Der Bruch $\frac{\delta}{\beta}$ lässt sich also vermittelst des neuen Gliedes $\sigma$ der Reihe der Näherungsbrüche anschliessen, und man hat:
\[
  \omega = (\lambda, m, \ldots, r, \sigma, \Omega).
\]

II. Für das Folgende ist noch der besondere Fall näher zu betrachten, wo $\alpha, \beta, \gamma, \delta$ sämmtlich positiv sind und zugleich die Bedingungen:
\[
  \gamma \geqq \alpha,\qquad \delta > \gamma
\]
\DWPage{II}{145}erfüllen. Wie leicht zu sehen, sind alsdann $\lambda$ und $\sigma$ positiv. Ist $\alpha = 1$, so liegt dies schon in unserer Voraussetzung; denn für diesen Fall ist:
\[
  \lambda = \gamma,\qquad \sigma = \beta.
\]
Ist dagegen $\alpha > 1$, so ist wenigstens sogleich klar, dass $\lambda$, welches nach Obigem der unmittelbar unter $\frac{\gamma}{\alpha}$ liegenden ganzen Zahl gleich ist, positiv sein wird. Dass aber auch $\sigma$ positiv ist, erhellt wie folgt. Da $\lambda$ positiv ist, so sind auch die Zähler der oben gebildeten Näherungsbrüche positiv und bilden vom ersten incl.\ ab eine wachsende Reihe, so dass also $\gamma > \varphi$ ist. Da nun:
\[
  \delta = \gamma\sigma + \varphi,
\]
so wäre, wenn $\sigma = 0$ angenommen würde, $\delta = \varphi < \gamma$, und wenn man $\sigma$ negativ voraussetzte, $\delta$ ebenfalls negativ entgegen unserer Annahme.

Bezeichnen wir zu grösserer Gleichförmigkeit die positiven Zahlen $\lambda, \sigma$ mit $l, s$, so ist also in unserem besonderen Falle:
\[
  \frac{\gamma}{\alpha} = (l, m, \ldots, r),\qquad \frac{\delta}{\beta} = (l, m, \ldots, r, s),\qquad \omega = (l, m, \ldots, r, s, \Omega),
\]
wo die Glieder $l, m, \ldots, r, s$ sämmtlich positiv und in gerader Anzahl sind.

\par\Needspace{7\baselineskip}%
\DWSection{\S.~3.}

Indem wir jetzt zu dem eigentlichen Gegenstande dieser Abhandlung übergehen, bemerken wir, dass alle quadratischen Formen:
\[
  ax^2 + 2bxy + cy^2 = (a, b, c),
\]
die hier zu betrachten sind, dieselbe positive Determinante:
\[
  D = b^2 - ac
\]
haben, was daher nicht weiter zu erwähnen sein wird. Die positive ganze Zahl $D$ ist beliebig bis auf die Beschränkung, dass sie keinem Quadrate gleich sein darf. Da hiernach die äusseren Coefficienten $a, c$ immer von Null verschieden sind, so erhellt, dass, sobald ausser $D$ noch der mittlere und einer der äusseren Coefficienten gegeben sind, auch der andere, und folglich die Form selbst völlig bestimmt sein wird.

Jeder Form $(a, b, c)$ lassen wir eine aus denselben Coefficienten gebildete Gleichung:
\[
  a + 2b\omega + c\omega^2 = 0
\]
\DWPage{II}{146}entsprechen, deren Wurzeln:
\[
  \omega = \frac{-b \mp \sqrt{D}}{c}
\]
immer auf dieselbe Weise, wie es hier geschieht, nämlich so dargestellt werden sollen, dass der unveränderte dritte Coefficient $c$ den Nenner bildet. Unter dieser Voraussetzung können die beiden Werthe von $\omega$, dem oberen und unteren Zeichen entsprechend, als die erste und zweite der zur Form $(a, b, c)$ gehörigen Wurzeln unterschieden werden. Wie leicht zu sehen, ist eine Form durch ihre Determinante und eine der zu ihr gehörigen Wurzeln völlig bestimmt. Gehört nämlich derselbe Werth zu beiden Formen $(a, b, c), (A, B, C)$ als erste Wurzel oder zu beiden als zweite, so hat man die Gleichung:
\[
  \frac{-b \mp \sqrt{D}}{c} = \frac{-B \mp \sqrt{D}}{C},
\]
in welcher entweder die oberen oder die unteren Zeichen gelten, und aus der wegen der Irrationalität von $\sqrt{D}$ sogleich:
\[
  B = b,\qquad C = c,
\]
d.\,h.\ die Identität der beiden Formen folgt.

Wenn im Folgenden zwei Formen:
\begin{equation}\tag{1}
  ax^2 + 2bxy + cy^2,\qquad AX^2 + 2BXY + CY^2
\end{equation}
äquivalent genannt werden, so ist darunter immer die eigentliche Äquivalenz zu verstehen, so dass also dieser Ausdruck die Existenz einer Substitution:
\begin{equation}\tag{2}
  x = \alpha X + \beta Y,\qquad y = \gamma X + \delta Y,\qquad \begin{pmatrix}\alpha, & \beta \\ \gamma, & \delta\end{pmatrix}
\end{equation}
einschliesst, deren Coefficienten die Bedingung:
\begin{equation}\tag{3}
  \alpha\delta - \beta\gamma = 1
\end{equation}
erfüllen, und durch welche die erste Form in die zweite übergeht. Aus jeder solchen Substitution folgt dann durch Auflösung der Gleichung (2) nach $X$ und $Y$ eine ähnliche, welche die zweite Form in die erste verwandelt.

In gewissen singulären Fällen giebt es bekanntlich ausser den eben besprochenen Substitutionen andere, durch welche äquivalente Formen in einander übergehen und die statt der Bedingung (3) die entgegengesetzte $\alpha\delta - \beta\gamma = -1$ erfüllen. Wir bemerken hier ausdrücklich, dass Substitutionen dieser letzteren Art im Folgenden überall auszuschliessen sind.

\DWPage{II}{147}Nach diesen vorläufigen Feststellungen ist es nun leicht, die folgenden Sätze zu beweisen.

I. \quotedblbase{}Zwischen den gleichnamigen zu den äquivalenten Formen (1) gehörigen Wurzeln $\omega$ und $\Omega$, und den Coefficienten der Substitution (2) besteht immer die Gleichung:
\begin{equation}\tag{4}
  \omega = \frac{\gamma + \delta\Omega}{\alpha + \beta\Omega}\text{.\textquotedblleft{}}
\end{equation}

Bringt man die zu beweisende Gleichung in die Form:
\[
  \Omega = \frac{\gamma - \alpha\omega}{\beta\omega - \delta},
\]
setzt für $\omega$ seinen Werth und befreit den Nenner von der Irrationalität, so wird die rechte Seite mit Berücksichtigung der Gleichungen $\alpha\delta - \beta\gamma = 1$, $D = b^2 - ac$:
\[
  \frac{-M \mp \sqrt{D}}{N},
\]
wo:
\begin{align*}
  M &= a\alpha\beta + b(\alpha\delta + \beta\gamma) + c\gamma\delta, \\
  N &= a\beta^2 + 2b\beta\delta + c\delta^2
\end{align*}
gesetzt ist. Da nun die Ausdrücke $M$ und $N$ mit denjenigen zusammenfallen, welche man für $B$ und $C$ erhält, wenn man die Substitution (2) auf die erste der Formen (1) anwendet, so ist die Behauptung bewiesen.

II. \quotedblbase{}Findet die Gleichung (4) für ein Paar gleichnamiger zu den Formen (1) gehöriger Wurzeln $\omega$ und $\Omega$ statt, und erfüllen zugleich die ganzen Zahlen $\alpha, \beta, \gamma, \delta$ die Bedingung (3), so sind die Formen äquivalent und die erste geht durch die Substitution (2) in die zweite über.\textquotedblleft{}

In Folge der Voraussetzung hat man ohne neue Rechnung:
\[
  \frac{-B \mp \sqrt{D}}{C} = \frac{-M \mp \sqrt{D}}{N},
\]
wo entweder die oberen oder die unteren Zeichen gelten. Es ist folglich:
\[
  B = M,\qquad C = N,
\]
d.\,h.\ die Form, in welche $(a, b, c)$ durch die Substitution (2) übergeht, fällt mit der Form $(A, B, C)$ zusammen.

Es versteht sich übrigens von selbst, dass die Gleichung (4), sobald sie für ein Wurzelpaar gültig ist, auch für das andere stattfindet.

\DWPage{II}{148}III. Es werden später häufig sogenannte benachbarte Formen, d.\,h.\ Formen zu betrachten sein, die sich wie:
\[
  (a, b, a'),\qquad (a', b', a'')
\]
so an einander schliessen, dass der letzte Coefficient der ersten mit dem ersten der zweiten zusammenfällt, und deren mittlere Coefficienten $b, b'$ zugleich die Bedingung erfüllen:
\[
  b + b' \equiv 0 \Dmod{a'}.
\]
Solche Formen sind immer äquivalent. Wendet man nämlich auf die erste die Substitution $\begin{pmatrix}0, & 1 \\ -1, & \delta\end{pmatrix}$ an, welche die Bedingung (3) erfüllt, ohne dass $\delta$ bestimmt wird, so erhält man eine neue Form, deren erster Coefficient $a'$ ist, während der zweite gleich $-b - a'\delta$, also dem gegebenen $b'$ gleich wird, wenn man $\delta = -\frac{b+b'}{a'}$ setzt. Für unsere Formen wird die Gleichung (4) zwischen den gleichnamigen zu denselben gehörigen Wurzeln $\omega, \omega'$:
\[
  \omega = \delta - \frac{1}{\omega'},\qquad \text{oder}\qquad \omega' = -\frac{1}{\omega - \delta}.
\]

\par\Needspace{7\baselineskip}%
\DWSection{\S.~4.}

Wenn von den beiden zur Form $(a, b, c)$ gehörigen Wurzeln:
\[
  \frac{-b - \sqrt{D}}{c},\qquad \frac{-b + \sqrt{D}}{c}
\]
die erste ihrem absoluten Werthe nach über, die zweite unter der Einheit liegt, und diese Wurzeln überdies entgegengesetzte Zeichen haben, so heisst die Form eine reducirte. In Folge der ersten Bedingung ist $b > 0$, in Folge der zweiten $b < \sqrt{D}$. Das Product $-ac = D - b^2$ ist demnach positiv, d.\,h.\ die äusseren Coefficienten $a, c$ haben entgegengesetzte Zeichen, und es leuchtet zugleich ein, dass das Zeichen der ersten Wurzel mit dem von $a$ übereinstimmt und dem Zeichen von $c$ entgegengesetzt ist.

Ist die Form $(a, b, c)$ eine reducirte, so ist es auch die Form $(c, b, a)$, wie dies daraus folgt, dass offenbar jede zu der einen gehörige Wurzel dem reciproken Werthe der zur andern gehörigen ungleichnamigen Wurzel gleich ist.

Für jede Determinante $D$ giebt es nur eine endliche Anzahl von reducirten Formen, die man sämmtlich erhält, wenn man für jedes positive $b < \sqrt{D}$ alle positiven und negativen Factoren $c$ von $D - b^2$ aufsucht, welche ihrem ab\DWPage{II}{149}soluten Werthe nach zwischen $\sqrt{D} + b$ und $\sqrt{D} - b$ liegen, und dann für jede so erhaltene Combination $b, c$ den ersten Coefficienten $a$ durch die Formel:
\[
  a = -\frac{D - b^2}{c}
\]
bestimmt.

Es soll jetzt mit Beibehaltung der in \S.~3, III gebrauchten Zeichen und unter der Voraussetzung, dass $(a, b, a')$ eine gegebene reducirte Form sei, untersucht werden, ob unter den dieser nach der rechten Seite benachbarten Formen $(a', b', a'')$, deren mittlere Coefficienten durch die Gleichung:
\[
  b' = -b - a'\delta
\]
bestimmt werden, es eine oder mehrere reducirte giebt. Hierzu bemerke man zunächst, dass, wenn $(a', b', a'')$ eine reducirte Form sein soll, die zu ihr gehörige erste Wurzel $\omega'$ in ihrem Zeichen der ersten zu $(a, b, a')$ gehörigen Wurzel $\omega$ entgegengesetzt sein muss, da dieselbe Zahl $a'$ in der einen Form als erster, in der andern als dritter Coefficient vorkommt. Hiernach ist also in der Gleichung $\omega' = -\frac{1}{\omega - \delta}$, wenn darin $\omega$ den ersten Werth von $\omega$ bedeutet, die willkürliche ganze Zahl $\delta$ so zu wählen, dass $\omega'$ ein unechter Bruch werde und $\omega$ im Zeichen entgegengesetzt sei. Diese Forderung, ganz gleichbedeutend mit der, dass $\omega - \delta$ ein echter Bruch werde und im Zeichen mit $\omega$ übereinstimme, lässt sich offenbar immer und zwar nur auf \emph{eine} Art erfüllen, indem man für $\delta$ diejenige der beiden $\omega$ unmittelbar benachbarten ganzen Zahlen zu wählen hat, welche auf derselben Seite von $\omega$ liegt, wo sich die Null befindet. Da $\omega$ numerisch grösser als die Einheit ist, so kann diese völlig bestimmte ganze Zahl $\delta$ nie Null sein, stimmt im Zeichen mit $\omega$ überein, und liegt ihrem absoluten Werthe nach unmittelbar unter dem von $\omega$. Es ist hierdurch schon dargethan, dass es unter den Formen $(a', b', a'')$ nicht mehr als \emph{eine} reducirte geben kann. Dass aber die dem eben definirten Werthe von $\delta$ entsprechende Form wirklich eine reducirte ist, erhellt wie folgt. Lässt man in unserer Gleichung:
\[
  \omega' = -\frac{1}{\omega - \delta}
\]
$\omega$ die zweite Wurzel bedeuten, so hat $\omega$ dasselbe Zeichen wie $-\delta$, da $\delta$ im Zeichen mit dem ersten Werthe von $\omega$ übereinstimmt. Der Nenner $\omega - \delta$, dessen zweiter Bestandtheil wenigstens der Einheit gleich ist, ist also ein un\DWPage{II}{150}echter Bruch und folglich $\omega'$ ein echter Bruch, dessen Zeichen mit dem von $\delta$ und also auch mit dem der ersten Wurzel $\omega$ übereinstimmt, d.\,h.\ dem Zeichen der ersten Wurzel $\omega'$ entgegengesetzt ist, wie es sein muss.

Um den mittleren Coefficienten $b'$ der völlig bestimmten reducirten Form $(a', b', a'')$, welche der gegebenen $(a, b, a')$ nach der rechten Seite benachbart ist, bequem darzustellen, bemerke man, dass nach Obigem, wenn $\omega - \delta = \sigma$ gesetzt wird, wo $\omega$ die erste Wurzel bezeichnet, $\sigma$ ein echter Bruch von demselben Zeichen wie $\omega$ sein wird. Setzt man nun $\omega - \sigma$ statt $\delta$ in die Gleichung:
\[
  b' = -b - a'\delta,
\]
und führt zugleich für $\omega$ seinen Werth ein, so erhält man:
\[
  b' = \sqrt{D} + a'\sigma.
\]
Hiernach und da der echte Bruch $\sigma$ hinsichtlich seines Zeichens mit $\omega$ übereinstimmt und folglich $a'$ entgegengesetzt ist, liegt also $b'$ zwischen $\sqrt{D}$ und $\sqrt{D} \mp a'$, wo das obere oder das untere Zeichen gilt, je nachdem $a'$ positiv oder negativ ist. Durch diese Bedingung, verbunden mit der Congruenz:
\[
  b' \equiv -b \Dmod{a'},
\]
wird $b'$ leicht und ohne Zweideutigkeit erhalten.

Auf dieselbe Weise oder noch einfacher, indem man vermittelst der oben gemachten Bemerkung die Frage auf die eben behandelte zurückführt, überzeugt man sich, dass es eine und nur eine reducirte Form $({}'a, {}'b, a)$ giebt, welche der gegebenen nach links benachbart ist.

\par\Needspace{7\baselineskip}%
\DWSection{\S.~5.}

Bildet man aus einer reducirten Form $\varphi_0$ die ihr nach rechts benachbarte $\varphi_1$, aus dieser auf dieselbe Weise die Form $\varphi_2$, u.\,s.\,w., und verfährt ähnlich nach der entgegengesetzten Seite, so dass die reducirte Form $\varphi_{-1}$ der gegebenen nach der linken Seite benachbart ist, u.\,s.\,w., so erhält man die nach beiden Seiten unendliche Reihe äquivalenter Formen:
\[
  \ldots,\quad \varphi_{-2},\quad \varphi_{-1},\quad \varphi_0,\quad \varphi_1,\quad \varphi_2,\quad \ldots,
\]
von welcher wegen der Endlichkeit der Anzahl der zu einer gegebenen Determinante gehörigen reducirten Formen zunächst klar ist, dass die in ihr enthaltenen Formen nicht alle von einander verschieden sind, so wie auch, dass zwei dieser Formen, deren erste Coefficienten abwechselnd positiv und negativ sind, \DWPage{II}{151}nur dann identisch sein können, wenn die Differenz ihrer Indices gerade ist. Andererseits folgt aus der Bildungsweise unserer Reihe, nach welcher jedes Glied das vorhergehende und folgende völlig bestimmt, dass, wenn zwei Formen identisch sind, je zwei andere, welche von diesen nach derselben Seite gleich weit abstehen, d.\,h.\ je zwei andere, deren Indices denselben Unterschied wie die Indices jener haben, ebenfalls identisch sein werden. Da sich hiernach jede Form nach beiden Seiten wiederholt, so sei unter den auf $\varphi_0$ folgenden Formen $\varphi_{2n}$ die erste mit dieser identische. Alsdann sind die Formen:
\[
  \varphi_0,\quad \varphi_1,\quad \varphi_2,\quad \ldots,\quad \varphi_m,\quad \ldots,\quad \varphi_{2n-1}
\]
alle von einander verschieden. Dass die erste mit keiner der übrigen identisch sein kann, liegt schon in unserer Voraussetzung, und wären von den letzteren zwei, deren Indices um $2h$ verschieden seien, identisch, so wäre nach der vorhin gemachten Bemerkung auch $\varphi_0$ mit $\varphi_{2h}$ identisch, was offenbar unserer Voraussetzung widerstreitet, da $2h < 2n$ ist. Die eben betrachteten $2n$ Formen bilden eine Periode, die sich nach beiden Seiten ins Unendliche wiederholt, so dass also zwei Formen $\varphi_\mu, \varphi_\nu$ identisch oder nicht identisch sind, je nachdem ihre Indices der Congruenz:
\[
  \mu \equiv \nu \Dmod{2n}
\]
genügen oder nicht genügen. Übrigens versteht sich von selbst, dass man die Periode bei irgend einem ihrer Glieder beginnen kann, und dass unsere Reihe auch durch Wiederholung der aus denselben Formen gebildeten Periode:
\[
  \varphi_m,\quad \varphi_{m+1},\quad \ldots,\quad \varphi_{2n-1},\quad \varphi_0,\quad \varphi_1,\quad \ldots,\quad \varphi_{m-1}
\]
erzeugt werden kann.

Da nach \S.~3 eine Form $\varphi_\nu$ und die zu ihr gehörigen Wurzeln $\omega_\nu$ sich gegenseitig bestimmen, so ist auch für die Gleichheit von zwei gleichnamigen Wurzeln $\omega_\mu, \omega_\nu$ die erforderliche und ausreichende Bedingung in der Congruenz:
\[
  \mu \equiv \nu \Dmod{2n}
\]
gegeben.

Bezeichnet ferner $\delta_\nu$ die in dem absoluten Werthe der ersten Wurzel $\omega_\nu$ enthaltene grösste ganze Zahl, mit dem Zeichen von $\omega_\nu$ genommen, so findet nach \S.~4 zwischen den gleichnamigen Wurzeln $\omega_\nu, \omega_{\nu+1}$ die Gleichung statt:
\[
  \omega_\nu = \delta_\nu - \frac{1}{\omega_{\nu+1}}.
\]
\DWPage{II}{152}Da $\delta_\nu$ durch die erste Wurzel $\omega_\nu$ völlig bestimmt wird, so hat die Congruenz:
\[
  \mu \equiv \nu \Dmod{2n}
\]
die Gleichung:
\[
  \delta_\mu = \delta_\nu
\]
zur Folge, aber natürlich nicht umgekehrt.

Da es gleichgültig ist, welchem Gliede der Reihe wir den Index Null beilegen, so soll zur Vermeidung unnützer Unterscheidungen angenommen werden, dass die ersten Coefficienten der Formen mit geradem Index positiv sind. Unter dieser Voraussetzung stimmt also das Zeichen jeder ersten Wurzel $\omega_\nu$ und des entsprechenden Werthes $\delta_\nu$ mit dem von $(-1)^\nu$ überein, wogegen die zweite Wurzel $\omega_\nu$ das entgegengesetzte Zeichen hat.

Wir bezeichnen endlich noch den absoluten Werth von $\delta_\nu$ mit $k_\nu$, so dass also:
\[
  \delta_\nu = (-1)^\nu k_\nu
\]
und wieder $k_\mu = k_\nu$ sein wird, wenn $\mu$ und $\nu$ nach dem Modul $2n$ congruent sind.

Multiplicirt man obige Gleichung:
\[
  \omega_\nu = \delta_\nu - \frac{1}{\omega_{\nu+1}} = (-1)^\nu k_\nu - \frac{1}{\omega_{\nu+1}}
\]
und alle ähnlichen folgenden, je nachdem $\nu$ gerade oder ungerade ist, abwechselnd mit $\pm 1, \mp 1$, so erhält man:
\[
  \pm\omega_\nu = k_\nu + \frac{1}{\mp\omega_{\nu+1}},\qquad \mp\omega_{\nu+1} = k_{\nu+1} + \frac{1}{\pm\omega_{\nu+2}},\quad \ldots.
\]
Versteht man nun unter den gleichnamigen Wurzeln $\omega_\nu, \omega_{\nu+1}, \omega_{\nu+2}, \ldots$ \emph{erste} Wurzeln, so sind $\pm\omega_\nu, \mp\omega_{\nu+1}, \ldots$ positive unechte Brüche. Man hat also die normale rein periodische Kettenbruchentwickelung:
\[
  \pm\omega_\nu = (k_\nu, k_{\nu+1}, k_{\nu+2}, \ldots)
\]
oder:
\[
  \omega_\nu = (-1)^\nu(k_\nu, k_{\nu+1}, \ldots, k_{2n+\nu-1};\; k_\nu, k_{\nu+1}, \ldots).
\]

Auf dieselbe Weise erhält man aus der Gleichung:
\[
  \omega_{\nu-1} = \delta_{\nu-1} - \frac{1}{\omega_\nu},
\]
der man die Form:
\[
  \frac{1}{\omega_\nu} = \delta_{\nu-1} - \frac{1}{\dfrac{1}{\omega_{\nu-1}}}
\]
\DWPage{II}{153}geben kann, und den ähnlichen dieser vorhergehenden, für den reciproken Werth der zweiten Wurzel:
\[
  \frac{1}{\omega_\nu} = (-1)^{\nu-1}(k_{\nu-1}, k_{\nu-2}, \ldots, k_{\nu-2n};\; k_{\nu-1}, k_{\nu-2}, \ldots),
\]
und man sieht, dass die hier vorkommende Periode, deren Glieder sich auch wie folgt schreiben lassen:
\[
  k_{2n+\nu-1},\quad k_{2n+\nu-2},\quad \ldots,\quad k_{\nu+1},\quad k_\nu,
\]
durch Umkehrung der in der Entwickelung der ersten Wurzel enthaltenen Periode entsteht.

Es ist noch zu bemerken, dass für die Zahlenreihe, deren allgemeines Glied $k_\mu$ ist, eine $2n$-gliedrige Periode die kürzeste Periode von gerader Gliederzahl ist, durch deren Wiederholung sie erzeugt werden kann. Gäbe es nämlich eine kürzere mit der Gliederzahl $2m$, so würden nach der oben für die erste Wurzel $\omega_\nu$ gefundenen Entwickelung $\omega_0$ und $\omega_{2m}$, und folglich auch $\varphi_0$ und $\varphi_{2m}$ zusammenfallen, entgegen unserer Voraussetzung, dass $2n$ der kleinste Index ist, für den $\varphi_{2n}$ mit $\varphi_0$ identisch wird.

Endlich werde noch erwähnt, dass man die Gesammtheit der zu einer gegebenen Determinante gehörigen reducirten Formen immer in Perioden vertheilen kann, wie wir sie in diesem Paragraphen betrachtet haben. Nachdem man aus einer reducirten Form die Periode, der sie angehört, gebildet hat, verfährt man, falls nicht schon alle reducirten Formen in dieser ersten Periode enthalten sind, auf dieselbe Weise mit einer der noch übrigen Formen. Die so gebildete zweite Periode besteht aus Formen, die wie sie von einander, so auch offenbar von denen der ersten verschieden sind. Auf diese Weise fährt man fort neue Perioden zu bilden, bis alle reducirten Formen erschöpft sind.

\par\Needspace{7\baselineskip}%
\DWSection{\S.~6.}

Wir kommen nun zu der Frage, welche die Entscheidung betrifft, ob zwei gegebene Formen äquivalent sind oder nicht. Da man aus jeder Form leicht eine mit ihr äquivalente reducirte ableiten kann, andererseits aber Formen, welche derselben Periode angehören, immer äquivalent sind, so bleibt nur zu untersuchen, ob Formen aus verschiedenen Perioden äquivalent sein können. Da offenbar bei dieser Untersuchung jede der beiden mit einander zu vergleichenden Formen beliebig in ihrer Periode gewählt werden kann, so wollen wir \DWPage{II}{154}die ersten Coefficienten beider Formen:
\[
  \varphi_0 = (a, b, c),\qquad \Phi_0 = (A, B, C)
\]
positiv voraussetzen, jeder in ihrer Periode den Index Null beilegen, für die Periode der ersten alle in \S.~5 gebrauchten Zeichen beibehalten und uns für die der zweiten der entsprechenden grossen Buchstaben bedienen, so dass also die zu unseren Formen gehörigen ersten Wurzeln durch die normalen Kettenbrüche:
\[
  \omega_0 = (k_0, k_1, k_2, \ldots),\qquad \Omega_0 = (K_0, K_1, K_2, \ldots)
\]
dargestellt werden. Werden nun die Formen äquivalent vorausgesetzt, und geht die erste in die zweite durch die Substitution $\begin{pmatrix}\alpha, & \beta \\ \gamma, & \delta\end{pmatrix}$ über, so ist nach \S.~3, I:
\[
  \alpha\delta - \beta\gamma = 1,\qquad \omega_0 = \frac{\gamma + \delta\Omega_0}{\alpha + \beta\Omega_0}.
\]
Wie leicht zu sehen, kann $\alpha$ nicht Null sein. Alsdann wäre nämlich $\gamma = \pm 1$, und folglich $A = c$, was der hinsichtlich der Zeichen der Coefficienten gemachten Voraussetzung widerspricht. Wir haben also nach \S.~2, I eine Gleichung der Form:
\[
  \omega_0 = (\lambda, m, \ldots, r, \sigma, \Omega_0) = (\lambda, m, \ldots, r, \sigma, K_0, K_1, \ldots, K_\nu, \ldots),
\]
wo die Glieder $\lambda, m, \ldots, r, \sigma$ in gerader Anzahl $2g$ sind. Wird nun der Kettenbruch nach \S.~1 in einen normalen umgeformt, so wird, da $\omega_0$ positiv ist, die Anzahl der Glieder, bis zu einem hinlänglich entfernten, unberührt bleibenden Gliede $K_\nu$ gezählt, sich um eine gerade Zahl $2h$ ändern, wo $h$ positiv oder negativ sein soll, je nachdem die Anzahl wächst oder abnimmt, und $h = 0$ auch den Fall in sich begreift, wo der ursprüngliche Kettenbruch schon ein normaler ist. Nach der Umformung muss der Kettenbruch mit dem oben für $\omega_0$ angenommenen zusammenfallen. Es ist daher, wenn der Index $\nu$ eine gewisse Grenze überschreitet:
\[
  K_\nu = k_{2g+2h+\nu}.
\]
Schreibt man $2Ni + \nu$ statt $\nu$, wo $2Ni$ ein hinlänglich grosses Multiplum von $2N$ bedeutet, so kann das neue $\nu$ jeden positiven Werth mit Einschluss der Null annehmen, und man erhält, wenn man $2Ni$ im Index von $K$ weglässt und $2g + 2h + 2Ni$ im Index von $k$ auf seinen nach dem Modul $2n$ genommenen Rest $2m$ reducirt:
\[
  K_\nu = k_{2m+\nu}.
\]
\DWPage{II}{155}Es ist mithin $\Omega_0 = \omega_{2m}$ und folglich $\Phi_0 = \varphi_{2m}$, d.\,h.\ die zweite Form ist in der zur ersten gehörigen Periode enthalten und entspricht in dieser dem Index $2m$. Formen aus verschiedenen Perioden können demnach nicht äquivalent sein.

\par\Needspace{7\baselineskip}%
\DWSection{\S.~7.}

Nachdem wir den schwierigsten Satz der Theorie der quadratischen Formen von positiver Determinante auf eine einfache Weise bewiesen haben, bleibt uns noch mit wenigen Worten anzudeuten, wie die übrige Lehre in denjenigen Punkten, die nicht sowohl auf diesem Satze als vielmehr auf der Begründung desselben beruhen, unserem Beweise gemäss zu modificiren ist.

Da die Operationen, durch welche man die Äquivalenz zweier Formen erkennt, immer eine erste Substitution ergeben, durch welche die eine Form in die andere übergeht, so bleibt hinsichtlich der Äquivalenz nur noch die Aufgabe, aus einer gegebenen Transformation einer Form in eine andere alle übrigen abzuleiten. Diese Aufgabe wird leicht auf die einfachere zurückgeführt, alle Transformationen einer Form in sich selbst darzustellen, und man kann dabei voraussetzen, dass die Coefficienten der Form ohne gemeinschaftlichen Theiler sind, da jede Substitution, durch welche eine Form in sich selbst übergeht, bei der durch Entfernung des gemeinschaftlichen Theilers entstandenen neuen Form denselben Erfolg hervorbringt und umgekehrt. Ist nun $(a, b, c)$ eine Form, deren Coefficienten $a, b, c$ keinen gemeinschaftlichen Theiler haben, so wird der grösste gemeinschaftliche Theiler von $a, 2b, c$, den wir, positiv genommen, $\sigma$ nennen wollen, $1$ oder $2$ sein, von welchen beiden Fällen der letztere übrigens nur stattfinden kann, wenn die Determinante $D = b^2 - ac$ die Form $4h + 1$ hat. Dies vorausgesetzt, beweist man\footnote{Disq.\ arith.\ pag.~181 oder \scn{Crelle}'s Journal Band 24 S.~328\textsuperscript{1)}. Der am letzteren Orte gegebene Beweis gilt für complexe Zahlen, bleibt aber wörtlich für reelle anwendbar, wenn man unter dem dort gebrauchten Zeichen $\omega$ dasselbe versteht, was hier mit $\sigma$ bezeichnet ist.\par\noindent\hspace*{1.2em}\textsuperscript{1)}\,Bd.~I, S.~573 dieser Ausgabe von G.~Lejeune Dirichlet's Werken.\Sig{K.}}, dass alle Substitutionen $\begin{pmatrix}\alpha, & \beta \\ \gamma, & \delta\end{pmatrix}$, welche die Form in sich selbst verwandeln, durch die Gleichungen:
\[
  \alpha = \frac{t - bu}{\sigma},\qquad \beta = -\frac{cu}{\sigma},\qquad \gamma = \frac{au}{\sigma},\qquad \delta = \frac{t + bu}{\sigma}
\]
erhalten werden, wenn man in diese alle ganzen Zahlen $t, u$ einsetzt, welche \DWPage{II}{156}der Gleichung:
\[
  t^2 - Du^2 = \sigma^2
\]
genügen, und zeigt zugleich, dass die vollständige Auflösung dieser unbestimmten Gleichung leicht aus der in den kleinsten positiven Zahlen ausgedrückten Auflösung abzuleiten ist.

Man kann nun den Zusammenhang zwischen beiden Problemen zur Auflösung der unbestimmten Gleichung benutzen, da sich das Transformationsproblem für den Fall einer reducirten Form direct lösen lässt. Wir können hierbei $a$ in der reducirten Form positiv voraussetzen und uns auf die Betrachtung derjenigen Substitutionen beschränken, deren Coefficienten $\alpha, \beta, \gamma, \delta$ sämmtlich positiv sind. Ist:
\[
  \omega = (k_0, k_1, k_2, \ldots, k_{2n-1};\; k_0, k_1, \ldots)
\]
der normale periodische Kettenbruch, welcher die erste der zur Form $(a, b, c)$ gehörigen Wurzeln darstellt, und bezeichnen $\frac{\gamma}{\alpha}, \frac{\delta}{\beta}$ zwei auf einander folgende Näherungswerthe desselben, deren zweiter dem Endgliede $k_{2n-1}$ irgend einer Periode entspricht, so hat man:
\[
  \alpha\delta - \beta\gamma = 1,\qquad \omega = \frac{\gamma + \delta\omega}{\alpha + \beta\omega},
\]
aus welchen Gleichungen nach \S.~3, II, wenn man die dort vorkommenden Formen identisch voraussetzt, folgt, dass unsere Form durch die aus vier positiven Coefficienten gebildete Substitution $\alpha, \beta, \gamma, \delta$ in sich selbst übergeht. Umgekehrt ist leicht zu zeigen, dass man alle Substitutionen der bezeichneten Art auf diese Weise erhält. Sind nämlich $\alpha, \beta, \gamma, \delta$ die Coefficienten einer solchen, so schliesst man aus \S.~3, I, dass obige zwei Gleichungen stattfinden. Giebt man nun der zweiten, welche für beide Wurzeln $\omega$ gilt, die Form:
\[
  \beta\omega^2 + (\alpha - \delta)\omega - \gamma = 0,
\]
und bemerkt, dass von diesen Wurzeln die erste zwischen $1$ und $\infty$, die zweite zwischen $-1$ und $0$ liegt, so folgt, dass die linke Seite für $\omega = 1$ negativ, für $\omega = -1$ positiv sein muss. Man erhält so die beiden Ungleichheiten:
\[
  \gamma - \alpha > \beta - \delta,\qquad \delta - \gamma > \alpha - \beta,
\]
aus welchen leicht diese neuen:
\[
  \delta > \gamma,\qquad \gamma \geqq \alpha
\]
\DWPage{II}{157}abgeleitet werden.\footnote{Die beiden ersteren Ungleichheiten können, da $\gamma$ positiv und $\alpha\delta - \beta\gamma = 1$ ist, in folgende transformirt werden:
\[
  (\gamma - \alpha)(\gamma + \delta) > -1,\qquad (\delta - \gamma)(\alpha + \gamma) > 1,
\]
aus welchen, da $\gamma + \delta$ und $\alpha + \gamma$ positiv sind, direct zu ersehen ist, dass die beiden Ungleichheiten:
\[
  \gamma - \alpha \geqq 0,\qquad \delta - \gamma > 0
\]
bestehen müssen.\hfill K} Die Richtigkeit der ersten ergiebt sich, indem man von der entgegengesetzten Annahme $\delta \leqq \gamma$ ausgeht, aus welcher, wegen $\alpha\delta > \beta\gamma$, $\alpha > \beta$ oder $\alpha - \beta > 0$, und dann, nach der zweiten der obigen Ungleichheiten, $\delta > \gamma$ folgt. Setzt man zweitens $\alpha > \gamma$, so kann nicht zugleich $\delta > \beta$ sein, da dann $\alpha\delta$ um wenigstens $3$ Einheiten grösser als $\beta\gamma$ sein würde. Aus $\beta - \delta \geqq 0$ folgt aber nach der ersten der obigen Ungleichheiten: $\gamma > \alpha$. Da so die Annahme $\alpha > \gamma$ auf einen Widerspruch führt, so ist nothwendig $\gamma \geqq \alpha$.

Es finden hiernach alle in \S.~2, II gemachten Voraussetzungen statt, und man hat:
\[
  \frac{\gamma}{\alpha} = (l, m, \ldots, r),\qquad \frac{\delta}{\beta} = (l, m, \ldots, r, s),\qquad \omega = (l, m, \ldots, r, s, \omega).
\]

Setzt man für die erste Wurzel $\omega$ obige Entwickelung ein, so erhält man zwei gleiche und folglich identische normale Kettenbrüche, so dass die Reihe $l, m, \ldots, r, s$ nothwendig aus einer oder mehreren Perioden $k_0, k_1, \ldots, k_{2n-1}$ besteht und $\frac{\gamma}{\alpha}, \frac{\delta}{\beta}$, wie vorhin behauptet wurde, zwei auf einander folgende dem Ende einer Periode entsprechende Näherungswerthe sind. Da nun $\alpha, \beta, \gamma, \delta$ offenbar wachsen, wenn man von einer Periode zur folgenden übergeht, so werden die kleinsten positiven Substitutionscoefficienten dem Ende der ersten Periode entsprechen, und man überzeugt sich auch leicht, dass sie in den oben angeführten Gleichungen aus den kleinsten positiven Werthen von $t$ und $u$ erhalten werden. Nach der ersten und vierten jener Gleichungen ist nämlich:
\[
  \alpha\delta = \frac{t^2 - b^2 u^2}{\sigma^2} = \frac{t^2 - Du^2}{\sigma^2} - \frac{acu^2}{\sigma^2} = 1 - \frac{acu^2}{\sigma^2}.
\]
Da nun $-ac$ positiv ist, so haben $\alpha$ und $\delta$ immer dasselbe Zeichen, welches wegen:
\[
  \alpha + \delta = \frac{2t}{\sigma}
\]
das Zeichen von $t$ ist. Ebenso sieht man aus den Ausdrücken für $\beta$ und $\gamma$, \DWPage{II}{158}dass auch diese, wenn sie nicht beide Null sind, was $u = 0$ voraussetzt, im Zeichen mit $u$ übereinstimmen. Die oben untersuchten positiven Substitutionen $\alpha, \beta, \gamma, \delta$ werden also aus positiven $t, u$ erhalten, und da $\beta, \gamma$ mit $u$ wachsen, so entspricht die in den kleinsten Zahlen ausgedrückte Substitution den kleinsten positiven Werthen von $t, u$, die folglich, sobald jene aus dem Kettenbruche bestimmt ist, durch die Gleichungen:
\[
  t = \frac{\sigma}{2}(\delta + \alpha),\qquad u = \frac{\sigma}{2b}(\delta - \alpha)
\]
gefunden werden.

\DWRule

\DWHyph{french}%
\DWItemTitle{14_binary_pos_det_fr}{XIV}{159}{Simplification de la théorie des formes binaires du second degré à déterminant positif.}{Par M.~G.~Lejeune Dirichlet.\\ Liouville, Journal de Mathématiques pures et appliquées, Série II, Tome II, p.~353--376.}{Simplification de la théorie des formes binaires (trad. Hoüel)}
\DWCrossNote{Deutsches Original: \DWHistTo{13_binary_pos_det}{XIII, S.~139}.}

\begin{center}
\DWPage{II}{161}{\small Lu à l'Académie des Sciences de Berlin le 13 juillet 1854.\par}
{\small [Traduit de l'Allemand par M.~\scn{Jules Hoüel}.\footnotemark]\par}
\end{center}
\footnotetext{Nous sommes heureux de pouvoir joindre à la traduction de M.~\scn{Hoüel} une \emph{addition} (relative au \S~VII) que l'auteur même du Mémoire, M.~\scn{Dirichlet}, a bien voulu nous remettre au mois d'août dernier, et l'extrait d'une Lettre qu'il nous a adressée plus tard au sujet du \S~IV.\par\noindent\hfill (\scn{J.~Liouville}.)}
\DWRule[0.18\linewidth]

Plus le domaine de l'arithmétique transcendante s'est agrandi, depuis l'époque mémorable de la publication de l'ouvrage de \scn{Gauss} et par les travaux qui l'ont suivie, plus il est à désirer que l'accès de cette belle branche de l'analyse soit rendu plus facile par des simplifications apportées à ses éléments. C'est pour arriver à ce but que déjà, dans plusieurs de mes Mémoires, j'ai fait précéder mes propres recherches de nouvelles démonstrations des propositions connues sur lesquelles je m'appuyais. Le présent travail, consacré à la théorie des formes quadratiques à déterminants positifs, a aussi pour but une simplification analogue. On sait que cette théorie, sous sa forme actuelle, exige des considérations très détaillées, et que l'on peut écarter, comme on le verra par l'exposition suivante. Je vais commencer par quelques remarques sur les fractions continues; bien que ces remarques ne contiennent aucun fait nouveau, il n'en est pas moins utile de les placer ici sous la forme qui convient à l'application que nous devons en faire.

\par\Needspace{7\baselineskip}%
\DWSection{\S~1.}

Nous désignerons, dans ce qui va suivre, une fraction continue
\[
  \alpha + \cfrac[l]{1}{\beta + \cfrac[l]{1}{\gamma + \ddots}}
\]
\DWPage{II}{162}d'un nombre de termes fini ou infini, par la notation
\[
  (\alpha, \beta, \gamma, \ldots);
\]
et d'abord observons que nous n'aurons à considérer que des fractions continues dont tous les termes seront des nombres entiers, à l'exception bien entendu, du dernier, dans le cas où, le développement n'étant pas poussé jusqu'au bout, ce dernier terme, considéré comme un quotient complet, peut avoir une valeur quelconque. Les fractions continues dont la considération est la plus importante dans les recherches sur les nombres, sont celles dont tous les termes, excepté le premier (qui peut aussi être nul), ont des valeurs positives. Une quantité irrationnelle positve\Sic{14} $\omega$ peut s'exprimer d'une seule manière par une fraction continue de cette espèce; et l'expression de $\omega$ sous cette forme, ou, si $\omega$ est négatif, l'expression de sa valeur absolue précédée du signe $-$, est ce que nous appellerons le développement \emph{normal} de $\omega$ en fraction continue.

Le problème que nous devons traiter d'abord est celui-ci: D'une fraction continue de la forme
\[
  \omega = (\alpha, \beta, \ldots, \mu, \nu, p, q, r, \ldots, u, v, \ldots),
\]
où les termes ne commencent à être tous positifs qu'à partir de $p$ inclusivement, déduire le développement normal de la quantité irrationnelle $\omega$. Il est aisé de montrer que l'on peut atteindre ce but par une série de transformations n'affectant en rien les termes qui suivent un terme suffisamment éloigné $u$, et que la différence entre le nombre des nouveaux termes qui se trouvent finalement introduits à la place de $\alpha, \beta, \ldots, u$ et le nombre des termes primitifs sera paire ou impaire, suivant que $\omega$ est positif ou négatif.

Pour nous en convaincre, considérons d'abord le cas où $\nu$ n'est pas le premier terme. Dans cette hypothèse, on peut remplacer $\mu$, $\nu$ et quelques-uns des termes qui les suivent immédiatement, tous les autres restant sans altération, par de nouveaux termes dont le nombre a une différence paire avec le nombre des anciens termes, et qui, à l'exception du premier (lequel peut être nul ou négatif), sont tous positifs, de sorte que l'irrégularité du développement donné recule au moins d'un rang. Dans cette transformation partielle, il faut distinguer divers cas, selon que $\nu$ a une valeur nulle ou une valeur négative $-n$. Dans le premier cas, les trois termes, $\mu$, $0$, $p$ doivent être remplacés par le terme unique $\mu+p$. Le second cas se subdivise en trois autres, suivant que l'on a
\[
  n > 1;\qquad n = 1,\quad p > 1;\qquad n = 1,\quad p = 1.
\]
\DWPage{II}{163}Dans ces trois cas, on se servira respectivement des trois équations suivantes, qu'il est facile de vérifier,
\begin{align*}
  (\mu, -n, p, q, \ldots\ldots) &= (\mu-1, 1, n-2, 1, p-1, q, \ldots),\footnotemark \\
  (\mu, -1, p, q, \ldots\ldots) &= (\mu-2, 1, p-2, q, \ldots), \\
  (\mu, -1, 1, q, r, s, \ldots) &= (\mu-q-2, 1, r-1, s, \ldots).
\end{align*}
\footnotetext{\scn{Lagrange} avait déjà remarqué (Mémoires de l'Académie de Berlin, année 1768, page 152) que l'on peut débarrasser une fraction continue de ses termes négatifs; mais l'équation qu'il donne pour remplir cet objet, laquelle n'est autre chose que la première de nos trois équations, n'est pas suffisante, parce que, dans le cas de $n = 1$, elle introduit un nouveau terme négatif, et si l'on veut le faire disparaître en appliquant de nouveau la même opération, on retombe sur la fraction continue proposée.}%
On voit qu'une telle transformation partielle fait varier, suivant le cas, le nombre des termes de $2$, $0$, $-2$ unités; et il est à peine besoin d'avertir que lorsqu'une des différences $n-2$, $p-1$, $p-2$, $r-1$, qui, d'après nos suppositions, ne sauraient être négatives, se réduit à zéro, il faut remplacer le terme nul et les deux termes positifs qui le précèdent et le suivent immédiatement, par un seul terme égal à la somme de ces deux termes.

Par un emploi répété de ce procédé, on parvient à rendre positifs tous les termes, à partir du second inclusivement. Si alors le premier terme n'est pas négatif, l'opération est terminée, et le résultat est conforme à ce qui a été dit plus haut, puisque tous les changements introduits successivement dans le nombre des termes sont exprimés par des nombres pairs. Si au contraire le premier terme a une valeur négative $-a$, la fraction continue étant de la forme
\[
  \omega = (-a, b, c, d, \ldots),
\]
on remplacera celle-ci, suivant qu'on aura
\[
  b > 1 \quad \text{ou} \quad b = 1,
\]
par la première ou la seconde des deux expressions
\begin{align*}
  \omega &= -(a-1, 1, b-1, c, \ldots), \\
  \omega &= -(a-1, c+1, d, \ldots),
\end{align*}
de sorte que le résultat sera encore ramené à l'énoncé donné ci-dessus.

\par\Needspace{7\baselineskip}%
\DWSection{\S.~II.}

1\textsuperscript{o}. Si, entre deux quantités $\omega$, $\Omega$ et les nombres entiers $\alpha$, $\beta$, $\gamma$, $\delta$, dont le premier n'est pas nul, on a les relations
\[
  \omega = \frac{\gamma+\delta\Omega}{\alpha+\beta\Omega},\qquad \alpha\delta-\beta\gamma = 1,
\]
\DWPage{II}{164}on peut toujours former une équation telle que
\[
  \omega = (\lambda, m, \ldots, r, \sigma, \Omega),
\]
le premier et le dernier des nombres entiers $\lambda$, $m$, $\ldots$, $r$, $\sigma$ pouvant seuls être nuls ou négatifs, tandis que les intermédiaires, quand ils ne manquent pas tout à fait, sont positifs et en nombre pair.

Comme on peut, d'après la forme que nous avons supposée aux deux équations, changer simultanément tous les signes de $\alpha$, $\beta$, $\gamma$, $\delta$, il est permis de supposer $\alpha$ positif. Si l'on a maintenant $\alpha = 1$, il en résulte immédiatement
\[
  \omega = \frac{\gamma+(\beta\gamma+1)\Omega}{1+\beta\Omega} = (\gamma, \beta, \Omega).
\]
Si $\alpha > 1$, changeons, par la méthode ordinaire, $\frac{\gamma}{\alpha}$ en fraction continue, en faisant les divisions de manière à avoir toujours des restes positifs. On obtiendra ainsi la fraction continue
\[
  \frac{\gamma}{\alpha} = (\lambda, m, \ldots, r),
\]
où le terme $\lambda$ est le seul qui puisse être nul ou négatif, et où le nombre des termes $m$, $\ldots$, $r$ peut être supposé pair; car le terme $r$, pour lequel on a d'abord obtenu une valeur plus grande que l'unité, peut, s'il est nécessaire, se décomposer en $(r-1, 1)$. Les réduites successives de cette fraction continue,
\[
  \frac{\lambda}{1},\quad \frac{\lambda m+1}{m},\quad \ldots,\quad \frac{\varphi}{f},\quad \frac{\gamma}{\alpha},
\]
étant irréductibles et ayant des dénominateurs positifs, la dernière de ces réduites aura non seulement la même valeur, mais aussi les mêmes termes que $\frac{\gamma}{\alpha}$. Comme on a de plus, par une propriété connue,
\[
  \alpha\varphi - \gamma f = 1,
\]
il vient, en comparant cette relation avec celle qui a lieu entre $\alpha$, $\beta$, $\gamma$, $\delta$,
\[
  \beta = \alpha\sigma+f,\qquad \delta = \gamma\sigma+\varphi,
\]
$\sigma$ étant un nombre entier. La fraction $\frac{\delta}{\beta}$ peut donc, au moyen du nouveau terme $\sigma$, être introduite dans la série des réduites, et l'on a
\[
  \omega = (\lambda, m, \ldots, r, \sigma, \Omega).
\]

2\textsuperscript{o}. Il faut encore, pour ce qui va suivre, examiner de plus près le cas particulier où $\alpha$, $\beta$, $\gamma$, $\delta$ sont tous positifs, et satisfont en même temps aux \DWPage{II}{165}conditions
\[
  \gamma \geqq \alpha,\qquad \delta > \gamma.
\]
Il est facile de voir que $\lambda$ et $\sigma$ sont alors positifs. Si $\alpha = 1$, cela résulte immédiatement de notre hypothèse, puisque, dans ce cas, $\lambda = \gamma$, $\sigma = \beta$. Si, au contraire, $\alpha > 1$, il est au moins tout d'abord évident que $\lambda$, qui est égal, d'après ce qui précède, au nombre entier immédiatement inférieur à $\frac{\gamma}{\alpha}$, doit être positif. On peut s'assurer comme il suit qu'il en est de même pour $\sigma$. Puisque $\lambda$ est positif, les numérateurs des réduites que nous avons formées plus haut seront aussi positifs, et iront en croissant à partir du premier inclusivement, de sorte que l'on a aussi $\gamma > \varphi$. Or, de ce que $\delta = \gamma\sigma+\varphi$, il en résulterait, si l'on supposait $\sigma = 0$,
\[
  \delta = \varphi < \gamma,
\]
et si l'on supposait $\sigma$ négatif, $\delta$ serait aussi négatif, contrairement à notre hypothèse.

Désignons, pour plus d'uniformité, par $l$, $s$ les nombres positifs $\lambda$, $\sigma$; on aura, dans le cas particulier que nous considérons,
\[
  \frac{\gamma}{\alpha} = (l, m, \ldots, r),\qquad
  \frac{\delta}{\beta} = (l, m, \ldots, r, s),\qquad
  \omega = (l, m, \ldots, r, s, \Omega),
\]
les termes $l$, $m$, $n$, $\ldots$, $r$, $s$ étant tous positifs et en nombre pair.

\par\Needspace{7\baselineskip}%
\DWSection{\S.~III.}

Passons maintenant à l'objet principal de ce Mémoire, et remarquons d'abord que toutes les formes quadratiques
\[
  ax^2 + 2bxy + cy^2 = (a, b, c),
\]
dont nous nous occuperons, auront le même déterminant positif
\[
  D = b^2 - ac;
\]
nous en avertissons ici une fois pour toutes. Le nombre entier et positif $D$ est arbitraire, avec cette seule restriction qu'il ne peut être égal à un carré. Les coefficients extrêmes $a$, $c$, étant, en vertu de notre hypothèse, différents de zéro il est évident que, dès qu'on connaît, outre $D$, le coefficient moyen et l'un des deux extrêmes, l'autre extrême sera complètement déterminé, et partant la forme elle-même le sera aussi.

A chaque forme $(a, b, c,)$, nous ferons correspondre une équation
\[
  a + 2b\omega + c\omega^2 = 0,
\]
\DWPage{II}{166}formée avec les mêmes coefficients, et dont nous représenterons toujours les racines sous la forme
\[
  \omega = \frac{-b \mp \sqrt{D}}{c},
\]
de telle sorte que le troisième coefficient $c$ non altéré forme le dénominateur. Cela posé, les deux valeurs de $\omega$, qui correspondent au signe supérieur et au signe inférieur, seront désignées, pour les distinguer, par les noms respectifs de \emph{première} et de \emph{seconde} racine appartenant à la forme $(a, b, c)$. On voit aisément qu'une forme est complètement déterminée lorsqu'on connaît son déterminant et l'une des racines qui lui appartiennent. Car si une même quantité appartient à la fois, soit comme première racine, soit comme seconde racine, à deux formes $(a, b, c)$, $(A, B, C)$, on aura l'égalité
\[
  \frac{-b \mp \sqrt{D}}{c} = \frac{-B \mp \sqrt{D}}{C},
\]
dans laquelle il faut prendre ensemble, soit les signes supérieurs, soit les signes inférieurs. Il en résultera immédiatement, à cause de l'irrationalité de $\sqrt{D}$, $B = b$, $C = c$; donc les deux formes sont identiques.

Lorsque nous dirons que deux formes
\begin{equation}\tag{1}
  ax^2 + 2bxy + cy^2,\qquad AX^2 + 2BXY + CY^2,
\end{equation}
sont équivalentes, nous entendrons toujours qu'il s'agit de l'équivalence propre, de sorte que cette supposition implique l'existence d'une substitution
\begin{equation}\tag{2}
  x = \alpha X + \beta Y,\qquad y = \gamma X + \delta Y,
\end{equation}
que je désignerai par $\begin{pmatrix}\alpha, & \beta \\ \gamma, & \delta\end{pmatrix}$ et dont les coefficients satisfont à la condition
\begin{equation}\tag{3}
  \alpha\delta - \beta\gamma = 1,
\end{equation}
et par laquelle la première forme se change en la seconde. Au moyen d'une telle substitution, en résolvant les équations (2) par rapport à $X$ et à $Y$, on en déduit une autre substitution semblable par laquelle la seconde forme se change en la première.

On sait que, dans certains cas particuliers, outre les substitutions dont nous venons de parler, il y en a d'autres qui servent aussi à passer d'une forme à une autre forme équivalente, et qui, au lieu de satisfaire à l'équation (3), satisfont à celle-ci
\[
  \alpha\delta - \beta\gamma = -1.
\]

\DWPage{II}{167}Nous avertissons ici expressément que nous excluons tout à fait cette dernière espèce de substitutions.

Après les préliminaires que nous avons posés, il est facile de démontrer les propositions suivantes:

1\textsuperscript{o}. Entre les racines correspondantes, ou de même nom, $\omega$, $\Omega$, appartenant aux formes équivalentes (1), et les coefficients de la substitution (2), on a toujours la relation
\begin{equation}\tag{4}
  \omega = \frac{\gamma+\delta\Omega}{\alpha+\beta\Omega}.
\end{equation}

Mettons l'équation que nous voulons démontrer sous la forme
\[
  \Omega = \frac{\gamma-\alpha\omega}{\beta\omega-\delta},
\]
remplaçons $\omega$ par sa valeur, et faisons disparaître l'irrationalité du dénominateur; le second membre, en vertu des équations
\[
  \alpha\delta - \beta\gamma = 1,\qquad D = b^2 - ac,
\]
deviendra
\[
  \frac{-M \mp \sqrt{D}}{N}
\]
en posant
\[
  M = a\alpha\beta + b(\alpha\delta+\beta\gamma) + c\gamma\delta,\qquad N = a\beta^2 + 2b\beta\delta + c\delta^2.
\]
Or les expressions de $M$ et de $N$ coïncidant avec celles que l'on obtient pour $B$ et $C$ lorsqu'on applique la substitution (2) à la première des formes (1), notre assertion est démontrée.

2\textsuperscript{o}. Si l'équation (4) a lieu pour un couple de racines correspondantes $\omega$, $\Omega$ appartenant aux formes (1), et que les nombres entiers $\alpha$, $\beta$, $\gamma$, $\delta$ satisfassent en même temps à la condition (3), les deux formes sont équivalentes, et la première se change dans la seconde par la substitution (2).

D'après l'hypothèse, on trouve sans nouveau calcul
\[
  \frac{-B \mp \sqrt{D}}{C} = \frac{-M \mp \sqrt{D}}{N},
\]
où l'on doit prendre ensemble, soit les signes supérieurs, soit les signes inférieurs. On a par conséquent
\[
  B = M,\qquad C = N,
\]
c'est-à-dire que la forme dans laquelle $(a, b, c)$ se change par la substitution (2) coïncide avec la forme $(A, B, C)$.

\DWPage{II}{168}Il va sans dire d'ailleurs que si l'équation (4) a lieu pour un des couples de racines, elle a aussi lieu pour l'autre.

3\textsuperscript{o}. Nous aurons souvent à considérer, dans ce qui suit, des formes contiguës, c'est-à-dire des formes liées entre elles comme les formes
\[
  (a, b, a'),\qquad (a', b', a''),
\]
de telle sorte que le dernier coefficient de l'une soit égal au premier coefficient de l'autre, tandis que leurs coefficients moyens $b$, $b'$ satisfont à la condition
\[
  b + b' \equiv 0 \Dmod{a'}.
\]
De pareilles formes sont toujours équivalentes. Car si l'on applique à la première la substitution $\begin{pmatrix}0, & 1 \\ -1, & \delta\end{pmatrix}$, qui remplit la condition (3), $\delta$ restant indéterminé, on obtient une nouvelle forme dont le premier coefficient est $= a'$, tandis que le second, $= -b-a'\delta$, devient égal au coefficient donné $b'$, si l'on pose
\[
  \delta = -\frac{b+b'}{a'}.
\]
Pour ces deux formes, l'équation (4), entre les deux racines correspondantes $\omega$, $\omega'$ qui leur appartiennent respectivement, devient
\[
  \omega = \delta - \frac{1}{\omega'},\quad \text{ou}\quad \omega' = -\frac{1}{\omega-\delta}.
\]

\par\Needspace{7\baselineskip}%
\DWSection{\S.~IV.}

Si les deux racines
\[
  \frac{-b-\sqrt{D}}{c},\qquad \frac{-b+\sqrt{D}}{c},
\]
qui appartiennent à la forme $(a, b, c)$ ont leurs valeurs absolues, la première supérieure, la seconde inférieure à l'unité, et que de plus ces racines soient de signe contraire, la forme est dite alors une forme \emph{réduite}. En vertu de la première condition, on a $b > 0$, et en vertu de la seconde $b < \sqrt{D}$. Le produit $-ac = D - b^2$ est donc positif, et les coefficients extrêmes $a$, $c$ sont de signe contraire. Il est évident en même temps que la première racine est de même signe que $a$ et de signe contraire à $c$.

Si la forme $(a, b, c)$ est une forme réduite, il en est de même aussi de la forme $(c, b, a)$; cela résulte de ce que chaque racine de l'une des formes \DWPage{II}{169}a pour valeur l'inverse de la racine \emph{non correspondante} appartenant à l'autre forme.

Pour un déterminant donné $D$, il n'existe qu'un nombre fini de formes réduites, qui s'obtiennent toutes en cherchant pour chaque valeur de $b < \sqrt{D}$ tous les diviseurs $c$, positifs ou négatifs, de $D-b^2$, dont les valeurs absolues soient comprises entre $\sqrt{D}+b$ et $\sqrt{D}-b$; puis en déterminant, pour chaque combinaison $b$, $c$ ainsi obtenue, le premier coefficient $a$ par la formule
\[
  a = -\frac{D-b^2}{c}.
\]

En conservant la notation du \S.~III, 3\textsuperscript{o}, supposons que $(a, b, a')$ soit une forme réduite donnée, et cherchons si, parmi les formes $(a', b', a'')$ contiguës à celle-là par la dernière partie, et dont les coefficients moyens sont déterminés par l'équation
\[
  b' = -b - a'\delta,
\]
il se trouve une ou plusieurs formes réduites. Pour cela, remarquons d'abord que, si $(a', b', a'')$ est une forme réduite, la première racine $\omega'$ appartenant à cette forme, devra être de signe contraire à la première racine $\omega$ appartenant à $(a, b, a')$, puisque le même nombre $a'$ entre dans l'une de ces formes comme premier coefficient, et dans l'autre comme troisième coefficient. Par conséquent, dans l'équation
\[
  \omega' = -\frac{1}{\omega-\delta},
\]
où $\omega$ est pris avec sa première valeur, il faut choisir le nombre entier arbitraire $\delta$ de telle sorte que $\omega'$ soit numériquement plus grand que l'unité, et de signe contraire à $\omega$. Cette condition, qui revient simplement à exiger que $\omega-\delta$ soit numériquement moindre que l'unité et de même signe que $\omega$, peut évidemment être satisfaite dans tous les cas, et ne peut l'être que d'une seule manière, en prenant $\delta$ égal au plus grand nombre entier contenu dans la valeur numérique de $\omega$, et lui donnant le signe de $\omega$. $\omega$ étant numériquement plus grand que l'unité, ce nombre entier $\delta$, qui est maintenant complètement déterminé, ne pourra jamais être nul. Il est donc ainsi démontré que, parmi les formes $(a', b', a'')$, il n'y a pas plus d'une forme réduite. Nous allons maintenant faire voir que la forme correspondante à la valeur de $\delta$ que nous venons de déterminer est réellement réduite. Supposons que, dans notre équation
\[
  \omega' = -\frac{1}{\omega-\delta},
\]
\DWPage{II}{170}$\omega$ désigne la seconde racine; $\omega$ sera de même signe que $-\delta$, puisque $\delta$ est de même signe que la première valeur de $\omega$. Le dénominateur $\omega-\delta$, dont le second terme est au moins égal à l'unité, est donc numériquement plus grand, et par conséquent $\omega'$ est numériquement moindre que l'unité, et son signe est le même que celui de $\delta$, et par suite aussi que celui de la première racine $\omega$; il est donc contraire à celui de la première racine $\omega'$, comme cela devait être.

Pour obtenir commodément le coefficient moyen $b'$ de la forme réduite $(a', b', a'')$, laquelle est maintenant complètement déterminée\footnote{Voir plus bas (page 375)\textsuperscript{1)} l'extrait d'une Lettre de M.~\scn{Dirichlet}. (J.~Liouville).\par\noindent\hspace*{1.2em}\textsuperscript{1)}\,Seite 180 dieses Bandes.\Sig{F.}}, remarquons que, d'après ce qui précède, si l'on pose
\[
  \omega - \delta = \sigma
\]
($\omega$ désignant la première racine), $\sigma$ sera numériquement moindre que l'unité et de même signe que $\omega$. Remplaçons $\delta$ par $\omega-\sigma$ dans l'équation
\[
  b' = -b - a'\delta,
\]
et substituons en même temps à $\omega$ sa valeur; on a ainsi
\[
  b' = \sqrt{D} + a'\sigma.
\]
De cette équation et de ce que la fraction $\sigma$ est de même signe que $\omega$ et par suite de signe contraire à $a'$, il résulte que $b'$ est compris entre $\sqrt{D}$ et $\sqrt{D} \mp a'$, en prenant le signe supérieur ou le signe inférieur, selon que $a'$ est positif ou négatif. Au moyen de cette condition, jointe à la congruence
\[
  b' \equiv -b \Dmod{a'},
\]
on déterminera facilement et sans ambiguïté la valeur de $b'$.

Par un raisonnement semblable, et que l'on peut encore simplifier en ramenant, d'après une remarque faite plus haut, la question à celle que l'on vient de traiter, on démontre qu'il existe une forme réduite, et une seule $({}'a, {}'b, a)$, contiguë par la première partie à la forme donnée.

\par\Needspace{7\baselineskip}%
\DWSection{\S.~V.}

Étant donnée une forme réduite $\varphi_0$, calculons la forme $\varphi_1$ contiguë à $\varphi_0$ par la dernière partie; calculons de même la forme $\varphi_2$ contiguë à $\varphi_1$, et ainsi de suite. Effectuons un calcul semblable de l'autre côté, et désignons par $\varphi_{-1}$ la forme contiguë à la proposée par la première partie, et ainsi de suite. On obtient ainsi la série suivante de formes équivalentes,
\[
  \ldots,\; \varphi_{-2},\; \varphi_{-1},\; \varphi_0,\; \varphi_1,\; \varphi_2,\; \ldots,
\]
\DWPage{II}{171}indéfinie dans les deux sens. Le nombre de formes réduites qui appartiennent à un déterminant donné étant fini, il en résulte évidemment que les formes contenues dans cette série ne sont pas toutes différentes entre elles; et en même temps que ces formes, ayant leurs premiers coefficients alternativement positifs et négatifs, deux d'entre elles ne peuvent être identiques que si la différence de leurs indices est paire. D'autre part, d'après la manière dont notre série a été formée, chaque terme détermine complètement le précédent et le suivant, d'où il suit que, si deux formes sont identiques, il en est de même de deux autres formes quelconques respectivement équidistantes des premières dans le même sens, c'est-à-dire telles, que la différence de leurs indices soit la même que celle des indices des premières. Chaque forme se reproduisant donc des deux côtés, soit $\varphi_{2n}$ la première des formes venant à la suite de $\varphi_0$ qui soit identique avec $\varphi_0$. Alors les formes
\[
  \varphi_0,\; \varphi_1,\; \varphi_2,\; \ldots,\; \varphi_m,\; \ldots,\; \varphi_{2n-1}
\]
seront toutes différentes entre elles. En effet, nous supposons déjà que la première n'est identique avec aucune des suivantes, et s'il s'en trouvait parmi celles-ici\Sic{15} deux qui fussent identiques, et dont les indices différassent de $2h$, il faudrait, d'après la remarque que nous avons faite, que $\varphi_0$ fût aussi identique avec $\varphi_{2h}$, ce qui est évidemment contraire à notre supposition, puisque $2h < 2n$. Les $2n$ formes considérées composent ainsi une période qui se répète à l'infini dans les deux sens, de sorte que deux formes $\varphi_\mu$, $\varphi_\nu$ sont ou ne sont pas identiques, selon que leurs indices satisfont ou ne satisfont pas à la congruence
\[
  \mu \equiv \nu \Dmod{2n}.
\]
Il est clair du reste qu'on peut faire commencer la période à l'un quelconque de ses termes, et que notre série peut aussi s'obtenir par la répétition de la période suivante, composée des mêmes formes,
\[
  \varphi_m,\; \varphi_{m+1},\; \ldots,\; \varphi_{2n-1},\; \varphi_0,\; \varphi_1,\; \ldots,\; \varphi_{m-1}.
\]

Puisque, d'après le \S.~III, une forme $\varphi_\nu$ et les racines $\omega_\nu$ appartenant à cette forme se déterminent réciproquement, la condition nécessaire et suffisante pour l'égalité de deux racines correspondantes $\omega_\mu$, $\omega_\nu$ est donnée aussi par la congruence
\[
  \mu \equiv \nu \Dmod{2n}.
\]

Désignons de plus par $\delta_\nu$ le plus grand nombre entier contenu dans la valeur absolue de la première racine $\omega_\nu$, et pris avec le signe de $\omega_\nu$, on aura \DWPage{II}{172}(\S.~IV) entre les racines correspondantes $\omega_\nu$, $\omega_{\nu+1}$ l'équation
\[
  \omega_\nu = \delta_\nu - \frac{1}{\omega_{\nu+1}}.
\]
Puisque $\delta_\nu$ est complètement déterminé par la première racine $\omega_\nu$, la congruence $\mu \equiv \nu \Dmod{2n}$ entraînera l'égalité $\delta_\mu = \delta_\nu$. Mais la réciproque ne s'ensuit pas.

Comme on peut attribuer indifféremment l'indice zéro à un terme quelconque de la série, nous conviendrons, pour éviter des distinctions inutiles, que les premiers coefficients des formes d'indices pairs seront positifs. D'après cette convention, le signe de chaque première racine $\omega_\nu$ et celui de la valeur correspondante de $\delta_\nu$ seront celui de $(-1)^\nu$, tandis que la seconde racine $\omega_\nu$ aura le signe contraire.

Nous désignerons enfin par $k_\nu$ la valeur absolue de $\delta_\nu$, de sorte que
\[
  \delta_\nu = (-1)^\nu k_\nu,
\]
et l'on aura encore
\[
  k_\mu = k_\nu,
\]
lorsque $\mu$ et $\nu$ seront congrus suivant le module $2n$.

Multiplions l'équation précédente
\[
  \omega_\nu = \delta_\nu - \frac{1}{\omega_{\nu+1}} = (-1)^\nu k_\nu - \frac{1}{\omega_{\nu+1}},
\]
et toutes les équations analogues qui viennent à la suite, par $\pm 1$, $\mp 1$ alternativement, suivant que $\nu$ sera pair ou impair; il viendra
\[
  \pm\omega_\nu = k_\nu + \frac{1}{\mp\omega_{\nu+1}},\qquad
  \mp\omega_{\nu+1} = k_{\nu+1} + \frac{1}{\pm\omega_{\nu+2}},\qquad \cdots\ .
\]
Si l'on suppose que les racines correspondantes $\omega_\nu$, $\omega_{\nu+1}$, $\omega_{\nu+2}$, $\ldots$ soient les premières racines, alors $\pm\omega_\nu$, $\mp\omega_{\nu+1}$, $\pm\omega_{\nu+2}$, $\ldots$ seront des quantités positives plus grandes que l'unité. On obtient ainsi le développement normal en fraction continue périodique par\Sic{16}
\[
  \pm\omega_\nu = (k_\nu, k_{\nu+1}, k_{\nu+2}, \ldots),
\]
ou
\[
  \omega_\nu = (-1)^\nu (k_\nu, k_{\nu+1}, \ldots, k_{2n+\nu-1};\; k_\nu, k_{\nu+1}, \ldots).
\]

Pareillement, de l'équation
\[
  \omega_{\nu-1} = \delta_{\nu-1} - \frac{1}{\omega_\nu},
\]
\DWPage{II}{173}que l'on peut écrire sous la forme
\[
  \frac{1}{\omega_\nu} = \delta_{\nu-1} - \frac{1}{\left(\dfrac{1}{\omega_{\nu-1}}\right)},
\]
et des équations anologues\Sic{17} qui la précèdent, on peut tirer la valeur inverse de la seconde racine
\[
  \frac{1}{\omega_\nu} = (-1)^{\nu-1}(k_{\nu-1}, k_{r-2}\Sic{18}, \ldots, k_{\nu-2n};\; k_{\nu-1}, k_{\nu-2}, \ldots),
\]
et l'on voit que la période qui se présente ici, et dont les termes peuvent s'écrire ainsi:
\[
  k_{2n+\nu-1},\; k_{2n+\nu-2},\; \ldots,\; k_{\nu+1},\; k_\nu,
\]
s'obtient en renversant l'ordre des termes de la période qui correspond au développement de la première racine.

Il est encore à remarquer que, pour la série de nombres dont $k_\mu$ est le terme général, une période de $2n$ termes est la plus courte période d'un nombre pair de termes dont la répétition puisse produire cette série. Car, s'il en existait une plus courte de $2m$ termes, il résulterait alors du développement que nous avons trouvé pour la première racine $\omega_\nu$, que $\omega_0$ coïnciderait avec $\omega_{2m}$, et par suite aussi $\varphi_0$ avec $\varphi_{2m}$, tandis qu'au contraire nous avons supposé que $2n$ était le plus petit indice qui donnât $\varphi_{2n}$ identique avec $\varphi_0$.

Observons enfin que la totalité des formes réduites appartenant à un déterminant donné peut toujours se partager en périodes comme celles que nous avons considérées dans ce paragraphe. Après avoir calculé, en partant d'une certaine forme réduite, la période dont cette forme fait partie, si cette période ne contient pas toutes les formes réduites, on procède de la même manière en partant d'une des formes restantes. La seconde période ainsi trouvée se compose de formes toutes différentes entre elles, et évidemment différentes aussi de celles de la première période. On continuera de cette manière à calculer de nouvelles périodes, jusqu'à ce qu'on ait épuisé toutes les formes réduites.

\par\Needspace{7\baselineskip}%
\DWSection{\S.~VI.}

Abordons maintenant le problème qui consiste à décider si deux formes données, sont ou ne sont pas équivalentes. Comme on peut aisément, de chaque forme, déduire une forme réduite qui lui soit équivalente, et que d'ailleurs les \DWPage{II}{174}formes qui appartiennent à la même période sont toujours équivalentes, il ne reste plus qu'à rechercher si des formes appartenant à des périodes différentes peuvent être équivalentes. Dans cette recherche, il est évident que les deux formes que l'on doit comparer peuvent être choisies arbitrairement parmi celles de leurs périodes respectives. Nous supposerons en conséquence que les premiers coefficients des deux formes
\[
  \varphi_0 = (a, b, c),\qquad \Phi_0 = (A, B, C)
\]
sont positifs; nous attribuerons à chacune d'elles, dans sa période, l'indice zéro; nous conserverons, pour la période de la première, toutes les notations du \S.~V, et nous emploierons pour la période de la seconde les lettres capitales correspondantes; de sorte que les premières racines appartenant à nos deux formes seront représentées par les fractions continues normales:
\[
  \omega_0 = (k_0, k_1, k_2, \ldots),\qquad \Omega_0 = (K_0, K_1, K_2, \ldots).
\]
Si l'on suppose maintenant que les deux formes soient équivalentes, et que la première se change en la seconde par la substitution $\begin{pmatrix}\alpha, & \beta \\ \gamma, & \delta\end{pmatrix}$, on aura par le \S.~III, 1\textsuperscript{o},
\[
  \alpha\delta - \beta\gamma = 1,\qquad \omega_0 = \frac{\gamma+\delta\Omega_0}{\alpha+\beta\Omega_0}.
\]
Il est aisé de voir que $\alpha$ ne peut pas être nul. Car on aurait alors
\[
  \gamma = \pm 1,
\]
et par suite
\[
  A = c,
\]
ce qui est contraire à l'hypothèse que l'on a faite sur les signes des coefficients. Nous avons donc, d'après le \S.~II, 1\textsuperscript{o}, une équation de la forme
\[
  \omega_0 = (\lambda, m, \ldots, r, \sigma, \Omega_0) = (\lambda, m, \ldots, r, \sigma, K_0, K_1, \ldots, K_\nu, \ldots),
\]
les termes $\lambda$, $m$, $\ldots$, $r$, $\sigma$ étant en nombre pair $2g$. Si l'on ramène maintenant, d'après le \S.~I, la fraction continue à la forme normale, alors, puisque $\omega_0$ est positif, le nombre des termes qui précèdent un terme $K_\nu$, à partir duquel la fraction ne subit plus aucun changement, variera d'un nombre pair $2h$, $h$ étant positif ou négatif suivant que le nombre des termes croît ou décroît, et pouvant aussi être nul, comme il arrive, entre autres, si la fraction primitive a déjà la forme normale. Après la transformation, la fraction continue doit être identique avec celle qui représente $\omega_0$. On a donc, pour toute valeur de l'indice $\nu$ \DWPage{II}{175}supérieure à une certaine limite,
\[
  K_\nu = k_{2g+2h+\nu}.
\]
Écrivons $2Ni+\nu$ au lieu de $\nu$, $2Ni$ désignant un multiple suffisamment grand de $2N$. Le nouveau $\nu$ pourra recevoir une valeur positive quelconque, zéro compris, et l'on aura, en négligeant $2Ni$ dans l'indice de $K$, et réduisant, dans l'indice de $k$, $2g+2h+2Ni$ à son résidu \emph{minimum} $2m$ suivant le module $2n$,
\[
  K_\nu = k_{2m+\nu}.
\]
On obtient par conséquent
\[
  \Omega_0 = \omega_{2m},
\]
et partant
\[
  \Phi_0 = \varphi_{2m},
\]
c'est-à-dire que la seconde forme est contenue dans la période appartenant à la première, et répond, dans cette période, à l'indice $2m$. Donc des formes appartenant à des périodes différentes ne peuvent être équivalentes.

\par\Needspace{7\baselineskip}%
\DWSection{\S.~VII.}

Après avoir donné une démonstration simple de la proposition la plus difficile de la théorie des formes du second degré de déterminant positif, il nous reste à indiquer en quelques mots les modifications que doit subir le reste de la théorie, conformément à notre mode de démonstration, dans les points qui s'appuient, soit sur la proposition elle-même, soit sur les principes qui servent à l'établir.

Comme les opérations par lesquelles on reconnaît l'équivalence de deux formes, fournissent toujours une première substitution au moyen de laquelle l'une des formes se change en l'autre, il ne reste plus que ce problème à résoudre pour compléter ce qui concerne l'équivalence et la transformation des formes: Connaissant une transformation d'une forme en une autre, en déduire toutes les autres transformations qui remplissent le même objet. Ce problème se ramène facilement à cet autre plus simple: Trouver l'expression de toutes les transformations d'une forme en elle-même; et l'on peut supposer en outre que les coefficients de la forme n'ont pas de diviseur commun; car toute substitution par laquelle une forme se transforme en elle-même, opère de la même manière sur la forme que l'on obtient par la suppression du diviseur commun, et \emph{vice versâ}. Soit maintenant $(a, b, c)$ une forme dont les coefficients $a$, $b$, $c$ n'ont pas de diviseur commun; le plus grand diviseur commun de $a$, $2b$, $c$ \DWPage{II}{176}aura une valeur numérique égale à $1$ ou à $2$, et que nous désignerons par $\sigma$, le cas de $\sigma = 2$ ne pouvant se présenter que lorsque le déterminant $D = b^2 - ac$ sera de la forme $4h+1$. Cela posé, on démontre\footnote{Disq.\ arith.\ page 181, ou Journal de Crelle, tome XXIV, page 328\textsuperscript{1)}. La seconde de ces deux démonstrations est donnée pour des nombres complexes; mais elle s'applique, sans y changer un mot, à des nombres réels, en supposant que la lettre $\omega$ y représente ce que nous désignons ici par $\sigma$.~--- Voir au surplus \emph{l'Addition}, page 373.\textsuperscript{2)}\par\noindent\hspace*{1.2em}\textsuperscript{1)}\,Bd.~I. S.~573 dieser Ausgabe von G.~Lejeune Dirichlet's Werken.\par\noindent\hspace*{1.2em}\textsuperscript{2)}\,S.~178 dieses Bandes.\Sig{F.}} que toutes les substitutions par lesquelles une forme se transforme en elle-même, s'obtiennent au moyen des équations
\begin{equation}\tag{1}
  \alpha = \frac{t-bu}{\sigma},\qquad \beta = -\frac{cu}{\sigma},\qquad \gamma = \frac{au}{\sigma},\qquad \delta = \frac{t+bu}{\sigma},
\end{equation}
où l'on mettra pour $t$, $u$ tous les nombres entiers qui satisfont simultanément à la relation
\[
  t^2 - Du^2 = \sigma^2;
\]
et l'on fait voir en même temps que la solution complète de cette équation indéterminée peut se déduire facilement de la solution exprimée par les plus petits nombres entiers et positifs.

On peut maintenant profiter de la dépendance mutuelle des deux problèmes pour la résolution de l'équation indéterminée, le problème de la transformation pouvant être résolu directement dans le cas d'une forme réduite. Nous pourrons ici supposer $a$ positif dans la forme réduite, et nous borner à considérer les substitutions dont tous les coefficients $\alpha$, $\beta$, $\gamma$, $\delta$ sont positifs. Soit
\[
  \omega = (k_0, k_1, k_2, \ldots, k_{2n-1};\; k_0, k_1, \ldots)
\]
le développement normal en fraction continue périodique de la première racine appartenant à la forme $(a, b, c)$, et désignons par $\frac{\gamma}{\alpha}$, $\frac{\delta}{\beta}$ deux réduites consécutives, dont la seconde corresponde au dernier terme $k_{2n-1}$ d'une période; on a alors
\[
  \alpha\delta - \beta\gamma = 1,\qquad \omega = \frac{\gamma+\delta\omega}{\alpha+\beta\omega},
\]
et de ces équations il résulte, d'après le \S.~III, 2\textsuperscript{o}, en y supposant que les deux formes considérées soient identiques, que notre forme se transforme en elle-même par la substitution composée des quatre coefficients positifs $\alpha$, $\beta$, $\gamma$, $\delta$. Réciproquement, il est aisé de faire voir que toutes les substitutions de l'espèce dont nous parlons peuvent s'obtenir de cette manière. Soient, en effet, $\alpha$, $\beta$, $\gamma$, $\delta$ \DWPage{II}{177}les coefficients d'une telle substitution; on conclut du \S.~III, 1\textsuperscript{o}, que les deux égalités précédentes ont lieu. Mettant maintenant la seconde de ces équations, qui est satisfaite par les deux racines, sous la forme
\[
  \beta\omega^2 + (\alpha-\delta)\omega - \gamma = 0,
\]
et remarquant que la première de ces racines est comprise entre $1$ et $\infty$, et la seconde entre $-1$ et $0$, il s'ensuit que le premier membre doit être négatif pour $\omega = 1$, et positif pour $\omega = -1$. On obtient ainsi les deux inégalités
\begin{equation}\tag{2}
  \gamma - \alpha > \beta - \delta,\qquad \delta - \gamma > \alpha - \beta,
\end{equation}
et l'on en déduit aisément ces deux autres\footnote{\DWHyph{german}Vgl.\ die Anmerkung auf S.~157 dieses Bandes.\Sig{F.}}
\[
  \delta > \gamma,\qquad \gamma \geqq \alpha,
\]
dont la première se vérifie de la manière suivante: Si l'on partait de la supposition contraire $\delta \leqq \gamma$, puisque $\alpha\delta > \beta\gamma$, il en résulterait $\alpha > \beta$, ou $\alpha - \beta > 0$, et par suite, en vertu de la seconde des inégalités (2), $\delta > \gamma$. Si l'on supposait, en second lieu, $\alpha > \gamma$, on ne pourrait pas avoir en même temps $\delta > \beta$, parce qu'alors $\alpha\delta$ surpasserait $\beta\gamma$ au moins de trois unités. Mais de $\beta - \delta \geqq 0$, il s'ensuivrait, par la première des inégalités (2), $\gamma > \alpha$. Donc, puisque la supposition $\alpha > \gamma$ conduit à une contradiction, on a nécessairement $\gamma \geqq \alpha$.

Toutes les suppositions faites au \S.~II, 2\textsuperscript{o}, se trouvent donc ici réalisées, et l'on a
\[
  \frac{\gamma}{\alpha} = (l, m, \ldots, r),\qquad
  \frac{\delta}{\beta} = (l, m, \ldots, r, s),\qquad
  \omega = (l, m, \ldots, r, s, \omega).
\]

Si l'on substitue à $\omega$ le développement normal supposé ci-dessus, pour la première racine, on obtient deux développements normaux en fraction continue, égaux entre eux et par suite identiques. Donc la suite $l$, $m$, $\ldots$, $r$, $s$ se compose nécessairement d'une ou de plusieurs périodes, telles que $k_0$, $k_1$, $\ldots$, $k_{2n-1}$, et $\frac{\gamma}{\alpha}$, $\frac{\delta}{\beta}$ sont, comme nous l'avons annoncé, deux réduites consécutives correspondantes à la fin d'une période. Or, comme $\alpha$, $\beta$, $\gamma$, $\delta$ croissent évidemment, si l'on passe d'une période à la suivante, il en résulte que les plus petites valeurs positives que l'on puisse donner aux coefficients d'une substitution sont celles qui correspondent à la fin de la première période, et il est facile de s'assurer que ces valeurs s'obtiennent en donnant à $t$ et à $u$, dans les équations (1), les valeurs positives \emph{minima}. En effet, la première et la quatrième \DWPage{II}{178}de ces équations donnent
\[
  \alpha\delta = \frac{t^2 - b^2 u^2}{\sigma^2} = \frac{t^2 - Du^2}{\sigma^2} - \frac{acu^2}{\sigma^2} = 1 - \frac{acu^2}{\sigma^2}.
\]
Or $-ac$ étant positif, $\alpha$ et $\delta$ ont toujours le même signe, lequel, à cause de
\[
  \alpha + \delta = \frac{2t}{\sigma},
\]
est aussi signe\Sic{19} de $t$. On voit de la même manière, d'après les expressions de $\beta$ et de $\gamma$, que ces dernières quantités, lorsqu'elles ne sont pas nulles toutes les deux (ce qui supposerait $u = 0$), sont aussi de même signe que $u$. Les substitutions positives cherchées $\alpha$, $\beta$, $\gamma$, $\delta$ s'obtiennent donc au moyen de valeurs positives de $t$ et de $u$, et puisque $\beta$ et $\gamma$ croissent avec $u$, la substitution exprimée par les moindres nombres possibles correspond aux valeurs positives \emph{minima} de $t$ et de $u$. Celles-ci, par conséquent, une fois que les autres auront été déterminées à l'aide de la fraction continue, seront données par les équations
\[
  t = \frac{\sigma}{2}(\delta+\alpha),\qquad u = \frac{\sigma}{2b}(\delta-\alpha).
\]

\par\Needspace{7\baselineskip}%
\DWSection{Addition à ce mémoire; par l'auteur.}

Pour que le lecteur soit dispensé de recourir aux écrits cités dans la Note relative au \S.~VII, nous allons démontrer en peu de mots les formules rappelées au point auquel se rapporte cette Note.

Les conditions nécessaires et suffisantes pour que la substitution
\[
  \begin{pmatrix}\alpha, & \beta \\ \gamma, & \delta\end{pmatrix}
\]
change la forme $(a, b, c)$ en elle-même, sont évidemment exprimées par ces équations
\begin{gather*}
  \alpha\delta - \beta\gamma = 1,\qquad a(\alpha^2-1) + 2b\alpha\gamma + c\gamma^2 = 0, \\
  a\alpha\beta + 2b\beta\gamma + c\gamma\delta = 0,
\end{gather*}
dont la troisième a été simplifiée en ce qu'on y a remplacé $\alpha\delta$ par $\beta\gamma + 1$. En ajoutant les deux dernières après les avoir multipliées par $\delta$ et $-\gamma$, et ensuite après les avoir multipliées par $-\beta$ et $\alpha$ et ayant égard à la première, on obtient ce nouveau système d'équations
\[
  \alpha\delta - \beta\gamma = 1,\qquad a(\alpha-\delta) + 2b\gamma = 0,\qquad a\beta + c\gamma = 0,
\]
tout à fait équivalent au système primitif qui s'en déduit en faisant la somme \DWPage{II}{179}des deux dernières équations qu'on vient d'écrire après les avoir multipliées d'abord par $\alpha$, $\gamma$, et ensuite par $\beta$, $\delta$. Comme $a$ n'est pas nul, si nous posons $\gamma = a\psi$, la quantité rationnelle $\psi$ sera complètement déterminée par $\gamma$, et nos deux dernières égalités pourront être remplacées pas\Sic{20} celles-ci:
\begin{equation}\tag{1}
  \delta - \alpha = 2b\psi,\qquad \beta = -c\psi,\qquad \gamma = a\psi.
\end{equation}
Or $\delta-\alpha$, $\beta$, $\gamma$ étant des entiers, et le plus grand diviseur commun de $a$, $2b$, $c$ ayant été désigné par $\sigma$, $\psi$ sera nécessairement de la forme $\frac{u}{\sigma}$, où $u$ est un entier, et nous aurons
\[
  \delta - \alpha = \frac{2bu}{\sigma},\qquad \beta = -\frac{cu}{\sigma},\qquad \gamma = \frac{au}{\sigma}.
\]

Si maintenant, dans l'équation
\[
  (\delta+\alpha)^2 = (\delta-\alpha)^2 + 4\alpha\delta = (\delta-\alpha)^2 + 4\beta\gamma + 4,
\]
nous substituons les expressions précédentes et si nous multiplions ensuite par $\sigma^2$, il viendra
\[
  [\sigma(\delta+\alpha)]^2 = 4[(b^2-ac)u^2+\sigma^2] = 4(Du^2+\sigma^2),
\]
d'où nous concluons que $\sigma(\delta+\alpha)$ est pair. En posant donc
\[
  \sigma(\delta+\alpha) = 2t,
\]
$t$ étant un entier, la dernière équation prendra la forme
\begin{equation}\tag{2}
  t^2 - Du^2 = \sigma^2,
\end{equation}
et nos entiers, $\alpha$, $\beta$, $\gamma$, $\delta$ se trouveront exprimés par les formules suivantes:
\[
  \alpha = \frac{t-bu}{\sigma},\qquad \beta = -\frac{cu}{\sigma},\qquad \gamma = \frac{au}{\sigma},\qquad \delta = \frac{t+bu}{\sigma}.
\]

Après avoir prouvé que les coefficients de toute substitution qui change la forme $(a, b, c)$ en elle-même, sont exprimables au moyen des formules précédentes par deux entiers $t$ et $u$ liés entre eux par l'équation (2), il nous reste à faire voir que, réciproquement, toute solution entière $(t, u)$ de cette dernière donne des valeurs entières pour $\alpha$, $\beta$, $\gamma$, $\delta$, et que ces valeurs satisfont aux équations (1) qui expriment les conditions suffisantes pour que la substitution formée au moyen des coefficients $\alpha$, $\beta$, $\gamma$, $\delta$ change la forme $(a, b, c)$ en elle-même. Le premier point, qui est évident, lorsque $\sigma = 1$, se prouve pour $\sigma = 2$ en observant que $D$ et $b$ étant impairs dans ce cas, $t$ et $u$ seront évidemment tous deux pairs ou tous deux impairs, et il n'est pas moins facile de vérifier la seconde assertion: il suffit de faire la substitution de $\alpha$, $\beta$, $\gamma$, $\delta$ dans les équations (1), et d'avoir égard à l'équation (2).

\noindent\hfill (Toul, 14 août 1857).

\par\Needspace{7\baselineskip}%
\DWSection{\textnormal{\DWPage{II}{180}}Extrait d'une Lettre de M.~Dirichlet à M.~Liouville.}

\quotedblbase{}$\ldots$ En jetant les yeux sur le Mémoire que M.~\scn{Hoüel} a traduit récemment (j'ai vu la traduction entre vos mains à Toul), je me suis aperçu qu'on pourrait le rendre plus complet, sans l'allonger, en profitant d'une remarque que j'ai eu occasion de faire dans mon Cours. Si donc ce Mémoire n'est pas encore imprimé, veuillez y faire le changement indiqué ci-après\footnote{Cette Lettre ne m'est parvenue qu'au moment où j'allais donner le bon à tirer. Pour éviter un remaniement difficile, je laisse subsister la rédaction ancienne, qui, d'ailleurs, était déjà très satisfaisante; mais j'ajoute la rédaction nouvelle dont nos lecteurs feront leur profit suivant le voeu de l'illustre auteur.\par\noindent\hfill (\scn{J.~Liouville}).}.

\quotedblbase{}Les deux derniers alinéas du \S.~IV sont à remplacer par ce qui suit:

\quotedblbase{}Pour déterminer le coefficient $b'$, on remarquera que la valeur réciproque de la première des racines appartenant à la forme $(a', b', a'')$ devant être une quantité $\sigma$ numériquement inférieure à l'unité et de même signe que $a'$, on aura
\[
  \sigma = \frac{-b'+\sqrt{D}}{a'},\qquad b' = \sqrt{D} - a'\sigma,
\]
c'est-à-dire que $b'$ se trouve compris entre $\sqrt{D}$ et $\sqrt{D}-(a')$, $(a')$ désignant la valeur absolue de $a'$. Cette condition jointe à la congruence $b' \equiv -b \Dmod{a'}$ sert à déterminer $b'$ sans ambiguïté et d'une manière facile.

\quotedblbase{}On prouve d'une manière toute semblable qu'il existe toujours une réduite unique contiguë à la proposée vers la gauche, et cela résulte aussi du cas précédent au moyen de la remarque faite plus haut.

\quotedblbase{}Nous terminerons ce paragraphe en faisant voir qu'on peut toujours obtenir une forme réduite équivalente à une forme quelconque donnée $(a, b, a')$. Pour cela on formera la suite de formes
\[
  (a, b, a'),\quad (a', b', a''),\quad (a'', b'', a'''),\quad \ldots,
\]
dont chacune se déduit de celle qui la précède par le procédé indiqué ci-dessus, la seconde par exemple de la première, en déterminant $b'$ par la double condition, de satisfaire à la congruence $b' \equiv -b \Dmod{a'}$ et d'être compris entre $\sqrt{D}$ et $\sqrt{D}-(a')$. Il est facile de s'assurer que les formes ainsi obtenues finiront par être toutes des réduites, et que cela aura lieu au plus tard lorsqu'on sera arrivé à une forme dont le premier coefficient ne surpasse pas numériquement le troisième, circonstance qui ne pourra manquer de se présenter, les \DWPage{II}{181}entiers positifs
\[
  (a),\; (a'),\; (a''),\; \ldots
\]
ne pouvant aller indéfiniment en décroissant.

\quotedblbase{}Il s'agit donc de prouver qu'une forme telle que
\[
  (A, B, C),
\]
où $(A) \leqq (C)$ et $(B)$\Sic{21} compris entre $\sqrt{D}$ et $\sqrt{D}-(A)$ est une forme réduite.

\quotedblbase{}En vertu de la dernière condition, on a
\[
  B = \sqrt{D} - A\sigma,\qquad \sigma = \frac{-B+\sqrt{D}}{A},\qquad \frac{1}{\sigma} = \frac{-B-\sqrt{D}}{C},
\]
la quantité $\sigma$ étant numériquement inférieure à l'unité et de même signe que $A$. Il résulte des deux dernières équations et de la condition $(A) \leqq (C)$, que les racines
\[
  \frac{-B-\sqrt{D}}{C},\qquad \frac{-B+\sqrt{D}}{C},
\]
qui appartiennent à notre forme, sont, quant à leurs valeurs absolues, la première supérieure, la seconde inférieure à l'unité. La première racine étant ainsi numériquement supérieure à la seconde, $B$ sera nécessairement positif, et l'on conclura ensuite de l'avant-dernière des équations ci-dessus, dans laquelle $\sigma$ et $A$ ont le même signe, que $B < \sqrt{D}$; d'où il suit enfin, d'après leurs expressions, que ces racines ont des signes opposés. \emph{C.~Q.~F.~D.}\textquotedblleft{}

\DWRule

\DWHyph{german}%
\DWItemTitle{15_pos_det_property_de}{XV}{183}{Über eine Eigenschaft der quadratischen Formen von positiver Determinante.}{Von M.~G.~Lejeune Dirichlet.\\ Bericht über die Verhandlungen der Königl.\ Preuss.\ Akademie der Wissenschaften.\ Jahrg.~1855, S.~493--495.}{Ueber eine Eigenschaft der quadratischen Formen (deutsch)}
\DWCrossNote{Französische Fassung von Dirichlet: \DWHistTo{16_pos_det_property_fr}{XVI, S.~189}.}

\begin{center}
\DWPage{II}{185}{\small [Mitgetheilt in der Sitzung der physikalisch-mathematischen Classe der Akademie der Wissenschaften am 16.~Juli 1855.]\par}
\end{center}
\vspace{0.5em}

Da der neue Satz, welcher den Gegenstand dieser Vorlesung bildet, innig mit der Theorie der Gleichung:
\begin{equation*}\tag{1}
  t^2 - Du^2 = 1
\end{equation*}
zusammenhängt, so sind zunächst einige Bemerkungen über diese Gleichung zu machen, worin die gegebene positive ganze Zahl $D$ keinem Quadrate gleich sein soll, und von welcher hier nur die in positiven ganzen Zahlen $t$, $u$ ausgedrückten Auflösungen zu berücksichtigen sind.

Sind $T$, $U$ die kleinsten der Gleichung (1) genügenden Werthe, so werden bekanntlich sämmtliche Auflösungen von der eben erwähnten Beschaffenheit durch die Formel:
\[
  (T + U\sqrt{D})^n = t_n + u_n\sqrt{D}
\]
erhalten, wenn man der ganzen Zahl $n$ alle positiven Werthe beilegt. Unter diesen Auflösungen giebt es unendlich viele, in denen $u_n$ durch eine beliebige (positive) Zahl $S$ theilbar ist, und die Exponenten $n$, für die dieser Umstand stattfindet, sind die auf einander folgenden Vielfachen des kleinsten $N$ derselben. Setzt man nämlich:
\[
  D' = DS^2,
\]
und bildet die neue Gleichung:
\[
  t'^2 - D'u'^2 = 1,
\]
so erhellt, dass jede Auflösung dieser letzteren, wenn:
\[
  t = t',\qquad u = Su'
\]
\DWPage{II}{186}gesetzt wird, eine Auflösung von (1) ergiebt, in welcher $u$ durch $S$ aufgeht, und umgekehrt, woraus das Behauptete und überdies folgt, daß $N$ durch die Gleichung:
\[
  (T + U\sqrt{D})^N = T' + U'\sqrt{D'}
\]
bestimmt wird, worin $T'$, $U'$ die kleinsten Werthe von $t'$, $u'$ bedeuten.

Man kann, ohne $T'$, $U'$ zu kennen, den Exponenten $N$ angeben, sobald für jeden der verschiedenen in $S$ enthaltenen Primfactoren $p$ der kleinste Werth $\nu$, für den $u_\nu$ durch $p$ aufgeht, und zugleich der Exponent $\delta$ der höchsten Potenz von $p$ bekannt ist, durch welche $u_\nu$ theilbar ist. Man überzeugt sich nämlich ohne Schwierigkeit, dass, wenn $e$ eine beliebige durch $p^\varepsilon$ (wo $\varepsilon$ auch Null sein kann) und keine höhere Potenz von $p$ theilbare Zahl bedeutet, unter der vorhin gemachten Voraussetzung $p^{\delta+\varepsilon}$ die höchste in $u_{\nu e}$ aufgehende Potenz von $p$ sein wird, so dass also die erforderliche und ausreichende Bedingung dafür, dass $u_{\nu e}$ durch $p^\alpha$ aufgehe, darin besteht, dass $e$ durch $p^{\alpha-\delta}$ theilbar sein muss, wo natürlich die Differenz $\alpha - \delta$, wenn sie negativ wird, auf Null zu reduciren ist.

Unterscheidet man nun die verschiedenen in $S$ enthaltenen Primfactoren $p$ so wie die ihnen entsprechenden Werthe $\nu$, $\delta$ durch Indices, und setzt:
\[
  S = p_1^{\alpha_1} p_2^{\alpha_2} \ldots,
\]
so ist nach dem Gesagten $N$ das kleinste gemeinschaftliche Vielfache der Zahlen:
\[
  \nu_1 p_1^{\alpha_1-\delta_1},\qquad \nu_2 p_2^{\alpha_2-\delta_2},\qquad \ldots,
\]
und man sieht sogleich, dass, wenn man ohne neue Primzahlen in $S$ aufzunehmen, sämmtliche Exponenten $\alpha_1$, $\alpha_2$, $\ldots$ über jede Grenze hinaus wachsen lässt, der Quotient $\frac{S}{N}$ bald einen festen von $\alpha_1$, $\alpha_2$, $\ldots$ nicht mehr abhängigen Werth erreichen wird.

Aus der eben bewiesenen Eigenschaft ergiebt sich eine interessante Folgerung für die Theorie der quadratischen Formen von positiver Determinante. Fügt man zu den schon gemachten Voraussetzungen noch die hinzu, dass $D$ keinen quadratischen Factor enthält, bezeichnet mit $h$ die Anzahl der Classen, in welche die zur Determinante $D$ gehörigen Formen zerfallen, und nimmt $h'$ in ähnlicher Bedeutung für die Determinante $D' = DS^2$, so hat man, wie in einer früheren Abhandlung (Recherches sur diverses applications de l'analyse \DWPage{II}{187}infinitésimale à la théorie des nombres) bewiesen worden ist\footnote{Bd.~I, S.~472 dieser Ausgabe von G.~Lejeune Dirichlet's Werken.\Sig{K.}}, die Gleichung:
\[
  h' = h \frac{\log(T + U\sqrt{D})}{\log(T' + U'\sqrt{D}\Sic{22})} SR,
\]
wo hinsichtlich des Factors $R$ zu bemerken ist, dass derselbe von den Primzahlen $p_1$, $p_2$, $\ldots$, nicht aber von den Exponenten $\alpha_1$, $\alpha_2$, $\ldots$, abhängt. Da man dieser Gleichung auch die Form geben kann:
\[
  h' = h \frac{S}{N} R,
\]
so folgt, dass aus jeder Determinante $D$ unendlich viele andere Determinanten $DS^2$ abgeleitet werden können, welchen allen dieselbe Classenanzahl entspricht. Durch schickliche Wahl von $D$ und der Primzahlen $p_1$, $p_2$, $\ldots$ lässt sich bewirken, dass diese unveränderliche Anzahl der Classen mit der der genera übereinstimmt, und so die Richtigkeit der von \scn{Gauss} ausgesprochenen Vermuthung beweisen, dass die Reihe der positiven Determinanten, welche in jedem genus nur eine Classe besitzen, nicht abbricht, während die mit derselben Eigenschaft begabten negativen Determinanten nur in endlicher Anzahl zu sein scheinen [Disquisitiones arithmeticae, art.~304\footnote{Gauss' Werke, Bd.~I, S.~368.\Sig{K.}}].

\DWRule

\DWHyph{french}%
\DWItemTitle{16_pos_det_property_fr}{XVI}{189}{Sur une propriété des formes quadratiques à déterminant positif.}{Par G.~Lejeune Dirichlet.\\ Liouville, Journal de Mathématiques pures et appliquées, Série~II, Tome~I, 1856, p.~76--79.}{Sur une propriété des formes quadratiques (français)}
\DWCrossNote{Deutsches Original: \DWHistTo{15_pos_det_property_de}{XV, S.~183}.}

\begin{center}
\DWPage{II}{191}{\small [Extrait des Comptes rendus de l'Académie de Berlin (juillet 1855), et librement traduit par l'auteur.]\par}
\end{center}
\vspace{0.5em}

Comme la propriété des formes quadratiques que je me propose de faire connaître dans cette Note est liée intimement à la théorie de l'équation:
\begin{equation*}\tag{1}
  t^2 - Du^2 = 1,
\end{equation*}
je commencerai par quelques remarques sur cette équation dans laquelle l'entier positif donné $D$ est supposé non carré, et dont nous n'aurons à considérer que les solutions exprimées en entiers positifs $t$ et $u$.

On sait que si l'on désigne par $T$, $U$ les plus petits entiers positifs, satisfaisant à l'équation proposée, toutes les solutions positives de l'équation seront données par la formule:
\[
  (T + U\sqrt{D})^n = t_n + u_n\sqrt{D},
\]
où il faut attribuer à $n$ successivement les valeurs entières depuis $n = 1$ jusqu'à $n = \infty$. Parmi les valeurs que l'on obtient ainsi pour $u_n$, il y en a une infinité qui sont divisibles par un entier quelconque $S$ (positif), et l'on prouve facilement que si $N$ désigne le plus petit indice $n$, pour lequel cette condition a lieu, les autres valeurs convenables de $n$ forment la suite des multiples successifs de $N$. Pour nous en assurer, soit $D' = DS^2$, et considérons l'équation:
\begin{equation*}\tag{2}
  t'^2 - D'u'^2 = 1,
\end{equation*}
qui a la même forme que l'équation (1). On voit qu'en posant:
\[
  t = t',\qquad u = Su',
\]
toute solution de l'équation (2) donnera une solution de l'équation (1), pour \DWPage{II}{192}laquelle $u$ est divisible par $S$, et \emph{vice versâ}; l'assertion avancée plus haut se trouve donc justifiée, et l'on reconnaît de plus que l'entier $N$ est donné par l'équation:
\[
  (T + U\sqrt{D})^N = T' + U'\sqrt{D'},
\]
$T'$ et $U'$ désignant les plus petites valeurs positives de $t'$ et $u'$.

L'exposant $N$ peut être assigné sans que l'on détermine préalablement $T'$ et $U'$; il suffit de connaître pour chacun des diviseurs premiers $p$ de $S$ le plus petit indice $\nu$ tel que $u_\nu$ soit divisible par $p$, et de savoir en même temps quelle est la puissance la plus élevée $p^\delta$ de $p$ qui divise $u_\nu$. Dans la double supposition qu'on vient de faire, on peut indiquer immédiatement l'exposant de la plus haute puissance de $p$ contenue dans $u_{\nu e}$, $e$ étant un entier arbitrairement choisi. L'exposant dont il s'agit est $\delta + \varepsilon$, $\varepsilon$, qui peut d'ailleurs se réduire à zéro, désignant\Sic{23} la puissance la plus élevée de $p$ qui divise $e$.

Pour reconnaître la vérité de ce qui vient d'être avancé, soient $\theta$ et $\eta$ deux entiers qui satisfassent à l'équation (1), et soit de plus $p^k$ ($k$ différant de zéro) la plus haute puissance de $p$ contenue dans $\eta$. En déduisant de cette solution une solution nouvelle au moyen de la formule:
\[
  (\theta + \eta\sqrt{D})^m = t + u\sqrt{D},
\]
nous aurons:
\[
  u = \eta\left(m\theta^{m-1} + \frac{m(m-1)(m-2)}{1\pdot 2\pdot 3}\theta^{m-3}\eta^2 D + \cdots\right),
\]
et il est manifeste, $\theta$ n'étant pas divisible par $p$, que la puissance la plus élevée de $p$ contenue dans $u$ sera $p^k$, si $m$ n'est pas divisible par $p$, et que cette puissance sera $p^{k+1}$, si l'on suppose $m = p$. Or l'élévation à une puissance quelconque pouvant se réduire à la combinaison des deux cas particuliers précédents, le résultat énoncé plus haut se trouve établi.

D'après la propriété qui vient d'être démontrée, on voit que la condition nécessaire et suffisante pour que $u_{\nu e}$ soit divisible par une puissance quelconque $p^\alpha$, où $\alpha > 0$, consiste en ce que $e$ doit avoir le facteur $p^{\alpha-\delta}$, l'exposant $\alpha - \delta$, s'il devient négatif, devant être remplacé par zéro.

Servons-nous maintenant d'indices pour désigner les nombres premiers inégaux $p$ contenus dans $S$, et les valeurs correspondantes de $\nu$ et $\delta$, et posons:
\[
  S = p_1^{\alpha_1} p_2^{\alpha_2} \ldots;
\]
\DWPage{II}{193}l'exposant cherché $N$ sera, d'après ce qui précède, le plus petit multiple commun des nombres:
\[
  \nu_1 p_1^{\alpha_1-\delta_1},\qquad \nu_2 p_2^{\alpha_2-\delta_2},\qquad \ldots,
\]
et l'on voit sans peine que si, sans introduire de nouveaux facteurs premiers dans $S$, on fait croître indéfiniment tous les exposants $\alpha_1$, $\alpha_2$, $\ldots$, le quotient $\frac{S}{N}$ finira bientôt par ne plus varier, en conservant une valeur indépendante de $\alpha_1$, $\alpha_2$, $\ldots$.

Le théorème que nous venons d'établir sur l'équation (1) donne lieu à une conséquence remarquable qui se rapporte à la théorie des formes quadratique\Sic{24} à déterminant positif. Aux suppositions précédemment énoncées, ajoutons celle que $D$ n'ait pas de diviseur carré, désignons alors par $h$ le nombre des classes dans lesquelles se distribuent les formes quadratiques ayant $D$ pour déterminant commun, et donnons à la lettre $h'$ une signification analogue relativement au déterminant $D' = DS^2$, nous aurons l'équation suivante:
\[
  h' = h \frac{\log(T + U\sqrt{D})}{\log(T' + U'\sqrt{D'})} SR,
\]
établie dans mon Mémoire: \emph{Recherches sur diverses applications de l'Analyse infinitésimale à la Théorie des Nombres}, 2\textsuperscript{e}~partie\footnote{\DWHyph{german}Bd.~I, S.~472 dieser Ausgabe von G.~Lejeune Dirichlet's Werken.\Sig{K.}}. Quant à la quantité $R$ qui y entre et dont nous n'avons pas eu à parler plus haut, il suffira pour notre objet de rappeler que cette quantité dépend à la vérité des nombres premiers $p_1$, $p_2$, $\ldots$, mais nullement des exposants $\alpha_1$, $\alpha_2$, $\ldots$. Notre équation pouvant se mettre sous la forme:
\[
  h' = h \frac{S}{N} R,
\]
nous concluons du résultat précédemment obtenu que de tout déterminant positif $D$, on peut déduire une infinité d'autres déterminants de la forme $DS^2$, ayant tous le même nombre de classes. En choisissant convenablement l'entier $D$ et les nombres premiers $p_1$, $p_2$, $\ldots$, on peut faire en sorte, et cela d'une infinité de manières, que le nombre invariable des classes coïncide pour toute cette série infinie de déterminants avec celui des genres, ce qui confirme la conjecture énoncée par l'illustre auteur des \emph{Disquisitiones arithmeticae} \DWPage{II}{194}(\emph{voir} art.~304)\footnote{\DWHyph{german}Gauss' Werke, Bd.~I, S.~368.\Sig{K.}}, d'après laquelle les déterminants positifs possédant une seule classe dans chacun des genres qui leur correspondent forment une suite infinie. C'est là un phénomène analytique d'autant plus remarquable, que les déterminants négatifs jouissant de la même propriété ne paraissent être qu'en nombre fini et même très restreint. Si l'on peut s'en rapporter à une induction portée très loin (jusqu'à 10\,000 si je ne me trompe) d'abord par \scn{Euler} qui s'est occupé de ces mêmes nombres sous le nom de \emph{numeri idonei}, c'est-à-dire de nombres propres à faire trouver des nombres premiers très grands, à une époque où la théorie des formes quadratiques, fondée par \scn{Lagrange}, n'existait pas encore, et plus tard par \scn{Gauss}, les déterminants négatifs dont il s'agit ne seraient qu'au nombre de 65, et le plus grand de ces déterminants, abstraction fait\Sic{25} du signe, aurait pour valeur 1848.

\DWRule

\DWHyph{french}%
\DWItemTitle{17_series}{XVII}{195}{Sur un théorème relatif aux séries.}{Par M.~G.~Lejeune Dirichlet.\\ Liouville, Journal de Mathématiques pures et appliquées, Série~II, Tome~I, 1856, p.~80--81.}{Sur un theoreme relatif aux series}

\DWRule[0.18\linewidth]

\DWPage{II}{197}Le théorème que je vais établir d'une manière nouvelle est le même qui m'a servi comme lemme dans plusieurs Mémoires précédents. La démonstration que j'en ai donnée dans le premier de ces Mémoires\footnote{\DWHyph{german}Journal de Crelle, tome~XIX.\textsuperscript{1)}\par\noindent\hspace*{1.2em}\textsuperscript{1)}\,Bd.~I., S.~414--417 dieser Ausgabe von G.~Lejeune Dirichlet's Werken.\Sig{K.}} suppose une certaine condition qui, bien qu'elle se trouve remplie dans la plupart des applications qu'on peut faire du lemme, n'est pas indispensable, comme j'en ai déjà fait la remarque ailleurs, et comme on pourra au reste le voir dans ce qui va suivre.

Je commence par un cas particulier très simple et qui consiste en ce que, $a$ et $b$ désignant des constantes positives et $\varrho$ une variable également positive, on a:
\[
  \lim \varrho \sum_{n=0}^{n=\infty} \frac{1}{(b+na)^{1+\varrho}} = \frac{1}{a},
\]
la limite se rapportant au décroissement indéfini de $\varrho$. Pour démontrer ce cas particulier, considérons l'intégrale:
\[
  \int_b^\infty \frac{dx}{x^{1+\varrho}} = \frac{1}{\varrho b^\varrho}
\]
comme l'aire d'une courbe ayant $x$ pour abscisse; cette courbe se rapprochant \DWPage{II}{198}de plus en plus de l'axe des $x$, si l'on mène des parallèles à cet axe par les extrémités des ordonnées qui répondent à $x = b$, $b+a$, etc., on aura des rectangles extérieurs et intérieurs à notre aire, et l'on conclura sur-le-champ que la somme dont il s'agit d'avoir la limite, se trouve comprise entre les deux quantités:
\[
  \frac{1}{ab^\varrho} \quad\text{et}\quad \frac{1}{ab^\varrho} + \frac{\varrho}{b^{1+\varrho}},
\]
dont la limite commune est $\frac{1}{a}$.

Pour passer maintenant au théorème général, soient:
\[
  k_1,\quad k_2,\quad k_3,\quad \ldots,\quad k_n,\quad \ldots,
\]
des constantes positives rangées par ordre de grandeur croissante, de sorte que $k_n \leqq k_{n+1}$, et supposons que ces constantes soient telles, qu'en désignant par $t$ une variable continue et positive, et par $T$ le nombre des termes de notre suite qui ne surpassent pas $t$, le rapport:
\[
  \frac{T}{t}
\]
converge vers la limite finie $\alpha$ lorsque $t$ croît indéfiniment. Cela supposé, je dis que cette même quantité $\alpha$ sera aussi la limite de la somme:
\begin{equation*}\tag{1}
  \varrho \sum_{n=1}^{n=\infty} \frac{1}{k_n^{1+\varrho}}
\end{equation*}
pour une valeur infiniment petite de $\varrho$.

D'après la condition supposée, on peut, $\delta$ désignant un nombre aussi petit que l'on voudra, en choisir un autre $\tau$ assez grand pour que, $t$ surpassant $\tau$, on ait constamment:
\[
  \alpha - \delta < \frac{T}{t} < \alpha + \delta.
\]
Cela fait, soit $N$ la valeur de $T$ qui répond à $t = \tau$, et ne considérons d'abord que les termes de notre série ayant un indice $n > N$. Un pareil terme $k_n$ peut présenter deux cas, selon que l'on aura:
\[
  k_n < k_{n+1} \quad\text{ou}\quad k_n = k_{n+1}.
\]
\DWPage{II}{199}Dans le premier cas, la valeur de $T$ qui répond à $t = k_n$ sera $n$, et l'on aura:
\[
  \alpha - \delta < \frac{n}{k_n} < \alpha + \delta.
\]
Dans le second cas, soit, parmi les termes qui suivent $k_n$, $k_{m'}$ le dernier qui soit encore égal à $k_n$; soit de plus, parmi les termes précédents, $k_m$ le premier dont la valeur soit inférieure à celle de $k_n$. Si maintenant nous faisons croître $t$ à partir de $t = k_m$, $T$ restera invariablement égal à $m$, tant que $t$ n'atteindra pas la valeur $k_{m'}$, et notre rapport $\frac{T}{t}$ approchant ainsi indéfiniment de $\frac{m}{k_{m'}}$, en même temps qu'il reste toujours supérieur à $\alpha - \delta$, nous aurons:
\[
  \frac{m}{k_{m'}} > \alpha - \delta.
\]
Mais comme par le premier cas nous avons aussi:
\[
  \frac{m'}{k_{m'}} < \alpha + \delta,
\]
et en outre:
\[
  m < n < m',\qquad k_n = k_{m'},
\]
nous concluons, comme précédemment:
\[
  \alpha - \delta < \frac{n}{k_n} < \alpha + \delta.
\]
Cette double inégalité étant mise sous la forme:
\[
  (\alpha - \delta)^{1+\varrho} \frac{\varrho}{n^{1+\varrho}} < \frac{\varrho}{k_n^{1+\varrho}} < (\alpha + \delta)^{1+\varrho} \frac{\varrho}{n^{1+\varrho}},
\]
si nous sommons depuis $n = N+1$ jusqu'à $n = \infty$, il viendra:
\[
  (\alpha - \delta)^{1+\varrho}\pdot \varrho \Dsum \frac{1}{n^{1+\varrho}} < \varrho \Dsum \frac{1}{k_n^{1+\varrho}} < (\alpha + \delta)^{1+\varrho}\pdot \varrho \Dsum \frac{1}{n^{1+\varrho}}.
\]
Or l'expression $\varrho \Dsum \frac{1}{n^{1+\varrho}}$ rentrant dans le cas particulier examiné plus haut, en \DWPage{II}{200}supposant:
\[
  b = N+1,\qquad a = 1,
\]
et ayant par suite l'unité pour limite, on voit que la partie de notre somme (1), qui s'étend depuis $n = N+1$ jusqu'à $n = \infty$, finira par rester comprise entre $\alpha - \varepsilon$ et $\alpha + \varepsilon$, le nombre $\varepsilon$ étant tant soit peu supérieur à $\delta$ et par conséquent, comme ce dernier, d'une petitesse arbitraire, et comme en même temps la première partie qui n'a qu'un nombre fini $N$ de termes, converge évidemment vers zéro, il s'ensuit que la limite de l'expression (1) est en effet $\alpha$; C.~Q.~F.~D.

\DWRule

\DWHyph{french}%
\DWItemTitle{18_four_squares}{XVIII}{201}{Sur l'équation $t^2 + u^2 + v^2 + w^2 = 4m$.}{Par M.~G.~Lejeune Dirichlet.\\ Liouville, Journal de Mathématiques pures et appliquées, Série~II, Tome~I, 1856, p.~210--214.}{Sur l'equation en quatre carres}

\begin{center}
\DWPage{II}{203}{\small [Extrait d'une Lettre de M.~\scn{Lejeune Dirichlet} à M.~\scn{Liouville}.]\par}
\end{center}
\DWRule[0.18\linewidth]

Permettez-moi, cher ami, de revenir un instant sur la conversation que nous avons eue dernièrement sur le beau théorème de \scn{Jacobi} relatif au nombre des décompositions d'un entier en quatre carrés, théorème que l'illustre géomètre a tiré d'abord de ses séries elliptiques et dont il a donné depuis une démonstration arithmétique\footnote{\DWHyph{german}Journal de Crelle, tome~XII, page~167.\textsuperscript{1)}\par\noindent\hspace*{1.2em}\textsuperscript{1)}\,Jacobi's gesammelte Werke, Bd.~VI, S.~245.\Sig{F.}}. Ayant mieux rappelé mes souvenirs, je vais vous présenter avec plus de développement, et surtout avec un peu plus d'ordre, ce que l'autre jour je n'ai pu que vous indiquer. Comme je vous le disais, j'ai toujours éprouvé quelque difficulté, ce qui, je crois, est arrivé aussi à d'autres personnes, lorsque j'ai voulu reproduire cette belle démonstration sans avoir le texte de l'auteur sous les yeux et sans recourir aux opérations sur les séries, dont la démonstration de \scn{Jacobi}, ainsi qu'il en avertit lui-même, n'est que la traduction. Cette circonstance m'a fait chercher il y a déjà longtemps à fonder sur d'autres principes une nouvelle démonstration du théorème dont il s'agit, mais je n'en parlerai pas ici, cette démonstration devant trouver naturellement sa \DWPage{II}{204}place dans un travail dont la rédaction m'occupe depuis quelque temps. Pour le moment, je n'ai d'autre objet que de simplifier celle de \scn{Jacobi}, et de la rendre surtout plus facile à retenir, en mettant dans tout son jour le fait arithmétique ou plutôt algébrique qui en forme le principal fondement.

Pour éviter des répétitions inutiles, je remarquerai que tous les entiers que nous désignerons par des lettres latines sont positifs et impairs, à l'exception de ceux désignés par $x$ et $x'$, qui ne sont pas assujettis à cette limitation.

Quant au lemme qui sert de point de départ à \scn{Jacobi} et qui définit le nombre des solutions de l'équation:
\[
  t^2 + u^2 = 2p,
\]
$p$ étant supposé donné, je ne reproduirai pas ici la démonstration très simple que \scn{Jacobi} en a donnée, d'autant plus que ce lemme rentre dans une proposition générale dont j'ai eu à parler ailleurs\footnote{\DWHyph{german}Journal de Crelle, tome~XXI, page~3.\textsuperscript{1)}\par\noindent\hspace*{1.2em}\textsuperscript{1)}\,Bd.~I, S.~463 dieser Ausgabe von G.~Lejeune Dirichlet's Werken.\Sig{K.}}. On sait qu'il faut opérer toutes les décompositions:
\[
  p = ad
\]
de $p$ en deux facteurs, et que le nombre en question est égal à l'excès du nombre des cas où le premier facteur $a$ est de la forme $4\nu + 1$, sur celui des cas où $a$ est de la forme $4\nu + 3$; en convenant donc de faire correspondre à chaque décomposition une unité $\delta$, positive ou négative selon ces deux cas, le nombre dont il s'agit sera exprimé par la somme:
\[
  \Dsum \delta.
\]
Cela posé, cherchons à déterminer le nombre des solutions de l'équation:
\begin{equation*}\tag{1}
  t^2 + u^2 + v^2 + w^2 = 4m,
\end{equation*}
dans laquelle $m$ indique un entier impair donné. Pour obtenir toutes ces solutions, il faudra poser de toutes les manières possibles:
\[
  4m = 2p + 2q \quad\text{ou}\quad 2m = p + q,
\]
\DWPage{II}{205}et résoudre ensuite pour chaque couple $p$, $q$, de la manière la plus générale, les deux équations:
\[
  t^2 + u^2 = 2p,\qquad v^2 + w^2 = 2q.
\]
Si, considérant d'abord un couple déterminé $p$, $q$, nous faisons correspondre à chaque décomposition:
\[
  q = bc,
\]
une unité $\varepsilon = \pm 1$, qui dépende de $b$ de la même manière que $\delta$ de $a$, le nombre des solutions de l'équation (1) qui répondent à ce couple $p$, $q$, sera:
\[
  \Dsum \delta \pdot \Dsum \varepsilon,
\]
ou encore:
\[
  \Dsum \eta,
\]
les termes de cette somme répondant aux combinaisons différentes que l'on peut former avec les décompositions:
\[
  p = ad,\qquad q = bc,
\]
et $\eta$ étant égal à l'unité positive ou négative, selon que les restes de $a$ et $b$, lorsqu'on les divise par $4$, sont ou ne sont pas égaux, ou, ce qui revient au même, selon que $a - b$ est ou n'est pas divisible par $4$. Ceci bien entendu, il est manifeste que le nombre de toutes les solutions de notre équation (1) sera encore exprimé par la somme:
\[
  \Dsum \eta,
\]
dont les termes dépendront toujours de la même manière de $a$ et $b$, mais répondront maintenant à toutes les combinaisons que $a$ et $b$ présentent dans la solution complète de l'équation:
\begin{equation*}\tag{2}
  2m = ad + bc.
\end{equation*}
Avant d'aller plus loin, il est bon de faire une remarque très simple et qui nous sera utile plus tard: c'est que, parmi les deux entiers pairs:
\[
  a - b \quad\text{et}\quad c + d,
\]
\DWPage{II}{206}il y en a toujours un, et qu'il n'y en a qu'un qui soit divisible par $4$. En effet, s'il en était autrement, on aurait
\[
  \text{ou}\quad a \equiv b,\;\; c \equiv -d,\qquad
  \text{ou}\quad a \equiv -b,\;\; c \equiv d \Dmod{4},
\]
et il en résulterait $ad + bc \equiv 0 \Dmod{4}$. On peut donc définir $\eta$ autrement en disant que $\eta$ est égal à $-1$ ou à $+1$, selon que $c + d$ est ou n'est pas divisible par $4$.

Distribuons maintenant les solutions de l'équation (2) en deux classes, en comprenant dans la première celles qui sont telles que $a = b$, et dans la seconde toutes les autres. Comme ces dernières sont associées deux à deux et résultent l'une de l'autre, en échangeant à la fois $a$ avec $b$, et $d$ avec $c$, ce qui ne changera pas la valeur de $\eta$, on voit que le nombre $H$ des solutions de l'équation (1) peut être mis sous la forme:
\[
  H = \Dsum \eta' + 2\Dsum \eta'',
\]
les termes $\eta'$ de la première somme, qui sont d'ailleurs tous égaux à l'unité positive, répondant aux solutions de l'équation (2) pour lesquelles on a $a = b$, et ceux $\eta''$ de la seconde aux solutions de la même équation qui satisfont à la condition $a > b$.

Cela posé, nous allons considérer d'abord les solutions (2) pour lesquelles on a $a > b$. Posant pour cela:
\begin{align*}
  a' &= c(x+1) + d(x+2), & c' &= a(x+1) - b(x+2), \\
  b' &= cx + d(x+1),     & d' &= -ax + b(x+1),
\end{align*}
nous aurons identiquement:
\[
  a'd' + b'c' = ad + bc.
\]
Il résulte de là que toute solution de l'équation (2) en fournit une infinité d'autres au moyen de l'entier indéterminé $x$, mais il reste à voir à quelle limitation cet entier doit être assujetti pour que $a'$, $b'$, $c'$, $d'$ soient impairs et positifs, et qu'on ait de plus $a' > b'$ comme dans la solution primitive. Or chacun des couples:
\[
  x,\; x+1 \quad\text{et}\quad x+1,\; x+2,
\]
étant composé de deux entiers, l'un pair, l'autre impair, la première condition \DWPage{II}{207}se trouve toujours remplie. Quant à la seconde, comme on a:
\[
  c' = (a-b)(x+1) - b,\qquad d' = b - (a-b)x,
\]
on voit qu'elle détermine complètement l'entier $x$, $(a-b)x$ devant être le multiple du nombre pair et positif $a - b$, immédiatement inférieur à l'impair $b$, et l'on voit encore, $x$ n'étant pas négatif, que $a'$ et $b'$ seront positifs, et qu'on a de plus $a' > b'$. Après nous être assurés que les expressions données plus haut fournissent toujours une solution unique assujettie aux mêmes conditions que la solution primitive, voyons à quelle solution nous serons conduits, si nous prenons la solution $a'$, $b'$, $c'$, $d'$ à son tour pour point de départ. Comme pour cela il faut dans les expressions:
\begin{align*}
  &c'(x'+1) + d'(x'+2), & &\phantom{-}a'(x'+1) - b'(x'+2), \\
  &c'x' + d'(x'+1),     & &-a'x' + b'(x'+1),
\end{align*}
donner à l'indéterminée $x'$ la valeur entièrement déterminée en vertu de ce qui précède, qui rend ces expressions positives et que, d'un autre côté, les équations posées plus haut donnent par leur résolution celles-ci:
\begin{align*}
  a &= c'(x+1) + d'(x+2), & c &= a'(x+1) - b'(x+2), \\
  b &= c'x + d'(x+1),     & d &= -a'x + b'(x+1),
\end{align*}
\emph{dont les premiers membres sont positifs}, on voit que $x'$ coïncide avec $x$, et que nous nous trouvons ramenés à la solution primitive $a$, $b$, $c$, $d$.

Si maintenant nous observons qu'à nos deux solutions ainsi liées entre elles, et qui se déduisent mutuellement l'une de l'autre par un procédé uniforme, correspondent toujours des valeurs opposées de $\eta''$, comme cela résulte de l'équation:
\[
  a - b = c' + d'
\]
et de la remarque faite plus haut, nous concluons que $\Dsum \eta''$ se réduit à zéro, et nous aurons simplement:
\[
  H = \Dsum \eta'.
\]
Pour évaluer cette somme dont tous les termes $\eta'$ sont égaux à l'unité positive, \DWPage{II}{208}tout se réduit à trouver le nombre des solutions de l'équation:
\[
  a(d + c) = 2m.
\]
Or $a$ étant un diviseur déterminé de $m$, $\frac{m}{a} = e$ sera aussi un tel diviseur, et l'on aura à résoudre l'équation:
\[
  d + c = 2e,
\]
dont le nombre des solutions est $e$; d'où il suit, $a$ et par conséquent aussi $e$ devant être successivement égalés à tous les diviseurs de $m$, que le nombre $H$ qu'il s'agissait de déterminer coïncide avec la somme des diviseurs de $m$.

\DWRule

\DWHyph{french}%
\DWItemTitle{19_quad_forms_proof}{XIX}{209}{Démonstration nouvelle d'une proposition relative à la théorie des formes quadratiques.}{Par M.~G.~Lejeune Dirichlet.\\ Liouville, Journal de Mathématiques pures et appliquées, Série~II, Tome~I\Sic{26}, 1857, p.~273--276.}{Démonstration nouvelle d'une proposition sur les formes quadratiques}

\DWRule[0.18\linewidth]

\DWPage{II}{211}La proposition dont je veux donner une démonstration nouvelle et très simple appartenant à une théorie exposée avec détail dans les \emph{Disquisitiones arithmeticae} de \scn{Gauss}, je puis m'en référer à cet ouvrage quant à la terminologie dont j'aurai à faire usage, et passer immédiatement à l'objet qu'il s'agit de remplir.

\begin{quote}
\quotedblbase{}Étant donnée une substitution impropre $\begin{pmatrix}\alpha, & \beta \\ \gamma, & \delta\end{pmatrix}$ par laquelle la forme quadratique $(a, b, c) = f$ (dont le déterminant est supposé différent de zéro) se change en elle-même, on peut toujours obtenir une nouvelle forme appartenant à la même classe, et pour laquelle le double du coefficient moyen soit un multiple du premier coefficient.\textquotedblleft{}
\end{quote}

La supposition de l'énoncé fournit sur-le-champ, outre l'équation:
\[
  \alpha\delta - \beta\gamma = -1
\]
les trois que voici:
\begin{align*}
  a(\alpha^2 - 1) + 2b\alpha\gamma + c\gamma^2 &= 0, \\
  a\alpha\beta + 2b\alpha\delta + c\gamma\delta &= 0, \\
  a\beta^2 + 2b\beta\delta + c(\delta^2 - 1) &= 0,
\end{align*}
dont la seconde a été simplifiée par la substitution de $\alpha\delta + 1$ à la place de $\beta\gamma$. En faisant la somme des deux premières après les avoir multipliées respectivement par $-\delta$ et $\gamma$, et ensuite la somme des deux dernières multipliées par $\beta$ \DWPage{II}{212}et $-\alpha$, on obtient ces nouvelles équations:
\begin{align*}
  a[\alpha(\beta\gamma - \alpha\delta) + \delta] &= a(\alpha + \delta) = 0, \\
  c[\delta(\beta\gamma - \alpha\delta) + \alpha] &= c(\alpha + \delta) = 0.
\end{align*}
Il résulte de là que si $a$ et $c$ ne s'évanouissent pas à la fois, on a:
\[
  \alpha + \delta = 0.
\]
Mais cette dernière équation a également lieu dans le cas excepté; en effet, comme dans ce cas $b$ est différent de zéro, on a en même temps
\[
  \alpha\gamma = 0,\qquad \alpha\delta = 0,\qquad \beta\delta = 0,
\]
équations qui ne sont compatibles avec l'équation:
\[
  \alpha\delta - \beta\gamma = -1,
\]
qu'autant qu'on suppose simultanément:
\[
  \alpha = 0,\qquad \delta = 0.
\]
Il est donc prouvé que notre substitution impropre est toujours de la forme:
\[
  \begin{pmatrix}\alpha, & \beta \\ \gamma, & -\alpha\end{pmatrix}
\]
où:
\[
  \alpha^2 + \beta\gamma = 1.
\]

Arrêtons-nous un instant au cas particulier où le troisième coefficient $\gamma$ de cette substitution s'évanouit. Nos équations donnent alors
\[
  \alpha = -\delta = \pm 1,\qquad 2b = \pm a\beta.
\]
On voit que, dans ce cas, la forme donnée $f$ jouit déjà de la propriété exigée. On conclut de là que si $\gamma$ n'est pas zéro, tout se réduit à obtenir une forme équivalente à la forme $f$, et qui soit transformable en elle-même par une substitution impropre dont le troisième coefficient s'évanouisse.

Soit, à cet effet:
\[
  \begin{pmatrix}\lambda, & \mu \\ \nu, & \varrho\end{pmatrix}
\]
\DWPage{II}{213}la substitution propre la plus générale, ou, autrement dit, soient $\lambda$, $\mu$, $\nu$, $\varrho$ quatre entiers assujettis à la seule condition:
\[
  \lambda\varrho - \mu\nu = 1.
\]
Appelons $\varphi$ la forme en laquelle se change $f$ lorsqu'on lui applique cette substitution. La substitution inverse:
\[
  \begin{pmatrix}\varrho, & -\mu \\ -\nu, & \lambda\end{pmatrix}
\]
qui est également propre, changera $\varphi$ en $f$.

Cela posé, composons les trois substitutions:
\[
  \begin{pmatrix}\varrho, & -\mu \\ -\nu, & \lambda\end{pmatrix}
  \begin{pmatrix}\alpha, & \beta \\ \gamma, & -\alpha\end{pmatrix}
  \begin{pmatrix}\lambda, & \mu \\ \nu, & \varrho\end{pmatrix}
\]
dans l'ordre où nous venons de les écrire; ces substitutions changeant, la première $\varphi$ en $f$, la seconde $f$ en $f$, la troisième $f$ en $\varphi$, la substitution composée, qui est d'ailleurs évidemment impropre, changera la forme $\varphi$ en elle-même. La question est donc réduite à rendre égal à zéro le troisième coefficient de notre substitution composée.

Pour obtenir ce coefficient, commençons par composer les deux premières substitutions, et bornons-nous à écrire le troisième et le quatrième coefficient de la substitution qui résulte de cette première composition. Ces coefficients étant:
\[
  \gamma\lambda - \alpha\nu,\qquad -\alpha\lambda - \beta\nu,
\]
il en résulte, pour le coefficient qu'il s'agit d'obtenir, l'expression:
\[
  (\gamma\lambda - \alpha\nu)\lambda - (\alpha\lambda + \beta\nu)\nu = \gamma\lambda^2 - 2\alpha\lambda\nu - \beta\nu^2.
\]
Comme $\gamma$ par hypothèse n'est pas zéro, nous pouvons, avant d'égaler notre expression à zéro, la multiplier par $\gamma$; nous aurons ainsi:
\[
  \gamma(\gamma\lambda^2 - 2\alpha\lambda\nu - \beta\nu^2) = (\gamma\lambda - \alpha\nu)^2 - (\alpha^2 + \beta\gamma)\nu^2 = (\gamma\lambda - \alpha\nu)^2 - \nu^2 = 0,
\]
par conséquent:
\[
  [\gamma\lambda - (\alpha + 1)\nu][\gamma\lambda - (\alpha - 1)\nu] = 0,
\]
\DWPage{II}{214}et l'on voit que si, après avoir réduit le rapport $\frac{\alpha \pm 1}{\gamma}$ (où le signe ambigu est à volonté) à sa plus simple expression $\frac{\lambda}{\nu}$, on déduit des entiers $\lambda$, $\nu$ deux entiers $\mu$, $\varrho$ qui satisfassent à l'équation:
\[
  \lambda\varrho - \mu\nu = 1,
\]
la substitution $\begin{pmatrix}\lambda, & \mu \\ \nu, & \varrho\end{pmatrix}$ appliquée à la forme $f$ changera cette forme en une autre équivalente $\varphi$ jouissant de la propriété exigée.

\begin{flushright}
Toul, le 15~août 1857.
\end{flushright}

\DWRule

\DWHyph{german}%
\DWItemTitle{20_hydrodyn_1857}{XX}{215}{Untersuchungen über ein Problem der Hydrodynamik.}{Von G.~Lejeune Dirichlet.\\ Nachrichten von der G.~A.\ Universität und der Königl.\ Gesellschaft der Wissenschaften zu Göttingen, Jahrg.~1857, No.~14, August~10, S.~205--207.}{Untersuchungen über ein Problem der Hydrodynamik (1857)}

\begin{center}
\DWPage{II}{217}{\small [Auszug aus einer der Königlichen Societät am 31.~Juli 1857 überreichten Abhandlung.\footnotemark]\par}
\end{center}
\footnotetext{Der Auszug wird in No.~14 der Nachrichten der Göttinger Königlichen Gesellschaft der Wissenschaften auf Seite~105\Sic{27} mit den Worten eingeleitet: Am 31.~Juli 1857 überreichte Hr.~Prof.\ G.~Lejeune Dirichlet der Kön.\ Societät eine Abhandlung, die den Titel führt: \quotedblbase{}\emph{Untersuchungen über ein Problem der Hydrodynamik}\textquotedblleft{} von welcher das Nachfolgende ein Auszug ist.\Sig{K.}}
\DWRule[0.18\linewidth]

Obgleich die Grundgleichungen der Hydrodynamik in der Form, in welcher man sie in den Lehrbüchern findet, seit \scn{Euler} und in einer andern Form, welche man \scn{Lagrange} verdankt, seit dem Erscheinen der ersten Ausgabe der \emph{Mécanique analytique} bekannt sind, so hat man doch in allen bis jetzt untersuchten Fällen, in welchen die Flüssigkeit im Laufe der Bewegung ihre Gestalt ändert, aus den Grundgleichungen nicht die vollständige Lösung des Problems abgeleitet, sondern sich auf eine genäherte Bestimmung der Bewegung beschränkt. Durch den eben erwähnten Umstand zu dem Versuche angeregt, ein Problem der bezeichneten Art in aller Strenge zu behandeln, war der Verfasser der Abhandlung bei der Schwierigkeit des Gegenstandes, dessen Erledigung die Integration eines Systems von nicht linearen partiellen Differentialgleichungen erfordert, darauf gefasst, dass ein solcher Versuch nur unter den einfachsten Voraussetzungen über die Bedingungen, welche die Bewegung der Flüssigkeit bestimmen, Erfolg haben würde, und deshalb nicht wenig überrascht, als sich nach einigen vergeblichen Bemühungen ein Fall darbot, der in so fern nicht zu den einfacheren zu zählen ist, als darin die gegenseitige Anziehung der Elemente der Flüssigkeit berücksichtigt wird, und in welchem ungeachtet dieses Umstandes die Bewegung nicht nur ihrem allgemeinen Charakter nach erkannt, sondern auch unter gewissen Beschränkungen in ihren Einzelheiten bestimmt werden kann.

Die Bedingungen dieses Falles der Bewegung, welcher in der Abhandlung behandelt wird, und das darauf bezügliche allgemeine Resultat sind in folgendem Satze ausgesprochen:

\DWPage{II}{218}\quotedblbase{}Hat eine homogene incompressible Flüssigkeit, die an ihrer Oberfläche einen constanten oder nur mit der Zeit veränderlichen Druck erleidet, anfänglich die Gestalt eines Ellipsoides; ist ferner die anfängliche Bewegung in zwei einfachere zerlegbar, eine Drehung der Flüssigkeit wie eines festen Körpers um eine durch den Schwerpunkt gehende Axe und eine zweite die relative Lage der Elemente ändernde Bewegung, bei welcher die Geschwindigkeiten derselben, senkrecht gegen drei bestimmte sich im Mittelpunkt rechtwinklig schneidende Ebenen zerlegt, den Abständen von den Ebenen proportional sind, so wird die Flüssigkeit in der in Folge eines solchen Anfangszustandes entstehenden Bewegung auch zu jeder späteren Zeit die Gestalt eines Ellipsoides haben, welches mit dem ursprünglichen concentrisch ist, dessen Axen sich aber im Allgemeinen mit der Zeit an Richtung und Grösse ändern. Von der augenblicklichen zu einer beliebigen Zeit stattfindenden Bewegung gilt dasselbe, was hinsichtlich der ursprünglichen vorausgesetzt worden ist, d.~h.\ sie ist in zwei einfachere zerlegbar, wie sie vorhin definirt worden sind, so jedoch, dass sowohl die Drehungsaxe als die drei auf einander senkrechten Ebenen, auf welche sich diese Theilbewegungen beziehen, ebenfalls im Allgemeinen jeden Augenblick eine andere Lage annehmen.\textquotedblleft{}

Zur vollständigen Kenntniss der Bewegung, deren allgemeine Beschaffenheit soeben angegeben worden ist, wird die Bestimmung von 9~Functionen der Zeit erfordert, welche durch eben so viel Gleichungen, eine endliche und 8~Differentialgleichungen zweiter Ordnung definirt werden. Von diesen letzteren lassen sich allgemein 7~Integrale erster Ordnung aufstellen, die jedoch zur vollständigen Lösung des Problems d.~h.\ zur Zurückführung desselben auf Quadraturen nicht ausreichen, wenn nicht die anfängliche Gestalt und der im ersten Augenblick stattfindende Bewegungszustand, welcher 8~willkürliche Elemente einschliesst, weiteren Beschränkungen unterworfen werden.

Unter den auf Quadraturen zurückführbaren Fällen ist der einfachste, welcher allein hier erwähnt werden kann, der, wo die Masse ursprünglich die Form eines Umdrehungsellipsoides hat und keine anfänglichen Geschwindigkeiten vorhanden sind. Die Bewegung besteht dann aus isochronen Schwingungen, in welchen die Flüssigkeit durch die Kugelgestalt hindurchgehend abwechselnd die Form eines verlängerten und die eines abgeplatteten Ellipsoides annimmt.

\DWRule

\DWHyph{german}%
\DWItemTitle{21_jacobi_estate}{XXI}{219}{Nachricht über Jacobi's wissenschaftlichen Nachlass.}{Von G.~Lejeune Dirichlet.\\ Crelle, Journal für die reine und angewandte Mathematik, Bd.~42 S.~91 und 92.}{Nachricht über Jacobi's wissenschaftlichen Nachlass}

\DWRule[0.18\linewidth]

\DWPage{II}{221}Bald nach \scn{Jacobi}'s beklagenswerthem Tode hat mir Frau Professor \scn{Jacobi} mit einem mich ehrenden Vertrauen den gesammten wissenschaftlichen Nachlass meines unvergesslichen Freundes übergeben. Um zunächst eine allgemeine Uebersicht über denselben zu gewinnen, war es erforderlich, die zahlreichen Handschriften des grossen Mathematikers nach den Gegenständen zu ordnen. Dieses Geschäft, dem ich mich, gemeinschaftlich mit \scn{Jacobi}'s hiesigen Freunden, den Herren \scn{Borchardt} und \scn{Joachimsthal}, unterzogen habe, war nicht ohne Schwierigkeit, da die Manuscripte, wahrscheinlich in Folge wiederholten Wohnungswechsels, sich in grosser Unordnung befanden und die einzelnen zusammengehörigen Bogen oder Blätter, gewöhnlich ohne Pagination, nicht selten mühsam aus verschiedenen Convoluten hervorgesucht werden mussten. Sobald diese vorläufige Arbeit beendigt sein wird, in deren Ausführung wir durch die momentan hier anwesenden Herren \scn{Kummer} und \scn{Rosenhain} unterstützt worden sind, sollen die Handschriften unter des Verewigten Freunde, die sich dazu bereit erklärt haben, zum Behufe einer ins Einzelne gehenden Durchsicht vertheilt werden. Es hat sich bei der vorläufigen Anordnung gefunden, dass nur Weniges völlig zum Drucke bereit ist. Meistens liegen wiederholte Bearbeitungen derselben oder nahe verwandter Gegenstände vor, die offenbar, wenngleich jede Zeitangabe in den Manuscripten fehlt, sehr verschiedenen Zeiten angehören. Es werden diese Bearbeitungen mit der grössten Sorgfalt durchzusehen und zu vergleichen sein, um auszumitteln, welche der früheren durch die späteren überflüssig geworden sind, oder was aus jenen herauszunehmen und in die späteren an geeigneter Stelle einzureihen sein wird, damit der Wissenschaft nichts Wesentliches von des grossen, unermüdlichen Forschers Schöpfungen verloren gehe. Die zur Veröffentlichung geeigneten Abhandlungen werden im gegenwärtigen Journal gedruckt werden, in welchem, mit Ausnahme der beiden besonderen Werke: \quotedblbase{}\emph{Fundamenta nova \DWPage{II}{222}theoriae functionum ellipticarum}\textquotedblleft{} und \quotedblbase{}\emph{Canon arithmeticus}\textquotedblleft{}, fast alle Arbeiten \scn{Jacobi}'s zuerst erschienen sind, und sollen später gesammelt werden; wie er dies schon selbst durch die Herausgabe des ersten Bandes seiner Werke (Berlin bei G.~Reimer, 1846) zu thun begonnen hatte.

Neben der Herausgabe der von \scn{Jacobi} selbst verfassten Abhandlungen beabsichtigen seine Freunde, die wichtigsten der von ihm in Königsberg und hier gehaltenen Universitätsvorlesungen der Oeffentlichkeit zu übergeben. Allen, die an den Fortschritten der mathematischen Wissenschaften Interesse nehmen, ist es bekannt, welchen Einfluss \scn{Jacobi} auch in seinem Berufe als Universitätslehrer, dem er sich stets mit besonderer Liebe und dem seltensten Erfolge gewidmet hat, auf den grossen Aufschwung geübt hat, den die mathematischen Studien während des letzten Vierteljahrhunderts in unserem deutschen Vaterlande genommen haben. Wenn jetzt die Kenntniss der höheren Analysis unter uns in einem Grade verbreitet ist, wie zu keiner früheren Zeit, wenn zahlreiche jüngere Mathematiker die Wissenschaft in den verschiedensten Richtungen erweitern und bereichern: so hat er an einer so erfreulichen Erscheinung den grössten Antheil. Fast alle sind seine Schüler gewesen, selten ist ein aufkeimendes Talent seiner Aufmerksamkeit entgangen, keinem, sobald er es erkannt, hat sein fördernder Rath, seine aufmunternde Theilnahme gefehlt.

Damit einer so erfolgreichen Lehrthätigkeit, welcher der Tod ein so frühes Ziel gesetzt, wenigstens die Nachwirkung erhalten werde, die das gedruckte Wort in Ermangelung des lebendigen, gesprochenen hervorzubringen vermag, werden die Freunde des Verewigten seine wichtigsten Vorlesungen in genauer Reproduction durch den Druck veröffentlichen. Sie sind der Ueberzeugung, dass den Jüngern der Wissenschaft kein wirksameres Bildungsmittel in die Hand gegeben werden kann, als es ihnen die Vorträge eines schöpferischen Geistes darbieten, der es sich zur besonderen Aufgabe gemacht hatte, seine Zuhörer bei allen schwierigen Untersuchungen in den Gedankengang der Erfindung einzuweihen. Da \scn{Jacobi} seine Vorlesungen immer ganz frei und ohne Benutzung einer schriftlichen Ausarbeitung gehalten hat, so enthält sein Nachlass, bis auf wenige kurze Notizen, zwar nichts von seiner Hand, was auf seine Vorlesungen Bezug hat: dagegen finden sich in demselben sehr genaue Nachschriften seiner bedeutendsten Vorlesungen, welche von mehreren seiner ausgezeichnetsten Zuhörer herrühren, und die er seit Jahren sorgfältig gesammelt hatte, theils um sich später dadurch die Vorbereitung auf seine Vorträge zu erleichtern, theils um sie bei \DWPage{II}{223}der Ausarbeitung von Lehrbüchern zu benutzen, deren Herausgabe er beabsichtigte. Mit Hülfe dieser Nachschriften und anderer von gleicher Genauigkeit, die ihnen zu diesem Zwecke zur Disposition gestellt worden sind, werden \scn{Jacobi}'s Freunde im Stande sein, seine wichtigsten Vorlesungen mit grosser Treue zu reproduciren. Es können von diesen Vorlesungen, die in einzelnen Bänden erscheinen werden, hier vorläufig die folgenden: 1\textsuperscript{o}.~die über die Theorie der elliptischen Functionen, 2\textsuperscript{o}.~über die Kreistheilung und ihre Anwendungen auf die Zahlentheorie, 3\textsuperscript{o}.~über die analytische Mechanik, und endlich 4\textsuperscript{o}.~über die allgemeine Theorie der Curven und Flächen genannt werden. Bei einigen anderen von geringerem Umfange bleibt die Entscheidung, ob sie zu drucken sind, noch vorbehalten.

\medskip
\noindent\hspace*{2em}Berlin, im August 1851.

\DWRule

\DWHyph{german}%
\DWItemTitle{22_jacobi_memorial}{XXII}{225}{Gedächtnissrede auf Carl Gustav Jacob Jacobi.}{Von G.~Lejeune Dirichlet.\\ Abhandlungen der Königlich Preussischen Akademie der Wissenschaften von 1852, S.~1--27.}{Gedächtnissrede auf C. G. J. Jacobi}

\begin{center}
\DWPage{II}{227}{\small [Gehalten in der Akademie der Wissenschaften am 1.~Juli 1852\footnotemark.]\par}
\end{center}
\footnotetext{Die darauf bezügliche Notiz im Akademie-Bericht von 1852 lautet auf S.~433: \quotedblbase{}Hierauf hielt Hr.~Dirichlet eine Gedächtnissrede auf das verstorbene Mitglied der Akademie, den Mathematiker Jacobi.\textquotedblleft{}\Sig{K.}}
\DWRule[0.18\linewidth]

Indem ich es unternehme, die wissenschaftlichen Leistungen des grössten Mathematikers zu schildern, welcher seit \scn{Lagrange} unserer Körperschaft als anwesendes Mitglied angehört hat, treten mir lebhaft die Schwierigkeiten der Aufgabe vor Augen, die ganze Bedeutung der Schöpfungen eines Mannes darzustellen, welcher mit starker Hand in fast alle Gebiete einer durch zweitausendjährige Arbeit zu unermesslichem Umfange angewachsenen Wissenschaft eingegriffen, überall, wohin er seinen schöpferischen Geist gerichtet, wichtige oft tief verborgene Wahrheiten zu Tage gefördert und neue Grundgedanken in die Wissenschaft einführend, die mathematische Speculation in mehr als einer Richtung auf eine höhere Stufe erhoben hat. Nur die Ueberzeugung, dass solchen der Wissenschaft und ihren Pflegern geleisteten Diensten gegenüber eine Pflicht der Dankbarkeit zu erfüllen ist, kann die Bedenken, welche das Bewusstsein meiner Unzulänglichkeit in mir hervorruft, zum Schweigen bringen: denn wem könnte die Erfüllung dieser Pflicht mehr obliegen als mir, der ich, wie alle meine Fachgenossen durch \scn{Jacobi}'s wissenschaftliche Productionen so wesentlich gefördert, überdies eine nicht geringere Belehrung meinem vieljährigen, so nahen Verkehr mit dem grossen Forscher verdanke.~---

\scn{Carl Gustav Jacob Jacobi} wurde den 10.~Dec.\ 1804 zu Potsdam geboren, wo sein Vater ein begüterter Kaufmann war. Die erste Unterweisung in den alten Sprachen und den Elementen der Mathematik erhielt er von seinem mütterlichen Oheim, Hrn.~\scn{Lehmann}, der den regsamen Knaben weniger zu unterrichten als zu lenken hatte, und unter dessen einsichtiger Leitung dieser so rasche Fortschritte machte, dass er noch nicht zwölf Jahre alt in die zweite Klasse des Potsdamer Gymnasiums und schon nach einem \DWPage{II}{228}halben Jahre in die erste aufgenommen wurde. In dieser blieb er volle vier Jahre, da er nicht füglich vor zurückgelegtem sechzehnten Jahre die Universität besuchen konnte. Der mathematische Unterricht, der ganz als Gedächtnisssache behandelt wurde, konnte dem jungen Primaner nicht zusagen. Sein Verhältniss zum Lehrer war daher längere Zeit sehr unangenehm, gestaltete sich jedoch zuletzt besser, da der Lehrer einsichtig genug war, den ungewöhnlichen Schüler gewähren zu lassen und es zu gestatten, dass dieser sich mit \scn{Euler}'s \quotedblbase{}\emph{Introductio}\textquotedblleft{} beschäftigte, während die übrigen Schüler mühsam erlernte Elementarsätze hersagten. Wie weit \scn{Jacobi}'s geistige Entwickelung damals schon vorgeschritten war, zeigt der Versuch, den er um diese Zeit zur Auflösung der Gleichungen des 5ten Grades anstellte, und dessen er in einer seiner Abhandlungen später erwähnt hat.

An dieser Aufgabe hat mehr als einer von denen, welche später einen grossen Namen erlangt haben, zuerst seine Kräfte geübt, und man begreift in der That leicht, welchen Reiz gerade dieses Problem auf ein erwachendes Talent ausüben musste, so lange die Unmöglichkeit desselben noch nicht erwiesen war. Zu der Berühmtheit, welche so viele fruchtlose Bemühungen dieser Untersuchung gegeben hatten, gesellte sich der besondere Umstand, dass das Problem, als einem Gebiete angehörig, welches unmittelbar an die Elemente grenzt, ohne ein grosses Maass von Vorkenntnissen zugänglich schien.

Auf der hiesigen Universität theilte \scn{Jacobi} seine Zeit zwischen philosophischen, philologischen und mathematischen Studien. Als Theilnehmer an den Uebungen des philologischen Seminars erregte er die Aufmerksamkeit unseres Collegen \scn{Böckh}, des Vorstehers dieses Instituts, welcher den jungen Mann wegen seines scharfen und eigenthümlichen Geistes sehr lieb gewann und durch besonderes Wohlwollen auszeichnete.

Mathematische Vorlesungen scheint er wenig besucht zu haben, da diese damals auf der hiesigen Universität einen zu elementaren Charakter hatten, als dass sie \scn{Jacobi}, der schon mit einigen der Hauptwerke von \scn{Euler} und \scn{Lagrange} vertraut war, wesentlich hätten fördern können. Desto eifriger sah er sich in der mathematischen Litteratur um und suchte namentlich eine allgemeine Uebersicht der grossen wissenschaftlichen Schätze zu gewinnen, welche die akademischen Sammlungen enthalten. \scn{Jacobi}, dessen Natur das blosse Einsammeln von Kenntnissen nicht zusagte, und der das Bedürfniss fühlte, der Dinge, womit er sich beschäftigte, ganz Herr zu wer\DWPage{II}{229}den, erkannte nach etwa zweijährigen Universitätsstudien die Nothwendigkeit einen Entschluss zu fassen, und entweder der Philologie oder der Mathematik zu entsagen. Da die Entscheidung, welche er traf, nicht nur für ihn, sondern auch für die Wissenschaft, welcher er sich von nun an ausschliesslich widmete, so wichtige Folgen gehabt hat, so wird man die Gründe, welche seine Wahl bestimmten, gern von ihm selbst erfahren. Er schreibt darüber an seinen schon genannten Oheim: \quotedblbase{}Indem ich so doch einige Zeit mich ernstlich mit der Philologie beschäftigte, gelang es mir einen Blick wenigstens zu thun in die innere Herrlichkeit des alten hellenischen Lebens, so dass ich wenigstens nicht ohne Kampf dessen weitere Erforschung aufgeben konnte. Denn aufgeben muss ich sie für jetzt ganz. Der ungeheure Koloss, den die Arbeiten eines \scn{Euler}, \scn{Lagrange}, \scn{Laplace} hervorgerufen haben, erfordert die ungeheuerste Kraft und Anstrengung des Nachdenkens, wenn man in seine innere Natur eindringen will, und nicht bloss äusserlich daran herumkramen. Ueber diesen Meister zu werden, dass man nicht jeden Augenblick fürchten muss von ihm erdrückt zu werden, treibt ein Drang, der nicht rasten und ruhen lässt, bis man oben steht und das ganze Werk übersehen kann. Dann ist es auch erst möglich mit Ruhe an der Vervollkommnung seiner einzelnen Theile recht zu arbeiten und das ganze, grosse Werk nach Kräften weiter zu führen, wenn man seinen Geist erfasst hat.\textquotedblleft{}

Zu seiner Doctordissertation wählte \scn{Jacobi} einen schon vielfach behandelten Gegenstand, die Zerlegung der algebraischen Brüche. Er beweist darin zuerst merkwürdige Formeln, welche \scn{Lagrange} ohne Beweis in den Abhandlungen unserer Akademie gegeben hatte, geht dann zu einer neuen Art der Zerlegung über, welche nicht, wie die bis dahin ausschliesslich betrachtete, völlig bestimmt ist, und beschliesst die Abhandlung mit Untersuchungen über die Umformung der Reihen, wobei schon ein neues Princip bemerklich wird, von welchem er in späteren Arbeiten mehrfach Gebrauch gemacht hat.

Gleich nach seiner Promotion habilitirte sich \scn{Jacobi} bei der Universität und hielt eine Vorlesung über die Theorie der krummen Flächen und Curven im Raume. Nach dem Zeugniss eines seiner damaligen Zuhörer muss sein Lehrtalent bei diesem ersten Auftreten schon sehr entwickelt gewesen sein und er es verstanden haben, sein Thema mit grosser Klarheit und auf eine seine Zuhörer sehr anregende Weise zu behandeln. Der 21jährige \DWPage{II}{230}Docent zeigte auch darin eine sehr frühe Reife des Urtheils, dass er unbeirrt durch den Misscredit, in welchen die Methode des Unendlichkleinen um jene Zeit durch eine grosse Autorität gekommen war, gerade dieser in seiner Darstellung folgte und seine Zuhörer mit dem besten Erfolge zu überzeugen sich bemühte, dass die verdächtigte Methode nur in ihrer abgekürzten Form von der strengen Methode der Alten unterschieden ist, aber gerade durch diese Form bei allen zusammengesetzteren Fragen unentbehrlich wird.

Die Aufmerksamkeit, welche \scn{Jacobi} zu erregen anfing, veranlasste die höchste Unterrichtsbehörde ihn aufzufordern, seine Lehrthätigkeit vorläufig als Privatdocent in Königsberg fortzusetzen, wo durch die eben vacant gewordene Professur der Mathematik sich zu seiner Beförderung mehr Aussichten als in Berlin darboten.

Bei seiner Uebersiedelung nach Königsberg war es für \scn{Jacobi} ein wichtiges Ereigniss den grossen Astronomen \scn{Bessel} persönlich kennen zu lernen, und zum ersten Male in einem dem seinigen so nahe verwandten Fache ein Genie in der Nähe zu sehen. Die tägliche Anschauung des Feuereifers dieses ausserordentlichen Mannes übte selbst auf ihn, der es doch von seiner frühesten Jugend an gewohnt war, die grössten Anstrengungen von sich zu fordern, den mächtigsten Einfluss, dessen er später oft dankbar erwähnt hat.

Es war für \scn{Jacobi}'s schriftstellerische Laufbahn ein glücklicher Umstand, dass der Anfang derselben mit der Gründung der mathematischen Zeitschrift zusammenfiel, durch deren Herausgabe sich unser College \scn{Crelle} ein so grosses und bleibendes Verdienst nicht nur um die Verbreitung sondern auch um die Belebung des Studiums der Wissenschaft erworben hat. \scn{Jacobi}, der zu den frühesten Mitarbeitern der Zeitschrift gehörte, ist ihr bis zu seinem Tode treu geblieben, und wenn man die beiden besonderen Werke \quotedblbase{}\emph{Fundamenta nova theoriae functionum ellipticarum}\textquotedblleft{} und \quotedblbase{}\emph{Canon arithmeticus}\textquotedblleft{} ausnimmt, so sind fast alle seine anderen Arbeiten zuerst im Crelleschen Journal erschienen.

\scn{Jacobi}'s erste Abhandlungen zeigen ihn schon als durchaus vollendeten Mathematiker, mag er nun, wie in den Aufsätzen \quotedblbase{}über \scn{Gauss}' neue Methode zur genäherten Bestimmung der Integrale\textquotedblleft{} und \quotedblbase{}über die \scn{Pfaff}'sche Methode für die Integration der partiellen Differentialgleichungen\textquotedblleft{}, bekannte Theorieen aus einem neuen Gesichtspunkte betrachten und wesentlich vereinfachen, oder noch nicht gelöste Probleme behandeln und zu neuen Re\DWPage{II}{231}sultaten gelangen. Unter den Arbeiten der letzteren Art sind hier zwei besonders zu erwähnen: eine Abhandlung von wenigen Seiten, in der er eine bis dahin unbekannt gebliebene Grundeigenschaft der merkwürdigen Function kennen lehrt, welche von \scn{Legendre} zuerst in die Wissenschaft eingeführt, in allen späteren allgemeinen Untersuchungen über die Anziehung eine so grosse Rolle gespielt hat, und eine andere \quotedblbase{}über die cubischen Reste\textquotedblleft{}. Diese letztere enthält zwar nur Sätze ohne Beweise, aber diese Sätze sind der Art, dass sie nicht das Ergebniss der Induction sein können und keinen Zweifel darüber lassen, dass \scn{Jacobi} schon damals in dem wissenschaftlichen Gebiete, welches \scn{Gauss} ein Vierteljahrhundert früher der mathematischen Speculation eröffnet hatte, und welches ebenso sehr der höheren Algebra als der Theorie der Zahlen angehört, im Besitze neuer, fruchtbarer Principien sein musste, was auch durch eine spätere Publication bestätigt wird, in der er ausdrücklich erwähnt, dass er diese Principien schon damals \scn{Gauss} brieflich mitgetheilt habe.

Von der weiteren Verfolgung dieses Gegenstandes wurde \scn{Jacobi} zu jener Zeit durch eine andere Arbeit, seine Untersuchungen über die elliptischen Functionen abgezogen, welche ihm bald eine so grosse Berühmtheit verleihen und eine Stelle unter den ersten Mathematikern der Zeit anweisen sollten.

Der junge Mathematiker, der sich schon in so vielen Richtungen mit Erfolg versucht hatte, schien längere Zeit in der Theorie der elliptischen Functionen vom Glücke nicht begünstigt zu werden. Einer seiner Freunde, der ihn eines Tages auffallend verstimmt fand, erhielt auf die Frage nach dem Grunde dieser Verstimmung von ihm die Antwort: \quotedblbase{}Sie sehen mich eben im Begriff dieses Buch (\scn{Legendre}'s \emph{Exercices etc.}) auf die Bibliothek zurückzuschicken, mit welchem ich entschiedenes Unglück habe. Wenn ich sonst ein bedeutendes Werk studirt habe, hat es mich immer zu eigenen Gedanken angeregt und ist dabei immer etwas für mich abgefallen. Diesmal bin ich ganz leer ausgegangen und nicht zum geringsten Einfalle inspirirt worden.\textquotedblleft{}

Wenn die eigenen Gedanken in diesem Falle etwas lange auf sich warten liessen, so stellten sie sich dafür später um so reichlicher ein, so reichlich, dass sie in Verbindung mit den gleichzeitigen Gedanken \scn{Abel}'s eine unerwartete Erweiterung und die völlige Umgestaltung eines der wichtigsten Zweige der Analysis zur Folge hatten.

Indem der Fortschritt hier zu derselben Zeit von zwei verschiedenen \DWPage{II}{232}Seiten ausging, wird es erforderlich, neben \scn{Jacobi}'s Untersuchungen die gleichzeitigen Arbeiten \scn{Abel}'s zu erwähnen. Im Ursprunge von einander unabhängig, greifen die Entdeckungen beider später so in einander ein, dass die Darstellung der einen ohne Berücksichtigung der anderen kaum verständlich sein würde.

Die Theorie der elliptischen Functionen, mit welcher \scn{Abel}'s und \scn{Jacobi}'s Namen auf immer verbunden sind, reicht in ihren Anfängen nicht über die erste Hälfte des vorigen Jahrhunderts zurück. Ein italienischer Mathematiker von ungewöhnlichem Scharfsinn, der Graf \scn{Fagnano} aus dem Kirchenstaate, machte die merkwürdige Entdeckung, dass das Integral, welches den Bogen der Curve ausdrückt, welche damals die Mathematiker unter dem Namen Lemniscate vielfach beschäftigte, ähnliche Eigenschaften besitzt wie das einfachere Integral, welches einen Kreisbogen darstellt, und dass z.~B. zwischen den Grenzen zweier Integrale dieser Art, deren eines dem doppelten Werthe des anderen gleich ist, ein einfacher algebraischer Zusammenhang stattfindet, so dass ein Lemniscatenbogen, wenn gleich eine Transcendente höherer Art, doch wie ein Kreisbogen durch geometrische Construction verdoppelt oder gehälftet werden kann\footnote{Der Satz von \scn{Fagnano} befindet sich im Giornale de'Letterati d'Italia, tomo 29 Anno 1718.\Sig{F.}}. \scn{Euler} fand einige Jahre später die eigentliche Quelle dieser und anderer ähnlicher Eigenschaften in einem Satze, der zu den schönsten Bereicherungen gehört, welche die Wissenschaft diesem grossen Forscher verdankt. Nach diesem \scn{Euler}'schen Satze hängt ein gewisses Integral, welches allgemeiner ist als das von \scn{Fagnano} betrachtete und in unserer jetzigen Terminologie elliptisches Integral der ersten Gattung heisst, so von seiner Grenze ab, dass zwei solche Integrale mit beliebigen Grenzen immer in ein drittes vereinigt werden können, dessen Grenze eine einfache algebraische Verbindung der Grenzen jener ist, gerade so wie der Sinus eines zweitheiligen Bogens algebraisch aus den Sinus seiner Bestandtheile gebildet werden kann. Aber das elliptische Integral ist allgemeiner als dasjenige, welches einen Kreisbogen ausdrückt. Auf die einfachste Form gebracht hängt es nicht wie dieses bloss von seiner Grenze, sondern auch von einer anderen in der Function enthaltenen Grösse, dem sogenannten Modul ab. Das \scn{Euler}'sche Theorem ergab nur Beziehungen zwischen Integralen mit demselben Modul. Das erste Beispiel eines Zusammenhanges zwischen Integralen, die sich durch ihre Moduln unterscheiden, bot \DWPage{II}{233}eine spätere von \scn{Landen} und in etwas anderer Form von \scn{Lagrange} gemachte Entdeckung dar, nach welcher ein elliptisches Integral durch eine einfache algebraische Substitution in ein anderes Integral derselben Art verwandelt werden kann.

Es ist \scn{Legendre}'s unvergänglicher Ruhm in den eben erwähnten Entdeckungen die Keime eines wichtigen Zweiges der Analysis erkannt, und durch die Arbeit eines halben Lebens auf diesen Grundlagen eine selbständige Theorie errichtet zu haben, welche alle Integrale umfasst, in denen keine andere Irrationalität enthalten ist als eine Quadratwurzel, unter welcher die Veränderliche den vierten Grad nicht übersteigt. Schon \scn{Euler} hatte bemerkt, mit welchen Modificationen sein Satz auf solche Integrale ausgedehnt werden kann; \scn{Legendre}, indem er von dem glücklichen Gedanken ausging, alle diese Integrale auf feste canonische Formen zurückzuführen, gelangte zu der für die Ausbildung der Theorie so wichtig gewordenen Erkenntniss, dass sie in drei wesentlich verschiedene Gattungen zerfallen. Indem er dann jede Gattung einer sorgfältigen Untersuchung unterwarf, entdeckte er viele ihrer wichtigsten Eigenschaften, von welchen namentlich die, welche der dritten Gattung zukommen, sehr verborgen und ungemein schwer zugänglich waren. Nur durch die ausdauerndste Beharrlichkeit, die den grossen Mathematiker immer von neuem auf den Gegenstand zurückkommen liess, gelang es ihm hier Schwierigkeiten zu besiegen, welche mit den Hülfsmitteln, die ihm zu Gebote standen, kaum überwindlieh\Sic{28} scheinen mussten.

Die Theorie, wie \scn{Abel} und \scn{Jacobi} sie vorfanden, bot mehrere höchst räthselhafte Erscheinungen dar, zu deren Aufklärung die damals bekannten Principien nicht ausreichten. So hatte man, um nur eine dieser Erscheinungen zu erwähnen, gefunden, dass der Grad der mit Hülfe des \scn{Euler}schen Satzes gebildeten Gleichung, von deren Lösung die Theilung des elliptischen Integrals abhängt, nicht wie in der analogen Frage der Kreistheilung der Anzahl der Theile, sondern dem Quadrate dieser Anzahl gleich ist. Die Bedeutung der reellen Wurzeln, deren Anzahl mit jener übereinstimmt, war leicht ersichtlich, wogegen die zahlreicheren imaginären ganz unerklärlich erscheinen mussten. Aber dass hier ein Geheimniss verborgen liege, darüber hatte man vor \scn{Abel} und \scn{Jacobi} kein Bewusstsein, und ihnen war es vorbehalten, sich zuerst über diese und ähnliche Erscheinungen zu wundern, was in der Mathematik wie in anderen Gebieten oft schon eine halbe Entdeckung ist.

\DWPage{II}{234}Obgleich die Umgestaltung der Theorie der elliptischen Functionen, welche man \scn{Abel} und \scn{Jacobi} verdankt, aus dem Zusammenwirken mehrerer sich gegenseitig unterstützender Gedanken hervorgegangen ist, so scheint doch zweien dieser Gedanken die grösste Wichtigkeit zugeschrieben werden zu müssen, weil sie alle Theile der neuen Theorie innig durchdringen. Während die früheren Bearbeiter dieses Gegenstandes das elliptische Integral der ersten Gattung als eine Function seiner Grenze ansahen, erkannten \scn{Abel} und \scn{Jacobi} unabhängig von einander, wenn auch der erstere einige Monate früher, die Nothwendigkeit, die Betrachtungsweise umzukehren und die Grenze nebst zwei einfachen von ihr abhängigen Grössen, die so unzertrennlich mit ihr verbunden sind wie der Sinus zum Cosinus gehört, als Functionen des Integrals zu behandeln, gerade wie man schon früher zur Erkenntniss der wichtigsten Eigenschaften der vom Kreise abhängigen Transcendenten gelangt war, indem man den Sinus und Cosinus als Functionen des Bogens und nicht diesen als eine Function von jenen betrachtete.

Ein zweiter, \scn{Abel} und \scn{Jacobi} gemeinsamer Gedanke, der Gedanke das Imaginäre in diese Theorie einzuführen, war von noch grösserer Bedeutung, und \scn{Jacobi} hat es später oft wiederholt, dass die Einführung des Imaginären allein alle Räthsel der früheren Theorie gelöst habe. Wäre es nicht eine so alte Erfahrung, dass das nahe Liegende sich fast immer zuletzt darbietet, so würde man es auffallend finden müssen, dass dieser Gedanke \scn{Euler} entgangen ist, zu dessen frühesten und schönsten Leistungen es gehört, die Theorie der Kreisfunctionen, indem er diese als imaginäre Exponentialgrössen behandelte, in solchem Grade vereinfacht und erweitert zu haben, dass fast das ganze Gebiet der Analysis eine wesentliche Umgestaltung dadurch erfuhr.

Indem \scn{Abel} und \scn{Jacobi} in die vorhin erwähnten, durch Umkehrung aus dem elliptischen Integral der ersten Gattung gebildeten Functionen, welche nach unserer jetzigen Terminologie ausschliesslich elliptische Functionen genannt werden, das Imaginäre einführten, erkannten sie, dass diese Functionen gleichzeitig an der Natur der Kreisfunctionen und an der der Exponentialgrössen Theil haben, und dass, während jene nur für reelle, diese nur für imaginäre Werthe des Argumentes periodisch sind, die elliptischen Functionen beide Arten der Periodicität in sich vereinigen.

Durch den Besitz dieser Grundgedanken auf einen neuen Boden ge\DWPage{II}{235}stellt, richteten \scn{Abel} und \scn{Jacobi} ihre Untersuchungen auf zwei verschiedene Regionen der Theorie. \scn{Abel}'s Thätigkeit wandte sich den Problemen zu, welche die Vervielfältigung und Theilung der elliptischen Integrale betreffen, und indem er mit Hülfe des Princips der doppelten Periode in die Natur der Wurzeln der Gleichung, von welcher die Theilung abhängt, tief eindrang, gelangte er zu der ganz unerwarteten Entdeckung, dass die allgemeine Theilung des elliptischen Integrals mit beliebiger Grenze immer algebraisch, d.~h.\ durch blosse Wurzelausziehungen bewerkstelligt werden kann, sobald die besondere Theilung der sogenannten vollständigen Integrale als schon ausgeführt vorausgesetzt wird. Die eben genannte besondere Theilung scheint nur für specielle Moduln möglich, unter welchen derjenige der einfachste ist, dem die Lemniscate entspricht. Indem er die Lösung des Problems für diesen Fall durchführte, zeigte er, dass die Theilung der ganzen Lemniscate der Kreistheilung völlig analog ist und in denselben Fällen durch geometrische Construction geleistet werden kann, in welchen nach der schönen fünfundzwanzig Jahre früher von \scn{Gauss} gegebenen Theorie der Kreis eine solche Theilung zulässt.

An diese letztere Arbeit \scn{Abel}'s knüpft sich eine erwähnenswerthe historische Merkwürdigkeit. In der Einleitung zum letzten Abschnitte der \quotedblbase{}\emph{Disquisitiones arithmeticae}\textquotedblleft{}, welcher der Kreistheilung gewidmet ist, hatte \scn{Gauss} im Vorbeigehen bemerkt, dass dasselbe Princip, worauf seine Kreistheilung beruht, auch auf die Theilung der Lemniscate anwendbar sei, und in der That liegt das \scn{Gauss}ische Princip, nach welchem die Wurzeln der zu lösenden Gleichung so in einen Cyclus zu bringen sind, dass jede von der vorhergehenden auf dieselbe Weise abhängt, der Abhandlung \scn{Abel}'s über die Theilung der Lemniscate wesentlich zu Grunde; wenn aber für die Kreistheilung längst bekannte Eigenschaften der trigonometrischen Functionen genügten, um die Wurzeln dem \scn{Gauss}ischen Principe gemäss zu ordnen, so war für den Fall der Lemniscate zu einer ähnlichen Anordnung, ja um nur die Möglichkeit einer solchen zu erkennen, eine Einsicht in die Natur der Wurzeln erforderlich, welche nur das Princip der doppelten Periodicität gewähren konnte. Die vorhin erwähnte Aeusserung ist also durch \scn{Abel}'s Abhandlung zu einem unwidersprechlichen Zeugnisse geworden, dass \scn{Gauss} seiner Zeit weit vorauseilend, schon zu Anfange des Jahrhunderts das Princip der doppelten Periode erkannt hatte. Dieses Zeugniss ist jedoch erst durch die spätere Arbeit \scn{Abel}'s \DWPage{II}{236}verständlich geworden, und thut daher seinem und \scn{Jacobi}'s Anrecht an diese Erfindung keinen Abbruch.

Ausser den schon erwähnten auf die Theilung bezüglichen Resultaten hatten \scn{Abel}'s Untersuchungen noch eine andere nicht weniger wichtige Entdeckung zur Folge. Indem er in den Formeln, durch welche er die elliptischen Functionen eines vielfachen Argumentes durch die Functionen des einfachen dargestellt hatte, den Multiplicator unendlich werden liess, erhielt er merkwürdige Ausdrücke für die elliptischen Functionen in Form von unendlichen Reihen, so wie von Quotienten unendlicher Producte, eine Entdeckung, welche für die Analysis vielleicht von noch grösserer Bedeutung ist als die von \scn{Abel} nachgewiesene algebraische Lösbarkeit der Gleichungen für die Theilung.

Zu derselben Zeit als \scn{Abel} diese schönen Untersuchungen ausführte, war \scn{Jacobi} in einem anderen Theile desselben Gebietes nicht weniger erfolgreich beschäftigt. Die oben erwähnte Substitution, durch welche ein elliptisches Integral in ein Integral derselben Form übergeht, war bis dahin die einzige ihrer Art. Zwar hatte \scn{Legendre} nicht lange vor der Zeit, wo \scn{Jacobi} sich diesem Gegenstande zuwandte, eine zweite Transformation der elliptischen Integrale aufgefunden, aber diese zweite Transformation, mit welcher er den Gegenstand für abgeschlossen hielt, war damals in Deutschland noch nicht bekannt, und es gehörte daher ein seltener Scharfsinn dazu aus \emph{einem} sichtbaren Ringe auf das Vorhandensein einer unendlichen Kette zu schliessen, und eine eben so grosse Kühnheit, sich die Erkenntniss der Natur dieser Kette als Aufgabe zu stellen.

Eine glückliche Induction, bei welcher der feine und ganz neue Gedanke eine wesentliche Rolle spielte, die Transformation und die Multiplication aus einem gemeinschaftlichen Gesichtspunkte und letztere als einen speciellen Fall der ersteren zu betrachten, leitete \scn{Jacobi} auf die Vermuthung, dass rationale Functionen jedes Grades geeignet seien, ein elliptisches Integral in ein Integral derselben Form zu verwandeln. Diese Vermuthung bestätigte sich sogleich, indem sich ergab, dass die Anzahl der willkürlichen Coefficienten, über welche man für jeden Grad zu verfügen hatte, ausreichte um allen Bedingungen zu genügen, welche zu erfüllen waren, wenn das transformirte Integral der Form nach mit dem ursprünglichen übereinstimmen sollte. Aber wenn eine so einfache Betrachtungsweise über die Möglichkeit der Sache kaum \DWPage{II}{237}einen Zweifel lassen konnte, so war noch ein grosser Schritt zu thun, um die innere analytische Natur der zur Transformation geeigneten gebrochenen Ausdrücke zu erkennen. Von welcher Art die hierbei zu besiegenden Schwierigkeiten waren, und durch welche geistreiche Betrachtungen \scn{Jacobi} diese überwand, kann hier nicht ausgeführt werden, eben so wenig als es mir gestattet ist alle wichtigen Folgerungen aufzuzählen, die sich aus dem vollständig gelösten Probleme ergaben. Ich erwähne nur des merkwürdigen Ergebnisses dieser Untersuchung, dass die Multiplication immer aus zwei Transformationen zusammengesetzt werden kann.

Indem \scn{Abel} und \scn{Jacobi} so die Theorie gleichzeitig in zwei verschiedenen Richtungen vervollkommneten, schien es, als habe das Schicksal die Ehre des zu vollbringenden Fortschrittes gleichmässig unter die jungen Wettkämpfer vertheilen wollen, denn die Art wie bald darauf einer die Erfindung des anderen weiter führte, liess keinen Zweifel, dass jeder von ihnen, wäre ihm der andere nicht in einem Theile der Arbeit zuvorgekommen, den ganzen Fortschritt allein vollbracht haben würde.

\scn{Jacobi} war in seinen Untersuchungen von der Annahme ausgegangen, dass bei der Transformation die ursprüngliche Variable rational durch die neue ausgedrückt sei. \scn{Abel} behandelte das Problem in der weiteren Voraussetzung, dass zwischen beiden irgend eine algebraische Gleichung stattfinde, und gelangte zu dem Resultate, dass das so verallgemeinerte Problem immer auf den Fall zurückgeführt werden kann, den \scn{Jacobi} so vollständig behandelt hatte.

Nicht minder erfolgreich griff \scn{Jacobi} in die von \scn{Abel} gegebene Theorie der allgemeinen Theilung ein. Die Art, wie \scn{Abel} das Problem gelöst hatte, zeigte zwar, dass die Wurzeln immer algebraisch ausdrückbar sind, erforderte aber zur wirklichen Darstellung derselben die Bildung von gewissen symmetrischen Wurzelverbindungen, die nur in jedem besonderen Falle bewerkstelligt werden konnte. Aus einem neuen Principe, welches bald näher zu erwähnen sein wird, leitete \scn{Jacobi} die schliesslichen, für jeden Grad geltenden und unmittelbar aus den Daten des Problems gebildeten Ausdrücke der Wurzeln ab, welche Ausdrücke überdies vor den \scn{Abel}'schen eine grössere Einfachheit ihrer Form voraus haben. Als \scn{Jacobi} das Resultat dieser Arbeit in einer kurzen Notiz bekannt machte, hoffte er, \scn{Abel} durch die Vervollkommnung der Lösung des Theilungsproblems in Verwunderung zu setzen, aber diese \DWPage{II}{238}Hoffnung blieb unerfüllt.~--- \scn{Abel} war eben gestorben, kaum 27 Jahre alt, weniger als zwei Jahre nach der Bekanntmachung seiner ersten Arbeiten über die elliptischen Functionen. Ein so frühes Ziel hatte der Tod der glänzenden Laufbahn dieses tiefsinnigen und umfassenden Geistes gesetzt.

\scn{Jacobi}'s weitere Untersuchungen über die elliptischen Transcendenten, wie auch die zuletzt erwähnte, sind aus einem Gedanken hervorgegangen, dem man wegen der Folgen, die er gehabt, vielleicht die erste Stelle unter seinen Conceptionen einräumen muss. Es war dies der Gedanke, die unendlichen Producte, durch deren Quotienten \scn{Abel} die elliptischen Functionen ausgedrückt hatte, als selbständige Transcendenten in die Analysis einzuführen. Als es ihm gelungen war diese Producte, die übrigens alle von derselben Natur und als besondere Fälle \emph{einer} Transcendente anzusehen sind, in Reihenform darzustellen, erkannte er eine Function, welche sich französischen Mathematikern schon in Untersuchungen der mathematischen Physik dargeboten hatte, wo sie aber wenig beachtet und nur eine ihrer Eigenschaften bemerkt worden war. \scn{Jacobi} unterwarf sie einer tief eindringenden Untersuchung, erforschte ihre analytische Natur und führte sie dann in die Theorie der Integrale der zweiten und dritten Gattung ein, was nicht nur die Erkenntniss des inneren Zusammenhanges schon bekannter, isolirt stehender Eigenschaften dieser Integrale, sondern auch die wichtige Entdeckung zur Folge hatte, dass die Integrale der dritten Gattung, welche von drei Elementen abhängen, vermittelst der neuen Transcendente, welche deren nur zwei enthält, ausgedrückt werden können.

Bei der späteren Darstellung der ganzen Theorie, wie \scn{Jacobi} sie in seinen Vorlesungen zu geben pflegte, bildet die Betrachtung der erwähnten Function den Ausgangspunkt. Die ganze Lehre gewinnt dadurch nicht nur einen überraschenden Grad von Einfachheit und Durchsichtigkeit, sondern dieser umgekehrte Gang ist auch dadurch bemerkenswerth, dass er für andere später zu erwähnende Untersuchungen das Vorbild geworden ist.

Bedenkt man, dass die neue Function jetzt das ganze Gebiet der elliptischen Transcendenten beherrscht, dass \scn{Jacobi} aus ihren Eigenschaften wichtige Theoreme der höheren Arithmetik abgeleitet hat, und dass sie eine wesentliche Rolle in vielen Anwendungen spielt, von welchen hier nur die vermittelst dieser Transcendente gegebene Darstellung der Rotationsbewegung erwähnt werden mag, welche eine von \scn{Jacobi}'s letzten und schönsten Arbeiten ist, so wird man dieser Function die nächste Stelle nach den längst in die \DWPage{II}{239}Wissenschaft aufgenommenen Elementartranscendenten einräumen müssen. Auffallender Weise hat eine so wichtige Function noch keinen anderen Namen, als den der Transcendente $\varTheta$, nach der zufälligen Bezeichnung, mit der sie zuerst bei \scn{Jacobi} erscheint, und die Mathematiker würden nur eine Pflicht der Dankbarkeit erfüllen, wenn sie sich vereinigten ihr \scn{Jacobi}'s Namen beizulegen, um das Andenken des Mannes zu ehren, zu dessen schönsten Entdeckungen es gehört, die innere Natur und hohe Bedeutung dieser Transcendente zuerst erkannt zu haben.

\scn{Abel}'s oben erwähnte Arbeiten sind nicht die einzige Leistung ersten Ranges dieses hervorragenden Mathematikers, sie sind nicht einmal die bedeutendste seiner Leistungen. Seine grösste Entdeckung hat er in einem Satze niedergelegt, welcher seinen Namen führt, und ganz das Gepräge seines ausserordentlichen Geistes trägt, dessen charakteristische Eigenschaft es war, die Fragen der Wissenschaft in der umfassendsten Allgemeinheit zu behandeln.

Das schon oben bezeichnete \scn{Euler}'sche Theorem --- ich rede hier von demselben als Princip, nicht von den daraus gezogenen Folgerungen, die sich täglich weiter erstreckten --- bildete damals auf dem Gebiete, dem es angehört, die Grenze der Wissenschaft, über welche hinauszugehen \scn{Euler} selbst, \scn{Lagrange} und andere Vorgänger \scn{Abel}'s sich vergebens bemüht hatten. Welche Bewunderung musste daher eine Entdeckung hervorrufen, welche die Integrale aller algebraischen Functionen umfassend, die Grundeigenschaft derselben enthüllte.

\scn{Legendre} nennt das \scn{Abel}'sche Theorem ein \emph{monumentum aere perennius}, und \scn{Jacobi} bezeichnete denselben Satz, \quotedblbase{}wie er in einfacher Gestalt und ohne Apparat von Calcul den tiefsten und umfassendsten mathematischen Gedanken ausspreche, als die grösste mathematische Entdeckung unserer Zeit, obgleich erst eine künftige, vielleicht späte, grosse Arbeit ihre ganze Bedeutung aufweisen könne\textquotedblleft{}.

Diese Arbeit hat bereits begonnen und \scn{Jacobi} selbst hat daran den wesentlichsten Antheil gehabt.

Der nahe liegende Versuch, die umgekehrten Functionen der \scn{Abel}'schen Integrale auf dieselbe Weise, wie es bei den elliptischen mit so grossem Erfolge geschehen war, in die Analysis einzuführen, erwies sich bald als unausführbar, und verwickelte in unauflöslichen Widerspruch, denn \scn{Jacobi} \DWPage{II}{240}erkannte sogleich, dass diese umgekehrten Functionen vier- oder mehrfach periodisch sein müssten, während doch eine analytische Function, wenn sie wie die elliptischen und Kreisfunctionen einwerthig, und wo sie nicht unendlich wird, stetig sein soll, nur zwei Perioden zulässt. Es bedurfte also hier eines neuen verborgenen Gedankens, wenn das \scn{Abel}'sche Theorem nicht unfruchtbar bleiben, wenn es die Basis einer grossen analytischen Theorie werden sollte.

Nachdem \scn{Jacobi} mehrere Jahre hindurch den Gegenstand nach allen Seiten erwogen hatte, fand er endlich die Lösung des Räthsels darin, dass hier gleichzeitig vier oder mehr Integrale zu betrachten, und aus ihnen durch Umkehrung zwei oder mehr Functionen von eben so vielen Argumenten zu bilden sind. Diese Divination machte er in einer Abhandlung von zehn Seiten bekannt, der zwei Jahre später eine umfangreichere folgte, in welcher die analytische Natur dieser umgekehrten Functionen im hellsten Lichte erschien.

Gehört auch die später gefundene Darstellung dieser Functionen nicht \scn{Jacobi} sondern zwei jüngeren Mathematikern von ungewöhnlichem Talente, so muss ich doch auch dieses wichtigen Fortschrittes hier in so fern erwähnen, als \scn{Jacobi}'s Einfluss unverkennbar darin hervortritt. \scn{Goepel} und \scn{Rosenhain} haben beide, \scn{Jacobi}'s oben erwähnte zweite Behandlungsweise der Theorie der elliptischen Functionen zum Vorbilde nehmend, ihren schönen Arbeiten die Betrachtung von unendlichen Reihen zu Grunde gelegt, deren Bildungsgesetz allgemeiner aber von derselben Art wie das der Reihe ist, durch welche die \scn{Jacobi}'sche Function ausgedrückt wird.

Obgleich ich mich bei der eben gegebenen Darstellung von \scn{Jacobi}'s Entdeckungen im Gebiete der elliptischen und \scn{Abel}'schen Transcendenten auf das Wesentlichste beschränkt habe, so ist dieselbe dennoch zu einem Umfange angewachsen, der mich zwingt, die noch zu erwähnenden Leistungen \scn{Jacobi}'s hier in eine kurze Uebersicht zusammenzufassen, aus welcher ich viele Arbeiten, welche nur einzelne Fragen betreffen und das Detail der Wissenschaft vervollkommnet haben, ausschliessen muss.

Schon oben ist von \scn{Jacobi}'s Untersuchungen über die Kreistheilung und die Anwendungen derselben auf die höhere Arithmetik als zu seinen frühesten Arbeiten gehörend die Rede gewesen. Bei diesen Untersuchungen, denen er die Form zum Grunde legte, welche die zuerst von \scn{Gauss} gegebene \DWPage{II}{241}Auflösung der zweigliedrigen Gleichungen später durch \scn{Lagrange} erhalten hatte, traf er in einigen Resultaten mit dem grossen Mathematiker \scn{Cauchy} zusammen, der zu derselben Zeit mit ähnlichen Forschungen beschäftigt war und dieses Umstandes erwähnte, als er während \scn{Jacobi}'s ersten Aufenthaltes in Paris seine Arbeiten im Auszuge veröffentlichte.

Aus einem schönen aus der Kreistheilung abgeleiteten Satze, auf den auch \scn{Cauchy} gekommen war, und nach welchem alle Primzahlen, die bei der Division durch eine gegebene Primzahl oder das Vierfache derselben die Einheit zum Reste lassen, auf eine bestimmte Potenz erhoben, deren Exponent bloss von der letzteren Primzahl abhängt, durch die sogenannte quadratische Hauptform dargestellt werden, welche die negativ genommene gegebene Primzahl zur Determinante hat, schöpfte \scn{Jacobi} die Vermuthung, dass jener Exponent mit der Anzahl der von einander verschiedenen quadratischen Formen übereinstimmen müsse, welche der erwähnten Determinante entsprechen. Da sich diese Vermuthung in allen numerischen Beispielen bestätigte, so trug er kein Bedenken, diese Bemerkung in einer kurzen Notiz zu veröffentlichen. Ich glaube den bisher unbekannt gebliebenen Ursprung dieses Resultats nach \scn{Jacobi}'s mündlicher Mittheilung als ein merkwürdiges Beispiel scharfsinniger Induction hier erwähnen zu müssen, obgleich der strenge Beweis desselben nicht auf die Kreistheilung gegründet werden zu können, sondern wesentlich verschiedene, der Integralrechnung und der Reihenlehre entnommene Principien zu erfordern scheint, die erst später in die Wissenschaft eingeführt worden sind.

Die im Jahre 1832 erschienene zweite Abhandlung von \scn{Gauss} über die biquadratischen Reste, die durch den tiefsinnigen Gedanken, complexe ganze Zahlen in der höheren Arithmetik gerade so wie reelle zu behandeln, und durch das darin aufgestellte Reciprocitätsgesetz Epoche macht, welches in der Theorie der biquadratischen Reste zwischen zwei complexen Primzahlen stattfindet, gab \scn{Jacobi} Veranlassung, seine früheren Untersuchungen wieder aufzunehmen, und es gelang ihm, den erwähnten schönen Satz von \scn{Gauss} und einen ähnlichen, welcher sich auf die cubischen Reste bezieht, mit grosser Einfachheit aus der Kreistheilung abzuleiten.

Obgleich \scn{Jacobi} die eben angeführten Untersuchungen und andere damit zusammenhängende, die ich nicht einmal andeutungsweise bezeichnen kann, in den Jahren 1836--39 vollständig niedergeschrieben hat, so ist er doch nie \DWPage{II}{242}dazu gekommen, sie durch den Druck zu veröffentlichen. Seine Zögerung entsprang aus dem Wunsche, einigen seiner Resultate eine grössere Ausdehnung zu geben, wozu er, von so vielen anderen Arbeiten in Anspruch genommen, die nöthige Musse nicht gefunden hat. Ein Theil seiner Forschungen und namentlich die schon erwähnten Beweise der Reciprocitätssätze sind jedoch einigen deutschen Mathematikern durch Nachschriften der Vorlesungen bekannt geworden, welche er im Winter 1836--37 in Königsberg über die Kreistheilung und deren Anwendung auf die Theorie der Zahlen gehalten hat.

Eine andere höchst ergiebige Quelle für die höhere Arithmetik hat \scn{Jacobi} in der Theorie der elliptischen Functionen entdeckt, aus welcher er schöne Sätze über die Anzahl der Zerlegungen einer Zahl in 2, 4, 6 und 8 Quadrate, so wie andere über solche Zahlen abgeleitet hat, welche gleichzeitig in mehreren quadratischen Formen enthalten sind. Diese wichtigen Bereicherungen der Wissenschaft sind eine Frucht der oben erwähnten Einführung der \scn{Jacobi}'schen Function in die Theorie der elliptischen Transcendenten.

\scn{Jacobi} hat sich wiederholt mit der Reduction und Werthbestimmung doppelter und vielfacher Integrale beschäftigt. Ich erwähne hier besonders der einfachen Methode, durch welche er die Bestimmung der Oberfläche eines ungleichaxigen Ellipsoides auf elliptische Integrale der ersten und zweiten Gattung zurückführt, welche Zurückführung \scn{Legendre}, zu dessen schönsten Leistungen sie gehört, nur mit Hülfe sehr verborgener Eigenschaften der Integrale der dritten Gattung gelungen war. In einer anderen hierher gehörigen Abhandlung hat \scn{Jacobi} das \scn{Euler}'sche Additionstheorem auf doppelte Integrale ausgedehnt, und bald darauf bemerkt, wie auch der \scn{Abel}'sche Satz einer ähnlichen Erweiterung fähig sei.

Von \scn{Jacobi}'s Arbeiten über das eben genannte Kapitel der Integralrechnung ist nur ein Theil veröffentlicht worden. Eine grosse Abhandlung, welche die Attraction der Ellipsoide zum Gegenstande hat, obgleich seit langer Zeit beinahe vollendet, ist bisher ungedruckt geblieben, und nur durch einige gelegentliche Notizen bekannt geworden. Als er sich mit dem erwähnten Problem beschäftigte, kam er auch auf den schönen von \scn{Poisson} um dieselbe Zeit gefundenen Satz, nach welchem die Anziehung, welche eine unendlich dünne, von zwei concentrischen, ähnlichen und ähnlich liegenden ellipsoidischen Flächen begrenzte Schale auf einen Punkt im äusseren Raume ausübt, ohne \DWPage{II}{243}Integralzeichen dargestellt werden kann. \scn{Jacobi} hat dieses Umstandes nie öffentlich Erwähnung gethan, obgleich er sich dabei auf das Zeugniss mehrerer Mathematiker hätte berufen können, denen er den Satz mitgetheilt hatte, ehe die erste Anzeige der \scn{Poisson}'schen Abhandlung erschienen war.

Mit den eben besprochenen Untersuchungen hängt eine andere Arbeit \scn{Jacobi}'s zusammen, die wegen ihres überraschenden Resultates hier nicht unerwähnt bleiben darf. \scn{Maclaurin} hat bekanntlich zuerst gezeigt, dass eine homogene flüssige Masse mit Beibehaltung ihrer äusseren Gestalt sich gleichförmig um eine feste Axe drehen kann, wenn diese Gestalt die eines Rotationsellipsoides ist, und dieses schöne Resultat ist später von d'\scn{Alembert} und \scn{Laplace} durch den Nachweis vervollständigt worden, dass jedem Werthe der Winkelgeschwindigkeit, wenn dieser unter einer gewissen Grenze liegt, zwei und nur zwei solche Ellipsoide entsprechen. \scn{Lagrange} scheint zuerst an die Möglichkeit gedacht zu haben, dass auch ein ungleichaxiges Ellipsoid den Bedingungen der Permanenz genügen könne; wenigstens geht dieser grosse Mathematiker in seiner analytischen Mechanik bei Behandlung dieser Frage von Formeln aus, welche für ein beliebiges Ellipsoid gelten. Indem er aber so zu zwei zu erfüllenden Gleichungen gelangt, in welchen die beiden Aequatorialaxen auf eine symmetrische Weise enthalten sind, zieht er aus dieser Symmetrie den Schluss, dass jene Axen gleich sein müssen, während doch nur daraus folgt, dass sie gleich sein \emph{können}, wo dann beide Gleichungen in eine und mit der von \scn{Maclaurin} zuerst aufgestellten und von d'\scn{Alembert} und \scn{Laplace} discutirten zusammenfallen.

Der Verfasser eines bekannten Lehrbuchs, der in der Darstellung dieses Gegenstandes \scn{Lagrange} gefolgt ist, und den eben erwähnten übereilten Schluss mit dem Worte \quotedblbase{}nothwendig\textquotedblleft{} begleitet, erregte zuerst \scn{Jacobi}'s Verdacht, welcher bei genauerer Betrachtung jener zwei Gleichungen zu seiner und gewiss aller Mathematiker grossen Ueberraschung bald fand, dass auch ein ungleichaxiges Ellipsoid den Bedingungen des Gleichgewichts genügen kann.

Der Veranlassung, welche \scn{Jacobi} in seinen Untersuchungen über die Attraction der Ellipsoide fand, sich mit den Flächen zweiten Grades zu beschäftigen, verdankt man die Kenntniss mehrerer interessanter Eigenschaften, und einer höchst eleganten Erzeugungsweise dieser Flächen. Die mir gestellten Grenzen zwingen mich, mich auf diese Andeutung zu beschränken, und \scn{Jacobi}'s übrige der Geometrie gewidmeten Arbeiten nur dem Gegen\DWPage{II}{244}stande nach zu bezeichnen. Ich nenne daher nur die Abhandlung über ein Problem der Elementargeometrie, welches vor ihm nur in speciellen Fällen behandelt worden war, und dessen vollständige Lösung er aus der Theorie der elliptischen Transcendenten ableitet, seine Untersuchungen über die Anzahl der Doppeltangenten algebraischer Curven und einige kleinere Aufsätze, in welchen er Sätze über die Krümmung der Flächen und kürzeste Linien mit grosser Einfachheit auf rein synthetischem Wege beweist.

Zu \scn{Jacobi}'s wichtigsten Untersuchungen gehören diejenigen über die analytische Mechanik. \scn{Hamilton} hatte die interessante Entdeckung gemacht, dass die Integration der Differentialgleichungen der Mechanik sich immer auf die Lösung von zwei simultanen partiellen Differentialgleichungen zurückführen lässt, aber diese Entdeckung war, wie merkwürdig sie auch erscheinen musste, völlig unfruchtbar geblieben, bis \scn{Jacobi} sie von einer unnöthigen Complication befreite, indem er zeigte, dass die zu findende Lösung nur einer der beiden partiellen Differentialgleichungen zu genügen braucht. Indem er vermittelst der so vereinfachten Theorie, um nur eine der zahlreichen Anwendungen anzuführen, das noch ungelöste Problem behandelte, die geodätische Linie auf dem ungleichaxigen Ellipsoid zu bestimmen, gelang es ihm, mit Hülfe eines analytischen Instruments, welches sich schon früher in seinen Händen als sehr wirksam gezeigt hatte und jetzt unter dem Namen der elliptischen Coordinaten allgemein bekannt ist, die partielle Differentialgleichung zu integriren, und so die Gleichung der geodätischen Linie in Form einer Relation zwischen zwei \scn{Abel}'schen Integralen darzustellen. Diese \scn{Jacobi}'sche Entdeckung ist die Grundlage eines der schönsten Kapitel der höheren Geometrie geworden, welches deutsche, französische und englische Mathematiker wetteifernd ausgebildet haben.

Durch den oben erwähnten Zusammenhang zwischen einem Systeme von gewöhnlichen Differentialgleichungen und \emph{einer} partiellen Differentialgleichung wurde er, die Sache in umgekehrter Ordnung betrachtend, zur Theorie der partiellen Differentialgleichungen zurückgeführt, mit welcher er sich schon in einer seiner frühesten Abhandlungen über die \scn{Pfaff}'sche Methode beschäftigt hatte, und gelangte jetzt zu dem Resultate, dass von der ganzen Reihe von Systemen, deren successive Integration \scn{Pfaff} fordert, die Behandlung des ersten alle übrigen überflüssig macht, dass also schon der erste Schritt der früheren Methode vollständig zum Ziele führt.

\DWPage{II}{245}Einen ähnlichen Charakter hat die Vervollkommnung, welche die Variationsrechnung \scn{Jacobi} verdankt. Während zur Existenz eines Maximums oder Minimums das Verschwinden der ersten Variation \emph{nothwendig} ist, so ist diese Bedingung allein nicht \emph{ausreichend} und erst die Beschaffenheit der zweiten Variation entscheidet, ob ein Maximum oder ein Minimum oder keines von beiden stattfindet. Zufolge der Theorie, wie sie \scn{Jacobi} vorfand, waren nach den Integrationen, die durch das Verschwinden der ersten Variation gefordert werden, neue Integrationen zu leisten, um die zweite Variation zu discutiren; \scn{Jacobi} zeigte, dass die ersteren die letzteren involviren, so dass also auch hier die vollständige Lösung der Aufgabe bereits mit der Vollendung des ersten Schrittes gegeben ist.

Wenn es die immer mehr hervortretende Tendenz der neueren Analysis ist, Gedanken an die Stelle der Rechnung zu setzen, so giebt es doch gewisse Gebiete, in denen die Rechnung ihr Recht behält. \scn{Jacobi}, der jene Tendenz so wesentlich gefördert hat, leistete vermöge seiner Meisterschaft in der Technik auch in diesen Gebieten Bewundernswürdiges. Dahin gehören seine Abhandlungen über die Transformation homogener Functionen des zweiten Grades, über Elimination, über die simultanen Werthe, welche einer Anzahl von algebraischen Gleichungen genügen, über die Umkehrung der Reihen, und über die Theorie der Determinanten. In dem letztgenannten Kapitel verdankt man ihm eine ausgebildete Theorie der von ihm mit dem Namen der Functional-Determinanten bezeichneten Ausdrücke. Indem er die Analogie dieser Ausdrücke mit den Differentialquotienten weit verfolgte, gelangte er zu einem allgemeinen Principe, welches er das Princip des letzten Multiplicators nannte, und welches bei fast allen in den Anwendungen vorkommenden Integrationsproblemen die letzte Integration zu bewerkstelligen das Mittel giebt, indem es den dazu erforderlichen integrirenden Factor \emph{a priori} angiebt.

Der Einfluss, welchen \scn{Jacobi} auf die Fortschritte der Wissenschaft geübt hat, würde nur unvollständig hervortreten, wenn ich nicht seiner Thätigkeit als öffentlicher Lehrer Erwähnung thäte. Es war nicht seine Sache, Fertiges und Ueberliefertes von neuem zu überliefern, seine Vorlesungen bewegten sich sämmtlich ausserhalb des Gebietes der Lehrbücher, und umfassten nur diejenigen Theile der Wissenschaft, in denen er selbst schaffend aufgetreten war, und das hiess bei ihm, sie boten die reichste Fülle der Abwechselung. Seine Vorträge zeichneten sich nicht durch diejenige Deutlichkeit aus, \DWPage{II}{246}welche auch der geistigen Armuth oft zu Theil wird, sondern durch eine Klarheit höherer Art. Er suchte vor allem die leitenden Gedanken, welche jeder Theorie zu Grunde liegen, darzustellen, und indem er alles, was den Schein der Künstlichkeit an sich trug, entfernte, entwickelte sich die Lösung der Probleme so naturgemäss vor seinen Zuhörern, dass diese Aehnliches schaffen zu können die Hoffnung fassen konnten. Wie er die schwierigsten Gegenstände zu behandeln wusste, konnte er seine Zuhörer mit Recht durch die Versicherung ermuthigen, dass sie in seinen Vorlesungen sich nur ganz einfache Gedanken anzueignen haben würden.

Der Erfolg einer so ungewöhnlichen Lehrart, wie ich sie eben geschildert habe und wie sie nur einem schöpferischen Geiste zu Gebote steht, war wahrhaft ausserordentlich. Wenn jetzt in Deutschland die Kenntniss der Methoden der Analysis in einem Grade verbreitet ist wie zu keiner früheren Zeit, wenn zahlreiche jüngere Mathematiker die Wissenschaft nach allen Richtungen erweitern und bereichern: so hat \scn{Jacobi} an einer so erfreulichen Erscheinung den wesentlichsten Antheil. Fast alle sind seine Schüler gewesen, selten ist ein aufkeimendes Talent seiner Aufmerksamkeit entgangen, keinem, sobald er es erkannt, hat sein fördernder Rath, seine aufmunternde Theilnahme gefehlt.

Ich habe mich eben bemüht, \scn{Jacobi} als Erfinder und in seiner Wirksamkeit als Lehrer darzustellen. Soll ich jetzt den Versuch wagen, ihn zu schildern, wie er ausserhalb der wissenschaftlichen Sphäre denen erschien, die den mathematischen Wissenschaften fern stehen, so muss ich es als den Grundzug seines Wesens bezeichnen, dass er ganz in der Welt der Gedanken lebte, und dass in ihm das, wozu es bei den meisten, selbst bedeutenden Menschen eines besonderen Anlaufs bedarf, das Denken zum habituellen Zustande und wie zur zweiten Natur geworden war. Wenn etwas im Leben oder in der Wissenschaft einmal seine Aufmerksamkeit erregt hatte, so ruhte er nicht, bis er es zu eigenen Gedanken verarbeitet hatte, und mit dieser ununterbrochenen geistigen Thätigkeit war in ihm ein so seltenes Gedächtniss vereinigt, dass er alles, womit er sich einmal beschäftigt hatte, sich sogleich vergegenwärtigen und darüber verfügen konnte.

Der unerschöpfliche Vorrath an Wissen und eigenen Gedanken, welcher \scn{Jacobi} jeden Augenblick zu Gebote stand, eine seltene geistige Beweglichkeit, durch die er sich jedem Alter, jeder Fassungskraft anzupassen wusste, \DWPage{II}{247}und eine eigenthümlich humoristische, die Dinge scharf bezeichnende Ausdrucksweise verliehen dem grossen Mathematiker auch im geselligen Verkehr eine ungewöhnliche Bedeutung, die noch durch die Bereitwilligkeit wissenschaftliche Fragen aus dem Stegreif zu behandeln erhöht wurde. Diese Bereitwilligkeit entsprang aus dem innersten Wesen seiner Natur, die in der Ueberwindung von Schwierigkeiten ihre eigentliche Befriedigung fand, und es lag daher für ihn ein ganz besonderer Reiz darin, wissenschaftliche Ergebnisse durch einfache Betrachtungen selbst solchen verständlich zu machen, denen die dazu scheinbar unentbehrlichen Vorkenntnisse fehlten. Nur musste er, um einen solchen Versuch anzustellen, die Ueberzeugung haben, dass die, mit welchen er sich unterhielt, ein wirkliches Interesse an der Sache nahmen. Wo er hingegen gedankenlose Neugier zu bemerken glaubte, oder entschiedene Meinungen mit Selbstgefälligkeit von solchen aussprechen hörte, die sich nie die harte Arbeit des Selbstdenkens zugemuthet hatten, verliess ihn die Geduld, und er machte dann gewöhnlich der Unterhaltung durch eine ironische, nicht selten scharf abweisende Bemerkung ein Ende. Man hat ihm oft vorgeworfen, dass er sich bei solchen Anlässen seiner geistigen Kraft zu sehr bewusst gezeigt habe. Aber die, welche ihn so beurtheilten, würden vielleicht ihre Meinung geändert haben, hätten sie den Preis gekannt, um welchen er das Recht auf ein solches Bewusstsein erlangt hatte. Ein Brief aus dem Jahr 1824, aus einer Zeit also, zu welcher \scn{Jacobi} noch völlig unbekannt war und daher durchaus kein Interesse haben konnte, seine geistigen Kämpfe mit übertriebenen Farben zu schildern, enthält folgende Stelle, die ich als merkwürdigen Beitrag zur Charakteristik des ausserordentlichen Mannes hier wörtlich mittheile. \scn{Jacobi} war damals eben 20 Jahre alt geworden und seit etwa einem Jahre ausschliesslich mit mathematischen Studien beschäftigt.

\quotedblbase{}Es ist eine saure Arbeit, die ich gethan habe, und eine saure Arbeit, in der ich begriffen bin. Nicht Fleiss und Gedächtniss sind es, die hier zum Ziele führen, sie sind hier die untergeordnetsten Diener des sich bewegenden reinen Gedankens. Aber hartnäckiges, hirnzersprengendes Nachdenken erheischt mehr Kraft als der ausdauerndste Fleiss. Wenn ich daher durch stete Uebung dieses Nachdenkens einige Kraft darin gewonnen habe, so glaube man nicht, es sei mir leicht geworden, durch irgend eine glückliche Naturgabe etwa. Saure, saure Arbeit hab' ich zu bestehen, und die Angst des Nachdenkens hat oft mächtig an meiner Gesundheit gerüttelt. Das Bewusstsein \DWPage{II}{248}freilich der erlangten Kraft giebt den schönsten Lohn der Arbeit, so wie wiederum die Ermuthigung fortzufahren und nicht zu erschlaffen. Gedankenlose Menschen, denen jene Arbeit und jenes Bewusstsein also auch ein ganz fremdes ist, suchen diesen Trost, der doch allein machen kann, dass man auf der schwierigen Bahn den Muth nicht sinken lässt, dadurch zu verkümmern, dass sie das Bewusstsein ein eignes, freies zu sein --- denn nur in der Bewegung des Gedankens ist der Mensch frei und bei sich --- unter dem Namen Eigendünkel oder Anmassung gehässig machen. Jeder, der die Idee einer Wissenschaft in sich trägt, kann nicht anders als die Dinge danach abschätzen, wie sich der menschliche Geist in ihnen offenbart: nach diesem grossen Massstab muss ihm daher manches als geringfügig vorkommen, was den anderen ziemlich preiswürdig erscheinen kann. So hat man auch mir oft Anmassung vorgeworfen, oder wie man mich am schönsten gelobt hat, indem man einen Tadel auszusprechen meinte, ich sei stolz gegen alles Niedre und nur demüthig gegen das Höhere. Aber jener unendliche Massstab, den man an die Welt in sich und ausser sich legt, hindert vor aller Ueberschätzung seiner selbst, indem man immer das unendliche Ziel im Auge hat und seine beschränkte Kraft. In jenem Stolze und jener Demuth will ich immer zu beharren streben, ja immer stolzer und immer demüthiger werden\textquotedblleft{}.

Dass es bei \scn{Jacobi} keine blosse Phrase war, wenn er von sich sagt, dass er die Dinge danach abschätze, wie sich der menschliche Geist in ihnen offenbare, und dass er wirklich alles, was die Welt der Gedanken nicht berührte, wenn nicht mit Gleichgültigkeit, doch mit Gleichmuth behandelte, hat er in den schwierigsten Lagen seines Lebens gezeigt. Am bewunderungswürdigsten offenbarte sich dieser wahrhaft philosophische Gleichmuth, als ihn das Unglück traf, sein ganzes von seinem Vater ererbtes Vermögen zu verlieren, ein Verlust, der ihm um so empfindlicher hätte sein können, als er seit zehn Jahren verheirathet, für eine zahlreiche Familie zu sorgen hatte. Wer ihn damals sah, als er herbeigeeilt war, um seiner von ähnlichem Verluste betroffenen Mutter mit Rath und That beizustehen, konnte in seiner Stimmung nicht die geringste Veränderung wahrnehmen. Er sprach mit demselben Interesse wie immer von wissenschaftlichen Dingen und klagte nur darüber, dass die unerwartete Reise ihn aus einer Untersuchung gerissen habe, die ihn gerade lebhaft beschäftigte.

Wie \scn{Jacobi}'s Gedankencultus sich in der Anerkennung von \scn{Abel}'s \DWPage{II}{249}grosser Entdeckung kund gab, habe ich schon früher erwähnt. Einen ähnlichen Sinn zeigte er für alles geistig Bedeutende, und auf ihn findet der Ausspruch eines alten Schriftstellers keine Anwendung, dass die Menschen eigentlich nur das bewundern, was sie selbst vollbringen zu können glauben. Seine Anerkennung umfasste das ganze geistige Gebiet, und in seiner Wissenschaft war \scn{Jacobi}'s Freude über eine fremde Erfindung um so lebhafter, je mehr sich diese durch ihr Gepräge von seinen eigenen Schöpfungen unterschied. Es war eine ihm natürliche Bewegung, in solchem Falle den Ausdruck seines Beifalls durch das Geständniss zu verstärken, dass er \emph{diesen} Gedanken nie gehabt haben würde.

Es bleibt mir nun noch übrig, das was ich oben von \scn{Jacobi}'s äusseren Lebensverhältnissen erwähnt habe, mit wenigen Worten zu vervollständigen.

Als er seine Untersuchungen über die elliptischen Functionen bekannt zu machen anfing, war er noch Privatdocent; die Bewunderung, welche seine Entdeckungen bei allen denen erregten, denen in solchen Dingen ein Urtheil zustand, hatte die Folge, dass er sogleich zum ausserordentlichen und bald darauf zum ordentlichen Professor befördert wurde.

Indem ich von der Aufnahme rede, welche \scn{Abel}'s und \scn{Jacobi}'s Entdeckungen --- denn beider Namen sind hier unzertrennlich --- bei allen Fachgenossen fanden, kann ich nicht umhin des Mannes namentlich zu erwähnen, der durch seine vieljährigen Forschungen ganz besonders berufen war, den unerwarteten Fortschritt nach seiner ganzen Bedeutung zu würdigen. \scn{Legendre}, der seine Zeitgenossen so oft der Theilnahmlosigkeit angeklagt und noch kurz vor jener Zeit das Bedauern ausgesprochen hatte, dass seine Lieblingswissenschaft, von allen anderen verlassen, durch ihn allein erst nach 40jähriger Arbeit, wie er glaubte, zum Abschluss gekommen sei, begrüsste \scn{Abel}'s und \scn{Jacobi}'s Entdeckungen, welche die Theorie weit über die Grenzen hinausführten, die ihm selbst durch die Natur des Gegenstandes gesetzt schienen, mit so warmer, ja enthusiastischer Anerkennung, dass es schwer zu sagen ist, wen eine solche Anerkennung mehr ehrte, die jungen Mathematiker, welchen sie am Eingange ihrer Laufbahn zu Theil ward, oder den edlen Altmeister, der fast am Ziele angelangt sich solcher Gefühlswärme fähig zeigte.

Eine nicht minder ehrenvolle Auszeichnung war es, als bald darauf die Pariser Akademie, obgleich sie keine Preisbewerbung über die Theorie der elliptischen Functionen eröffnet hatte, \scn{Abel}'s und \scn{Jacobi}'s Arbeiten als der \DWPage{II}{250}wichtigsten Entdeckung der Zeit einen ihrer grossen mathematischen Preise zuerkannte und zwischen \scn{Jacobi} und \scn{Abel}'s Erben theilte.

Ich muss mich darauf beschränken, hier die Beweise der Anerkennung, zu erwähnen, welche \scn{Jacobi}'s Eintritt in die wissenschaftliche Laufbahn bezeichneten, die mir gesteckten Grenzen gestatten mir nicht, alle die Auszeichnungen anzuführen, die ihm auch später in so reichem Maasse zu Theil wurden, und deren Erwähnung in einer ausführlichen Biographie nicht fehlen dürfte.

Bald nachdem \scn{Jacobi} im Jahre 1829 seine \quotedblbase{}\emph{Fundamenta nova theoriae functionum ellipticarum}\textquotedblleft{}, die nur einen Theil seiner Untersuchungen über diesen Gegenstand enthalten, veröffentlicht hatte, machte er die erste grössere Reise ins Ausland, schlug den Weg über Göttingen ein, um \scn{Gauss} persönlich kennen zu lernen, und wandte sich dann nach Paris, wo er mehrere Monate sich aufhielt und wo damals ausser \scn{Legendre}, mit dem er seit längerer Zeit in naher brieflicher Verbindung stand, und für den er immer eine grosse Pietät bewahrt hat, noch \scn{Fourier}, \scn{Poisson} und andere hervorragende Mathematiker, die \scn{Jacobi} überlebt haben, vereinigt waren.

Eine zweite Reise ins Ausland unternahm \scn{Jacobi}, der seit 1831 mit einer Frau von hervorragender Geistesbildung verheirathet war, erst wieder im Jahre 1842 in Gesellschaft seiner Frau. Die Veranlassung zu dieser Reise war für ihn zu ehrenvoll, als dass ich sie unerwähnt lassen könnte. Dem erleuchteten Staatsmanne, welcher damals an der Spitze der Verwaltung in der Provinz Preussen stand, schien es im Interesse der Wissenschaft wünschenswerth, dass \scn{Bessel} und \scn{Jacobi} einmal der schon oft an sie ergangenen Aufforderung zur Theilnahme an der jährlich in England stattfindenden Gelehrtenversammlung Folge leisteten, und er stellte daher bei dem Könige den Antrag auf Bewilligung der Kosten zu einer solchen Reise, welchem Antrage Seine Majestät mit Königlicher Munificenz zu willfahren geruhte.

Bald nach seiner Rückkehr von dieser Reise zeigten sich bei \scn{Jacobi} die Symptome einer leider unheilbaren Krankheit. Er schwebte längere Zeit in der grössten Gefahr, und als diese endlich für den Augenblick beseitigt war, erklärten seine Aerzte zu seiner Kräftigung einen längeren Aufenthalt in einem südlichen Klima für nothwendig. Diese ärztliche Erklärung setzte \scn{Jacobi} in nicht geringe Verlegenheit, aber diese Verlegenheit war nicht von langer Dauer, denn die Lage der Sache war nicht sobald durch unsern Collegen \DWPage{II}{251}\scn{Alexander von Humboldt}, dessen gewichtige Vermittelung nirgends fehlt, wo es die Ehre der Wissenschaft und das Wohl ihrer Vertreter gilt, zur Kenntniss Seiner Majestät des Königs gelangt, als durch einen neuen Akt Königlicher Grossmuth eine ansehnliche Summe zu einer Reise nach Italien angewiesen wurde.

Das milde Klima von Rom, wo \scn{Jacobi} den Winter zubrachte, wirkte so wohlthätig auf ihn, dass die, welche ihn dort sahen, weit entfernt, in ihm einen Reconvalescenten zu erkennen, über seine wahrhaft ausserordentliche Thätigkeit erstaunen mussten. Er schrieb nicht nur während der fünf Monate seines dortigen Aufenthaltes ausser mehreren kleineren Aufsätzen, welche in einer wissenschaftlichen Zeitschrift in Rom selbst erschienen, eine wichtige sehr umfangreiche für das \scn{Crelle}'sche Journal bestimmte Abhandlung, sondern unternahm auch die Vergleichung der im Vatikan aufbewahrten Handschriften des \scn{Diophantus}, mit welchem er sich seit längerer Zeit angelegentlich beschäftigt hatte.

In sein Vaterland zurückgekehrt, wurde er von Königsberg nach Berlin versetzt, wo das wenigstens relativ mildere Klima seine Gesundheit weniger zu bedrohen schien. Ohne hier der Universität anzugehören, hatte er nur die Verpflichtung Vorlesungen zu halten, so weit es mit der Schonung, deren sein Gesundheitszustand so sehr bedurfte, verträglich sein würde. Seine schriftstellerische Thätigkeit während seines hiesigen Aufenthaltes stand gegen die der besten Königsberger Zeit kaum zurück, wie es die hier in etwa sechs Jahren geschriebenen Abhandlungen bezeugen, welche zwei starke Quartbände füllen.

Zu Anfang des Jahres 1851 hatte er einen Anfall der Grippe zu bestehen; da er sich jedoch schnell erholte und wieder mit grossem Eifer zu arbeiten anfing, so durften seine Freunde sich der Hoffnung überlassen, dass er ihnen und der Wissenschaft noch lange erhalten bleiben würde, als er plötzlich am 11ten Februar von neuem erkrankte. Sein Zustand erregte sogleich die grössten Besorgnisse, und als man nach einigen Tagen erkannte, dass er von den Blattern ergriffen sei, die auf dem durch das alte Uebel unterwühlten Boden den bösartigsten Charakter zeigten, schwand jede Hoffnung. Den 18ten Februar Abends 11 Uhr acht Tage nach seiner Erkrankung erlag er ohne Kampf.

\scn{Jacobi}'s wissenschaftliche Laufbahn umfasst gerade ein Vierteljahrhundert, also einen weit kürzeren Zeitraum als die der meisten früheren Mathe\DWPage{II}{252}matiker ersten Ranges, und kaum die Hälfte der Zeit, über welche sich \scn{Euler}'s Wirksamkeit erstreckt hat, mit dem er wie durch Vielseitigkeit und Fruchtbarkeit, so auch darin die grösste Aehnlichkeit hat, dass ihm alle Hülfsmittel der Wissenschaft immer gegenwärtig waren und jeden Augenblick zu Gebote standen.

Der Tod, welcher ihn so früh und so plötzlich im Besitze seiner vollen Kraft von der Arbeit hinweggenommen, hat der Wissenschaft die grossen Bereicherungen nicht gegönnt, die sie von \scn{Jacobi}'s nie ermüdender Thätigkeit noch erwarten durfte. Indem ich dies ausspreche, thue ich es nicht nur in der Voraussetzung, dass in einem solchen Geiste die schöpferische Kraft nur mit der physischen zugleich erlöschen konnte, ich habe auch eine Reihe von fast vollendeten Arbeiten vor Augen, an die er selbst in kurzer Zeit --- vielleicht während des Druckes, wie er es in der letzten Zeit so gern that --- die letzte Hand hätte legen können, und die jetzt durch seine Freunde als Bruchstücke, in unvollkommener Form ans Licht treten müssen. Noch während seiner Krankheit, kaum vier Tage vor seinem Tode, beklagte er das Missgeschick, welches über vielen seiner grösseren Arbeiten gewaltet habe, die Krankheit oder häusliches Unglück unterbrochen habe. \quotedblbase{}Wenn ich dann\textquotedblleft{}, setzte er wehmüthig hinzu, \quotedblbase{}später an die Arbeit zurückkehrte, habe ich lieber etwas Neues anfangen als Untersuchungen wieder aufnehmen wollen, die so traurige Erinnerungen in mir erweckten. Aber ich sehe ein, dass ich nicht länger zögern darf, jene älteren Arbeiten, denen ich einen so grossen Theil meiner besten Kraft gewidmet habe, der Oeffentlichkeit zu übergeben, wenn sie noch erfolgreich in den Gang der Wissenschaft eingreifen sollen. Glücklicher Weise bedarf es dazu nur sehr kurzer Zeit, die mir ja hoffentlich nicht fehlen wird.\textquotedblleft{}
\DWRule

\DWHyph{german}%
\DWItemTitle{23_monatsberichte}{XXIII}{253}{Auszüge aus den Monatsberichten der Akademie der Wissenschaften zu Berlin.}{}{Auszüge aus den Monatsberichten der Akademie}

\DWRule[0.14\linewidth]

\Needspace{14\baselineskip}
\begin{center}
  {\large\bfseries Ueber die Darstellung beliebiger Functionen\\
  durch bestimmte Integrale in specieller Anwendung\\
  auf die Function $P_n$, welche bei der Attraction der Sphäroide\\
  vorkommt.\par}
  \vspace{0.35em}
  {\small (Monatsbericht 1837 S.~79.)\footnotemark\par}
\end{center}
\footnotetext{Nur der Titel; vergl.\ Band~I dieser Ausgabe von G.~Lejeune Dirichlet's Werken S.~285 u.~fgde.\Sig{F.}}

\DWRule

\Needspace{14\baselineskip}
\begin{center}
  {\large\bfseries Ueber einige Aufgaben,\\
  welche die Bestimmung einer unbekannten Function\\
  unter dem Integralzeichen erfordern.\par}
  \vspace{0.35em}
  {\small (Monatsbericht 1843 S.~152.)\footnotemark\par}
\end{center}
\footnotetext{Nur der Titel.\Sig{F.}}

\DWRule

\Needspace{14\baselineskip}
\begin{center}
  \DWPage{II}{254}{\large\bfseries Bemerkungen zu Kummer's Beweis des Fermat'schen Satzes,\\
  die Unmöglichkeit von $x^\lambda - y^\lambda = z^\lambda$ für eine unendliche Anzahl\\
  von Primzahlen $\lambda$ betreffend.\par}
  \vspace{0.35em}
  {\small (Monatsbericht 1847 S.~139--141.)\par}
\end{center}
\DWRule[0.14\linewidth]

Was die zweite der beiden Voraussetzungen betrifft, welche dem scharfsinnigen Beweise des Herrn \scn{Kummer} zu Grunde liegen, so lässt sich deren Richtigkeit für jeden besonderen Werth von $\lambda$ mit Hülfe der allgemeinen Theorie der complexen Einheiten prüfen, über welche im Märzbericht von 1846 einige Andeutungen gegeben worden sind, und welche in einem der nächsten Hefte des \scn{Crelle}'schen Journales bekannt gemacht werden wird\footnote{Die Abhandlung ist erschienen in Bd.~40 des Journals S.~130--138.\Sig{F.}}. Nach der erwähnten Theorie lässt sich nämlich für jedes $\lambda$ der allgemeine Ausdruck aller aus $\lambda^{\mathit{ten}}$ Wurzeln der Einheit zusammengesetzten complexen Einheiten aufstellen, und die Bildung dieses Ausdruckes bietet keine andere Schwierigkeit dar als die einer mit wachsendem $\lambda$ rasch an Complication zunehmenden numerischen Rechnung. Ist dieser Ausdruck, der $\frac{\lambda-3}{2}$ zu unbestimmten Potenzen erhobene Fundamentaleinheiten enthält, bekannt, so lässt sich ohne grosse Mühe bald entscheiden, ob die in der Voraussetzung~(B.) ausgesprochene Bedingung erfüllt ist, d.~h.\ ob der Ausdruck nur dann nach dem Modul $\lambda$ einer reellen Zahl congruent werden kann, wenn alle Exponenten durch $\lambda$ aufgehen.

Die Voraussetzung~(A.) bezieht sich auf eine Theorie, welche mit der der quadratischen Formen die grösste Analogie hat. Wie nämlich nicht jede Zahl $m$, für welche die Congruenz
\[
  \xi^2 \equiv D \Dmod{m}
\]
möglich ist, immer in der Form $x^2 - Dy^2$ enthalten ist, sondern im allgemeinen eine beschränkte Anzahl wesentlich verschiedener quadratischer Formen existirt, durch welche sämmtliche Zahlen $m$ dargestellt werden können, so finden ähnliche Beziehungen zwischen höheren Congruenzen und ihnen entsprechenden höheren Formen Statt. Betrachtet man z.~B.\ die Congruenz
\[
  \frac{\xi^\lambda - 1}{\xi - 1} \equiv 0 \Dmod{m},
\]
hinsichtlich welcher schon \scn{Euler} die Moduln $m$, für welche sie möglich ist, \DWPage{II}{255}vollständig bestimmt hat, so sind auch diese Zahlen $m$ nicht immer von der Form
\[
  \varphi(\alpha)\varphi(\alpha^2)\ldots\varphi(\alpha^{\lambda-1}),
\]
wo
\[
  \varphi(\alpha) = x_0 + \alpha x_1 + \alpha^2 x_2 + \cdots + \alpha^{\lambda-2} x_{\lambda-2}
\]
und $x_0, x_1, \ldots, x_{\lambda-2}$ unbestimmte ganze Zahlen bezeichnen, aber es existiren immer Formen in endlicher Anzahl, welche wie die vorige in lineare Factoren zerlegt werden können, und mit dieser vereinigt alle Zahlen $m$ ausdrücken, für welche die \scn{Euler}'sche Congruenz auflösbar ist. Nachdem die Darstellbarkeit aller Einheiten durch $\frac{\lambda-3}{2}$ Fundamentaleinheiten erkannt worden war, was hier das Analogon von der allgemeinen Lösung der \scn{Fermat}'schen Gleichung
\[
  x^2 - Dy^2 = 1
\]
ist, lag der Versuch nahe, die Analogie zwischen den quadratischen und diesen höheren Formen weiter zu verfolgen und namentlich die Anzahl der letzteren durch ähnliche Mittel zu bestimmen, durch welche dieselbe Frage in der Theorie der quadratischen Formen früher erledigt worden war. Diese Untersuchung, auf welche sich Herr \scn{Kummer} im Eingange seiner Mittheilung bezieht, ist denn auch vor etwa drei Jahren mit Hülfe eines neuen Princips, dessen es bei der Ermittelung der Formenzahl für den zweiten Grad nicht bedurft hatte, glücklich zu Ende und zu einem Resultate geführt worden, welches durch seine Form merkwürdig scheint und so einfach ist, als man es bei einer Frage, die Formen aller Grade umfasst, nur immer erwarten konnte. Der von mir für die Anzahl der Formen $(\lambda-1)$-ten Grades gefundene Ausdruck, welcher, wie die Analogie mit den quadratischen Formen vorhersehen liess, die oben erwähnten $\frac{\lambda-3}{2}$ Fundamentaleinheiten enthält, giebt, sobald diese bekannt sind, das Mittel, durch eine ziemlich einfache numerische Rechnung die Voraussetzung~(A.) zu prüfen. Ob es aber möglich sein werde, aus der Art, wie die Fundamentaleinheiten in den Ausdruck für die Formenzahl eingehen, etwas Allgemeines über den Zusammenhang der beiden Voraussetzungen abzuleiten und die von Herrn \scn{Kummer} am Ende seines Briefes ausgesprochene Vermuthung zu prüfen, dass die erste Voraussetzung die zweite immer involvire, darüber wage ich für jetzt nicht zu entscheiden. Eine solche Entscheidung wird nur das Ergebniss einer sorgfältigen aus dem eben besprochenen Gesichtspunkte vorzunehmenden Discussion des Ausdruckes für die Formenzahl sein können.

\DWRule

\Needspace{14\baselineskip}
\begin{center}
  \DWPage{II}{256}{\large\bfseries Bericht über Ehrenzeller's Auflösung numerischer Gleichungen\\
  durch Reihen.\par}
  \vspace{0.35em}
  {\small (Monatsbericht 18.~Februar 1850 S.~36.)\par}
\end{center}
\DWRule[0.14\linewidth]

Herr \scn{Dirichlet} erstattete Bericht über das der Klasse zugewiesene Schreiben des Herrn \scn{Ehrenzeller} (St.~Gallen d.~21.~12) eine Auflösung numerischer Gleichungen durch Reihen enthaltend. Das Verfahren ist übereinstimmend mit der Erweiterung der \scn{Newton}schen Approximationsmethode auf das Glied der zweiten Ordnung bei der Entwickelung nach dem \scn{Taylor}schen Lehrsatze und kann sonach nicht auf Neuheit Anspruch machen.

\DWRule

\Needspace{14\baselineskip}
\begin{center}
  {\large\bfseries Ueber eine neue Ableitung von zwei arithmetischen Sätzen\\
  aus einer gemeinschaftlichen Quelle.\par}
  \vspace{0.35em}
  {\small (Monatsbericht 1853 S.~300.)\footnotemark\par}
\end{center}
\footnotetext{Nur der Titel.\Sig{F.}}

\DWRule

\DWHyph{german}%
\DWDivTitle{div2}{257}{II. Abtheilung,}{%
  {\footnotesize ENTHALTEND}\\[0.9em]%
  NACHGELASSENE ARBEITEN.%
}

\DWHyph{german}%
\DWItemTitle{24_biquad_zwei}{XXIV}{259}{Über den biquadratischen Charakter der Zahl \quotedblbase{}Zwei\textquotedblleft{}.}{Von G.~Lejeune Dirichlet.\\ (Aus einem Briefe Dirichlet's an Herrn Stern zu Göttingen, Crelle's Journal für die reine und angewandte Mathematik, Bd.~57 S.~187--188.)}{Ueber den biquadratischen Charakter der Zahl Zwei}

\DWPage{II}{261}Es sei $p$ eine Primzahl der Form $4n+1$ und
\[
  p = a^2 + b^2,
\]
wo $a$ ungerade. Aus dieser Gleichung und der daraus folgenden
\[
  2p = (a+b)^2 + (a-b)^2
\]
ergiebt sich sogleich mit Anwendung des verallgemeinerten Symbols von \scn{Legendre}
\[
  \Dleg{p}{a} = 1,\qquad \Dleg{2p}{a+b} = 1
\]
oder
\[
  \Dleg{p}{a+b} = \Dleg{2}{a+b},
\]
und dann nach bekannten Sätzen:
\[
  \Dleg{a}{p} = 1,\qquad \Dleg{a+b}{p} = (-1)^{\frac{1}{8}[(a+b)^2 - 1]}
\]
oder, was dasselbe ist:
\[
  a^{\frac{1}{2}(p-1)} \equiv 1,\qquad (a+b)^{\frac{1}{2}(p-1)} \equiv (-1)^{\frac{1}{8}[(a+b)^2 - 1]} \Dmod{p}.
\]
Andererseits erhält man aus:
\[
  (a+b)^2 = a^2 + b^2 + 2ab \equiv 2ab \Dmod{p}
\]
durch Erhebung zur Potenz $\frac{1}{4}(p-1)$:
\[
  (a+b)^{\frac{1}{2}(p-1)} \equiv 2^{\frac{1}{4}(p-1)} a^{\frac{1}{4}(p-1)} \pdot b^{\frac{1}{4}(p-1)} \Dmod{p}
\]
oder, wenn man
\[
  b \equiv af
\]
setzt und die beiden letzten Congruenzen berücksichtigt:
\[
  (-1)^{\frac{1}{8}[(a+b)^2 - 1]} = (-1)^{\frac{1}{8}(p-1+2ab)} \equiv 2^{\frac{1}{4}(p-1)} \pdot f^{\frac{1}{4}(p-1)} \Dmod{p}.
\]
\DWPage{II}{262}Nun ist, weil
\[
  a^2 + b^2 = p,\qquad b^2 \equiv a^2 f^2,
\]
also
\[
  f^2 \equiv -1 \Dmod{p},
\]
\[
  (f^2)^{\frac{1}{8}(p-1+2ab)} = f^{\frac{1}{4}(p-1)} \pdot f^{\frac{1}{2}ab} \equiv 2^{\frac{1}{4}(p-1)} \pdot f^{\frac{1}{4}(p-1)} \Dmod{p}
\]
oder, wenn man mit $f^{\frac{1}{4}(p-1)}$ dividirt,
\[
  2^{\frac{1}{4}(p-1)} \equiv f^{\frac{1}{2}ab} \Dmod{p},
\]
welches Resultat in das von \scn{Gauss} im \S~24 seiner \quotedblbase{}\emph{theoria residuorum biquadraticorum}\textquotedblleft{} gegebene übergeht, wenn man mit $a^{\frac{1}{2}ab}$ multiplicirt und für $af$ wieder $b$ einführt.

\medskip
\noindent\hspace*{2em}Göttingen, den 21.~Januar 1857.

\DWRule

\DWHyph{german}%
\DWItemTitle{25_hydro}{XXV}{263}{Untersuchungen über ein Problem der Hydrodynamik.}{Von G.~Lejeune Dirichlet. Aus dessen Nachlass hergestellt von R.~Dedekind.\\ Aus dem achten Bande der Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen.}{Untersuchungen über ein Problem der Hydrodynamik}

\par\Needspace{7\baselineskip}%
\DWPage{II}{265}\DWSection{Vorwort.}

Ueber die Vollendung und Herausgabe dieser Abhandlung, welche nach dem letzten Willen des Verfassers mir übertragen worden ist, sind einige Bemerkungen vorauszuschicken. Das hier behandelte hydrodynamische Problem, dessen Lösung aus dem Winter 1856--57 stammt, wurde in kurzen Zügen zuerst am Schlusse der Vorlesungen über partielle Differentialgleichungen im Juli 1857 vorgetragen, und gleichzeitig wurde das Hauptresultat der ganzen Untersuchung in den Nachrichten von der Königl.\ Gesellschaft der Wissenschaften\footnote{S.~217 des II.~Bandes dieser Ausgabe von G.~Lejeune Dirichlet's Werken.\Sig{F.}} durch eine kurze Anzeige veröffentlicht. Die vollständige Darstellung verzögerte sich aber, theils durch den Wunsch des Verfassers, den Gegenstand in seinen Einzelheiten noch mehr zu durchforschen, theils durch die Beschäftigung mit anderen Arbeiten, bis die plötzliche Krankheit und der zu frühe Tod die Vollendung unmöglich machten. Unter den hinterlassenen Papieren, die sich auf diesen Gegenstand beziehen, und die am 21.~Juli 1859 in meine Hände gelangten, fand sich zunächst ein so sorgfältig ausgeführtes Manuscript, dass es ohne die geringste Aenderung dem Druck übergeben werden konnte; nur ist es sehr zu beklagen, dass auch in diesem Bruchstück die Einleitung, welche der Erörterung einiger allgemeiner Eigenschaften der hydrodynamischen Grundgleichungen gewidmet war, unvollendet geblieben ist. Ausser diesem Manuscript, welches in der folgenden Anordnung bis gegen den Schluss des \S~3 reicht, fand sich eine grosse Menge einzelner Papiere, mit flüchtig hingeworfenen Formeln ohne Text, deren Bedeutung aber leicht zu erkennen war. Zum grössten Theil waren es Wiederholungen des schon Dargestellten, und nur selten ergab sich aus ihnen ein Anhaltspunkt für die weitere Ausführung. Indessen fiel es mit \DWPage{II}{266}Hülfe dieser Papiere nicht schwer, die sieben Integralgleichungen erster Ordnung aufzufinden, welche in der vorläufigen Anzeige der Abhandlung erwähnt sind; sie finden sich in \S~5 der folgenden Darstellung. Ausserdem wiesen zahlreiche Stellen auf den in \S~8 behandelten Fall hin, wenn auch nirgends sich eine Discussion vorfand; ich habe ihn (in \S~6) mit dem anderen in \S~7 untersuchten zu verbinden gesucht, der seiner Einfachheit halber auch in der schon erwähnten vorläufigen Anzeige mitgetheilt ist. Ferner gaben, wie aus den sämmtlich von mir hinzugefügten Anmerkungen zu sehen ist, manche Stellen des erwähnten Manuscriptes Veranlassung zur Ausführung mehr mühsamer als schwieriger Rechnungen, die, weil sie für künftige Arbeiten wohl nützlich sein können, ihren Resultaten nach in die Abhandlung aufgenommen sind und so den \S~4 bilden. Nachdem ich sie einmal abgeleitet hatte, dienten sie mir bei einigen weiteren Untersuchungen, deren Ergebnisse, so weit sie bis jetzt gelungen sind, ich in dem Schlussparagraphen mittheilen zu dürfen glaubte. Ich verhehle mir nicht, dass trotz aller auf die Arbeit gewendeten Sorgfalt und Liebe, Manches vollständiger und besser hätte ausgeführt werden können; allein ich wollte die Herausgabe nicht noch länger verzögern, um so weniger, da ich vertrauen darf, dass man dieses letzte Werk des grossen Denkers, dem es nicht vergönnt war selbst die Meisterhand an die Darstellung zu legen, auch in der unvollkommenen Form würdigen wird.

\medskip
\noindent\hspace*{2em}Zürich, 10.~November 1859.

\begin{flushright}
R.~\scn{Dedekind}.
\end{flushright}

\bigskip

\DWPage{II}{267}Bei der Begründung der allgemeinen Gleichungen, durch welche die Bewegung flüssiger Körper bestimmt wird, kann man von zwei verschiedenen Gesichtspunkten ausgehen. Nach der einen Auffassung des Gegenstandes stellt man sich die Aufgabe, für eine beliebige Stelle $(x, y, z)$ und eine beliebige Zeit $t$ den Zustand der bewegten Masse, d.~h.\ die Dichtigkeit, den Druck und die drei Componenten der Geschwindigkeit auszumitteln und diese fünf Grössen als Functionen der vier Veränderlichen $x, y, z, t$ zu bestimmen. Dem eben erwähnten Gesichtspunkt entsprechen die Grundgleichungen der Hydrodynamik, welche man in allen Lehrbüchern findet, und welche \scn{Euler} zuerst aufgestellt hat\footnote{Principes généraux du mouvement des fluides (Histoire de l'Acad.\ de Berlin, Année 1755).}. Diese \scn{Euler}'schen Gleichungen liegen auch einer grossen Abhandlung zu Grunde, welche \scn{Lagrange} mehr als zwanzig Jahre später in derselben akademischen Sammlung\footnote{Mémoire sur la Théorie du mouvement des fluides (Nouveaux Mémoires de l'Acad.\ de Berlin, Année 1781).} veröffentlicht hat, und aus welcher er später mit einigen Zusätzen den Abschnitt seiner \emph{Mécanique analytique} gebildet hat, welcher der Hydrodynamik gewidmet ist. Der wichtigste dieser Zusätze beginnt den erwähnten Abschnitt und betrifft eine von der \scn{Euler}'schen wesentlich verschiedene Behandlung des Gegenstandes; \scn{Lagrange} geht nämlich darauf aus, die Bewegung jedes Elementes der Flüssigkeit zu verfolgen, d.~h.\ die Coordinaten $x, y, z$, den Druck und die Dichtigkeit dieses Elementes durch seine anfänglichen Coordinaten $a, b, c$ und die seit dem Anfang der Bewegung verflossene Zeit $t$ zu bestimmen\footnote{Diese Darstellung der historischen Entwickelung der Grundlagen der Hydrodynamik bedarf einer Berichtigung. Es hat \scn{Euler} ausser der im Texte erwähnten Behandlung des Gegenstandes, auch die andere Behandlung, die Coordinaten eines Elementes der Flüssigkeit, so wie den Druck und die Dichtigkeit desselben durch seine anfänglichen Coordinaten und die seit dem Anfange der Bewegung verflossene Zeit zu bestimmen, in den \emph{Novi Commentarii Academiae Petropolitanae t.~14 pro anno 1759\Sic{29} pars prior p.~358 sqq.} entwickelt. Diese letztere Arbeit \scn{Euler}'s ist ebenso wenig wie die aus der \emph{Histoire de l'Académie de Berlin} 1755 von \scn{Lagrange} in seinem hier erwähnten \emph{Mémoire sur la théorie du mouvement des fluides} citirt worden. Auch in den ersten Ausgaben der \emph{Mécanique analytique} von \scn{Lagrange} vermissen wir diese Citate. Erst in der dritten von Herrn \scn{Bertrand} besorgten Ausgabe t.~II Paris 1855 p.~249 findet sich die Abh.\ von \scn{Euler} aus der \emph{Histoire de l'Acad.\ de Berlin} 1755 (vgl.\ daselbst eine Note des Herrn \scn{Bertrand}) citirt, aber auch dort ist die Abhandlung aus den \emph{Commentarii Academiae Petropolitanae} nicht erwähnt. Die richtigen historischen Angaben über die Grundlagen der Hydrodynamik finden sich schon in einer Anmerkung zu \scn{Hattendorff}'s Ausgabe der Vorlesungen \scn{Riemann}'s über partielle Differentialgleichungen (1869) S.~314.\Sig{F.}}. Merkwürdiger Weise macht jedoch \scn{Lagrange} von den diesem Gesichtspunkt entsprechenden Gleichungen gar keinen \DWPage{II}{268}Gebrauch; nachdem er nämlich bemerkt hat, dass sie etwas complicirt seien, formt er seine Gleichungen in die \scn{Euler}'schen um, und fügt dann hinzu, dass die letzteren wegen ihrer grösseren Einfachheit zur Lösung besonderer Aufgaben vorzugsweise geeignet seien. Ich muss jedoch gestehen, dass mir der Vorzug, welchen \scn{Lagrange} den \scn{Euler}'schen Gleichungen vor den seinigen einräumt, durchaus nicht begründet scheint, indem jene eine Eigenthümlichkeit darbieten, von welcher die letzteren frei sind, und durch welche die einfachere Form mehr als aufgewogen wird.

Die Eigenthümlichkeit, von welcher ich rede, und die \scn{Lagrange} völlig übersehen zu haben scheint, besteht darin, dass die Coordinaten $x, y, z$ nicht unabhängige Variable im eigentlichen Sinne des Wortes sind, da die Ausdehnung, in welcher sie gelten, die des Raumes ist, welchen die bewegte Masse jeden Augenblick einnimmt, und folglich durch die ganze vorangegangene Bewegung bestimmt wird. Es ist aus diesem Umstande leicht ersichtlich, in welche Schwierigkeiten die Anwendung der \scn{Euler}'schen Gleichungen auf besondere Probleme verwickeln muss, da wir jetzt wissen, was freilich zur Zeit des Erscheinens der \emph{Mécanique analytique} noch nicht erkannt war, ein wie wesentliches Element für die Bestimmung von Functionen mehrerer Veränderlichen, welche durch partielle Differentialgleichungen und andere der besonderen Frage angehörige Bedingungen definirt werden, der Umfang bildet, welcher diesen Veränderlichen zukommt. Der Vorzug der \scn{Euler}'schen Form scheint auf den Fall beschränkt, wo die flüssige Masse im Laufe der Bewegung dieselbe äussere Gestalt behält, auf welchen Fall übrigens auch der leicht zurückgeführt wird, wo sich ein fester Körper in einer unendlichen Flüssigkeit bewegt.

Dass die erwähnte Eigenthümlichkeit der von \scn{Euler} gegebenen Gleichungen \scn{Lagrange} entgangen ist, hat einige Unrichtigkeiten zur Folge gehabt, von welchen ich die wesentlichste hier erwähnen zu müssen glaube, da sie in alle Lehrbücher übergegangen ist, und wissenschaftliche Irrthümer um so schwerer verschwinden, je grösser die Autorität ist, unter deren Schutz sie stehen. Schon \scn{Euler} hatte in der oben citirten Abhandlung bemerkt, dass seine Grundgleichungen sich sehr vereinfachen und auf eine zurückkommen, wenn für die ganze Dauer der Bewegung sowohl die drei Componenten der Geschwindigkeit als die der beschleunigenden Kraft die nach den drei Coordinaten genommenen partiellen Differentialquotienten derselben Function dieser Coordinaten sind, und diese Bemerkung ist von \scn{Lagrange} durch den wichtigen Zusatz vervollständigt \DWPage{II}{269}worden, dass die eben ausgesprochene Voraussetzung immer für die Componenten der Geschwindigkeit von selbst stattfindet, wenn sie nur für den Anfang der Bewegung gilt und überdies die Componenten der Kraft zu jeder Zeit dieselbe Bedingung erfüllen\footnote{Hier bricht leider das Manuscript vollständig ab, und es war nirgends eine Andeutung über die weitere Ausführung zu finden; doch ist wohl kaum zu zweifeln, dass die beabsichtigte Berichtigung in Folgendem bestehen sollte. Wenn man diejenige Function, deren partielle Derivirte die Componenten der wirkenden Kraft liefern, durch partielle Differentiationen aus den drei ersten der von \scn{Lagrange} gegebenen Grundgleichungen eliminirt, so erhält man drei Resultate, welche eine unmittelbare Integration in Bezug auf die Zeit gestatten; bezeichnet man mit $\mathfrak{A}$, $\mathfrak{B}$, $\mathfrak{C}$ die drei Integrationsconstanten, welche also nur noch von $a, b, c$ abhängen können, so ergeben sich mit Hülfe der vierten \scn{Lagrange}'schen Gleichung, welche die Incompressibilität der Flüssigkeit ausdrückt, leicht die drei folgenden Gleichungen
\begin{align*}
\frac{dv}{dz} - \frac{dw}{dy} &= \mathfrak{A}\frac{dx}{da} + \mathfrak{B}\frac{dx}{db} + \mathfrak{C}\frac{dx}{dc},\\
\frac{dw}{dx} - \frac{du}{dz} &= \mathfrak{A}\frac{dy}{da} + \mathfrak{B}\frac{dy}{db} + \mathfrak{C}\frac{dy}{dc},\\
\frac{du}{dy} - \frac{dv}{dx} &= \mathfrak{A}\frac{dz}{da} + \mathfrak{B}\frac{dz}{db} + \mathfrak{C}\frac{dz}{dc},
\end{align*}
in welchen $u, v, w$ die nach den Axen der $x, y, z$ genommenen Componenten der Geschwindigkeit bedeuten. Aus diesen Gleichungen folgt, dass, wenn für ein bestimmtes Element $(a, b, c)$ der flüssigen Masse die Werthe der drei zur Linken stehenden Differenzen anfänglich verschwinden, dasselbe während der ganzen Dauer der Bewegung für das nämliche Massenelement $(a, b, c)$ gelten wird. Ist daher ursprünglich in einem von flüssiger Masse erfüllten Raume --- denn nur in einem solchen kommt den Zeichen $u, v, w$ eine wirkliche Bedeutung zu --- der Ausdruck $u\,dx + v\,dy + w\,dz$ ein vollständiges Differential, so wird dasselbe auch zu jeder späteren Zeit für denjenigen Raum gelten, welcher augenblicklich die nämlichen Elemente der flüssigen Masse enthält. Es haftet daher diese Eigenthümlichkeit der Bewegung nicht sowohl, wie \scn{Lagrange} zu beweisen glaubte, an dem absoluten Raume, als vielmehr an der Masse.~--- Die weitere Untersuchung der Bedeutung der drei Integralgleichungen gehört nicht hierher.}.

\par\Needspace{7\baselineskip}%
\DWSection{\S~1.}

Die Grundgleichungen der Hydrodynamik in der Form, welche \scn{Lagrange} denselben gegeben hat, sind die folgenden, wenn wir uns auf den Fall der Homogeneität beschränken und die Dichtigkeit der Einheit gleich setzen:
\begin{equation*}
\tag{1}
\left\{
\begin{aligned}
\left(\frac{d^2 x}{dt^2} - X\right)\frac{dx}{da}
  + \left(\frac{d^2 y}{dt^2} - Y\right)\frac{dy}{da}
  + \left(\frac{d^2 z}{dt^2} - Z\right)\frac{dz}{da}
  + \frac{dp}{da} &= 0,\\[4pt]
\left(\frac{d^2 x}{dt^2} - X\right)\frac{dx}{db}
  + \left(\frac{d^2 y}{dt^2} - Y\right)\frac{dy}{db}
  + \left(\frac{d^2 z}{dt^2} - Z\right)\frac{dz}{db}
  + \frac{dp}{db} &= 0,\\[4pt]
\left(\frac{d^2 x}{dt^2} - X\right)\frac{dx}{dc}
  + \left(\frac{d^2 y}{dt^2} - Y\right)\frac{dy}{dc}
  + \left(\frac{d^2 z}{dt^2} - Z\right)\frac{dz}{dc}
  + \frac{dp}{dc} &= 0,\\[4pt]
\boldsymbol{\varSigma} \pm \frac{dx}{da}\,\frac{dy}{db}\,\frac{dz}{dc} &= 1.
\end{aligned}
\right.
\end{equation*}

In diesen Gleichungen sind $a, b, c$ die anfänglichen Coordinaten eines beliebigen Elementes, so dass also der unveränderliche Umfang dieses Systemes von drei Variablen durch die ursprüngliche Gestalt der Flüssigkeit bestimmt wird, $x, y, z$ bezeichnen für die Zeit $t$ die Coordinaten desselben Elementes, \DWPage{II}{270}$p$ den Druck, welchen dasselbe erleidet, und $X, Y, Z$ endlich sind die Componenten der auf das Element wirkenden beschleunigenden Kraft. Was die letzte Gleichung betrifft, welche die Incompressibilität der Flüssigkeit ausdrückt, so hat das Summenzeichen in derselben nach der üblichen Bezeichnung die Bedeutung einer Determinante. Wir werden einen Fall behandeln, in welchem die beschleunigende Kraft von der Anziehung der gesammten Masse herrührt und die Elementaranziehung dem Quadrat der Entfernung umgekehrt proportional ist. Bezeichnet daher $V$ zur Zeit $t$ das Potential der Flüssigkeit für den inneren Punkt $(x, y, z)$, so dass also $V$ eine Function von $x, y, z$ und $t$ ist, und bezeichnet ferner $\varepsilon$ die Constante, welche die Anziehung zwischen zwei Masseneinheiten in der Einheit der Entfernung ausdrückt, so ist
\[
X = \varepsilon\frac{dV}{dx}, \qquad Y = \varepsilon\frac{dV}{dy}, \qquad Z = \varepsilon\frac{dV}{dz}.
\]
Durch Substitution dieser Ausdrücke nehmen die drei ersten Gleichungen folgende Gestalt an
\begin{equation*}
\tag{2}
\left\{
\begin{aligned}
\frac{d^2 x}{dt^2}\,\frac{dx}{da} + \frac{d^2 y}{dt^2}\,\frac{dy}{da} + \frac{d^2 z}{dt^2}\,\frac{dz}{da} - \varepsilon\frac{dV}{da} + \frac{dp}{da} &= 0,\\[4pt]
\frac{d^2 x}{dt^2}\,\frac{dx}{db} + \frac{d^2 y}{dt^2}\,\frac{dy}{db} + \frac{d^2 z}{dt^2}\,\frac{dz}{db} - \varepsilon\frac{dV}{db} + \frac{dp}{db} &= 0,\\[4pt]
\frac{d^2 x}{dt^2}\,\frac{dx}{dc} + \frac{d^2 y}{dt^2}\,\frac{dy}{dc} + \frac{d^2 z}{dt^2}\,\frac{dz}{dc} - \varepsilon\frac{dV}{dc} + \frac{dp}{dc} &= 0.
\end{aligned}
\right.
\end{equation*}

Unsere Untersuchung ist auf die Voraussetzung beschränkt, dass die zu bestimmenden Functionen $x, y, z$ der vier unabhängigen Variablen $a, b, c, t$ die drei ersten derselben nur linear enthalten, und wir bemerken sogleich, dass wir überall in der Folge unter einem linearen Ausdruck einen solchen verstehen werden, der kein von den Variablen unabhängiges Glied enthält. Wir haben also:
\begin{equation*}
\tag{3}
\left\{
\begin{aligned}
x &= la + mb + nc,\\
y &= l'a + m'b + n'c,\\
z &= l''a + m''b + n''c,
\end{aligned}
\right.
\end{equation*}
wo die Coefficienten $l, m$ etc.\ nur von der Zeit $t$ abhängig sind und in Folge der Incompressibilität folgende Gleichung befriedigen müssen
\[
\theta = \boldsymbol{\varSigma} \pm lm'n'' = 1.
\]

\DWPage{II}{271}Für $t = 0$ fallen $x, y, z$ mit $a, b, c$ zusammen, so dass also $l = m' = n'' = 1$, während die sechs übrigen dieser Grössen verschwinden. Differentiirt man obige Gleichungen nach $t$, so erhält man für die Componenten $u, v, w$ der Geschwindigkeit
\begin{equation*}
\tag{3\textsuperscript{a}}
\left\{
\begin{aligned}
u &= \frac{dx}{dt} = \frac{dl}{dt}\,a + \frac{dm}{dt}\,b + \frac{dn}{dt}\,c,\\[4pt]
v &= \frac{dy}{dt} = \frac{dl'}{dt}\,a + \frac{dm'}{dt}\,b + \frac{dn'}{dt}\,c,\\[4pt]
w &= \frac{dz}{dt} = \frac{dl''}{dt}\,a + \frac{dm''}{dt}\,b + \frac{dn''}{dt}\,c.
\end{aligned}
\right.
\end{equation*}
Die anfänglichen Werthe der Grössen
\begin{equation*}
\tag{4}
\left\{
\begin{array}{ccc}
\dfrac{dl}{dt}, & \dfrac{dm}{dt}, & \dfrac{dn}{dt}\\[8pt]
\dfrac{dl'}{dt}, & \dfrac{dm'}{dt}, & \dfrac{dn'}{dt}\\[8pt]
\dfrac{dl''}{dt}, & \dfrac{dm''}{dt}, & \dfrac{dn''}{dt}
\end{array}
\right.
\end{equation*}
sind nicht ganz willkürlich, sondern es findet zwischen denselben die Bedingungsgleichung
\[
\left(\frac{dl}{dt}\right)_0 + \left(\frac{dm'}{dt}\right)_0 + \left(\frac{dn''}{dt}\right)_0 = 0
\]
statt, welche man erhält, wenn man $\frac{d\theta}{dt}$ bildet und dann $t = 0$ setzt.

Wir wollen nun zeigen, dass unsere Ausdrücke, in denen neun unbekannte Functionen der Zeit $t$ vorkommen, die Bewegung einer flüssigen Masse darstellen, deren Elemente sich nach dem Gesetze der Natur anziehen, wenn die Masse ursprünglich die Gestalt eines Ellipsoides hat, die anfängliche Bewegung den Gleichungen (3\textsuperscript{a}), welche acht willkürliche Constanten enthalten, gemäss ist und endlich an der Oberfläche ein constanter oder nur von der Zeit abhängiger Druck stattfindet. Lässt man den Anfangspunkt der Coordinaten mit dem Mittelpunkt, die Axen der $x, y, z$ oder $a, b, c$ mit den Hauptaxen des Ellipsoides zusammenfallen, so hat die Gleichung der anfänglichen Oberfläche die Form
\begin{equation*}
\tag{5}
\frac{a^2}{A^2} + \frac{b^2}{B^2} + \frac{c^2}{C^2} = 1.
\end{equation*}

Ehe wir weiter gehen, ist zu bemerken, dass unsere Ausdrücke (3) und (4) \DWPage{II}{272}die bei der Begründung der Gleichungen (1) vorausgesetzte Continuitätsbedingung erfüllen, welche wesentlich darin besteht, dass die Punkte, welche anfänglich eine geschlossene Fläche bilden, auch zu jeder späteren Zeit eine solche bilden, und dass jeder ursprünglich innerhalb oder ausserhalb dieser Fläche liegende Punkt eine ähnliche Lage in Bezug auf die neue Fläche einnimmt. Es ist dies eine Folge daraus, dass zu jedem System bestimmter und endlicher Werthe $a, b, c$ ein eben solches System von Werthen $x, y, z$ und wegen $\theta = 1$ auch umgekehrt gehört.

Löst man die Gleichungen (3) nach $a, b, c$ auf, so erhält man
\begin{equation*}
\tag{6}
\left\{
\begin{aligned}
a &= \lambda x + \lambda' y + \lambda'' z,\\
b &= \mu x + \mu' y + \mu'' z,\\
c &= \nu x + \nu' y + \nu'' z,
\end{aligned}
\right.
\end{equation*}
wo $\lambda, \lambda'$ etc.\ wegen $\theta = 1$ Ausdrücke ohne Nenner und die sogenannten aus den neun Grössen $l, m$ etc.\ gebildeten partiellen Determinanten sind, so dass also z.~B.\ $\lambda = m'n'' - m''n'$. Setzt man die Werthe $a, b, c$ in obige Gleichung ein, so erhält man zur Bestimmung der Oberfläche zur Zeit $t$
\begin{equation*}
\tag{7}
\frac{1}{A^2}(\lambda x + \lambda' y + \lambda'' z)^2
  + \frac{1}{B^2}(\mu x + \mu' y + \mu'' z)^2
  + \frac{1}{C^2}(\nu x + \nu' y + \nu'' z)^2 = 1,
\end{equation*}
so dass also bei einer durch die Gleichungen (3) bestimmten Bewegung die anfänglich ellipsoidisch vorausgesetzte Oberfläche auch zu jeder späteren Zeit die Gestalt eines mit dem ursprünglichen concentrischen Ellipsoides hat. Man kann noch hinzufügen, dass Punkte, welche anfänglich ein mit der Oberfläche concentrisches, ähnliches und ähnlich liegendes Ellipsoid bilden, zu jeder anderen Zeit in ähnlicher Beziehung zu der jedesmaligen Oberfläche stehen werden. Es soll nun gezeigt werden, dass die Ausdrücke (3) den Gleichungen (2) genügen, wenn die darin enthaltenen Functionen der Zeit, $l, m$ etc.\ gehörig gewählt werden. Hierzu ist zunächst erforderlich, dass das Potential $V$ der von dem Ellipsoid (7) begrenzten Masse für einen inneren Punkt $(x, y, z)$ bestimmt und dann durch $a, b, c$ ausgedrückt werde. Nach einem bekannten Satze ist das Potential eines auf seine Hauptaxen bezogenen Ellipsoides für einen inneren Punkt ein viergliedriger Ausdruck, der ausser einem constanten Theile drei den Quadraten der Coordinaten proportionale Glieder enthält. Um das Potential für unser Ellipsoid (7), welches nicht auf seine Hauptaxen bezogen ist, zu erhalten, müsste man also durch Auflösung einer cubischen Gleichung zu diesen \DWPage{II}{273}übergehen und dann das für das neue Coordinatensystem geltende Potential durch $x, y, z$ ausdrücken. Bei der eben angedeuteten etwas umständlichen Rechnung stellt sich heraus, dass das Resultat nur symmetrische Verbindungen der Wurzeln der cubischen Gleichung enthält und also ohne Lösung dieser Gleichung aufgestellt werden kann. Man gelangt zu demselben Ergebniss auf weit kürzerem Wege, wenn man sich zur Auffindung des Potentials der Methode des discontinuirlichen Factors bedient, welche unmittelbar auf ein Ellipsoid angewandt werden kann, welches auf beliebige Axen bezogen ist\footnote{Ueber eine neue Methode zur Bestimmung vielfacher Integrale (Abhandlungen der Akademie der Wissenschaften zu Berlin; 1839)\footnotemark.~--- Unter den hinterlassenen Papieren fand sich die folgende vereinzelte Bemerkung: ,,Als einmal zwischen \scn{Jacobi} und mir die Rede von der Attraction der Ellipsoide war, mit welchem Problem der grosse Mathematiker sich früher sehr angelegentlich beschäftigt hatte, erwähnte er eines Umstandes, der ihn sehr überrascht hatte, des Umstandes nämlich, dass die Bestimmung der auf einen äusseren Punkt ausgeübten Anziehung auch dann nur die Lösung einer einzigen cubischen Gleichung erfordere, wenn das Ellipsoid nicht auf seine Hauptaxen bezogen sei, und legte mir die Frage vor, wie sich die Methode des discontinuirlichen Factors in dieser Beziehung verhalte. Ich konnte sogleich antworten, dass sich bei Anwendung der eben erwähnten Methode dieselbe Erscheinung zeige, und \scn{Jacobi}'s Bemerkung zugleich durch die Angabe vervollständigen, dass sich für einen inneren Punkt gar keine cubische Gleichung einstelle.\textquotedblleft{} --- Vergl.\ die erste Anmerkung zu \S~4.}\footnotetext{S.~393--410 des I.~Bandes dieser Ausgabe von G.~Lejeune Dirichlet's Werken.\Sig{F.}}. Da jedoch der sehr complicirte Ausdruck, welchen man durch die eine oder die andere der angegebenen Verfahrungsarten erhält, zu unserem Zwecke entbehrlich ist, so wollen wir uns bei der Ableitung desselben nicht aufhalten\footnote{Es erschien zweckmässig, die hier und im Folgenden angedeutete, durchaus nicht schwierige Rechnung wirklich auszuführen; die Resultate findet man weiter unten im \S~4.}. Es genügt für uns zu bemerken, dass das durch $x, y, z$ ausgedrückte Potential offenbar ausser einem constanten, den Werth desselben im Mittelpunkt darstellenden Bestandtheil eine vollständige homogene Function des zweiten Grades von $x, y, z$ enthält. Dieselbe Form wird das Potential in Bezug auf $a, b, c$ darbieten, wenn man für $x, y, z$ die Ausdrücke (3) einsetzt. Es ist also
\[
V = H - La^2 - Mb^2 - Nc^2 - 2L'bc - 2M'ca - 2N'ab,
\]
wo $L, M, \ldots, N'$ sehr zusammengesetzte, elliptische Integrale enthaltende Functionen von $l, m, \ldots, n''$ bezeichnen. Da hiernach $\frac{dV}{da}$, $\frac{dV}{db}$, $\frac{dV}{dc}$ die Variablen $a, b, c$ nur linear enthalten, und dasselbe von den drei ersten Gliedern in jeder der Gleichungen (2) gilt, so werden diese Gleichungen unabhängig von $a, b, c$ nur bestehen können, wenn der Druck ausser einem von $a, b, c$ unabhängigen Bestandtheil nur Glieder zweiter Ordnung enthält. Da wir nun andererseits voraussetzen, dass dieser Druck an der ganzen Oberfläche zu derselben Zeit \DWPage{II}{274}denselben bloss von dieser abhängigen Werth $P$ hat, so muss $p$ offenbar die Form
\[
p = P + \sigma\left(1 - \frac{a^2}{A^2} - \frac{b^2}{B^2} - \frac{c^2}{C^2}\right)
\]
haben, wo $\sigma$ eine nur mit $t$ veränderliche Grösse bezeichnet. Setzt man alle im Vorhergehenden erhaltenen Ausdrücke in die Gleichungen (2) ein, so zerfällt jede derselben in drei neue Gleichungen, indem die mit $a, b, c$ multiplicirten Glieder besonders verschwinden müssen. Man hat also zur Bestimmung der 10 Functionen der Zeit, $l, m, \ldots, n''$, $\sigma$ die folgenden Gleichungen, welche in gleicher Anzahl sind
\begin{equation*}
\tag{$a$}
\left\{
\begin{aligned}
l\frac{d^2 l}{dt^2} + l'\frac{d^2 l'}{dt^2} + l''\frac{d^2 l''}{dt^2} &= -2L\varepsilon + \frac{2\sigma}{A^2},\\[3pt]
m\frac{d^2 m}{dt^2} + m'\frac{d^2 m'}{dt^2} + m''\frac{d^2 m''}{dt^2} &= -2M\varepsilon + \frac{2\sigma}{B^2},\\[3pt]
n\frac{d^2 n}{dt^2} + n'\frac{d^2 n'}{dt^2} + n''\frac{d^2 n''}{dt^2} &= -2N\varepsilon + \frac{2\sigma}{C^2},\\[3pt]
m\frac{d^2 n}{dt^2} + m'\frac{d^2 n'}{dt^2} + m''\frac{d^2 n''}{dt^2} &= -2L'\varepsilon,\\[3pt]
n\frac{d^2 m}{dt^2} + n'\frac{d^2 m'}{dt^2} + n''\frac{d^2 m''}{dt^2} &= -2L'\varepsilon,\\[3pt]
n\frac{d^2 l}{dt^2} + n'\frac{d^2 l'}{dt^2} + n''\frac{d^2 l''}{dt^2} &= -2M'\varepsilon,\\[3pt]
l\frac{d^2 n}{dt^2} + l'\frac{d^2 n'}{dt^2} + l''\frac{d^2 n''}{dt^2} &= -2M'\varepsilon,\\[3pt]
l\frac{d^2 m}{dt^2} + l'\frac{d^2 m'}{dt^2} + l''\frac{d^2 m''}{dt^2} &= -2N'\varepsilon,\\[3pt]
m\frac{d^2 l}{dt^2} + m'\frac{d^2 l'}{dt^2} + m''\frac{d^2 l''}{dt^2} &= -2N'\varepsilon,\\[3pt]
\boldsymbol{\varSigma} \pm lm'n'' &= 1.
\end{aligned}
\right.
\end{equation*}
Es ist leicht, die Unbekannte $\sigma$ zu eliminiren, indem man aus den drei ersten dieser Gleichungen eine Doppelgleichung bildet; der grösseren Symmetrie halber wollen wir jedoch die Gleichungen in unveränderter Form beibehalten.

\par\Needspace{7\baselineskip}%
\DWSection{\S~2.}

Obgleich das eben aufgestellte System allen Bedingungen der Aufgabe genügt und ebensoviel Gleichungen als Unbekannte enthält, so reicht, streng genommen, dieser doppelte Umstand nicht aus, um die Möglichkeit der oben \DWPage{II}{275}angedeuteten Bewegung zu zeigen.  Es ist vielmehr noch nachzuweisen, dass unsere Gleichungen ausreichen, um aus den anfänglichen Werthen der Grössen $l, m, \ldots, n''$ und ihrer Derivirten $\frac{dl}{dt}, \ldots, \frac{dn''}{dt}$, für welche anfänglichen Werthe die obigen Bedingungen gelten, die Werthe der Grössen $l, m, \ldots, n''$ für eine beliebige Zeit $t$ ableiten zu können.  Es kommt dieser Nachweis offenbar darauf hinaus, zu zeigen, dass, wenn für eine beliebige Zeit die Werthe von $l, m, \ldots, n''$ und ihren ersten Derivirten als endlich und völlig bekannt vorausgesetzt werden, aus unseren Gleichungen die Werthe der zweiten Derivirten $\frac{d^2l}{dt^2}, \frac{d^2m}{dt^2}, \ldots, \frac{d^2n''}{dt^2}$ für dieselbe Zeit abgeleitet werden können.  Es wird genügen, die hier erforderliche Rechnung, welche durchaus keine Schwierigkeit darbietet, mit wenigen Worten anzudeuten.  Löst man die drei der Gleichungen $(a)$, welche $\frac{d^2l}{dt^2}, \frac{d^2l'}{dt^2}, \frac{d^2l''}{dt^2}$ enthalten, nach diesen Grössen auf und verfährt ebenso in Bezug auf die sechs übrigen, so erhält man für jede der neun zweiten Derivirten einen Ausdruck der Form $e\sigma + f$, wo $e$ und $f$ wegen $\theta = 1$ ohne Nenner sind und völlig bestimmte endliche Werthe haben, so dass alles darauf hinauskommt sich zu überzeugen, dass $\sigma$ einen bestimmten endlichen Werth hat.  Dieser Werth aber ergiebt sich aus einer Gleichung der Form $e'\sigma + f' = 0$, welche man erhält, wenn man die eben erwähnten Ausdrücke in die Gleichung $\frac{d^2\theta}{dt^2} = 0$ setzt, und in welcher von $e'$ und $f'$ dasselbe gilt, was vorhin in Bezug auf $e$ und $f$ bemerkt wurde, und $e'$ als eine Summe von Quadraten, die nicht gleichzeitig verschwinden können, von Null verschieden sein wird\footnote{Das ausgeführte Resultat dieser Rechnung findet man in \S~4.}.

Es ist übrigens hinsichtlich der Bewegung, welche durch unsere Gleichungen definirt wird, eine wesentliche Bemerkung zu machen, welche den jeden Augenblick an der Oberfläche ausgeübten Druck betrifft.  Dieser Druck muss in gewissen Fällen eine bestimmte Grenze übersteigen, wenn die Bewegung physisch möglich sein soll, es sei denn, dass man unter einer incompressiblen Flüssigkeit eine solche verstehen wollte, die, wie sie jeder Zusammendrückung, so auch jeder sie zur Trennung sollicitirenden Kraft widersteht.  Nimmt man diese letztere Fähigkeit, wie gewöhnlich, nicht in die Definition auf, so ist es für die Darstellbarkeit der Bewegung durch die \DWPage{II}{276}hydrodynamischen Gleichungen erforderlich, dass der Druck in der bewegten Masse nie negativ werde.  Da nun in unserem Falle
\[
p = P + \sigma\left(1 - \frac{a^2}{A^2} - \frac{b^2}{B^2} - \frac{c^2}{C^2}\right),
\]
und der eingeklammerte Ausdruck innerhalb der Masse alle Werthe zwischen $0$ und $1$ annimmt, so besteht für den Fall, wo die Grösse $\sigma$, die im Allgemeinen nur durch die Integration unserer Differentialgleichungen bestimmt werden kann, zu irgend einer Zeit einen negativen Werth erhält, die Bedingung, dass $P$ nicht unter dem absoluten Werthe von $\sigma$ liege.  Nur wenn $\sigma$ nie negativ wird, bleibt $P$ unbeschränkt und kann die durch unsere Gleichungen definirte Bewegung im leeren Raume und ohne äusseren Druck stattfinden.

Nur der anfängliche d.\,h.\ $t = 0$ entsprechende Werth von $\sigma$ lässt sich ohne Integration bestimmen.  Setzt man $t = 0$ in der Gleichung $\frac{d^2\theta}{dt^2} = 0$, so erhält man
\[
\frac{d^2l}{dt^2} + \frac{d^2m'}{dt^2} + \frac{d^2n''}{dt^2}
= \left\{
\begin{aligned}
&- 2\frac{dm'}{dt}\frac{dn''}{dt} - 2\frac{dn''}{dt}\frac{dl}{dt} - 2\frac{dl}{dt}\frac{dm'}{dt}\\
&+ 2\frac{dm''}{dt}\frac{dn'}{dt} + 2\frac{dn}{dt}\frac{dl''}{dt} + 2\frac{dl'}{dt}\frac{dm}{dt}
\end{aligned}
\right\}.
\]
Den drei ersten Gliedern der zweiten Seite kann man die Form geben
\[
\left(\frac{dl}{dt}\right)^2 + \left(\frac{dm'}{dt}\right)^2 + \left(\frac{dn''}{dt}\right)^2
- \left(\frac{dl}{dt} + \frac{dm'}{dt} + \frac{dn''}{dt}\right)^2,
\]
wo das letzte Quadrat nach der schon früher bemerkten Bedingungsgleichung verschwindet.  Andererseits ergiebt sich, immer unter der Voraussetzung $t = 0$, durch Addition der drei ersten der Gleichungen $(a)$,
\[
\frac{d^2l}{dt^2} + \frac{d^2m'}{dt^2} + \frac{d^2n''}{dt^2}
= -2(L + M + N)\varepsilon + 2\left(\frac{1}{A^2} + \frac{1}{B^2} + \frac{1}{C^2}\right)\sigma,
\]
und da zu Anfang $x, y, z$ mit $a, b, c$ zusammenfallen, so hat $V$ die Form
\[
V = H - Lx^2 - My^2 - Nz^2,
\]
so dass also nach einem bekannten Satze
\[
4\pi = -\frac{d^2V}{dx^2} - \frac{d^2V}{dy^2} - \frac{d^2V}{dz^2} = 2(L + M + N).
\]
\DWPage{II}{277}Hiernach wird unsere obige Gleichung
\begin{align*}
\left(\frac{1}{A^2} + \frac{1}{B^2} + \frac{1}{C^2}\right)\sigma
&= 2\pi\varepsilon + \frac{1}{2}\left[\left(\frac{dl}{dt}\right)^2 + \left(\frac{dm'}{dt}\right)^2 + \left(\frac{dn''}{dt}\right)^2\right]\\
&\quad + \frac{dm''}{dt}\frac{dn'}{dt} + \frac{dn}{dt}\frac{dl''}{dt} + \frac{dl'}{dt}\frac{dm}{dt}.
\end{align*}
Sind nun z.\,B.\ diejenigen der anfänglichen Werthe $(4)$, welche sich ausserhalb der Diagonale befinden und zu dieser eine symmetrische Lage einnehmen, einander gleich, so ist der anfängliche Werth von $\sigma$ positiv, und wir werden weiter unten sehen, dass in diesem besonderen Falle dasselbe für die ganze Dauer der Bewegung stattfindet\footnote{Den Beweis dieser Behauptung findet man in \S~5.}.

\par\Needspace{7\baselineskip}%
\DWSection{\S~3.}

Um von der im \S~1 betrachteten Bewegung eine einfache Anschauung zu gewinnen, ist es zweckmässig, die durch lineare Ausdrücke dargestellte momentane Bewegung in zwei einfachere zu zerlegen.  Wir bemerken jedoch, dass diese Zerlegung nur den eben angegebenen Zweck hat und für die vollständige Behandlung des Problems keinen wesentlichen Nutzen gewährt, da die beiden Theilbewegungen sich im Allgemeinen nicht für die ganze Dauer der Bewegung getrennt bestimmen lassen, und bemerken ferner, dass einige der in diesem Paragraphen gebrauchten Zeichen eine von der denselben in der übrigen Abhandlung beigelegten abweichende Bedeutung haben.  Substituirt man in den obigen Ausdrücken von $u, v, w$ für $a, b, c$ die Werthe $(6)$, so erhalten die Componenten die Form
\begin{equation*}
\left\{
\begin{aligned}
u &= gx + hy + kz,\\
v &= g'x + h'y + k'z,\\
w &= g''x + h''y + k''z,
\end{aligned}
\right.
\tag{1}
\end{equation*}
wo $g, h$ etc.\ einfache Verbindungen von den selbst durch $l, m$ etc.\ ausgedrückten Grössen $\lambda, \mu$ etc.\ und den Grössen $(4)$ sind, und man überzeugt sich leicht, dass in Folge der oben bemerkten Bedingungsgleichung immer die Relation
\[
g + h' + k'' = 0
\]
stattfindet\footnote{Die Werthe der Coefficienten $g, h, \ldots, k''$ sind in \S~4 angegeben.}.

Nun lässt sich die augenblickliche Bewegung eines Systems, bei welcher \DWPage{II}{278}wie hier die Componenten $u, v, w$ der Geschwindigkeit eines beliebigen den Coordinaten $x, y, z$ entsprechenden Punktes lineare Functionen dieser Coordinaten sind, immer, auch abgesehen von der in unserem Falle stattfindenden Relation zwischen den drei Coefficienten $g, h', k''$, in zwei einfachere Bewegungen zerlegen.  Die eine dieser Theilbewegungen ist von solcher Beschaffenheit, dass, wenn das System auf drei gehörig gewählte neue Axen der $\xi, \eta, \zeta$ bezogen wird, die diesen parallelen Componenten $p, q, r$ der Geschwindigkeit die einfache Gestalt
\begin{equation*}
p = a\xi, \quad q = b\eta, \quad r = c\zeta
\tag{2}
\end{equation*}
annehmen, wogegen die andere Theilbewegung in einer blossen Rotation besteht, bei welcher das System sich wie ein fester Körper um eine durch den Anfangspunkt gehende Axe dreht.  Um sich von der Möglichkeit einer solchen Zerlegung zu überzeugen, ist zunächst zu untersuchen, wie sich die Componenten $u_1, v_1, w_1$ der durch die Gleichungen $(2)$ ausgedrückten Bewegung darstellen, wenn man diese Bewegung auf drei ganz beliebige Axen der $x, y, z$ bezieht.  Setzt man zu diesem Zwecke unter Anwendung der üblichen Bezeichnung für die von den Axen gebildeten Winkel
\begin{alignat*}{3}
\cos x\xi &= \alpha, &\qquad \cos x\eta &= \beta, &\qquad \cos x\zeta &= \gamma,\\
\cos y\xi &= \alpha', &\qquad \cos y\eta &= \beta', &\qquad \cos y\zeta &= \gamma',\\
\cos z\xi &= \alpha'', &\qquad \cos z\eta &= \beta'', &\qquad \cos z\zeta &= \gamma'',
\end{alignat*}
so hat man nach den bekannten Sätzen
\begin{alignat*}{2}
u_1 &= \alpha p + \beta q + \gamma r, &\qquad \xi &= \alpha x + \alpha' y + \alpha'' z,\\
v_1 &= \alpha' p + \beta' q + \gamma' r, &\qquad \eta &= \beta x + \beta' y + \beta'' z,\\
w_1 &= \alpha'' p + \beta'' q + \gamma'' r, &\qquad \zeta &= \gamma x + \gamma' y + \gamma'' z.
\end{alignat*}
Werden die obigen Werthe von $p, q, r$ in den drei ersten Gleichungen und dann für $\xi, \eta, \zeta$ ihre durch die drei letzten gegebenen Werthe substituirt, so erhält man
\begin{equation*}
\left\{
\begin{aligned}
u_1 &= lx + n'y + m'z,\\
v_1 &= n'x + my + l'z,\\
w_1 &= m'x + l'y + nz,
\end{aligned}
\right.
\tag{3}
\end{equation*}
wo zur Abkürzung gesetzt ist
\begin{alignat*}{2}
l &= a\alpha^2 + b\beta^2 + c\gamma^2, &\qquad l' &= a\alpha'\alpha'' + b\beta'\beta'' + c\gamma'\gamma'',\\
m &= a\alpha^{\prime 2} + b\beta^{\prime 2} + c\gamma^{\prime 2}, &\qquad m' &= a\alpha''\alpha + b\beta''\beta + c\gamma''\gamma,\\
n &= a\alpha^{\prime\prime 2} + b\beta^{\prime\prime 2} + c\gamma^{\prime\prime 2}, &\qquad n' &= a\alpha\alpha' + b\beta\beta' + c\gamma\gamma'.
\end{alignat*}
\DWPage{II}{279}Man sieht also, dass, wenn die durch $(2)$ bestimmte Bewegung auf ein beliebiges Axensystem bezogen wird, in den Ausdrücken für die Componenten nur sechs verschiedene Coefficienten vorkommen und je zwei derselben, welche in Bezug auf die Diagonale symmetrische Stellen einnehmen, gleich sind.  Es ist nun auch umgekehrt leicht, sich zu überzeugen, dass jede durch lineare Ausdrücke von der eben erwähnten Beschaffenheit definirte Bewegung so auf drei neue Axen der $\xi, \eta, \zeta$ bezogen werden kann, dass die Componenten die obige einfache Form $(2)$ annehmen.  Diese Behauptung rechtfertigt sich sogleich durch den bekannten Satz, nach welchem der Ausdruck
\[
lx^2 + my^2 + nz^2 + 2l'yz + 2m'zx + 2n'xy
\]
durch Einführung anderer Axen auf die Form
\[
a\xi^2 + b\eta^2 + c\zeta^2
\]
gebracht werden kann, da offenbar die zur Erfüllung dieser Forderung zu lösenden Gleichungen mit denjenigen zusammenfallen, auf welche unsere Frage zurückkommt.  Wir können daher dies bekannte Resultat auf unsere Untersuchung anwenden.  Nach diesem Resultate sind $a, b, c$ völlig bestimmt und die drei immer reellen Wurzeln \emph{einer} cubischen Gleichung; von diesen Wurzeln ist eine nach Belieben für $a$, eine zweite für $b$, und die dritte endlich für $c$ zu nehmen, da eine Vertauschung derselben keinen anderen Erfolg hat, als eine entsprechende Aenderung in der Benennung der Axen nach sich zu ziehen.  Sind die Werthe $a, b, c$ ungleich, so ist auch das System der Axen der $\xi, \eta, \zeta$ seiner Lage nach völlig bestimmt.  Etwas anders verhält es sich, wenn zwei der Wurzeln oder alle drei einander gleich sind.  Im ersteren Falle, wenn z.\,B.\ $a$ und $b$ gleich, aber von $c$ verschieden sind, ist nur die Axe der $\zeta$ ihrer Lage nach bestimmt, wogegen für die beiden anderen irgend zwei auf einander und auf jener senkrechte Gerade genommen werden können.  In diesem Falle wird die schon so leicht zu übersehende durch die Gleichungen $(2)$ definirte Bewegung noch anschaulicher, wenn man die beiden ersten Componenten zu einer Geschwindigkeit vereinigt, die der Richtung nach mit dem auf die dritte Axe herabgelassenen Perpendikel $h$ zusammenfällt und den Werth $ah$ hat.  Sind endlich die drei Wurzeln $a, b, c$ alle einander gleich, so bleibt das System der drei rechtwinkligen Axen seiner Lage nach ganz willkürlich, die Geschwindigkeit fällt überall ihrer Richtung nach mit der Entfernung $\varrho$ vom Nullpunkte zusammen und hat den Werth $a\varrho$.

\DWPage{II}{280}Was nun zweitens eine Bewegung betrifft, in welcher das System ohne Aenderung in der relativen Lage seiner Theile um eine durch den Anfangspunkt gehende Axe rotirt, so sind für eine solche Bewegung die Componenten $u_2, v_2, w_2$ der Geschwindigkeit von der Form
\begin{equation*}
u_2 = q'z - r'y, \quad v_2 = r'x - p'z, \quad w_2 = p'y - q'x,
\tag{4}
\end{equation*}
und umgekehrt ist jede durch diese Ausdrücke bestimmte Bewegung eine Rotation der bezeichneten Art.

Hiernach wird also die Richtigkeit der oben ausgesprochenen Behauptung über die Zerlegbarkeit einer durch die Gleichungen $(1)$ dargestellten Bewegung dargethan sein, wenn die neun in den Gleichungen $(3)$ und $(4)$ enthaltenen Coefficienten so gewählt werden können, dass
\[
u = u_1 + u_2, \quad v = v_1 + v_2, \quad w = w_1 + w_2
\]
wird; dass dies aber stets und zwar nur auf eine einzige Weise möglich ist, erhellt unmittelbar aus der Form dieser Forderungen, und es bleibt nur noch zu bemerken, dass in Folge der Relation
\[
g + h' + k'' = 0
\]
der Charakter der ersten der beiden Theilbewegungen in unserem Falle die Beschränkung erleidet, welche durch die Gleichung
\[
a + b + c = 0
\]
ausgedrückt wird und ihren Grund in der Incompressibilität der Flüssigkeit findet.

\par\Needspace{7\baselineskip}%
\DWSection{\S~4.}

Bevor wir weitergehen, wird es zweckmässig sein, die Resultate einiger oben nur angedeuteten Rechnungen hier anzugeben.  Dazu gehört vor allem der Ausdruck des Potentials $V$ eines nicht auf seine Hauptaxen bezogenen durch die Ungleichheit
\[
Sx^2 + S'y^2 + S''z^2 + 2Tyz + 2T'zx + 2T''xy < 1
\]
begrenzten Ellipsoids für irgend einen inneren Punkt $(x, y, z)$.  Bezeichnet man die auf der linken Seite dieser Ungleichheit befindliche ternäre quadratische Form mit $F$, die ihr adjungirte
\begin{multline*}
(S'S'' - T^2)x^2 + (S''S - T^{\prime 2})y^2 + (SS' - T^{\prime\prime 2})z^2 + 2(T'T'' - TS)yz\\
+ 2(T''T - T'S')zx + 2(TT' - T''S'')xy
\end{multline*}
mit $F'$, ferner die positive Quadratwurzel aus der Determinante
\[
Gs^3 + G_1 s^2 + G_2 s + 1
\]
\DWPage{II}{281}der neun Grössen
\[
\begin{array}{rrr}
Ss + 1, & T''s, & T's,\\
T''s, & S's + 1, & Ts,\\
T's, & Ts, & S''s + 1
\end{array}
\]
mit $\varDelta$, so findet man nach jeder der beiden in \S~1 angegebenen Methoden\footnote{Die in der ersten Anmerkung zu \S~1 erwähnte cubische Gleichung in Bezug auf $s$ erhält man, wenn man den eingeklammerten Ausdruck unter dem Integralzeichen $= 0$ setzt.}
\[
V = \pi \int_0^\infty \frac{ds}{\varDelta} \left\{1 - \frac{F - F's + (x^2 + y^2 + z^2)(G_1 s + Gs^2)}{\varDelta^2}\right\}.
\]

In unserem Falle hängen die Coefficienten der beiden Formen $F$ und $F'$ auf folgende Weise von den Functionen $l, m, \ldots, n''$ und den entsprechenden $\lambda, \mu, \ldots, \nu''$ ab:
\begin{alignat*}{2}
S &= \frac{\lambda^2}{A^2} + \frac{\mu^2}{B^2} + \frac{\nu^2}{C^2}; &\qquad
T &= \frac{\lambda'\lambda''}{A^2} + \frac{\mu'\mu''}{B^2} + \frac{\nu'\nu''}{C^2};\\
S' &= \frac{\lambda^{\prime 2}}{A^2} + \frac{\mu^{\prime 2}}{B^2} + \frac{\nu^{\prime 2}}{C^2}; &\qquad
T' &= \frac{\lambda''\lambda}{A^2} + \frac{\mu''\mu}{B^2} + \frac{\nu''\nu}{C^2};\\
S'' &= \frac{\lambda^{\prime\prime 2}}{A^2} + \frac{\mu^{\prime\prime 2}}{B^2} + \frac{\nu^{\prime\prime 2}}{C^2}; &\qquad
T'' &= \frac{\lambda\lambda'}{A^2} + \frac{\mu\mu'}{B^2} + \frac{\nu\nu'}{C^2}
\end{alignat*}
und
\begin{align*}
S'S'' - T^2 &= \frac{A^2 l^2 + B^2 m^2 + C^2 n^2}{A^2 B^2 C^2};\\
S''S - T^{\prime 2} &= \frac{A^2 l^{\prime 2} + B^2 m^{\prime 2} + C^2 n^{\prime 2}}{A^2 B^2 C^2};\\
SS' - T^{\prime\prime 2} &= \frac{A^2 l^{\prime\prime 2} + B^2 m^{\prime\prime 2} + C^2 n^{\prime\prime 2}}{A^2 B^2 C^2};\\[0.4em]
T'T'' - TS &= \frac{A^2 l'l'' + B^2 m'm'' + C^2 n'n''}{A^2 B^2 C^2};\\
T''T - T'S' &= \frac{A^2 l''l + B^2 m''m + C^2 n''n}{A^2 B^2 C^2};\\
TT' - T''S'' &= \frac{A^2 ll' + B^2 mm' + C^2 nn'}{A^2 B^2 C^2}
\end{align*}
und endlich ist
\[
G = \frac{1}{A^2 B^2 C^2}
\]
der Werth der Determinante der neun Grössen
\[
\begin{array}{rrr}
S, & T'', & T',\\
T'', & S', & T,\\
T', & T, & S''.
\end{array}
\]

Um nun die Werthe der in den neun Differentialgleichungen $(a)$ vorkommenden Grössen $L, M, \ldots, N'$ zu bestimmen, hat man in dem eben für $V$ aufgestellten Ausdruck die Coordinaten $x, y, z$ durch ihre Ausdrücke als Functionen \DWPage{II}{282}von $a, b, c$ zu ersetzen; das Resultat dieser Rechnung ist dadurch bemerkenswerth, dass das Potential $V$ die Functionen der Zeit $l, m, \ldots, n''$ nur in den sechs Verbindungen\footnote{Der Umstand, dass hier und im Folgenden der Buchstabe $P$, welcher schon in \S~1 als Zeichen für den auf der Oberfläche stattfindenden Druck gebraucht wurde, eine ganz andere Bedeutung hat, wird kaum zu einer Verwechselung führen können.}
\begin{alignat*}{2}
P &= l^2 + l^{\prime 2} + l^{\prime\prime 2}; &\qquad P' &= mn + m'n' + m''n'';\\
Q &= m^2 + m^{\prime 2} + m^{\prime\prime 2}; &\qquad Q' &= nl + n'l' + n''l'';\\
R &= n^2 + n^{\prime 2} + n^{\prime\prime 2}; &\qquad R' &= lm + l'm' + l''m''
\end{alignat*}
enthält, zwischen welchen ausserdem noch die Determinantengleichung
\[
PQR - PP^{\prime 2} - QQ^{\prime 2} - RR^{\prime 2} + 2P'Q'R' = 1
\]
besteht.  Die gesuchten Werthe sind nämlich die folgenden:
\begin{align*}
L &= \frac{\pi}{A^2}\int_0^\infty \frac{ds}{\varDelta^3}
   + \left(\frac{RP - Q^{\prime 2}}{B^2} + \frac{PQ - R^{\prime 2}}{C^2}\right)\frac{\pi}{A^2}\int_0^\infty \frac{s\,ds}{\varDelta^3}\\
  &\quad + \frac{P\pi}{A^2 B^2 C^2}\int_0^\infty \frac{s^2\,ds}{\varDelta^3},\\
M &= \frac{\pi}{B^2}\int_0^\infty \frac{ds}{\varDelta^3}
   + \left(\frac{PQ - R^{\prime 2}}{C^2} + \frac{QR - P^{\prime 2}}{A^2}\right)\frac{\pi}{B^2}\int_0^\infty \frac{s\,ds}{\varDelta^3}\\
  &\quad + \frac{Q\pi}{A^2 B^2 C^2}\int_0^\infty \frac{s^2\,ds}{\varDelta^3},\\
N &= \frac{\pi}{C^2}\int_0^\infty \frac{ds}{\varDelta^3}
   + \left(\frac{QR - P^{\prime 2}}{A^2} + \frac{RP - Q^{\prime 2}}{B^2}\right)\frac{\pi}{C^2}\int_0^\infty \frac{s\,ds}{\varDelta^3}\\
  &\quad + \frac{R\pi}{A^2 B^2 C^2}\int_0^\infty \frac{s^2\,ds}{\varDelta^3},\\
L' &= -\frac{(Q'R' - P'P)\pi}{B^2 C^2}\int_0^\infty \frac{s\,ds}{\varDelta^3}
    + \frac{P'\pi}{A^2 B^2 C^2}\int_0^\infty \frac{s^2\,ds}{\varDelta^3},\\
M' &= -\frac{(R'P' - Q'Q)\pi}{C^2 A^2}\int_0^\infty \frac{s\,ds}{\varDelta^3}
    + \frac{Q'\pi}{A^2 B^2 C^2}\int_0^\infty \frac{s^2\,ds}{\varDelta^3},\\
N' &= -\frac{(P'Q' - R'R)\pi}{A^2 B^2}\int_0^\infty \frac{s\,ds}{\varDelta^3}
    + \frac{R'\pi}{A^2 B^2 C^2}\int_0^\infty \frac{s^2\,ds}{\varDelta^3},
\end{align*}
und hierin ist $\varDelta$ die positive Quadratwurzel aus der Determinante
\begin{multline*}
\frac{s^3}{A^2 B^2 C^2}
+ \left(\frac{P}{B^2 C^2} + \frac{Q}{C^2 A^2} + \frac{R}{A^2 B^2}\right)s^2\\
+ \left(\frac{QR - P^{\prime 2}}{A^2} + \frac{RP - Q^{\prime 2}}{B^2} + \frac{PQ - R^{\prime 2}}{C^2}\right)s + 1
\end{multline*}
der neun Grössen
\[
\begin{array}{rrr}
P + \dfrac{s}{A^2}, & R', & Q',\\[1.5ex]
R', & Q + \dfrac{s}{B^2}, & P',\\[1.5ex]
Q', & P', & R + \dfrac{s}{C^2}.
\end{array}
\]

\DWPage{II}{283}Mit Hülfe dieser Formeln lässt sich nun auch die in \S~2 angedeutete Rechnung ausführen, welche den Zweck hat, die Function $\sigma$ durch die Grössen $l, m, \ldots, n''$ und deren Derivirte erster Ordnung auszudrücken.  Das Resultat dieser etwas mühsamen, aber durchaus nicht schwierigen Operation ist in der Gleichung
\[
\left(\frac{QR - P^{\prime 2}}{A^2} + \frac{RP - Q^{\prime 2}}{B^2} + \frac{PQ - R^{\prime 2}}{C^2}\right)\sigma
= 2\varepsilon\pi - \frac{1}{2}\Dsum \frac{dl}{dt}\frac{d\lambda}{dt}
\]
enthalten, wo das Summenzeichen sich auf alle neun Paare $(l, \lambda)$, $(m, \mu)$, $\ldots$, $(n'', \nu'')$ bezieht.  Der Coefficient, mit welchem hier $\sigma$ behaftet ist, lässt sich in die Form
\[
\frac{\lambda^2 + \lambda^{\prime 2} + \lambda^{\prime\prime 2}}{A^2}
+ \frac{\mu^2 + \mu^{\prime 2} + \mu^{\prime\prime 2}}{B^2}
+ \frac{\nu^2 + \nu^{\prime 2} + \nu^{\prime\prime 2}}{C^2}
= S + S' + S''
\]
bringen, woraus unmittelbar hervorgeht, dass er niemals verschwinden kann, da die Annahme, dass alle neun Grössen $\lambda, \mu, \ldots, \nu''$ sich auf Null reduciren, mit der Gleichung
\[
\Dsum \pm \lambda\mu'\nu'' = 1
\]
im Widerspruch steht.

Um unser System von Formeln zu vervollständigen, bilden wir auch noch die folgenden Ausdrücke für die Coefficienten $g, h, \ldots, k''$ in den Geschwindigkeitscomponenten $u, v, w$:
\begin{gather*}
\begin{aligned}
g &= \frac{du}{dx} = \lambda\frac{dl}{dt} + \mu\frac{dm}{dt} + \nu\frac{dn}{dt}, &\qquad
g' &= \frac{dv}{dx} = \lambda\frac{dl'}{dt} + \mu\frac{dm'}{dt} + \nu\frac{dn'}{dt},\\
h &= \frac{du}{dy} = \lambda'\frac{dl}{dt} + \mu'\frac{dm}{dt} + \nu'\frac{dn}{dt}, &\qquad
h' &= \frac{dv}{dy} = \lambda'\frac{dl'}{dt} + \mu'\frac{dm'}{dt} + \nu'\frac{dn'}{dt},\\
k &= \frac{du}{dz} = \lambda''\frac{dl}{dt} + \mu''\frac{dm}{dt} + \nu''\frac{dn}{dt}, &\qquad
k' &= \frac{dv}{dz} = \lambda''\frac{dl'}{dt} + \mu''\frac{dm'}{dt} + \nu''\frac{dn'}{dt},
\end{aligned}\\[0.6em]
\begin{aligned}
g'' &= \frac{dw}{dx} = \lambda\frac{dl''}{dt} + \mu\frac{dm''}{dt} + \nu\frac{dn''}{dt},\\
h'' &= \frac{dw}{dy} = \lambda'\frac{dl''}{dt} + \mu'\frac{dm''}{dt} + \nu'\frac{dn''}{dt},\\
k'' &= \frac{dw}{dz} = \lambda''\frac{dl''}{dt} + \mu''\frac{dm''}{dt} + \nu''\frac{dn''}{dt}.
\end{aligned}
\end{gather*}
Die Bedingung der Incompressibilität giebt dann zunächst die Gleichung
\[
\frac{d\theta}{dt} = \frac{du}{dx} + \frac{dv}{dy} + \frac{dw}{dz} = 0,
\]
\DWPage{II}{284}und für das letzte Glied in der zur Bestimmung von $\sigma$ dienenden Gleichung findet man den Ausdruck
\begin{align*}
-\frac{1}{2}\Dsum \frac{dl}{dt}\frac{d\lambda}{dt}
&= \frac{dv}{dz}\frac{dw}{dy} - \frac{dv}{dy}\frac{dw}{dz}
 + \frac{dw}{dx}\frac{du}{dz} - \frac{dw}{dz}\frac{du}{dx}
 + \frac{du}{dy}\frac{dv}{dx} - \frac{du}{dx}\frac{dv}{dy}\\
&= \frac{1}{2}\left[\left(\frac{du}{dx}\right)^2 + \left(\frac{dv}{dy}\right)^2 + \left(\frac{dw}{dz}\right)^2\right]
 + \frac{dv}{dz}\frac{dw}{dy} + \frac{dw}{dx}\frac{du}{dz} + \frac{du}{dy}\frac{dv}{dx},
\end{align*}
der uns dazu dienen wird, die am Ende des \S~2 ausgesprochene Behauptung zu rechtfertigen.

Ausserdem mag noch bemerkt werden, dass die Rotationen $p', q', r'$ um die drei Coordinatenaxen, in welche sich die augenblickliche Rotation zerlegen lässt, die Werthe
\[
p' = \frac{1}{2}\left(\frac{dw}{dy} - \frac{dv}{dz}\right), \quad
q' = \frac{1}{2}\left(\frac{du}{dz} - \frac{dw}{dx}\right), \quad
r' = \frac{1}{2}\left(\frac{dv}{dx} - \frac{du}{dy}\right)
\]
haben.

\par\Needspace{7\baselineskip}%
\DWSection{\S~5.}

Wir gehen nun über zu der Aufstellung von sieben Integralen erster Ordnung, welche stets gelten, ohne besondere Voraussetzungen über den anfänglichen Bewegungszustand zu machen.  Drei derselben ergeben sich unmittelbar aus den Differentialgleichungen $(a)$, wenn man je zwei derselben, welche rechts dasselbe Glied $-2L'\varepsilon, -2M'\varepsilon, -2N'\varepsilon$ enthalten, von einander abzieht; auf diese Weise erhält man
\begin{equation*}
\left\{
\begin{aligned}
&m\frac{dn}{dt} - n\frac{dm}{dt} + m'\frac{dn'}{dt} - n'\frac{dm'}{dt} + m''\frac{dn''}{dt} - n''\frac{dm''}{dt}\\
&\qquad = \mathfrak{A} = \left(\frac{dn'}{dt}\right)_0 - \left(\frac{dm''}{dt}\right)_0,\\[0.4em]
&n\frac{dl}{dt} - l\frac{dn}{dt} + n'\frac{dl'}{dt} - l'\frac{dn'}{dt} + n''\frac{dl''}{dt} - l''\frac{dn''}{dt}\\
&\qquad = \mathfrak{B} = \left(\frac{dl''}{dt}\right)_0 - \left(\frac{dn}{dt}\right)_0,\\[0.4em]
&l\frac{dm}{dt} - m\frac{dl}{dt} + l'\frac{dm'}{dt} - m'\frac{dl'}{dt} + l''\frac{dm''}{dt} - m''\frac{dl''}{dt}\\
&\qquad = \mathfrak{C} = \left(\frac{dm}{dt}\right)_0 - \left(\frac{dl'}{dt}\right)_0.
\end{aligned}
\right.
\tag{I}
\end{equation*}
Will man die Componenten $u, v, w$ der Geschwindigkeit an der Stelle $(x, y, z)$ und ihre nach den Coordinaten $x, y, z$ genommenen partiellen Derivirten einführen, so lassen sich diese Integrale mit Hülfe der im vorhergehenden Paragraphen gegebenen Ausdrücke leicht in die folgende Form bringen\footnote{Vergl.\ die Anmerkung zu der Einleitung.}:\DWPage{II}{285}
\begin{align*}
\frac{dv}{dz} - \frac{dw}{dy} &= \mathfrak{A}l + \mathfrak{B}m + \mathfrak{C}n,\\
\frac{dw}{dx} - \frac{du}{dz} &= \mathfrak{A}l' + \mathfrak{B}m' + \mathfrak{C}n',\\
\frac{du}{dy} - \frac{dv}{dx} &= \mathfrak{A}l'' + \mathfrak{B}m'' + \mathfrak{C}n'',
\end{align*}
aus welcher unmittelbar hervorgeht, dass die Axe der augenblicklichen Rotation stets von denselben Elementen der flüssigen Masse gebildet wird und dass, wenn die drei links stehenden Grössen zu irgend einer Zeit gleichzeitig verschwinden, d.\,h.\ wenn keine Rotation stattfindet, dasselbe für die ganze Dauer der Bewegung gilt; die Bedingungen, welchen der Anfangszustand der Bewegung in diesem Falle unterliegt, sind in den Gleichungen
\[
\left(\frac{dn'}{dt}\right)_0 = \left(\frac{dm''}{dt}\right)_0, \quad
\left(\frac{dl''}{dt}\right)_0 = \left(\frac{dn}{dt}\right)_0, \quad
\left(\frac{dm}{dt}\right)_0 = \left(\frac{dl'}{dt}\right)_0
\]
ausgesprochen, und man erkennt unmittelbar aus dem im vorigen Paragraphen mitgetheilten Ausdrucke für die Function $\sigma$, dass dieselbe während der ganzen Bewegung nur positive Werthe annimmt; hiermit ist also die Richtigkeit der am Ende des \S~2 aufgestellten Behauptung nachgewiesen\footnote{Es mag beiläufig bemerkt werden, dass die drei Integralgleichungen $(\mathrm{I})$ hinreichen, um aus den neun Differentialgleichungen $(a)$ sechs andere abzuleiten, welche die neun Functionen $l, m, \ldots n''$ nur noch in den sechs Verbindungen $P, Q, \ldots, R'$, und ausserdem noch die Grösse $\sigma$ enthalten.}.

Da ferner in unserem Problem die wirkenden Kräfte nur von der wechselseitigen Anziehung der Elemente der flüssigen Masse herrühren, so liefert uns das Princip der Flächen drei Integrale
\begin{align*}
\int\left(y\frac{dz}{dt} - z\frac{dy}{dt}\right)d\tau &= \mathrm{const.},\\
\int\left(z\frac{dx}{dt} - x\frac{dz}{dt}\right)d\tau &= \mathrm{const.},\\
\int\left(x\frac{dy}{dt} - y\frac{dx}{dt}\right)d\tau &= \mathrm{const.},
\end{align*}
in welchen die Integrationen über alle Elemente $d\tau$ der flüssigen Masse auszudehnen sind.  Drückt man die Coordinaten $x, y, z$ durch die ursprünglichen Coordinaten $a, b, c$ aus, indem man das anfängliche Ellipsoid in unendlich kleine Elemente $d\tau = da\,db\,dc$ zerlegt, und berücksichtigt, dass
\begin{alignat*}{3}
\int a^2\,d\tau &= \frac{\mathfrak{M}}{5}\cdot A^2, &\qquad
\int b^2\,d\tau &= \frac{\mathfrak{M}}{5}\cdot B^2, &\qquad
\int c^2\,d\tau &= \frac{\mathfrak{M}}{5}\cdot C^2,\\
\int bc\,d\tau &= 0, &\qquad
\int ca\,d\tau &= 0, &\qquad
\int ab\,d\tau &= 0
\end{alignat*}
ist, wo $\mathfrak{M}$ zur Abkürzung für die Gesammtmasse $\frac{4\pi ABC}{3}$ gesetzt ist, so nehmen \DWPage{II}{286}diese Integrale die folgende Form an:
\begin{equation*}
\left\{
\begin{aligned}
&A^2\left(l'\frac{dl''}{dt} - l''\frac{dl'}{dt}\right)
 + B^2\left(m'\frac{dm''}{dt} - m''\frac{dm'}{dt}\right)
 + C^2\left(n'\frac{dn''}{dt} - n''\frac{dn'}{dt}\right)\\
&\qquad = \mathfrak{K} = B^2\left(\frac{dm''}{dt}\right)_0 - C^2\left(\frac{dn'}{dt}\right)_0,\\[0.4em]
&A^2\left(l''\frac{dl}{dt} - l\frac{dl''}{dt}\right)
 + B^2\left(m''\frac{dm}{dt} - m\frac{dm''}{dt}\right)
 + C^2\left(n''\frac{dn}{dt} - n\frac{dn''}{dt}\right)\\
&\qquad = \mathfrak{K}' = C^2\left(\frac{dn}{dt}\right)_0 - A^2\left(\frac{dl''}{dt}\right)_0,\\[0.4em]
&A^2\left(l\frac{dl'}{dt} - l'\frac{dl}{dt}\right)
 + B^2\left(m\frac{dm'}{dt} - m'\frac{dm}{dt}\right)
 + C^2\left(n\frac{dn'}{dt} - n'\frac{dn}{dt}\right)\\
&\qquad = \mathfrak{K}'' = A^2\left(\frac{dl'}{dt}\right)_0 - B^2\left(\frac{dm}{dt}\right)_0.
\end{aligned}
\right.
\tag{II}
\end{equation*}

Setzt man die in dem vorhergehenden Paragraphen mitgetheilten Ausdrücke für die Grössen $L, M, \ldots, N'$ als bekannt voraus, so ergeben sich die vorstehenden Integralgleichungen auch aus unseren Differentialgleichungen $(a)$ durch eine etwas mühsame Rechnung, bei welcher vorzüglich zu berücksichtigen ist, dass zwischen den Grössen $L, M, \ldots, N'$ und $P, Q, \ldots, R'$ folgende Relationen stattfinden
\begin{align*}
A^2(R'M' - Q'N') + B^2(QL' - P'M) + C^2(P'N - RL') &= 0,\\
A^2(Q'L - PM') + B^2(P'N' - R'L') + C^2(RM' - Q'N) &= 0,\\
A^2(PN' - R'L) + B^2(R'M - QN') + C^2(Q'L' - P'M') &= 0,
\end{align*}
von denen nur eine verificirt zu werden braucht, weil aus ihr die beiden anderen durch einfache Permutation abgeleitet werden können.

Das siebente Integral wird uns endlich durch das Princip der lebendigen Kraft geliefert, welches nach der Natur der in unserem Problem wirkenden Kräfte durch die Gleichung
\[
\int\left[\left(\frac{dx}{dt}\right)^2 + \left(\frac{dy}{dt}\right)^2 + \left(\frac{dz}{dt}\right)^2\right]d\tau
= \mathrm{Const.} + \varepsilon\int V\,d\tau
\]
ausgedrückt wird, in welcher die Integrationen über alle Elemente $d\tau$ der bewegten Masse auszudehnen sind; die wirkliche Ausführung derselben, wie sie sogleich angedeutet werden soll, giebt dann das Resultat
\begin{equation*}
\left\{
\begin{aligned}
&\phantom{{}+{}} A^2\left[\left(\frac{dl}{dt}\right)^2 + \left(\frac{dl'}{dt}\right)^2 + \left(\frac{dl''}{dt}\right)^2\right]\\
&+ B^2\left[\left(\frac{dm}{dt}\right)^2 + \left(\frac{dm'}{dt}\right)^2 + \left(\frac{dm''}{dt}\right)^2\right]\\
&+ C^2\left[\left(\frac{dn}{dt}\right)^2 + \left(\frac{dn'}{dt}\right)^2 + \left(\frac{dn''}{dt}\right)^2\right]
\end{aligned}
\right\}
= \mathrm{Const.} + 4\varepsilon\pi \int_0^\infty \frac{ds}{\varDelta}.
\tag{III}
\end{equation*}

Auf der linken Seite kann man nämlich das frühere Verfahren anwenden, indem man den ursprünglich von der Masse erfüllten Raum in unendlich kleine Elemente $d\tau = da\,db\,dc$ zerlegt und die Integrationen in Bezug auf die \DWPage{II}{287}Variablen $a,\ b,\ c$ ausführt; man erhält dann unmittelbar nach Unterdrückung des constanten Factors $\frac{\mathfrak{M}}{5}$ den auf der linken Seite der Gleichung~(III) befindlichen Ausdruck. Auf der rechten Seite würde man durch dasselbe Verfahren zunächst
\[
\int V\,d\tau = \mathfrak{M}\left(H - \frac{A^2 L + B^2 M + C^2 N}{5}\right)
\]
finden; aus den in \S~4 gegebenen Ausdrücken für $L,\ M,\ N$ ergiebt sich ferner ohne Schwierigkeit
\[
A^2 L + B^2 M + C^2 N = H = \pi \int\limits_0^\infty \frac{ds}{\mathit{\Delta}},
\]
also
\[
\int V\,d\tau = \frac{\mathfrak{M}}{5} \cdot 4\pi \int\limits_0^\infty \frac{ds}{\mathit{\Delta}},
\]
woraus dann unmittelbar die Richtigkeit der Integralgleichung~(III) erhellt. Allein man kann auch ohne Hülfe der Ausdrücke für $L,\ M,\ N$ den Werth des auf sich selbst bezogenen Potentials der flüssigen Masse leicht auf folgende Weise finden. Ist nämlich
\[
\frac{x^{\prime 2}}{\alpha^2} + \frac{y^{\prime 2}}{\beta^2} + \frac{z^{\prime 2}}{\gamma^2} = 1
\]
die Gleichung des auf seine Hauptaxen bezogenen Ellipsoides, welches augenblicklich die flüssige Masse begrenzt, so ist der Werth des Potentials im inneren Punkte $(x',\ y',\ z')$
\[
V = \pi \int\limits_0^\infty \frac{ds}{\mathit{\Delta}} \left(1 - \frac{x^{\prime 2}}{\alpha^2 + s} - \frac{y^{\prime 2}}{\beta^2 + s} - \frac{z^{\prime 2}}{\gamma^2 + s}\right),
\]
wo $\mathit{\Delta}$ die positive Quadratwurzel aus dem Ausdruck
\[
\left(1 + \frac{s}{\alpha^2}\right)\left(1 + \frac{s}{\beta^2}\right)\left(1 + \frac{s}{\gamma^2}\right)
\]
bedeutet. Zerlegt man nun die ganze Masse in unendlich kleine Elemente $d\tau = dx'\,dy'\,dz'$, und bedenkt, dass
\begin{gather*}
\int d\tau = \frac{4\pi\alpha\beta\gamma}{3} = \frac{4\pi ABC}{3} = \mathfrak{M}; \\
\int x^{\prime 2}\,d\tau = \frac{\mathfrak{M}}{5}\alpha^2, \quad
\int y^{\prime 2}\,d\tau = \frac{\mathfrak{M}}{5}\beta^2, \quad
\int z^{\prime 2}\,d\tau = \frac{\mathfrak{M}}{5}\gamma^2
\end{gather*}
ist, so findet man zunächst
\[
\int V\,d\tau = \mathfrak{M}\pi \int\limits_0^\infty \frac{ds}{\mathit{\Delta}} \left(1 - \frac{1}{5}\frac{\alpha^2}{\alpha^2 + s} - \frac{1}{5}\frac{\beta^2}{\beta^2 + s} - \frac{1}{5}\frac{\gamma^2}{\gamma^2 + s}\right);
\]
\DWPage{II}{288}nun ist aber
\begin{align*}
\frac{\alpha^2}{\alpha^2 + s} + \frac{\beta^2}{\beta^2 + s} + \frac{\gamma^2}{\gamma^2 + s}
&= 3 - s\left(\frac{1}{\alpha^2 + s} + \frac{1}{\beta^2 + s} + \frac{1}{\gamma^2 + s}\right) \\
&= 3 - s\frac{d\log(\mathit{\Delta}^2)}{ds} = 3 - 2\frac{s}{\mathit{\Delta}}\frac{d\mathit{\Delta}}{ds},
\end{align*}
und hierdurch geht die vorige Gleichung in die folgende über
\[
\int V\,d\tau = \frac{\mathfrak{M}}{5}\, 2\pi \int\limits_0^\infty \frac{ds}{\mathit{\Delta}}\left(1 + \frac{s}{\mathit{\Delta}}\frac{d\mathit{\Delta}}{ds}\right),
\]
und da ferner durch theilweise Integration leicht bewiesen wird, dass
\[
\int\limits_0^\infty \frac{s\,ds}{\mathit{\Delta}^2} \cdot \frac{d\mathit{\Delta}}{ds}
= -\int\limits_0^\infty s\,\frac{d\left(\dfrac{1}{\mathit{\Delta}}\right)}{ds} \cdot ds
= \int\limits_0^\infty \frac{ds}{\mathit{\Delta}}
\]
ist, so erhält man endlich wieder
\[
\int V\,d\tau = \frac{\mathfrak{M}}{5} \cdot 4\pi \int\limits_0^\infty \frac{ds}{\mathit{\Delta}},
\]
und hierin ist nach bekannten Sätzen
\begin{align*}
\mathit{\Delta}^2 &=
\begin{vmatrix}
1 + \dfrac{s}{\alpha^2} & 0 & 0 \\[0.8em]
0 & 1 + \dfrac{s}{\beta^2} & 0 \\[0.8em]
0 & 0 & 1 + \dfrac{s}{\gamma^2}
\end{vmatrix}
=
\begin{vmatrix}
Ss + 1 & T''s & T's \\[0.8em]
T''s & S's + 1 & Ts \\[0.8em]
T's & Ts & S''s + 1
\end{vmatrix} \\[0.6em]
&=
\begin{vmatrix}
P + \dfrac{s}{A^2} & R' & Q' \\[0.8em]
R' & Q + \dfrac{s}{B^2} & P' \\[0.8em]
Q' & P' & R + \dfrac{s}{C^2}
\end{vmatrix},
\end{align*}
wenn man sich einer üblichen Bezeichnungsweise der Determinanten bedient.

Natürlich lässt sich die Gleichung~(III) auch ohne das Princip der lebendigen Kraft anzuwenden, aus den Differentialgleichungen~$(a)$ ableiten; man bedarf aber dann der im \S~4 gegebenen Ausdrücke für die Grössen $L,\ M,\ \ldots,\ N'$, und ausserdem ist die Rechnung sehr beschwerlich.

\par\Needspace{7\baselineskip}%
\DWSection{\S~6.}

Bei der grossen Complication der Differentialgleichungen~$(a)$ wird man eine vollständige Lösung des Problems wohl nur unter besonders einfachen Voraussetzungen über den anfänglichen Zustand der flüssigen Masse erreichen können; wir werden uns daher im Folgenden nur noch mit solchen speciellen Fällen beschäftigen. Eine solche einfache Voraussetzung ist diejenige, dass im \DWPage{II}{289}Anfang der Bewegung sowohl hinsichtlich der Gestalt als auch des Bewegungszustandes vollständige Symmetrie in Bezug auf eine bestimmte Axe stattfindet; es leuchtet nämlich ein, dass dann dasselbe für die ganze Dauer der Bewegung gelten wird. Dazu ist zunächst erforderlich, dass die Masse ursprünglich durch ein Rotationsellipsoid begrenzt wird, dass also die Axe der Symmetrie eine der drei Hauptaxen des ursprünglichen Ellipsoids ist; wir wollen annehmen, es sei dies die Axe $C$, so dass $B = A$ ist. Denkt man sich ferner an jedem Punkte $a,\ b,\ c$ die Anfangsgeschwindigkeit, deren Componenten
\begin{align*}
u &= \left(\frac{dl}{dt}\right)_0 a + \left(\frac{dm}{dt}\right)_0 b + \left(\frac{dn}{dt}\right)_0 c, \\
v &= \left(\frac{dl'}{dt}\right)_0 a + \left(\frac{dm'}{dt}\right)_0 b + \left(\frac{dn'}{dt}\right)_0 c, \\
w &= \left(\frac{dl''}{dt}\right)_0 a + \left(\frac{dm''}{dt}\right)_0 b + \left(\frac{dn''}{dt}\right)_0 c
\end{align*}
sind, nach Grösse und Richtung construirt, so darf durch eine beliebige Drehung $\varphi$ des Coordinatensystems um die Axe der $c$ nichts geändert werden, d.~h., wenn $a,\ b$ resp.\ in $a\cos\varphi - b\sin\varphi$, $a\sin\varphi + b\cos\varphi$ übergehen, ohne dass $c$ sich ändert, so muss $u$ in $u\cos\varphi - v\sin\varphi$, $v$ in $u\sin\varphi + v\cos\varphi$ übergehen, und $w$ ungeändert bleiben, wenn der Bewegungszustand wirklich symmetrisch in Bezug auf die Axe der $c$ sein soll. Dies giebt folgende Bedingungen
\begin{gather*}
\left(\frac{dn}{dt}\right)_0 = 0, \quad
\left(\frac{dn'}{dt}\right)_0 = 0, \quad
\left(\frac{dl''}{dt}\right)_0 = 0, \quad
\left(\frac{dm''}{dt}\right)_0 = 0, \\
\left(\frac{dm'}{dt}\right)_0 = \left(\frac{dl}{dt}\right)_0, \quad
\left(\frac{dl'}{dt}\right)_0 = -\left(\frac{dm}{dt}\right)_0,
\end{gather*}
zu welchen in Folge der Incompressibilität noch
\[
\left(\frac{dl}{dt}\right)_0 + \left(\frac{dm'}{dt}\right)_0 + \left(\frac{dn''}{dt}\right)_0 = 0
\]
kommt. Der Anfangszustand der Bewegung wird daher durch Gleichungen von der Form
\[
u = ga + hb, \quad v = -ha + gb, \quad w = -2gc
\]
ausgedrückt. Die beiden Theilbewegungen, in welche jede solche Bewegung zerlegbar ist, werden daher folgende Componenten haben
\begin{align*}
u_1 &= ga, & v_1 &= gb, & w_1 &= -2gc, \\
u_2 &= hb, & v_2 &= -ha, & w_2 &= 0,
\end{align*}
\DWPage{II}{290}woraus sich ergiebt, wie sich erwarten liess, dass die Theilchen der flüssigen Masse ausser einer Rotation um die Axe der Symmetrie eine derselben parallele Bewegung $-2gc$ und eine auf ihr senkrechte $g\sqrt{a^2 + b^2}$ besitzen, deren Richtung durch die Axe selbst hindurch geht.

Sind diese Bedingungen für den Anfangszustand erfüllt, so wird dieselbe Symmetrie auch für die ganze Dauer der Bewegung gelten; alle Theilchen, welche ursprünglich eine symmetrische Lage in Bezug auf die Axe der $c$ einnehmen, d.~h.\ für welche $a^2 + b^2$ und $c$ constant sind, werden zu jeder späteren Zeit in derselben Beziehung stehen, so dass wieder $x^2 + y^2$ und $z$ für diese Theilchen dieselben Werthe besitzen. Diese Eigenschaften der linearen Functionen $x,\ y,\ z$ der ursprünglichen Coordinaten $a,\ b,\ c$ haben zur Folge, dass stets
\begin{gather*}
n = 0, \quad n' = 0, \quad l'' = 0, \quad m'' = 0, \\
m' = l, \quad l' = -m
\end{gather*}
sein muss, so dass diese linearen Ausdrücke folgende Form annehmen
\[
x = la + mb, \quad y = -ma + lb, \quad z = n''c,
\]
und offenbar sind die Bedingungen, welche hieraus für die anfänglichen Werthe der Derivirten $\frac{dl}{dt},\ \frac{dm}{dt},\ \ldots,\ \frac{dn''}{dt}$ folgen, identisch mit den soeben aufgestellten. Die Bedingung der Incompressibilität besteht in der Gleichung
\[
(l^2 + m^2)n'' = 1,
\]
und folglich erhält man durch Umkehrung der vorstehenden Gleichungen
\[
a = ln''x - mn''y, \quad b = mn''x + ln''y, \quad c = \frac{1}{n''} z.
\]
Die Gleichung des augenblicklichen Ellipsoids ist daher
\[
\frac{n''}{A^2}(x^2 + y^2) + \frac{z^2}{C^2 n^{\prime\prime 2}} = 1,
\]
und die Componenten der Geschwindigkeit haben die Form
\begin{align*}
u &= \frac{dl}{dt}\,a + \frac{dm}{dt}\,b
= -\frac{1}{2n''}\frac{dn''}{dt}\,x + n''\left(l\frac{dm}{dt} - m\frac{dl}{dt}\right) y, \\
v &= -\frac{dm}{dt}\,a + \frac{dl}{dt}\,b
= -n''\left(l\frac{dm}{dt} - m\frac{dl}{dt}\right) x - \frac{1}{2n''}\frac{dn''}{dt}\,y, \\
w &= \frac{dn''}{dt}\,c = \frac{1}{n''}\frac{dn''}{dt}\,z,
\end{align*}
wodurch wieder ausgedrückt wird, dass Gestalt und Bewegungszustand zu jeder \DWPage{II}{291}Zeit symmetrisch in Bezug auf die Axe der $c$ oder $z$ ist; besonders bemerken wollen wir noch, dass
\[
n''\left(l\frac{dm}{dt} - m\frac{dl}{dt}\right) = \tfrac{1}{2}\left(\frac{du}{dy} - \frac{dv}{dx}\right) = \omega
\]
das Maass für die augenblickliche Rotation um die Axe der $z$ ist.

Wir haben jetzt zu untersuchen, in welcher Weise unsere Hypothese über die Natur der Bewegung mit den Fundamentalgleichungen~$(a)$ in Uebereinstimmung zu bringen ist. Da in unserer Annahme das Potential $V$ für einen inneren Punkt durch die Gleichung
\begin{align*}
V &= \pi \int\limits_0^\infty \frac{ds}{\mathit{\Delta}}\left(1 - \frac{n''(x^2 + y^2)}{A^2 + n''s} - \frac{z^2}{C^2 n^{\prime\prime 2} + s}\right) \\
  &= \pi \int\limits_0^\infty \frac{ds}{\mathit{\Delta}}\left(1 - \frac{a^2 + b^2}{A^2 + n''s} - \frac{n^{\prime\prime 2} c^2}{C^2 n^{\prime\prime 2} + s}\right)
\end{align*}
ausgedrückt wird, in welcher
\[
\mathit{\Delta} = \left(1 + \frac{n''s}{A^2}\right)\sqrt{1 + \frac{s}{C^2 n^{\prime\prime 2}}}
\]
ist, so erhält man für die Grössen $L,\ M,\ \ldots,\ N'$ folgende Werthe
\begin{gather*}
L = M = \pi \int\limits_0^\infty \frac{ds}{\mathit{\Delta}} \cdot \frac{1}{A^2 + n''s}, \quad
N = \pi \int\limits_0^\infty \frac{ds}{\mathit{\Delta}} \cdot \frac{n^{\prime\prime 2}}{C^2 n^{\prime\prime 2} + s}, \\
L' = 0, \quad M' = 0, \quad N' = 0.
\end{gather*}
Hieraus folgt, dass vier von den neun Differentialgleichungen~$(a)$ durch unsere Hypothese identisch erfüllt sind, während die fünf übrigen sich auf die drei folgenden von einander wesentlich verschiedenen reduciren
\[
l\frac{d^2l}{dt^2} + m\frac{d^2m}{dt^2} = \frac{2\sigma}{A^2} - 2\varepsilon L, \quad
n''\frac{d^2n''}{dt^2} = \frac{2\sigma}{C^2} - 2\varepsilon N, \quad
l\frac{d^2m}{dt^2} - m\frac{d^2l}{dt^2} = 0,
\]
welche in Verbindung mit der schon vorher aufgestellten Bedingung der Incompressibilität zur Bestimmung der vier Functionen $l,\ m,\ n'',\ \sigma$ vollständig hinreichen, wie aus den in \S~2 gegebenen Andeutungen erhellt.

Nachdem so die Zulässigkeit unserer Hypothese nachgewiesen ist, schreiten wir zur vollständigen Lösung des entsprechenden Problems, indem wir dasselbe auf Quadraturen zurückführen. Die letzte der drei vorstehenden Differentialgleichungen hat das Integral (vergl.\ \S~5.\ I.)
\[
l\frac{dm}{dt} - m\frac{dl}{dt} = \left(\frac{dm}{dt}\right)_0 = \omega_0,
\]
und hieraus ergiebt sich die Folgerung, dass die Rotationsgeschwindigkeit \DWPage{II}{292}$\omega = \omega_0 n''$ stets proportional der Länge der Rotationsaxe $Cn''$ des Ellipsoids ist. Durch zweimalige Differentiation der Gleichung
\[
l^2 + m^2 = \frac{1}{n''}
\]
erhält man ferner
\begin{align*}
l\frac{dl}{dt} + m\frac{dm}{dt} &= -\frac{1}{2n^{\prime\prime 2}}\frac{dn''}{dt}, \\
l\frac{d^2l}{dt^2} + m\frac{d^2m}{dt^2} + \left(\frac{dl}{dt}\right)^2 + \left(\frac{dm}{dt}\right)^2 &= -\frac{1}{2n^{\prime\prime 2}}\frac{d^2n''}{dt^2} + \frac{1}{n^{\prime\prime 3}}\left(\frac{dn''}{dt}\right)^2;
\end{align*}
quadrirt man die erste dieser beiden Gleichungen und addirt dazu das Quadrat der vorstehenden Integralgleichung, so erhält man
\[
\frac{1}{n''}\left\{\left(\frac{dl}{dt}\right)^2 + \left(\frac{dm}{dt}\right)^2\right\} = \omega_0^2 + \frac{1}{4n^{\prime\prime 4}}\left(\frac{dn''}{dt}\right)^2,
\]
und hierdurch geht die zweite Gleichung in die folgende über
\[
l\frac{d^2l}{dt^2} + m\frac{d^2m}{dt^2} = -\omega_0^2 n'' + \frac{3}{4n^{\prime\prime 3}}\left(\frac{dn''}{dt}\right)^2 - \frac{1}{2n^{\prime\prime 2}}\frac{d^2n''}{dt^2}.
\]

Auf diese Weise gelingt es, die beiden Functionen $l$ und $m$ vollständig zu eliminiren, und wir erhalten zur Bestimmung der Functionen $n'',\ \sigma$ die beiden folgenden Differentialgleichungen
\[
-\frac{1}{2n^{\prime\prime 2}}\frac{d^2n''}{dt^2} + \frac{3}{4n^{\prime\prime 3}}\left(\frac{dn''}{dt}\right)^2 - \omega_0^2 n'' = \frac{2\sigma}{A^2} - 2\varepsilon L, \quad
n''\frac{d^2n''}{dt^2} = \frac{2\sigma}{C^2} - 2\varepsilon N,
\]
in welchen die Grössen $L,\ N$ nur noch von der Variable $n''$ abhängen. Eliminirt man aus diesen beiden Gleichungen $\frac{d^2n''}{dt^2}$, indem man die erste mit $n''$, die zweite mit $\frac{1}{2n^{\prime\prime 2}}$ multiplicirt und dann addirt, so erhält man nach Substitution der Ausdrücke für $L$ und $N$ die Gleichung
\[
\sigma\left\{\frac{2n''}{A^2} + \frac{1}{C^2 n^{\prime\prime 2}}\right\} = 2\varepsilon\pi - \omega_0^2 n^{\prime\prime 2} + \tfrac{3}{4}\frac{1}{n^{\prime\prime 2}}\left(\frac{dn''}{dt}\right)^2,
\]
welche mit der im \S~4 gegebenen übereinstimmt. Eliminirt man dagegen $\sigma$ aus den beiden vorhergehenden Gleichungen, indem man die zweite mit $\frac{C^2}{n''}$, die erste mit $\frac{A^2}{n''}$ multiplicirt, und dann subtrahirt, so erhält man die Differentialgleichung zweiter Ordnung
\begin{multline*}
\left(\frac{A^2}{2n^{\prime\prime 3}} + C^2\right)\frac{d^2n''}{dt^2} - \tfrac{3}{4}\frac{A^2}{n^{\prime\prime 4}}\left(\frac{dn''}{dt}\right)^2 + A^2\omega_0^2 \\
= 2\varepsilon\pi \int\limits_0^\infty \frac{s\,ds}{\mathit{\Delta}} \cdot \frac{A^2 - C^2 n^{\prime\prime 3}}{n''(A^2 + n''s)(C^2 n^{\prime\prime 2} + s)};
\end{multline*}
\DWPage{II}{293}multiplicirt man dieselbe mit $2\frac{dn''}{dt}$, so lässt sich eine Integration ausführen, deren Resultat
\[
\left(\frac{A^2}{2n^{\prime\prime 3}} + C^2\right)\left(\frac{dn''}{dt}\right)^2 + 2A^2\omega_0^2 n'' = \mathrm{Const.} + 4\varepsilon\pi \int\limits_0^\infty \frac{ds}{\mathit{\Delta}}
\]
offenbar nichts anderes ist, als das durch das Princip der lebendigen Kraft gegebene Integral.

Um nun diese Gleichungen, durch welche das Problem in der That auf Quadraturen zurückgeführt ist\footnote{Nachdem nämlich die Function $n''$ bestimmt ist, ergeben sich aus den obigen Gleichungen
\[(l^2 + m^2)n'' = 1, \quad l\frac{dm}{dt} - m\frac{dl}{dt} = \omega_0\]
auch die Functionen $l,\ m$ in der Form
\[l = \frac{\cos\varphi}{\sqrt{n''}}, \quad m = \frac{\sin\varphi}{\sqrt{n''}}, \quad \varphi = \omega_0 \int n''\,dt. \qquad \mathrm{D.}\]}, bequem discutiren zu können, ist es zweckmässig, das Verhältniss
\[
\alpha = \frac{Cn''}{\sqrt[3]{A^2 C}} = n''\sqrt[3]{\frac{C^2}{A^2}} = n''\alpha_0
\]
der Rotationsaxe $Cn''$ des Ellipsoids zu dem Radius $D = \sqrt[3]{A^2 C}$ der Kugel, deren Volumen dem des Ellipsoids gleich ist, als neue Variable einzuführen. Ferner wollen wir
\[
\varrho = \frac{\omega}{\sqrt{2\varepsilon\pi}} = \frac{\omega_0}{\sqrt{2\varepsilon\pi}} n'' = \frac{\varrho_0}{\alpha_0}\alpha
\]
setzen. Ersetzt man endlich die Integrationsvariable $s$ durch $D^2 s$, und führt zur Abkürzung folgende Bezeichnung ein
\begin{gather*}
f(\alpha) = \int\limits_0^\infty \frac{ds}{(1 + \alpha s)\sqrt{1 + \dfrac{s}{\alpha^2}}}, \\
\frac{df(\alpha)}{d\alpha} = f'(\alpha) = \left(\frac{1}{\alpha^3} - 1\right)\int\limits_0^\infty \frac{s\,ds}{(1 + \alpha s)^2 \sqrt{\left(1 + \dfrac{s}{\alpha^2}\right)^3}},
\end{gather*}
so nehmen die drei zuletzt erhaltenen Gleichungen folgende Formen an:
\begin{equation}\tag{$b$}
\left\{
\begin{gathered}
\frac{\sigma}{D^2}\left(2\alpha + \frac{1}{\alpha^2}\right) = 2\varepsilon\pi(1 - \varrho^2) + \tfrac{3}{4}\left(\frac{1}{\alpha}\frac{d\alpha}{dt}\right)^2, \\
2\left(2 + \frac{1}{\alpha^3}\right)\frac{d^2\alpha}{dt^2} - \frac{3}{\alpha^4}\left(\frac{d\alpha}{dt}\right)^2 + 8\varepsilon\pi\left\{\frac{\varrho_0^2}{\alpha_0^2} - f'(\alpha)\right\} = 0, \\
\left(2 + \frac{1}{\alpha^3}\right)\left(\frac{d\alpha}{dt}\right)^2 + 8\varepsilon\pi\left\{\frac{\varrho_0^2}{\alpha_0^2}\alpha - f(\alpha)\right\} = 8\varepsilon\pi K,
\end{gathered}
\right.
\end{equation}
wo $K$ eine Constante bezeichnet, deren Werth von $\varrho_0$, $\alpha_0$, $\left(\frac{d\alpha}{dt}\right)_0$ abhängt. Für \DWPage{II}{294}die Discussion selbst ist es nothwendig, einige zum Theil schon bekannte Eigenschaften der Function $f(\alpha)$ vorauszuschicken. Durch wirkliche Ausrechnung des bestimmten Integrals erhält man
\[
f(\alpha) = \frac{2}{\alpha\sqrt{\dfrac{1}{\alpha^3} - 1}} \operatorname{arctang} \sqrt{\frac{1}{\alpha^3} - 1}
\]
oder
\[
f(\alpha) = \frac{1}{\alpha\sqrt{1 - \dfrac{1}{\alpha^3}}} \log \frac{1 + \sqrt{1 - \dfrac{1}{\alpha^3}}}{1 - \sqrt{1 - \dfrac{1}{\alpha^3}}},
\]
je nachdem $\alpha < 1$ oder $\alpha > 1$ ist; für $\alpha = 1$ nehmen beide Formen denselben Werth $f(1) = 2$ an; wird $\alpha$ unendlich klein oder unendlich gross, so wird $f(\alpha)$ unendlich klein; und aus dem obigen Ausdruck für $f'(\alpha)$ geht hervor, dass $f(\alpha)$ ein und nur ein Maximum $f(1) = 2$ hat. Ist daher $p$ irgend ein zwischen $0$ und $2$ liegender Werth, so hat die Gleichung $f(\alpha) = p$ zwei Wurzeln, von denen eine unter, die andere über der Einheit liegt. Ferner überzeugt man sich leicht, dass, wenn $\alpha$ von $0$ bis $1$ wächst, die Function $f'(\alpha)$ beständig von $+\infty$ bis $0$ abnimmt und dann für $\alpha > 1$ negativ wird, so dass, wenn $q$ irgend ein positiver Werth ist, die Gleichung $f'(\alpha) = q$ stets eine und nur eine Wurzel hat, und zwar liegt dieselbe unter der Einheit. Endlich ist aus den früheren Untersuchungen über die gleichförmige Rotation einer flüssigen Masse bekannt, dass die Function $\alpha^2 f'(\alpha)$ ein Maximum $= 0{,}2246\ldots$ hat.

\par\Needspace{7\baselineskip}%
\DWSection{\S~7.}

Betrachten wir nun zunächst denjenigen speciellen Fall, in welchem ursprünglich, und folglich auch während der ganzen Bewegung keine Rotation stattfindet, also
\[
\varrho_0 = 0
\]
ist. Nehmen wir ausserdem vorläufig noch an\footnote{Das Resultat der Untersuchung für diesen Fall ist von \textsc{Dirichlet} in der vorläufigen Anzeige der Abhandlung vollständig ausgesprochen\footnotemark.}\footnotetext{S.~218 des II.~Bandes dieser Ausgabe von G.~Lejeune Dirichlet's Werken.\Sig{F.}}, dass ursprünglich gar keine Geschwindigkeit vorhanden, also auch
\[
\left(\frac{d\alpha}{dt}\right)_0 = 0
\]
\DWPage{II}{295}ist, so haben wir die Gleichungen
\begin{align*}
\frac{\sigma}{D^2}\left(2\alpha + \frac{1}{\alpha^2}\right) &= 2\varepsilon\pi + \tfrac{3}{4}\left(\frac{1}{\alpha}\frac{d\alpha}{dt}\right)^2, \\
2\left(2 + \frac{1}{\alpha^3}\right)\frac{d^2\alpha}{dt^2} - \frac{3}{\alpha^4}\left(\frac{d\alpha}{dt}\right)^2 &= 8\varepsilon\pi f'(\alpha), \\
\left(2 + \frac{1}{\alpha^3}\right)\left(\frac{d\alpha}{dt}\right)^2 &= 8\varepsilon\pi\{f(\alpha) - f(\alpha_0)\}.
\end{align*}

Aus der letzten derselben folgt, dass während der ganzen Bewegung $f(\alpha) \geqq f(\alpha_0)$ sein muss; ist daher ursprünglich $\alpha_0 = 1$, d.~h.\ ist die ursprüngliche Gestalt der ruhenden flüssigen Masse eine Kugel, so folgt, dass stets $\alpha = \alpha_0 = 1$ bleiben muss. Nehmen wir dagegen an, dass $\alpha_0 < 1$, dass also die ursprüngliche Gestalt ein abgeplattetes Sphäroid ist, so ergiebt sich, dass während der ganzen Bewegung $\alpha_0 \leqq \alpha \leqq \alpha_1$ sein muss, wo $\alpha_1$ die zweite Wurzel der Gleichung $f(\alpha) = f(\alpha_0)$ bedeutet, von der wir wissen, dass sie über der Einheit liegt. In der That wird nun $\alpha$ alle Werthe des Intervalls von $\alpha_0$ bis $\alpha_1$, und wieder zurück von $\alpha_1$ bis $\alpha_0$ periodisch, und jedesmal nach Verlauf derselben Zeit
\[
\tau = \frac{1}{\sqrt{8\varepsilon\pi}} \int\limits_{\alpha_0}^{\alpha_1} d\alpha \sqrt{\frac{2 + \dfrac{1}{\alpha^3}}{f(\alpha) - f(\alpha_0)}}
\]
durchlaufen; man überzeugt sich hiervon sogleich, wenn man bedenkt, dass $\frac{d\alpha}{dt}$ nur dann sein Zeichen ändern kann, wenn $\alpha = \alpha_0$ oder $= \alpha_1$ ist, und dass $\frac{d^2\alpha}{dt^2}$ im ersten Falle einen positiven, im zweiten einen negativen Werth hat, und wenn man ferner berücksichtigt, dass der vorstehende Werth von $\tau$ endlich ist, da an den Grenzen des bestimmten Integrals die Function $f(\alpha) - f(\alpha_0)$ von derselben Ordnung unendlich klein wird, wie $\alpha - \alpha_0$ oder $\alpha - \alpha_1$. Die Bewegung besteht also aus isochronen Schwingungen, in welchen die Flüssigkeit durch die Kugelgestalt hindurchgehend abwechselnd die Form eines verlängerten und die eines abgeplatteten Ellipsoides annimmt. Natürlich würde die Bewegung genau dieselbe sein, wenn das Sphäroid ursprünglich ein verlängertes wäre; es würde dann nur $\alpha_0$ mit $\alpha_1$ zu vertauschen sein.

Der Charakter der Bewegung bleibt auch dann noch derselbe, wenn das Sphäroid seine Bewegung nicht aus der Ruhe beginnt, wenn nur die Anfangsgeschwindigkeit in Bezug auf die Anfangsgestalt unterhalb einer gewissen Grenze \DWPage{II}{296}liegt, welche durch die Bedingung
\[
\left(2 + \frac{1}{\alpha_0^3}\right)\left(\frac{d\alpha}{dt}\right)_0^2 < 8\varepsilon\pi f(\alpha_0)
\]
bestimmt wird. Ist dagegen diese Bedingung nicht erfüllt, also
\[
\left(2 + \frac{1}{\alpha_0^3}\right)\left(\frac{d\alpha}{dt}\right)_0^2 \geqq 8\varepsilon\pi f(\alpha_0),
\]
so kann $\frac{d\alpha}{dt}$ nach Verlauf einer endlichen Zeit niemals verschwinden; denn bezeichnet $k$ eine nicht negative Constante, so wird das Integral
\[
\frac{1}{\sqrt{8\varepsilon\pi}} \int\limits_{\alpha_0}^{\alpha} d\alpha \sqrt{\frac{2 + \dfrac{1}{\alpha^3}}{f(\alpha) + k}}
\]
mit unendlich wachsendem $\alpha$, und das Integral
\[
\frac{1}{\sqrt{8\varepsilon\pi}} \int\limits_{\alpha}^{\alpha_0} d\alpha \sqrt{\frac{2 + \dfrac{1}{\alpha^3}}{f(\alpha) + k}}
\]
mit unendlich abnehmendem $\alpha$ über alle Grenzen wachsen. Ist daher $\left(\frac{d\alpha}{dt}\right)_0$ positiv, so wird $\frac{d\alpha}{dt}$ stets positiv bleiben und sich unbegrenzt dem Werth
\[
\sqrt{\left(1 + \frac{1}{2\alpha_0^3}\right)\left(\frac{d\alpha}{dt}\right)_0^2 - 4\varepsilon\pi f(\alpha_0)}
\]
nähern, während $\alpha$ mit $t$ unbegrenzt wächst; das Ellipsoid wird sich also unbegrenzt verlängern. Ist dagegen $\left(\frac{d\alpha}{dt}\right)_0$ negativ, so wird $\frac{d\alpha}{dt}$ stets negativ bleiben und dem absoluten Werth nach mit $\alpha$ unbegrenzt abnehmen, während $t$ über alle Grenzen wächst; das Ellipsoid wird sich daher unbegrenzt abplatten.

In allen diesen Fällen wird aber die Function $\sigma$ niemals negative Werthe annehmen, so dass diese Bewegungen ohne Annahme eines äusseren Druckes physisch möglich sind.

\par\Needspace{7\baselineskip}%
\DWSection{\S~8.}

Wir wollen jetzt zu dem Falle übergehen, in welchem $\varrho_0$ von Null verschieden ist, also während der ganzen Bewegung Rotation stattfindet. Zufolge \DWPage{II}{297}der am Ende des \S~6 angeführten Eigenschaften der Function $f(\alpha)$ und ihrer Derivirten $f'(\alpha)$ giebt es stets einen und nur einen Werth $\delta$, welcher der Gleichung
\[
f'(\delta) = \frac{\varrho_0^2}{\alpha_0^2}
\]
genügt, und zwar ist $0 < \delta < 1$. Betrachten wir nun die Function
\[
\psi(\alpha) = f'(\delta)\alpha - f(\alpha),
\]
so ergiebt sich leicht, dass $\psi(0) = 0$ und dass $\psi(\alpha)$, wenn $\alpha$ von $0$ bis $\delta$ wächst, beständig abnimmt, also negativ wird und für $\alpha = \delta$ den kleinsten Werth $\psi(\delta)$ erreicht, der also ebenfalls negativ ist; wächst dann $\alpha$ weiter, so wächst auch $\psi(\alpha)$ und zwar mit $\alpha$ über alle Grenzen. Die Gleichungen der Bewegung nehmen nun die folgenden Formen an
\begin{gather*}
\frac{\sigma}{D^2}\left(2a\Sic{30} + \frac{1}{\alpha^2}\right) = 2\varepsilon\pi(1 - f'(\delta)\alpha^2) + \tfrac{3}{4}\left(\frac{1}{\alpha}\frac{d\alpha}{dt}\right)^2, \\
2\left(2 + \frac{1}{\alpha^3}\right)\frac{d^2\alpha}{dt^2} - \frac{3}{\alpha^4}\left(\frac{d\alpha}{dt}\right)^2 + 8\varepsilon\pi\psi'(\alpha) = 0, \\
\left(2 + \frac{1}{\alpha^3}\right)\left(\frac{d\alpha}{dt}\right)^2 + 8\varepsilon\pi\psi(\alpha) = 8\varepsilon\pi[\psi(\alpha_0) + k],
\end{gather*}
in denen zur Abkürzung
\[
\frac{d\psi(\alpha)}{d\alpha} = f'(\delta) - f'(\alpha) = \psi'(\alpha); \quad
\left(2 + \frac{1}{\alpha_0^3}\right)\left(\frac{d\alpha}{dt}\right)_0^2 = 8\varepsilon\pi k
\]
gesetzt ist. Hieraus geht zunächst hervor, dass für die ganze Dauer der Bewegung
\[
\psi(\alpha) \leqq \psi(\alpha_0) + k,
\]
und folglich $\alpha$ stets unterhalb einer angebbaren endlichen Grenze liegen muss; das Vorhandensein auch der geringsten anfänglichen Rotationsbewegung verhindert also eine unbegrenzte Verlängerung des Sphäroids.

Da ferner $\psi(\delta)$ der algebraisch kleinste Werth der Function $\psi(\alpha)$ ist, so haben wir je nach dem Werth der Constante $\psi(\alpha_0) + k$ nur drei Fälle zu unterscheiden.
\[
1)\qquad \psi(a_0\Sic{31}) + k = \psi(\delta).
\]

Dies ist, da $k$ nicht negativ sein kann, nur dann möglich, wenn $k = 0$ \DWPage{II}{298}und $\alpha_0 = \delta$, also
\[
\left(\frac{d\alpha}{dt}\right)_0 = 0 \quad \text{und} \quad \varrho_0^2 = \alpha_0^2 f'(\alpha_0), \quad \text{also} \quad \alpha_0 < 1
\]
ist; in diesem Falle muss $\alpha$ constant $= \alpha_0$ bleiben, sodass die Bewegung in einer gleichförmigen Rotation eines abgeplatteten Sphäroids von unveränderlicher Gestalt um die kleine Axe besteht, was der zuerst von \textsc{Maclaurin} behandelte Fall ist. Bekanntlich ist erforderlich, dass der Werth von $\varrho_0^2$ einen bestimmten numerischen Werth $0{,}2246\ldots$ nicht übersteigt; für jeden unterhalb dieser Grenze liegenden Werth von $\varrho_0^2$ existiren zwei verschiedene entsprechende Sphäroide, die identisch werden, wenn $\varrho_0^2$ diesen Grenzwerth selbst erreicht. Ferner leuchtet ein, dass die Grösse $\sigma$ dann einen unveränderlichen positiven Werth hat, dass also die Bewegung wieder ohne einen äusseren Druck physisch möglich ist. Endlich ergiebt sich auch umgekehrt, dass $\alpha$ nur unter den Bedingungen dieses Falles constant sein kann.
\[
2)\qquad \psi(\delta) < \psi(\alpha_0) + k < 0.
\]

Dieser Fall ist, da $k$ nicht negativ sein kann, nur dann möglich, wenn
\[
\varrho_0^2 < \alpha_0 f(\alpha_0),
\]
und ausserdem der absolute Werth von $\left(\frac{d\alpha}{dt}\right)_0$ eine von $\varrho_0$ und $\alpha_0$ abhängige Grenze nicht übersteigt. Die Gleichung $\psi(\alpha) = \psi(\alpha_0) + k$ hat dann zwei bestimmte Wurzeln $\alpha'$ und $\alpha'' > \alpha'$, und zwar ist $0 < \alpha' < \delta$. Hieraus folgt, dass $\alpha$ stets zwischen den beiden Grenzen $\alpha'$ und $\alpha''$ liegen muss, und in der That wird $\alpha$ abwechselnd diese beiden Grenzwerthe, stets nach Verlauf derselben Zeit
\[
\tau = \frac{1}{\sqrt{8\varepsilon\pi}} \int\limits_{\alpha'}^{\alpha''} d\alpha \sqrt{\frac{2 + \dfrac{1}{\alpha^3}}{k + \psi(\alpha_0) - \psi(\alpha)}}
\]
erreichen; die Rotationsgeschwindigkeit ist bei dem Minimumwerth $\alpha'$ zu klein, bei dem Maximumwerth $\alpha''$ zu gross, als dass die flüssige Masse ihre augenblickliche Gestalt beibehalten könnte. Auch ist zu bemerken, dass, wenn die Rotationsgeschwindigkeit im Augenblicke der grössten Verlängerung des Sphäroids einen gewissen Werth übersteigt, diese Bewegung nur unter der Wirkung eines hinreichend starken äusseren Druckes physisch möglich ist.

\par\medskip\noindent\DWPage{II}{299}\hfill$3)\qquad \psi(\alpha_0) + k \geqq 0.$\hfill\null\par\medskip

In diesem Falle hat die Gleichung $\psi(\alpha) = \psi(\alpha_0) + k$ eine einzige Wurzel, und es wird daher entweder von vornherein, oder wenigstens nach Ablauf einer endlichen Zeit das Sphäroid anfangen, sich immer mehr und ohne Grenzen abzuplatten. Auch hier gilt die eben gemachte Bemerkung über die physische Möglichkeit der Bewegung.

\par\Needspace{7\baselineskip}%
\DWSection{\S~9.}

Die soeben behandelten Fälle bieten die Eigenthümlichkeit dar, dass in ihnen die Werthe der drei in \S~4 mit \(P',\ Q',\ R'\) bezeichneten Verbindungen während der ganzen Dauer der Bewegung verschwinden. Es erschien nun der Mühe werth, zu untersuchen, ob ausser den genannten Fällen noch andere möglich sind, welche dieselbe Eigenschaft besitzen. Durch eine sorgfältige Analyse ergab sich, dass noch zwei andere solche Bewegungen mit den Fundamentalgleichungen \((a)\) in Uebereinstimmung gebracht werden können. Die erste derselben wird durch die Gleichungen
\[
\begin{gathered}
 x=la,\quad y=m'b,\quad z=n''c;\quad lm'n''=1;\\[.4em]
 l\frac{d^2l}{dt^2}=\frac{2\sigma}{A^2}-2\varepsilon\pi
 \int\limits_0^\infty\frac{ds}{\mathit{\Delta}}\cdot\frac{l^2}{A^2l^2+s},\\[.4em]
 m'\frac{d^2m'}{dt^2}=\frac{2\sigma}{B^2}-2\varepsilon\pi
 \int\limits_0^\infty\frac{ds}{\mathit{\Delta}}\cdot\frac{m^{\prime 2}}{B^2m^{\prime 2}+s},\\[.4em]
 n''\frac{d^2n''}{dt^2}=\frac{2\sigma}{C^2}-2\varepsilon\pi
 \int\limits_0^\infty\frac{ds}{\mathit{\Delta}}\cdot\frac{n^{\prime\prime 2}}{C^2n^{\prime\prime 2}+s}
\end{gathered}
\]
ausgedrückt, in denen zur Abkürzung
\[
 \mathit{\Delta}=\sqrt{\left(1+\frac{s}{A^2l^2}\right)
 \left(1+\frac{s}{B^2m^{\prime 2}}\right)
 \left(1+\frac{s}{C^2n^{\prime\prime 2}}\right)}
\]
gesetzt ist\footnote{Diese Gleichungen finden sich an verschiedenen Stellen, aber ohne weitere Discussion, in den von \textsc{Dirichlet} hinterlassenen Papieren.}; allein hier reicht das von dem Princip der lebendigen Kraft herrührende Integral nicht aus, um das Problem auf Quadraturen zurückzuführen.

Der zweite Fall, welcher sich bei der Untersuchung auf eine eigenthümliche Weise von den übrigen absondert, giebt das schöne von \textsc{Jacobi} gefundene Resultat, dass ein dreiaxiges Ellipsoid, dessen Axen \(A,\ B,\ C\) der Bedingung
\[
\begin{gathered}
 \int\limits_0^\infty\frac{ds}{\mathit{\Delta}}\cdot
 \frac{1}{\left(1+\dfrac{s}{A^2}\right)\left(1+\dfrac{s}{B^2}\right)}
 =
 \int\limits_0^\infty\frac{ds}{\mathit{\Delta}}\cdot\frac{1}{1+\dfrac{s}{C^2}};\\[.4em]
 \mathit{\Delta}=\sqrt{\left(1+\frac{s}{A^2}\right)
 \left(1+\frac{s}{B^2}\right)\left(1+\frac{s}{C^2}\right)}
\end{gathered}
\]
\DWPage{II}{300}genügen, um die kleinste Axe \(C\) mit constanter Winkelgeschwindigkeit, deren Quadrat
\[
 k^2=\frac{2\varepsilon\pi}{A^2B^2}
 \int\limits_0^\infty\frac{s\,ds}
 {\mathit{\Delta}\left(1+\dfrac{s}{A^2}\right)\left(1+\dfrac{s}{B^2}\right)}
\]
ist, rotiren kann, so dass
\[
 x=a\cos kt+b\sin kt,\quad y=-a\sin kt+b\cos kt,\quad z=c
\]
die Gleichungen der Bewegung sind.

Aus dieser Untersuchung ergiebt sich also auch das Resultat, dass ein flüssiges homogenes Ellipsoid, dessen Elemente sich gegenseitig nach dem \textsc{Newton}'schen Gesetze anziehen, nur dann wie ein fester Körper um seinen Schwerpunkt rotiren kann, wenn die Bewegung um eine feste, mit einer der Hauptaxen des Ellipsoids zusammenfallende Axe geschieht, was der von \textsc{Maclaurin} und \textsc{Jacobi} untersuchte Fall ist\footnote{Diese Bemerkung ist fast wörtlich einem Briefe \textsc{Dirichlet}'s an Herrn \textsc{Kronecker} entnommen.}; offenbar nämlich würden ausser den Gleichungen \(P'=0,\ Q'=0,\ R'=0\) noch die Bedingungen \(P=1,\ Q=1,\ R=1\) zu erfüllen sein, wodurch die übrigen ausser den beiden soeben erwähnten Fällen ausgeschlossen werden.

Die geometrische Bedeutung der Gleichungen \(P'=0,\ Q'=0,\ R'=0\) besteht darin, dass diejenigen Elemente der flüssigen Masse, welche anfänglich auf den drei Coordinatenaxen, also auf den Hauptaxen liegen, auch während der ganzen Bewegung drei zu einander senkrechte Gerade erfüllen; da nun andererseits aus der linearen Natur der Ausdrücke für \(x,\ y,\ z\) erhellt, dass solche Theilchen der flüssigen Masse, welche ursprünglich in drei conjugirten Durchmessern liegen, dieselbe Eigenschaft stets beibehalten, so ist der eigentliche Sinn der erwähnten drei Gleichungen der, dass die drei Hauptaxen des Ellipsoids stets von denselben Elementen der flüssigen Masse gebildet werden. Es lag nun nahe, eine verwandte Hypothese zu machen, die nämlich, dass die Richtungen der drei Hauptaxen stets unverändert bleiben; bedient man sich der in \S~4 eingeführten Bezeichnungen, so wird diese Forderung durch die drei Gleichungen \(T=0,\ T'=0,\ T''=0\) ausgedrückt und sie ist offenbar sowohl in dem ersten der beiden in diesem Paragraphen erwähnten Fälle, als auch in demjenigen erfüllt, welcher vorher (in \S~6--8) ausführlich behandelt ist; ausserdem ergab aber die Durchführung dieser Hypothese noch einen dritten Fall, \DWPage{II}{301}welcher ein schönes Seitenstück zu dem soeben angeführten von \textsc{Jacobi} herrührenden Satze bildet und sich auf folgende Weise aussprechen lässt:

Ein jedes dreiaxige Ellipsoid, welches dem Satze von \textsc{Jacobi} genügt, kann auch seine äussere Gestalt und \emph{Lage} unverändert beibehalten, wenn eine innere Bewegung der Elemente stattfindet, die durch die Gleichungen
\[
 x=a\cos kt+b\frac{A}{B}\sin kt,\quad y=-a\frac{B}{A}\sin kt+b\cos kt,\quad z=c
\]
ausgedrückt wird, in denen die Constante \(k\) die frühere Bedeutung hat; jedes Theilchen beschreibt eine Ellipse, deren Gleichungen
\[
 \frac{x^2}{A^2}+\frac{y^2}{B^2}=\frac{a^2}{A^2}+\frac{b^2}{B^2};\quad z=c
\]
sind, und zwar in derselben Weise, wie wenn es isolirt wäre und gegen den Mittelpunkt seiner Bahn durch eine der Entfernung proportionale Kraft angezogen würde, deren Maass für die Einheit der Entfernung gleich \(k^2\) ist.
\DWRule

\DWHyph{french}%
\par\Needspace{25\baselineskip}%
\DWItemTitle{26_abel}{XXVI}{303}{Démonstration d'un théorème d'Abel.}{Par G.~Lejeune Dirichlet.\\ Liouville, Journal de Mathématiques pures et appliquées, Série~II, Tome~VII.\ 1863\Sic{32}, p.~253--255.}{Demonstration d'un theoreme d'Abel}

\begin{center}
\DWPage{II}{305}{\small [Note de M.~\scn{Lejeune Dirichlet} communiquée par M.~\scn{Liouville}.]\par}
\end{center}
\DWRule[0.18\linewidth]

Il s'agit de prouver que si la série
\[
  a_0 + a_1 + a_2 + \cdots + a_n + \cdots
\]
est convergente et a pour somme $A$, la somme de la série
\[
  a_0 + a_1\varrho + a_2\varrho^2 + \cdots + a_n\varrho^n + \cdots,
\]
qui sera convergente à fortiori en prenant la variable $\varrho$ positive et inférieure à l'unité, tendra vers la limite $A$, lorsque l'on fera tendre indéfiniment $\varrho$ vers l'unité. Causant un jour avec mon excellent et si regrettable ami \scn{Lejeune Dirichlet}, je lui disais que je trouvais assez difficile à exposer (et même à comprendre) la démonstration qu'\scn{Abel} a donnée de ce théorème important; \scn{Dirichlet} se mit sur-le-champ à écrire sous mes yeux, et dans le seul but de me venir en aide, la Note ci-après, qui m'a été d'un grand secours et qu'on me saura gré de livrer au public. Le mode de démonstration qu'on y trouve comporte de nombreuses applications et m'a été souvent utile dans mes leçons au Collège de France.

Je transcris textuellement la Note de \scn{Dirichlet} sans y rien ajouter, et bien entendu sans y rien changer.

\quotedblbase{}Il résulte de la convergence supposée de la série
\[
  A = a_0 + a_1 + a_2 + \cdots + a_n + \text{etc.},
\]
que la somme
\[
  s_n = a_0 + a_1 + \cdots + a_n
\]
reste toujours numériquement inférieure à une certaine constante $k$ et converge vers la limite $A$, lorsque $n$ croît indéfiniment. Considérons maintenant la série
\[
  S = a_0 + a_1\varrho + a_2\varrho^2 + \cdots + a_n\varrho^n + \text{etc.},
\]
la quantité $\varrho$ étant supposée positive et inférieure à l'unité; en y remplaçant \DWPage{II}{306}$a_0, a_1, a_2$, etc., par $s_0, s_1 - s_0, s_2 - s_1$, etc., elle prendra la forme
\[
  S = s_0 + (s_1 - s_0)\varrho + (s_2 - s_1)\varrho^2 + \cdots + (s_n - s_{n-1})\varrho^n + \text{etc.}
\]
et ensuite celle-ci, en ordonnant autrement,
\[
  S = (1 - \varrho)(s_0 + s_1\varrho + s_2\varrho^2 + \cdots + s_n\varrho^n + \cdots),
\]
transposition, qui ne souffre aucune difficulté, puisqu'elle se réduit à ajouter à la somme des $n+1$ premiers termes le terme $-s_n\varrho^{n+1}$, qui s'évanouit pour $n = \infty$.\textquotedblleft{}

\quotedblbase{}Voyons maintenant vers quelle limite converge $S$, lorsque la variable positive $\varepsilon = 1 - \varrho$ devient infiniment petite. Décomposons pour cela $S$ en deux parties, comprenant l'une les $n$ premiers termes et l'autre tous les termes suivants, et faisons croître $n$ à mesure que $\varepsilon$ décroît, mais assez lentement pour que la limite de $n\varepsilon$ soit zéro. La première partie
\[
  (1 - \varrho)(s_0 + s_1\varrho + \cdots + s_{n-1}\varrho^{n-1}),
\]
étant numériquement moindre que $n\varepsilon k$, converge vers zéro. Quant à la seconde
\[
  (1 - \varrho)(s_n\varrho^n + s_{n+1}\varrho^{n+1} + \cdots)
\]
on pourra lui donner la forme
\[
  P(1 - \varrho)(\varrho^n + \varrho^{n+1} + \cdots) = P\varrho^n = P(1 - \varepsilon)^n,
\]
$P$ désignant une valeur comprise entre la plus grande et la plus petite des quantités $s_n, s_{n+1}, \ldots$. Or ces dernières convergeant toutes vers la limite $A$, il en sera de même pour $P$, et comme d'un autre côté le facteur $(1 - \varepsilon)^n$, en vertu de l'hypothèse faite plus haut, converge évidemment vers l'unité, il est prouvé, que la limite de $S$, lorsque la variable positive $\varrho < 1$ s'approche indéfiniment de l'unité, est la somme même $A$ de la série considérée en premier lieu.\textquotedblleft{}

Je ne pense pas que personne puisse songer désormais à demander de nouveaux éclaircissements.

\DWRule

\DWHyph{german}%
\DWDivTitle{anhang}{307}{Anhang.}{}

\DWHyph{german}%
\DWItemTitle{27_kummer}{XXVII}{309}{Gedächtnissrede auf Gustav Peter Lejeune Dirichlet.}{Von E. E. Kummer.\\ Aus den Abhandlungen der Königl. Akademie der Wissenschaften zu Berlin 1860.}{Gedächtnissrede auf Dirichlet (E. E. Kummer)}

\begin{center}
\DWPage{II}{311}{\large\bfseries Gedächtnissrede auf Gustav Peter Lejeune Dirichlet}\\[0.35em]
{\small von}\\[0.25em]
{\normalsize \scn{E. E. Kummer}.}\\[0.35em]
{\small [Gelesen in der öffentlichen Sitzung der Königl. Akademie der Wissenschaften am 5.~Juli 1860.]}
\end{center}
\DWRule[0.14\linewidth]

Es ist nicht zehn Jahre her, dass die drei Männer, denen unser deutsches Vaterland eine neue Blüthenperiode der mathematischen Wissenschaften verdankt, \scn{Gauss}, \scn{Jacobi} und \scn{Dirichlet} noch lebten und noch thätig arbeiteten, den alten Ruhm tiefer Erkenntniss der abstractesten, sowie der concret in der Natur verwirklichten mathematischen Wahrheiten, welchen vor allen \scn{Kepler} und \scn{Leibnitz} der deutschen Nation erworben hatten, glänzend zu erneuern und zu befestigen. Unsere Akademie hatte damals das Glück, zwei dieser hervorragenden Männer als active Mitglieder zu besitzen, \scn{Jacobi} und \scn{Dirichlet}, welche persönlich befreundet, durch freie Mittheilung ihrer tiefen mathematischen Gedanken sich gegenseitig anregten und förderten, und auf die allgemeine Entwickelung der mathematischen Wissenschaften den nachhaltigsten Einfluss ausübten. \scn{Jacobi}'s frühzeitiger Tod war der erste unersetzliche Verlust, welcher die in unserem Vaterlande zur Blüthe entfaltete Wissenschaft traf. Die Bedeutung der Schöpfungen dieses mit seltenem Geiste begabten Forschers, die hervorragende Stellung, die er in der Geschichte der Mathematik für alle Zeiten einnehmen wird, hat \scn{Dirichlet} in der heut vor acht Jahren an dieser Stelle gehaltenen Gedächtnissrede so tiefeingehend und wahr geschildert, dass er dadurch dem Andenken des Dahingeschiedenen das schönste und würdigste Denkmal errichtet hat. Als vier Jahre nach \scn{Jacobi} der greise \scn{Gauss} in dem unbestrittenen Ruhme des ersten Mathematikers seiner Zeit aus dem Leben schied, hatte dieser grosse allgemeine Verlust für unsere Akademie noch die beklagenswerthe Folge, dass \scn{Dirichlet}, als der einzige würdige Nachfolger des grossen Mannes, nach \DWPage{II}{312}Göttingen berufen, aus der Zahl ihrer anwesenden Mitglieder austrat. Die Akademie, welche diesen Verlust weder abwehren noch ersetzen konnte, wahrte sich durch seine Wahl zu ihrem ordentlichen, auswärtigen Mitgliede das Recht, \scn{Dirichlet} auch ferner als den ihrigen betrachten zu dürfen; für seine speciellen Fachgenossen aber blieb er der lebendige Mittelpunkt ihrer Forschungen und Arbeiten, bis der Tod seinem Leben und Wirken ein Ziel setzte. Unsere Akademie, welcher \scn{Dirichlet} siebenundzwanzig Jahre lang angehört hat, in deren Schriften seine unvergänglichen Meisterwerke niedergelegt sind, hat das Recht, den wissenschaftlichen Ruhm dieses grossen Mathematikers als ihren eigenen zu betrachten, sie vor allen anderen hat darum auch die Pflicht, sein Andenken zu bewahren und durch eine öffentliche Gedächtnissrede ihm die letzte akademische Ehre zu erweisen. Die Verehrung, welche ich selbst für den Dahingeschiedenen stets gehegt habe, die Freundschaft, die er mir geschenkt und mehr als zwanzig Jahre hindurch bewahrt hat, sowie die nahe Beziehung, in welcher meine eigenen Studien zu seinen wissenschaftlichen Arbeiten stehen, haben mich bewogen, hier vor dieser hochansehnlichen Versammlung das Wort zu übernehmen, um die grosse wissenschaftliche Bedeutung seiner Meisterwerke zu schildern, und zugleich in wenigen Zügen ein Bild seines Lebens und seines Charakters zu entwerfen, der edel und rein war wie seine Schriften. Ich weiss, dass ich die mir gestellte Aufgabe nur sehr unvollkommen werde lösen können, nicht allein aus dem sachlichen Grunde, dass die wahre Bedeutung der geistigen Schöpfungen grosser Männer oft erst im weiteren geschichtlichen Verlaufe der Wissenschaft richtig erkannt und gewürdigt werden kann, wo sie nicht selten zu Ausgangspunkten reich sich entfaltender Theorieen werden, sondern auch wegen meiner eigenen Schwäche, für welche ich mir erlauben muss, Ihre gütige Nachsicht in Anspruch zu nehmen.

\scn{Gustav Peter Lejeune Dirichlet} wurde den 13.~Februar 1805 in Düren geboren. Sein Vater, welcher daselbst die Stelle des Postdirectors bekleidete, ein sanfter, gefälliger und liebenswürdiger Mann, und seine in sehr hohem Alter jetzt noch lebende Mutter, eine geistvolle fein gebildete Frau, gaben dem von der Natur mit mehr als gewöhnlichen Anlagen ausgestatteten Knaben eine sehr sorgfältige Erziehung. Seinen ersten Unterricht erhielt er in einer Elementarschule, und als diese nicht mehr für ihn genügend befunden wurde, in einer Privatschule; dabei wurde er, um später ein Gymnasium besuchen zu können, im Lateinischen noch besonders unterrichtet. Seine grosse Vorliebe für die \DWPage{II}{313}Mathematik zeigte sich schon sehr früh, denn damals, als er noch nicht zwölf Jahre alt war, verwendete er sein Taschengeld zum Ankauf mathematischer Bücher, mit denen er sich besonders des Abends sehr fleissig beschäftigte; wenn man ihm dann sagte, er könne sie ja doch nicht verstehen, so erwiederte er: ich lese sie so lange, bis ich sie verstehe. Seine Eltern hatten den Wunsch, dass er Kaufmann werden möchte, als er aber entschiedene Abneigung dagegen zeigte, gaben sie nach und schickten ihn im Jahre 1817 nach Bonn auf das Gymnasium.

Durch freundliche Mittheilung des Herrn Professor \scn{Elvenich} in Breslau, welcher damals als Student in Bonn mit dem jungen \scn{Dirichlet} in einem Hause wohnte, und welchem dessen Beaufsichtigung und Leitung von den sorgsamen Eltern dringend anempfohlen war, bin ich in den Stand gesetzt, folgende treue und lebendige Darstellung des in jener Zeit etwa dreizehnjährigen Knaben zu geben. Er zeichnete sich in seinem Betragen durch Anstand und gute Sitten sehr vortheilhaft aus, und die Unbefangenheit und Offenheit seines ganzen Wesens bewirkte, dass alle, die mit ihm zu thun hatten, ihm herzlich gewogen waren. Sein Fleiss war geregelt, doch vorzugsweise der Mathematik und Geschichte zugewendet. Er studirte, wenn er auch keine Schularbeiten zu machen hatte, denn auch dann war sein reger Geist stets mit würdigen Gegenständen des Nachdenkens beschäftigt. Grosse historische Ereignisse, wie namentlich die französische Revolution und öffentliche Angelegenheiten, interessirten ihn in hohem Grade, und er urtheilte über diese und andere Dinge mit einer für seine Jugend ungewöhnlichen Selbständigkeit vom Standpunkte einer freisinnigen Denkweise, welche eine Frucht seiner elterlichen Erziehung sein mochte. Alles Rohe und Unedle war ihm stets zuwider, aber auch Spiele und andere jugendliche Vergnügungen hatten für ihn fast gar keinen Reiz, während er gesellige Unterhaltungen liebte und besonders an Gesprächen über Politik und historische Stoffe sich gern und lebhaft betheiligte. Ueberhaupt bewegte sich sein Geist, dessen hervorragende Eigenschaft Scharfsinn war, in einer viel höheren Sphäre, als es bei anderen dieses Alters der Fall zu sein pflegt.

Auf dem Bonner Gymnasium blieb \scn{Dirichlet} nur zwei Jahre und vertauschte dasselbe sodann mit dem Jesuiter-Gymnasium in Köln, welchem seine Eltern aus mir unbekannten Gründen den Vorzug gaben. Hier hatte er zu seinem Lehrer in der Mathematik den nachmals durch die Entdeckung des nach ihm benannten Gesetzes des elektrischen Leitungswiderstandes berühmt \DWPage{II}{314}gewordenen \scn{Georg Simon Ohm}, durch dessen Unterricht, so wie durch fleissiges eigenes Studium mathematischer Werke, er in dieser Wissenschaft sehr bedeutende Fortschritte machte und sich einen ungewöhnlichen Umfang von Kenntnissen erwarb. Er vernachlässigte aber dabei die übrigen Disciplinen keineswegs und machte den Cursus auf dem Gymnasium sehr rasch durch, so dass er schon im Jahre 1821, als er erst sechzehn Jahre alt war, das Abgangszeugniss für die Universität erlangte und nach Hause zurückkehrte, um mit seinen Eltern über die Wahl seines künftigen Berufes zu verhandeln. Es war sehr natürlich, dass diese seinem eigenen Entschlusse Mathematik zu studiren mit der ernstlichen Mahnung entgegentraten, durch ein praktischeres Studium, als welches sie ihm die Jurisprudenz vorschlugen, sein Fortkommen in der Welt zu sichern; er erklärte ihnen hierauf bescheiden aber fest, dass wenn sie es verlangten, er ihnen folgsam sein werde, dass er aber von seinem Lieblingsstudium nicht lassen könne und wenigstens die Nächte demselben widmen werde. Die eben so vernünftigen als zärtlichen Eltern gaben hierauf dem entschiedenen Wunsche ihres Sohnes nach.

Das mathematische Studium auf den preussischen und den übrigen deutschen Universitäten lag damals arg darnieder. Die Vorlesungen, welche sich nur wenig über das Gebiet der Elementar-Mathematik erhoben, waren keineswegs geeignet, den Drang nach tieferer Erkenntniss zu befriedigen, der den jungen \scn{Dirichlet} beseelte, auch gab es ausser dem einen grossen Namen \scn{Gauss} in Deutschland keinen anderen, der auf ihn eine besondere Anziehungskraft hätte ausüben können. In Frankreich dagegen, und namentlich in Paris, stand die Mathematik damals noch in ihrer vollen Blüthe, und ein Kreis von Männern, deren grosse Namen in der Geschichte der mathematischen Wissenschaften für alle Zeiten glänzen werden, arbeitete hier forschend und lehrend an der lebendigen Entwickelung und Verbreitung derselben. Hier lebte noch der grosse \scn{Laplace}, dem seine Mechanik des Himmels unbestritten den ersten Rang sicherte, und arbeitete noch an der Vollendung dieses Werkes und an einem Supplemente seiner Theorie der Wahrscheinlichkeit. \scn{Legendre}, bis in sein hohes Alter rastlos thätig, vervollkommnete seine Theorie der elliptischen Functionen durch die Entdeckung einer neuen Transformation derselben und bereitete die dritte Ausgabe seines Werkes über Zahlentheorie vor. \scn{Fourier}, der vor kurzem seine mathematische Wärmetheorie vollendet hatte, versammelte einen ausgewählten Kreis der talentvollsten jungen Mathematiker um sich, zu wissenschaftlichen und heiteren \DWPage{II}{315}Gesprächen. \scn{Poisson} bereicherte die Mechanik und die mathematische Physik durch eine Reihe der werthvollsten Abhandlungen. \scn{Cauchy} legte damals den Grund zu einer wesentlichen Verbesserung und Umgestaltung der gesammten Analysis, durch strengere Methoden und durch die Einführung der imaginären Variablen. Diese Männer und ausser ihnen noch eine ansehnliche Zahl anderer wissenschaftlicher Notabilitäten, von denen einige noch jetzt leben, wirkten zusammen, Paris zu dem glänzendsten Sitze der mathematischen Wissenschaften zu machen.

In richtiger Würdigung dieser Verhältnisse erkannte \scn{Dirichlet}, dass dies der Ort sei, wo er für seine mathematischen Studien den grössten Gewinn erwarten konnte, und da seine Eltern, welche noch von früherer Zeit her durch einige befreundete Familien mit Paris in Verbindung standen, gern ihre Einwilligung dazu gaben, so bezog er im Mai 1822 diese Hochschule der mathematischen Wissenschaften, in dem freudigen Bewusstsein sich jetzt ganz seinem Lieblingsstudium widmen zu können. Er hörte daselbst die Vorlesungen am \emph{Collège de France} und an der \emph{Faculté des Sciences}, wo er \scn{Lacroix}, \scn{Biot}, \scn{Hachette} und \scn{Francoeur} zu seinen Lehrern hatte. Ein Versuch, den er machte, auch den Vorlesungen an der \emph{École Polytechnique} als Hospitant beiwohnen zu dürfen, scheiterte daran, dass der Preussische Geschäftsträger in Paris, ohne besondere Autorisation von Seiten des Ministers \scn{von Altenstein}, es nicht übernehmen wollte, die Erlaubniss dazu bei dem französischen Ministerium auszuwirken.

Neben dem Hören der Vorlesungen und dem Durchdenken des in denselben ihm gebotenen Stoffes widmete \scn{Dirichlet} seine Zeit auch dem angestrengten Studium der vorzüglichsten mathematischen Schriften, und unter diesen vorzugsweise dem \scn{Gauss}ischen Werke über die höhere Arithmetik: \emph{Disquisitiones arithmeticae}. Dieses hat auf seine ganze mathematische Bildung und Richtung einen viel bedeutenderen Einfluss ausgeübt, als seine anderen Pariser Studien; er hat dasselbe auch nicht nur einmal oder mehreremal durchstudirt, sondern sein ganzes Leben hindurch hat er nicht aufgehört, die Fülle der tiefen mathematischen Gedanken, die es enthält, durch wiederholtes Lesen sich immer wieder zu vergegenwärtigen, weshalb es bei ihm auch niemals auf dem Bücherbrett aufgestellt war, sondern seinen bleibenden Platz auf dem Tische hatte, an welchem er arbeitete. Welche Anstrengung es ihn gekostet haben muss, sich in dieses ausserordentliche Werk hineinzuarbeiten, kann man daraus \DWPage{II}{316}abnehmen, dass mehr als zwanzig Jahre, nachdem es erschienen war, noch keiner der damals lebenden Mathematiker es vollständig durchstudirt und verstanden hatte, und dass selbst \scn{Legendre}, welcher der höheren Arithmetik einen grossen Theil seines Lebens gewidmet hatte, bei der zweiten Ausgabe seiner Zahlentheorie gestehen musste: er hätte gern sein Werk mit den \scn{Gauss}ischen Resultaten bereichert, aber die Methoden dieses Autors seien so eigenthümlich, dass er ohne die grössten Umwege, oder ohne die Rolle eines blossen Uebersetzers zu übernehmen, dieselben nicht hätte wiedergeben können. \scn{Dirichlet} war der erste, der dieses Werk nicht allein vollständig verstanden, sondern auch für andere erschlossen hat, indem er die starren Methoden desselben, hinter welchen die tiefen Gedanken verborgen lagen, flüssig und durchsichtig gemacht und in vielen Hauptpunkten durch einfachere, mehr genetische ersetzt hat, ohne der vollkommenen Strenge der Beweise das Geringste zu vergeben; er war auch der erste, der über dasselbe hinausgehend einen reichen Schatz noch tieferer Geheimnisse der Zahlentheorie offenbar gemacht hat.

\scn{Dirichlet}'s äusseres Leben in dem ersten Jahre seines Pariser Aufenthalts war höchst einfach und zurückgezogen. Seine Studien, welche nur einmal durch einen Anfall der natürlichen Pocken unterbrochen wurden, nahmen ihn vollständig in Anspruch und sein Umgang beschränkte sich auf einige Häuser, denen er empfohlen war, und auf einige junge Deutsche, welche sich ihrer Studien wegen dort aufhielten. Im Sommer des Jahres 1823 aber trat hierin eine Aenderung ein, welche für seine ganze allgemeine Bildung von der grössten Bedeutung war. Der General \scn{Foy}, ein geistvoller, vielseitig gebildeter Mann, nicht weniger durch die hervorragende Stellung, die er als Haupt der Opposition in der Deputirtenkammer und als einer der gefeiertsten Redner derselben einnahm, als durch seine glänzende militärische Laufbahn ausgezeichnet, dessen Haus eines der angesehensten und gesuchtesten in Paris war, suchte damals einen jungen Mann als Lehrer für seine Kinder, welcher dieselben hauptsächlich in der deutschen Sprache und Litteratur unterrichten sollte, und durch Vermittelung eines Freundes des Dirichlet'schen Hauses, Herrn \scn{Larchet de Chamont}, wurde ihm unser \scn{Dirichlet} empfohlen. Bei der ersten persönlichen Vorstellung machte das offene und bescheidene Wesen des jungen Mannes einen so günstigen Eindruck auf den General, dass er ihm unmittelbar darauf die Stellung als Lehrer seiner Kinder antrug, mit einem anständigen Gehalte und mit so geringen Verpflichtungen, dass ihm freie Zeit genug blieb, die angefangenen \DWPage{II}{317}Studien fortzusetzen. \scn{Dirichlet} ging mit Freuden darauf ein, nicht allein weil er dadurch in die Lage versetzt wurde, seinen Eltern keine Kosten mehr zu machen, sondern vorzüglich auch weil er von dem Aufenthalte in dem Hause eines so allseitig gebildeten, ausgezeichneten Mannes für seine äussere Weltbildung, in der er nach seinem eigenen Urtheile noch sehr zurück war, sich viel Gutes versprach. In dieser neuen Stellung fühlte er sich ausserordentlich zufrieden und glücklich, da Herr und Madame \scn{Foy} ihm überall die grösste Freundlichkeit und Zuvorkommenheit erwiesen und ihn wie ein Glied ihrer eigenen Familie betrachteten. Der Unterricht der Kinder, deren ältestes ein Mädchen von elf Jahren war, kostete ihn nur wenig Mühe, und die Frau Generalin, die das Deutsche, welches sie in ihrer Kindheit geübt, aber seitdem vollständig vergessen hatte, unter seiner Leitung eifrig und mit dem besten Erfolge wieder betrieb, vergalt ihm seine Mühe auf eben so angenehme als nützliche Weise, indem sie ihm durch Uebungen im Lesen des Französischen den fremden Accent seiner Aussprache abgewöhnte. Den grössten Einfluss übte aber der General auf ihn aus, durch das lebendige Beispiel eines thatkräftigen, edlen und fein gebildeten Mannes, welches er ihm gab, und dieser Einfluss erstreckte sich nicht bloss auf \scn{Dirichlet}'s äussere Bildung, seine Gewohnheiten und Neigungen, sondern auch auf seine Denk- und Handlungsweise und seine allgemeinen Lebensanschauungen. Von grosser Bedeutung für sein ganzes Leben war es auch, dass das Haus des Generals, welches ein Vereinigungspunkt der ersten Notabilitäten in Kunst und Wissenschaft der Hauptstadt Frankreichs war, und in welchem von den angesehensten Kammermitgliedern die grossen politischen Fragen verhandelt wurden, deren nächste, vorläufige Lösung das Jahr 1830 brachte, ihm zuerst Gelegenheit gab, das Leben in grossartigem Maassstabe zu sehen und sich daran zu betheiligen.

Durch alle diese neuen Eindrücke, welche er in sich aufnahm, durch die Beschäftigungen und Zerstreuungen, die mit seiner Stellung verbunden waren, liess sich \scn{Dirichlet} durchaus nicht von seinen mathematischen Studien ablenken, vielmehr arbeitete er gerade in dieser Zeit mit angestrengtem Fleisse an seiner ersten der Oeffentlichkeit übergebenen Schrift: \emph{Mémoire sur l'impossibilité de quelques équations indéterminées du cinquième degré}. Der Gegenstand dieser Abhandlung steht in der engsten Beziehung zu dem von \scn{Fermat} aufgestellten Satze, dass die Summe zweier Potenzzahlen von gleichen Exponenten niemals einer Potenz von demselben Exponenten gleich sein kann, \DWPage{II}{318}wenn diese Potenzen höher sind als die zweite. Dieser Satz, von welchem \scn{Fermat} angiebt, dass er ihn beweisen könne, welcher aber noch über 150 Jahre nach \scn{Fermat}, zu der Zeit als \scn{Dirichlet} sich mit demselben beschäftigte, trotz der angestrengten Bemühungen von \scn{Euler} und \scn{Legendre} nicht weiter, als für die dritten und vierten Potenzen hatte bewiesen werden können, kann zwar, als eine aus ihrem wissenschaftlichen Zusammenhange herausgenommene Einzelheit, keinen besonderen Werth beanspruchen, aber er hat dadurch eine ungewöhnlich hohe Bedeutung gewonnen, dass er, als ein, in dem damals noch ganz unbekannten Gebiete der Formen höherer Grade aufgesteckter, nah erscheinender und doch ferner Zielpunkt, auf die Richtung, welche die Zahlentheorie in ihrer geschichtlichen Entwickelung genommen hat, von dem entschiedensten Einflusse gewesen ist. \scn{Dirichlet}, indem er in seiner Arbeit die durch den \scn{Fermat}'schen Satz angegebene Richtung verfolgt, betrachtet die Summe zweier fünften Potenzen, über welche bis dahin noch nichts ermittelt war, und stellt sich die Aufgabe zugleich etwas allgemeiner, nämlich zu untersuchen, in welchen Fällen eine solche Summe einem gegebenen Vielfachen einer fünften Potenz nicht gleich sein könne. Er ebnet und sichert sich den Weg der Untersuchung durch einige neue Sätze über die allgemeinste Auflösung der Aufgabe: eine quadratische Form einer Potenzzahl gleich zu machen, und gelangt dazu, die Unmöglichkeit einer ganzen Klasse von Gleichungen des fünften Grades zu beweisen. Die \scn{Fermat}'sche Gleichung für die fünften Potenzen, deren eine nothwendig durch fünf theilbar sein müsste, ist nur für den Fall, dass diese zugleich eine gerade ist, mit in dieser Klasse enthalten; den anderen Fall aber, wo sie eine ungerade ist, hat kurze Zeit nachher \scn{Legendre}, indem er den von \scn{Dirichlet} eröffneten Weg noch etwas weiter verfolgte, gleichfalls als unmöglich nachgewiesen. Die Ehre, den Beweis dieses geschichtlich merkwürdigen Satzes eine ganze Stufe weiter geführt zu haben, hat \scn{Dirichlet} also mit \scn{Legendre} zu theilen.

Nicht allein die in einem der schwierigsten Theile der Zahlentheorie gewonnenen neuen Resultate, sondern auch die Bündigkeit und Schärfe der Beweise und die ausnehmende Klarheit der Darstellung sicherten dieser ersten Arbeit \scn{Dirichlet}'s einen glänzenden Erfolg. Die Pariser Akademie, welcher er sie überreichte, gestattete ihm die Vorlesung derselben in der Sitzung vom 11\textsuperscript{ten}~Juni 1825, und schon in der nächsten Sitzung vom 18\textsuperscript{ten}~desselben Monats statteten die Herren \scn{Lacroix} und \scn{Legendre} als Commissäre einen so günstigen Bericht darüber ab, dass die Akademie beschloss, sie in die Sammlung \DWPage{II}{319}der Denkschriften auswärtiger Gelehrter aufzunehmen. \scn{Dirichlet}'s Ruf als ausgezeichneter Mathematiker war hierdurch begründet, und als ein junger Mann, der eine grosse Zukunft erwarten liess, war er seitdem in den höchsten wissenschaftlichen Kreisen von Paris nicht bloss zugelassen, sondern auch gesucht. Er trat dadurch auch mit mehreren der angesehensten Mitglieder der Pariser Akademie in nähere Verbindung, unter denen besonders zwei hervorzuheben sind, nämlich \scn{Fourier}, der auf die Richtung seiner wissenschaftlichen Forschungen und \scn{Alexander von Humboldt}, der auf die fernere Gestaltung seines äusseren Lebens einen bedeutenden Einfluss ausgeübt hat.

\scn{Fourier}, welcher aus der Zeit seiner Jugend, wo er an der Gründung der \emph{École Normale} und der \emph{École Polytechnique} sich thätig betheiligt hatte, die Begeisterung für lebendige wissenschaftliche Mittheilung noch ungeschwächt bewahrte, und dem es ein inneres Bedürfniss war, das, was er Schönes und Grosses erforscht hatte, auch mündlich mitzutheilen, fand an \scn{Dirichlet} einen jungen Mann, dem er sein mathematisches Herz ganz eröffnen konnte und von dem er nicht bloss bewundert, sondern auch vollkommen verstanden wurde. Er zog ihn daher in den Kreis der ausgezeichneten jungen Mathematiker, die er um sich zu versammeln pflegte, mit denen er damals seine Wärmetheorie und seine, zum Zweck derselben erfundenen, neuen analytischen Methoden, so wie allerhand allgemeinere wissenschaftliche Gegenstände und Fragen in der ihm eigenen lebendigen und anziehenden Weise besprach. In diesem Kreise, welchem unter anderen auch der durch seinen Satz über die Wurzeln der algebraischen Gleichungen kurze Zeit darauf allgemein berühmt gewordene \scn{Sturm} angehörte, erhielt \scn{Dirichlet} mannichfache Anregung, namentlich aber wurde durch \scn{Fourier} sein Interesse für die mathematische Physik belebt, in welcher er später mit bedeutendem Erfolge gearbeitet hat; ebenso nehmen auch die \scn{Fourier}'schen Reihen und Integrale, welche erst durch \scn{Dirichlet}'s strenge Methoden ihre wahre wissenschaftliche Begründung erhalten haben, eine nicht unbedeutende Stelle in seinen späteren Arbeiten ein.

\scn{Alexander von Humboldt}, welcher damals in Paris lebte, hatte schon früher vom General \scn{Foy} \scn{Dirichlet} als einen ausgezeichneten Mathematiker preisen hören, ohne jedoch auf dieses Lob, da es nicht aus dem Munde eines Mannes von Fach kam, ein besonderes Gewicht zu legen; erst als \scn{Dirichlet} in Folge der günstigen Aufnahme, welche die Akademie seiner Schrift hatte zu Theil werden lassen, seinen Besuch bei \scn{Humboldt} machte, \DWPage{II}{320}wurde er demselben näher bekannt. \scn{Humboldt} empfing ihn mit der ausgezeichnetsten Freundlichkeit und Zuvorkommenheit, und schenkte ihm mit der Achtung vor seinem Talent und seiner wissenschaftlichen Tüchtigkeit zugleich auch die lebhafteste persönliche Theilnahme und Zuneigung, welche er ihm von da an unausgesetzt bewahrt und bethätigt hat. Schon bei diesem ersten Besuche gab \scn{Dirichlet} im Laufe des Gesprächs die Absicht zu erkennen, später in sein Vaterland zurückzukehren, und \scn{Humboldt}, welcher diesen Gedanken mit Freuden ergriff, bestärkte ihn in seinem Vorsatze, indem er ihn versicherte, dass es dort, bei der äusserst geringen Zahl ausgezeichneter deutscher Mathematiker, ihm nicht fehlen könne, sobald er es wünschte, eine sehr gute Stellung zu erhalten. Unter den damaligen Verhältnissen, wo soeben die mehrere Jahre hindurch fortgesetzten Unterhandlungen wegen \scn{Gauss}' Berufung nach Berlin hatten aufgegeben werden müssen, weil es an wenigen hundert Thalern fehlte, war diese Versicherung nicht so leicht zu erfüllen, und es gehörte bald nachher die unermüdliche Thätigkeit und der ganze Einfluss \scn{Humboldt}'s dazu, sie auch nur annähernd wahr zu machen.

Durch den im November 1825 erfolgten Tod seines hochverehrten Gönners, des Generals \scn{Foy} und durch den Einfluss \scn{Alexander von Humboldt}'s, welcher bald darauf Paris verliess und nach Berlin übersiedelte, wurde in \scn{Dirichlet} der Entschluss zur Rückkehr in sein Vaterland zur Reife gebracht. Er richtete an den Minister \scn{von Altenstein} ein Gesuch um eine für ihn passende Anstellung, welches \scn{Humboldt} zu befürworten und durch seinen Einfluss wirksam zu machen übernahm, und kehrte im Herbst 1826 zu seinen Eltern nach Düren zurück, um dort den Erfolg abzuwarten.

Während er hier an einer neuen Abhandlung arbeitete, auf welche ich bald näher eingehen werde, betrieb \scn{Humboldt} seine Anstellungsangelegenheit mit dem regsten Eifer. Er verwendete sich persönlich bei dem Minister \scn{von Altenstein}, um für \scn{Dirichlet} eine ausserordentliche Professur an einer preussischen Universität, mit sechs bis acht hundert Thalern Gehalt zu erlangen, zog die angesehensten Mitglieder der hiesigen Akademie mit in sein Interesse, um seine Empfehlung durch die ihrigen zu unterstützen, und gab \scn{Dirichlet} häufigen Bericht und guten Rath, was dieser seinerseits thun sollte; aber durch alle diese Bemühungen, welche selbst \scn{Gauss} durch ein an unseren Collegen Herrn \scn{Encke} gerichtetes, und von diesem dem Königlichen Ministerium übergebenes Schreiben unterstützte, konnte doch nicht mehr erreicht werden, \DWPage{II}{321}als dass ihm 400~Thaler jährlich als feste Remuneration zugesichert wurden, damit er sich in Breslau als Privatdocent habilitiren möge. Da die feste Remuneration ihm vor der Hand ein mässiges Auskommen sicherte, und da er sich darauf verlassen konnte, dass \scn{Humboldt} seine Bemühungen, ihm eine angemessenere Stellung zu verschaffen, fortsetzen werde, so ging er ohne Bedenken darauf ein. Inzwischen war er auch von der philosophischen Facultät der Universität Bonn zum Doctor der Philosophie \emph{honoris causa} creirt worden, wodurch ihm die Habilitation an einer Universität wesentlich erleichtert wurde.

Auf seiner Reise nach Breslau wählte er den Weg über Göttingen, um \scn{Gauss} persönlich kennen zu lernen, und machte demselben am 18\textsuperscript{ten}~März 1827 seinen Besuch. Nähere Nachrichten über dieses Zusammentreffen habe ich nicht ermitteln können; ein an seine Mutter gerichteter Brief aus jener Zeit sagt nur, dass \scn{Gauss} ihn sehr freundlich aufgenommen habe, und dass der persönliche Eindruck dieses grossen Mannes ein viel günstigerer gewesen sei, als er erwartet habe.

In Breslau sollte er nun, nach den Statuten der dortigen philosophischen Facultät, um die \emph{venia docendi} zu erlangen, eine Probevorlesung nebst Colloquium vor der Facultät halten, eine Dissertation schreiben und dieselbe in lateinischer Sprache öffentlich vertheidigen. Diesen Leistungen, insofern sie seine Wissenschaft betrafen, war er mehr als gewachsen, er verstand auch sehr wohl, über einen wissenschaftlichen Gegenstand klar und correct lateinisch zu schreiben, aber er hatte seine, höheren wissenschaftlichen Zwecken gewidmete Zeit niemals auf die Aneignung der äusserlichen Fertigkeit des lateinisch Sprechens verwendet; die leere Förmlichkeit der lateinischen Disputation war ihm daher in hohem Grade störend und unangenehm. Zu seiner grossen Genugthuung, aber zum grossen Leidwesen einiger Herren der dortigen Facultät, ward er, nachdem er seine Probevorlesung über die Irrationalität der Zahl $\pi$ gehalten hatte, durch das Königliche Ministerium von der öffentlichen Disputation ganz entbunden, und damit er seine Vorlesungen, ohne welche das Fach der Mathematik daselbst fast ganz unvertreten gewesen wäre, alsbald anfangen möchte, erhielt er zugleich die Erlaubniss, seine lateinische Habilitationsschrift erst nachträglich einzureichen.

Der Erfolg seiner Lehrthätigkeit während der drei Semester, wo er in Breslau docirt hat, war nicht bedeutend. Die dortigen Studirenden, welche \DWPage{II}{322}über den engen Kreis mathematischer Vorstellungen und Gedanken, die ihnen bisher in den Vorlesungen überliefert worden waren, nicht gern hinausgingen, konnten sich an seine, ihnen fremde Lehrweise nicht so leicht gewöhnen, auch war sein bescheidenes, selbst etwas schüchternes Auftreten nicht geeignet ihnen zu imponiren. Ueberhaupt war \scn{Dirichlet} in Breslau zwar als fein gebildeter und liebenswürdiger junger Mann in allen geselligen Kreisen gern gesehen und gesucht, aber gerade als Mathematiker wurde er im Vergleich zu seinem Vorgänger, der ein Lehrbuch der analytischen Geometrie geschrieben hatte, nur gering geachtet. Da er selbst niemals von sich und seinen eigenen wissenschaftlichen Verdiensten sprach, auch keinen litterarischen Anhang hatte, der dies für ihn übernahm, so gelangte er dort nicht zu derjenigen localen oder provinciellen Berühmtheit, welche in beschränkteren Kreisen wirksamer ist, als die allgemeine Anerkennung von Seiten der ersten Männer der Wissenschaft.

In der Zeit seines Breslauer Aufenthalts hat \scn{Dirichlet} zwei Abhandlungen geschrieben, welche beide durch die \scn{Gauss}ische Abhandlung über die biquadratischen Reste veranlasst worden sind. Die Göttinger gelehrten Anzeigen vom April 1825 hatten die kurze Ankündigung einer Reihe von Abhandlungen über die biquadratischen Reste und deren Reciprocitätsgesetze gebracht, welche \scn{Gauss} zu veröffentlichen gedenke, deren erste der Göttinger Societät der Wissenschaften auch schon übergeben war, aber erst drei Jahre später erschien. Diese Ankündigung, welche einige der \scn{Gauss}ischen Resultate gab, deren Beweise auf einem ganz neuen Principe der Zahlentheorie beruhen sollten, erregte zugleich \scn{Jacobi}'s und \scn{Dirichlet}'s Wissbegier in hohem Grade; beide suchten auf ganz verschiedenen Wegen in das \scn{Gauss}ische Geheimniss einzudringen, und beiden gelang es auch, in diesem Gebiete der höheren Potenzreste eine Fülle neuer Sätze zu finden, obgleich das neue Princip, welches in der Einführung der complexen ganzen Zahlen bestand, ihnen damals noch verborgen blieb. \scn{Dirichlet} fand für die bereits veröffentlichten \scn{Gauss}ischen Sätze, welche die vollständige Lösung der Aufgabe enthielten: alle Primzahlen anzugeben, für welche die Zahl Zwei biquadratischer Rest oder Nichtrest ist, durch die bekannten Methoden der Zahlentheorie erstaunend einfache Beweise, und in derselben Weise löste er auch die allgemeinere Frage für alle beliebig gegebenen Primzahlen, so dass zu dem vollständigen Reciprocitätsgesetze für die biquadratischen Reste nur noch ein Schritt zu thun war, welcher aber erst durch das neue \scn{Gauss}ische Princip ermöglicht wurde. In der anderen damals \DWPage{II}{323}herausgegebenen Schrift, welche \scn{Dirichlet} lateinisch verfasst und der philosophischen Facultät als seine Habilitationsschrift eingereicht hat, giebt er ein damals ganz neues Beispiel von Formen beliebig hoher Grade, deren Divisoren bestimmte lineare Formen haben. Die Resultate dieser Schrift können gegenwärtig als specielle Fälle der allgemeinen Sätze über die Divisoren der Normformen der aus Einheitswurzeln gebildeten complexen Zahlen angesehen werden.

Um für den Werth, welchen man damals namentlich der ersten dieser beiden Schriften beilegte, einen Maassstab zu geben, führe ich die Urtheile von \scn{Bessel} und \scn{Fourier} über dieselbe an. \scn{Bessel} schreibt von ihr in einem Briefe an \scn{Humboldt}: Wer hätte gedacht, dass es dem Genie gelingen werde, etwas so schwer Scheinendes auf so einfache Betrachtungen zurückzuführen, es könnte der Name \scn{Lagrange} über der Abhandlung stehen, und Niemand würde die Unrichtigkeit bemerken. \scn{Fourier} aber stellte \scn{Dirichlet}'s Leistungen sogar höher, als die grossen Entdeckungen \scn{Jacobi}'s und \scn{Abel}'s in der Theorie der elliptischen Functionen, von denen er freilich bis dahin nur durch \scn{Legendre}'s Lobpreisungen Kenntniss erhalten hatte, die er für übertrieben hielt. In einem an \scn{Dirichlet} gerichteten Briefe, so wie in mündlich gegen den oben erwähnten Freund der \scn{Dirichlet}'schen Familie, Herrn \scn{Larchet de Chamont} gemachten Aeusserungen, aus welchen dieses Urtheil entnommen ist, drückt er auch den lebhaften Wunsch aus, dass \scn{Dirichlet} nach Paris zurückkommen möge, weil er dazu berufen sei, in der dortigen Akademie bald eine der ersten Stellen einzunehmen.

Inzwischen hatte \scn{Alexander von Humboldt} die Ernennung \scn{Dirichlet}'s zum ausserordentlichen Professor an der Breslauer Universität ausgewirkt, und arbeitete nun daran, ihn für die hiesige Universität und die Akademie zu gewinnen, zunächst aber ihn überhaupt nach Berlin zu ziehen. Da eine frei werdende mathematische Lehrstelle an der allgemeinen Kriegsschule hierzu die passende Gelegenheit bot, so ergriff \scn{Humboldt} dieselbe und empfahl \scn{Dirichlet} sehr dringend dafür bei dem General \scn{von Radowitz} und bei dem Kriegsminister. Diese konnten sich jedoch nicht sogleich entschliessen, ihm die Stelle definitiv zu übertragen, wahrscheinlich weil er, damals erst 23~Jahre alt, ihnen noch zu jung dafür erscheinen mochte; es wurde daher bei dem Minister \scn{von Altenstein} ausgewirkt, dass \scn{Dirichlet} zunächst auf ein Jahr Urlaub erhielt, um den Unterricht an der Kriegsschule interimistisch zu übernehmen.

Im Herbst 1828 kam er nach Berlin, um diese neue Stellung anzutreten. \DWPage{II}{324}Die mathematischen Vorlesungen, die er hier vor Offizieren zu halten hatte, welche mit ihm ohngefähr in gleichem Alter waren, machten ihm viel Vergnügen, der Umgang mit gebildeten Militairs, an welchen er von der Zeit seines Aufenthalts im Hause des Generals \scn{Foy} gewöhnt war, gefiel ihm sehr wohl, und da er in jener Zeit unter anderen auch gründliche Studien in der neueren Kriegsgeschichte gemacht hatte, so verband ihn mit seinen Zuhörern auch ausser der Mathematik noch dieses gemeinschaftliche Interesse. Erst in späterer Zeit, nachdem er sich an der hiesigen Universität einen grossen Kreis von Zuhörern gebildet hatte, welche mit lebendigem wissenschaftlichen Interesse ihm in die höchsten Gebiete der Mathematik folgten, in denen er sich am liebsten bewegte, wurde der Wunsch in ihm rege, von dem Unterrichte an der Kriegsschule entbunden zu werden, welcher Wunsch sodann auch eines der Hauptmotive seiner Uebersiedelung nach Göttingen geworden ist.

Bald nach seiner Ankunft in Berlin that \scn{Dirichlet} auch die nöthigen Schritte, um an der hiesigen Universität Vorlesungen halten zu dürfen. Als Professor einer anderen Universität war er hierzu nicht berechtigt, es blieb ihm also nichts weiter übrig, als sich nochmals als Privatdocent zu habilitiren, und er richtete in diesem Sinne sein Gesuch an die philosophische Facultät. Diese erliess ihm aber die Habilitationsleistungen in Betracht seiner anderweitig bewährten wissenschaftlichen Tüchtigkeit, und so hielt er seine Vorlesungen hier anfangs unter dem Rechtstitel eines Privatdocenten. Seine definitive Versetzung als ausserordentlicher Professor an die hiesige Universität erfolgte erst im Jahre 1831, und einige Monate darauf wurde er von unserer Akademie zu ihrem ordentlichen Mitgliede gewählt. In demselben Jahre vermählte er sich mit \scn{Rebecca Mendelssohn-Bartholdy}, einer Enkelin von \scn{Moses Mendelssohn}, und merkwürdigerweise hat \scn{Alexander von Humboldt} unwillkürlich selbst hieran einen gewissen Theil, insofern er es gewesen ist, welcher \scn{Dirichlet} in das durch Geist und Kunstsinn ausgezeichnete und berühmte Haus seiner Schwiegereltern zuerst eingeführt hat.

Die ferneren Lebensereignisse treten nunmehr auf längere Zeit zurück gegen die Bedeutung der wissenschaftlichen Arbeiten, welche \scn{Dirichlet} während der 27~Jahre seines hiesigen Lebens geliefert hat. Bei der Schilderung derselben, die mir jetzt obliegt, werde ich versuchen, die in ihnen liegenden Fortschritte der Wissenschaft in grösseren und allgemeineren Zügen darzustellen, indem ich sie nicht einzeln nach der Zeit ihrer Entstehung, sondern nach ihrem \DWPage{II}{325}Inhalte und nach den ihnen zu Grunde liegenden Gedanken gruppenweise zusammengefasst betrachte.

Die rein analytischen Arbeiten \scn{Dirichlet}'s über unendliche Reihen und bestimmte Integrale und über die in diesen Formen erscheinenden Functionen sind ursprünglich aus seinem Studium der mathematischen Physik, und namentlich der \scn{Fourier}'schen Wärmetheorie hervorgegangen. Bei den Anwendungen dieser allgemeinen Formen auf die physikalischen Probleme konnte er sich aber nicht damit beruhigen, sie als fertige Hülfsmittel zu benutzen, und da eine nähere Prüfung ihm bald zeigte, dass sie selbst in den wichtigsten Punkten noch der strengen wissenschaftlichen Begründung ermangelten, so richtete er seine Arbeit zunächst auf die Sicherung dieser Fundamente. Die nach Sinus und Cosinus der Vielfachen eines Bogens fortschreitenden Reihen, welche von \scn{Fourier} mit dem ausgezeichnetsten Erfolge zur Darstellung der in der Wärmetheorie vorkommenden willkürlichen Functionen angewandt worden sind, hatten bisher in allen Fällen, wo die zu entwickelnde Function nicht unendlich wird, die ausgezeichnete Eigenschaft gezeigt, immer convergent zu sein, es war aber selbst \scn{Cauchy}'s Bemühungen nicht gelungen, dieses allgemein und streng zu beweisen. Der Weg, welchen dieser, nicht minder durch die Strenge, als durch die Originalität seiner Methoden berühmte Mathematiker hier eingeschlagen hatte, nur die Grössenverhältnisse der einzelnen Glieder dieser Reihen zu untersuchen und darauf seine Schlüsse zu gründen, führte aber nicht zur wahren Erkenntniss dieser verborgenen Eigenschaft, sondern nur ziemlich nahe bei derselben vorbei, weil die Convergenz dieser Reihen in gewissen Fällen auch von der besonderen Art und Weise abhängig ist, wie die positiven und negativen Glieder derselben sich gegenseitig aufheben. Aus diesem Grunde untersuchte \scn{Dirichlet}, auf den ursprünglichen Begriff der Convergenz der unendlichen Reihen zurückgehend, den Grenzwerth, welchen die Summe einer Anzahl Glieder erreicht, wenn diese Anzahl ins Unendliche wachsend angenommen wird, und diese Frage ergründete er vollständig mittelst der genauen Bestimmung des Grenzwerthes eines einfachen bestimmten Integrales, welches, wegen der vielfachen Anwendungen, die es gestattet, seitdem zu den Grundlagen der Theorie der bestimmten Integrale gerechnet wird.

Nach derselben Methode und mit denselben Mitteln hat \scn{Dirichlet} auch die allgemeinere und complicirtere Untersuchung der Convergenz der nach Kugelfunctionen geordneten Entwickelung einer willkürlichen Function zweier \DWPage{II}{326}unabhängigen Variablen durchgeführt, wobei es überdies nur noch darauf ankam, den Ausdruck der Kugelfunctionen durch bestimmte Integrale in der Art passend zu wählen, dass die Summe einer unbestimmten Anzahl der ersten Glieder dieser Entwickelung, deren Coefficienten als Doppelintegrale gegeben sind, möglichst einfach und in einer Form sich ergab, in welcher der Grenzwerth derselben mittelst des gefundenen Grenzwerthes jenes einfachen Integrales leicht bestimmt werden konnte.

Nicht bloss die specielle Theorie dieser beiden Arten von Reihenentwickelungen, sondern auch die allgemeine Theorie der unendlichen Reihen, fand \scn{Dirichlet} in einigen wesentlichen Punkten noch unbegründet vor. Man wusste zwar, dass divergente Reihen keine bestimmten Werthe haben, aber man übertrug die für endliche Reihen gültigen Regeln und Schlüsse immer noch in zu naiver Weise auf die unendlichen Reihen, und man hatte nie daran gedacht, dass selbst die elementarste Regel, nach welcher eine jede algebraische Summe von der Ordnung ihrer Theile unabhängig ist, für die aus unendlich vielen Theilen bestehenden Summen aufhören könnte richtig zu bleiben, bis \scn{Dirichlet} nachwies, dass es eine Klasse convergenter Reihen mit positiven und negativen Gliedern giebt, welche andere Werthe erhalten und selbst divergent werden können, wenn nur die Reihenfolge ihrer Glieder geändert wird. Die hierdurch gewonnene tiefere Einsicht in das Wesen der unendlichen Ausdrücke ist auch für die Behandlung der bestimmten Integrale maassgebend geworden, da die \scn{Dirichlet}'sche Bemerkung, auf mehrfache Integrale angewendet, deren obere Grenzen unendlich sind, gezeigt hat, dass es ebenso eine ganze Klasse derselben giebt, bei denen Veränderungen in der Reihenfolge der Integrationen ganz andere Werthe hervorbringen können.

Die allgemeine Theorie der bestimmten Integrale hat \scn{Dirichlet} mit besonderer Vorliebe in seinen Vorlesungen behandelt, in welchen er die früher als Einzelheiten zerstreuten Resultate durch sachgemässe Anordnung und Methode, unter Ausschliessung aller nicht in dieser Theorie selbst liegenden äusseren Hülfsmittel zu einem zusammenhängenden Ganzen verbunden hat. Ausserdem hat er diese Disciplin durch Erfindung einer neuen, eigenthümlichen Integrationsmethode bereichert, deren Hauptgedanke darin besteht, durch Einführung eines discontinuirlichen Factors die Grenzen, innerhalb deren die Integrationen sich zu halten haben, in der Art überschreitbar zu machen, dass beliebig andere, jedoch weitere und namentlich auch unendlich weite Grenzen anstatt der \DWPage{II}{327}gegebenen genommen werden können, ohne dass der Werth des Integrales dadurch geändert wird. In den Anwendungen dieser Methode auf die Attraction der Ellipsoide und auf die Werthbestimmung eines neuen vielfachen Integrales hat er auch gezeigt, dass sie, mit Geschicklichkeit gehandhabt, die Lösungen gewisser schwieriger Probleme auf einfacherem Wege zu geben vermag als die anderen bekannten Integrationsmethoden.

Während der Beschäftigung mit diesen analytischen Arbeiten liess \scn{Dirichlet} niemals davon ab, auch die grossen Probleme seiner Lieblingsdisciplin, der Zahlentheorie, in seinen Gedanken zu hegen und der Lösung derselben nachzusinnen. In seinem überall zur Einheit strebenden Geiste konnte er diese beiden Gedankensphären nicht neben einander bestehen lassen, ohne den inneren Beziehungen derselben nachzuforschen, in denen er die Erkenntniss mancher tief verborgenen Eigenschaften der Zahlen suchte und wirklich fand. Seine Anwendungen der Analysis auf die Zahlentheorie, welche hieraus hervorgegangen sind, unterscheiden sich von allen früheren derartigen Versuchen wesentlich dadurch, dass in ihnen die Analysis der Zahlentheorie in der Art dienstbar gemacht ist, dass sie nicht mehr nur zufällig manche vereinzelte Resultate für dieselbe abwirft, sondern dass sie die Lösungen gewisser allgemeiner Gattungen, auf anderen Wegen noch ganz unzugänglicher Probleme der Arithmetik mit Nothwendigkeit ergeben muss. Diese \scn{Dirichlet}'schen Methoden sind für die Zahlentheorie in ähnlicher Weise Epoche machend, wie die \scn{Descartes}'schen Anwendungen der Analysis für die Geometrie; sie würden auch, eben so wie die analytische Geometrie, als Schöpfung einer neuen mathematischen Disciplin anerkannt werden müssen, wenn sie sich nicht bloss auf gewisse Gattungen, sondern auf alle Probleme der Zahlentheorie gleichmässig erstreckten.

Die erste Anwendung, welche \scn{Dirichlet} von seiner neuen Methode gemacht hat, betrifft den sehr einfachen Satz: dass jede arithmetische Reihe, deren Glieder nicht alle einen gemeinschaftlichen Factor haben, unendlich viele Primzahlen enthält, welcher wegen seines ganz elementaren Charakters in vielen arithmetischen Untersuchungen von grosser Bedeutung ist, und namentlich auch in dem ersten von \scn{Legendre} versuchten Beweise des quadratischen Reciprocitätsgesetzes nur als ein unbewiesenes Resultat gebraucht worden war. Die eigenthümliche Art, wie \scn{Euler} aus der Verwandlung eines nur die Primzahlen enthaltenden Products in eine divergente unendliche Reihe, geschlossen hatte, dass die Anzahl aller Primzahlen unendlich gross ist, gab \scn{Dirichlet} die \DWPage{II}{328}Veranlassung zur allgemeineren Anwendung der unendlichen Reihen und unendlichen Producte, und indem er diese analytischen Hülfsmittel dem Zwecke seiner Untersuchung gemäss einzurichten suchte, gelangte er zu dem Fundamentalsatze seiner neuen Methode, welcher den Grenzwerth einer allgemeinen Reihe von Potenzen positiver, abnehmender Grössen bestimmt, deren gemeinschaftlicher Exponent sich der Grenze Eins nähert. Die Anwendung auf den Beweis des Satzes über die arithmetische Reihe erfordert die Entwickelung einer bestimmten Gruppe von unendlichen Producten in unendliche Reihen, und es kommt alsdann darauf an zu beweisen, dass das Product dieser unendlichen Reihen unendlich gross wird, wenn der gemeinschaftliche Potenzexponent aller Glieder sich dem Grenzwerthe Eins nähert. Da der erste Factor dieses Products nach dem angegebenen Fundamentalsatze nothwendig unendlich gross wird, so kommt es ferner nur darauf an zu zeigen, dass das Product aller übrigen Factoren nicht gleich Null werden kann. Obgleich diese unendlichen Reihen mittelst Logarithmen und Kreisbogen sich in endlicher Form summiren lassen, so bot die vollständige Erledigung dieses wichtigen Punktes, namentlich für den Fall, wo die Differenz der arithmetischen Reihe eine zusammengesetzte Zahl ist, sehr bedeutende Schwierigkeiten dar, welche \scn{Dirichlet} in der ersten Bearbeitung dieser Untersuchung nur durch sehr complicirte und indirecte Betrachtungen hatte überwinden können; aber gerade diese Schwierigkeit wurde ihm die Veranlassung zu einer zweiten Anwendung der Analysis auf die Zahlentheorie, in welcher eine seiner bedeutendsten und glänzendsten Entdeckungen, nämlich die Bestimmung der Klassenanzahl der quadratischen Formen, für eine jede gegebene Determinante, enthalten ist. Die Schwierigkeit der ersten Untersuchung wurde durch diese zweite auf die einfachste Weise erledigt, indem sie von selbst ergab, dass jenes Product nicht gleich Null sein kann, ohne dass zugleich die Klassenanzahl der quadratischen Formen gleich Null sein müsste.

Die Bestimmung dieser Klassenanzahl beruht auf der Betrachtung der doppelt unendlichen Summe, deren allgemeines Glied die Einheit, dividirt durch eine Potenz einer quadratischen Form ist, deren Exponent der Eins unendlich nahe genommen wird. Diese Summe, welche sich auf alle ganzzahligen Werthe der beiden unbestimmten Veränderlichen, mit gewissen Einschränkungen, und auf alle nicht äquivalenten Formen derselben Determinante erstreckt, wird auf zwei verschiedenen Wegen bestimmt, einmal indem die repräsentirenden Formen sämmtlicher Klassen zusammengefasst, das anderemal indem sie einzeln betrachtet \DWPage{II}{329}werden. Da die Summe für jede dieser Klassen denselben Werth erhält, so ergiebt sich die Gesammtsumme gleich einer solchen Einzelsumme, multiplicirt mit der Klassenanzahl. Die Form, in welcher der hierdurch gewonnene Ausdruck der Klassenanzahl schliesslich sich darstellt, ist für negative und für positive Determinanten wesentlich verschieden und offenbart in beiden Fällen einen überraschenden Zusammenhang der Klassenanzahl mit ganz verschiedenen Gebieten der Zahlentheorie, nämlich für negative Determinanten mit den quadratischen Resten und Nichtresten, und für positive Determinanten mit den beiden vor allen anderen ausgezeichneten Auflösungen der \scn{Pell}'schen Gleichung, der die kleinsten Zahlen enthaltenden Fundamentalauflösung und der aus der Theorie der Kreistheilung sich ergebenden Auflösung, welche letztere \scn{Dirichlet} in einem kleinen Aufsatze: über die Auflösung der \scn{Pell}'schen Gleichung durch Kreisfunctionen, zuerst angegeben hat. Eine tiefere Einsicht in den Zusammenhang dieser ganz heterogen erscheinenden Gegenstände mit der Klassenanzahl und unter einander hat seitdem nicht können gewonnen werden, weil überhaupt noch keine andere Methode als die \scn{Dirichlet}'sche existirt, welche dergleichen schwierige Fragen zu lösen vermöchte.

Obgleich der Ruhm dieser grossen Entdeckung \scn{Dirichlet} allein gebührt, insofern er sie vollständig aus seinem eigenen Geiste geschöpft hat, so kann doch ein gewisser Antheil, welchen \scn{Jacobi} und \scn{Gauss} daran haben, nicht unerwähnt gelassen werden. \scn{Jacobi} hatte aus der Vergleichung gewisser Sätze der Kreistheilung und der Zusammensetzung der quadratischen Formen die Klassenanzahl für diejenigen Formen, deren Determinante eine negative Primzahl ist, schon einige Jahre früher mehr errathen als erschlossen, und da eine Reihe berechneter Zahlenbeispiele seine Vermuthung bestätigten, so hatte er sie auch veröffentlicht. Dieselbe musste aber auf \scn{Dirichlet}'s Entdeckung ohne Einfluss bleiben, weil er nach seiner Methode nicht darauf ausgehen konnte, ein bestimmtes Resultat in einer fertigen Form zu beweisen, sondern lediglich es zu finden, und zwar so, dass über die Form desselben sich in keiner Weise etwas vorherbestimmen liess. \scn{Gauss} aber war, wie die von ihm hinterlassenen Papiere gezeigt haben, schon seit längerer Zeit im Besitze des vollständigen Ausdrucks der Klassenanzahl für negative Determinanten, den er nicht durch Induction, sondern wahrscheinlich nach einer der \scn{Dirichlet}'schen ähnlichen Methode gefunden hatte. Dass er dieses Resultat, so wie auch eine ganze Reihe der wichtigsten und glänzendsten, erst später von \scn{Abel} und \scn{Jacobi} \DWPage{II}{330}gemachten Entdeckungen, welche sich in seinem Schreibpulte vorgefunden haben, niemals veröffentlicht hat, scheint aber nicht allein in einer unerklärlichen Eigenthümlichkeit dieses ausserordentlichen Mannes seinen Grund zu haben, sondern wohl auch darin, dass die von ihm angewendeten Methoden nicht in allen Punkten ihm selbst genügt haben mögen, und dass er lieber nichts geben wollte als etwas Mangelhaftes.

Die Anwendung seiner Methode auf die Theorie der quadratischen Formen hat \scn{Dirichlet} nicht auf die Klassenanzahl allein, sondern auch auf alle mit dieser verwandten Fragen erstreckt, welche die Eintheilung der Klassen in Gattungen und Ordnungen betreffen, und er hat dadurch den interessantesten, aber wegen der Schwierigkeit der Methoden am schwersten zu verstehenden Abschnitt der \scn{Gauss}ischen \emph{disquisitiones arithmeticae} auf einem neuen Wege zugänglich gemacht. Ausserdem hat er nach ähnlichen Principien, wie für die arithmetische Reihe, auch für die quadratischen Formen den Satz bewiesen, dass durch jede Form, deren drei Coefficienten keinen gemeinschaftlichen Factor haben, unendlich viele Primzahlen dargestellt werden.

Als er später in einer besonderen Abhandlung die Theorie der quadratischen Formen unter dem Gesichtspunkte behandelte, dass die Coefficienten und die Veränderlichen der Form als complexe, aus der Zerlegung der Summe zweier Quadrate in imaginäre Factoren entstehende, ganze Zahlen betrachtet werden, erhielt er aus der Anwendung seiner Methode auf dieselben noch mehrere neue und überraschende Resultate, von denen ich hier namentlich zwei hervorzuheben habe, welche dadurch von besonderer Bedeutung sind, dass sie tiefere Blicke in die verborgensten Eigenschaften der Formen höherer Grade eröffnen. Die Klassenanzahl der quadratischen Formen mit complexen Coefficienten wird durch Reihen ausgedrückt, welche, wie \scn{Dirichlet} leider nicht vollständig entwickelt, sondern nur angedeutet hat, sich nicht durch Kreisfunctionen, sondern durch Lemniscatenfunctionen summiren lassen; diese stehen also hier zu den Auflösungen der betreffenden \scn{Pell}'schen Gleichung, oder allgemeiner gesagt, zu den Einheiten in derselben Beziehung, wie die Kreisfunctionen zu den Einheiten der nichtcomplexen quadratischen Formen. Da die hier betrachteten Formen auch als zerlegbare Formen des vierten Grades mit vier Veränderlichen aufgefasst werden können, so deutet dieses Resultat überhaupt auf einen noch unerforschten innigen Zusammenhang, in welchem gewisse Formen höherer Grade zu bestimmten, und zwar periodischen, transcendenten Functionen der Analysis \DWPage{II}{331}stehen. Ferner hat \scn{Dirichlet} gefunden, dass in dem besonderen Falle, wo die Determinante eine nichtcomplexe Zahl ist, die Klassenanzahl dieser complexen quadratischen Formen aus zwei Factoren besteht, welche beide einzeln die Klassenanzahlen der nichtcomplexen Formen derselben Determinante ausdrücken, der eine für die negative Determinante, der andere für die positive. Dieses Beispiel offenbarte zuerst die allgemeinere Natur dieser Ausdrücke, welche in allen später ermittelten Klassenanzahlen von Formen höherer Grade sich wiederfindet, nämlich dass sie aus zwei wesentlich verschiedenen, ganzzahligen Factoren bestehen, deren einer allein durch die Einheiten, der andere aber durch Potenzreste in Beziehung auf die Determinante bestimmt ist.

Für diejenigen zerlegbaren Formen höherer Grade, deren lineare Factoren keine anderen Irrationalitäten, als Einheitswurzeln für einen Primzahl-Exponenten, enthalten, hat \scn{Dirichlet} während seines Aufenthalts in Italien die Klassenanzahl bestimmt, aber er hat von dieser Arbeit leider nichts veröffentlicht.

Endlich sind hier noch die interessanten und neuen Resultate zu erwähnen, welche \scn{Dirichlet} aus der Anwendung seiner Methode auf die Bestimmung der mittleren Werthe, oder asymptotischen Gesetze für die in der Zahlentheorie überall auftretenden, scheinbar ganz regellos fortschreitenden, ganzzahligen Functionen gewonnen hat. Dieselben betreffen die schon früher von \scn{Euler}, \scn{Legendre} und \scn{Gauss} behandelte Frage über die Häufigkeit des Vorkommens der Primzahlen in der natürlichen Zahlenreihe, ferner die von \scn{Gauss} angedeuteten mittleren Werthe der Klassenanzahl der quadratischen Formen und der Anzahl der Gattungen derselben, und ausserdem mehrere in den Elementen der Zahlentheorie vorkommende, auf die Divisoren und die Reste der Zahlen bezügliche Functionen. Merkwürdigerweise ist es gerade bei dieser Art von Untersuchungen, für welche die analytische Behandlungsweise ganz besonders geeignet erscheint, \scn{Dirichlet}'s fortgesetzten Bemühungen gelungen, die analytischen Methoden in vielen Fällen durch rein arithmetische zu ersetzen, und auf diesem Wege noch einige neue und überraschende Resultate zu gewinnen, von denen ich hier nur das eine anführen will, dass bei der Division einer gegebenen Zahl durch alle kleineren Zahlen die Reste, welche kleiner als die Hälfte des Divisors sind, durchschnittlich viel häufiger vorkommen, als die welche grösser sind.

Die in dem Vorhergehenden erwähnten, gewisse Formen höherer Grade mit mehreren Veränderlichen betreffenden Untersuchungen führten \scn{Dirichlet} auf die allgemeine Theorie der zerlegbaren Formen aller Grade, welche mit \DWPage{II}{332}der allgemeinen Theorie der durch \scn{Gauss} in die Wissenschaft eingeführten complexen Zahlen wesentlich identisch ist. Was er über diesen wichtigen Gegenstand veröffentlicht hat, beschränkt sich zwar nur auf einige skizzenhafte, kurze Mittheilungen in den Monatsberichten unserer Akademie, aber es enthält dessen ungeachtet ausser den allgemeinen leitenden Gedanken auch die Lösung der hauptsächlichsten fundamentalen Schwierigkeiten; namentlich sind die Sätze über die Einheiten und die Hauptmomente für die Beweise derselben so vollständig angegeben, dass dieser Theil der Theorie sich ganz im Sinne ihres Urhebers möchte ausführen lassen. Welcher bedeutende Nutzen der Wissenschaft aus einer vollständigen Bearbeitung dieser allgemeinen Theorie erwachsen würde, lässt sich schon an dem, was \scn{Dirichlet} von derselben gegeben hat, deutlich erkennen; denn man findet hierin die wesentlichsten und schönsten Eigenschaften der betreffenden specielleren Theorieen, namentlich auch der quadratischen Formen wieder, welche in der ihrer Natur entsprechenden Allgemeinheit nicht in complicirterer Gestalt sich darstellen, sondern, gereinigt von den allem Speciellen anhaftenden, unwesentlichen Bestimmungen, erst in ihrer wahren Einfachheit und Grösse erkannt werden können.

Die Vorlesungen über Zahlentheorie, welche \scn{Dirichlet} an der hiesigen Universität, und überhaupt auf deutschen Universitäten zuerst eingeführt hat, veranlassten ihn auch auf die mehr elementaren Theile dieser Disciplin, und namentlich auf die Vereinfachung der \scn{Gauss}ischen Methoden und Beweise, einen besonderen Fleiss zu verwenden. Unter denjenigen hierher gehörenden Arbeiten, die er nicht bloss seinen Zuhörern mündlich mitgetheilt, sondern gelegentlich auch anderweit veröffentlicht hat, erwähne ich hier zunächst die neuen Bearbeitungen zweier \scn{Gauss}ischen Beweise des quadratischen Reciprocitätsgesetzes, nämlich des ersten in den Disquisitiones gegebenen, welcher aber selbst in der \scn{Dirichlet}'schen klaren und sachgemässen Bearbeitung anderen Beweisen dieses Satzes an Einfachheit nachsteht, und nur das Eine für sich hat, dass er keine anderen, als die in der Theorie der quadratischen Reste selbst liegenden Hülfsmittel verlangt, und des vierten \scn{Gauss}ischen Beweises, der aus der Summation gewisser endlicher Reihen hergeleitet ist, deren absoluter Werth sich sehr leicht angeben lässt, während in der Bestimmung des zugehörigen Vorzeichens die ganze Schwierigkeit liegt, welche \scn{Dirichlet} durch die Summation dieser Reihen mittelst bestimmter Integrale bewältigt hat. Ferner ist die als akademische Gelegenheitsschrift herausgegebene neue Bearbeitung der Lehre von der Zusammensetzung \DWPage{II}{333}der quadratischen Formen besonders hervorzuheben, in welcher er die bei \scn{Gauss} nur durch einen schwer zu bewältigenden Apparat von Formeln erarbeiteten Sätze dadurch auf die einfachste Weise hergeleitet hat, dass er, auf das Wesen der Sache gehend, anstatt der Formen, die durch dieselben darzustellenden Zahlen betrachtet. Auch die schon oben erwähnte Arbeit über die Theorie der quadratischen Formen für complexe Zahlen kann hierher gerechnet werden, insofern die einfachen Methoden derselben überall auch auf die gewöhnlichen quadratischen Formen anwendbar sind, wodurch sie zugleich die Stelle einer einfachen und gründlichen systematischen Darstellung dieser elementaren Theorie vertritt. Endlich gehören hierher noch die neuen Beweise der Sätze über die Anzahl der Zerlegungen der Zahlen in vier und in drei Quadrate, und die allgemeine Reduction der positiven quadratischen Formen mit drei Veränderlichen, welche letztere zuerst von \scn{Seeber} in äusserst complicirter Weise ausgeführt worden war. Im allgemeinen erkennt man an den Methoden, durch welche \scn{Dirichlet} in diesen Arbeiten die Zahlentheorie vereinfacht und leichter zugänglich gemacht hat, dass sie hauptsächlich aus dem gründlichen Studium der allgemeineren Theorieen geschöpft sind; die Beweise der Sätze stützen sich darum nicht auf die speciellen und zufälligen Bestimmungen, sondern durchgängig auf die wesentlichen Eigenschaften der betreffenden zahlentheoretischen Begriffe, und vermitteln so im Speciellen zugleich die Erkenntniss des Allgemeinen.

\scn{Dirichlet}'s Arbeiten aus dem Gebiete der mathematischen Physik und Mechanik gingen ursprünglich von \scn{Fourier}'s Wärmetheorie aus, welche, wie schon oben bemerkt worden, zugleich die Quelle seiner ersten analytischen Arbeiten gewesen ist. Er hat jedoch nur eine die Wärmetheorie selbst betreffende Arbeit veröffentlicht, nämlich eine strenge und einfache Lösung der schon von \scn{Fourier} behandelten Aufgabe: den Wärmezustand eines unendlich dünnen Stabes zu bestimmen, für dessen beide Enden die Temperaturen als Functionen der Zeit gegeben sind.

Später überwog bei ihm das Interesse an den durch \scn{Gauss} angeregten Fragen und ausgeführten mathematisch-physikalischen Untersuchungen, und er wählte besonders die Theorie der nach den umgekehrten Quadraten der Entfernungen wirkenden Kräfte zum Gegenstande seiner Forschungen, über welche er auch besondere Vorlesungen an der Universität hielt. Von den zwei hierher gehörenden, von ihm veröffentlichten Abhandlungen giebt die eine die Lösung der Aufgabe: die Dichtigkeit einer unendlich dünnen Massenschicht zu finden, \DWPage{II}{334}mit welcher eine Kugeloberfläche so zu belegen ist, dass das Potential für jeden Punkt derselben einen gegebenen, continuirlich veränderlichen Werth habe, eine Aufgabe, von welcher \scn{Gauss} nachgewiesen hatte, dass sie für jede Fläche eine bestimmte Lösung habe, und dass für die Kugelfläche diese Lösung auch analytisch ausführbar sei. Es kam hierbei namentlich darauf an, den Ausdruck der nach Kugelfunctionen entwickelten Dichtigkeit, welcher sich aus dem entsprechenden Ausdrucke des gegebenen Potentialwerthes leicht ergiebt, in Betreff der Convergenz zu untersuchen, da diese aus der oben schon erwähnten \scn{Dirichlet}schen Abhandlung über die Convergenz der nach Kugelfunctionen geordneten Reihen nicht unmittelbar folgte, indem die Dichtigkeit stellenweis auch unendlich gross sein könnte. Die genaue Untersuchung dieses Punktes ergiebt das Resultat, dass die Convergenz dieser Reihe wirklich nicht allgemein ohne Ausnahme stattfindet, dass dieselbe vielmehr gewissen Bedingungen unterworfen ist, deren Nichtvorhandensein in der That bewirkt, dass diese Reihe divergent wird. Das Endresultat wird sodann durch Ausführung der Summationen so vereinfacht, dass es keine andere unendliche Operation, als eine doppelte Integration erfordert. Die zweite hierhin gehörende kurze Abhandlung betrifft das Potential als solches, und enthält insofern eine neue Definition desselben, als \scn{Dirichlet} nachweist, dass die bekannte Gleichung unter den zweiten partiellen Differentialquotienten, verbunden mit gewissen Bedingungen der Continuität und Endlichkeit, denen das Potential und seine ersten Differentialquotienten genügen, dasselbe in der Art bestimmt, dass keine andere analytische Function als das Potential allen diesen Bedingungen genügt. Es kann demnach jeder gefundene Ausdruck eines Potentials durch Differentiation \emph{a posteriori} geprüft und verificirt werden. Diese neue Art der Definition analytischer Functionen mittelst Continuitäts-Bedingungen ist seitdem durch \scn{Dirichlet}'s Nachfolger in Göttingen, Herrn Professor \scn{Riemann}, zu einem eigenen Principe der Analysis erhoben worden, welches sich in dessen Arbeiten schon jetzt als ausserordentlich fruchtbar bewährt hat und dazu bestimmt zu sein scheint, in der Richtung, welche die Analysis in neuerer Zeit verfolgt, die Lösung ihrer Probleme weniger durch Rechnung als durch Gedanken zu zwingen, eine neue Epoche zu begründen.

Die Untersuchung der Stabilität des Gleichgewichts, in welcher \scn{Dirichlet} zuerst streng bewiesen hat, dass jedem Maximum der Kräftefunction wirklich eine Lage des stabilen Gleichgewichts entspricht, ist in einem ähnlichen Sinne ausgeführt, und hat dadurch, dass anstatt der analytischen Regeln für die Bestimmung \DWPage{II}{335}der Maxima der Functionen nur der ursprüngliche Begriff des Maximum angewendet wird, nicht allein die ausnahmslose Allgemeingültigkeit, welche allen früheren Beweisen mangelte, sondern auch eine wunderbare Einfachheit und Klarheit erlangt.

\scn{Dirichlet} hat in seinen Untersuchungen über die Bewegung der Flüssigkeiten, das erste Beispiel einer wirklich ausgeführten Integration der allgemeinen Differentialgleichungen der Hydrodynamik gegeben, nämlich für den Fall, dass in einer unendlich grossen, ursprünglich ruhenden Masse der Flüssigkeit eine Kugel sich bewegt, welche von irgend welchen accelerirenden Kräften nach einer constanten Richtung hin bewegt wird und durch ihre Bewegung die Flüssigkeit selbst in Bewegung versetzt. Er findet dabei das sehr merkwürdige, den gewöhnlichen Vorstellungen vom Widerstande der Flüssigkeiten widersprechende Resultat, dass der Widerstand, den die Kugel bei ihrer Bewegung zu erleiden hat, nicht von ihrer Geschwindigkeit selbst, sondern nur von dem Zuwachse derselben abhängig ist, so dass, wenn die accelerirenden Kräfte aufhören auf die Kugel zu wirken, auch der Widerstand verschwindet, und die Kugel in der Flüssigkeit eine constante Bewegung in gerader Linie macht.

Endlich ist hier noch die Abhandlung über ein Problem der Hydrodynamik zu erwähnen, welche zugleich \scn{Dirichlet}'s letzte Arbeit gewesen ist. Dieselbe giebt ein anderes Beispiel einer nicht bloss angenäherten, sondern strengen Integration der allgemeinen hydrodynamischen Gleichungen in der Bestimmung der Bewegung einer Flüssigkeit, von welcher vorausgesetzt wird, dass die einzelnen Massentheilchen in ihrer Bewegung fortwährend eine gewisse Bedingung der Affinität bewahren, und dass die ursprüngliche Form der Flüssigkeit die eines Ellipsoids ist. \scn{Dirichlet} beweist, dass eine solche Bewegung in der That möglich ist, und dass während der ganzen Dauer derselben die Flüssigkeit die Gestalt eines Ellipsoids behält, mit demselben Mittelpunkte, aber mit veränderlicher Lage und Grösse der Hauptaxen. In dem besonderen Falle, wo es sich um ein Umdrehungs-Ellipsoid handelt, lassen sich alle Integrationen vollständig auf Quadraturen zurückführen, und die Flüssigkeit macht isochrone Schwingungen, indem sie abwechselnd die Form eines verlängerten und eines abgeplatteten Ellipsoids annimmt.

Ehe ich nun von der Betrachtung der wissenschaftlichen Werke \scn{Dirichlet}'s wieder zu der Schilderung seines Lebens zurückkehre, habe ich noch eine allgemeine Bemerkung hervorzuheben, zu welcher eine Vergleichung derselben mit \DWPage{II}{336}den Arbeiten \scn{Jacobi}'s auffordert. Da diese beiden Männer gleichzeitig, ein Vierteljahrhundert hindurch, an der Fortentwickelung der mathematischen Wissenschaften gearbeitet haben und persönlich nahe befreundet in regem wissenschaftlichen Verkehr mit einander standen, so ist es eine sehr auffallende Erscheinung, dass ihre Schriften, obgleich sie vielfach dieselben besonderen Fächer betreffen, doch fast gar keine unmittelbaren Berührungspunkte zeigen. Die speciellen Gegenstände ihrer Forschungen sind, mit wenigen sehr unbedeutenden Ausnahmen durchaus verschieden, und selbst davon, dass der eine die Resultate des anderen zu seinen eigenen Untersuchungen benutzt hätte, sind kaum einige Beispiele aufzufinden. Dieser Mangel an Beziehungen in ihren Schriften ist aus der Verschiedenheit der Ausgangspunkte und Richtungen ihrer mathematischen Studien und Arbeiten allein nicht genügend zu erklären, und hat seinen Grund vielmehr darin, dass beide es geflissentlich vermieden in diejenigen Gebiete hinüberzugreifen, in denen jeder die Ueberlegenheit des anderen anerkannte, und dass sie selbst den Schein einer Rivalität zu vermeiden suchten.

Die erste persönliche Bekanntschaft zwischen \scn{Dirichlet} und \scn{Jacobi} wurde im Jahre 1829 angeknüpft, wo dieser von Königsberg nach Berlin kam, um hier seine Verwandten und Freunde zu besuchen. Auf einer Reise, die sie zusammen nach Halle, und von dort aus in Gesellschaft von Herrn \scn{W. Weber} nach Thüringen unternahmen, lernten sie sich näher kennen, und da \scn{Jacobi} die Zeit seiner Ferien öfters in Berlin verlebte, so hatten sie auch später Gelegenheit zu intimerem, wissenschaftlichem und freundschaftlichem Verkehr. Als nachher \scn{Jacobi}, von einer gefährlichen Krankheit erfasst, auf Anrathen der Aerzte zu seiner Wiederherstellung das mildere Klima Italiens aufsuchen musste, ergriff \scn{Dirichlet}, der schon seit längerer Zeit eine Reise nach Italien beabsichtigt hatte, diese Gelegenheit mit \scn{Jacobi} zusammen einen Winter in Rom zu verleben, und reiste im Herbste des Jahres 1843 mit seiner ganzen Familie dahin ab. Da zugleich auch unsere Collegen Herr \scn{Steiner} und Herr \scn{Borchardt} diesen Winter in Rom zubrachten, so war die deutsche Mathematik in dieser Zeit dort sehr glänzend und vielseitig vertreten. \scn{Dirichlet} blieb ein und ein halbes Jahr in Italien, erstreckte seine Reise auch nach Sicilien, und verlebte den nächsten Winter in Florenz. Bei seiner Rückkehr fand er \scn{Jacobi} in Berlin, da dieser inzwischen durch die Gnade und Munificenz Sr. Majestät des Königs von Königsberg beurlaubt und hierher berufen worden war, damit er, ohne ein bestimmtes Amt zu bekleiden, für seine Gesundheit sorgen und ganz der Wissenschaft \DWPage{II}{337}leben könne. Das gemeinschaftliche Interesse der Erkenntniss der Wahrheit und der Förderung der mathematischen Wissenschaften blieb die feste Grundlage des freundschaftlichen Verhältnisses, in welchem \scn{Jacobi} und \scn{Dirichlet} hier zusammen lebten. Sie sahen sich fast täglich und verhandelten mit einander allgemeinere oder speciellere wissenschaftliche Fragen, deren geistvolle Erörterung gerade durch die Verschiedenheit der Standpunkte, von denen aus beide das Gesammtgebiet der mathematischen Wissenschaften überschauten, ein stets neues und lebendiges Interesse behielt. \scn{Jacobi}, der durch die wunderbare Fülle seines Geistes nicht minder als durch die Tiefe seiner mathematischen Forschungen und den Glanz seiner Entdeckungen sich überall die ihm gebührende Anerkennung zu erwerben wusste, genoss damals einen weit ausgebreiteteren Ruf als \scn{Dirichlet}, der die Kunst sich selbst geltend zu machen nicht besass, und dessen, hauptsächlich nur die schwierigsten Probleme der Wissenschaft behandelnde Schriften einen weniger ausgebreiteten Kreis von Lesern und Bewunderern hatten. Dieses Missverhältniss der äusseren Anerkennung und der wissenschaftlichen Bedeutung \scn{Dirichlet}'s wurde von keinem richtiger erkannt als von \scn{Jacobi}, und kein anderer war zugleich geschickter und thätiger dasselbe auszugleichen und seinem Freunde auch in weiteren Kreisen die verdiente Anerkennung zu verschaffen. Seiner Thätigkeit ist es auch hauptsächlich zuzuschreiben, dass \scn{Dirichlet} unserer Akademie erhalten wurde, als im Jahre 1846 die Badische Regierung ihn für die Universität Heidelberg zu gewinnen beabsichtigte. Zwei Briefe, die er in dieser Angelegenheit an \scn{Alexander von Humboldt} und an Seine Majestät den König gerichtet hat, geben in wenigen starken und treffenden Zügen eine lebendige Darstellung von \scn{Dirichlet}'s wissenschaftlicher Grösse und von dem unersetzlichen Verluste, welcher die exacten Wissenschaften in Preussen, die Akademie, die Universität und besonders auch ihn selbst treffen würde, wenn \scn{Dirichlet} unser Vaterland verlassen sollte.

Dieser drohende Verlust, welcher damals glücklich abgewendet wurde, traf uns neun Jahre später, nachdem \scn{Jacobi} und \scn{Gauss} dahingeschieden waren, um so empfindlicher.

Die Universität Göttingen, welche ein halbes Jahrhundert hindurch den Ruhm genossen hatte, den ersten aller lebenden Mathematiker zu besitzen, war eifrig bemüht, durch \scn{Dirichlet}'s Berufung an \scn{Gauss}' Stelle sich diesen Ruhm auch ferner zu erhalten, und wandte sich an ihn zunächst mit der Anfrage: ob und unter welchen Bedingungen er geneigt sein möchte, einen Ruf dahin \DWPage{II}{338}anzunehmen. \scn{Dirichlet} hatte hier einen Wirkungskreis, wie er ihn an einer anderen Universität wiederzufinden kaum erwarten konnte, er genoss in hohem Grade die Verehrung seiner Zuhörer und die Achtung und Liebe seiner Collegen und war ausserdem durch nahe Familienbande an Berlin gefesselt. Das einzige, was ihm eine Veränderung seiner Lage wünschenswerth machte, war, dass durch den Unterricht an der Kriegsschule seine Kräfte zersplittert wurden, die er gern ganz der Universität und der Wissenschaft gewidmet hätte. Es war daher sein lebhafter Wunsch von der Stellung an der Kriegsschule entbunden zu werden, und diesen Ausfall seiner Einnahmen von Seiten der Universität gedeckt zu erhalten. Da ihm die Berufung nach Göttingen die Gelegenheit bot, seinen Zweck auf die eine oder die andere Art sicher zu erreichen, so erklärte er auf die an ihn ergangene Anfrage, dass er einer officiellen Berufung von Seiten der Königl. Hannöverschen Regierung Folge leisten werde, wenn nicht bis zu dem Eintreffen derselben seine hiesige Stellung seinen Wünschen gemäss geändert würde. Seine Freunde, denen er dies mittheilte, unterliessen nicht, das Königl. Ministerium hiervon in Kenntniss zu setzen, damit rechtzeitig Vorsorge getroffen werden möchte, den drohenden Verlust von der hiesigen Universität und der Akademie abzuwenden; aber der Minister \scn{von Raumer} wollte nicht sogleich eine Entscheidung treffen, sondern erst einen officiellen Schritt der Königl. Hannöverschen Regierung abwarten. Diese überschickte \scn{Dirichlet} alsbald seine förmliche Berufung durch seinen Freund Herrn Professor \scn{Weber} in Göttingen, welcher dieselbe persönlich überbrachte, und als jetzt der Minister \scn{von Raumer}, um ihn hier zu halten, ihm sogar mehr bot, als er gewünscht hatte, war es zu spät; denn da \scn{Dirichlet} sich nunmehr durch seine frühere Erklärung für gebunden hielt, so waren keinerlei Vortheile oder Rücksichten im Stande, ihn anders zu bestimmen.

Im Herbste 1855 siedelte er von hier nach Göttingen über. Er richtete sich daselbst in einem eigenen, angenehm gelegenen Hause mit Garten ganz nach seinem Gefallen ein, und die Ruhe der kleineren Stadt, welche er seit seiner Jugend nicht mehr genossen hatte, ersetzte ihm hinreichend die äusseren Annehmlichkeiten des grossstädtischen Lebens in Berlin. Er fand auch dort gleichgesinnte Männer, denen er sich näher anschliessen konnte, und seine wissenschaftliche und allgemeine geistige Bedeutung, verbunden mit der Anspruchslosigkeit und Ehrenhaftigkeit seines ganzen Wesens, erwarben ihm bald dieselbe allgemeine Achtung, welche er hier genossen hatte. An der Universität fand \DWPage{II}{339}er zwar nicht einen so grossen Kreis von Zuhörern, als er hier verlassen hatte, aber sein Ruf als Lehrer, der nicht minder anerkannt war als sein wissenschaftlicher Ruf, zog viele nach höherer Ausbildung in den mathematischen Wissenschaften strebende junge Männer nach Göttingen, und auch einige der ausgezeichnetsten akademischen Docenten daselbst wurden seine eifrigen Zuhörer, so dass der Erfolg seiner Vorlesungen dort verhältnissmässig nicht geringer war als hier. Da auch seine mathematischen Forschungen, welche ihm stets am meisten am Herzen lagen, durch die grössere Musse, deren er sich erfreute, begünstigt wurden, so fühlte er sich in seiner neuen Stellung sehr befriedigt.

Im Sommer des Jahres 1858, nach dem Schlusse seiner Vorlesungen, reiste er nach der Schweiz und hielt sich in Montreux am Genfer See auf, weniger zu seiner Erholung, als vielmehr um daselbst eine in der Göttinger Societät der Wissenschaften zu haltende Gedächtnissrede auf \scn{Gauss} und eine Abhandlung für die Denkschriften derselben auszuarbeiten. Als er diese schon oben erwähnte hydrodynamische Abhandlung beinahe vollendet hatte, wurde er plötzlich von einer acuten Herzkrankheit ergriffen und eilte alsbald zu seiner Familie nach Göttingen zurück, wo er todtkrank ankam. Der Kunst der Aerzte und der liebevollen Pflege der Seinigen gelang es zwar, die augenblickliche Lebensgefahr glücklich abzuwenden, aber er konnte sich kaum wieder etwas von seinem Krankenlager erheben und bedurfte zu seiner zu hoffenden gänzlichen Wiederherstellung noch der grössten Ruhe des Körpers und des Geistes, als seine Frau, plötzlich vom Schlage getroffen, nach wenigen Stunden verschied, ohne dass es ihm möglich gewesen wäre, sie noch einmal zu sehen. Dieser unerwartete Schlag wendete seine Krankheit wieder zum Schlimmeren, und nach schweren Leiden erlag er derselben am 5\textsuperscript{ten} Mai 1859.

\scn{Dirichlet} war als Mensch durch seinen edlen Charakter nicht minder ausgezeichnet als in der Wissenschaft durch die Tiefe und Gediegenheit seines Geistes. Die Ehrenhaftigkeit, welche sein ganzes Wesen erfüllte und in allen seinen Handlungen rein und ungetrübt hervortrat, ging aus der hohen sittlichen Bildung seines Geistes und Herzens hervor und war darum nicht auf äussere Ehre, sondern überall nur auf die wahre innere Ehre gerichtet, deren genauen und strengen Maassstab er in sich selber hatte. Ehrbegierde, welche nach äusserer Anerkennung strebend mehr am Schein als am Wesen ihre Befriedigung findet, war ihm vollständig fremd. Auch die wissenschaftlichen Ehrenbezeigungen von Seiten der gelehrten Körperschaften, die ihm im reichsten und \DWPage{II}{340}höchsten Maasse zu Theil wurden, schätzte er hauptsächlich nur, sofern er den Beifall der Kenner und Sachverständigen darin erblicken konnte, sie blieben aber auf das klare Urtheil, welches er über den Werth seiner eigenen Leistungen mit voller Unbefangenheit ausübte, ohne Einfluss.

Wie in der Wissenschaft, so war auch in seinem ganzen Leben die Liebe der Wahrheit die sittliche Grundlage seines Denkens und Handelns. Sie drängte in ihm die Thätigkeit der Phantasie zurück, hielt ihn frei von Vorurtheilen und Selbsttäuschungen und liess ihn seine volle Befriedigung nur da finden, wo er zu genauer und vollkommen sicherer Erkenntniss gelangen konnte. Die Wahrheit in sinnbildlicher Form entsprach seinem Wesen weniger; die Wahrheiten aber, welche als Resultate philosophischer Speculation sich ankündigen, erschienen ihm im allgemeinen verdächtig. Er pflegte von der Philosophie zu sagen, es sei ein wesentlicher Mangel derselben, dass sie keine ungelösten Probleme habe wie die Mathematik, dass sie sich also keiner bestimmten Grenze bewusst sei, innerhalb deren sie die Wahrheit wirklich erforscht habe und über welche hinaus sie sich vorläufig bescheiden müsse, nichts zu wissen. Je grössere Ansprüche auf Allwissenheit die Philosophie machte, desto weniger vollkommen klar erkannte Wahrheit glaubte er ihr zutrauen zu dürfen, da er aus eigener Erfahrung in dem Gebiete seiner Wissenschaft wusste, wie schwer die Erkenntniss der Wahrheit ist, und welche Mühe und Arbeit es kostet, dieselbe auch nur einen Schritt weiter zu fördern.

Eine gewisse Schüchternheit, welche \scn{Dirichlet} in seiner Jugend eigen gewesen war, hatte sich bei ihm im reiferen Alter zu wahrer innerer Bescheidenheit veredelt, aber sie zeigte sich auch dann noch in manchen Beziehungen als natürliche Befangenheit, namentlich darin, dass er nur sehr ungern öffentlich auftrat, in grösseren Versammlungen nicht gern das Wort ergriff, und niemals Reden hielt, wo es nicht eine unabweisbare Pflicht für ihn war. Er drängte sich überhaupt niemals vor, weder mit seiner Person noch mit seinen Ansichten und Urtheilen, sondern war zurückhaltend, selbst da, wo sein Urtheil als Sachkenner in Anspruch genommen wurde, weil er gerade in solchen Fällen mit der grössten Gewissenhaftigkeit verfuhr und erst nach allseitiger Erwägung sein bestimmtes Urtheil abgab. Seinem mehr auf Erkenntniss, als auf praktische Thätigkeit gerichteten Sinne war jedes Streben nach äusserem Einflusse fremd. Er machte auch in der That in seinen äusseren Lebensbeziehungen nie einen anderen Einfluss geltend als denjenigen, welchen ein edler und geistvoller \DWPage{II}{341}Mann in den Kreisen, denen er angehört, unwillkürlich und unmittelbar ausübt.

Im geselligen und freundschaftlichen Verkehr bewährte \scn{Dirichlet} überall die echte Humanität, welche in der allgemeinen Achtung der Persönlichkeit der Menschen und dem freien Gewährenlassen ihrer Eigenthümlichkeiten und Ueberzeugungen begründet ist. Er hatte für die guten Seiten anderer ein offenes Auge und liebte es mehr, diese aufzusuchen, als bei ihren Schwächen und Mängeln zu verweilen, welche er niemals zum Gegenstande selbstgefälligen Spottes machte und nur dann bekämpfte, wenn sie einen Mangel ehrenhafter Gesinnung verriethen. Dieselbe Humanität zeigte er auch in seinem ausgebreiteten wissenschaftlichen Verkehr mit den bedeutendsten und tüchtigsten Mathematikern des Inlandes und Auslandes, den er lieber persönlich als brieflich unterhielt, weil ihm das Briefschreiben nicht angenehm war, während er gern auf Reisen seine Bekannten besuchte und vielfach von ihnen aufgesucht wurde. Er zeigte für die Leistungen anderer stets eine sehr lebhafte Theilnahme, ging in der Unterhaltung gern auf ihre besonderen wissenschaftlichen Interessen ein und belehrte, indem er die höheren Gesichtspunkte mittheilte, von denen er die vorliegenden Fragen überschaute, ohne das Uebergewicht seines Geistes je auf eine drückende Weise empfinden zu lassen.

Die tüchtigsten unter den jüngeren deutschen Mathematikern waren fast alle \scn{Dirichlet}'s frühere Zuhörer und schätzten ihn nicht bloss als ihren Lehrer, dem sie den besten Theil ihrer mathematischen Bildung verdankten, sondern waren ihm auch stets mit wahrer Liebe und Verehrung zugethan. Wie hoch er seinerseits die Liebe seiner Schüler zu schätzen wusste, und wie er sie vor allem als den höchsten Lohn seiner Lehrthätigkeit anerkannte, hat er noch kurz vor seinem Tode in schöner und würdiger Weise ausgesprochen. Als er nach einem der letzten schweren Anfälle seiner Krankheit sich wieder etwas freier fühlte, äusserte er den Wunsch, einen seiner liebsten Freunde und früheren Schüler noch einmal zu sehen; dieser, davon benachrichtigt, reiste sogleich zu ihm hin und hatte das Glück, an zwei Tagen, während deren die Krankheit etwas nachgelassen hatte, seinen geliebten Lehrer sehen und mit ihm sprechen zu können. Beim Abschiede sagte \scn{Dirichlet} zu ihm: Es ist wahrlich lohnend, Professor zu sein, wenn man sich solche Liebe erwirbt.

Der Erfolg seiner Lehrthätigkeit war, äusserlich nach der Anzahl der Zuhörer abgemessen, namentlich in der späteren Zeit seiner akademischen Wirksamkeit, \DWPage{II}{342}so bedeutend, wie ihn wohl kein Lehrer an einer deutschen Universität in dem Gebiete der höheren Mathematik aufweisen kann. Er verdankte denselben keinerlei didaktischen Kunstgriffen, noch auch der Gabe eines glänzenden Vortrags, sondern lediglich der inneren Klarheit seines Geistes, vermöge deren er auch die schwierigsten Gegenstände in ihrer einfachen Wahrheit zu erfassen und darzustellen wusste. Dabei ersparte er seinen Zuhörern keine Anstrengung des Gedankens, welche zur vollständigen Erkenntniss des Gegenstandes nöthig ist, aber er ersparte ihnen und sich selbst gern weitläufige und zeitraubende Rechnungen, indem er dieselben womöglich durch einfache Gedanken ersetzte. Misst man den Erfolg seiner Lehrthätigkeit nach der wissenschaftlichen Tüchtigkeit der jüngeren Mathematiker ab, welche seine Schüler gewesen sind und ihm vorzüglich ihre mathematische Bildung verdanken, so kann nur \scn{Jacobi}'s Wirksamkeit der seinen im allgemeinen gleich erachtet, und insofern vielleicht noch höher geschätzt werden, als \scn{Jacobi} eine besondere mathematische Schule gegründet hat, welche in seinem Geiste und Sinne fortwirkt, während \scn{Dirichlet}'s Schüler mehr individuell verschiedene Richtungen verfolgen.

Seine eigene wissenschaftliche Richtung war mit der Eigenthümlichkeit seines Geistes und Charakters so eng verbunden, dass sie nicht Gemeingut einer Schule werden konnte. Er liebte die vielbetretenen und bereits geebneten Wege der Wissenschaft nicht, sondern hatte seine Freude vielmehr daran, die principiellen Schwierigkeiten, welche von diesen umgangen zu werden pflegen, zum Gegenstande seines Nachdenkens und seiner Arbeiten zu wählen, und wenn er dieselben ergründet hatte, so erging er sich nicht darin, die Consequenzen der gewonnenen Resultate auszuspinnen, sondern arbeitete von ihnen aus lieber weiter in die Tiefe, wo er neue Schwierigkeiten zu überwinden fand. Seine Schriften sind aus diesem Grunde wenig umfangreich und bestehen meist nur aus kleineren Abhandlungen, in denen er bestimmte Probleme der Wissenschaft behandelt und vollständig ergründet. Besonders charakteristisch für seine wissenschaftliche Richtung ist auch die vollkommene Strenge und Evidenz der Methoden und Beweise, durch die er seine Resultate begründet, eine Eigenschaft, welche zwar nur einer im Wesen der Mathematik selbst liegenden Forderung entspricht, aber dessen ungeachtet auch bei den grössten Mathematikern nur selten in vollkommener Reinheit gefunden wird, welche namentlich in dem Gebiete der Analysis erst durch \scn{Gauss} zur Geltung gekommen und seitdem noch so wenig Allgemeingut geworden ist, dass selbst \scn{Jacobi}'s Schriften an \DWPage{II}{343}gewissen Stellen den Mangel derselben zeigen, den dieser auch offen eingestand.

Dass \scn{Dirichlet} sich selbst und seine Schriften von solchen Mängeln frei erhalten hat, verdankt er hauptsächlich der Liebe zu reiner und vollkommen sicherer Wahrheit, die ihm eigen war, ausserdem aber auch der Art und Weise, wie er arbeitete und der Sorgfalt, mit der er seine Schriften verfasste. Die Klarheit und Bestimmtheit seines Denkens und die ungewöhnliche Kraft seines Gedächtnisses, vermöge deren er das einmal Gedachte und Erforschte zu jeder Zeit vollkommen gegenwärtig behielt, machten ihm den Gebrauch der Feder beim Arbeiten fast ganz entbehrlich. Er hatte auch nicht eine besondere Ruhe oder Musse dazu nöthig, sondern konnte auf Spaziergängen, auf Reisen, bei musikalischen Unterhaltungen und überhaupt in allen Lagen, wo er nicht selbst zu sprechen oder zu handeln nöthig hatte, seine tiefen Speculationen mit demselben Erfolge fortsetzen als an seinem Schreibtische. Als Beispiel hierfür kann ich anführen, dass er die Lösung eines schwierigen Problems der Zahlentheorie, womit er sich längere Zeit vergeblich bemüht hatte, in der Sixtinischen Kapelle in Rom ergründet hat, während des Anhörens der Ostermusik, die in derselben aufgeführt zu werden pflegt. Wenn er bedeutende Resultate gefunden hatte, so verwendete er den grössten Fleiss darauf, durch allseitige Erforschung ihres Zusammenhanges unter sich und mit den verwandten Sätzen, die einfachste und der Natur des Gegenstandes angemessenste Methode der Herleitung zu finden. Erst nachdem ihm dieses gelungen war, ging er an die schriftliche Ausarbeitung, zu welcher er sich gewöhnlich schwer entschloss, die er aber alsdann mit der grössten Sorgfalt ausführte.

Von den Resultaten, welche \scn{Dirichlet} in den letzten Jahren seines Lebens erarbeitet hat, ist der Wissenschaft nur wenig erhalten worden, weil er die schriftliche Ausarbeitung derselben zu lange verschoben hatte. In seinen hinterlassenen Papieren hat sich von mathematischen Manuscripten nichts vorgefunden, als die eine hydrodynamische Abhandlung, welche vor kurzem in den Denkschriften der Göttinger Societät erschienen ist, von Herrn Professor \scn{Dedekind} herausgegeben, dem er selbst noch ihre Vollendung übertragen hatte. Aus dem, was er einzelnen Freunden über die Gegenstände seiner Forschungen gelegentlich mitgetheilt hat, geht hervor, dass er unter anderem eine vollständige Theorie der ternären unbestimmten Formen zweiten Grades in seinem Kopfe fertig ausgeführt hatte, ferner dass es ihm gelungen war, die Annäherung der \DWPage{II}{344}asymptotischen Gesetze für eine Art zahlentheoretischer Functionen, von welchen die Bestimmung der Häufigkeit der Primzahlen abhängt, um einen ganzen Grad weiter zu treiben, und dass er einen mathematisch vollkommen strengen Beweis der Stabilität des Weltsystems gefunden hatte. Von einer grossen und besonders werthvollen Entdeckung aus der letzten Zeit seines Lebens, nämlich einer ganz neuen, allgemeinen Methode der Behandlung und Auflösung der Probleme der Mechanik, hat er nur gegen einen seiner Freunde, Herrn \scn{Kronecker}, mit dem er in dem intimsten wissenschaftlichen und freundschaftlichen Verkehr stand, einmal im Sommer 1858 gesprochen. Er hatte selbst auf diese Entdeckung ein ganz besonderes Gewicht gelegt und Herrn \scn{Kronecker} gebeten, vorläufig gegen niemand davon zu sprechen. Dieser hat darum erst nach \scn{Dirichlet}'s Tode seinen Freunden das mitgetheilt, was er von ihm darüber erfahren hatte, namentlich dass diese Methode nicht darauf hinausgehe, die Integrationen der betreffenden Differentialgleichungen auf Quadraturen zurückzuführen, weil dieses Mittel, durch welches \scn{Jacobi} versucht hat, die Lösung der mechanischen Probleme zu gewinnen, zu beschränkt sei, dass sein Verfahren vielmehr in einer stufenweisen Annäherung bestehe, bei welcher jeder neue Schritt zugleich eine vollständigere und genauere Einsicht in die Natur der durch die Bedingungen der Aufgabe bestimmten Bewegungen gewähre, endlich dass die Theorie der kleinen Schwingungen zur Auffindung dieser Methode einen gewissen Anhalt biete.

Der Klage über diese, vielleicht in langer Zeit nicht zu ersetzenden Verluste der Wissenschaft, deren Grösse nach den vorhandenen Andeutungen sich hinreichend ermessen lässt, will ich nur dadurch Worte geben, dass ich an den Ausspruch erinnere, welchen \scn{Dirichlet} selbst in der Gedächtnissrede auf \scn{Jacobi} von dessen unvollendeten Werken gethan hat: Der Tod, welcher ihn zu früh von der Arbeit hinweggenommen, hat der Wissenschaft so grosse Bereicherungen nicht gegönnt!

\DWRule

\DWHyph{german}%
\DWItemTitle{28_hindous}{XXVIII}{345}{MÉMOIRE SUR LA GÉOMÉTRIE DES HINDOUS}{\textup{{\footnotesize PAR}\\ M.~CHASLES.}\footnotemark}{Mémoire sur la géométrie des Hindous}%
\footnotetext{Das Vorliegende ist ein getreuer Abdruck eines von G.~Lejeune Dirichlet's Hand geschriebenen Manuscriptes, das sich im Nachlasse unter der Correspondenz zwischen Lejeune Dirichlet und Alexander von Humboldt vorfand und wahrscheinlich für den historischen zweiten Band des \quotedblbase{}Kosmos\textquotedblleft{} verfasst worden ist.\Sig{F.}}%
\DWRule[0.14\linewidth]

Herr \scn{Chasles} spricht sich gegen die herrschende Meinung aus, dass der geometrische Theil der Werke des \scn{Brahmagupta} und des späteren \scn{Bhascara} als eine vollständige Darstellung der indischen Geometrie zu betrachten sei, und will darin eine specielle Theorie, nämlich die des Vierecks im Kreise sehen. Man muss allerdings zugeben, dass die in diesen Schriften enthaltenen Sätze keine zusammenhängende, von den letzten Axiomen aufsteigende Kette bilden; allein nichts scheint mir zu beweisen, dass eine solche strenge, Schritt für Schritt fortschreitende Begründung, wie wir sie bei den Griechen in so hohem Grade bewundern, in Indien ein gleiches Bedürfniss gewesen sei. Es kann vielmehr dem phantasiereichen Geiste des Orients angemessener erscheinen, dass Wahrheiten, welche der unmittelbaren Anschauung zugänglich sind, nicht weiter zergliedert und auf einfachere zurückgeführt werden. Während z.~B.\ bei den Griechen die Proportionalität der Seiten in gleichwinkligen Dreiecken als das Resultat einer langen Reihe von Schlüssen sich darstellt, kann dieselbe Wahrheit im Orient als durch die \emph{Anschauung} gegeben und mithin keiner ferneren Zurückführung bedürftig betrachtet worden sein. Jedem Menschen, und hätte er sich auch nie mit mathematischen Reflexionen beschäftigt, leuchtet in der That ein, dass jede Figur in beliebigem Grade vergrössert oder verkleinert werden kann, ohne dass die daran vorkommenden Dimensionen ihre Verhältnisse verändern. Diese \emph{Zurückführung der Sätze auf das unmittelbar \DWPage{II}{346}Anschauliche} scheint mir eine sehr merkwürdige Eigenthümlichkeit der indischen Geometrie. Als ein ganz besonders frappantes Beispiel dieser Art ist der Beweis (der zweite) anzuführen, welchen \scn{Bhascara} für den pythagoräischen Lehrsatz giebt. Man braucht nur die Augen auf seine Figuren zu werfen, um mit einem Blick von einem Satze überzeugt zu werden, der bei \scn{Euclides} eine Menge von Zurüstungen erfordert. Eine zweite Eigenthümlichkeit der indischen Geometrie, welche der vorher erwähnten gewissermassen entgegengesetzt ist und den Keim der modernen Mathematik enthält, ist der Gebrauch des arithmetischen Elements, welches die Griechen in ihren Darstellungen, wenn auch wahrscheinlich nicht bei ihren Forschungen, sorgfältig entfernt hielten. Geometrie und Arithmetik erscheinen im Orient als vollkommen vermischt und dienen sich gegenseitig als Stütze.

Lässt sich gleich die indische Geometrie, soweit sie in den genannten Werken vorliegt, weder an Umfang noch an innerer Schönheit mit dem grossartigen Gebäude der griechischen Schule vergleichen, so fehlt es ihr doch nicht an \emph{Resultaten, welche den Griechen nicht bekannt gewesen zu sein scheinen} und die besonders dem freien Gebrauch der Rechnung zuzuschreiben sind. Unter diesen hebt Herr \scn{Chasles} als bisher ganz übersehen die elegante Formel hervor, durch welche der Inhalt eines dem \emph{Kreise eingeschriebenen Vierecks} aus den vier Seiten bestimmt wird. Die ähnliche Formel für das Dreieck, welche frühere Schriftsteller als eine dem Orient eigenthümliche Entdeckung betrachtet hatten, findet sich, wie Herr \scn{Chasles} zuerst nachzuweisen scheint, natürlich in geometrischer Einkleidung, in den Schriften des älteren \scn{Heron}.

Höchst merkwürdig ist es (\emph{Mémoire} p.~12), dass bei \scn{Brahmagupta} der richtigen Formel für das Drei- und Viereck die Angabe eines anderen unrichtigen Verfahrens für die Inhaltsbestimmung vorhergeht, und dass dieses andere Verfahren, welches \scn{Brahmagupta} ausdrücklich als falsch bezeichnet, sowohl bei den Römern als auch später in Gebrauch gewesen ist. Es scheint daraus zu folgen, dass die unrichtige Regel, im Occident entstanden, ihren Weg nach dem Orient genommen und dort ihre Widerlegung gefunden hat.

\par\nopagebreak\medskip
\noindent\hfill\scn{Dirichlet}.\par
\DWRule

\DWHyph{german}%
\DWItemTitle{29_observations}{XXIX}{347}{BEMERKUNGEN ÜBER DIE ZWECKMÄSSIGSTE ART, BEOBACHTUNGEN ZUR BESTIMMUNG UNBEKANNTER ELEMENTE ZU VERBINDEN.\footnotemark}{}{Bemerkungen über die zweckmässigste Art, Beobachtungen zu verbinden}%
\footnotetext{Die folgende Notiz scheint die ausführlichere Bearbeitung der in Bd.~I S.~281 dieser Ausgabe von G.~Lejeune Dirichlet's Werken veröffentlichten Arbeit zu sein.\Sig{F.}}%
Es ist eine in den Anwendungen der Mathematik, namentlich in der praktischen Astronomie häufig wiederkehrende Aufgabe, die Elemente oder Constanten, welche der analytische Ausdruck eines Phänomens enthält, durch die Erfahrung zu bestimmen. Wären die Beobachtungen, welche dabei zu Hülfe genommen werden müssen, einer absoluten Genauigkeit fähig, so hätte man es mit einer rein mathematischen Frage zu thun. Es würde hinreichen, so viel Beobachtungen, als das analytische Gesetz unbekannte Elemente involvirt, mit diesem zu vergleichen, um die zur Bestimmung der Unbekannten erforderlichen Gleichungen zu erhalten. Bei der Unvermeidlichkeit der Beobachtungsfehler ist jedoch dieses Verfahren, welches nicht mehr Beobachtungen voraussetzt, als man Elemente zu finden hat, nur als eine erste Annäherung anzusehen, und es liegt der Versuch sehr nahe, den Mangel an Genauigkeit durch die Zahl der Beobachtungen zu ersetzen und diese so mit einander zu verbinden, dass die Fehler, womit sie behaftet sind, sich so viel als möglich gegenseitig compensiren. Das arithmetische Mittel als die einfachste Form für eine solche Verbindung ist von jeher bei den Beobachtern in Gebrauch gewesen, aber erst in der neueren Zeit ist dieses Verfahren Gegenstand einer gründlicheren Untersuchung geworden. \scn{Lagrange} hat 1779\footnote{Aus den gesammelten Abhandlungen von Lagrange geht hervor, dass diese Abhandlung nicht im Jahre 1779 erschienen ist sondern 1770--1773 in den \emph{Miscellanea Taurinensia}. Tome~V.\Sig{F.}} in einer Abhandlung \quotedblbase{}\emph{Sur l'utilité de la méthode de prendre le milieu}\textquotedblleft{} gezeigt, wie man unter gewissen \DWPage{II}{348}Voraussetzungen über das Gesetz der Fehler, welchen die einzelnen Beobachtungen unterworfen sind, die Wahrscheinlichkeit bestimmen kann, dass der Fehler des arithmetischen Mittels innerhalb bestimmter Grenzen fällt, und hat dadurch den ersten Grund zu der Beantwortung der Frage gelegt, welche Combination der Beobachtungen vor allen andern den Vorzug verdiene.

Es ist zu meinem Zweck nicht erforderlich, die zahlreichen und wichtigen Untersuchungen, wozu dieser Gegenstand später Veranlassung gegeben hat, hier näher zu bezeichnen, und wäre auch um so überflüssiger, da unser verehrter College, Herr \scn{Encke}, dem wir interessante Abhandlungen über diese Theorie verdanken, in einer derselben die verschiedenen Gesichtspunkte, unter denen die Combination der Beobachtungen betrachtet worden ist, mit vieler Klarheit charakterisirt hat.~--- Indem ich daher hinsichtlich des Geschichtlichen auf diese Abhandlung verweise, will ich nur den Punkt etwas näher besprechen, an den sich die Betrachtungen anknüpfen, die ich der Akademie vorzulegen wünsche. Meine Bemerkungen betreffen die Art, wie \scn{Laplace} in der \quotedblbase{}\emph{Théorie analytique des probabilités}\textquotedblleft{} die Methode der kleinsten Quadrate begründet. Er selbst drückt sich am Ende des Capitels, welches dieser Untersuchung gewidmet ist\footnote{Théorie analytique des probabilités, Livre~II, Chap.~IV No.~24 p.~348 (III\textsuperscript{ième} éd.); Oeuvres complètes, t.~VII p.~353.\Sig{F.}}, darüber ungefähr in folgender Weise aus:

\quotedblbase{}Sind die gesuchten Elemente, wie man immer voraussetzen kann, schon näherungsweise bekannt, so sind die Correctionen derselben die eigentlichen Unbekannten und die durch die Beobachtungen gegebenen Bedingungsgleichungen gehen in Bezug auf diese in die lineare Form über. Sollen die Finalgleichungen ebenfalls linear sein, so können die Bedingungsgleichungen nur so mit einander verbunden werden, dass man sie der Reihe nach mit Factoren multiplicirt, welche für die Gleichungen, die nicht gebraucht werden sollen, der Null gleich sind, und dann durch Addition zu einer Finalgleichung vereinigt. Ein zweites System von Factoren giebt eine zweite Endgleichung u.~s.~w., bis die Zahl derselben der Anzahl der Elemente gleich wird. Nun ist klar, dass die Factoren so einzurichten sind, dass der mittlere Fehler jedes Elements d.~h.\ das Integral jedes möglichen Fehlers mit seiner Wahrscheinlichkeit multiplicirt ein Minimum werde. Bei einer geringen Zahl von Beobachtungen sind die zu wählenden Factoren von dem Gesetz der Fehler abhängig, denen die Beobachtungen unterworfen sind.~--- Werden hingegen, wie es in der Astronomie gewöhnlich der Fall ist, \DWPage{II}{349}die Beobachtungen sehr zahlreich, so hört diese Abhängigkeit auf, und die Theorie zeigt, dass die vortheilhaftesten Factoren mit denen zusammenfallen, welche der Methode der kleinsten Quadrate entsprechen. Diese Methode ist daher bei zahlreichen Bedingungsgleichungen allen andern vorzuziehen, vorausgesetzt, dass man nur lineare Finalgleichungen anwenden will.\textquotedblleft{}

Zu der eben ausgesprochenen Beschränkung, die in gewissem Sinne durch die Praxis geboten zu sein scheint, tritt bei der analytischen Bestimmung des vortheilhaftesten Factorensystems noch eine andere hinzu, die nämlich, dass die Factoren nur von den Coefficienten der Elemente, keineswegs aber von den in den Bedingungsgleichungen enthaltenen constanten Gliedern, die mit den Beobachtungsfehlern behaftet sind, abhängen sollen. Bedenkt man, dass diese Coefficienten ganz durch die Umstände gegeben sind, unter denen die Beobachtungen angestellt werden, z.~B.\ durch die Zeit, wo sie stattfinden, so sieht man sogleich, wenn man sich der Einfachheit wegen auf ein Element beschränkt, dass die von \scn{Laplace} gegebene analytische Behandlung eigentlich folgender Aufgabe entspricht:

Es sollen zu vorher bestimmten Zeiten Beobachtungen angestellt werden. Welches ist alsdann von allen im voraus der Grösse und Ordnung nach angegebenen Factorensystemen dasjenige, von dessen Anwendung man die vortheilhafteste Bestimmung des unbekannten Elements zu erwarten hat?

Wollte\footnote{Hier beginnt die in Bd.~I S.~281 dieser Ausgabe von G.~Lejeune Dirichlet's Werken veröffentlichte Arbeit (nicht wörtlich)\Sig{F.}} man diese zweite Beschränkung nicht gelten lassen, sondern bei der Bestimmung der Factoren den wirklichen Erfolg der Beobachtungen berücksichtigen, so würde man leicht finden, dass bei noch so zahlreichen Beobachtungen die zu wählenden Factoren immer vom Fehlergesetz abhängig bleiben, und daher bei der Unbekanntheit desselben nicht dargestellt werden können. Allein man würde sehr irren, wenn man daraus den Schluss ziehen wollte, dass sich bei der mangelnden Kenntniss des Fehlergesetzes keine Factorensysteme angeben lassen, die im Allgemeinen ebenso vortheilhafte Resultate versprechen, als dies bei der Methode der kleinsten Quadrate der Fall ist, der bekanntlich Factoren entsprechen, die den Coefficienten des Elements in den einzelnen Bedingungsgleichungen proportional sind. Ich will dies für den einfachsten Fall zu zeigen versuchen, wo die zu bestimmende Grösse unmittelbar \DWPage{II}{350}Gegenstand der Beobachtung ist und das Resultat der Methode der kleinsten Quadrate in das arithmetische Mittel übergeht.

Denkt man sich eine grosse ungerade Anzahl $(2n+1)$ von Beobachtungen und bezeichnet mit $B_1, B_2, \ldots, B_{2n+1}$ nach ihrer Grösse geordnet die von der Beobachtung für die zu bestimmende Unbekannte $u$ gegebenen Werthe, so kann man für $u$ dasjenige $B$ wählen, welches die Mitte einnimmt oder mit dem Index $n+1$ versehen ist. Dieses längst bekannte Verfahren ist offenbar als ein specieller Fall der linearen Behandlung der Bedingungsgleichungen anzusehen, in welcher Form es erscheint, wenn man alle Factoren der Null gleich setzt mit Ausnahme desjenigen, welcher die $(n+1)^{\mathrm{te}}$ Gleichung multiplicirt und welcher beliebig bleibt und z.~B.\ gleich $1$ genommen werden kann. ---

Ebenso klar ist es aber auch, dass dieses Factorensystem nicht unter denen begriffen ist, welche \scn{Laplace} mit einander vergleicht, um durch diese Vergleichung dasjenige auszumitteln, welches das vortheilhafteste Resultat zu erwarten berechtigt. Es sind nämlich bei der angegebenen Methode die Factoren zwar der Grösse nach von den Werthen $B_1, B_2, \ldots$ unabhängig, allein bei Anwendung derselben wird doch auf diese Werthe, die erst nach gemachter Beobachtung bekannt sind, in sofern Rücksicht genommen, als diejenige Bedingungsgleichung mit der Einheit multiplicirt wird, d.~h.\ allein zur Bestimmung der Unbekannten $u$ gebraucht wird, in welcher $B$ der Grösse nach zwischen allen übrigen in der Mitte liegt.

\scn{Laplace} erwähnt dieses Verfahren (\emph{Introd.}\ pag.~56) und fügt hinzu, dass man sich durch Anwendung desselben bei wachsender Anzahl der Beobachtungen dem wahren Werth von $u$ ins Unendliche nähere, dass jedoch das arithmetische Mittel als die vortheilhafteste Methode vorzuziehen sei. Diese Behauptung schien mir nicht einleuchtend, da die Art, wie \scn{Laplace} das arithmetische Mittel begründet, gar keine Vergleichung mit diesem Verfahren gewährt und also ganz unentschieden lässt, welcher von beiden Methoden der Vorzug gebührt. Ich habe daher versucht, beide Verfahrungsarten hinsichtlich des Fehlers, den sie befürchten lassen mit einander zu vergleichen. In Bezug auf das arithmetische Mittel hat \scn{Laplace} die Grenzen bestimmt, innerhalb welcher der Fehler, womit dasselbe behaftet ist, mit einer gegebenen Wahrscheinlichkeit liegt. Für das andere Verfahren bietet dieselbe Methode wenig Schwierigkeiten dar und führt zu einem höchst einfachen Resultat. Vergleicht man dieses mit dem, welches dem arithmetischen Mittel entspricht, so findet \DWPage{II}{351}man, dass bei derselben Wahrscheinlichkeit die Fehlergrenzen der Resultate beider Methoden in einem constanten, d.~h.\ von dieser Wahrscheinlichkeit unabhängigen Verhältnisse stehen, ohne dass sich im Allgemeinen entscheiden lässt, bei welcher Methode die Fehlergrenzen enger ausfallen. Das Verhältniss ist das zweier Constanten, welche beide von dem unbekannten Fehlergesetz der Beobachtungen abhängen; die Constante, welche dem arithmetischen Mittel entspricht, wird durch ein Integral ausgedrückt, welches sich über den ganzen Umfang der Fehlercurve erstreckt, während die zum andern Verfahren gehörige bloss durch die Ordinate im Anfangspunkt der Coordinaten bestimmt wird.

\DWRule

\DWHyph{french}%
\DWItemTitle{30_indet}{XXX}{352}{NOTE SUR UN THÉORÈME D'ANALYSE INDÉTERMINÉE.}{}{Note sur un théorème d'analyse indéterminée}

\DWRule[0.14\linewidth]

Je lis dans le résumé des séances de l'Académie des Sciences, inséré dans les Annales de Chimie et de Physique: \quotedblbase{}M.~\scn{Lamé} présente un mémoire sur l'impossibilité de l'équation $x^5 + y^5 = 2^n z^5$, en nombres entiers\textquotedblleft{}. Cela me rappelle un théorème du même genre sur lequel je suis tombé, il y a plus d'un an, et dont voici l'énoncé.

L'équation $x^3 \pm y^3 = 2^n z^3$ est impossible en nombres entiers et positifs.

Pour démontrer ce théorème, il suffira de prouver l'impossibilité de ces trois équations
\begin{equation*}\tag{$a$}
  x^3 \pm y^3 = z^3,\qquad x^3 \pm y^3 = 2z^3,\qquad x^3 \pm y^3 = 4z^3.
\end{equation*}
Car, si l'on voulait supposer $x^3 \pm y^3 = 2^n z^3$, $n$ étant $=$ ou $> 3$, on n'aurait qu'à faire $n = 3k + r$, $r$ étant un des nombres $0, 1, 2$; ce qui changerait l'équation précédente en celle-ci $x^3 \pm y^3 = 2^r(2^k z)^3$, qui rentre dans une des équations~($a$) supposées impossibles.

L'impossibilité des deux premières des équations~($a$) est démontrée depuis longtemps, comme on peut le voir dans le second volume de l'Algèbre d'\scn{Euler} ou dans la théorie des nombres de M.~\scn{Legendre}. Je n'ai donc qu'à m'occuper de la troisième.

Soit, s'il est possible, $x^3 \pm y^3 = 4z^3$. Si, comme il est permis, on suppose les nombres $x, y$ premiers entre eux, ils seront impairs tous deux. Faisant donc $x = p + q$ et $\pm y = p - q$, les nombres $p$ et $q$ seront entiers, premiers entre eux, et de plus l'un pair, l'autre impair. La substitution des valeurs précédentes donne l'équation $p(p^2 + 3q^2) = 2z^3$, qui montre que c'est $p$ qu'il faut supposer pair, sans quoi le premier membre serait impair; $\frac{p}{2}$ est donc \DWPage{II}{353}entier et l'on a $\frac{p}{2}(p^2 + 3q^2) = z^3$. Il y a maintenant deux cas à distinguer selon que $p$ est ou n'est pas divisible par $3$.

Premier cas.~--- Si $p$ n'est pas divisible par $3$, $\frac{p}{2}$ et $p^2 + 3q^2$ seront premiers entre eux, et leur produit étant un cube, chacun de ces nombres devra en être un. Pour faire $p^2 + 3q^2$ égal à un cube de la manière la plus générale, on n'a, comme on sait, qu'à poser ces deux équations $p = m^3 - 9mn^2$, $q = 3m^2 n - 3n^3$. D'après ce qui a été dit sur les nombres $p$ et $q$, on verra facilement que $m$ doit être premier à $n$, et de plus pair et non divisible par $3$. Il suit de là que les trois facteurs du second membre de l'équation
\[
  \frac{p}{2} = \frac{m}{2}(m + 3n)(m - 3n)
\]
sont premiers entre eux. Leur produit $\frac{p}{2}$ devant être un cube, il faudra que chacun de ces facteurs en soit un; on aura par conséquent
\[
  \frac{m}{2} = \alpha^3,\qquad m + 3n = \beta^3,\qquad m - 3n = \gamma^3,
\]
d'où l'on tire cette équation $\beta^3 + \gamma^3 = 4\alpha^3$, qui est semblable à la première $x^3 \pm y^3 = 4z^3$, mais exprimée en nombres beaucoup plus petits.

Second cas. Si $p$ est divisible par $3$, on fera $p = 3r$, et $r$ sera, comme $p$, pair et premier à $q$. On aura ainsi $\frac{9r}{2}(q^2 + 3r^2) = z^3$. On verra facilement que les deux facteurs du premier membre sont premiers entre eux; il faut donc que chacun d'eux soit un cube. Pour faire $q^2 + 3r^2$ égal à un cube, on posera comme dans le premier cas, $q = m^3 - 9mn^2$, et $r = 3m^2 n - 3n^3$. On peut s'assurer que $n$ doit être premier à $m$, et de plus pair; $\frac{n}{2}$ sera donc entier et l'on aura $\frac{9r}{2} = 27\frac{n}{2}(m + n)(m - n)$. Les facteurs $\frac{n}{2}$, $m + n$, $m - n$ sont premiers entre eux d'après ce qu'on vient de dire sur $m$ et $n$; et leur produit multiplié par le cube $27$ devant être un cube, il faut que chacun d'eux soit un cube. On aura donc $\frac{n}{2} = \alpha^3$, $m + n = \beta^3$, $m - n = \gamma^3$ et par conséquent $\beta^3 - \gamma^3 = 4\alpha^3$, équation semblable à la proposée $x^3 \pm y^3 = 4z^3$, mais exprimée en nombres beaucoup plus petits.

On conclut de là, à la manière ordinaire, que l'équation proposée n'est pas possible.

\DWHyph{french}%
\DWItemTitle{31_bernoulli}{XXXI}{354}{DÉMONSTRATION DU THÉORÈME DE BERNOULLI.\footnotemark}{}{Démonstration du théorème de Bernoulli}%
\footnotetext{\DWHyph{german}Die obige Notiz enthält eine getreue Wiedergabe eines Manuscriptes, welches ersichtlich nicht in druckreifer Gestalt abgefasst ist.\Sig{F.}}%
Désignant $l$ la somme des termes du développement $(p+q)^n$ (où $p+q=1$) depuis celui, qui contient $q^h$ jusqu'à celui qui contient $q^{h'}$, il est facile de voir qu'on a
\begin{equation}
  l = \frac{1}{2\pi}\int_{-\pi}^{+\pi}[p+qe^{z\sqrt{-1}}]^n e^{-(h+h')\frac{z}{2}\sqrt{-1}}\frac{\sin(h'-h+1)\frac{z}{2}}{\sin\frac{z}{2}}\,dz.
  \tag{1}
\end{equation}
Cette expression peut être mise dans cette autre forme en posant $h=b-c$, $h'=b+c$:
\begin{equation}
  l = \frac{1}{\pi}\int_0^\pi [p^2+q^2+2pq\cos z]^{\frac{n}{2}}\cos(n\psi-bz)\frac{\sin(c+\frac{1}{2})z}{\sin\frac{z}{2}}\,dz
  \tag{2}
\end{equation}
où
\[
  \psi = \arctg\frac{q\sin z}{p+q\cos z},
\]
on tire de là
\begin{equation}
  \psi = qz - Qz^3 + \text{etc.},
  \tag{3}
\end{equation}
en faisant pour abréger
\[
  Q = \tfrac{1}{3}q^3 - \tfrac{1}{2}q^2 + \tfrac{1}{6}q,
\]
\begin{equation}
\left\{\begin{aligned}
  \log(p^2+q^2+2pq\cos z)^{\frac{n}{2}}
    &= -\frac{n}{2}pqz^2 + n\left(\frac{pq}{24}-\frac{p^2q^2}{4}\right)z^4 + \cdots\\
  (p^2+q^2+2pq\cos z)^{\frac{n}{2}}
    &= e^{-\frac{n}{2}pqz^2}\left(1 + n\left(\frac{pq}{24}-\frac{p^2q^2}{4}\right)z^4 + \cdots\right),
\end{aligned}\right.
\tag{4}
\end{equation}
\begin{equation}
  \frac{1}{\sin\frac{z}{2}} = \frac{2}{z}\left(1+\frac{z^2}{24}+\cdots\right),
  \tag{5}
\end{equation}
\begin{multline}
  l = \frac{2}{\pi}\int dz\,e^{-\frac{n}{2}pqz^2}\frac{\sin(c+\frac{1}{2})z}{z}\left(1+\frac{z^2}{24}+nkz^4+\cdots\right)\\
  \cos((nq-b)z-nQz^3+\cdots).
  \tag{6}
\end{multline}

\DWHyph{german}%
\DWPage{II}{355}Es sei\footnote{Von hier an ist das Manuscript in deutscher Sprache.\Sig{F.}} $nq=b$ und $c+\frac{1}{2}=\gamma\sqrt{n}$, $z=\frac{\varphi}{\sqrt{n}}$, so kommt
\begin{multline}
  l = \frac{2}{\pi}\int d\varphi\,e^{-\frac{pq}{2}\varphi^2}\frac{\sin\gamma\varphi}{\varphi}\left(1+\frac{\varphi^2}{24n}+\frac{k\varphi^4}{n}+\cdots\right)\\
  \left(1-n^2\frac{Q\varphi^6}{n^3}+\cdots\right),
  \tag{7}
\end{multline}
\begin{equation}
  l = \frac{2}{\pi}\int_0^\infty d\varphi\,e^{-\frac{pq}{2}\varphi^2}\frac{\sin\gamma\varphi}{\varphi}
    = \frac{2}{\sqrt{\pi}}\int_0^{\frac{\gamma}{\sqrt{2pq}}} e^{-u^2}\,du.
  \tag{8}
\end{equation}
Die Wahrscheinlichkeit, dass bei einem aus $n$ einfachen Ereignissen .\,.\,.\,.\,. $B$ (dessen Wahrscheinlichkeit $q$) zwischen
\[
  qn \pm \gamma\sqrt{n}
\]
liegt, ist also
\[
  \frac{2}{\sqrt{\pi}}\int_0^{\frac{\gamma}{\sqrt{2pq}}} e^{-u^2}\,du,
\]
oder $\frac{\gamma}{\sqrt{2pq}}=\beta$ gesetzt, ist
\[
  \frac{2}{\sqrt{\pi}}\int_0^\beta e^{-u^2}\,du
\]
die Wahrscheinlichkeit, dass $\frac{Q}{n}$ zwischen
\[
  q \pm \beta\sqrt{2pq}\sqrt{n}
\]
liegt.

\par\Needspace{7\baselineskip}%
\DWSection{BEMERKUNGEN ZUR VORSTEHENDEN ABHANDLUNG.}

1) Die Formel (1) lässt sich folgendermassen verificiren:
\[
  l = \frac{1}{2\pi}\int_{-\pi}^{+\pi}[p+qe^{zi}]^n e^{-(h+h')\frac{zi}{2}}\frac{\sin(h'-h+1)\frac{z}{2}}{\sin\frac{z}{2}}\,dz.
\]
Wir formen den Werth von
\[
  l = \sum_{\alpha=0}^{n}\frac{n_\alpha}{2\pi}p^{n-\alpha}q^\alpha\int_{-\pi}^{+\pi}e^{zi\alpha}e^{-(h+h')\frac{zi}{2}}\frac{\sin(h'-h+1)\frac{z}{2}}{\sin\frac{z}{2}}\,dz
\]
um, indem wir setzen
\[
  J_\alpha = \frac{1}{2\pi}\int_{-\pi}^{+\pi}e^{zi\alpha-(h+h')\frac{zi}{2}}\frac{\sin(h'-h+1)\frac{z}{2}}{\sin\frac{z}{2}}\,dz
\]
\DWPage{II}{356}oder
\[
  J_\alpha = \frac{1}{2\pi}\int_{-\pi}^{+\pi}e^{zi\alpha-(h+h')\frac{zi}{2}}\frac{e^{(h'-h+1)\frac{zi}{2}}-e^{-(h'-h+1)\frac{zi}{2}}}{e^{\frac{zi}{2}}-e^{-\frac{zi}{2}}}\,dz.
\]
Man substituire
\[
  e^{zi} = u,
\]
so wird
\[
  J_\alpha = \frac{1}{2\pi i}\int u^{\alpha-1-h'}(1+u+u^2+\cdots+u^{h'-h})\,du,
\]
wo die Integration sich über die Peripherie des $u=0$ umgebenden Einheitskreises erstreckt.

Man erkennt daraus, dass
\[
  J_\alpha = 0,\quad \text{wenn }\alpha < h\text{ oder }\alpha > h'
\]
und
\[
  J_\alpha = 1,\quad \text{wenn }h \leqq \alpha \leqq h'.
\]
Also ist in der That
\[
  l = n_h p^{n-h} q^h + n_{h+1} p^{n-h-1} q^{h+1} + \cdots + n_{h'} p^{n-h'} q^{h'}.
\]

2) Setzt man in (1)
\[
  h = b - c,\qquad h' = b + c,
\]
so kommt
\[
  l = \frac{1}{2\pi}\int_{-\pi}^{+\pi}(p+qe^{iz})^n e^{-bzi}\frac{\sin(c+\frac{1}{2})z}{\sin\frac{z}{2}}\,dz.
\]
Bezeichnet man den Modul von $p+qe^{zi}$ mit $P$, das Argument mit $\psi$, so erhält man
\[
  l = \frac{1}{2\pi}\int_{-\pi}^{+\pi}(P^2)^{\frac{n}{2}}e^{n\psi i - bzi}\frac{\sin(c+\frac{1}{2})z}{\sin\frac{z}{2}}\,dz,
\]
also folgt (2)
\[
  l = \frac{1}{\pi}\int_0^\pi [p^2+q^2+2pq\cos z]^{\frac{n}{2}}\cos(n\psi-bz)\frac{\sin(c+\frac{1}{2})z}{\sin\frac{z}{2}}\,dz.
\]

3) Zu (6). Es ist
\begin{multline*}
  l = \frac{2}{\pi}\int_0^\pi dz\,e^{-\frac{n}{2}pqz^2}\frac{\sin(c+\frac{1}{2})z}{z}
      \left[1+n\left(\frac{pq}{24}-\frac{p^2q^2}{4}\right)z^4+\cdots\right]\\
      \times\left[1+\frac{z^2}{24}+\frac{7z^4}{5760}+\cdots\right]\cdot\cos((nq-b)z-nQz^3+\cdots),
\end{multline*}
folglich
\begin{multline*}
  l = \frac{2}{\pi}\int_0^\pi dz\,e^{-\frac{n}{2}pqz^2}\frac{\sin(c+\frac{1}{2})z}{z}
      \left[1+\frac{z^2}{24}+n\left(\frac{pq}{24}-\frac{p^2q^2}{4}\right)z^4+\frac{7z^4}{5760}+\cdots\right]\\
      \cdot\cos((nq-b)z-nQz^3+\cdots);
\end{multline*}
um also die im Text angegebene Formel zu erhalten, hat man zu setzen
\[
  nk = n\left(\frac{pq}{24}-\frac{p^2q^2}{4}\right) + \frac{7}{5760}.
\]

\DWPage{II}{357}4) In (7) muss $\frac{Q^2}{2}$ statt $Q$ gesetzt werden, es muss also heissen
\begin{multline*}
  l = \frac{2}{\pi}\int_0^{\pi\sqrt{n}} d\varphi\,e^{-\frac{pq}{2}\varphi^2}\frac{\sin\gamma\varphi}{\varphi}
      \left(1+\frac{\varphi^2}{24n}+k\frac{\varphi^4}{n}+\cdots\right)\\
      \left(1-\frac{n^2Q^2\varphi^6}{2n^3}+\cdots\right).
\end{multline*}

5) In (8) ist zunächst die Annahme gemacht, dass $n$ sehr gross ist. Um den zweiten Theil der Gleichung zu verificiren, gehe man von der bekannten Formel aus
\[
  \int_0^\infty e^{-x^2}\cos 2\alpha x\,dx = \frac{\sqrt{\pi}}{2}e^{-\alpha^2}.
\]
Daraus folgt
\[
  \frac{d}{d\alpha}\int_0^\infty e^{-x^2}\frac{\sin 2\alpha x}{x}\,dx = 2\int_0^\infty e^{-x^2}\cos 2\alpha x\,dx = \sqrt{\pi}e^{-\alpha^2}.
\]
Und da $\int_0^\infty e^{-x^2}\frac{\sin 2\alpha x}{x}\,dx$ für $\alpha=0$ verschwindet, erhält man
\[
  \int_0^\infty e^{-x^2}\frac{\sin 2\alpha x}{x}\,dx = \sqrt{\pi}\int_0^\alpha e^{-u^2}\,du.
\]

Für $x=\varphi\sqrt{\frac{pq}{2}}$, $\alpha=\frac{\gamma}{\sqrt{2pq}}$ ergiebt sich hieraus (8).

6) In der drittletzten Zeile der Arbeit S.~355 tritt der Buchstabe $Q$ in anderer Bedeutung auf als vorher auf Seite~354, Gl.~(3), (6) und (7), nämlich als das Vorkommen von $B$, d.~h.\ als Anzahl derjenigen unter den $n$ Versuchen, in denen das Ereigniss $B$ (von der Wahrscheinlichkeit $q$) eintritt; $l$ ist die Wahrscheinlichkeit, dass dieses $Q$ höchstens gleich $h'$ und mindestens gleich $h$ ist, dass also
\[
  h = b - c \leqq Q \leqq b + c = h'
\]
oder (nachdem $b=qn$, $c+\frac{1}{2}=\gamma\sqrt{n}$ gewählt ist), dass $Q$ zwischen den Grenzen
\[
  qn \pm (\gamma\sqrt{n}-\tfrac{1}{2})
\]
oder abgerundet
\[
  qn \pm \gamma\sqrt{n}
\]
liegt.

Aus diesem Grunde gehört in der vorletzten Zeile des Textes $\sqrt{n}$ nicht in den Zähler sondern in den Nenner; $l$ ist die Wahrscheinlichkeit, dass das Verhältniss $\frac{Q}{n}$ zwischen
\[
  q \pm \frac{\gamma}{\sqrt{n}} = q \pm \frac{\beta\sqrt{2pq}}{\sqrt{n}}
\]
liegen wird.
\par\noindent\hfill F.\par
\DWRule

\DWHyph{german}%
\DWItemTitle{32_preisfrage}{XXXII}{358}{PREISFRAGE DER PHYSIKALISCH-MATHEMATISCHEN KLASSE DER KÖNIGLICH-PREUSSISCHEN AKADEMIE DER WISSENSCHAFTEN ZUR JUBELFEIER DES REGIERUNGS-ANTRITTS KÖNIGS FRIEDRICHS II.\ AUF DAS JAHR 1844.\footnotemark}{Bekannt gemacht am Jahrestage des Regierungs-Antritts Friedrichs II.\ den 31.~Mai 1840.}{Preisfrage der Königl.-Preuss. Akademie der Wissenschaften (1844)}%
\footnotetext{Wie aus den Sitzungsprotokollen der physikalisch-mathematischen Klasse aus dem Jahre 1840 hervorgeht, ist die obige Preisaufgabe auf die Veranlassung von Lejeune Dirichlet von der Akademie gestellt worden.\Sig{F.}}%
Der durch seine Allgemeinheit und Einfachheit gleich merkwürdige Satz, welchen die Wissenschaft \scn{Abel} verdankt, scheint den Keim zu einer vollständigen Theorie aller Integrale zu enthalten, deren Element eine algebraische Function der Veränderlichen ist. Für die einfachsten Formen dieser Function geht der \scn{Abel}'sche Satz in die längst bekannten Grundgleichungen der trigonometrischen und elliptischen Functionen über, und man kann aus dem Umfange und der Wichtigkeit, welche die Theorie dieser beiden Gattungen von Transcendenten durch die wiederholten Bemühungen der Mathematiker erlangt hat, schon jetzt mit grosser Wahrscheinlichkeit auf die künftige Bedeutung der allgemeinen Theorie schliessen, welche \scn{Abel} durch seine Entdeckung vorbereitet hat. Was bis jetzt auf dem von ihm gelegten Grunde, hauptsächlich durch \scn{Legendre}, \scn{Jacobi} und \scn{Richelot} geleistet worden ist, kann als ein erster, wichtiger Anfang zu einer ausgedehnten Disciplin betrachtet werden, welche den Analysten ohne Zweifel noch lange Stoff zu den umfassendsten Untersuchungen geben wird. Für diese Untersuchungen scheint die Analogie, welche \DWPage{II}{359}der Gegenstand mit den schon so vielfach erforschten Transcendenten ähnlicher aber einfacherer Natur darbietet, ein mächtiges Hülfsmittel an die Hand zu geben, von dessen Benutzung man sich um so grösseren Erfolg versprechen darf, als durch die völlige Umgestaltung, welche die Theorie der elliptischen Functionen in neuerer Zeit erfahren hat, diese selbst der schon früher ausgebildeten Lehre von den Kreisfunctionen ähnlicher geworden ist.

Wenn gleich nämlich die eben erwähnte Erweiterung und Bereicherung der Integralrechnung wie alle bedeutenderen analytischen Entdeckungen nicht aus einem einzigen, sondern aus dem Zusammenwirken mehrerer sich gegenseitig unterstützenden Gedanken hervorgegangen ist, so scheint doch einem derselben die grösste Wichtigkeit beigelegt werden zu müssen, weil er mehr als irgend ein anderer zu dieser Umgestaltung wirksam gewesen ist und alle Theile der neuen Theorie innig durchdringt. Während die früheren Bearbeiter dieses Gegenstandes das elliptische Integral als eine Function seiner Amplitudo ansahen, geht die neue Betrachtungsweise wesentlich von dem entgegengesetzten Gesichtspunkte aus und behandelt die Amplitudo oder vielmehr gewisse trigonometrische Verbindungen derselben als Functionen des Integrals, gerade wie man schon früher zu den wichtigsten Eigenschaften der vom Kreise abhängigen Transcendenten gelangt war, indem man den Sinus und Cosinus als Functionen des Bogens und nicht diesen als eine Function von jenen betrachtete. Die zahlreichen und glänzenden Resultate, welche die Folge dieser neuen Behandlung gewesen sind, machen es im höchsten Grade wünschenswerth, dass dieselbe Betrachtungsweise auf die complicirteren Transcendenten angewendet werde, welche \scn{Abel} in die Wissenschaft eingeführt und deren Fundamentaleigenschaften er begründet hat. Einen bedeutenden Schritt in dieser Richtung hat schon \scn{Jacobi} gethan, welcher gezeigt hat, dass die den \scn{Abel}'schen Integralen entsprechenden umgekehrten Functionen zwei oder mehr Veränderliche enthalten und die merkwürdige Eigenschaft besitzen vier- oder mehrfach periodisch zu sein. Dieses Resultat wirft ein ganz neues Licht auf die Natur dieser Transcendenten, lässt aber zugleich den ganzen Umfang der Schwierigkeiten erkennen, welche der vollständigen Darstellung dieser umgekehrten Functionen im Wege stehen und welche zu überwinden sind, wenn die Theorie der \scn{Abel}'schen Transcendenten auf denselben Grad von Ausbildung gebracht werden soll, welchen die der elliptischen Functionen schon erlangt hat.

Von den Vortheilen überzeugt, welche der Analysis aus der weiteren \DWPage{II}{360}Entwickelung dieser Theorie erwachsen müssen, glaubt die Königliche Akademie, welche durch die Gedächtnissfeier der Thronbesteigung Friedrichs des Zweiten veranlasst wird, eine ausserordentliche Preisbewerbung zu eröffnen, eine der Würde dieser Feier angemessene Wahl zu treffen, wenn sie diesen Gegenstand den Mathematikern zur Bearbeitung vorlegt. Sie verlangt daher:
\begin{quote}
\quotedblbase{}Eine ausführliche Untersuchung der \scn{Abel}'schen Integrale, und besonders der Functionen von zwei oder mehr Veränderlichen, welche als die umgekehrten Functionen derselben anzusehen sind.\textquotedblleft{}
\end{quote}

Die Akademie enthält sich jeder näheren Bestimmung über den Umfang, welcher der Behandlung des Gegenstandes zu geben sein wird, da nur die Bearbeitung selbst darüber entscheiden kann, ob die \scn{Abel}'schen Integrale schon jetzt in ihrer ganzen Allgemeinheit mit Erfolg untersucht werden können, oder ob man sich zunächst auf besondere Klassen derselben, und vielleicht sogar auf diejenige beschränken muss, welche unmittelbar auf die elliptischen Functionen folgt.
\DWRule

\DWHyph{german}%
\DWItemTitle{33_quadratur}{XXXIII}{361}{ÜBER DIE QUADRATUR DES KREISES.\footnotemark}{}{Über die Quadratur des Kreises}%
\footnotetext{Das obige von Dirichlet's Hand herrührende Fragment scheint ein Entwurf eines gemeinfasslichen Vortrages zu sein, welchen Dirichlet zu halten beabsichtigte oder vielleicht auch gehalten hat.\Sig{F.}}%
Es ist eine höchst merkwürdige Erscheinung, dass bei den grossen, man kann sagen, alle Erwartungen übersteigenden Fortschritten, welche die Mathematik in den letzten Jahrhunderten gemacht hat, mehrere Fragen, welche sich schon in den frühesten Zeiten darbieten mussten, und in der That beinahe so alt als die Wissenschaft selbst sind, aller Bemühungen ungeachtet, noch immer nicht entschieden sind. ---

Zu diesen Aufgaben gehört unter andern die Quadratur des Kreises, welche schon bei den Griechen durch ihre Schwierigkeiten einen hohen Grad von Berühmtheit erlangt hatte. Die Alten suchten die Auflösung aller Aufgaben durch rein geometrische Construction zu bewerkstelligen, und zur Auflösung der Aufgabe, wovon hier die Rede ist, wäre also nöthig, wenn man dieselbe in demselben Sinne, wie die griechischen Mathematiker nimmt, dass man zeigte, durch welche geometrische Construction aus dem Halbmesser eines gegebenen Kreises die Seite des Quadrats abgeleitet werden kann, welches mit dem gegebenen Kreise denselben Inhalt hat. Es entsteht hier die Frage, ob eine solche Ableitung überhaupt möglich sei. Zur vollständigen Beantwortung dieser Frage wird entweder die Angabe der Construction erfordert, durch welche diese Ableitung geschehen kann, oder es muss dargethan werden, dass die Seite des Quadrats durch den Halbmesser auf geometrischem Wege nicht bestimmt werden kann. Man hat oft versucht, die von den Neueren erfundenen so fruchtbaren Methoden, die zu so vielen Resultaten geführt haben, welche die Alten bei ihren beschränkten Hülfsmitteln für unerreichbar halten mussten, auch auf die Entscheidung dieser Frage anzuwenden, ohne dass dies bisher vollständig \DWPage{II}{362}gelungen wäre. Ehe ich aber zur Darstellung des einzigen befriedigenden Resultats übergehe, welches aus diesen Bemühungen hervorgegangen ist, ist es nöthig mit wenigen Worten anzugeben, unter welcher Form sich die Frage darstellt, wenn man dieselbe in die bei den neueren Mathematikern übliche Sprache überträgt.~--- Unter Quadratur des Kreises versteht man (wie schon früher bemerkt worden) die Ableitung der Seite des Quadrats, welches denselben Inhalt, wie ein gegebener Kreis hat, aus dem Halbmesser des Kreises; und zwar muss diese Ableitung durch geometrische Construction geschehen, mit welchem Namen man bekanntlich zwar beliebige aber endliche Verbindung von folgenden einfachen Constructionen oder Operationen bezeichnet: \quotedblbase{}Zeichnung einer geraden Linie durch zwei gegebene Punkte\textquotedblleft{} und \quotedblbase{}Beschreibung eines Kreises, dessen Mittelpunkt und Halbmesser gegeben sind\textquotedblleft{}. ---

In der analytischen Geometrie wird umständlich gezeigt, dass wenn eine Linie sich aus einer anderen auf die eben näher angegebene Weise ableiten lässt, das Verhältniss der beiden Linien durch einen Ausdruck dargestellt werden kann, in dem ausser den vier Fundamentaloperationen der Rechnung nur noch eine oder mehrere Ausziehungen von Quadratwurzeln vorkommen, und dass umgekehrt, wenn ein solcher Ausdruck gegeben ist, sich immer durch geometrische Construction eine Linie finden lässt, welche zu einer gegebenen in dem durch den Ausdruck bestimmten Verhältniss steht. Die Frage ist also, wenn man dieselbe durch Rechnung entscheiden will, folgende. \quotedblbase{}Lässt sich das Verhältniss des Durchmessers zur Seite des dem Kreise gleichen Quadrats durch eine endliche Verbindung von den eben angegebenen Rechnungsoperationen darstellen?\textquotedblleft{} Statt des genannten Verhältnisses kann man auch das des Durchmessers zum Umfange betrachten, da sich das eine aus dem anderen sehr leicht ableiten lässt, oder mit anderen Worten, da die Quadratur und Rectification des Kreises eigentlich eine und dieselbe Aufgabe sind.~--- In der That wird die Frage gewöhnlich auf die zuletzt genannte Weise gestellt, und es kommt also, um dieselbe zu entscheiden, darauf an zu untersuchen, ob sich das Verhältniss des Durchmessers zum Umfange\Sic{33}, welches man mit $\pi$ bezeichnet, durch einen Ausdruck, wie wir ihn oben definirt haben, darstellen lässt. Alles, was bisher zur Beantwortung dieser Frage versucht worden ist, und namentlich einige von \scn{Lambert} angestellte Untersuchungen, von denen sogleich umständlich die Rede sein soll, [haben] die Unmöglichkeit einer solchen Darstellung und mithin die der Quadratur des Kreises sehr wahrscheinlich gemacht. Allein es wäre dennoch sehr zu \DWPage{II}{363}wünschen, dass man einen strengen Beweis für die Unmöglichkeit fände. Denn abgesehen davon, dass Wahrheiten, von denen sich keine praktischen Anwendungen machen lassen, (und unter diese wird man unstreitig den soeben als höchst wahrscheinlich dargestellten Satz von der Unmöglichkeit der Quadratur des Kreises rechnen müssen) uns nur in sofern interessiren, als wir dieselben durch strenge Schlüsse als Wahrheiten erkannt haben, ist es auch nicht selten der Fall gewesen, dass das, was durch wiederholte vergebliche Bemühungen als höchst wahrscheinlich unmöglich erschien, zuletzt als möglich erkannt und wirklich ausgeführt wurde. Ein merkwürdiges Beispiel dieser Art bietet uns eine Aufgabe dar, mit der sich schon die griechischen Mathematiker beschäftigt haben, die aber erst in der neuesten Zeit in ihrer ganzen Allgemeinheit aufgelöst worden ist. Ich meine die Theilung des Kreises. Schon in \scn{Euklid}'s Elementen findet man die geometrische Construction für die Theilung des Kreises in 3, 5 und 15 Theile, aus der sich durch wiederholte Halbirung der Bogen [noch andere herleiten lassen].

Alle späteren Bemühungen, die Theilung auch in anderen Fällen durch geometrische Construction zu bewerkstelligen, blieben fruchtlos, und man schien zuletzt allgemein der Ueberzeugung zu sein, dass die eben angegebenen Fälle wirklich die einzigen sind, in welchen eine solche Theilung möglich ist, bis \scn{Gauss} das Gegentheil auf eine ebenso überraschende als glänzende .\,.\,.\,.
\DWRule

\DWHyph{latin}%
\DWItemTitle{34_akadem_rede}{XXXIV}{364}{ENTWURF ZU EINER AKADEMISCHEN REDE.\footnotemark}{}{Entwurf zu einer akademischen Rede}%
\footnotetext{\DWHyph{german}Die obige von der Hand Dirichlet's herrührende Abhandlung ist ihrem Inhalte nach als der Entwurf zu einer akademischen Rede bezeichnet worden; über das Datum der Abfassung hat sich nichts feststellen lassen.\Sig{F.}}%
Munere professoris publici annos amplius viginti perfuncto et per longissimum hoc tempus proverbii veritatem experto \quotedblbase{}docendo nos discere\textquotedblleft{} non alienum mihi videtur, occasione data de vera artis analyticae colendae ratione pauca disserere. Quod argumentum si ea ubertate qua perdignum videtur, exsequi vellem, neque tempus neque vires sufficerent. Paucis exemplis monere sufficiat, in quo periculo verseris, si in rebus, quas vix inspexeris, nedum perspexeris, certum ordinem constituere tibi arroges. Inter omnes constat, multos geometras, singularum doctrinae partium originis aetatem plerumque sequentes, talem quendam capitum ordinem constituisse, ut ab quaque parte ad superiorem esset ascendendum, quem ordinem ita servandum censuerunt, ut non raro in sententias incidas, quales sunt: In calculo differentialium partialium tractando aequationum differentialium vulgarium integrationem jam plane perfectam esse supponendam, et similiter, si quaestio ad Analysin sublimiorem pertinens tibi sit proposita, aequationum algebraicarum solutionem praesto esse debere. Cui capitum difficultatumque ordini artificiali quantopere ipsa rerum natura illudat quantaque subsidia tibi essent defectura, si talem ordinem in investigationibus analyticis servare velles, jam paucis exemplis illustrare suscipio.

\scn{Euleri} inventum celeberrimum de additione integralium, quae hodie ellipticorum nomine nuncupamus, quid aliud est quam theorema de his integralibus fundamentale, in capite superiori petitum? Satis enim notum est, virum summum hanc eximiam veritatem e consideratione aequationis differentialis hausisse, cujus variabiles sint separatae, theorema vero de additione totius de functionibus ellipticis doctrinae esse verum fundamentum, quis dubitabit, si perpenderit non solum \DWPage{II}{365}illustrissimi \scn{Legendre} in hoc capite omnia fere inventa theoremati \scn{Euleriano} esse superstructa, sed eidem fundamento etiam inniti veritates eximias, quibus juvenes \scn{Abel} et \scn{Jacobi} prima stipendia merentes et sine obtrectatione inter se certantes hoc doctrinae caput fecundissimum amplificaverunt et quae juvenibus illustribus tantam geometrarum Nestoris admirationem moverunt. Quae praeclara inventa commemoranti mihi renovatur dolor, quem cum omnibus, quibus artis analyticae incrementa cordi sunt, ex inexorabili fato accepi, quod praematura morte duo tanta ingenia universae litterarum reipublicae eripuit, alterum arenam vix ingressum, alterum tot tantisque districtum disquisitionibus, quibus extremam manum imponere non licuerit.

Aliud exemplum auxilii ex doctrinae partibus petendi, quae quaestionem propositam difficultate superare videntur, praebent illustrissimi \scn{Jacobi} disquisitiones de lineis brevissimis in superficie ellipsoidis. Problema nullo negotio ad quaestionem mechanicam revocatur ope principii noti, punctum singulare \emph{in superficie data}, nulla vi acceleratrici coactum, cum velocitate initiali per lineam brevissimam moveri. Aequationibus dynamicis, a quibus motus in superficiebus secundi gradus pendet, per methodos notas integrationem non admittentibus, vir illustris, in regionem superiorem ascendens et theoremate illustrissimi \scn{Hamilton} usus, quod ipse ante ad formam simpliciorem redegerat, quaestionem ad aequationem unicam differentialia partialia continentem reduxit et tali modo prosperrimo successu solvere valuit. Quo ingenioso invento theoriae superficierum secundi ordinis caput plane novum condidit, in quo excolendo viri acutissimi \scn{Joachimsthal}, \scn{Chasles}, \scn{Liouville}, \scn{Roberts} vires exercendi et geometriam eximiis veritatibus locupletandi amplam materiem invenerunt.

Venio nunc ad argumentum quo nihil invenias admirabilius, si exemplo monstrare velis, quam artis vinculis saepenumero artis analyticae capita inter se cohaereant, inter quae primo intuitu vix ullum nexum conspicias. Loquor de geometrarum disquisitionibus circa sectionem circuli, quam quaestionem jam \scn{Euclidis} temporibus agitatam fuisse constat. Problematis solutione in casibus simplicissimis, qui soli recentiorum calculo carere posse videntur, ab Alexandrinis perfecta, quaestio generalis recentiorum conatus expectabat, inter quos summo viro \scn{Francisco Vieta} primo successit, circuli divisionem generalem ad aequationem algebraicam revocare. Saeculi intervallo aequatio circuli divisionem definiens ad ultimum simplicitatis gradum reducta est opera illustrissimorum \scn{Cotesii} et \scn{Moivre}, qui problema ab aequatione omnium simplicissima \DWPage{II}{366}pendere demonstraverunt, in qua incognitae potestas unitati aequetur. Alterius saeculi intervallo sagax \scn{Vandermonde} de aequatione Cotesiana instituit disquisitiones ingeniosissimas, quas hodie quidem principio profundissimo superstructas esse videmus, sed quae vix in notitiam geometrarum aequalium venisse videntur, id quod forsitan auctoris expositioni paululo obscuriori tribuendum, qui aetate jam provectus arti analyticae primam navarat operam. Harum disquisitionum, quas illustrissimus \scn{Lagrange} in notis tractatui de aequationum solutione numerosa adjectis oblivioni eripuit, originem valde singularem, data occasione, paucis referam, qualem mihi praeceptor veneratissimus \scn{Lacroix}, vir de propagatione doctrinae analyticae meritissimus, quondam enarravit.~--- \scn{Vandermonde}, natione Batavus, postquam per multos annos in patria medicinam exercuerat, aetate jam provectus Parisiis degens ibique tabernam quandam frequentans, ubi multi ludi regii causa conveniebant, quum ab omnibus, qui hunc locum visitabant, geometram inclytum \scn{Clairaut} singulari reverentia coli vidisset, ipse artis analyticae plane rudis ex quodam percunctatus, numquid in doctrina analytica perficiendum reliquum esset, responsum tulit, inter alia (\emph{addere possumus} eaque multa) aequationum algebraicarum desiderari solutionem generalem. Quo responso incitatus vir acutus, Algebrae elementis brevi tempore penetratis, summo studio huic argumento se dedit et mox disquisitiones perfecit, quarum supra mentionem fecimus.

Prodierunt tandem illustrissimi \scn{Gaussii} Disquisitiones arithmeticae, quo opere auctor saeculum inauguravit et languescente jam inter nostrates artis analyticae cultu et paene exstincto Germaniae restituit laudem, quae post \scn{Leibnitzii} tempora penes exteros fuerat. In operis sectione ultima, ut de aliis taceam, aequatio ad circuli sectionem pertinens generaliter solvitur sive potius, ut res clarius definiatur, haec aequatio ad puras graduum inferiorum reducitur, qua reductione circuli sectio in infinitis casibus geometrice perficitur, quorum simplicissimum post casus ante notos sistit divisio in partes septemdecim, quod inventum mox in omnium adeo tironum fuit ore, cum interea cetera operis capita non minus admiratione digna vix in paucorum geometrarum exterorum notitiam venerunt. Cujus rei testis est ipse auctor, qui viginti amplius annis post librum editum publice fassus est se neminem adhuc reperisse, qui librum perlegerit. Sed ad rem redeo.

Solutio superstructa est principio valde singulari ex Arithmetica sublimiori petito, cujus beneficio aequationis radices tali modo in cyclo disponuntur, ut quaeque a praecedente eodem modo pendeat, quo facto reductio ad \DWPage{II}{367}aequationes inferiores nullo negotio perficitur. In qua tamen problematis algebraici solutione vir summus non acquievit, sed profundius in argumentum propositum inquirens, qua est sagacitate, mox perspexit, solutionem artissime cum numerorum proprietatibus reconditissimis esse connexam et Algebra opem, quam ab Arithmetica sublimiori mutuata esset, magno fenore reddente, ex hoc fonte uberrimo pulcherrima theoremata arithmetica fluere, quae vix ac ne vix quidem aliis viis adiri posse videantur. Viri summi vestigiis insistentes postea geometrae illustrissimi \scn{Abel}, \scn{Jacobi}, \scn{Cauchy}, \scn{Galois}, \scn{Eisenstein}, \scn{Kummer}, \scn{Lebesgue} ex hoc argumento disciplinam vastissimam efformaverunt, quae utrum magis ad Algebram an ad Arithmeticam sublimiorem sit referenda, vix dicere possis. Adeo enim utriusque fines confunduntur, ut nullo modo inter se discerni possint. Ad idem argumentum pertinent clarissimi \scn{Poinsot} de radicibus primitivis ex circuli sectione deducendis observationes. Quomodo vero hic geometra se his observationibus primam Algebrae ad numerorum proprietates cognoscendas applicationem exhibuisse asserere potuerit, vix intellexerim, nisi supposuerim viro acuto quondam cum bono \scn{Homero}, qualem \scn{Horatius} in arte poetica depinxit, esse similitudinem.

Alia exempla, quibus magna subsidia quaestionibus analyticis e regionibus specie remotissimis peti posse appareat, afferre possem, si de calculi integralis serierumque numero terminorum infinitarum usu in Arithmetica sublimiori verba facere vellem, sed ut fas sit post inventa praeclara modo commemorata de meis disserere, vereor.

Si omnia de quibus supra dixi, paucis verbis comprehendere et sub tropi forma exponere licet, permagna illa studia atque certamina, quibus per tot saecula viri summo ingenio et singulari sagacitate praediti operam navarunt, non admodum aliena mihi videntur a libro quodam singulari componendo, cujus singula capita, paginas, lineas nos omnes, quotquot sumus, pro viribus quisque componere conamur. Quo in libro quum tot loci posteris perficiendi, tot paginae explendae relinquantur, nihil certi de ordine constare videtur neque quisquam singulas sententias ita inter se conjungere sibi arrogabit, ut recte \scn{Horatii} illud \quotedblbase{}primo ne medium, medio ne discrepet imum\textquotedblleft{}, adhiberi possit.

Ad hunc igitur librum optimo jure pertinere videntur, quae vir ingenii acumine eximius et multa de humana mente meditatus hisce verbis exposuit:

La dernière chose qu'on trouve, en faisant un ouvrage, est de savoir celle qu'il faut mettre la première.
\DWRule

\DWHyph{german}%
\DWItemTitle{35_probability}{XXXV}{368}{ÜBER EINEN VON LEJEUNE DIRICHLET HERRÜHRENDEN BEWEIS AUS DER WAHRSCHEINLICHKEITSRECHNUNG.}{(Nach einer Mittheilung von J.~F.~Encke.)\footnotemark}{Über einen von Lejeune Dirichlet herrührenden Beweis aus der Wahrscheinlichkeitsrechnung}%
\footnotetext{Das Folgende ist bis auf den zur Orientirung hinzugefügten ersten Absatz ein wörtlicher Abdruck aus dem Astronomischen Jahrbuch für 1834 S.~295--298; vgl.\ Encke, Gesammelte Abhandlungen Bd.~II S.~49--53.\Sig{F.}}%
{\small Ordnet man die Beobachtungsfehler, ohne Rücksicht auf ihr Zeichen, nach ihrer absoluten Grösse, so wird bei $m$ Beobachtungen der, welcher zu dem Index $\frac{1}{2}(m+1)$ gehört, bei ungeradem $m$, oder bei geradem $m$ das arithmetische Mittel zwischen den Fehlern mit dem Index $\frac{1}{2}m$ und $\frac{1}{2}m+1$ einen genäherten Werth für den wahrscheinlichen Fehler $r$ ergeben.\par}\medskip

Wenn indessen schon bei den Potenzensummen die grössere Anzahl der Beobachtungsfehler die Genauigkeit in Bezug auf die wahrscheinlichen Grenzen so sehr wachsen lässt, so wird bei dieser Zählungsweise es um so mehr stattfinden müssen. Da \scn{Gauss} in der Zeitschrift für Astronomie Bd.~I S.~195 die dazu nöthige Formel ohne Beweis angegeben, so wird um so mehr der folgende elegante Beweis, den ich der Mittheilung meines geehrten Collegen, Herrn Prof.\ \scn{Dirichlet}, verdanke, hier von Werth sein, als der Satz selbst anderswo noch nicht bewiesen ist.

Man suche die Wahrscheinlichkeit, dass bei $(2n+1)$ Beobachtungen die Vertheilung der Fehler so sei, dass ein Fehler liege zwischen $t$ und $t+dt$, $n$ Fehler zwischen $0$ und $t$, und $n$ Fehler zwischen $t+dt$ und $\infty$. Die Wahrscheinlichkeit, dass ein Fehler kleiner als $t$, sei wiederum ganz allgemein
\[
  = \int_0^t \psi(\Delta)\,d\Delta = u.
\]
Die Wahrscheinlichkeit eines Fehlers $> t+dt$ wird dann werden
\[
  1 - \psi(t)\,dt - \int_0^t \psi(\Delta)\,d\Delta = 1 - u - \psi(t)\,dt,
\]
da die Wahrscheinlichkeit eines Fehlers zwischen $t$ und $t+dt$ ist $= \psi(t)\,dt$.

\DWPage{II}{369}Hiernach ist die zusammengesetzte Wahrscheinlichkeit einer Anordnung der Fehler, wenn $n$ Fehler $< t$, ein Fehler zwischen $t$ und $t+dt$, und $n$ Fehler $> t+dt$
\[
  = u^n(1-u)^n\psi(t)\,dt,
\]
wenn man die Glieder zweiter Ordnung vernachlässigt, da das Resultat von der ersten Ordnung ist. Solcher Fälle oder Anordnungen können aber so viele vorkommen als Versetzungen von $2n+1$ Elementen möglich sind, wenn unter ihnen $n$ gleiche Elemente einer Art (deren Wahrscheinlichkeit $= u$) und $n$ gleiche Elemente einer andern Art (deren Wahrscheinlichkeit $= (1-u)$) vorkommen. Folglich ist die Wahrscheinlichkeit aller möglichen Anordnungen dieser Art
\[
  = \frac{1\pdot 2\pdot 3\ldots(2n+1)}{(1\pdot 2\pdot 3\ldots n)^2}u^n(1-u)^n\psi(t)\,dt = U.
\]
Denkt man sich die Grösse $dt$ des Intervalls zwischen $t$ und $t+dt$ constant, so giebt es einen Werth von $t$, für welchen $U$ ein Maximum ist. Die sich durch Differentiation zur Bestimmung desselben ergebende Gleichung ist:
\[
  \frac{n\psi(t)}{u} - \frac{n\psi(t)}{1-u} + \psi'(t) = 0,
\]
wo $\psi'(t)$ die nämliche Bedeutung, wie oben $\varphi'(\Delta)$ hat. Es ist nämlich $du$, oder das Increment von $\int_0^t\psi(\Delta)\,d\Delta$ in Bezug auf eine unendlich kleine Aenderung der Grenze $t$, gleich $\psi(t)\,dt$. Man kann der letzten Gleichung die Form geben
\[
  \frac{1}{u} - \frac{1}{1-u} + \frac{\psi'(t)}{n\psi(t)} = 0.
\]
Das letzte Glied wird um so kleiner werden, je grösser $n$ ist, oder je mehr Beobachtungen gegeben sind. Bei einer hinlänglich grossen Anzahl wird man es vernachlässigen können. Oder der Werth von $t$, für welchen das Maximum stattfindet, nähert sich bei wachsendem $n$ immer mehr dem Werthe, welcher aus der Gleichung folgt:
\[
  \frac{1}{u} - \frac{1}{1-u} = 0,
\]
d.~h.
\[
  u = \int_0^t \psi(\Delta)\,d\Delta = \tfrac{1}{2}
\]
oder nach der oben gegebenen Definition dem Werthe $r$.

Nimmt man das Integral von $U$ zwischen bestimmten Grenzen, so \DWPage{II}{370}erhält man daraus die Wahrscheinlichkeit, dass der in der Mitte liegende Fehler in diesen Grenzen enthalten ist. Diese wird also für die Grenzen $r-\delta$ und $r+\delta$
\[
  = \frac{1\pdot 2\pdot 3\ldots(2n+1)}{(1\pdot 2\pdot 3\ldots n)^2}\int_{r-\delta}^{r+\delta} u^n(1-u)^n\psi(t)\,dt;
\]
oder weil $\psi(t)\,dt = du$, wenn wegen der Grenzen in Bezug auf $t$ gesetzt wird
\[
  \int_0^{r-\delta}\psi(t)\,dt = u',\qquad \int_0^{r+\delta}\psi(t)\,dt = u'',
\]
so wird die Wahrscheinlichkeit, dass der mittelste Werth zwischen $r-\delta$ und $r+\delta$ liegt
\[
  = \frac{1\pdot 2\pdot 3\ldots(2n+1)}{(1\pdot 2\pdot 3\ldots n)^2}\int_{u'}^{u''} u^n(1-u)^n\,du.
\]
Je grösser die Anzahl der Beobachtungen ist, desto enger werden die Grenzen, zwischen welchen $t$ mit gleicher Wahrscheinlichkeit liegen wird. Sind deshalb die Beobachtungen zahlreich genug, so wird, wenn man $u'$ und $u''$ nach dem \scn{Taylor}'schen Satze entwickelt, es erlaubt sein, nur die erste Potenz von $\delta$ zu berücksichtigen. Dadurch wird:
\[
  u' = \int_0^r \psi(t)\,dt - \delta\pdot\psi(r)\cdots\cdots = \tfrac{1}{2} - \delta\pdot\psi(r)
\]
und ebenso
\[
  u'' = \tfrac{1}{2} + \delta\psi(r).
\]

Sowohl diese Form, als auch die Verbindung von $u$ und $1-u$ in dem Integral, zeigt an, dass man eine noch bequemere Form erhalten wird, wenn man für $u$ eine andere Variabele einführt; am besten durch die Gleichung
\[
  u = \tfrac{1}{2} + \frac{s}{2\sqrt{n}} = \tfrac{1}{2}\left(1+\frac{s}{\sqrt{n}}\right),
\]
folglich
\[
  1 - u = \tfrac{1}{2} - \frac{s}{2\sqrt{n}} = \tfrac{1}{2}\left(1-\frac{s}{\sqrt{n}}\right),
\]
wobei die Grenzen in Bezug auf $s$ gefunden werden durch
\[
  \delta\psi(r) = \frac{s}{2\sqrt{n}}.
\]
Hiernach wird das Integral
\[
  \frac{1\pdot 2\pdot 3\ldots(2n+1)}{(1\pdot 2\pdot 3\ldots n)^2}\cdot\frac{1}{2^{2n+1}\sqrt{n}}\int_{-2\delta\sqrt{n}\,\psi(r)}^{+2\delta\sqrt{n}\,\psi(r)}\left(1-\frac{s^2}{n}\right)^n ds,
\]
\DWPage{II}{371}oder weil $s$ im Differential nur gerade Potenzen enthält
\[
  \frac{1\pdot 2\pdot 3\ldots(2n+1)}{(1\pdot 2\pdot 3\ldots n)^2}\frac{1}{2^{2n}\sqrt{n}}\int_0^{2\delta\sqrt{n}\,\psi(r)}\left(1-\frac{s^2}{n}\right)^n ds.
\]
Sei nun $\delta\sqrt{n}$ eine endliche Grösse $= \gamma$, also die Grenze $\delta$ in eben dem Maasse abnehmend wie $\sqrt{n}$ zunimmt, so bleibt $s$ innerhalb der angenommenen Grenze endlich, wie sehr auch $n$ zunimmt. Bei einem grossen $n$ wird man aber auch nach der Entwickelung der Logarithmen in \scn{Euler}'s \emph{Introductio} setzen können:
\[
  \left(1-\frac{s^2}{n}\right)^n = e^{-s^2}
\]
und
\[
  \frac{1\pdot 2\pdot 3\ldots 2n}{(1\pdot 2\pdot 3\ldots n)^2} = \frac{2^{2n}}{\sqrt{n\pi}}
\]
nach \scn{Euler} \emph{Calc.\ Diff.\ P.~II.\ Cap.~VI.} \S\,160--162, als dem Grenzwerthe, welchem es sich beständig mit wachsendem $n$ nähert, so dass der Ausdruck wird
\[
  \frac{2n+1}{n\sqrt{\pi}}\cdot\int_0^{2\delta\sqrt{n}\,\psi(r)} e^{-s^2}\,ds,
\]
wofür man unbedenklich schreiben kann
\[
  \frac{2}{\sqrt{\pi}}\int_0^{2\delta\sqrt{n}\,\psi(r)} e^{-s^2}\,ds
\]
als den Ausdruck für die Wahrscheinlichkeit, dass bei zahlreichen Beobachtungen der mittelste Fehler $r$\Sic{34}, wenn alle der Grösse nach geordnet sind, liegt
\begin{center}
zwischen $r-\delta$ und $r+\delta$.
\end{center}
Diese Wahrscheinlichkeit wird folglich $\frac{1}{2}$, oder es sind die wahrscheinlichen Grenzen gegeben durch
\[
  2\delta\sqrt{n}\,\psi(r) = \varrho,
\]
d.~h.
\[
  \delta = \frac{\varrho}{2\sqrt{n}}\cdot\frac{1}{\psi(r)}.
\]
Für das oben angenommene Gesetz der Fehler
\[
  \psi(\Delta) = 2\varphi(\Delta) = \frac{2h}{\sqrt{\pi}}e^{-hh\Delta\Delta}
\]
werden also die wahrscheinlichen Grenzen von $r$
\[
  r \pm \frac{\varrho\,e^{h\pdot h\pdot r\pdot r}\sqrt{\pi}}{4\sqrt{n}\pdot h},
\]
\DWPage{II}{372}oder wenn man statt $2n+1$ die Anzahl der Beobachtungen $m$ nennt, und die Gleichung
\[
  hr = \varrho
\]
benutzt:
\[
  r\cdot\left\{1 \pm \frac{e^{\varrho\varrho}\sqrt{\pi}}{\sqrt{(8m)}}\right\}.
\]
Der numerische Werth von $e^{\varrho\varrho}$ ist $1{,}2554176$, womit der Ausdruck wird:
\[
  r\cdot\left\{1 \pm \frac{0{,}786716}{\sqrt{m}}\right\}.
\]
\DWRule

\DWHyph{german}%
\DWItemTitle{36_gauss}{XXXVI}{373}{Briefwechsel zwischen Lejeune Dirichlet und Gauss.\footnotemark}{}{Briefwechsel mit C. F. Gauss}%
\footnotetext{Von den Antworten von Gauss auf die im Folgenden mitgetheilten Briefe Dirichlet's standen nur die beiden Briefe zur Verfügung, welche in Gauss Werken Bd.~II S.~514--518 abgedruckt sind. Nach einer Mittheilung von Herrn E.~Schering haben sich auch im Nachlasse von Gauss andere Antwortschreiben nicht gefunden.\Sig{F.}}%

\par\Needspace{7\baselineskip}%
\DWSection{I. LEJEUNE DIRICHLET AN GAUSS.}
\hspace*{4em}Verehrungswürdiger Herr Hofrath!

\smallskip
Ew.\ Hochwohlgeboren habe ich die Ehre, meinen ersten mathematischen Versuch als ein Zeichen meiner innigsten Verehrung und meiner tiefsten Bewunderung ganz gehorsamst zu überreichen. Bei der gütigen Empfehlung des Herrn Baron \scn{von Humboldt} glaube ich mir mit der Hoffnung schmeicheln zu dürfen, dass Sie diese erste Arbeit eines jungen Deutschen mit gütiger Nachsicht aufnehmen und beurtheilen werden. Wenn Ew.\ Hochwohlgeboren dieselbe Ihrer Aufmerksamkeit nicht ganz unwürdig finden sollten, so würde ich es wagen, Sie ganz ergebenst um die Erlaubniss zu ersuchen, Ihnen zuweilen schreiben und Sie um einige Winke zur Leitung meiner ferneren wissenschaftlichen Bestrebungen bitten zu dürfen. Ich würde diese Erlaubniss als das höchste Glück ansehen, indem ich bei der Vorliebe, womit ich das Studium der unbestimmten Analysis betreibe, nichts so sehnlich wünsche, als den Verfasser der unsterblichen \emph{Disquisitiones arithmeticae} an meinen Bemühungen einigen Antheil nehmen zu sehen. Indem ich mich bisher hauptsächlich mit der höheren Arithmetik beschäftigt habe, bin ich ganz meiner Neigung gefolgt, ohne gehörig zu erwägen, wie wenig ich bei meinen beschränkten Anlagen hoffen darf, in diesem schwierigen Theile der Mathematik etwas Erhebliches zu leisten. Obgleich ich mich nun täglich mehr von den Schwierigkeiten überzeuge, womit Untersuchungen dieser Art verbunden sind, so ist mir doch diese Beschäftigung zu sehr zur Gewohnheit und ich möchte fast sagen, zu sehr zur Leidenschaft ge\DWPage{II}{374}worden, als dass ich mich so leicht entschliessen könnte, die einmal begonnenen Untersuchungen aufzugeben.

Gegen das Ende dieses Jahres werde ich nach meinem Vaterlande Preussen zurückkehren, wo ich durch die gütige Verwendung des Herrn Baron \scn{von Humboldt} angestellt zu werden hoffe. Obgleich ich nun die Fürsprache dieses grossen Gelehrten gehörig zu schätzen weiss, so kann ich doch nicht umhin zu gestehen, dass dieselbe mir noch etwas zu wünschen übrig lässt. Es hängt nämlich grossentheils von dem Urtheile, welches man in Berlin über meine Arbeit fällen wird, ab, was für ein Wirkungskreis mir in meinem Vaterlande wird angewiesen werden, und es ist daher bei dem geringen Werthe meines Versuchs von der höchsten Wichtigkeit für mich, dass man denselben mit Nachsicht beurtheile oder demselben doch wenigstens Gerechtigkeit widerfahren lasse. Da aber selbst unter den ausgezeichnetesten Mathematikern --- wie ich mich hier zu überzeugen Gelegenheit gehabt habe --- nur sehr wenige mit der unbestimmten Analysis vertraut sind, so steht zu fürchten, dass meine Abhandlung eine weniger günstige Aufnahme finden werde, als derselben vielleicht zu Theil werden dürfte, wenn dieselbe bei übrigens gleichem inneren Werthe eine Aufgabe aus einem bekanntern Theile der Wissenschaft, z.~B. der Astronomie oder Integralrechnung zum Gegenstande hätte. Dieser Umstand wird mich einigermassen entschuldigen, dass ich es wage Ew.\ Hochwohlgeboren mit der unterthänigsten Bitte zu beschweren, gelegentlich einem der Berliner Gelehrten, mit denen Sie in Correspondenz stehen, Ihr Urtheil über meine Arbeit mitzutheilen. Ich glaube der Hoffnung Raum geben zu dürfen, dass Ew.\ Hochwohlgeboren diese Gunst einem jungen Deutschen nicht versagen werden, dessen Glück durch Ihre gütige Fürsprache so sehr befördert werden würde.

Da ich noch einige Zeit in Paris zu bleiben gedenke, so bin ich so frei, Ihnen meine Dienste während meines Aufenthaltes in hiesiger Stadt anzubieten, indem ich Ew.\ Hochwohlgeboren zugleich bitte, wenn Sie mich mit einem Auftrage oder einigen Zeilen beehren wollen, Ihren Brief gefälligst an meinen Vater Postkommissar in Düren bei Aachen zu adressiren.
\par\nopagebreak\smallskip\noindent\hspace*{2em}Ich verharre in der tiefsten Verehrung
\par\nopagebreak\noindent\hfill Ew.\ Hochwohlgeboren\hspace*{6em}\null
\par\nopagebreak\noindent\hfill ganz gehorsamer\hspace*{4em}\null
\par\nopagebreak\smallskip\noindent\hspace*{2em}Paris d.\ 28.~Mai 1826.\hfill\scn{G.~Lejeune Dirichlet.}\hspace*{1em}\null

\par\Needspace{7\baselineskip}%
\DWPage{II}{375}\DWSection{II. GAUSS AN LEJEUNE DIRICHLET.}
\noindent\hspace*{3em}A Monsieur\\
\hspace*{5em}Monsieur \scn{Lejeune Dirichlet} à Paris.

\smallskip
Schon früher würde ich Ihnen meinen Dank für die mir gütigst übersandte Abhandlung und das grosse Vergnügen, welches Sie mir dadurch gemacht haben, bezeugt haben, wenn ich nicht gewünscht hätte, erst etwas von dem Erfolg dessen zu erfahren, was ich in Beziehung auf Ihre, und ich kann hinzusetzen meine eigenen Wünsche in Berlin zu thun versucht habe. Ich freue mich ungemein jetzt aus einem von dem Secretair der Akademie in Berlin erhaltenen Briefe zu sehen, dass wir hoffen können, dass man Ihnen bald im Vaterlande eine angemessene Fixirung zu verschaffen geneigt sein wird.

Es ist mir eine um so erfreulichere Erscheinung, dass Sie mit grosser Neigung demjenigen Theile der Mathematik anhängen, der von jeher mein Lieblingsstudium gewesen ist, je seltener dieselbe ist. Ich wünsche Ihnen herzlich eine äussere Lage, wo Sie soviel als möglich Herr Ihrer Zeit und der Wahl Ihrer Arbeiten bleiben. Ich selbst wurde gleich nach dem Erscheinen meiner \emph{Disquisitiones} durch andersartige Beschäftigungen, und später durch meine äusseren Verhältnisse sehr gehindert, meiner Neigung in dem Maasse nachzuhängen, wie ich gewünscht hätte. Anstatt eines zweiten Theils jenes Werks, den ich früher beabsichtigte, werde ich mich aller Wahrscheinlichkeit nach darauf beschränken müssen, von Zeit zu Zeit ein Memoire über einen einzelnen Gegenstand zu liefern. Die drei Abhandlungen dieser Art, die bisher im 16.~Band der hiesigen Commentationen, und im ersten und vierten der \emph{Commentationes recentiores} erschienen sind, enthalten aber (einen Theil der zweiten abgerechnet) keine von den Gegenständen, die ich schon 1801 zur Fortsetzung im Auge hatte, sondern neue; und so beziehen sich auch meine späteren Arbeiten dieser Art gleichfalls auf einen neuen Gegenstand, namentlich die Theorie der biquadratischen Reste, die ich etwa in drei Abhandlungen zu geben denke; die erste davon wird in kurzem für den sechsten Band der \emph{Comment.\ rec.} gedruckt werden, und die Hauptmaterialien für das Uebrige sowie für die ähnliche Theorie der cubischen Reste, ist\Sic{35}, obgleich noch wenig davon ordentlich zu Papier gebracht ist, im Wesentlichen als abgemacht zu betrachten.

\DWPage{II}{376}Empfehlen Sie mich gefälligst dem Herrn \scn{von Humboldt}, falls er noch in Paris ist, und entschuldigen mich, dass ich jetzt nicht an ihn selbst schreibe, mit der Besorgniss, dass mein Brief ihn nicht treffen möchte, da er, wie ich höre, Paris zu verlassen die Absicht hatte.
\par\nopagebreak\smallskip\noindent\hspace*{2em}Mit aufrichtiger Hochschätzung
\par\nopagebreak\noindent\hfill Ihr ergebenster\hspace*{4em}\null
\par\nopagebreak\smallskip\noindent\hspace*{2em}Göttingen, den 13.~September 1826.\hfill\scn{C.~F.~Gauss.}\hspace*{1em}\null

\par\Needspace{7\baselineskip}%
\DWSection{III. LEJEUNE DIRICHLET AN GAUSS.}
\hspace*{4em}Höchstzuverehrender Herr Hofrath!

\smallskip
Schon früher würde ich von der mir von Ew.\ Hochwohlgeboren gütigst ertheilten Erlaubniss, Ihnen zuweilen schreiben zu dürfen, Gebrauch gemacht haben, um Ihnen für das Wohlwollen, womit Sie mich aufgenommen haben, zu danken, wenn ich nicht gewünscht hätte, Ihnen zugleich eine Arbeit zu übersenden, mit der ich mich bald nach meiner Ankunft in Breslau zu beschäftigen angefangen hatte. Diese Arbeit ist durch die in Ihren Anzeigen enthaltene Ankündigung Ihrer Abhandlung über die biquadratischen Reste veranlasst worden. Die Eleganz der in dieser Ankündigung mitgetheilten Kriterien zur Entscheidung der Frage, ob $\pm 2$ biquad.\ Rest oder Nichtrest einer Primzahl $= 8n+1$ sey, deren zweites mir ganz besonders merkwürdig schien, erregte bei mir den Wunsch, meinerseits Beweise für dieselben zu finden. Sobald ich mich hier mit meinen Berufsgeschäften etwas vertraut gemacht hatte, fing ich an, mich mit diesem Gegenstande ernstlich zu beschäftigen; meine Bemühungen blieben eine Zeit lang fruchtlos, bis es mir gelang, Ihr zweites Kriterium, dessen Beweis nach dem von Ihnen gewählten Gange eine Menge Hülfsuntersuchungen zu erfordern scheint, aus dem ersten abzuleiten. Allein nach diesem ersten glücklichen Erfolge gerieth meine Arbeit wieder sehr ins Stocken und ich konnte lange Zeit kein zur Begründung des ersten Kriteriums geeignetes Mittel ausfindig machen. Endlich kam ich gegen den Anfang des Winters auf den in der beiliegenden Abhandlung enthaltenen Beweis, der so einfach ist, dass man kaum begreift, wie sich derselbe einem nicht gleich darbietet, sobald \DWPage{II}{377}man nur mit dem zu beweisenden Satze bekannt ist. Die Fortsetzung meiner Untersuchungen, von denen meine Abhandlung nur einen Theil enthält, hat mich auf eine Menge von Resultaten geführt, von denen man im voraus gewiss nicht vermuthet hätte, dass sie mit diesem Gegenstande in irgend einer Beziehung ständen, und es haben sich mir bei dieser Arbeit mehrere merkwürdige Beispiele von dem oft wunderbaren Zusammenhange arithmetischer Wahrheiten dargeboten, in welchem Sie den Hauptgrund des Reizes finden, welchen uns die Untersuchungen der unbestimmten Analysis gewähren.~---

Da ich voraussetzen konnte, dass die Leser meiner Abhandlung schon einigermassen mit der unbestimmten Analysis vertraut seyn würden, so habe ich mich bei der Abfassung der Preliminarien sehr kurz gefasst. Dieser Umstand hat eine der Allgemeinheit der Untersuchung nachtheilige Beschränkung veranlasst. Ich habe mich nämlich durch Analogie zu dem Irrthume verleiten lassen, als sey es in der Theorie der biquad.\ Reste hinlänglich, das Verhalten irgend einer Primzahl zu einer andern Primzahl der Form $4n+1$ auszumitteln, da doch zur vollständigen Beantwortung aller hierher gehörigen Fragen erfordert wird, dass man auch das Verhalten von zusammengesetzten Zahlen, wenigstens von solchen die Produkte zweier Primzahlen sind, zu Primzahlen der Form $4n+1$ bestimme. So kann z.~B. die Frage, ob $21$ biq.\ Rest oder Nichtrest einer Primzahl $84n+1$, $25$, $37$ sey, sehr leicht auch vermittelst der in der Abhandlung aufgestellten Sätze beantwortet werden; anders aber verhält es sich mit den Primzahlen $p$ der Form $84n+5$, $17$, $41$, welche neue Kriterien erfordern. Für den eben erwähnten speciellen Fall finde ich folgendes Kriterium.

\quotedblbase{}Setzt man $5p = \varphi^2 + \psi^2$ (wo ich annehme, dass $\psi$ durch $6$ theilbar sey), so wird $21$ biq.\ Rest von $p = 84n+5$, $17$, $41$ seyn, wenn eine der Zahlen $\varphi$, $\psi$ durch $7$ theilbar; im entgegengesetzten Falle ist $21$ biq.\ Nichtrest von $p$.\textquotedblleft{}~---

Ich bin jetzt eifrig damit beschäftigt, die durch den oben angegebenen Irrthum in meiner Arbeit hervorgebrachte Lücke auszufüllen.~---

Sie hatten während meines Aufenthaltes in Göttingen die Güte, mir einige der merkwürdigen Resultate mitzutheilen, welche die Frucht der von Ihnen neuerdings angestellten geometrischen Forschungen sind. Der schon damals entstandene Wunsch, Ihre Untersuchungen kennen zu lernen, ist recht lebhaft bei mir geworden, seitdem ich durch den in den Anzeigen enthaltenen Auszug aus Ihrer Abhandlung von den in der Unterhaltung nur leicht angedeuteten Resultaten eine deutlichere und vollständigere Idee bekommen habe. Es ist \DWPage{II}{378}mir bei dieser Gelegenheit wieder recht fühlbar geworden, wie sehr es zu wünschen wäre, dass die gelehrten Gesellschaften bei der Herausgabe ihrer Commentarien dem von der Londoner Societät gegebenen Beispiele folgen möchten, die jedes halbe Jahr einen Band erscheinen lässt.~--- Sogar Ihre Abhandlung über die biquadratischen Reste ist mir noch immer nicht zugekommen, obgleich ich die schleunigste Besorgung derselben dem Buchhändler zu wiederholten Malen anempfohlen habe und der Band Ihrer Commentarien, welcher dieselbe enthalten soll, schon im vorigen Katalog angekündigt ist.~---

Dürfte ich Ew.\ Hochwohlgeboren bitten, die Versicherung der innigen Verehrung und Dankbarkeit zu genehmigen, womit ich verharre
\par\nopagebreak\smallskip\noindent\hfill Ew.\ Hochwohlgeboren\hspace*{6em}\null
\par\nopagebreak\noindent\hfill gehorsamer\hspace*{4em}\null
\par\nopagebreak\smallskip\noindent\hspace*{2em}Breslau d.\ 8.~April 1828.\hfill\scn{Lejeune Dirichlet.}\hspace*{1em}\null

\par\Needspace{7\baselineskip}%
\DWSection{IV. GAUSS AN LEJEUNE DIRICHLET.}
\indent Für Ihr gütiges Schreiben, und die gefällige Uebersendung Ihrer beiden Abhandlungen statte ich Ihnen, mein hochgeschätzter Freund, meinen verbindlichsten Dank ab. Ich sehe mit Vergnügen das steigende Interesse, welches man gegenwärtig an den Untersuchungen der Höhern Arithmetik zu nehmen anfängt. Die glückliche Art, wie Sie das zweite auf die biquadratische Residualität der Zahl $2$ [bezügliche Kriterium] aus dem ersten ableiten, hat mir sehr wohl gefallen.

Vermuthlich hat jetzt der 6.~Band unserer Commentationen seinen Weg nach Breslau gefunden, und meine \emph{Commentatio prima} über die biquadratischen Reste wird Ihnen also wohl gegenwärtig bekannt sein: wenn sich eine Gelegenheit darbieten sollte, würde ich auch mit Vergnügen Ihnen einen besonderen Abdruck derselben übersenden. Ich hätte unter mehreren Beweisarten für das darin vorkommende Theorem wählen können; es wird Ihnen aber nicht entgehen, warum ich den daselbst ausgeführten hier vorgezogen habe, hauptsächlich nemlich, weil die Classification von $2$ bei denjenigen Moduln, für welche es quadratischer Nichtrest ist (unter $B$ oder $D$) als ein wesentlicher integrirender Theil des Theorems betrachtet werden muss, auf welchen die meisten andern Beweisarten nicht anwendbar scheinen.

Die ganze Untersuchung, deren Stoff ich schon seit 23 Jahren vollständig \DWPage{II}{379}besitze, die Beweise der Haupttheoreme aber (zu welchen das in der ersten Commentation noch \emph{nicht} zu rechnen ist) seit etwa 14 Jahren --- (obwohl ich wünsche und hoffe, an letztern, den Beweisen, noch einiges vereinfachen zu können) --- habe ich auf ungefähr drei Abhandlungen berechnet. Mit der Abfassung der zweiten habe ich bereits jetzt einen Anfang gemacht, und hoffe, sie in nicht langer Zeit zu vollenden, falls nicht die neuerdings mir wieder aufgetragenen Messungsgeschäfte dabei noch einige Verzögerung verursachen.

Das Schlusstheorem $b \equiv \frac{1}{2}rr \Dmod{p}$ hatte ich schon vor drei Jahren in den hiesigen gel.\ Anzeigen mit bekannt, und auf den merkwürdigen dabei noch zu lösenden Knoten aufmerksam gemacht; ich habe aber bisher nicht gehört, dass jemand einen Versuch dazu gemacht hätte. Vor einigen Tagen ist es mir nun mit der \emph{einen Hälfte} wirklich gelungen, und dieser Fund hat mir um so mehr Vergnügen gemacht, da er sich garnicht auf Induction gründet --- denn ich gestehe, dass ich gerade diesen Zusammenhang nicht erwartet hätte sondern a priori auf die Combination anderweitiger sehr \emph{verschlungener} und interessanter, schon 28 Jahr alter, aber noch garnicht bekannt gemachter Untersuchungen, wovon eine leise Andeutung in der Schlussanmerkung der \emph{Disquis.\ Arithm.} S.~668\footnote{\scn{Gauss} Werke Bd.~I.\ S.~466.} gegeben ist.

Es ist dies nemlich ein ausreichendes Criterium für den Fall, wo $p$ von der Form $8n+5$ ist.

Es sei die Anzahl der Klassen, welche die binären Formen in jeder der beiden Gattungen für den Determinant $-p$ bilden gleich $k$. Der Anfang einer von mir bis zu dem Determinant $-3000$ construirten Tafel steht \emph{Disquis.\ Arithm.} p.~520\footnote{art.~303.}. Auch ist noch zu bemerken, dass für ein $p$ von der angenommenen Form, allemal $k = 2m+1$ wird, wenn $m$ die Anzahl der Zerlegungen von $p$ in drei positive Quadrate bedeutet (ich sage positiver, um $0$ auszuschliessen), wie \scn{Legendre} durch Induction gefunden, und in den \emph{Disquisitiones Arithm.} zuerst aus der Theorie der ternären Formen bewiesen ist. Man hat z.~B.

\[
\hbox{\small\setlength{\arraycolsep}{3.5pt}$\begin{array}{@{}r r r c c c c c c c c l@{}}
\text{für } p = & 5, & 13, & 29, & 37, & 53, & 61, & 101, & 109, & 149, & 157 & \text{u.~s.~w.} \\
k = & 1, & 1, & 3, & 1, & 3, & 3, & 7, & 3, & 7, & 3 & \\
m = & 0. & 0, & 1, & 0, & 1, & 1, & 3, & 1, & 3, & 1 & \\[0.1em]
& & &
\overline{\begin{array}[t]{@{}r@{}} 4 \\ 9 \\ 16 \end{array}} &
\overline{\begin{array}[t]{@{}r@{}} \phantom{00} \end{array}} &
\overline{\begin{array}[t]{@{}r@{}} 1 \\ 16 \\ 36 \end{array}} &
\overline{\begin{array}[t]{@{}r@{}} 9 \\ 16 \\ 36 \end{array}} &
\overbrace{\begin{array}[t]{@{}r@{\;\;}r@{\;\;}r@{}} 1 & 4 & 16 \\ 36 & 16 & 36 \\ 64 & 81 & 49 \end{array}} &
\overline{\begin{array}[t]{@{}r@{}} 9 \\ 36 \\ 64 \end{array}} &
\overbrace{\begin{array}[t]{@{}r@{\;\;}r@{\;\;}r@{}} 1 & 4 & 36 \\ 4 & 64 & 64 \\ 144 & 81 & 49 \end{array}} &
\overline{\begin{array}[t]{@{}r@{}} 4 \\ 9 \\ 144. \end{array}} &
\end{array}$}
\]

\DWPage{II}{380}Dies vorausgesetzt, ist allemal derjenige Werth von $b$, welcher $\equiv \frac{1}{2}rr \Dmod{p}$ ist,
\[
  \equiv 2k+a-1 \equiv 4m+a+1 \Dmod{8},
\]
wodurch das Zeichen von $b$ vollkommen bestimmt ist. Sehen Sie hier 22 Beispiele, indem ich die Ausdehnung der am Schluss der Abhandlung gegebenen Tafel verdopple
\DWTab{\begin{center}\small
\begin{tabular}{r|r|r|r||}
\multicolumn{1}{c|}{$p$} & \multicolumn{1}{c|}{$k$} & \multicolumn{1}{c|}{$a$} & \multicolumn{1}{c||}{$b$} \\
\hline
  5 & 1 & $+1$  & $+2$  \\
 13 & 1 & $-3$  & $-2$  \\
 29 & 3 & $+5$  & $+2$  \\
 37 & 1 & $+1$  & $-6$  \\
 53 & 3 & $-7$  & $-2$  \\
 61 & 3 & $+5$  & $-6$  \\
101 & 7 & $+1$  & $-10$ \\
109 & 3 & $-3$  & $+10$ \\
149 & 7 & $-7$  & $-10$ \\
157 & 3 & $-11$ & $-6$  \\
173 & 7 & $+13$ & $+2$
\end{tabular}\qquad
\begin{tabular}{||r|r|r|r}
\multicolumn{1}{||c|}{$p$} & \multicolumn{1}{c|}{$k$} & \multicolumn{1}{c|}{$a$} & \multicolumn{1}{c}{$b$} \\
\hline
181 &  5 & $+9$  & $+10$ \\
197 &  5 & $+1$  & $-14$ \\
229 &  5 & $-15$ & $+2$  \\
269 & 11 & $+13$ & $+10$ \\
277 &  3 & $+9$  & $+14$ \\
293 &  9 & $+17$ & $+2$  \\
317 &  5 & $-11$ & $+14$ \\
349 &  7 & $+5$  & $+18$ \\
373 &  5 & $-7$  & $+18$ \\
389 & 11 & $+17$ & $-10$ \\
397 &  3 & $-19$ & $-6$
\end{tabular}
\end{center}}

Man kann die Vorschrift also auch so ausdrücken, (immer voraussetzend $p \equiv 5 \Dmod{8}$).
\begin{alignat*}{2}
\text{Es ist}\;\; b &\equiv a+1 \Dmod{8}, &\qquad&\text{wenn } m \text{ gerade} \\
b &\equiv a+5 &&\text{wenn } m \text{ ungerade.}
\end{alignat*}

Ich wage noch keine Vermuthung, ob ein noch einfacheres Criterium möglich ist, woran man den Fall des geraden $m$ von dem des ungeraden \emph{im Voraus} unterscheiden könnte, d.~i. ohne den Werth von $m$ selbst zu kennen, da, wie ich schon oben bemerkt habe, dies Rapprochement noch ganz neu ist. Für den Fall $p \equiv 1 \Dmod{8}$, bleibt zwar obige Congruenz $b \equiv 2k+a-1 \Dmod{8}$ richtig, entscheidet aber nicht mehr über das Zeichen von $b$, da sie dem positiven und negativen Werthe von $b$ zugleich genug thut. Es ist hier nemlich $k$ immer gerade, $= 2m$ (wenn die Bedeutung von $m$ ebenso ausgesprochen wird wie oben) oder $= 2m+2$, wenn man unter $m$ die Anzahl der Zerlegungen von $p$ in $3$ positive ungleiche Quadrate versteht, und $b \equiv 0 \Dmod{4}$, oder $b \equiv -b \Dmod{8}$. Ich vermuthe, dass der Fall $p \equiv 1 \Dmod{8}$ oder $b \equiv 0 \Dmod{4}$ altioris indaginis ist und vielleicht wieder
\begin{alignat*}{2}
b &\equiv 4 \Dmod{8} &\qquad&\text{leichter als}\quad b \equiv 0 \Dmod{8} \\
b &\equiv 8 \Dmod{16} &&\text{leichter als}\quad b \equiv 0 \Dmod{16}\quad \text{u.~s.~w.}
\end{alignat*}
\par\nopagebreak\smallskip\noindent\hspace*{2em}Mit ausgezeichneter Hochachtung beharre ich
\par\nopagebreak\noindent\hfill Ihr freundschaftlich ergebenster\hspace*{3em}\null
\par\nopagebreak\smallskip\noindent\hspace*{2em}Göttingen, den 30.~Mai 1828.\hfill\scn{C.~F.~Gauss.}\hspace*{1em}\null

\par\Needspace{7\baselineskip}%
\DWPage{II}{381}\DWSection{V. LEJEUNE DIRICHLET AN GAUSS.}
\indent Empfangen Sie, hochgeehrter Gönner, meinen innigsten Dank für die mir gütigst ertheilte Erlaubniss, einige Zeit in Ihrer Nähe zubringen zu dürfen. Leider bin ich nicht im Stande, in diesen Ferien davon Gebrauch zu machen und einen lange gehegten Wunsch auszuführen. Ich habe vor wenigen Tagen einen ziemlich heftigen Ruhranfall zu bestehen gehabt, und jetzt wo ich mich wieder herzustellen anfange, liegen die Meinigen an den Masern danieder. Ich darf Ihnen wohl nicht erst sagen, wie sehr ich es bedauere, meinen Besuch in Göttingen abermals hinausgeschoben zu sehen. Seit Jahren mit dem Studium Ihrer Werke beschäftigt, könnte für mich nichts genussbringender und fördernder seyn, als Ihrer Güte Aufschlüsse über die Entstehung und Ausbildung der herrlichen Methoden zu verdanken, welche in Ihren Schriften in bewundernswürdiger Vollendung erscheinen. Ja, ich will es Ihnen nur gestehen, ich gehe in meinen Hoffnungen so weit, mir von Ihrem Wohlwollen mündliche Mittheilung eines Theiles Ihrer theoretischen Untersuchungen über den Magnetismus und Elektromagnetismus zu versprechen, und gelobe im voraus feierlich, wenn Sie mich einer solchen Gunst würdigen sollten, mir Herrn \scn{Krone's} Diskretion zum Vorbilde zu nehmen, welcher im beneidenswerthen Besitz dieses Schatzes nichts hat verrathen wollen, als dass sich diese Untersuchungen an die schöne in Ihrer Abhandlung über die Attraktion der Ellipsoide entwickelte Methode innig anschliessen. Haben Sie wohl durch die \emph{Comptes rendus} der Pariser Akademie von der Diskussion Kenntniss genommen, welche sich neuerdings über das eben erwähnte Problem erhoben hat. \scn{Poisson} scheint seine Auflösung für die einzige direkte zu halten, während bei allen andern im Falle eines äussern Punktes die Schwierigkeit nur eludirt werde. Ich muss aufrichtig bekennen, dass dergleichen Aeusserungen für mich keinen rechten Sinn haben. Ein doppeltes Integral durch Einführung neuer Variabeln, für welche sich die eine Integration ausführen lässt, auf ein einfaches zurückführen, scheint mir nicht direkter als irgend ein anderes Mittel z.~B. die Differentiation unter dem Integralzeichen. Nach meiner Ansicht kommt Alles darauf an, auf welchem Wege sich die Zurückführung am schnellsten und übersichtlichsten bewerkstelligen lässt, und in dieser Beziehung hat wohl Ihre Behandlung, welche die Attraktion auf innere und äussere Punkte auf einen Schlag giebt, entschieden den Vorzug vor allen bekannten. Wollte man dergleichen Distinktionen gelten lassen, so müsste man, \DWPage{II}{382}um consequent zu seyn, bei fast allen bestimmten Integralen zugeben, dass bei ihrer Auffindung die Schwierigkeit nur eludirt sey, womit jedoch, wie mir scheint, eigentlich gar nichts gesagt wäre.

Erlauben Sie, hochgeehrter Gönner, dass ich Ihnen beiliegend einen kleinen im letzten Hefte des Crelleschen Journals erschienenen Aufsatz überreiche. Ich bin auf die darin angedeutete, mir sehr fruchtbar scheinende Methode durch die Bemühung geführt worden, den Satz, dass jede arithmetische Progression, deren erstes Glied und Differenz keinen gemeinschaftlichen Factor haben, unendlich viel Primzahlen enthält, zu beweisen. Ich möchte fast vermuthen, dass meine Methode mit den in der Schlussbemerkung der \emph{disq.\ arith.} angedeuteten Untersuchungen einige Analogie hat, besonders deshalb, weil Sie von Ihren Untersuchungen sagen, dass sie über mehrere Theile der Analysis Licht verbreiten, und meine Methode in so innigem Zusammenhange mit den merkwürdigen trigonometrischen Reihen steht, welche discontinuirliche Funktionen darstellen und deren Natur zur Zeit des Erscheinens der \emph{disq.\ arith.} noch ganz unaufgeklärt war. Sie werden sich vielleicht noch erinnern, dass Sie mir vor mehr als 10 Jahren, als ich noch in Breslau war, ein Kriterium zur Entscheidung der am Ende Ihrer ersten Abhandlung über biq.\ Reste aufgeworfenen Frage (für den Fall, wo $p = 8n+5$) mit der Bemerkung mitgetheilt haben, dass Sie dasselbe aus den am Ende der \emph{disq.\ arith.} angekündigten Untersuchungen abgeleitet hätten. Dieses Kriterium folgt nun ganz leicht aus der Combination des Satzes, dass für die Determinante $-p$ die Anzahl der Formen in jedem Genus dem Ueberschuss der Anzahl der quad.\ Reste $< \frac{p}{4}$ über die Anzahl der quad.\ Nichtreste $< \frac{p}{4}$ gleich ist, mit der Theorie der biquad.\ Reste, diese Theorie selbst nur in dem Umfange genommen, worin ich dieselbe im Crelleschen Journal gegeben habe. Darf ich wohl bei einer ausführlichen Ausarbeitung meiner Untersuchungen über den Gebrauch der Reihen in der höheren Arithmetik, womit ich mich nächstens zu beschäftigen gedenke, dieses Kriterium als mir von Ihnen im Jahr 1828 mitgetheilt erwähnen?

Erlauben Sie mir die Bitte, beiliegenden Brief \scn{Weber} einhändigen zu wollen und genehmigen Sie gefälligst die Versicherung der tiefsten Bewunderung und innigsten Verehrung
\par\nopagebreak\smallskip\noindent\hfill Ihres dankbar ergebenen\hspace*{3em}\null
\par\nopagebreak\smallskip\noindent\hspace*{2em}Berlin d.\ 9.~Sept.\ 1838.\hfill\scn{Dirichlet.}\hspace*{1em}\null

\par\Needspace{7\baselineskip}%
\DWPage{II}{383}\DWSection{VI. LEJEUNE DIRICHLET AN GAUSS.}
\hspace*{4em}Verehrtester Gönner!

\smallskip
Die bei mir durch die Kränklichkeit, wovon meine Frau in der letzten Zeit heimgesucht worden ist, verursachte Verstimmung wird mich hoffentlich entschuldigen, dass ich so lange gezögert habe, Ihnen zu schreiben, wie sehr ich auch wünschte, Ihnen für die überaus gütige und wohlwollende Aufnahme, deren Sie mich gewürdigt haben, meinen innigsten Dank abzustatten. Eine andere Veranlassung meinen Vorsatz zu verschieben, lag in dem Umstande, dass mehrere der Bücher, welche ich zu Rathe ziehen wollte, um Ihnen die gewünschte Auskunft über das zu geben, was bisher über die kürzeste Fläche geschrieben worden, gerade nicht auf der Bibliothek waren, und ich daher die Zurücklieferung derselben erst abwarten musste.

Ueber den genannten Gegenstand habe ich nun zwar gar nichts gefunden, wohl aber Untersuchungen über andere Probleme, die wenn auch dem Objekte nach verschieden, doch im Wesen mit der Bestimmung der kürzesten Fläche zusammenfallen. Diese Probleme betreffen die Theorie der Wärme für den Fall permanenter Temperaturen, auf den sich je nachdem man 2 oder 3 Dimensionen in Betracht zieht, die Gleichung
\[
(1)\quad \frac{\partial^2 u}{\partial x^2} + \frac{\partial^2 u}{\partial y^2} = 0,
\qquad\text{oder}\qquad
(2)\quad \frac{\partial^2 u}{\partial x^2} + \frac{\partial^2 u}{\partial y^2} + \frac{\partial^2 u}{\partial z^2} = 0,
\]
bezieht. Projicirt sich die gegebene von einer Ebene sich wenig entfernende Curve, durch welche die kürzeste Fläche gelegt werden soll, als Rechteck oder Kreis, so ist die Auflösung der Aufgabe leicht aus den von \scn{Fourier} in seiner \emph{Théorie de la Chaleur} gegebenen Methoden abzuleiten. Auch der weit schwierigere Fall, wo die Curve sich als Ellipse projicirt, scheint implicite in einer schönen Abhandlung von \scn{Lamé} (Journal de \scn{Liouville}, Mai 1839) enthalten, indem dort eine Funktion $u$ bestimmt wird, die innerhalb eines durch die Gleichung $\left(\frac{x}{\alpha}\right)^2 + \left(\frac{y}{\beta}\right)^2 + \left(\frac{z}{\gamma}\right)^2 = 1$ gegebenen Ellipsoides der Differentialgleichung~(2) genügt und sich auf der Oberfläche auf eine beliebige Funktion der beiden jeden Punkt derselben bestimmenden Coordinaten reducirt. Setzt man $\gamma = \infty$, und lässt die gegebene beliebige Funktion von $z$ unabhängig werden, so erhält man die Gleichung der kürzesten Fläche, deren Grenzcurve sich als Ellipse projicirt.

\DWPage{II}{384}Ich habe mich seit meiner Rückkunft mit den quadratischen Formen für complexe Zahlen etwas beschäftigt und mich überzeugt, dass fast alle Resultate und Methoden der $5^{\text{ten}}$~Sekt.\ der \emph{disq.\ arith.} mutatis mutandis auf diesen Fall anwendbar bleiben. Auch lässt sich in ähnlicher Weise wie für reelle Zahlen die Anzahl der Formen bestimmen, wobei sich das merkwürdige Resultat ergiebt, dass diese Anzahl, wie sie für reelle positive Determinanten mit der Kreistheilung zusammenhängt, hier in analoger Beziehung zur Theilung der Lemniscate steht. Diese Untersuchungen haben mich auf einen Satz geführt, welcher für die Theorie der unbestimmten Gleichungen höherer Grade nicht unwichtig scheint, und eine merkwürdige Verallgemeinerung des Theorems darbietet, nach welchem die Gleichung $t^2 - Du^2 = 1$ immer auflösbar ist.

Sind $a, b, \ldots, g, h$ ganze Zahlen und hat die Gleichung
\[
  s^n + as^{n-1} + bs^{n-2} + \cdots + gs + h = 0
\]
keinen rationalen Faktor und unter ihren Wurzeln $\alpha, \beta, \gamma, \ldots$ wenigstens eine reelle, so lassen sich immer und auf unendlich verschiedene Art ganze Zahlen
\[
  \lambda,\ \mu,\ \nu,\ \ldots,\ \varrho\qquad (\text{ohne dass }\lambda = 1,\ \mu = 0,\ \nu = 0,\ \ldots)
\]
von solcher Beschaffenheit finden, dass, wenn man zur Abkürzung setzt
\[
  \lambda + \mu\alpha + \nu\alpha^2 + \cdots + \varrho\alpha^{n-1} = F(\alpha),
\]
das Produkt
\[
  F(\alpha)F(\beta)F(\gamma)\cdots = 1\quad\text{ist.}
\]
Der Beweis dieses Satzes ist im höchsten Grade einfach und mit Hülfe geometrischer Betrachtungen auf zwei oder drei Seiten abzumachen.

Ich kann diesen Brief nicht schliessen, ohne den schon in Göttingen Ihnen vorgetragenen Wunsch zu wiederholen, dass es Ihnen gefallen möge, mich durch einen besondern Abdruck Ihrer schönen Untersuchungen über die allgemeine Theorie der Attraktionen zu beglücken, welche kennen zu lernen ich mich nur höchst ungern bis zur Vollendung des ganzen nächsten Heftes der Resultate etc.\ gedulden würde. In Erwartung einer gütigen Gewährung meiner Bitte verharre ich
\par\nopagebreak\smallskip\noindent\hfill Ihr dankbar ergebenster\hspace*{3em}\null
\par\nopagebreak\smallskip\noindent\hspace*{2em}Berlin, d.\ 3~Jan.\ 1840.\hfill\scn{Lejeune Dirichlet.}\hspace*{1em}\null

\medskip
Darf ich Sie wohl bitten, inliegenden Brief \scn{Weber} einzuhändigen oder falls er in Leipzig seyn sollte, dorthin auf die Post geben zu wollen.

\par\Needspace{7\baselineskip}%
\DWPage{II}{385}\DWSection{VII. LEJEUNE DIRICHLET AN GAUSS.}
\hspace*{4em}Hochgeehrter Gönner!

\smallskip
Wenn ich Ihnen das Resultat der in Ihrem Auftrage angestellten Erkundigungen wegen der russischen Bücher so spät mittheile, so wird diese Verspätung, wie ich hoffe, in dem guten Erfolge meiner Bemühungen einige Entschuldigung bei Ihnen finden. Wie Sie selbst hat H.~Geheimrath \scn{von Varnhagen} grosse Schwierigkeiten gefunden, sich russische Bücher zu verschaffen. Die früher mit grosser Mühe zu diesem Zweck von ihm angeknüpften Verbindungen bestehen jetzt grossentheils nicht mehr; da er schon seit Jahren seine russischen Studien sehr vernachlässigt und es ihm folglich an Gelegenheit gefehlt hat, die früheren Verbindungen zu cultiviren. In jener früheren Zeit aber, als er das Russische mit grossem Eifer trieb, hat er einen nicht unansehnlichen Vorrath von Büchern erworben, die er Ihnen zu beliebiger Benutzung mit grosser Bereitwilligkeit zur Disposition stellt. Auf meinen Wunsch hat er ein Verzeichniss der wichtigsten dieser Bücher entworfen, welches ich beilege. Was Sie von diesen Werken zu lesen wünschen, bitte ich mir gefälligst zu nennen. Ich werde dann das Verlangte mir sogleich von H.~\scn{von V.} ausbitten und Ihnen ohne Zeitverlust übersenden.

Ich bin gerade zu rechter Zeit von meiner Ferienreise zurückgekehrt, um den armen \scn{Eisenstein} wenigstens noch einmal zu sehen. Als ich ihn den Tag nach meiner Ankunft besuchte, fand ich ihn zum Erschrecken verändert und so ganz mit seinen Leiden beschäftigt, dass selbst der Versuch, ihm von Ihnen zu erzählen und so ihn einen Augenblick zu zerstreuen, ohne Erfolg blieb. Bei so grenzenlosen Leiden musste mir der Tod, der noch in derselben Nacht eintrat, als eine Wohlthat für unsern armen Freund erscheinen.

Wie ich von \scn{Weber} höre, wünschen Sie Auskunft über den Ursprung der mathematischen Bibliothek, welche hier im März verkauft werden soll, wenn sie nicht früher --- wozu einige Wahrscheinlichkeit vorhanden zu seyn scheint --- im Ganzen acquirirt wird. Diese Bibliothek ist früher im Besitz eines Geheimraths \scn{Heiligenstein} gewesen, der sich zu Anfang des Jahrhunderts in Paris aufhielt, und dann später in den seines Sohnes übergegangen, der ein Astronom gewesen seyn soll.~--- Mit dieser Bibliothek hat man zu gleichzeitiger Verauktionirung einige andere Sachen vereinigt, zu denen z.~B. die beiden Mst von \DWPage{II}{386}Ihnen --- wovon das eine das der \emph{Determinatio attract.}, auf den Inhalt des anderen besinne ich mich nicht gleich --- gehören, die aus \scn{Dirksen's} Nachlass stammen.

Sie schienen neulich zu wünschen, dass mein Beweis für die Convergenz der trigonometrischen Reihen auf den Fall ausgedehnt würde, wo die Max.\ u.\ Min.\ der zu entwickelnden Funktion nicht mehr zählbar sind, und äusserten zugleich die Vermuthung, dass der Nachweis des Theorems in dieser erweiterten Voraussetzung wahrscheinlich keine wesentlichen Schwierigkeiten darbieten würde. Bei näherer Erwägung der Sache finde ich Ihre Vermuthung vollständig bestätigt, wenn man anders von gewissen ganz singulären Fällen absehen will. Die ganze Grundlage des Beweises bilden die Sätze, nach welchen
\[
  \lim \int_0^c f(\beta)\frac{\sin k\beta}{\sin\beta}\,d\beta = \frac{\pi}{2}f(0),
  \qquad\text{und}\qquad
  \lim \int_b^c f(\beta)\frac{\sin k\beta}{\sin\beta}\,d\beta = 0,
\]
wo $0 < b < c \leqq \frac{\pi}{2}$ angenommen ist und sich das Zeichen $\lim$ auf das Unendlichwerden der positiven Grösse $k$ bezieht.

Die Erweiterung dieser Sätze auf den eben erwähnten Fall, wo $f(\beta)$ eine unendliche Anzahl von Max.\ u.\ Min.\ darbietet, ist ganz leicht wenigstens für den zweiten Satz und ebenso für den ersten, wenn nur nicht unendlich viele Max.\ u.\ Min.\ in unmittelbarer Nähe von $\beta = 0$ liegen. Man darf nämlich aus den Integralen nur die Theile ausscheiden, innerhalb welcher eine solche Anhäufung von Max.\ u.\ Min.\ Statt findet und die man, wenn man die Grenzen dieser Theilintegrale einander hinlänglich nähert, so einrichten kann, dass dieselben beliebig klein bleiben, wie gross auch $k$ werde. Aus dieser einfachen Bemerkung und nach der Art und Weise, wie aus obigen Sätzen die Convergenz geschlossen wird, folgt schon, dass die trigonometrische Reihe zur Darstellung einer beliebigen Funktion $\varphi(x)$ selbst dann, wenn die Max.\ u.\ Min.\ von $\varphi(x)$ nicht mehr zählbar sind, immer convergirt, wofern man $x$ nur keinen Werth beilegt, in dessen unmittelbarer Nachbarschaft eine unendliche Anhäufung von Max.\ u.\ Min.\ von $\varphi(x)$ Statt findet. Um die Convergenz für die eben ausgenommenen Werthe nachzuweisen, muss gezeigt werden, dass der erste der obigen Sätze seine Gültigkeit behält, wenn $f(\beta)$ von $\beta = 0$ bis $\beta = \delta$, wo $\delta$ beliebig klein ist, unendlich oft vom Wachsen zum Abnehmen und umgekehrt übergeht. Ist alsdann $f(\beta)$ so beschaffen, dass die Differenz $f(\beta) - f(0)$ sich als ein Produkt darstellen lässt, dessen erster Faktor $\varphi(\beta)$ für ein unendlich kleines $\beta$ \DWPage{II}{387}endlich bleibt, während der zweite, den ich positiv voraussetze und $\psi(\beta)$ nennen will, die Eigenschaft besitzt, dass das Integral $\int_0^\delta \psi(\beta)\frac{d\beta}{\beta}$, wie es z.~B. für jede positive Potenz $\beta^p$ der Fall ist, für ein unendlich kleines $\delta$ selbst unendlich klein wird, so darf man $\int_0^\delta f(\beta)\frac{\sin k\beta}{\sin\beta}\,d\beta$ nur in die beiden Bestandtheile
\[
  f(0)\int_0^\delta \frac{\sin k\beta}{\sin\beta}\,d\beta
  + \int_0^\delta \varphi(\beta)\sin k\beta\,\frac{\psi(\beta)}{\sin\beta}\,d\beta
\]
zerlegen, von denen der erste für ein unveränderliches $\delta$ durch das Wachsen von $k$ in $\frac{\pi}{2}f(0)$ übergeht, während der zweite für ein gehörig klein gewähltes $\delta$ immer kleiner bleibt als eine beliebig kleine Grösse. Hieraus und da $\int_\delta^c f(\beta)\frac{\sin k\beta}{\sin\beta}\,d\beta$ die Null zur Grenze hat, folgt dann, wenigstens in der vorhin gemachten Voraussetzung über $f(\beta) - f(0)$, die Richtigkeit des ersten Satzes.

Verzeihen Sie, verehrter Gönner, diese lange fast unbriefliche mathematische Exposition, die ich nicht gewagt haben würde, wenn ich eben als ich sie begann die grosse Ausdehnung derselben vorhergesehen hätte.

Genehmigen Sie, hochgeehrter Gönner, den Ausdruck der tiefen Bewunderung und innigen Verehrung
\par\nopagebreak\smallskip\noindent\hfill Ihres dankbar\hspace*{6em}\null
\par\nopagebreak\noindent\hfill ergebenen\hspace*{4em}\null
\par\nopagebreak\smallskip\noindent\hspace*{2em}Berlin 20.~Feb.\ 53.\hfill\scn{Dirichlet.}\hspace*{1em}\null

\DWHyph{german}%
\DWItemTitle{37_kronecker}{XXXVII}{388}{Briefwechsel zwischen G.~Lejeune Dirichlet und Leopold Kronecker,}{mitgetheilt von Herrn Ernst Schering.\footnotemark}{Briefwechsel mit Leopold Kronecker}
\footnotetext{Nachrichten der K.~G.~d.~W. zu Göttingen, Sitzung vom 4.~Juli 1885. Herr Schering leitet die obige Correspondenz mit den Worten ein: \quotedblbase{}Diese Briefe gehören, ausser dem ersten, der Zeit von Dirichlet's Aufenthalt in Göttingen an und haben durch diese örtliche Beziehung ein besonderes Interesse für uns. Da dieselben auch eine grosse geschichtliche Bedeutung für die mathematische Wissenschaft besitzen, so habe ich Herrn Kronecker um die Erlaubniss gebeten, diese Briefe sowie auch einige von Herrn Kronecker an Dirichlet gerichtete Briefe abdrucken zu lassen, auf welche die oben erwähnten sich beziehen, und von welchen ich wusste, dass Dirichlet's Sohn dieselben nach des Vaters Tode an den Verfasser zurückgegeben hatte. Diese Erlaubniss hat Herr Kronecker gütigst gewährt und auch gestattet, dass seine Briefe an Dirichlet mit dessen Antworten auf dieselben der hiesigen Universitäts-Bibliothek übergeben werden.\textquotedblleft{}\Sig{F.}}

\par\Needspace{7\baselineskip}%
\DWSection{I. DIRICHLET AN KRONECKER.}
\indent Ich habe mir, verehrter Freund, so grosse Nachlässigkeit gegen Sie zu Schulden kommen lassen, dass ich fast verzweifeln muss, Ihre Verzeihung zu erlangen. Sie werden nämlich als junger Mann kaum glaublich finden, was ich zu meiner Entschuldigung anführen kann, da Sie sich schwerlich eine Vorstellung davon machen, wie sehr es einem im Mittelalter, in welches ich schon seit längerer Zeit getreten bin, an der nöthigen Flexibilität fehlt, um sich schnell in Dinge hineinzufinden, mit denen man nicht schon einigermassen vertraut ist. Als Ihr erster Brief ankam, war ich mit 13 wöchentlichen Vorlesungen und anderen Geschäften so überladen, dass die wenige Zeit, die ich dem Studium Ihrer interessanten Mittheilung zu widmen im Stande war, durchaus nicht ausreichte, um mir Ihre Untersuchungen klar zu machen. Ich hoffte, dass ich in den Ferien dazu gelangen würde, besser in das Wesen Ihrer Arbeit einzudringen, von der ich durch meine vorläufigen Bemühungen wenigstens die Ueberzeugung gewonnen hatte, dass Sie darin einen vielfach behandelten \DWPage{II}{389}Gegenstand von einer neuen und wie mir schien sehr glücklich gewählten Seite angefasst haben. In dieser Hoffnung fand ich mich aber leider getäuscht, da ich gleich nach Beginn der Ferien von einem Anfall der Grippe heimgesucht wurde, der mich länger als drei Wochen zu jeder Anstrengung unfähig gemacht hat. Nachdem ich jetzt in den letzten Tagen Ihrer Arbeit, wie ich glaube, näher getreten bin, beeile ich mich Ihnen zu sagen, dass es mir sehr wünschenswerth scheint, dass Sie eine kurze Notiz über Ihre Untersuchungen veröffentlichen, da Sie leider durch Ihr fortgesetztes schlechtes Befinden verhindert sind, an eine ausführliche Redaktion derselben für jetzt zu denken. Wenn diese Notiz, die Sie durchaus so einrichten müssten, dass jeder dem Gegenstande nicht fremde Mathematiker sich vollständig daraus vernehmen kann, nicht die Grenzen überschreitet, welche den in den akademischen Monatsbericht aufzunehmenden Aufsätzen gesteckt sind, so werde ich sie mit Vergnügen der Akademie vorlegen und die Aufnahme in den Bericht beantragen\footnote{Die zwei Briefe von \scn{Kronecker}, auf welche sich \scn{Dirichlet} in diesem Briefe bezieht, haben sich in \scn{Dirichlet}'s Nachlass nicht gefunden. Der wissenschaftliche Inhalt derselben ist in jener Notiz reproducirt, welche von \scn{Dirichlet} im Juni 1853 der Berliner Akademie mitgetheilt und im betreffenden Monatsberichte abgedruckt worden ist.\Sig{E.~Sch.}}.

Das Weitere mündlich. Hoffentlich fällt Ihre hiesige Anwesenheit gar nicht oder doch wenigstens nicht ganz in die Zeit vom 12.~bis 22.~Mai, während welcher Tage ich meine Frau, die Karlsbad besuchen soll, dorthin begleite\footnote{Herr \scn{Kronecker} theilt mir gütigst mit, dass er Ende Mai 1853 auf einer Reise nach Paris, wohin er sich zur Consultation eines dortigen Arztes begab, Berlin passirt und \scn{Dirichlet} persönlich die Handschrift für die in der vorstehenden Bemerkung erwähnte Notiz übergeben hat.\Sig{E.~Sch.}}.

Indem ich meine Frau und mich selbst Ihnen und Ihrer Frau Gemahlin bestens empfehle, nenne ich mich
\par\smallskip\noindent\hfill Ihr treu ergebener
\par\smallskip\noindent Berlin, 3.~Mai 53.\hfill\scn{Dirichlet}.

\par\Needspace{7\baselineskip}%
\DWSection{II. KRONECKER AN DIRICHLET.}
\hspace*{2em}Hochgeehrter Herr Professor,

\smallskip
Zu meiner grossen Freude habe ich vielfach gehört, dass Sie Sich in Ihrer neuen Heimath gar sehr gefallen und allen Grund haben mit jenem Wechsel zufrieden zu sein, der freilich uns hier so schweren Verlust gebracht hat. Wie \DWPage{II}{390}sehr ich grade bei diesem Verlust betheiligt bin und wie tief ich denselben empfinde, brauche ich Ihnen kaum zu sagen, denn Sie wissen selbst, wie unendlich viel ich Ihnen verdanke, und Sie wissen auch dass, Ihnen näher zu sein, der Hauptzweck bei meiner Uebersiedelung nach Berlin war. Ich hatte nun jetzt die Absicht Sie noch in diesem Monat zu besuchen, um wenigstens für ein paar Tage den langentbehrten Genuss Ihres persönlichen Verkehrs zu haben; aber da mir \scn{Borchardt} gesagt hat, dass Sie schon in wenigen Tagen nach Paris reisen, um dort wohl etwa vier bis sechs Wochen zuzubringen, so will ich die Ausführung jenes Vorhabens bis nach Ihrer Rückkehr verschieben, vorausgesetzt, dass Sie Ihre mir früher mündlich gegebene Erlaubniss Sie zu besuchen noch aufrecht erhalten. Ich werde wohl --- wenn auch nicht direct von Ihnen --- so doch indirect durch \scn{Borchardt} oder andere hiesige Bekannte zur Zeit erfahren, wenn Sie wieder in Göttingen sind. Für diese Zeit könnte ich mir nun freilich alle übrigen Mittheilungen aufsparen --- aber wer weiss, was sich doch noch Alles zwischen Vorsatz und Ausführung eindrängt --- und da ich Ihrer alten Theilnahme noch jetzt gewiss zu sein glaube, so will ich ein paar Worte über mein mathematisches Leben im vergangenen Winter beifügen.

Ich habe die ganze Zeit über --- seit ich aus dem Seebade zurück bin --- eigentlich recht anhaltend gearbeitet, und die dabei erlangten Resultate haben auch mein Streben grösstentheils belohnt. Freilich habe ich die Hauptfrage, auf welche ich vor etwa einem Jahre gekommen bin, nicht gelöst, aber eine Einsicht in dieselbe gewonnen, die mir sehr werthvoll ist. Ausserdem habe ich den ursprünglichen Zweck, um dessentwillen ich jene Frage lösen zu müssen glaubte, ohne diese Lösung so vollständig erreicht, dass mir in dieser Hinsicht wirklich nichts zu wünschen übrig bleibt. Ich habe nämlich eine Methode gefunden zur Herleitung aller Eigenschaften der auflösbaren Gleichungen von Primzahlgraden, deren Einfachheit und Strenge allen gerechten Anforderungen entsprechen dürfte\footnote{Es ist dies, wie Herr \scn{Kronecker} mir gütigst mitgetheilt hat, die Methode, welche er regelmässig --- und zwar zum ersten Male im Winter 1861/62 --- in seinen Universitäts-Vorlesungen gegeben und alsdann im Monatsberichte der Berliner Akademie vom März 1879 veröffentlicht hat.\Sig{E.~Sch.}}. Denn die Methode verlangt keinen irgend höheren Standpunkt mathematischen Fassungsvermögens als das Problem selbst, welches dadurch erledigt wird. Ich werde den Sommer zur sorgfältigen Ausarbeitung dieser Sachen verwenden, und diese wird nur \emph{desshalb} ziemlich umfangreich werden, weil so sehr viel einzelne Resultate herauskommen, und weil ich keinen \DWPage{II}{391}Raum sparen darf bei der genauen Bezeichnung gewisser ganz neuer Gesichtspunkte\footnote{Nach einer von Herrn \scn{Kronecker} mir gütigst zugegangenen brieflichen Mittheilung sind hiermit die \quotedblbase{}Gesichtspunkte\textquotedblleft{} gemeint, welche ihn auf die Feststellung des mit dem Ausdrucke \quotedblbase{}Rationalitäts-Bereich\textquotedblleft{} bezeichneten Begriffes geführt haben.\Sig{E.~Sch.}}, die namentlich in den \scn{Galois}schen und \scn{Abel}schen Fragmenten vermisst werden, und ohne welche die erforderliche Strenge nicht beobachtet werden kann. Einige ganz hübsche Resultate oder --- richtiger gesagt --- hübsche Anschauungen, die ich bei der Beschäftigung mit jenen \quotedblbase{}Methoden\textquotedblleft{} erlangt habe, werde ich unter Kurzem in einer kleinen Notiz veröffentlichen, da diese Dinge in den zu redigirenden vollständigen Abhandlungen erst ganz zuletzt an die Reihe und also erst etwa in einem Jahre zur Publikation kommen würden. Ich werde in dieser Notiz auch die allgemeinste Wurzel einer \scn{Abel}schen ganzzahligen Gleichung als complexe Zahl dargestellt angeben, da es mir jetzt gelungen ist, diese in so einfache Form zu bringen, dass \quotedblbase{}die erforderlichen zahlentheoretischen Vorbemerkungen\textquotedblleft{} (wie ich mich am Schlusse der im Juni 1853 der hiesigen Akademie überreichten Notiz ausdrücken musste) nur noch ganz unbedeutend sind.~--- Während ich auf diese Weise die Untersuchung der Auflösbarkeit von Gleichungen, deren Grad eine Primzahl ist, vollständig absolvirte, habe ich mich aber auch vielfach mit allgemeineren Arbeiten beschäftigt und zwar einerseits, indem ich die Untersuchung der Gleichungen bezüglich ihrer Auflösbarkeit auch für diejenigen Grade vornahm, die nicht Primzahlen sind, und andrerseits indem ich die Untersuchung der Gleichungen nicht mehr auf ihre Auflösbarkeit beschränkte, sondern auf die Ergründung aller Eigenschaften ausdehnte, die eine Gleichung überhaupt haben kann. In dieser Beziehung bin ich allerdings erst so weit gekommen, das ganze grosse neue Feld vor mir zu sehen d.~h. klar zu wissen, was zu suchen ist; aber diess ist, wie ich glaube, bei einer Untersuchung von solcher Allgemeinheit auch nicht ganz unbedeutend. Die vollständige Lösung des ganz präcisen Problems, welches ich mir in dieser Hinsicht gestellt habe, dürfte freilich, wenn überhaupt, meinen schwachen Kräften erst in geraumer Zeit gelingen. Aber lohnend ist es gewiss Zeit und Mühe an eine einzige Frage zu wenden, welche die ganze Theorie der algebraischen Gleichungen (mit einer unbekannten Grösse) vollständig umfasst. Ich bemerke nur noch, dass ich dieses Problem für die ersten Grade --- den siebenten eingeschlossen --- gelöst habe, dass die Schwierigkeiten dabei erst mit dem 7ten Grade anfangen, dass ich aber schon für diesen speziellen Fall \DWPage{II}{392}Ergebnisse erlangt habe, die durch ihre Neuheit wie durch den wunderbaren Zusammenhang mit der complexen Zahlentheorie mir \emph{sehr} interessant scheinen. Dabei zeigte sich mir das Naturgemässe dieser abstrakten algebraischen Untersuchungen in dem bemerkenswerthen Umstande, dass --- wie alle auflösbaren und \scn{Abel}schen Gleichungen in den Theorieen transcendenter analytischer Functionen vorkommen --- so auch alle diejenigen \quotedblbase{}Affecte\textquotedblleft{} (um mit \scn{Jacobi} zu sprechen), die ich als überhaupt nur möglich a priori gefunden habe, bei gewissen bekannten Gleichungen 7ten Grades wirklich auftreten.~--- Was nun die \emph{Auflösbarkeit} der Gleichungen anlangt, deren Grad eine beliebige zusammengesetzte Zahl ist, so habe ich auch in dieser Untersuchung wesentliche Fortschritte gemacht, ohne sie indessen zum vollständigen Abschluss gebracht zu haben \dots\ meine Arbeit über die Gleichungen von Primzahlgraden wird die einfachen Gesichtspunkte angeben, durch welche das Algebraische und das Zahlentheoretische in diesem ganzen Gebiete gehörig geschieden und in Folge dessen eine Klarheit und Sicherheit erlangt wird, die bisher überall vermisst wurde. Aber Sie werden es gewiss billigen, hochverehrter Herr Professor, dass ich jetzt meine vorerwähnten \emph{allgemeinen} Untersuchungen unterbreche, um einmal an die Redaction des --- wenn auch nicht dem Inhalte --- so doch dem Umfange nach ziemlich ansehnlichen Materials zu gehen, das sich mir durch fast dreijährige Arbeiten gesammelt hat. Ausserdem will ich auch \emph{jetzt gleich} einige ganz kleine Abhandlungen fertig machen, um sie Herrn \scn{Liouville} zu überschicken; und Sie würden mich sehr verbinden, wenn sie\Sic{36} in Paris gelegentlich durch Ihr gewichtiges Wort die möglichst baldige Aufnahme derselben ins Journal befürworteten. Ich werde in der ersten dieser Abhandlungen die Kleinigkeit über \scn{Bernoulli}sche Zahlen auseinandersetzen, welche ich vor mehr als zehn Jahren gemacht habe; in der zweiten werde ich eine bei Vorträgen über Kreistheilung passende und äusserst einfache Weise der Zeichenbestimmung von $\Dsum e^{\frac{2k^2\pi i}{p}}$ mittheilen; in der dritten werde ich einen höchst simpeln Beweis für die Irreductibilität von $1+x+x^2+\dots+x^{p-1}$ geben, und die vierte wird eine wesentliche Abkürzung einer von \scn{Kummer} in seinem Aufsatze über die complexen Zahlen angewendeten Methode enthalten.~--- Diess, geehrtester Herr Professor, sind meine guten Vorsätze für die nächsten Wochen, --- die Ausarbeitung mancher andrer Sachen, die ich in diesem Winter und früher gemacht habe, verschiebe ich noch, weil ich sie noch nicht für reif genug halte, --- denn ich \DWPage{II}{393}habe bei meinen Arbeiten über die auflösbaren Gleichungen die Erfahrung gemacht, dass ich die Dinge erst eine lange Zeit wärmen muss, ehe sie die für die Publication erforderliche Reife erhalten.

Aber ich habe Ihre Lese-Geduld gewiss schon auf eine zu harte Probe gestellt und will desshalb endlich diese Zeilen schliessen, indem ich Ihnen eine recht glückliche Reise wünsche und meine Frau sowie mich selbst Ihnen und Ihrer Frau Gemahlin auf das Angelegentlichste empfehle.
\par\smallskip\noindent\hspace*{2em}Mit aufrichtigster Verehrung und Anhänglichkeit
\par\noindent\hfill Ihr\hspace*{7em}\null
\par\noindent\hfill dankbarer Schüler\hspace*{2em}\null
\par\smallskip\noindent Berlin, den 3.~Maerz 1856.\hfill\scn{Leopold Kronecker}.
\par\medskip\noindent Von \scn{Kummer} habe ich die besten Grüsse beizufügen.
\par\noindent\hfill D.~O.

\par\Needspace{7\baselineskip}%
\DWSection{III. KRONECKER AN DIRICHLET.}
\hspace*{2em}Hochgeehrter Herr Professor,

\smallskip
Als ich Ihnen am 3.~Maerz schrieb, hatte ich zwar schon an die Möglichkeit gedacht, dass mein Göttinger Reiseprojekt durch irgend etwas vereitelt werden könnte --- aber es lag doch nichts vor, um diess gradezu zu befürchten. Inzwischen hat mich mein altes Uebel wieder gequält, mein kleiner Sohn --- den ganzen vorigen Winter leidend --- bedurfte einer baldmöglichen Luftveränderung --- und so sind wir seit einigen Wochen hier in Koesen, von wo ich Ende Juli in ein Seebad gehen werde, um meine eigene Gesundheit wieder möglichst ins Geleis zu bringen\footnote{Herr \scn{Kronecker} hat sein Göttinger Reiseproject in der That noch im Sommer 1856 ausgeführt.\Sig{E.~\scn{Sch}.}}. Da ich auf diese Weise wieder darauf angewiesen bin, mich schriftlich Ihrem Andenken zu erhalten, so bekommen Sie hier diese Paar Zeilen bloss als Geleitschreiben des Abdruckes von einem kleinen Aufsätzchen, dessen Entstehungsgrund ich Ihnen bereits am 3.~Maerz mitgetheilt habe. Ich hoffe, dass dieser Grund genügende Entschuldigung für die Existenz \DWPage{II}{394}der beifolgenden Unbedeutendheit in Ihren Augen sein wird, falls Sie einmal gelegentlich einen Blick hinein thun sollten\footnote{Diese Worte beziehen sich auf die im Monatsbericht der Berliner Akademie vom April 1856 veröffentlichte algebraische Arbeit.\Sig{E.~\scn{Sch}.}}. Für diesen Fall erwähne ich nur noch, dass die auf pag.~209 definirten Zahlen $k$ und deren Eigenschaften mir mehr Mühe gemacht haben als man ihnen ansieht, und dass überhaupt die Herleitungen und Beweise der mitgetheilten Resultate über \scn{Abel}sche Gleichungen manche Schwierigkeiten grade in der erforderlich gewesenen detaillirten Ausarbeitung darboten.~--- Uebrigens sind die erwähnten Zahlen $k$ in mancher Beziehung interessant, und es erleidet keinen Zweifel, dass sie bei gewissen Formenanzahlen dieselbe Rolle spielen, wie die von Ihnen mit $a$ und $b$ bezeichneten Zahlen in der Theorie der quadratischen Formen. Wenn man nämlich (um die in dem Aufsätzchen den Buchstaben $n$ und $m$ beigelegten Bedeutungen beizubehalten) überhaupt Formen $n^{\text{ten}}$ Grades mit mehreren Variabeln betrachtet, so kann man die den einfachsten complexen Zahlen entsprechenden so definiren: \quotedblbase{}dass die Formen in lineare Factoren zerlegbar und schon die cyklischen Functionen dieser linearen Factoren rationale Functionen der Variabeln (d.~h. mit rationalen Coëfficienten) sein sollen\textquotedblleft{}. Derlei Formen $n^{\text{ten}}$ Grades mit der Determinante $m$ sind dann nichts Anderes als die Normformen (und deren associirte) von complexen Zahlen, die aus den Perioden $\varpi(\varrho)$ gebildet sind, und bei deren Formenanzahl eben die $k$'s auftreten müssen. Sie sehen, dass man auf diese Weise eine einfache Erklärung derjenigen Formen hat, die offenbar die zunächst liegenden sind, und dass hierbei nichts von jenen zufälligen Besonderheiten auftritt, welche \scn{Eisenstein} bei Erklärung der Kreistheilungsformen 3ten Grades mit 3 Variabeln hat zu Hülfe nehmen müssen.~--- Was meine Arbeiten anlangt, so bin ich in meiner Hauptbeschäftigung nur wenig vorgeschritten, da ich mich mit einigen kleinen Ausarbeitungen habe beschäftigen müssen. Aber ich bin vielfach in den hoffnungsvollen Fernsichten, dem, was ich beweisen kann, vorausgeeilt und habe dabei Anschauungen von der Natur der Gleichungen gewonnen, die, wenn sie sich bewähren, ein ganz neues und erhebliches Interesse gewähren dürften. Bei der gänzlichen Neuheit des Feldes aber, auf welchem ich jetzt arbeite, und bei der kaum zu bewältigenden Complicirtheit glaube ich, dass ich jahrelanger Arbeit bedürfen werde, ehe ich zu stricten Resultaten komme. Also, geehrter Herr Professor, erwarten Sie in \DWPage{II}{395}\emph{dieser} Hinsicht nicht so bald etwas von mir, zumal ich ein gut Theil Zeit auf die sorgfältigste elementare Bearbeitung meiner älteren Resultate verwenden werde. Und ich habe ja doch nichts zu versäumen --- vorausgesetzt dass meine Gesundheit mit den Jahren besser statt schlechter wird. Nun nur noch eins!

Bei Gelegenheit eines kleinen Sätzchens über ganzzahlige Gleichungen, welches wohl in dem ersten unter \scn{Borchardt}'s Namen erscheinenden Hefte des Journals abgedruckt werden wird, kam ich wiederholt auf Ihre Notiz über complexe Einheiten im Monatsberichte der Akademie. Erlauben Sie mir in Bezug darauf Ihnen zu sagen, dass --- wie ich glaube --- Ihre dortige \emph{Darstellung} zu Missverständnissen führen kann, und dass es meines Erachtens besser wäre die Sache zum Theil vom Ende anzufangen. \emph{Hat} man nämlich --- und Sie zeigen, dass diess stets zu finden ist --- ein System von Einheiten:
\[
  \Phi_1(\alpha),\quad \Phi_2(\alpha),\quad \dots,\quad \Phi_{h-1}(\alpha),
\]
für welches --- wenn $\alpha'$ und $\alpha$ conjugirt,
\[
  \Phi_k(\alpha)\pdot\Phi_k(\alpha') = a_k \quad\text{und}\quad \log a_k = A_k
\]
gesetzt wird --- jene Determinante $\Dsum \pm A_1 B_2 C_3 \dots$ nicht verschwindet, so giebt es keine von $0$ verschiedenen Werthe für $m_1, m_2, \dots, m_{h-1}$, so dass die Gleichungen:
\begin{align*}
  A_1 m_1 + A_2 m_2 + \cdots + A_{h-1} m_{h-1} &= 0,\\
  B_1 m_1 + B_2 m_2 + \cdots + B_{h-1} m_{h-1} &= 0,\\
  &\vdotswithin{=}
\end{align*}
\emph{sämmtlich} erfüllt würden. \emph{Also} kann nicht
\[
  \Phi_1(\alpha)^{m_1}\Phi_2(\alpha)^{m_2}\dots\Phi_{h-1}(\alpha)^{m_{h-1}} = 1
\]
sein für irgend welche ganze Werthe von $m_1, m_2, \dots, m_{h-1}$, denn sonst folgte wegen der Irreductibilität der zu Grunde gelegten Gleichung
\begin{align*}
  \Phi_1(\alpha')^{m_1}\Phi_2(\alpha')^{m_2}\dots &= 1,\\
  \Phi_1(\beta)^{m_1}\Phi_2(\beta)^{m_2}\dots &= 1,\\
  \Phi_1(\beta')^{m_1}\Phi_2(\beta')^{m_2}\dots &= 1 \quad\text{etc.}
\end{align*}
\emph{also} durch Multiplication von je zwei dieser Gleichungen:
\[
  a_1^{m_1}\pdot a_2^{m_2}\cdots = 1,\quad b_1^{m_1} b_2^{m_2}\cdots = 1 \quad\text{etc.}
\]
für \emph{alle} $h$ Gleichungen was ja eben unmöglich ist. Folglich bilden $\Phi_1(\alpha)$, $\Phi_2(\alpha) \dots$ ein System von unabhängigen Einheiten.

\DWPage{II}{396}Ich meine, dass eine solche Umkehr der Aufeinanderfolge Ihrer Schlüsse vor gewissen Missdeutungen hüten würde. Man ist nämlich durch die Worte pag.~106: \quotedblbase{}Sollen nun z.~B. drei Auflösungen \dots\textquotedblleft{} und resp. durch die folgende Stelle: \quotedblbase{}Berücksichtigt man, \dots\textquotedblleft{} veranlasst zu glauben
\begin{enumerate}
\item[1,] dass für ein System unabhängiger Einheiten keine einzige der obigen $h$ Gleichungen stattfinden könne --- während es doch nur unmöglich ist, dass \emph{alle} stattfinden,
\item[2,] könnte man denken, dass die Gleichung $a_1^{m_1} a_2^{m_2}\cdots = 1$ die Gleichung $b_1^{m_1} b_2^{m_2}\cdots = 1$ etc.\ zur Folge hat, während doch nur aus der Existenz der Gleichung
\[
  \Phi_1(\alpha)^{m_1}\Phi_2(\alpha)^{m_2}\cdots = 1
\]
die aller übrigen folgt. Die Gleichung $a_1^{m_1} a_2^{m_2}\cdots = 1$, d.~h.
\[
  \Phi_1(\alpha)^{m_1}\Phi_1(\alpha')^{m_1}\Phi_2(\alpha)^{m_2}\Phi_2(\alpha')^{m_2}\cdots = 1,
\]
lässt keinerlei Folgerungen über den Bestand derselben zu, wenn $\alpha$ in $\beta$ verwandelt wird.
\end{enumerate}

Ich erwähne nur noch der Fälle, wo in der That für ein System unabhängiger Einheiten $\Phi_1(\alpha), \dots, \Phi_{h-1}(\alpha)$ eine oder mehrere der Gleichungen
\[
  a_1^{m_1} a_2^{m_2}\cdots = 1,\quad b_1^{m_1} b_2^{m_2}\cdots = 1,\quad \dots
\]
(aber natürlich \emph{nicht alle}) befriedigt werden. Wenn nämlich z.~B. eine Einheit $\Psi(\alpha)$ existirt, deren analytischer Modul $= 1$ ist, und welche doch nicht Wurzel der Einheit ist (und es ist leicht zu zeigen, dass diess \emph{möglich} ist), so muss nach Ihrem Fundamentalsatze
\[
  \omega\Psi(\alpha) = \Phi_1(\alpha)^{m_1}\Phi_2(\alpha)^{m_2}\dots\Phi_{h-1}(\alpha)^{m_{h-1}}
\]
sein, wenn $\Phi_1(\alpha), \dots$ die Fundamentaleinheiten und $\omega$ eine Wurzel der Einheit bedeutet. Verwandelt man hierin $\sqrt{-1}$ in $-\sqrt{-1}$, so wird
\[
  \omega^{-1}\pdot\Psi(\alpha') = \Phi_1(\alpha')^{m_1}\pdot\Phi_2(\alpha')^{m_2}\dots\Phi_{h-1}(\alpha')^{m_{h-1}}
\]
und durch Multiplication, wenn man berücksichtigt, dass $\Psi(\alpha)\Psi(\alpha') = 1$ ist:
\[
  1 = a_1^{m_1}\pdot a_2^{m_2}\dots a_{h-1}^{m_{h-1}},
\]
wo die $m$'s von $0$ verschieden sind. Es gäbe noch mancherlei hierbei zu erwähnen, doch lohnt es nicht der Schreiberei, und ich verlasse desshalb diesen Gegenstand, um Sie nur noch zu fragen, ob Sie die Bemerkung für interessant halten, dass man cyklometrische Auflösungen der Gleichung $x^2 + Dy^2 = 4p$ finden kann, wenn $p \equiv 1 \Dmod{D}$ ist. Es ist diess leicht als \DWPage{II}{397}Verallgemeinerung der \scn{Jacobi}'schen $\Psi$'s zu sehen, woraus dort nur die Auflösung von $x^2 + 3y^2 = 4p$ und $x^2 + 7y^2 = 4p$ sich ergiebt. Es ist mir diese ganze Bemerkung nur abgefallen von allgemeineren Betrachtungen, die sich aber im Uebrigen noch nicht hinreichend fruchtbringend gezeigt haben.

Nimmt man der grösseren Einfachheit wegen $D = \lambda$ einer Primzahl von der Form $4n+3$, so ist, wenn $\alpha^\lambda = 1$, $x^p = 1$ und $p = k\lambda + 1$, nach \scn{Jacobi}'s Bezeichnung
\[
  (\alpha, x) = x + \alpha x^g + \alpha^2 x^{g^2} + \cdots,
\]
und das Product $\Dprod(\alpha^a, x)$, welches sich auf alle quadratischen Reste $a$ von $\lambda$ bezieht, ist wie leicht zu sehen von der Form $\tfrac{1}{2}u + \tfrac{1}{2}v\sqrt{-\lambda}$, wo $u$ und $v$ ganze Zahlen sind. Es ist nun
\[
  \frac{u + v\sqrt{-\lambda}}{u - v\sqrt{-\lambda}} = \left(\frac{U + V\sqrt{-\lambda}}{U - V\sqrt{-\lambda}}\right)^{\frac{\Dsum b - \Dsum a}{\lambda}},
\]
wenn $U$ und $V$ die Zahlen der Auflösung von $U^2 + \lambda V^2 = 4p$ bedeuten. Man sieht hieraus, dass man für ein gegebenes $p$ und $\lambda$ eine Gleichung vom Grade $\frac{\Dsum b - \Dsum a}{\lambda}$ aufstellen kann, welche (wenn $U^2 + \lambda V^2 = 4p$ in ganzen Zahlen auflösbar ist) eine einzige rationale Wurzel hat, aus welcher die Werthe von $U$ und $V$ unmittelbar hervorgehen. ---

Ich habe mich --- zu meinem Schrecken sehe ich es --- schon wieder allzusehr ausgebreitet und bitte Sie desshalb um Entschuldigung. Ich bitte Sie ferner mich und meine Frau Ihrer Frau Gemahlin angelegentlichst zu empfehlen und bitte Sie endlich mir Ihr so sehr schätzbares Wohlwollen stets zu bewahren.
\par\smallskip\noindent\hspace*{2em}Mit innigster Anhänglichkeit und Verehrung
\par\noindent\hfill Ihr\hspace*{7em}\null
\par\noindent\hfill dankbarer Schüler\hspace*{2em}\null
\par\smallskip\noindent Koesen, den 26.~Juni 1856.\hfill\scn{Leopold Kronecker}.

\par\Needspace{7\baselineskip}%
\DWSection{IV. KRONECKER AN DIRICHLET.}
\hspace*{2em}Hochgeehrter Herr Professor!

\smallskip
Ich habe so eben an Herrn Dr.~\scn{Dedekind} ein Paar Zeilen geschrieben, und da treibt mich meine alte Anhänglichkeit auch Ihnen einige Worte zu \DWPage{II}{398}schicken selbst auf die Gefahr hin, dass Ihr Interesse für mich inzwischen einigermassen erkaltet sein sollte. Zumal habe ich nicht recht Aussicht Sie bald einmal persönlich wiederzusehen\footnote{\scn{Dirichlet} hatte im December 1856 Berlin besucht.\Sig{E.~\scn{Sch}.}}, denn Sie reisen stets nach Westen, und ich kann aus vielfachen Gründen nicht nach Göttingen kommen.~--- Mit meinen mathematischen Arbeiten ist es mir im vergangenen Winter sonderbar gegangen, nämlich sowohl in meinen algebraischen Ausarbeitungen als in den weiteren Untersuchungen über die Affecte der Gleichungen bin ich immerfort von scheinbar wenig damit zusammenhängenden Dingen unterbrochen worden, ohne dass ich grade Grund hätte mit diesen Unterbrechungen unzufrieden zu sein. Denn ich habe so manche sehr interessante Sachen gefunden, und da ich mich zumeist dadurch so unabhängig fühle, dass mich keine Spur irgend welchen Ehrgeizes quält, da ich vielmehr einzig und allein meine Freude in der Erkenntniss des Wahren habe, so kommt es mir wenig darauf an, \emph{wozu} ich grade meine Zeit verwende, wenn ich sie nur überhaupt \emph{gut} benutze.~--- Die beiden Hauptepisoden meiner Arbeiten betrafen die complexe Multiplication der elliptischen Functionen und die Theorie der allgemeinsten idealen Zahlen. In Bezug auf das erste Thema habe ich Ihnen meine ersten Resultate schon im December hier mitgetheilt. Ich habe in den ersten drei Monaten dieses Jahres noch viele ähnliche Resultate gefunden, Alles streng bewiesen und überhaupt die betreffende Untersuchung eigentlich abgeschlossen. Das dabei durchforschte kleine mathematische Gebiet war mir in vieler Beziehung äusserst interessant. Die Eleganz der Resultate und die Einfachheit der Beweismethoden, der Zusammenhang der Analysis und Zahlentheorie, die weiteren Aussichten, die die Sachen gewähren --- alles das vereinigte sich, um meinen Eifer in der Untersuchung anzuspornen und nachher zu belohnen. Ich werde kurz die wesentlichsten Resultate anführen: 1, die Moduln $k$, für welche Multiplication mit $a + b\sqrt{-D}$ stattfindet, sind Wurzeln einer auflösbaren Gleichung $H$ten Grades, deren Coëfficienten complexe Zahlen von der Form $a + b\sqrt{-D}$ sind, wo $H$ die Anzahl der quadratischen Formen für die Determinante $-D$ bedeutet. 2, die Gleichung hat den Charakter der von \scn{Abel} behandelten Gleichungen, dass sämmtliche Wurzeln rationale Functionen einer einzigen sind, und dass, wenn: $k$, $\theta(k)$, $\theta_1(k)$ solche Wurzeln bedeuten, $\theta\theta_1(k) = \theta_1\theta(k)$ ist. Die Anzahl der hierbei nach \scn{Abel} entstehenden Cykeln oder Perioden ist gleich dem \DWPage{II}{399}Irregularitäts-Exponenten von \scn{Gauss} für $-D$. Ist jene Anzahl $= 1$ also jene Gleichung eine (wie ich es nenne) \quotedblbase{}Abelsche\textquotedblleft{}, so ist die Determinante regulär. Es ist mir nicht aussichtslos, dass ich noch werde bestimmen können, ob jene Gleichung eine Abelsche ist oder nicht und damit also, ob die Determinante regulär oder irregulär ist. Wenigstens kann ich schon jetzt den Charakter einer solchen Bestimmung angeben, und der ist merkwürdig genug. 3, Aus den $H$ Moduln $k$ lassen sich die Coëfficienten eines Systems nicht äquivalenter quadratischer Formen der Determinante $-D$ in transcendenter Form angeben. 4, Gewisse rationale Functionen der irrationalen Grössen $k$ lassen sich als ideale Zahlen betrachten, welche die quadratischen Formen ersetzen. Diese idealen Zahlen erschliessen manche Eigenthümlichkeit der Zahlentheorie und Algebra, und ich erwähne in dieser Beziehung nur, dass sie bei Aufstellung der Abelschen Gleichungen mit complexen Coëfficienten mit Nothwendigkeit erscheinen. Ihre Analogie mit den \emph{wirklichen} Zahlen $a + b\sqrt{-D}$ geht ferner daraus hervor, dass sie dieselben bei der Multiplication der elliptischen Functionen gradezu ersetzen. 5, Der erwähnten Untersuchung gebührt jedenfalls das Verdienst auf den für die Berechnung und überhaupt einfachsten Ausdruck der Formenanzahl für die Determinante $-D$ aufmerksam gemacht zu haben. Aus jener Untersuchung resultiren nämlich eine Menge recurrirender Formeln der allereinfachsten Art für die zu den Determinanten: $-D$, $-D + 1^2$, $-D + 2^2$, $-D + 3^2$, $\dots$ gehörigen Formenanzahlen. Viele dieser Formeln lassen sich ganz simpel aus dem Zusammenhang der Formenanzahl mit der Anzahl der Darstellungen als Summe von $3$ Quadraten ableiten und, was schöner ist, jene Theorie giebt einen Beweis dieses Zusammenhanges. Aber ein andrer Theil jener Formeln scheint mir arithmetisch schwer beweisbar. Ich habe trotz mancher daran gewendeten Mühe keine Ahnung davon, wie es möglich sein wird. Ich theile Ihnen zur Probe eine \emph{dieser} Formeln hier mit: Sei $F(m)$ die Anzahl der Formen für die Determinante $-m$, so ist:
\[
  F(n) + 2F(n-1) + 2F(n-4) + 2F(n-9) + 2F(n-16) + \cdots = \Phi(n),
\]
wo $\Phi(n)$ die Summe derjenigen Divisoren von $n$ bedeutet welche grösser als $\sqrt{n}$ sind, und wo \mbox{$n \equiv 3\;\mathrm{mod.}\,4$} ist. 6, Wenn $n$ Primzahl, so ist $\Phi(n) = n$, und da findet eine merkwürdige Eigenschaft der Formen statt, die ich noch nicht bewiesen und auf sehr eigenthümlichen Inductionswegen gefunden habe, eine Eigenschaft, welche zeigt, dass die Determinanten $n$, $n-1$, $n-4 \dots$ in vieler Beziehung zusammen zu betrachten sind. Denkt man sich nämlich alle \DWPage{II}{400}reducirten Formen für alle diese Determinanten: $-(n-r^2)$ und für alle diese Formen $(a, b, c)$ die Zahlen, welchen der Ausdruck $\frac{b\pm\sqrt{-n+r^2}}{a}$ oder besser: $\frac{b\pm r}{a}$ modulo $n$ congruent ist, so erhält man grade alle Zahlen $0, 1, 2 \ldots (n-1)$. Ist das nicht schön? 7, Wenn $D$ als Summe dreier Quadrate darstellbar ist, so erhält man auf die einfachste Art die Formenanzahl ausgedrückt durch die Anzahl der Darstellungen als Summe von $2$ Quadraten von: $D-1$, $D-4$, $D-9\ldots$; da diese Anzahlen nur von den Primfactoren abhängen, so ergiebt diess eine Weise zur Berechnung der Formenanzahl die --- mit Hülfe einer Factorentafel --- im Wesentlichen nur auf \quotedblbase{}Ablesen\textquotedblleft{} hinaus kommt. 8, Diejenigen Moduln $k$, für welche die Modulargleichungen gleiche Wurzeln haben, sind von der oben bezeichneten Art. Es charakterisirt diess die von mir betrachteten elliptischen Functionen als gewissermassen Grenzwerthe der allgemeinen und zwar als solche, die einen Schritt näher liegen als die äusserste Grenze d.~h. die Kreisfunctionen. Während es für diese nur Multiplication giebt, findet für meine besonderen ellipt. F. zwar auch Transformation statt, aber dieselbe ist hier selbst eine \emph{Art} von Multiplication; die Multiplication wird durch die forma principalis, die Transformationen werden durch die andern Formen repräsentirt. Haec hactenus. Augenblicklich stecke ich tief in Untersuchungen über allgemeine complexe Zahlen von der Form, wie Sie die Einheiten betrachtet haben. Ich habe die Begriffe der idealen Zahlen, die Reduction der Formen etc. festgestellt und durch diese allgemeinsten Betrachtungen eine sehr bemerkenswerthe Einfachheit erzielt. Und es ist keine \emph{hohle} Allgemeinheit; denn ich bin sehr schönen Resultaten auf der Spur und weiss ziemlich genau, wie weit ich kommen werde. Das Schönste daran ist, dass man den Begriff der derivirten Formen für alle diese zerlegbaren Formen allgemein aufstellen und, wie ich glaube, auch das Verhältniss der Formenanzahl für primitive und derivirte allgemein bestimmen kann. Für eine grosse Classe (wozu die quadratischen Formen, die Kreistheilungsformen gehören) ist es mir bereits gelungen. Auch geben meine Untersuchungen eine Einsicht in Ihr Resultat über die Formenanzahl für eine reelle Determinante in der complexen Zahlentheorie. Doch genug! Raum, Zeit und wohl auch Ihre Geduld sind zu Ende, und desshalb bitte ich nur noch ein Bischen Wohlwollen zu bewahren

\smallskip
\noindent\hfill Ihrem Ihnen aufrichtig ergebenen\hspace*{2em}\mbox{}\\[0.35em]
\noindent\begin{minipage}[t]{0.46\linewidth}
\hspace*{2em}Berlin, 17. Mai 57.\\
\hspace*{2.8em}{\small Köthner Str. 12.}
\end{minipage}\hfill
\begin{minipage}[t]{0.46\linewidth}
\raggedleft \scn{Leopold Kronecker.}\hspace*{1em}\mbox{}
\end{minipage}

\par\Needspace{7\baselineskip}%
\DWPage{II}{401}\DWSection{V. DIRICHLET AN KRONECKER.}

\DWTab{\begin{center}
\begin{tabular}{@{}l@{\qquad}l@{}}
Herrn Dr. \scn{Kronecker} & \\
 & \hspace*{1em}in Berlin \\
 & {\small Köthener Str. Nr. 12.}
\end{tabular}
\end{center}}
\medskip

Da Sie, verehrter Freund, aus Erfahrung wissen, wie tief bei mir die üble Gewohnheit eingewurzelt ist, die Briefe selbst meiner liebsten Freunde sehr spät zu beantworten, so werden Sie sich kaum wundern, wenn die durch \scn{Borchardt} und \scn{Ehlert} hierher überbrachte Nachricht, dass Sie von Berlin abwesend seyen, meinen festen Entschluss, Ihnen während der Pfingstferien zu schreiben, nicht zur Ausführung hat kommen lassen. Da Sie aber, wie ich von \scn{Dedekind} erfahre, wieder zurück sind und Berlin bald wieder verlassen wollen, so kann ich nicht länger zögern, Ihnen meinen innigsten Dank für Ihren so interessanten Brief abzustatten. Für die überaus grosse Freude, welche mir die Mittheilung Ihrer schönen Entdeckungen verursacht hat, finde ich keinen passenderen Ausdruck als Ihnen aus vollster Ueberzeugung \emph{macte virtute} zuzurufen. Zugleich kann ich Ihnen nicht verhehlen, dass sich dieser Freude etwas Egoismus beimischt, da ich mir bei aller Bescheidenheit das Zeugniss nicht versagen kann, dass ich Sie zuerst in die unteren Regionen einer der Wissenschaften eingeführt habe, auf deren Höhen Sie jetzt als Meister einherschreiten. Ich rede absichtlich nur von einer dieser Wissenschaften, denn an Ihrer algebraischen Grösse muss ich mich völlig unschuldig erklären.

Mein Interesse an den merkwürdigen Beziehungen, die Sie zwischen den quadratischen Formen, der Algebra und den elliptischen Funktionen aufgefunden haben, ist um so lebhafter, als ich selbst zuweilen ähnlichen Beziehungen nachgespürt habe. Ein hierauf bezüglicher Gesichtspunkt ist in meiner Abh. R. s. d. a. \S\,7 angedeutet, doch wird das am bezeichneten Orte Gesagte, wie ich später bemerkt, sehr durch die dort vorausgesetzte Bedingung verdunkelt, dass bei den doppelten Summationen nach $x$ und $y$, das Trinom $ax^2+2bxy+cy^2$ relative Primzahl zu $D$ seyn muss. Ich habe den Gegenstand von dem durch Beseitigung der erwähnten Bedingung sehr vereinfachten Gesichtspunkt aus eine gute Strecke weiter verfolgt, glaube jedoch, wenn ich anders Ihre leider sehr kurzen Mittheilungen richtig deute, dass die von mir gemachten Bemerkungen \DWPage{II}{402}kaum etwas mit Ihren schönen Resultaten gemein haben, welche wesentlich auf der Partikularisirung des Moduls zu beruhen scheinen, während meine Betrachtung die Unbestimmtheit von $k$ und des davon abhängigen $q$ voraussetzt. Um so begieriger bin ich, das Fundament und den eigentlichen Ausgangspunkt Ihrer Untersuchungen kennen zu lernen, auf deren baldige Publikation ich rechnen zu dürfen glaube, da Sie selbst Ihre Arbeit als im Wesentlichen abgeschlossen betrachten und als eine von mässigem Umfange bezeichnen.

Was mich betrifft, so bin ich jetzt mit der Ausarbeitung der hydrodynamischen Abhandlung beschäftigt, von deren Gegenstand zu Weihnachten flüchtig zwischen uns die Rede war. Das Hauptresultat lässt sich ungefähr so formuliren.

\quotedblbase{}Hat eine incompressible homogene flüssige Masse, deren Theile sich nach dem \scn{Newton}schen Gesetze anziehen und die an ihrer Oberfläche einen constanten oder nur von der Zeit abhängigen Druck erleidet, anfänglich die Gestalt eines Ellipsoides, ist ferner die anfängliche Bewegung so beschaffen, dass sie in zwei einfachere zerlegbar ist, eine Drehung um eine durch den Mittelpunkt gehende Axe mit derselben Winkelgeschwindigkeit für alle Massenelemente, und eine zweite Bewegung, bei welcher alle Massenelemente sich in Bezug auf drei bestimmte sich im Mittelpunkte rechtwinklig durchschneidende Ebenen so bewegen, dass ihre Geschwindigkeiten senkrecht gegen jede dieser Ebenen zerlegt, den Abständen von denselben proportional sind, so wird die Oberfläche zu einer beliebigen Zeit die Form eines Ellipsoides haben, welches mit dem ursprünglichen concentrisch ist, dessen Axen aber in Grösse und Richtung mit der Zeit veränderlich sind. Hinsichtlich der Bewegung der einzelnen Elemente gilt dasselbe, was für den ersten Augenblick vorausgesetzt wurde, d. h. die augenblickliche Bewegung ist zu jeder Zeit aus zwei einfachen, wie sie oben definirt wurden, zusammengesetzt, so jedoch dass die Drehungsaxe und die drei Ebenen, welche diesen Bewegungen entsprechen, im Allgemeinen mit der Zeit veränderlich sind.

Wie leicht zu sehen, involvirt der vorausgesetzte ursprüngliche Bewegungszustand $8$ willkührliche Grössen und es ist merkwürdig, dass sich für einen solchen Anfangszustand der allgemeine Charakter der eintretenden Bewegung angeben lässt. Ich sage \quotedblbase{}der allgemeine Charakter der Bewegung\textquotedblleft{}, denn zur vollständigen Kenntniss derselben sind $9$ Funktionen der Zeit zu bestimmen, welche durch eben so viele Gl. definirt werden, eine endliche und $8$ Differt. gl. $2$\textsuperscript{ter} Ordnung, für welche man allgemein $7$ Integrale erster Ordnung angeben \DWPage{II}{403}kann. Die vollständige Lösung lässt sich nur in speciellen Fällen durchführen, von denen einer der einfachsten der ist, wenn das Ellipsoid zwei gleiche Axen hat und die Bewegung ohne anfängliche Geschwindigkeit beginnt.

Aus meinen Gl. ergiebt sich die Lösung eines Problems, welches einiges Interesse darzubieten scheint, wenn gleich das Resultat ein rein negatives ist. Die bekannten von \scn{Maclaurin} und \scn{Jacobi} gefundenen Resultate führen naturgemäss auf die Frage, in welchen Fällen ein flüssiges homogenes Ellipsoid, dessen Elemente sich gegenseitig nach dem \scn{Newton}schen Gesetze anziehen, wie ein fester Körper um seinen Schwerpunkt rotiren kann, und die Antwort lautet, dass dies nur möglich ist, wenn die Bewegung um eine feste, mit einer der Hauptaxen des Ellipsoids zusammenfallende Axe geschieht, was der von \scn{Maclaurin} und \scn{Jacobi} untersuchte Fall ist.

Wenn ich mich nun noch eines mir von meiner Frau gegebenen Auftrages entledige, so ist das Papier und also auch dieser lange Brief zu Ende. Der Auftrag ist der, Sie zu bitten, dass Sie meine Frau gefälligst bei Ihrer Frau entschuldigen wollen, dass sie sie (schöner Stil) vorigen Winter nicht hat besuchen können. \scn{Ehlert} kann bezeugen, wie sehr meine Frau während ihres kurzen Aufenthaltes gehetzt gewesen ist und nur den kleinsten Theil der von ihr beabsichtigten Besuche hat machen können.

\smallskip
\noindent\hfill Vale et mihi fave\hspace*{5em}\mbox{}\\[0.35em]
\noindent\begin{minipage}[t]{0.46\linewidth}
\hspace*{2em}\scn{Göttingen} 4. Juli 1857.
\end{minipage}\hfill
\begin{minipage}[t]{0.46\linewidth}
\raggedleft \scn{Dirichlet.}\hspace*{2em}\mbox{}
\end{minipage}

\par\Needspace{7\baselineskip}%
\DWSection{VI. DIRICHLET AN KRONECKER.}

Ich beeile mich, verehrter Freund, Ihnen für Ihren freundlichen Brief\footnote{Dieser Brief von Herrn \scn{Kronecker} hat sich in \scn{Dirichlet}'s Nachlass nicht vorgefunden.\Sig{E.~\scn{Sch}.}} zu danken und zugleich den früheren vom Mai Ihrem Wunsche gemäss zu überschicken. Es versteht sich von selbst, dass Sie mir den letzteren, der mein Eigenthum ist, später wieder zustellen müssen, doch hat es damit keine Eile, da mir eine von \scn{Dedekind} genommene Abschrift jeden Augenblick zu Gebote steht. Von Ihrem freundlichen Versprechen, mich zu besuchen, nehme ich, wie die Juristen sagen, Akt, hoffe jedoch, Sie vielleicht noch früher in Berlin \DWPage{II}{404}zu sehen. Ihres Auftrages wegen \scn{Riemann}, dessen jetzigen Aufenthalt ich nicht sicher kenne --- er war längere Zeit in Harzburg --- entledige ich mich dadurch, dass ich heute an \scn{Dedekind} schreibe, um durch diesen Ihr Gesuch an \scn{Riemann} gelangen zu lassen.

Empfehlen Sie mich und meine Frau Ihrer Frau Gemahlin bestens und grüssen Sie unsere Freunde \scn{Ehlert}, \scn{Kummer}, \scn{Weierstrass} und \scn{Borchardt}, falls er zurück ist, ergebenst von

\smallskip
\noindent\hfill Ihrem treu ergebenen\hspace*{4em}\mbox{}\\[0.35em]
\noindent\begin{minipage}[t]{0.46\linewidth}
\hspace*{2em}\scn{Göttingen} 4. Okt. 57.
\end{minipage}\hfill
\begin{minipage}[t]{0.46\linewidth}
\raggedleft \scn{Dirichlet.}\hspace*{2em}\mbox{}
\end{minipage}

\par\Needspace{7\baselineskip}%
\DWSection{VII. KRONECKER AN DIRICHLET.}

\noindent\hspace*{6em}Hochgeehrter Herr Professor,
\smallskip

Zuvörderst meinen herzlichsten Dank für die ungemein prompte Erfüllung meiner neulichen Bitte!~--- Inzwischen bin ich von einem sehr schweren Verluste betroffen worden --- meine Mutter ist im 59sten Jahre ihres Lebens, wenn auch an einer chronischen Krankheit, doch so plötzlich gestorben, dass, als ich vor sechs Wochen auf die erste Nachricht hin nach Liegnitz eilte, ich sie schon nicht mehr lebend antraf. Ich verweilte damals noch einige Wochen bei meinem armen Vater, und ich war selbst geistig und körperlich von dem Schlage sehr mitgenommen. Nachher kamen mancherlei leichtere Krankheiten in meiner kleinen Familie hier --- Sie können Sich also denken, dass meine Arbeiten nur sehr langsam von Statten gingen, und ich muss Sie um Nachsicht bitten.

Die kleine Notiz, die ich über meine \quotedblbase{}Ellipt. Functions-Arbeiten\textquotedblleft{} redigirt habe, erlaube ich mir Ihnen anbei zu überreichen und noch drei Exemplare zur ganz gelegentlichen Abgabe an die Herren \scn{Riemann}, \scn{Dedekind} und \scn{Stern} beizufügen. Zur Entschuldigung hätte ich dabei mehr zu sagen als der Text selbst Raum einnimmt; doch werde ich die ausführliche Ausarbeitung so bald folgen lassen, dass diese selbst Alles erklären soll. Einige kleine Nachlässigkeiten meines Briefes vom 17. Mai, welcher anbei zurückfolgt, finden sich in der gedruckten Notiz verbessert. Nur zwei Punkte sind es, über die ich im \DWPage{II}{405}Frühjahr eine wirklich irrige Meinung hatte. I. Ich hatte damals einen Beweis für die Irreductibilität der Gleichungen gemacht, von denen die Modulwerthe abhängen --- und dieser Beweis ist falsch. Ich bin zwar immer noch überzeugt, dass jene Gleichungen irreductibel sind, aber da ich es noch nicht beweisen kann, musste ich einstweilen den darauf gegründeten Schluss auf den Irregularitätsexponenten aufgeben. Dieser Schluss würde --- so lange jene Irreductibilität noch nicht feststeht --- nur in einer alternativen Form gemacht werden können, die weder schön noch einfach genug ist, um in die beiliegende Notiz mit aufgenommen zu werden.~--- II. Ich hatte ferner im Frühjahr die irrige Meinung mit dem qu. Gebiete mathematischer Untersuchung gewissermaassen fertig zu sein, während sich mir jetzt noch eine Fülle neuen und reichen Materials bietet. Indessen werde ich dieses Mal gegen meine Gewohnheit und Neigung doch an die Veröffentlichung gehen, \emph{ehe} ich die Sache \emph{ganz} durchgearbeitet habe; ich werde in zwei Theilen meiner Arbeit die Auflösbarkeit jener Gleichungen und die Anwendung derselben auf die Theorie der quadratischen Formen negativer Determinante geben, die weiteren Anwendungen aber namentlich auf die Composition der Formen wahrscheinlich noch verschieben.~--- Ich hoffe Sie werden diese Genügsamkeit Ihres armen Schülers billigen --- denn ich sehe endlich ein, dass ich meinem Ideal nicht mehr nachstreben kann und darf, nämlich auch nur \emph{eine} --- wenn auch in niedrigeren Regionen sich bewegende --- doch so in sich vollendete Arbeit zu liefern, wie die Ihrigen Alle sind. Es ist einmal mein Kreuz, dass ich immer auf Gebiete geführt werde, die bessere geistige Kräfte erfordern, als mir von der Natur verliehen sind, und die mehr \emph{Zeit} in Anspruch nehmen als die ist, auf welche ich bei meinem doch eigentlich sehr unzuverlässigen Körper zu rechnen habe.~--- Bei meiner Ausarbeitung will ich \emph{nichts} aus der Theorie der quadr. Formen voraussetzen, um deutlich zu zeigen, dass sich die ellipt. Functionen das Alles selbst machen. Doch, ehe ich das auch für die \quotedblbase{}Composition\textquotedblleft{} mache, muss ich Sie, den Meister aller dieser Gebiete, durchaus selbst sprechen. Hoffentlich kommen Sie in den Weihnachtsferien hierher; wenn nicht --- so komme ich später nach Göttingen. Von \scn{Kummer}, der mit seinem Reciprocitätsgesetzbeweise sehr schön vorgeschritten ist, soll ich Ihnen die herzlichsten Grüsse ausrichten. Ihrer Frau Gemahlin, die hoffentlich glücklich dort angekommen ist, bitte ich mich selbst und meine Frau, die ihre Grippe immer noch nicht ganz verwunden hat, bestens zu empfehlen. Sie selbst endlich, geehrter Herr \DWPage{II}{406}Professor, ersuche ich, Ihr für mich über Alles schätzbares Wohlwollen auch fernerhin zu bewahren

\smallskip
\noindent\hfill Ihrem Ihnen treu und dankbar ergebenen\hspace*{2.5em}\mbox{}\\[0.35em]
\noindent\begin{minipage}[t]{0.46\linewidth}
\hspace*{2em}\scn{Berlin} 2. Decbr. 57.
\end{minipage}\hfill
\begin{minipage}[t]{0.46\linewidth}
\raggedleft \scn{Leopold Kronecker.}\hspace*{1.5em}\mbox{}
\end{minipage}

\smallskip
Grüssen Sie \scn{Riemann} und \scn{Dedekind} gefälligst herzlichst von mir

\noindent\hfill D. O.\hspace*{5em}\mbox{}

\par\Needspace{7\baselineskip}%
\DWSection{VIII. DIRICHLET AN KRONECKER.}

\DWTab{\begin{center}
\begin{tabular}{@{}l@{\qquad}l@{\qquad}l@{}}
 & Herrn Dr. \scn{Kronecker} & \\
 & \hspace*{1.5em}(aus Berlin) & z. Z. \\
 & & \hspace*{1em}in \\
frei & & Ilsenburg.
\end{tabular}
\end{center}}
\noindent\hfill Göttingen 23. Juli 58.\hspace*{1em}\mbox{}
\smallskip

Da Sie, verehrter Freund, neulich auf dem Bahnhofe zu Harzburg\footnote{\scn{Dirichlet} war im Juli bei Herrn \scn{Kronecker}, welcher den Sommer in Ilsenburg zubrachte, einige Tage zum Besuch. Auf \scn{Dirichlet}'s Rückreise nach Göttingen begleitete ihn Herr \scn{Kronecker} zu Wagen von Ilsenburg nach Harzburg.\Sig{E.~\scn{Sch}.}} den Wunsch äusserten, den Ausgangspunkt meiner Untersuchungen über den Zusammenhang zwischen den quadratischen Formen von negativer Determinante und den elliptischen Funktionen kennen zu lernen, so will ich Ihnen meine Grundformel für den speciellen Fall, wo die Determinante eine negativ genommene Primzahl $p$ von der Form $4n+3$ ist, mit zwei Worten mittheilen und so gut es, ohne mich in lange Erörterungen, zu denen mir die Musse fehlt, einzulassen, geschehen kann. Eine Andeutung dieses Zusammenhanges habe ich schon im zweiten Theile meiner Abhandlung R. s. d. a. etc. gegeben, aber die Sache ist dort durch den Umstand complicirt, dass die Zahlen bei der Darstellung ausgeschlossen werden, welche mit der Determinante einen gemeinschaftlichen Theiler haben. Hebt man diese Voraussetzung auf, so stellt sich die Formel für den erwähnten besonderen Fall und unter Anwendung der \scn{Jacobi}'schen Zeichen wie folgt:
\[
\frac{k}{\sqrt{p}} \frac{K}{\pi} \Dsum \Dleg{s}{p} \sin\operatorname{am}\, s \frac{4K}{\pi}\Sic{37}
= \Dsum q^{\frac{1}{2}(ax^2+2bxy+cy^2)} + \text{etc.}
\]

Die Summe auf der ersten Seite erstreckt sich von $s=1$ bis $s=p-1$, \DWPage{II}{407}und die Doppelsummen auf der zweiten beziehen sich auf alle Systeme $x, y$, für welche die jedesmalige quadratische Form $(a, b, c)$ (der ersten Art oder proprie primitiva) ungerade wird. Die eben ausgesprochene Bedingung liesse sich übrigens leicht entfernen, wenn man auch die Formen der zweiten Art zuziehen wollte. Jede Doppelsumme lässt sich nun, wie schon am angeführten Orte bemerkt, in eine endliche Anzahl von Produkten von je zwei einfachen Summen der Form
\[
\Dsum_{x=-\infty}^{x=\infty} q^{(\delta x+\varepsilon)^2}
\]
zerlegen, wo $\delta$ und $\varepsilon$ rationale Zahlen sind. Jede solche einfache Summe aber lässt sich, wie aus den von \scn{Jacobi} gegebenen Eigenschaften von $\varTheta$ leicht folgt, aber so viel ich weiss, bisher nirgends bemerkt worden ist, in die Form
\[
\sqrt{\frac{K}{a}}\Sic{38}\,\varphi(k)
\]
bringen, wo $\varphi(k)$ eine algebraische Funktion des zu $q$ gehörigen Moduls $k$ ist. Da nun andrerseits jeder der auf der ersten Seite vorkommenden $\sin\operatorname{am}$ ebenfalls eine algebraische Funktion von $k$ ist, so drückt die Gleich. eine Relation aus zwischen algebraischen Funktionen des flüssig bleibenden $k$. Man kann daher sagen, dass die \emph{ganze} Theorie der Formen von negativer Determinante und der durch sie darstellbaren Zahlen auf Beziehungen zwischen den Wurzeln algebraischer Gleichungen zurückkommt und sich aus diesen Beziehungen muss ableiten lassen, was ein um so bemerkenswertheres rapprochement ist, als sich bis jetzt bei Formen von positiver Determinante keine Spur eines ähnlichen Zusammenhanges findet.

Seit unserm neulichen Gespräch auf der Fahrt von Ilsenburg nach Harzburg ist es mir gelungen, die Summe $\Dsum_{s=1}^{s=n} \Dsqleg{n}{s}$, wo $[\;]$ nach \scn{Gauss} das grösste Ganze bezeichnet und die ich bisher nur mit einem Fehler der Ordnung $\sqrt{n}$ angeben konnte, bedeutend in die Enge zu treiben. Die Auffindung des hiezu dienenden Mittels, welches aller Wahrscheinlichkeit nach auch auf die folgenden Fälle anwendbar seyn wird, macht mir zwar grosses Vergnügen, kommt mir aber in sofern zu ungelegener Zeit als ich dadurch von der Vollendung der hydrodynamischen Abhandlung abgezogen werde, welche doch endlich fertig werden muss.

\DWPage{II}{408}Mit der Bitte mich Ihrer Frau Gemahlin und den andern Ilsenburger Damen so wie H. Dr.~\scn{Benzler} bestens zu empfehlen.

\smallskip
\noindent\begin{minipage}[t]{0.55\linewidth}
\hspace*{2em}Mit \scn{Borchardt} wird es besser gehen, da er meine Frau in Charlottenburg zu besuchen die Absicht hatte.
\end{minipage}\hfill
\begin{minipage}[t]{0.40\linewidth}
\vspace*{0.4em}
Ihr treu ergebener\\[0.35em]
\hspace*{3em}\scn{Dirichlet.}
\end{minipage}

\par\Needspace{7\baselineskip}%
\DWSection{IX. DIRICHLET AN KRONECKER.}

\noindent\hfill Göttingen 31. 7. 58.\hspace*{1em}\mbox{}
\smallskip

Seit ich Ihnen, verehrter Freund, gestern vor acht Tagen geschrieben habe, habe ich von meiner Frau einen Brief aus Preussen erhalten, aus welchem hervorzugehen \emph{scheint}, dass sie \scn{Borchardt}, welcher sie in Charlottenburg zu besuchen die Absicht geäussert hatte, nicht gesehen hat. Ich muss daher fürchten, dass sich der Zustand unsres Freundes neuerdings verschlimmert hat und bitte Sie desshalb mir mit zwei Worten zu sagen, was Sie aus Berlin über ihn erfahren haben. Ein gestern von \scn{Heine} eingelaufener Brief erwähnt mit keiner Silbe, dass Sie ihn in den Harz citirt hätten; es wird nun wohl ganz unterbleiben, da Ihre Abreise nach Helgoland nach dem, was Sie mir neulich sagten, vor der Thür seyn muss.

Mit meinen besten Empfehlungen für Ihre Frau Gemahlin

\smallskip
\noindent\hfill Ihr ergebenster\hspace*{4em}\mbox{}\\[0.35em]
\mbox{}\hfill \scn{Dirichlet.}\hspace*{2em}\mbox{}

\par\Needspace{7\baselineskip}%
\DWSection{X. KRONECKER AN DIRICHLET.}

\noindent\hfill Ilsenburg Sonntag 1. August 58.\hspace*{1em}\mbox{}
\smallskip

Hochgeehrter Herr Professor. Ich empfange so eben ihr\Sic{39} gestriges Schreiben und beeile mich Ihnen über unsern Freund \scn{Borchardt} Nachricht zu geben, mit dem ich heut vor acht Tagen in Braunschweig zusammen war. Wie das gekommen, ohne dass ich die mit Ihnen getroffene Verabredung erfüllen konnte, darüber muss ich Ihnen mit ein paar Worten Aufschluss geben. Das ziemlich andauernd schöne Wetter am Montag nach Ihrer Abreise von hier trieb mich nämlich zur Ausführung meines Planes einen mehrtägigen Ausflug nach dem Brocken und dem Unterharz zu unternehmen. Durch Wetter- \DWPage{II}{409}und andere Störungen verlängerte sich meine Abwesenheit von hier bis Sonnabend vor acht Tagen. Ich hatte inzwischen nicht an \scn{Borchardt} noch an \scn{Heine} geschrieben, da ich nach der früheren \scn{Kummer}schen Mittheilung über \scn{Borchardt}'s Befinden dessen Abreise als noch weit hinausgeschoben betrachtete. Zu meinem Erstaunen fand ich nun aber bei meiner Rückkunft hierher am Sonnabend \scn{Borchardt}'s Nachricht vor, dass er Sonntag Mittag in Braunschweig eintreffen würde. Es war nun rein unmöglich, Ihnen noch rechtzeitig davon Mittheilung zu machen, zumal ich wusste, dass Sie Montag wieder Vorlesungen halten und also selbst ein längeres Warten \scn{Borchardt}'s in Braunschweig nichts genützt haben würde. Ich reiste also Sonntag allein hinüber und war mit \scn{Borchardt} von 1 bis 8 Uhr zusammen. Er hat es natürlich sehr bedauert, um Ihren --- vielleicht auch um \scn{Heine}'s Besuch --- durch Umstände gekommen zu sein, deren Abwendung zum Theil vielleicht in meiner Gewalt war. Indessen, geehrter Herr Professor, Sie haben jetzt alle Data, um selbst das Verdict über mich auszusprechen. Soviel über meine etwaigen Entschuldigungsgründe; was \scn{Borchardt} anlangt, so fand ich ihn freilich sehr schwach und angegriffen, indessen hoffe ich doch, dass er die Reise nach der Insel Wight, die er in kurzen Tagereisen und in Begleitung eines gewandten Dieners machte, glücklich vollendet haben wird. Er denkt auf der Insel Wight auch seine Cousine \scn{Hellborn}, jetzt verheirathete \scn{Sussmann}, mit ihrem Manne zu treffen, so dass er also sich dort um so weniger verlassen fühlen wird. \scn{Borchardt} hatte, wie ich vor einigen Tagen von Berlin hörte, vor einigen Wochen erst wieder einen kleinen Anfall gehabt, und seitdem datirt sich die eigentliche Besserung, während bis dahin die Krankheit mehr schleichend verlaufen war, aber auch gar nicht recht weichen wollte.~--- \scn{Borchardt} gedenkt an 5 Wochen in England zu verweilen und, wenn es ihm alsdann gut geht, noch auf einige Zeit nach Sorrent zu gehen. Freilich liegen die beiden Seeküsten etwas weit auseinander --- aber Dampfwagen und Dampfschiffe laufen ja schnell. \scn{Borchardt}'s Adresse von der Insel Wight werde ich erst in Helgoland erfahren, wohin ich übermorgen mit meinem Sohne \scn{Ernst} abzureisen gedenke, und wohin mir vielleicht (einem gestrigen Berliner Briefe nach zu schliessen) \scn{Weierstrass} und \scn{Kummer} folgen werden.

Nach allen diesen Personalien komme ich nun dazu, Ihnen für Ihren freundlichen Brief vom 23sten Juli aufs Herzlichste zu danken und Ihnen zu sagen, wie sehr ich mich durch diese prompte Mittheilung geschmeichelt fühle \DWPage{II}{410}und noch mehr, wie ungemein mich der Inhalt jenes Schreibens interessirt hat; dass Sie in der Bestimmung von $\Dsum \Dsqleg{n}{s}$ so vorgeschritten sind, ist doch eigentlich so prächtig, dass keinerlei Rücksicht Ihre Freude daran beeinträchtigen darf. Auch wird Sie gewiss kein Bedenken von der weiteren Verfolgung der bezüglichen Untersuchungen abhalten, denn die Macht des Reizes derselben ist zu gross. Endlich aber wird es Ihrem umfassenden Geiste gewiss nicht schwer, die Ausarbeitung fertiger Untersuchungen selbst bei Arbeiten auf ganz andern Gebieten nebenher gehen zu lassen. Das ist eben der Vorzug unsrer grossen Männer, dass sie nicht nur die Fülle der Gedanken \emph{haben}, sondern dass diese ihnen auch kein Hinderniss ist für deren Ausbeutung.~--- Ihre schönen Mittheilungen über die ellipt. Functionen werde ich mir gleich nach meiner Rückkunft nach Berlin ordentlich zu Nutze machen. Ich werde mir die von Ihnen angedeutete Umformung von $\Dsum q^{\frac{1}{2}(ax^2+2bxy+cy^2)}$ in Produkte von je zwei einfachen Summen $\Dsum q^{(\delta x+\varepsilon)^2}$ zu verschaffen und namentlich die rationalen Zahlen $\delta$ und $\varepsilon$ zu bestimmen suchen. Diese hängen \emph{direct} wahrscheinlich von den Coëfficienten der Formen ab, wenigstens so dass --- während die linke Seite Ihrer Hauptgleichung offenbar algebraische von der Modulargleichung $p$ter Ordnung abhängige Functionen enthält --- auf der rechten Seite algebraische Functionen vorkommen werden, welche aus Modulargleichungen andrer Ordnungen entstehen. Solche Beziehungen sind mir aber algebraisch vom höchsten Interesse --- man kennt zwar schon dergleichen, aber die aus Ihrer Gleichung resultirenden sind sicher ganz verschieden von den bereits bekannten. Auch die zahlentheoretischen Folgerungen aus Ihrer Gleichung müssen ganz verschieden sein von denjenigen, die \emph{ich} aus der Theorie der ellipt. Functionen gezogen habe. Aber ich glaube, dass Ihre Gleichung auch dann noch interessante Ergebnisse liefern wird, wenn man darin dem Modul $k$ einen derjenigen speciellen Zahlenwerthe giebt, die ich besonders untersucht habe. Alle meine diessfällsigen Ideen und Absichten sind natürlich noch sehr unbestimmt --- denn Ilsenburg ist kein gutes Klima für mathematische Studien --- aber von Berlin aus hoffe ich Ihnen den Dank für Ihre schätzbaren Mittheilungen zu bethätigen. Meine liebe Frau lässt sich Ihnen angelegentlichst empfehlen, und ich selbst bitte Sie mir Ihre überaus werthe Freundschaft zu bewahren.

\smallskip
\noindent\hfill Ihr treu ergebener\hspace*{5em}\mbox{}\\[0.35em]
\mbox{}\hfill \scn{Kronecker.}\hspace*{3em}\mbox{}

\DWPage{II}{411}Beste Grüsse Ihrem Sohn \scn{Ernst} und meine besten Empfehlungen Ihrer Frau Mutter, so wie den Herrn \scn{Weber}, \scn{Listing} und \scn{Riemann}. Ich bitte Sie noch von meinen Ihnen mitgetheilten Ideen über die Algebra der Zukunft, namentlich über die Benutzung der \scn{Jacobi}schen linearen Gleichungen für $\sqrt{M}$ nichts Anderen mitzutheilen. Ich möchte erst selbst sehen, ob meine Speculationen Erfolg haben.

\smallskip
\noindent\hfill D. O.\hspace*{6em}\mbox{}

\DWRule

\DWHyph{german}%
\DWItemTitle{38_humboldt}{XXXVIII}{412}{AUSZUG AUS DEM BRIEFWECHSEL ZWISCHEN ALEXANDER VON HUMBOLDT UND G.~LEJEUNE DIRICHLET.}{}{Auszug aus dem Briefwechsel zwischen Alexander von Humboldt und G. Lejeune Dirichlet}%
{\small\indent Aus einigen Briefen \scn{A.~von Humboldt}'s an \scn{G.~Lejeune Dirichlet} geht hervor, dass der letztere Beiträge zum Kosmos geliefert hat. So heisst es in einem Briefe \scn{Humboldt}'s, welcher kurz vor der Drucklegung des zweiten Bandes, also um das Jahr 1847 geschrieben sein muss:\par}\smallskip

\DWHyph{french}%
\quotedblbase{}Je Vous écris ces lignes au milieu de bien d'oiseuses et futiles agitations; mais ce serait un manque de sensibilité et de reconnaissance de ma part, que de ne pas Vous exprimer, mon cher et respectable ami, combien je suis touché du sacrifice de temps que Vous avez dû faire pour répondre à ma prière. Vous m'avez satisfait et parfaitement satisfait à ce qui pouvait seul entrer dans la composition de mon Précis historique. Vous l'avez fait avec cette mesure et cette précision dans l'expression des idées qui caractérise à un si haut degré tout ce qui sort de Votre plume. Je ne Vous nomme pas, ce serait Vous rendre \quotedblbase{}le Ministre responsable\textquotedblleft{}, mais j'ai guillemeté les passages, ce qui indique, comme je l'ai dit p.~XIV de la préface, que la phrase est empruntée à un de mes amis. Comme Vous êtes moins indophile que moi, par devoir de parenté, Vous nourrissez l'espoir malin qu'un jour on découvrira quelque fragment de Diophante, qui nous donnera ce que jusqu'\,ici on ne trouve que chez les Indiens. J'espère que cette malice ne Vous réussira pas, et si je savais autant de Mathématiques que j'en ignore, je mettrais aussi dans la balance des probabilités le caractère particulier d'analyse, le goût de terroir des algébristes indiens, poètes métriques et coloristes par symboles. Que ces phrases ne Vous fassent pas craindre que j'aie ajouté à la phrase sacramentale. Je m'en suis bien gardé.\textquotedblleft{}

\DWHyph{german}%
\medskip
{\small\DWPage{II}{413}Dieser Brief scheint sich auf die folgende Stelle im Kosmos (Bd.~II S.~262) zu beziehen:

\quotedblbase{}In den algebraischen Werken der Inder findet sich die allgemeine Lösung der unbestimmten Gleichungen des ersten Grades und eine weiter ausgebildete Behandlung derer des zweiten als in den auf uns gekommenen Schriften der Alexandriner; es unterliegt daher keinem Zweifel, dass, wären die Werke der Inder zwei Jahrhunderte früher und nicht erst in unseren Tagen den Europäern bekannt geworden, sie auf die Entwickelung der modernen Analysis fördernd hätten einwirken müssen.\textquotedblleft{}\par}

\par\Needspace{7\baselineskip}%
\DWSection{A.~VON HUMBOLDT AN G.~LEJEUNE DIRICHLET.}
\indent Hier, mein theurer Freund und College, ist meine Ihnen längst angekündigte Frage wegen der Benennung der Wochentage durch Anwendung periodischer Reihen. Die Alten (so im Somnium Scipionis, so in einer berühmten Stelle des \scn{Dio Cassius}, \scn{Ideler} Bd.~I. p.~179.) rechneten die Planeten folgendermaassen.
\DWTab{\begin{center}
\begin{tabular}{ll}
Saturn & \DWSaturn\\
Jupiter & \DWJupiter\\
Mars & \DWMars\\
Sonne & \DWSun\\
Venus & \DWVenus\\
Mercur & \DWMercury\\
Mond & \DWMoon
\end{tabular}
\end{center}}

Die Juden liessen aber die planetarische Benennung der 7\,tägigen Woche also folgen:
\DWTab{\begin{center}
\begin{tabular}{llll}
Sabbath, & Sonnabend, & Dies Saturni & \DWSaturn\\
         & Sonntag,   & Dies Solis   & \DWSun\\
         & Montag,    & Dies Lunae   & \DWMoon\\
         & Dienstag,  & Dies Martis  & \DWMars\\
         & Mittwoch,  & Dies Mercurii & \DWMercury\\
         & Donnerstag,& Dies Jovis   & \DWJupiter\\
         & Freitag,   & Dies Veneris & \DWVenus
\end{tabular}
\end{center}}

Es giebt 2 verbreitete Lösungen des Problems, wie die letzte Reihe aus der ersten entsteht.

a) nach Erklärung des \scn{Dio Cassius}, indem man die Stunden des Tages und der Nacht von der ersten Tagesstunde zu zählen anfängt, diese erste dem Saturn, die zweite dem Jupiter, die dritte dem Mars weiht, so wird die letzte der 24 Stunden Mars sein, und die erste des auf den Sabbath folgenden Tages \DWPage{II}{414}Sonntag sein, auf \DWSun\ fallen; der dritte Tag fängt mit einer von \DWMoon\ beherrschten Stunde an .\,.\,. \scn{Ideler} I. p.~179.

b) nach \scn{Letronne} wird das Problem dadurch gelöst, dass in dem Zodiacus durch excentrische Kreise (z.~B. in dem römischen Zodiacus von \scn{Bianchini}, über den ich vor 30 Jahren viel geschrieben, weil er in der späteren Caesarenzeit griechische Thierkreiszeichen mit tartarisch-kirgisischen verband) 12 Zeichen unterhalb 36 Dekanen stehen. Die 36 Dekane, deren je drei auf ein Zeichen gehen, sind benannt nach Planeten in der Reihenfolge der ersten Tabelle. Werfen Sie einen Blick auf \scn{Clerac}\Sic{40}, Musée de Sculpture p.~832, so finden Sie, dass da der Planet, welcher der erste im Zeichen ist, den Wochentag benennt:
\DWTab{\begin{center}
\begin{tabular}{lccc}
Leo & \DWSaturn & \DWJupiter & \DWMars\\
Virgo & \DWSun & \DWVenus & \DWMercury\\
Libra & \DWMoon & \DWSaturn & \DWJupiter\\
Scorpio & \DWMars & \DWSun & \DWVenus\\
\multicolumn{1}{c}{.} & . & . & .
\end{tabular}
\end{center}}

Die Wochentage heissen also
\DWTab{\begin{center}
\DWSaturn\enspace \DWSun\enspace \DWMoon\enspace \DWMars\qquad .\quad .\quad .
\end{center}}

Meine Frage ist nun: wie kann ich kurz und arithmetisch zeigen, dass der Weg der periodischen Reihe 7 und 24 eben dahin führt, als dieselbe periodische Reihe zu je drei in 12 verteilt.

Auf diese Frage lasse ich eine andere folgen, die mich weniger interessirt. Das einfältige Gesetz der Planetenabstände von \scn{Titius} (oft fälschlich von \scn{Bode} genannt) heisst:
\[
  4.\quad 4+3.\quad 4+6.\quad 4+12.\quad 4+24.\quad 4+48.
\]
Das ist, wenn Entfernung des Saturn zur Sonne 100 ist
\DWTab{\begin{center}
\begin{tabular}{@{}lcccccc@{}}
von & Mercur & Venus & Erde & Mars & kleine Planeten & Jupiter\\[3pt]
    & $\dfrac{4}{100}$ & $\dfrac{7}{100}$ & $\dfrac{10}{100}$ & $\dfrac{16}{100}$ & $\dfrac{28}{100}$ & $\dfrac{52}{100}$
\end{tabular}
\end{center}}
\noindent \scn{Gauss} hat schon gesagt, dass es eine tolle Reihe ist, die mit 4 anfängt, da Mercur nicht 4, sondern $4 + \frac{1}{2}\Sic{41} = 5\frac{1}{2}$ sein sollte. \scn{Mädler} nun nennt dies empirische Gesetz eine \emph{geometrische} Progression, \scn{Bode} nennt es ein \emph{harmonisches}. Es ist gewiss weder eines noch das andere. Es hat dem Prof.~\scn{Titius} dunkel die Idee der Verdoppelung von Mercur an, nicht von der Sonne an, vorgeschwebt: $3.\;\; 6.\;\; 12.\;\; 24.\,.\,.$ und durch Tappen hat er für Mercur die constante Quan\DWPage{II}{415}tität 4 gefunden, welche die geometrische Progression verunstaltend zu jedem Gliede der Reihe addirt, die wirklichen Abstände annähernd giebt. Ist das richtig? Heisst nicht eine harmonische Progression eine solche, in der das erste Glied sich zum dritten verhält wie die Differenz des ersten und zweiten Gliedes sich zur Differenz des zweiten und dritten Gliedes verhält.
\begin{gather*}
  a.\quad b.\quad c.\quad d\\*
  a : c = b - a : c - b
\end{gather*}
Wo ist denn etwas in der Reihe von \scn{Titius}
\[
  4.\quad 7.\quad 10.\quad 16.\quad .\quad .
\]
zu finden, wie \scn{Bode} will? $4 : 10 = 3 : 3$. Unsinn.

Lächeln Sie nicht zu sehr über mein weniges Wissen! Wegen der dunkeln Idee der Verdoppelung erinnere ich an die wirklichen Abstände der Planeten von der Sonne.
\DWTab{\begin{center}
\begin{tabular}{rl}
Mercur & 8 Millionen geogr.\ Meilen\\
Venus & 15\\
Erde & 20,6!!\\
Mars & 31,5\\
kleine Planeten & 56\\
Jupiter & 107,5 bene\\
Saturn & 197 bene\\
Uranus & 396 bene\\
Neptun & 620,8 schlecht.
\end{tabular}
\end{center}}
\par\smallskip\noindent\hfill Mit inniger Freundschaft\hspace*{5em}\null
\par\smallskip\noindent Berlin Sonntag Nacht $2^{\mathrm{h}}\frac{3}{4}$\hfill\scn{A.~v.~Humboldt.}

\par\Needspace{20\baselineskip}%
\DWSection{G.~LEJEUNE DIRICHLET AN A.~VON HUMBOLDT.}
\indent Nach zwei der drei über den Ursprung der planetarischen Wochentagsbenennungen aufgestellten Hypothesen sind diese dadurch entstanden, dass man in der aus der Planetenreihe
\DWTab{\begin{center}
\begin{tabular}{p{4.6em}l}
Saturn & $a$\\
Jupiter & $b$\\
Mars & $c$
\end{tabular}
\end{center}}
\DWPage{II}{416}%
\DWTab{\begin{center}
\vspace{-1.1em}\begin{tabular}{p{4.6em}l}
Sonne & $d$\\
Venus & $e$\\
Mercur & $f$\\
Mond & $g$
\end{tabular}
\end{center}}
gebildeten periodischen Reihe
\begin{flalign*}
  &\quad\text{(1.)} & a\;b\;c\;d\;e\;f\;g,\quad a\;b\;c\enspace\text{etc.} & &
\end{flalign*}
immer ein Glied genommen und dann zwei übersprungen hat, was die neue periodische Reihe
\begin{flalign*}
  &\quad\text{(2.)} & a\;d\;g\;c\;f\;b\;e,\quad a\;d\enspace\text{etc.} & &
\end{flalign*}
ergiebt, sei es nun, dass dieses Ueberspringen von 2 Gliedern nach \scn{Dio Cassius}' erster Erklärung aus der Anwendung der Quarte hervorgegangen sei oder dass man von der obigen ersten Reihe, wie \scn{Letronne} meint, immer je drei folgende Glieder in ein Zeichen des Zodiacus eingeschrieben und nur das erste als Wochentagsbenennung gebraucht hat. Nach der dritten Hypothese (der zweiten Erklärungsweise des \scn{Dio Cassius}) heissen die auf einanderfolgenden Wochentage nach den Planeten, welche die erste Tagesstunde beherrschen, so dass also immer 23 Glieder zu überspringen sind. Da es nun bei einer periodischen Reihe wie (1.) offenbar gleichgültig ist, ob man eine gewisse Gliederzahl oder diese Zahl um irgend ein Multiplum der Gliederzahl der Periode (hier 7) vermehrt überspringt, so muss das Ueberspringen von $23$ ($= 3 \cdot 7 + 2$) genau dasselbe Resultat wie das von 2 geben, d.~h. es muss wie oben die Reihe (2.) kommen.

Hinsichtlich der Behauptung von \scn{Bode}, dass die Reihe von \scn{Titius} eine harmonische sei, weiss ich nichts anderes zu sagen, als dass mir die Benennung harmonische Progression in keiner andern Bedeutung als der von Ew.~Excellenz angegebenen bekannt ist und dass sich auch bei \scn{Klügel} nichts anderes findet.
\par\smallskip\noindent\xleaders\hbox to 2.2em{\hss---\hss}\hfill\null\par\smallskip
\noindent\hfill Ew.~Excellenz\hspace*{7em}\null
\par\noindent\hfill ergebenster\hspace*{4.5em}\null
\par\smallskip\noindent\hspace*{2em}Mittwoch 26.~Mai 51.\Sic{42}\hfill\scn{Dirichlet.}

\medskip
{\small Die Bemerkungen, welche sich auf die Benennung der Wochentage beziehen, sind von \scn{Humboldt} im Kosmos, wo er diese Frage einer Discussion unterzieht, benutzt worden. Im dritten Bande des Kosmos findet sich auf den Seiten 474 u.~ff. ein fast wörtlicher Abdruck der beiden vorhergehenden Briefe.

In dem folgenden Briefe \scn{A.~von Humboldt}'s benachrichtigt er \scn{Dirichlet} davon, dass er seine Mittheilungen benutzt habe.\par}

\par\Needspace{7\baselineskip}%
\DWSection{\textnormal{\DWPage{II}{417}}A.~VON HUMBOLDT AN G.~LEJEUNE DIRICHLET.}
\begin{center}
Mon cher ami!
\end{center}

\DWHyph{french}%
Je suis très pressé de renvoyer une épreuve à Stuttgart pour terminer ce malheureux $3^{\text{ième}}$ vol.\ tout astronomique. Daignez jeter à la hâte les yeux sur pages 10 et 11\footnote{\DWHyph{german}Die Angabe der Seitenzahl bezieht sich wahrscheinlich auf das Manuscript des Kosmos.\Sig{F.}} pour voir, si j'ai bien saisi Votre éclaircissement de la concordance des deux méthodes, de celle des heures planétaires avec la méthode des 36 Décans. Si Vous ordonnez des changements, donnez les moi en allemand et renvoyez le tout avec la note de Votre écriture.

\DWRule

\DWHyph{german}%
\DWItemTitle{39_dedekind_note}{XXXIX}{418}{BEMERKUNG ZU DIRICHLET'S WERKEN Bd.~I. S.~348. Z.~7.}{Von Herrn R.~Dedekind.}{Bemerkung zu Dirichlet's Werken Bd. I S. 348 Z. 7 (R. Dedekind)}%
\indent Ist die Primzahl $p \equiv 5 \Dmod{8}$, so sind die beiden Zahlen $h$ und $k$, welche der Gleichung
\[
  h^2 - pk^2 = -4
\]
genügen, nicht immer ungerade, wie hier behauptet wird, sondern sie können auch beide gerade sein; der letztere Fall tritt zuerst für $p = 37$ ein, wo $h = -12$, $k = 2$ wird. Die Methode, die \scn{Pell}sche Gleichung mittelst der Kreistheilung zu lösen, ist aus den Untersuchungen über die arithmetische Reihe und über die Klassenanzahl der binären quadratischen Formen von positiver Determinante hervorgegangen, und jene Behauptung würde in der Abhandlung \emph{Recherches sur diverses applications de l'analyse infinitésimale à la théorie des nombres} ihre Berichtigung von selbst gefunden haben, wenn \scn{Dirichlet} dort auf die Betrachtung der einzelnen Fälle zurückgekommen wäre. Die im Winter 1856--1857 in Göttingen von ihm gehaltene Vorlesung brach ebenfalls vor Erledigung dieses Punktes ab, und erst bei der Ausarbeitung derselben zum Zweck ihrer Veröffentlichung bemerkte ich den genannten Irrthum.

Bedeuten $T$, $U$, $T'$, $U'$, $T''$, $U''$ die kleinsten natürlichen Zahlen, welche den Gleichungen
\[
  T^2 - pU^2 = 1, \qquad T'^2 - pU'^2 = 4, \qquad T''^2 - pU''^2 = -4
\]
genügen, und setzt man die Fundamentaleinheit
\[
  \frac{T'' + U''\sqrt{p}}{2} = \varepsilon,
\]
so leuchtet ohne Weiteres ein, dass
\[
  \frac{T' + U'\sqrt{p}}{2} = \varepsilon^2, \qquad T' \equiv U' \equiv T'' \equiv U'' \Dmod{2}
\]
\DWPage{II}{419}ist. Setzt man ferner
\[
  T + U\sqrt{p} = \varepsilon^{2m},
\]
so zeigt \scn{Dirichlet} (Bd.~1. S.~470--471), dass $m = 1$ oder $= 3$ ist, je nachdem die Zahlen $T'$, $U'$ (also auch $T''$, $U''$) gerade oder ungerade sind, und wenn $n$ und $n'$ die (dort mit $h$ und $h'$ bezeichneten) Klassenanzahlen der zu der Determinante $p$ gehörenden Formen erster und zweiter Art bedeuten, so ergiebt sich zugleich
\[
  mn = 3n'.
\]

Zufolge \S.~11 derselben Abhandlung (Bd.~I. S.~495, wo $P = p$, $Y_1 = g = pk$, $Z_1 = -h$ zu setzen ist) wird die Klassenanzahl $n$ durch die Gleichung
\[
  (T + U\sqrt{p})^n = \left(\frac{-h + k\sqrt{p}}{2}\right)^6
\]
bestimmt, und da die Zahlen $-h$ und $k$ immer positiv sind (Bd.~I. S.~371--372), so folgt hieraus
\[
  \frac{-h + k\sqrt{p}}{2} = \varepsilon^{n'}.
\]

Die Zahlen $h$, $k$ werden daher gewiss \emph{gerade} sein, wenn die Zahlen $T''$, $U''$, also auch $T'$, $U'$ gerade sind, d.~h. wenn $m = 1$, also $n = 3n'$ ist, und in den \emph{Disquisitiones Arithmeticae} (Art.~256. VI) --- welche Stelle \scn{Dirichlet} am Schlusse von \S.~8 (Bd.~I. S.~473) zur Vergleichung citirt --- bemerkt \scn{Gauss}, dass dieser Fall $n = 3n'$ für die Primzahlen $p = 37$, $101$, $197$, $269$, $349$, $373$, $389$, $557$ (und für keine andere Primzahl unterhalb $600$) eintritt. In der That findet man z.~B.
\begin{align*}
  -h &= 12, & k &= 2, & n' &= 1, & n &= 3 \quad\text{für } p = 37\\*
  -h &= 20, & k &= 2, & n' &= 1, & n &= 3 \quad\text{für } p = 101.
\end{align*}

Aus der obigen Gleichung für die Klassenanzahl $n$ ergiebt sich unmittelbar das allgemeine Kennzeichen, dass \emph{die Zahlen $h$, $k$ stets und nur dann gerade sind, wenn $n$ durch $3$ theilbar ist}. Dies geschieht, wie eben besprochen, gewiss im Falle $m = 1$, weil dann $n = 3n'$ ist; dasselbe kann aber auch in dem anderen Falle $m = 3$, $n = n'$ geschehen, obgleich die Zahlen $T'$, $U'$, $T''$, $U''$ ungerade sind, und die kleinste Primzahl $p$, für welche diese Erscheinung eintritt, ist $229$; die äusserst mühselige Berechnung der Funktionen $Y$, $Z$ giebt
\[
  -h = 3420, \quad k = 226 \quad\text{für } p = 229;
\]
\DWPage{II}{420}zu demselben Resultate gelangt man auf viel kürzerem Wege durch die Aufstellung der reducirten Formen, woraus sich
\[
  T'' = 15, \quad U'' = 1, \quad n = n' = 3
\]
ergiebt.
\par\smallskip\noindent\hfill\scn{R.~Dedekind.}

\DWRule

\DWHyph{german}%
\DWItemInline{40_weber}{XXXX}{420}{BEMERKUNG DES HERRN HEINRICH WEBER.}{}{Bemerkung des Herrn Heinrich Weber}%
\indent \scn{Kirchhoff} hat in einem anfangs der siebenziger Jahre in Heidelberg geführten Gespräche dem Unterzeichneten erzählt, dass \scn{Dirichlet}, wie er aus dessen eigenem Munde wisse, im Besitze der Lösung des Problems gewesen sei, die Vertheilung der statischen Electricität auf der Oberfläche eines leitenden Würfels zu bestimmen, und dass auch dies für uns, wie so vieles andere, verloren sei. Näheres darüber hat sich nicht ermitteln lassen.
\par\smallskip\noindent\hspace*{2em}Strassburg, März 1897.
\par\smallskip\noindent\hfill\scn{H.~Weber.}\par

\DWHyph{german}%
\DWItemTitle{41_translations}{XXXXI}{421}{VERZEICHNISS DER UEBERSETZUNGEN DIRICHLET'SCHER ABHANDLUNGEN, DIE NICHT IN DIE GESAMMELTEN WERKE AUFGENOMMEN WORDEN SIND.}{}{Verzeichniss nicht aufgenommener Uebersetzungen}%
\begingroup
\parskip=2.5pt%

\DWHyph{french}%
\addvspace{6pt}{\noindent\leftskip=3.2em\llap{I.\enspace}Démonstration de cette proposition: Toute progression arithmétique, dont le premier terme et la raison sont des entiers sans diviseur commun, contient une infinité de nombres premiers.\par}
\nobreak{\leftskip=4.4em\small\noindent \scn{Liouville}, Journal de Mathématiques, Sér.~I, Tome~IV, p.~393--422 (Uebersetzung von \scn{Terquem}).\par}
\nobreak{\leftskip=4.4em\small\noindent Bd.~I, S.~313--342 dieser Ausgabe von \scn{G.~Lejeune Dirichlet}'s Werken.\par}

\DWHyph{german}%
\addvspace{6pt}{\noindent\leftskip=3.2em\llap{II.\enspace}Recherches sur la théorie des nombres complexes.\par}
\nobreak{\leftskip=4.4em\small\noindent \scn{Liouville}, Journal de Mathématiques, Sér.~I, Tome~IX, p.~245--269. (Uebersetzung von \scn{Faye}).\par}
\nobreak{\leftskip=4.4em\small\noindent Bd.~I, S.~509--532 dieser Ausgabe von \scn{G.~Lejeune Dirichlet}'s Werken.\par}

\DWHyph{french}%
\addvspace{6pt}{\noindent\leftskip=3.2em\llap{III.\enspace}Note sur la stabilité de l'équilibre.\par}
\nobreak{\leftskip=4.4em\small\noindent \scn{Liouville}, Journal de Mathématiques, Sér.~I, Tome~XII, p.~474--478 (Uebersetzung von \scn{Kopp}).\par}
\nobreak{\leftskip=4.4em\small\noindent \DWHistTo{01_stability}{Bd.~II, S.~3--8} dieser Ausgabe von \scn{G.~Lejeune Dirichlet}'s Werken.\par}

\addvspace{6pt}{\noindent\leftskip=3.2em\llap{IV.\enspace}Sur la réduction des formes quadratiques à trois indéterminées entières.\par}
\nobreak{\leftskip=4.4em\small\noindent \scn{Liouville}, Journal de Mathématiques, Sér.~II, Tome~IV, p.~209--232 (Ohne Angabe des Uebersetzers).\par}
\nobreak{\leftskip=4.4em\small\noindent \DWHistTo{05_ternary_crelle}{Bd.~II, S.~27--48} dieser Ausgabe von \scn{G.~Lejeune Dirichlet}'s Werken.\par}

\addvspace{6pt}{\noindent\leftskip=3.2em\llap{V.\enspace}Sur la détermination des valeurs moyennes dans la théorie des nombres.\par}
\nobreak{\leftskip=4.4em\small\noindent \scn{Liouville}, Journal de Mathématiques, Sér.~II, Tome~I, p.~353--370. (Uebersetzung von \scn{Hoüel}).\par}
\nobreak{\leftskip=4.4em\small\noindent \DWHistTo{06_mean_values}{Bd.~II, S.~49--66} dieser Ausgabe von \scn{G.~Lejeune Dirichlet}'s Werken.\par}

\addvspace{6pt}{\noindent\leftskip=3.2em\llap{VI.\enspace}Sur une nouvelle formule pour la détermination de la densité d'une couche sphérique infiniment mince, quand la valeur du potentiel de cette couche est donnée en chaque point de la surface.\par}
\nobreak{\leftskip=4.4em\small\noindent \scn{Liouville}, Journal de Mathématiques, Sér.~II, Tome~II, p.~57--80 (Uebersetzung von \scn{Hoüel}).\par}
\nobreak{\leftskip=4.4em\small\noindent \DWHistTo{07_spherical_shell}{Bd.~II, S.~67--88} dieser Ausgabe von \scn{G.~Lejeune Dirichlet}'s Werken.\par}

\addvspace{6pt}{\noindent\leftskip=3.2em\llap{VII.\enspace}Sur la possibilité de la décomposition des nombres en trois carrés.\par}
\nobreak{\leftskip=4.4em\small\noindent \scn{Liouville}, Journal de Mathématiques, Sér.~II, Tome~IV, p.~233--240. (Uebersetzung von \scn{Hoüel}.)\par}
\nobreak{\leftskip=4.4em\small\noindent \DWHistTo{08_three_squares}{Bd.~II, S.~89--96} dieser Ausgabe von \scn{G.~Lejeune Dirichlet}'s Werken.\par}

\DWHyph{german}%
\DWPage{II}{422}%

\DWHyph{french}%
\addvspace{6pt}{\noindent\leftskip=3.2em\llap{VIII.\enspace}Sur un problème relatif à la division.\par}
\nobreak{\leftskip=4.4em\small\noindent \scn{Liouville}, Journal de Mathématiques, Sér.~II, Tome~I, p.~371--376 (Uebersetzung von \scn{Hoüel}).\par}
\nobreak{\leftskip=4.4em\small\noindent \DWHistTo{09_division}{Bd.~II, S.~97--104} dieser Ausgabe von \scn{G.~Lejeune Dirichlet}'s Werken.\par}

\addvspace{6pt}{\noindent\leftskip=3.2em\llap{IX.\enspace}De la composition des formes binaires du second degré.\par}
\nobreak{\leftskip=4.4em\small\noindent \scn{Liouville}, Journal de Mathématiques, Sér.~II, Tome~IV, p.~389--398. (Uebersetzung von \scn{Lebesgue}.)\par}
\nobreak{\leftskip=4.4em\small\noindent \DWHistTo{10_binary_forms}{Bd.~II, S.~105--114} dieser Ausgabe von \scn{G.~Lejeune Dirichlet}'s Werken.\par}

\addvspace{6pt}{\noindent\leftskip=3.2em\llap{X.\enspace}Sur la première démonstration donnée par \scn{Gauss} de la loi de réciprocité dans la théorie des résidus quadratiques.\par}
\nobreak{\leftskip=4.4em\small\noindent \scn{Liouville}, Journal de Mathématiques, Sér.~II, Tome~IV, p.~401--420 (Uebersetzung von \scn{Hoüel}.)\par}
\nobreak{\leftskip=4.4em\small\noindent \DWHistTo{12_gauss_recip}{Bd.~II, S.~121--138} dieser Ausgabe von \scn{G.~Lejeune Dirichlet}'s Werken.\par}

\DWHyph{german}%
\addvspace{6pt}{\noindent\leftskip=3.2em\llap{XI.\enspace}Éloge de \scn{Charles-Gustave-Jacob Jacobi}.\par}
\nobreak{\leftskip=4.4em\small\noindent \scn{Liouville}, Journal de Mathématiques, Sér.~II, Tome~II, p.~217--243 (Uebersetzung von \scn{Hoüel}.)\par}
\nobreak{\leftskip=4.4em\small\noindent \DWHistTo{22_jacobi_memorial}{Bd.~II, S.~225--252} dieser Ausgabe von \scn{G.~Lejeune Dirichlet}'s Werken.\par}

\DWHyph{french}%
\addvspace{6pt}{\noindent\leftskip=3.2em\llap{XII.\enspace}Sur le caractère biquadratique du nombre 2, extrait d'une lettre adressée à M.~\scn{Stern}.\par}
\nobreak{\leftskip=4.4em\small\noindent \scn{Liouville}, Journal de Mathématiques, Sér.~II, Tome~IV, p.~367--368 (Uebersetzung von \scn{Hoüel}.)\par}
\nobreak{\leftskip=4.4em\small\noindent \DWHistTo{24_biquad_zwei}{Bd.~II, S.~259--262} dieser Ausgabe von \scn{G.~Lejeune Dirichlet}'s Werken.\par}
\endgroup

\DWHyph{german}%
\DWItemTitle{42_errata_b1}{}{errata}{DRUCKFEHLER-VERZEICHNISS ZUM 1.~BANDE.}{}{Berichtigungen zum ersten Band}%
\noindent\makebox[2.8em][l]{Seite}\makebox[2.2em][r]{26} Zeile 7 von unten muss es heissen:
\[
  (dd' \pm aee')^2 - a(d'e \pm de')\Sic{43} = l^{2n},
\]
\noindent\makebox[2.8em][c]{-}\makebox[2.2em][r]{27} Zeile 6 von unten muss es heissen:
\[
  D'^2 - aE'^2 = k,
\]
\noindent\makebox[2.8em][c]{-}\makebox[2.2em][r]{289} in Formel (2) muss es heissen:
\[
  \frac{n(n-1)}{2(2n-1)} \quad\text{statt}\quad \frac{n(n-1)}{2(2n-2)}.
\]

\DWRule

\ReadEnd
\ReadBegin{23}%
\def\ThisPrefix{dirichlet-werke-II-bi-e-}%
\def\Twin{dirichlet-werke-II-bi-o-}%
\def\DWSidePrefix{dirichlet-werke-II-bi-e-}%
\def\BookName{DIRICHLET}%
\def\LangName{English}%
\def\TwinName{Original}%
\def\FrontKey{dirichlet-werke-II-bi-opening}%
\gdef\DWHeadLabel{Volume II}%
\gdef\DWContentsTarget{contents-a}%
\bookmark[dest=dirichlet-werke-II-bi-e-pgeneral-title,level=0]{Part II. English AI translation}
\DWPage{II}{general-title}%
\vspace*{0.12\textheight}
\begin{center}
  {\LARGE\bfseries G.~LEJEUNE DIRICHLET'S\par}
  \vspace{0.55em}
  {\LARGE\bfseries WORKS.\par}
  \vspace{1.4em}
  \rule{0.15\linewidth}{0.45pt}\par
  \vspace{1.4em}
  {\small EDITED AT THE INSTANCE\par}
  \vspace{0.45em}
  {\scriptsize OF THE\par}
  \vspace{0.45em}
  {\normalsize ROYAL PRUSSIAN ACADEMY OF SCIENCES.\par}
  \vspace{1.4em}
  \rule{0.15\linewidth}{0.45pt}\par
  \vspace{4.2em}
  {\normalsize IN TWO VOLUMES.\par}
  \vspace{5.5em}
  \rule{0.62\linewidth}{0.45pt}\par
  \vspace{0.9em}
  {\normalsize BERLIN.\par}
  \vspace{0.3em}
  {\footnotesize PRINTED AND PUBLISHED BY GEORG REIMER.\par}
  \vspace{0.25em}
  {\footnotesize 1897.\par}
\end{center}
\clearpage

\DWPage{II}{volume-title}%
\vspace*{0.10\textheight}
\begin{center}
  {\LARGE\bfseries G.~LEJEUNE DIRICHLET'S\par}
  \vspace{0.55em}
  {\LARGE\bfseries WORKS.\par}
  \vspace{1.2em}
  \rule{0.12\linewidth}{0.45pt}\par
  \vspace{1.2em}
  {\small EDITED AT THE INSTANCE\par}
  \vspace{0.4em}
  {\scriptsize OF THE\par}
  \vspace{0.4em}
  {\normalsize ROYAL PRUSSIAN ACADEMY OF SCIENCES\par}
  \vspace{1.1em}
  {\scriptsize BY\par}
  \vspace{0.55em}
  {\normalsize\bfseries L.~KRONECKER.\par}
  \vspace{0.9em}
  {\scriptsize CONTINUED\par}
  \vspace{0.55em}
  {\scriptsize BY\par}
  \vspace{0.55em}
  {\normalsize\bfseries L.~FUCHS.\par}
  \vspace{1.2em}
  \rule{0.12\linewidth}{0.45pt}\par
  \vspace{2.2em}
  {\normalsize\bfseries SECOND VOLUME.\par}
  \vspace{3.8em}
  \rule{0.62\linewidth}{0.45pt}\par
  \vspace{0.9em}
  {\normalsize BERLIN.\par}
  \vspace{0.3em}
  {\footnotesize PRINTED AND PUBLISHED BY GEORG REIMER.\par}
  \vspace{0.25em}
  {\footnotesize 1897.\par}
\end{center}
\clearpage

\markboth{Preface.}{Preface.}
\DWPage{II}{V}%
\begin{center}
  {\Large\scshape Preface.\par}
  \vspace{0.5em}
  \rule{0.12\linewidth}{0.45pt}\par
\end{center}
\vspace{1.0em}

The editor of the first volume of \scn{Dirichlet}'s works, who, to the sorrow of the mathematical world and his friends, was suddenly called away in the full joy of his work, had put great love and care into preparing an edition worthy of \scn{Dirichlet}'s collected writings, as every reader of the first volume of the works has already had a chance to see for themselves. It is all the more regrettable that he was not given the chance to finish the work. When the Royal Academy of Sciences entrusted me with continuing the edition, the first fifteen sheets of the second volume had already been printed, and a plan drawn up by \scn{Kronecker} was in place for printing the rest of the first part. On the whole, this plan has guided the work; the main departure is that I have included not all the translations of \scn{Dirichlet}'s papers---as the plan had called for---but only those made by \scn{Dirichlet} himself or with his participation. There is a list of the others at the end of this volume.

The plan contained only incomplete notes on what material \scn{Kronecker} wanted to see included from the writings left behind. Of the manuscripts he left, only part was in a state that still made it possible to reconstruct the contents and include them in the appendix. The rest, consisting of disconnected notes, had to be left behind as material for someone who may solve the puzzle later. The prize question on \scn{Abel}ian functions turned up too late to be included in the first part; it too has found a place \DWPage{II}{VI}in the appendix (\DWHistTo{32_preisfrage}{p.~358}). Also printed in the appendix is the correspondence between \scn{Dirichlet} and \scn{Gauss}, as well as that between \scn{Dirichlet} and \scn{Kronecker}. There was room for only the part of the correspondence between \scn{Dirichlet} and \scn{Alexander von Humboldt} that bears on mathematical questions.

The appendix ends with two remarks: one, by Mr.~\scn{Dedekind}, contains a correction to a passage in the first volume; the other, by Mr.~\scn{H.~Weber}, contains an interesting communication from \scn{G.~Kirchhoff}.

Unfortunately, the material for the second volume that \scn{Kronecker} left and that was available to me did not offer enough clues to settle fully the question \scn{Kronecker} discussed in the preface to the first volume about the difference in presentation between \scn{Dirichlet}'s two papers on the same subject printed on p.~1 and p.~21 of the first volume.

It is a pleasant duty to thank here all the gentlemen who have taken a kindly interest in the edition, especially Mr.~\scn{Hermite}, who very kindly read through the French proof sheets for the second volume as well, and likewise Messrs.~\scn{Schering}, \scn{Frobenius}, \scn{Hensel}, and \scn{Ludwig Schlesinger} for their kind help in checking the proof sheets. I have Mr.~\scn{Hettner} to thank for drawing my attention to \scn{Encke}'s communication printed on \DWHistTo{35_probability}{p.~368}. Mr.~\scn{Hirschfeld} was kind enough to look over the \emph{Draft of an academic speech} (\DWHistTo{34_akadem_rede}{p.~364}), and Mr.~\scn{M.~Cantor} the \emph{Memoir on the geometry of the Hindus} (\DWHistTo{28_hindous}{p.~345}). My son \scn{Richard} and Mr.~\scn{H.~Lemke} deserve particular credit for sorting through the manuscripts Dirichlet left that are included in the appendix. Mr.~\scn{E.~E.~Boehm} oversaw the printing with a care for which I am grateful.

Above all, though, I feel I must offer my warmest thanks to Mr.~\scn{Dedekind}, who not only carefully scrutinized the corrections to the text but was also able, thanks to his deep knowledge of \scn{Dirichlet}'s writings and his memories of his personal association with \scn{Dirichlet}, to help me choose from the manuscripts he left.

\par\nopagebreak\medskip
\noindent\begin{minipage}{\linewidth}
\hspace*{2.2em}Berlin, July 1897.\par
\vspace{0.3em}
\hfill\scn{L.~Fuchs.}
\end{minipage}\par
\Needspace{16\baselineskip}\addvspace{16pt}

\markboth{Contents.}{Contents.}
\DWPage{II}{VII}%
\begin{center}
  {\Large\scshape Contents.\par}
  \vspace{0.5em}
  \rule{0.12\linewidth}{0.45pt}\par
\end{center}
\vspace{0.4em}

\begingroup
\parskip=2.2pt%
\noindent\hfill{\scriptsize Page}\par

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{01_stability}{I.}\enspace}\DWHistTo{01_stability}{On the stability of equilibrium.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{01_stability}{3}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Extract from a paper read to the Royal Academy of Sciences on January~22, 1846. \scn{Crelle}, Journal für die reine und angewandte Mathematik, vol.~32, pp.~85--88. (1846.)\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{02_potential}{II.}\enspace}\DWHistTo{02_potential}{On a general way of verifying the expression for the potential of any mass, homogeneous or heterogeneous.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{02_potential}{9}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent \scn{Crelle}, Journal für die reine und angewandte Mathematik, vol.~32, pp.~80--84. (1846.)\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{03_surface_potential}{III.}\enspace}\DWHistTo{03_surface_potential}{On the characteristic properties of the potential of a mass spread over one or more finite surfaces.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{03_surface_potential}{17}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Bericht über die Verhandlungen der Königl.\ Preuss.\ Akademie der Wissenschaften, 1846, pp.~211--212.\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{04_ternary_report}{IV.}\enspace}\DWHistTo{04_ternary_report}{On the reduction of positive quadratic forms in three indeterminate integers.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{04_ternary_report}{21}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Bericht über die Verhandlungen der Königl.\ Preuss.\ Akademie der Wissenschaften, 1848, pp.~285--288.\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{05_ternary_crelle}{V.}\enspace}\DWHistTo{05_ternary_crelle}{On the reduction of positive quadratic forms in three indeterminate integers.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{05_ternary_crelle}{27}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Presented at the meeting of the Physical-Mathematical Class of the Academy on July~31, 1848. \scn{Crelle}, Journal für die reine und angewandte Mathematik, vol.~40, pp.~209--227. (1850.)\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{06_mean_values}{VI.}\enspace}\DWHistTo{06_mean_values}{On the determination of mean values in the theory of numbers.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{06_mean_values}{49}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Abhandlungen der Königlich Preussischen Akademie, 1849, pp.~69--83.\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{07_spherical_shell}{VII.}\enspace}\DWHistTo{07_spherical_shell}{On a new expression for finding the density of an infinitely thin spherical shell when the value of its potential is given at every point of its surface.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{07_spherical_shell}{67}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Abhandlungen der Königlich Preussischen Akademie der Wissenschaften, 1850, pp.~99--116.\par}

\DWPage{II}{VIII}%
\noindent\hfill{\scriptsize Page}\par

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{08_three_squares}{VIII.}\enspace}\DWHistTo{08_three_squares}{On the decomposability of numbers into three squares.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{08_three_squares}{89}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent \scn{Crelle}, Journal für die reine und angewandte Mathematik, vol.~40, pp.~228--232. (1850.)\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{09_division}{IX.}\enspace}\DWHistTo{09_division}{On a problem concerning division.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{09_division}{97}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Bericht über die Verhandlungen der Königl.\ Preuss.\ Akademie der Wissenschaften, 1851, pp.~20--25.\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{10_binary_forms}{X.}\enspace}\DWHistTo{10_binary_forms}{On the composition of binary forms of the second degree.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{10_binary_forms}{105}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent A dissertation in which the author, \scn{P.~G.~Lejeune Dirichlet}, doctor of philosophy and full professor designate, invites you to hear the address that he is to give in public on May~6 at 12~o'clock, to take up his place in the Faculty of Philosophy as the rules require. Berlin, Academic Press. (1851.)\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{11_rigid_body}{XI.}\enspace}\DWHistTo{11_rigid_body}{On the motion of a rigid body in an incompressible fluid medium.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{11_rigid_body}{115}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Bericht über die Verhandlungen der Königl.\ Preuss.\ Akademie der Wissenschaften, 1852, pp.~12--17.\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{12_gauss_recip}{XII.}\enspace}\DWHistTo{12_gauss_recip}{On the first of \scn{Gauss}'s proofs of the law of reciprocity in the theory of quadratic residues.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{12_gauss_recip}{121}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent \scn{Crelle}, Journal für die reine und angewandte Mathematik, vol.~47, pp.~139--150. (1854\Sic{1}.)\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{13_binary_pos_det}{XIII.}\enspace}\DWHistTo{13_binary_pos_det}{Simplification of the theory of binary quadratic forms of positive determinant.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{13_binary_pos_det}{139}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Abhandlungen der Königlich Preussischen Akademie der Wissenschaften, 1854, pp.~99--115.\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{14_binary_pos_det_fr}{XIV.}\enspace}\DWHistTo{14_binary_pos_det_fr}{Simplification of the theory of binary forms of the second degree of positive determinant.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{14_binary_pos_det_fr}{159}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Read to the Academy of Sciences in Berlin on July~13, 1854 [translated from the German by Mr.~\scn{Jules Hoüel}]. \scn{Liouville}, Journal de Mathématiques, series~II, vol.~II, pp.~353--376.\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{15_pos_det_property_de}{XV.}\enspace}\DWHistTo{15_pos_det_property_de}{On a property of quadratic forms of positive determinant.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{15_pos_det_property_de}{183}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Bericht über die Verhandlungen der Königl.\ Preuss.\ Akademie der Wissenschaften, 1855, pp.~493--495.\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{16_pos_det_property_fr}{XVI.}\enspace}\DWHistTo{16_pos_det_property_fr}{On a property of quadratic forms of positive determinant.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{16_pos_det_property_fr}{189}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Extract from the Comptes rendus of the Academy of Berlin (July 1855), freely translated by the author. \scn{Liouville}, Journal de Mathématiques, series~II, vol.~I, pp.~76--79. (1856.)\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{17_series}{XVII.}\enspace}\DWHistTo{17_series}{On a theorem about series.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{17_series}{195}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent \scn{Liouville}, Journal de Mathématiques, series~II, vol.~I, pp.~80--81. (1856.)\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{18_four_squares}{XVIII.}\enspace}\DWHistTo{18_four_squares}{On the equation $t^2 + u^2 + v^2 + w^2 = 4m$.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{18_four_squares}{201}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Extract from a letter of Mr.~\scn{Lejeune Dirichlet} to Mr.~\scn{Liouville}.\\ \scn{Liouville}, Journal de Mathématiques, series~II, vol.~I, pp.~210--214. (1856.)\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{19_quad_forms_proof}{XIX.}\enspace}\DWHistTo{19_quad_forms_proof}{New proof of a proposition in the theory of quadratic forms.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{19_quad_forms_proof}{209}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent \scn{Liouville}, Journal de Mathématiques, series~II, vol.~II\Sic{2}, pp.~273--276. (1857.)\par}

\DWPage{II}{IX}%
\noindent\hfill{\scriptsize Page}\par

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{20_hydrodyn_1857}{XX.}\enspace}\DWHistTo{20_hydrodyn_1857}{Investigations on a problem of hydrodynamics.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{20_hydrodyn_1857}{215}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Nachrichten von der G.~A.~Universität und der Königl.\ Gesellschaft der Wissenschaften zu Göttingen, 1857, no.~14, August~10, pp.~205--207.\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{21_jacobi_estate}{XXI.}\enspace}\DWHistTo{21_jacobi_estate}{A notice about the scientific papers \scn{Jacobi} left.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{21_jacobi_estate}{219}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent \scn{Crelle}, Journal für die reine und angewandte Mathematik, vol.~42, pp.~91 and~92. (1851.)\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{22_jacobi_memorial}{XXII.}\enspace}\DWHistTo{22_jacobi_memorial}{Memorial address on \scn{Carl Gustav Jacob Jacobi}.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{22_jacobi_memorial}{225}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Abhandlungen der Königlich Preussischen Akademie der Wissenschaften, 1852, pp.~1--27.\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{23_monatsberichte}{XXIII.}\enspace}\DWHistTo{23_monatsberichte}{Extracts from the Monthly Reports of the Academy of Sciences in Berlin.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{23_monatsberichte}{253}}\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{24_biquad_zwei}{XXIV.}\enspace}\DWHistTo{24_biquad_zwei}{On the biquadratic character of the number ``two''.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{24_biquad_zwei}{259}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent From a letter of \scn{Dirichlet}'s to Mr.~\scn{Stern} in Göttingen. \scn{Crelle}'s Journal für die reine und angewandte Mathematik, vol.~57, pp.~187--188. (1860.)\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{25_hydro}{XXV.}\enspace}\DWHistTo{25_hydro}{Investigations on a problem of hydrodynamics.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{25_hydro}{263}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Completed by \scn{R.~Dedekind} from the papers that \scn{G.~Lejeune Dirichlet} left.\\ From the eighth volume of the Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen.\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{26_abel}{XXVI.}\enspace}\DWHistTo{26_abel}{Proof of a theorem of \scn{Abel}.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{26_abel}{303}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Note by Mr.~\scn{Lejeune Dirichlet}, communicated by Mr.~\scn{Liouville}.\\ \scn{Liouville}, Journal de Mathématiques, series~II, vol.~VII, pp.~253--255. (1862\Sic{3}.)\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{27_kummer}{XXVII.}\enspace}\DWHistTo{27_kummer}{Memorial address on \scn{Gustav Peter Lejeune Dirichlet}, by \scn{E.~E.~Kummer}.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{27_kummer}{309}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent From the Abhandlungen der Königl.\ Akademie der Wissenschaften zu Berlin, 1860.\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{28_hindous}{XXVIII.}\enspace}\DWHistTo{28_hindous}{Memoir on the geometry of the Hindus, by Mr.~\scn{Chasles}.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{28_hindous}{345}}\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{29_observations}{XXIX.}\enspace}\DWHistTo{29_observations}{Remarks on the most suitable way to combine observations for finding unknown elements.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{29_observations}{347}}\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{30_indet}{XXX.}\enspace}\DWHistTo{30_indet}{Note on a theorem of indeterminate analysis.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{30_indet}{352}}\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{31_bernoulli}{XXXI.}\enspace}\DWHistTo{31_bernoulli}{Proof of \scn{Bernoulli}'s theorem.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{31_bernoulli}{354}}\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{32_preisfrage}{XXXII.}\enspace}\DWHistTo{32_preisfrage}{Prize question of the Physical-Mathematical Class of the Royal Prussian Academy of Sciences for the jubilee of the accession of King Frederick II, for the year 1844.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{32_preisfrage}{358}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Announced on the anniversary of the accession of Frederick~II, May~31, 1840.\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{33_quadratur}{XXXIII.}\enspace}\DWHistTo{33_quadratur}{On squaring the circle.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{33_quadratur}{361}}\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{34_akadem_rede}{XXXIV.}\enspace}\DWHistTo{34_akadem_rede}{Draft of an academic speech.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{34_akadem_rede}{364}}\par}

\DWPage{II}{X}%
\noindent\hfill{\scriptsize Page}\par

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{35_probability}{XXXV.}\enspace}\DWHistTo{35_probability}{On a proof from the calculus of probability that goes back to \scn{Lejeune Dirichlet}.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{35_probability}{368}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent After a communication by \scn{J.~F.~Encke}.\\ From the Astronomisches Jahrbuch for 1834, pp.~295--298.\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{36_gauss}{XXXVI.}\enspace}\DWHistTo{36_gauss}{Correspondence between \scn{Lejeune Dirichlet} and \scn{Gauss}.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{36_gauss}{373}}\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{37_kronecker}{XXXVII.}\enspace}\DWHistTo{37_kronecker}{Correspondence between \scn{G.~Lejeune Dirichlet} and \scn{Leopold Kronecker}.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{37_kronecker}{388}}\par}
\nobreak{\leftskip=5.6em\rightskip=2.8em\relax\small\noindent Communicated by Mr.~\scn{E.~Schering}.\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{38_humboldt}{XXXVIII.}\enspace}\DWHistTo{38_humboldt}{From the correspondence between \scn{Alexander von Humboldt} and \scn{G.~Lejeune Dirichlet}.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{38_humboldt}{412}}\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{39_dedekind_note}{XXXIX.}\enspace}\DWHistTo{39_dedekind_note}{Remark on \scn{Dirichlet}'s Works, vol.~I, p.~348, line 7, by Mr.~\scn{R.~Dedekind}.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{39_dedekind_note}{418}}\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{40_weber}{XXXX.}\enspace}\DWHistTo{40_weber}{Remark by Mr.~\scn{Heinrich Weber}.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{40_weber}{420}}\par}

\addvspace{5pt}{\noindent\leftskip=4.6em\rightskip=2.8em\parfillskip=-\rightskip\llap{\DWHistTo{41_translations}{XXXXI.}\enspace}\DWHistTo{41_translations}{List of the translations of papers by \scn{Dirichlet} that were not included in the Collected Works.}\nobreak\dotfill\nobreak\makebox[2.8em][r]{\DWHistTo{41_translations}{421}}\par}
\endgroup

\DWRule

\DWDivTitle{div1}{1}{Part I,}{%
  {\footnotesize CONTAINING}\\[0.9em]%
  THE PAPERS THAT G.~LEJEUNE DIRICHLET PUBLISHED HIMSELF.\\[0.6em]%
  {\footnotesize (CONTINUED.)}%
}

\DWItemTitle{01_stability}{I}{3}{On the stability of equilibrium.}{By G.~Lejeune Dirichlet.\\ Crelle, Journal für die reine und angewandte Mathematik, vol.~32, pp.~85--88.}{On the stability of equilibrium}

\begin{center}
\DWPage{II}{5}{\small [Extract from a paper read to the Royal Academy of Sciences on January~22, 1846.]\footnotemark\par}
\end{center}
\footnotetext{In the reports of the Academy for 1846 the extract is introduced on p.~34 with the words: Mr.\ Lejeune Dirichlet read a paper \emph{on the conditions for the stability of equilibrium}. When it was printed in the Journal, Dirichlet changed the title and, in a few places, the text, and he added the whole paragraph at the end.\Sig{K.}}
\DWRule[0.18\linewidth]

If material points in a system are acted on by attractive or repulsive forces that depend only on distance and are either directed toward fixed centers or, when they act mutually between two masses, have equal action and reaction, and if, in addition, the constraints that tie the coordinates of the points together do not contain the time, then what is called the integral of vis viva always holds. It was first stated in its full generality by D.~\scn{Bernoulli} and is expressed in the equation:
\[
  \Dsum m v^2 = f(x, y, z, x', \ldots) + C.
\]
The summation sign extends over all the masses of the system, each denoted by $m$ and its speed by $v$, and $C$ denotes the arbitrary constant. The function of the coordinates depends only on the nature of the forces and can always be expressed in a definite number of independent variables $\lambda, \mu, \nu, \ldots$, which puts the equation in the form:
\[
  \Dsum m v^2 = \varphi(\lambda, \mu, \nu, \ldots) + C.
\]
The function $\varphi$ is closely related to the positions of equilibrium of the system. The condition that there be equilibrium in a position corresponding to particular values of $\lambda, \mu, \nu, \ldots$ is the same as the condition that the total differential of $\varphi$ vanish at those values; so in general the function will have a maximum or a minimum at every position of equilibrium. If there really is a maximum, the equilibrium is stable: if the points are displaced only a little from such a position and given small initial speeds, then in the course of time the system will never move beyond certain narrow bounds about that position.

\leavevmode \DWPage{II}{6}The proposition just mentioned is undoubtedly one of the most important in all of mechanics. In particular, the theory of small oscillations, with its many interesting physical applications, rests on it, and it is indeed surprising that its truth has not yet been established with the necessary rigor. Suppose the position of equilibrium, or the maximum of the function $\varphi$, corresponds to the values $\lambda=0$, $\mu=0$, $\ldots$, as we can always arrange without loss of generality. The proof given by \scn{Lagrange}\footnote{Mécanique analytique, part one, section III.} then consists in keeping only the second-order terms, with which the expansion of the function in powers of $\lambda, \mu, \nu, \ldots$ begins, and using the familiar criterion for a maximum, according to which those terms can be written as a sum of negative squares, to find bounds that $\lambda, \mu, \nu, \ldots$ cannot exceed. This line of reasoning, which is not uncommon in other questions of stability, particularly in physical astronomy, plainly falls short of a proof. There is good reason to doubt whether quantities for which we find narrow bounds on the \emph{assumption} that they always stay small---for only on that assumption are we entitled to neglect the higher terms---will, after any length of time, really still be within those bounds, or within any narrow bounds at all.

As far as I know, the proof just mentioned has been reproduced without substantial change by all the writers who have dealt with the subject, and what \scn{Poisson}\footnote{Traité de Mécanique, vol.~2, p.~492.\textsuperscript{1)}\par\noindent\hspace*{1.2em}\textsuperscript{1)} This citation is missing from the Academy report.\Sig{K.}} in particular added to it to account for the higher-order terms rests on the wholly untenable assumption that \emph{each} second-order term outweighs all the higher terms taken together. But even if \scn{Lagrange}'s reasoning were made complete for the case it deals with, where the maximum can be recognized in the terms of second order, the proposition in question would still not have been proved in its full generality. As is well known, a maximum can exist even when the second-order terms vanish; only the lowest order at which not all the terms vanish must always be even, and the sum of all the terms of that order must always remain negative. The \DWPage{II}{7}complete criteria for this last condition have not yet been established, even for the fourth order (Théorie des fonctions, part two, no.~57). We would therefore first have to find them, which would necessarily make the proof of the mechanical proposition much more complicated.

Fortunately, the principle of the stability of equilibrium can be proved independently of these criteria by very simple reasoning based directly on the notion of a maximum.

We keep our earlier assumption that the position of equilibrium corresponds to vanishing values of $\lambda, \mu, \nu, \ldots$, and make a second assumption: that the value of $\varphi(0, 0, 0, \ldots)$ is also zero. The arbitrary constant allows us to do this. If we now determine the constant from the given initial state, for which we shall denote $v, \lambda, \mu, \nu, \ldots$ by $v_0, \lambda_0, \mu_0, \nu_0, \ldots$, we find:
\[
  \Dsum m v^2 = \varphi(\lambda, \mu, \nu, \ldots) - \varphi(\lambda_0, \mu_0, \nu_0, \ldots) + \Dsum m v_0^2.
\]
Since we assume that $\varphi(\lambda, \mu, \nu, \ldots)$ has a maximum whose value is zero at $\lambda=0$, $\mu=0$, $\nu=0$, $\ldots$, we can always choose positive quantities $l, m, n, \ldots$ small enough that for every set of values $\lambda, \mu, \nu, \ldots$ whose absolute values do not exceed the respective bounds $l, m, n, \ldots$, the function $\varphi(\lambda, \mu, \nu, \ldots)$ is always negative, except in the single case where $\lambda, \mu, \nu, \ldots$ all vanish at once. This case is excluded if we consider only sets in which at least one of the variables $\lambda, \mu, \nu, \ldots$, apart from its sign, is equal to its bound $l, m, n, \ldots$. If the smallest in absolute value of all these negative values of the function is $-p$, it is easy to show that if $\lambda_0, \mu_0, \nu_0, \ldots$ are taken smaller in absolute value than $l, m, n, \ldots$ and at the same time the condition
\[
  -\varphi(\lambda_0, \mu_0, \nu_0, \ldots) + \Dsum m v_0^2 < p
\]
is met, each of the variables $\lambda, \mu, \nu, \ldots$ will remain below its bound $l, m, n, \ldots$ in absolute value throughout the motion. Otherwise, since by assumption the initial values $\lambda_0, \mu_0, \nu_0, \ldots$ satisfy the condition just stated, and by the continuity of the variables $\lambda, \mu, \nu, \ldots$\footnote{The words ``and by the continuity of the variables $\lambda, \mu, \nu, \ldots$'' are missing from the Academy report.\Sig{K.}}, there would have to be a time at which one or more of the absolute values of $\lambda, \mu, \nu, \ldots$ first reached the corresponding bound $l, m, n, \ldots$, without any of the others yet having exceeded its own bound. At that instant the negative value of $\varphi(\lambda, \mu, \nu, \ldots)$ would be \DWPage{II}{8}no smaller in absolute value than $p$, so the right-hand side of our equation would be negative by the inequality above for the initial state. This contradicts the nature of the left-hand side. It is also clear that the speeds $v$ will always stay within bounds, since we will always have
\[
  \Dsum m v^2 \leqq \Dsum m v_0^2 - \varphi(\lambda_0, \mu_0, \nu_0, \ldots),
\]
and that the bounds on each $v$, as on each of the variables $\lambda, \mu, \nu, \ldots$ that determine the position of the system, can be made arbitrarily narrow, since $l, m, n, \ldots$ can be made as small as we please.\footnote{The extract in the Academy report ends here (cf. p.~37 of the 1846 volume).\Sig{K.}}

Finally, we would like to draw attention to a remarkable error on the subject we have just discussed, which occurs in several writers\footnote{Traité de Mécanique by \scn{Poisson}, vol.~2, p.~491.}. It is claimed that when the system passes through several positions of equilibrium in the course of its motion, they are alternately positions of stable and unstable equilibrium, that is, positions corresponding to a maximum or a minimum of the function $\varphi(\lambda, \mu, \nu, \ldots)$. This claim rests $1^\circ$ on the fact that a maximum or minimum does not lose this character when the variables $\lambda, \mu, \nu, \ldots$, previously considered independent, take the particular values at which the maximum or minimum occurs by becoming functions of a new quantity $t$, and then $2^\circ$ on the fact that the maxima and minima of a function of a single variable $t$ follow one another alternately. Both facts are correct, but they do not justify the conclusion drawn from them. For that, the converse of the first would also have to hold: if the function $\varphi(\lambda, \mu, \nu, \ldots)$, depending only on $t$, has a maximum or a minimum for a particular $t$, it would have to retain that property when we regard the corresponding values of $\lambda, \mu, \nu, \ldots$ as particular values of the independent variables $\lambda, \mu, \nu, \ldots$. But this need not be so, even when there is only \emph{one} quantity, say $\lambda$. Thus the function $\lambda^2$ has just one minimum and no maximum, whereas the function $\sin^2 t$, into which it passes when we set $\lambda = \sin t$, has not only infinitely many minima, all equal to one another and to the original minimum, but also infinitely many maxima. This error is all the more surprising because ordinary pendulum motion is already enough to show that the claim is false.

\DWRule

\DWItemTitle{02_potential}{II}{9}{On a general way of verifying the expression for the potential of any mass, homogeneous or heterogeneous.}{By Mr.~G.~Lejeune Dirichlet.\\ Crelle, Journal für die reine und angewandte Mathematik, vol.~32, pp.~80--84.}{On a general way of verifying the expression for the potential}

\leavevmode \DWPage{II}{11}Given any mass, bounded in every direction, forming a continuous whole or made up of several separate parts, and having a finite density at each of its points, if we add up all the elements of the mass, each divided by its distance from an arbitrary point $m$, we get what mathematicians have agreed to call the potential of the mass at that point. The triple integral so defined, which is always a well-defined function of the rectangular coordinates $x, y, z$ of the point $m$, is known to have many important properties. I will recall here only those that bear on the observation that is the subject of this note.

1) The potential $v$ and its first-order derivatives
\[
  \frac{\partial v}{\partial x},\quad \frac{\partial v}{\partial y},\quad \frac{\partial v}{\partial z},
\]
which express the components of the attraction exerted by the mass at the point $m$, are finite and continuous functions of $x, y, z$ throughout space.

2) There are always definite bounds that the products
\[
  xv,\quad yv,\quad zv,\quad x^2\frac{\partial v}{\partial x},\quad y^2\frac{\partial v}{\partial y},\quad z^2\frac{\partial v}{\partial z}
\]
cannot exceed at any point in space.

3) Apart from the particular points around which the density changes abruptly, each of the three derivatives
\[
  \frac{\partial^2 v}{\partial x^2},\quad \frac{\partial^2 v}{\partial y^2},\quad \frac{\partial^2 v}{\partial z^2}
\]
will always have a finite and unique value, and their simultaneous values will be \DWPage{II}{12}such that
\begin{equation}\tag{$a$}
  \frac{\partial^2 v}{\partial x^2} + \frac{\partial^2 v}{\partial y^2} + \frac{\partial^2 v}{\partial z^2} = -4\pi\varrho,
\end{equation}
where $\varrho$ denotes the density at the point $(x, y, z)$ and must be taken as zero when that point lies outside the mass. At the points we have just excepted, which will always lie on certain surfaces, including those that bound the mass, or at least the parts of those surfaces where the density is not zero, the functions
\[
  \frac{\partial^2 v}{\partial x^2},\quad \frac{\partial^2 v}{\partial y^2},\quad \frac{\partial^2 v}{\partial z^2}
\]
will generally each have two distinct, but always finite, values. For the first, for example, these will be the two limits of the ratio
\[
  \frac{\Delta\dfrac{\partial v}{\partial x}}{\Delta x}
\]
corresponding to an infinitely small value of $\Delta x$, positive or negative. Combining these pairs of values will in general give eight different values for the trinomial $(a)$, which there is no need to consider; for our purpose, it is enough to know that they are all finite.

Here, then, is the very simple observation to which the properties we have just stated give rise, and which, so far as I know, has not been made before. These properties completely characterize the potential $v$, and there is no other function $v'$ that has all of them at once.

To prove this, suppose the contrary and see what follows for the difference $v' - v = u$. From the nature of the properties in question, it is obvious that the new function $u$ will still satisfy conditions (1) and (2), while equation $(a)$ will be replaced by this one:
\[
  \frac{\partial^2 u}{\partial x^2} + \frac{\partial^2 u}{\partial y^2} + \frac{\partial^2 u}{\partial z^2} = 0.
\]
We must, however, except the points mentioned above; all we know is that the trinomial has finite values at such points. These finite values---unknown for the moment, but in fact all equal to zero, since we are about to see that $u = 0$---occur only along \DWPage{II}{13}certain surfaces. They will therefore have no effect on the result of a triple integration, and we will have exactly
\[
  \iiint u\left(\frac{\partial^2 u}{\partial x^2} + \frac{\partial^2 u}{\partial y^2} + \frac{\partial^2 u}{\partial z^2}\right) dx\,dy\,dz = 0,
\]
whatever the limits. Let us extend each of the three integrations from $-a$ to $+a$ and consider in particular the integral of the first term. If we begin by integrating with respect to $x$, integration by parts gives
\[
  \int_{-a}^{+a} u\frac{\partial^2 u}{\partial x^2}\,dx
  = \left(u\frac{\partial u}{\partial x}\right)_{-a}^{+a}
  - \int_{-a}^{+a}\left(\frac{\partial u}{\partial x}\right)^2 dx,
\]
the indices on the first term indicating that we must take the difference between the two values corresponding to $+a$ and $-a$. In fact, this difference is all that remains of the terms that integration by parts produces outside the integral sign, since $u\frac{\partial u}{\partial x}$ is a continuous function of $x$. Doing the same with the other two integrals gives
\begin{align*}
  &\iiint\left(\left(\frac{\partial u}{\partial x}\right)^2 + \left(\frac{\partial u}{\partial y}\right)^2 + \left(\frac{\partial u}{\partial z}\right)^2\right) dx\,dy\,dz \\
  &\quad = \iint\left(u\frac{\partial u}{\partial x}\right)_{-a}^{+a} dy\,dz
    + \iint\left(u\frac{\partial u}{\partial y}\right)_{-a}^{+a} dx\,dz
    + \iint\left(u\frac{\partial u}{\partial z}\right)_{-a}^{+a} dx\,dy.
\end{align*}

By conditions (2), the function of $y$ and $z$ under the first double integral sign will be less in absolute value than $\frac{k}{a^3}$ throughout the range of integration, with $k$ independent of $a$; the integral is therefore less than $\frac{4k}{a}$ and vanishes for $a = \infty$. The same holds for the other two, so the triple integral taken between infinite limits is likewise zero. Now the integrand is continuous and can never be negative, so we conclude that it is identically zero and hence that $u$ is constant. That constant can only be zero, since $u$ must vanish at infinity, which is what we had to show.

The result we have just reached gives a general way of verifying the expression for the potential when the potential is given throughout space. It is enough to check that the expression given satisfies all the conditions listed above.

\leavevmode \DWPage{II}{14}Applying this procedure to the known formulas for a homogeneous ellipsoid may be the quickest way of establishing the theorems on this celebrated question, provided, of course, that all we want is a verification and not a method that leads naturally to the results, assumed unknown, at the same time as it proves them.

Let the equation of the ellipsoid be
\[
  \frac{x^2}{\alpha^2} + \frac{y^2}{\beta^2} + \frac{z^2}{\gamma^2} = 1.
\]
The trinomial on the left is less than or greater than one according as the point $(x, y, z)$ lies inside or outside the ellipsoid. In the latter case, the equation
\[
  \frac{x^2}{\alpha^2+\sigma} + \frac{y^2}{\beta^2+\sigma} + \frac{z^2}{\gamma^2+\sigma} = 1
\]
has a unique positive root $\sigma$, which varies continuously with the variables $x, y$ and $z$. We can see this by noting that the derivatives
\[
  \frac{\partial\sigma}{\partial x},\quad \frac{\partial\sigma}{\partial y},\quad \frac{\partial\sigma}{\partial z},
\]
given by the equations
\begin{equation}\tag{$b$}
  l\frac{\partial\sigma}{\partial x} = \frac{2x}{\alpha^2+\sigma},\quad
  l\frac{\partial\sigma}{\partial y} = \frac{2y}{\beta^2+\sigma},\quad
  l\frac{\partial\sigma}{\partial z} = \frac{2z}{\gamma^2+\sigma},
\end{equation}
where
\[
  l = \frac{x^2}{(\alpha^2+\sigma)^2} + \frac{y^2}{(\beta^2+\sigma)^2} + \frac{z^2}{(\gamma^2+\sigma)^2},
\]
always have finite values. With that settled, if for brevity we write
\[
  D = \sqrt{\left(1+\frac{s}{\alpha^2}\right)\left(1+\frac{s}{\beta^2}\right)\left(1+\frac{s}{\gamma^2}\right)},
\]
what we have to prove is that
\[
  v = \pi\int_0^\infty\left(1 - \frac{x^2}{\alpha^2+s} - \frac{y^2}{\beta^2+s} - \frac{z^2}{\gamma^2+s}\right)\frac{ds}{D}
\]
or
\[
  v = \pi\int_\sigma^\infty\left(1 - \frac{x^2}{\alpha^2+s} - \frac{y^2}{\beta^2+s} - \frac{z^2}{\gamma^2+s}\right)\frac{ds}{D},
\]
\DWPage{II}{15}according as the point $(x, y, z)$ lies inside or outside the mass, whose density is assumed to be one. Differentiation gives
\[
  \frac{\partial v}{\partial x} = -2\pi x\int_0^\infty\frac{ds}{(\alpha^2+s)D}
\]
or
\[
  \frac{\partial v}{\partial x} = -2\pi x\int_\sigma^\infty\frac{ds}{(\alpha^2+s)D},
\]
the term that comes from the varying limit $\sigma$ in the second case vanishing by the equation of which $\sigma$ is a root. It is clear that the first expressions for $v$ and $\frac{\partial v}{\partial x}$ and the analogous expressions for $\frac{\partial v}{\partial y}$, $\frac{\partial v}{\partial z}$ vary continuously with the coordinates $x, y, z$, and so do those for an exterior point. We also see that there is no break in continuity at the surface either: there $\sigma = 0$, which makes the corresponding expressions coincide.

Conditions (2) obviously hold for an interior point, and in this case they are already covered by conditions (1). To verify them outside the ellipsoid, let $\lambda$ be the smallest of the semiaxes $\alpha, \beta, \gamma$. Noting that the factor multiplying $\frac{ds}{D}$ in the second expression for $v$ is less than one, and considering only absolute values, we obviously have
\[
  v < \frac{2\pi\alpha\beta\gamma}{(\lambda^2+\sigma)^{\frac{1}{2}}},\quad
  \frac{1}{x}\cdot\frac{\partial v}{\partial x} < \frac{4\pi\alpha\beta\gamma}{3(\lambda^2+\sigma)^{\frac{3}{2}}}.
\]
On the other hand, the equation for $\sigma$ gives, apart from the sign, $x < (\alpha^2+\sigma)^{\frac{1}{2}}$, so we conclude that
\[
  xv < 2\pi\alpha\beta\gamma\left(\frac{\alpha^2+\sigma}{\lambda^2+\sigma}\right)^{\frac{1}{2}},\quad
  x^2\frac{\partial v}{\partial x} < \frac{4}{3}\pi\alpha\beta\gamma\left(\frac{\alpha^2+\sigma}{\lambda^2+\sigma}\right)^{\frac{3}{2}},
\]
inequalities whose right-hand sides remain finite as $\sigma$ increases from zero to infinity.

Let us turn to the second-order derivatives. We find
\[
  \frac{\partial^2 v}{\partial x^2} = -2\pi\int_0^\infty\frac{ds}{(\alpha^2+s)D}
\]
or
\[
  \frac{\partial^2 v}{\partial x^2} = \frac{2\pi x}{(\alpha^2+\sigma)\Delta}\cdot\frac{\partial\sigma}{\partial x} - 2\pi\int_\sigma^\infty\frac{ds}{(\alpha^2+s)D},
\]
\DWPage{II}{16}where $\Delta$ denotes the value of $D$ corresponding to $s = \sigma$. These expressions are still finite and determinate, but they no longer coincide at the surface. If we now add to each of these equations the two analogous equations, and note that as an indefinite integral we have
\[
  \int\left(\frac{1}{\alpha^2+s} + \frac{1}{\beta^2+s} + \frac{1}{\gamma^2+s}\right)\frac{ds}{D} = -\frac{2}{D} + \mathrm{const.},
\]
we get, in the two cases,
\[
  \frac{\partial^2 v}{\partial x^2} + \frac{\partial^2 v}{\partial y^2} + \frac{\partial^2 v}{\partial z^2} = -4\pi
\]
or
\[
  \frac{\partial^2 v}{\partial x^2} + \frac{\partial^2 v}{\partial y^2} + \frac{\partial^2 v}{\partial z^2}
  = \left(\frac{2x}{\alpha^2+\sigma}\cdot\frac{\partial\sigma}{\partial x}
    + \frac{2y}{\beta^2+\sigma}\cdot\frac{\partial\sigma}{\partial y}
    + \frac{2z}{\gamma^2+\sigma}\cdot\frac{\partial\sigma}{\partial z} - 4\right)\frac{\pi}{\Delta}.
\]
The first of these equations already agrees with condition $(a)$. To see that the second does too, it is enough to add the three equations $(b)$, each multiplied by its right-hand side, and then cancel the common factor $l$, which is obviously nonzero. We see in this way that the right-hand side of the last equation vanishes, as it must for an exterior point.

So far we have assumed that the given mass had three dimensions. When it has only two and is distributed over one or more surfaces, the method of verification we have just described will need certain modifications, but these follow too simply from the known theorems for this case to make it necessary to go into any further detail here.\footnote{See the paper immediately following this one.\Sig{K.}}

\DWRule

\DWItemTitle{03_surface_potential}{III}{17}{On the characteristic properties of the potential of a mass spread over one or more finite surfaces.}{By G.~Lejeune Dirichlet.\\ Bericht über die Verhandlungen der Königl.\ Preuss.\ Akademie der Wissenschaften, 1846, pp.~211--212.}{On the characteristic properties of the potential (surfaces)}

\leavevmode \DWPage{II}{19}As I remarked in an earlier paper\footnote{\scn{Crelle}'s Journal, vol.~32, p.~80.\textsuperscript{1)}\par\noindent\hspace*{1.2em}\textsuperscript{1)} p.~9 of vol.~II of this edition of G.~Lejeune Dirichlet's works. The remark is at the end of the paper on p.~16.\Sig{K.}}, the method developed there for a mass extending in three dimensions can also be applied to the question just mentioned. It shows that for a mass distributed over surfaces the characteristic properties of the potential, that is, those that completely determine its expression, are as follows:

1) The potential $v$ is a finite and continuous function of the rectangular coordinates $x, y, z$ throughout space.

2) The three partial derivatives of the potential with respect to the coordinates are also continuous everywhere outside the surfaces. At a point on one of the surfaces, however, there is a break in continuity of the following kind: if we denote the potential at that point and at the points lying at a distance $\varepsilon$ along the normal on either side by $v, v', v''$, then the quotient $\frac{v'+v''-2v}{\varepsilon}$ tends, for an infinitely small positive $\varepsilon$, to the expression $-4\pi\varrho$, where $\varrho$ denotes the density at the point on the surface.

3) The following equation holds everywhere outside the surfaces:
\[
  \frac{\partial^2 v}{\partial x^2} + \frac{\partial^2 v}{\partial y^2} + \frac{\partial^2 v}{\partial z^2} = 0.
\]

4) At an infinite distance from the surfaces, the same conditions hold as for a mass extending in three dimensions.

\leavevmode \DWPage{II}{20}A proof that the properties just listed completely characterize the potential is useful for verifying an expression for the potential found by some other means, but it is also of interest for a more substantial reason. For it shows that the important theorem stated by \scn{Gauss}, according to which a mass can always be distributed over given surfaces so that the potential of that distribution takes any prescribed, continuously varying value at every point of the surfaces, is exactly the same as the assertion that in a homogeneous mass filling all space, provided only that the temperatures initially vanish at infinity, a fixed temperature will always be established everywhere after an infinite time under the influence of constant heat sources distributed over surfaces. The identity of the two propositions, and the new relation it establishes between two branches of mathematical physics that already have so much in common, is evident at once from what we have said: the known conditions that determine the steady state of temperature are exactly those that characterize the potential of the required distribution of mass.

\DWRule

\DWItemTitle{04_ternary_report}{IV}{21}{On the reduction of positive quadratic forms in three indeterminate integers.}{By G.~Lejeune Dirichlet.\\ Bericht über die Verhandlungen der Königl.\ Preuss.\ Akademie der Wissenschaften, 1848, pp.~285--288.}{On the reduction of positive quadratic forms (1848)}

\leavevmode \DWPage{II}{23}As is well known, \scn{Lagrange} first showed that every binary quadratic form can be reduced, that is, transformed into another form whose coefficients satisfy certain inequalities. At the same time he proved that there is always one and only one such form in each class of positive forms, so that in this case the different reduced forms of a given determinant can serve as representatives of the different classes. After ternary forms had later been considered from a general point of view in the \emph{Disquisitiones arithmeticae}, the further development of the theory called for extending \scn{Lagrange}'s investigation to positive forms of this kind, that is, for finding inequalities between the coefficients that are satisfied by one and only one form in each class. This extension, which involves great difficulties, was carried out by \scn{Seeber} in a work devoted specifically to positive ternary forms, and is its main subject. The great complexity of \scn{Seeber}'s method made a simpler way to the same results desirable, but it was found only after a number of fruitless attempts.

To make this surprisingly simple new procedure easier to describe, it will be convenient to put the matter in geometrical dress \DWPage{II}{24}by using the interesting geometrical construction with which \scn{Gauss}, in a short paper discussing \scn{Seeber}'s work\footnote{\scn{Crelle}'s Journal, vol.~20, p.~312.\textsuperscript{1)}\par\noindent\hspace*{1.2em}\textsuperscript{1)} Gauss' Werke, vol.~II, p.~188.\Sig{K.}}, represents the main properties of positive binary and ternary forms. In this geometrical representation, each positive ternary form corresponds to an infinite system of points arranged in parallelepipeds, and the different transformations\Sic{4} of the form are nothing more than different arrangements of the same system according to a different elementary parallelepiped. In this language, \scn{Seeber}'s results come down to the following.

\begin{enumerate} \item Every system of points arranged in parallelepipeds can always be divided up so that, in the corresponding elementary parallelepiped, neither are the sides of the faces longer than their diagonals nor are the edges of the parallelepiped longer than its diagonals. \item For a given system, such an arrangement can in general be made in only one way. \end{enumerate}

The following very simple consideration readily shows that the first of these propositions is true.

Let $(0)$ be an arbitrary point of the system. The other points of the system plainly always come in pairs at equal distances from $(0)$ and in opposite directions. Let $(1)$ be one of the points of the pair whose distance from $(0)$ is smaller than that of every other pair. If several pairs share the same least distance, choose $(1)$ at will from any of them. Now draw an infinite plane through the line $(01)$ and any point of the system outside it. All the points in this plane will form a parallelogram system. On one of the two nearest parallel lines of this system take the point nearest to $(0)$, or either one at will if two points on the line are at the same shortest distance. Among all the planes that can be drawn in this way through $(01)$, there will be one or several for which this shortest distance is smaller than for all the others. Keep this plane, or one of them if several share the same shortest distance, \DWPage{II}{25}and the point in it, which we shall denote by $(2)$. We then plainly have
\[
  (02) \geqq (01),
\]
and it is just as easy to see that the two diagonals of the parallelogram determined by the sides $(01)$ and $(02)$ are no shorter than those sides. Having fixed the plane $(012)$ in this way, note that the whole system of points lies in the plane $(012)$ and in other planes parallel to it and equally spaced. Now take in one of the two planes next to the plane $(012)$ the point nearest to $(0)$, or one of the nearest if several are at the same shortest distance. If we call this point $(3)$, then plainly
\[
  (03) \geqq (02),
\]
and the fundamental parallelepiped determined by the edges $(01)$, $(02)$, and $(03)$ will have the required properties.

After what we said above about the parallelogram with sides $(01)$ and $(02)$, we still have to show that for both the parallelograms $(013)$, $(023)$ and the parallelepiped, the sides and edges are no longer than the diagonals. In view of the two inequalities
\[
  (03) \geqq (02) \geqq (01),
\]
this plainly comes down to showing that $(03)$ is no longer than any of the four diagonals of the parallelograms just named or any of the four diagonals of the parallelepiped. Now these eight diagonals plainly have the same lengths as the eight segments that can be drawn from $(0)$ to the eight parallelogram vertices surrounding $(3)$ in the plane parallel to $(012)$ and passing through $(3)$. That none of these segments is shorter than $(03)$ follows directly from the condition by which the point $(3)$ was chosen.

If the construction just outlined determines the points $(1)$, $(2)$, and $(3)$ completely (apart from the option we always have of taking, for each of them, the point at the same distance from $(0)$ in the opposite direction), the edges $(01)$, $(02)$, and $(03)$ of the resulting fundamental parallelepiped will be unequal, and the diagonals will actually be longer than the sides and edges that in general must not exceed them. In this case it is \DWPage{II}{26}then easy to prove that this is the only elementary parallelepiped with the required properties that corresponds to the system.

Things are somewhat different if our construction allows a choice between different positions for the points $(1)$, $(2)$, and $(3)$ that are not opposite. In such singular cases the system may have several noncongruent fundamental parallelepipeds with the required properties. All these parallelepipeds, however, can be listed in full without difficulty, and we can always distinguish one of them from the others by certain side conditions. With these secondary conditions added, the proposition that each class contains only one reduced form remains valid. Something similar is already familiar in the theory of positive binary forms: in two special cases we have to prescribe a particular sign for the middle coefficient if we are to keep just one reduced form in each class.

\DWRule

\DWItemTitle{05_ternary_crelle}{V}{27}{On the reduction of positive quadratic forms in three indeterminate integers.}{By G.~Lejeune Dirichlet.\\ Crelle, Journal für die reine und angewandte Mathematik, vol.~40, pp.~209--227.}{On the reduction of positive quadratic forms (Crelle)}

\begin{center}
\DWPage{II}{29}{\small [Presented at the meeting of the Physical-Mathematical Class of the Academy\\
  on July~31, 1848\footnotemark.]\par}
\end{center}
\footnotetext{An extract from this paper has already appeared in the Monthly Report of the Academy. It indicates the principle of this new treatment of the reduction of positive ternary forms, which is to look at successive minima, and carries out the proof of the first of \scn{Seeber}'s two results completely by this principle.\footnotemark}%
\footnotetext{P.~21 of vol.~II of this edition of G.~Lejeune Dirichlet's works.\Sig{K.}}
\DWRule[0.18\linewidth]

As is well known, \scn{Lagrange} first showed that every binary quadratic form can be reduced, that is, transformed into another equivalent form whose coefficients satisfy certain inequalities. At the same time he proved that there is always one and only one such form in each class of positive forms, so that in this case the different reduced forms of a given determinant can serve as representatives of the different classes. After ternary forms had later been considered from a general point of view in the ``\emph{Disquisitiones arithmeticae}'', the further development of the theory called for extending \scn{Lagrange}'s investigation of positive binary forms to ternary forms of the same kind, that is, for finding inequalities between the coefficients that are satisfied by one and only one form in each class.

This extension, which involves great difficulties, was carried out by \scn{Seeber} in a work devoted specifically to positive ternary forms. It is the main subject of the work, which \scn{Gauss} describes as follows in a most \DWPage{II}{30}interesting notice\footnote{\scn{Crelle}'s Journal, vol.~20, p.~312.\footnotemark}\footnotetext{Gauss' Werke, vol.~II, p.~191.\Sig{K.}}:

\begin{quote}``We must do full justice to the spirit of thoroughness with which these matters\footnote{That is, the solution of the problem of finding a reduced form in each class, and the proof that there is only one in each.} are worked out. And if we regret that it has gone hand in hand with great length, perhaps enough to put some readers off, since the solution of the problem takes up 41 pages and the proof of the theorem 91 pages, we certainly do not mean this as a criticism. When there is a difficult problem to solve or a difficult theorem to prove, the first step is always to find a solution or a proof at all, and that step deserves our thanks. The question whether it could have been done more easily and simply remains idle until the possibility is settled by actually doing it. We therefore think it premature to dwell on that question here.'' \end{quote}

The great complexity of \scn{Seeber}'s method prompted me some time ago to try to give the theory of reduced ternary forms a simpler foundation. In taking the liberty of reporting to the Class the result of my efforts in that direction, I think that for the sake of brevity and, if I may say so, transparency of presentation, I must keep the geometrical form in which I conducted the investigation. I based it on the remarkable relations between quadratic forms with two or three elements and certain figures in space. I begin by developing the indications of these relations that \scn{Gauss} has already given in the notice I mentioned.

\par\Needspace{7\baselineskip}%
\DWSection{\S~1.}

The ternary form
\begin{equation*}
\tag{1}
ax^2 + by^2 + cz^2 + 2a'yz + 2b'xz + 2c'xy = \varphi,
\end{equation*}
in which we take $x, y, z$ as the first, second, and third elements, is called \DWPage{II}{31}positive if $\varphi$ never becomes negative for real values of these elements. In such a form the coefficients
\[
a, \quad b, \quad c
\]
are always positive, while the combinations of coefficients
\begin{equation*}
\tag{2}
a'^2 - bc, \quad b'^2 - ac, \quad c'^2 - ab, \quad aa'^2 + bb'^2 + cc'^2 - abc - 2a'b'c' = -D,
\end{equation*}
the last of which, $-D$, is called the determinant of the form, are negative\footnote{Disquisitiones arithmeticae, art.~271.}. Under these conditions the equations
\[
\cos\lambda = \frac{a'}{\sqrt{bc}}, \qquad \cos\mu = \frac{b'}{\sqrt{ac}}, \qquad \cos\nu = \frac{c'}{\sqrt{ab}}
\]
always completely determine three acute or obtuse angles $\lambda, \mu, \nu$ from which a trihedral angle can be formed, since the condition required for this,
\[
\cos^2\lambda + \cos^2\mu + \cos^2\nu - 2\cos\lambda\cos\mu\cos\nu < 1,
\]
is the same as $D > 0$. Since, however, the same angles $\lambda, \mu, \nu$ give two trihedral angles that are mirror images of one another, let us agree always to choose the one whose edges, taken in the order of the angles they lie opposite, follow one another from right to left about a line directed from the vertex $0$ into the interior of the trihedral angle and thought of as pointing upward. If we now take the three edges as the positive axes of a coordinate system, we can relate all of infinite space to our form by taking the products $x\sqrt{a}$, $y\sqrt{b}$, $z\sqrt{c}$ as the coordinates of an arbitrary point in it. Then $\varphi$ expresses the square of the distance of this point from the vertex, or, more generally, the square of the distance between any two points whose corresponding coordinates differ by those products.

If we now form the linear expressions
\begin{equation*}
\tag{3}
x = \alpha x' + \beta y' + \gamma z', \quad y = \alpha' x' + \beta' y' + \gamma' z', \quad z = \alpha'' x' + \beta'' y' + \gamma'' z'
\end{equation*}
with three new indeterminate elements $x', y', z'$, subject only to the restriction that the determinant formed from the nine coefficients $\alpha,\allowbreak \beta,\allowbreak \gamma,\allowbreak \alpha',\allowbreak \beta',\allowbreak \gamma',\allowbreak \alpha'',\allowbreak \beta'',\allowbreak \gamma''$, namely
\begin{equation*}
\tag{4}
\alpha\beta'\gamma'' + \beta\gamma'\alpha'' + \gamma\alpha'\beta'' - \gamma\beta'\alpha'' - \alpha\gamma'\beta'' - \beta\alpha'\gamma'' = E,
\end{equation*}
is not zero, then $\varphi$ passes into a new form $\varphi'$, for which every \DWPage{II}{32}corresponding quantity will be denoted by a primed letter\footnote{The primed letters $a', b', c'$ are used below in the sense determined \emph{in this way}; their meaning in this second paragraph of \S~1 is therefore substantially different from their meaning in the first.\Sig{K.}}. If we again let an infinite space correspond to the new form, the two infinite spaces are matched point by point: two points correspond when, in the expressions for their coordinates,
\[
x\sqrt{a},\quad y\sqrt{b},\quad z\sqrt{c}; \qquad x'\sqrt{a'},\quad y'\sqrt{b'},\quad z'\sqrt{c'},
\]
the elements $x, y, z$ and $x', y', z'$ are related by equations (3). If the expressions just written are the coordinate differences for two pairs of corresponding points, plainly the same relations still hold between $x, y, \ldots$. It follows at once from what we said above and from $\varphi = \varphi'$ that the distance between any two points of one space equals the distance between the corresponding points of the other. The two spaces matched point by point are therefore either congruent or symmetric. That is, when the origins $0$ and $0'$ are placed on one another, the spaces can be arranged so that either every point falls on its corresponding point or every point falls on the opposite of its corresponding point, if for short we call two points in the same space opposite points when they lie at equal distances from the origin and in opposite directions. To decide which of these two cases occurs, draw lines from the vertex in one space to three arbitrary points, then see whether the lines drawn from the vertex in the other space to the corresponding points run in the same order or in the opposite order. If, for example, in the second space we take the lines drawn to the points with coordinates
\[
\sqrt{a'},\quad 0,\quad 0; \qquad 0,\quad \sqrt{b'},\quad 0; \qquad 0,\quad 0,\quad \sqrt{c'},
\]
which lie along its positive axes, then by our convention those lines follow one another from right to left. For the corresponding points in the first space the coordinates are
\[
\alpha\sqrt{a},\ \alpha'\sqrt{b},\ \alpha''\sqrt{c}; \quad \beta\sqrt{a},\ \beta'\sqrt{b},\ \beta''\sqrt{c}; \quad \gamma\sqrt{a},\ \gamma'\sqrt{b},\ \gamma''\sqrt{c}\Sic{6}.
\]
To find out whether the lines directed toward these points follow one another from right to left, that is, in the same order as the axes of the first space, or in the reverse order, we can use a theorem that is known or at least easily deduced from \DWPage{II}{33}known properties\footnote{Disquisitiones generales circa superficies curvas auctore C.~F.~\scn{Gauss}. \S~2. VII.\footnotemark}\footnotetext{Gauss' Werke, vol.~IV, p.~221.\Sig{K.}}. It says that the lines drawn toward the three points $(\xi, \eta, \zeta)$, $(\xi', \eta', \zeta')$, $(\xi'', \eta'', \zeta'')$ follow the same order as the axes of $\xi, \eta, \zeta$ or the opposite order, according as the determinant formed from the nine coordinates, with the positive sign given to the term $\xi\eta'\zeta''$, is positive or negative. In our case this determinant is $E\sqrt{abc}$\Sic{7}, so there is congruence or symmetry according as $E$ is positive or negative.

So far the elements $x, y, z$ have had arbitrary values. If we now let them denote only integers, in place of the whole space we have an infinite system of points arranged in parallelepipeds, that is, a system of points formed by the intersections of three families of parallel, equally spaced planes. If we assume in addition that the coefficients of the substitution $\alpha, \beta, \gamma, \ldots$ are integers and that $E$ has the value $\pm 1$, then to every integer triple $x, y, z$ there corresponds an integer triple $x', y', z'$ and conversely. By what we have shown, the systems arranged in parallelepipeds that are matched in this way can be placed so that one coincides either with the other or with the opposite points of the other. But since the opposite points of the points of such a system form the same system again, the two cases are not distinct. This is also clear from the fact that $\varphi'$ remains unchanged when we give $\alpha, \beta, \gamma, \ldots$ the opposite signs, which changes $E$ into $-E$. The two systems are therefore always congruent, and we see that the systems corresponding to two equivalent ternary forms $\varphi$ and $\varphi'$ are the same figure in space in two different arrangements. Conversely, any two different arrangements of the same system in parallelepipeds correspond to equivalent forms. For if we take any point of the system as the common origin, there are linear equations with no constant term between the coordinates referred to the two systems of axes, and hence also between the elements $x, y, z, x', y', z'$ proportional to them, that is, equations of the form (3). Since by assumption whenever $x, y, z$ are integers, $x', y', z'$ must be integers too, and conversely, it follows that $\alpha, \beta, \gamma, \ldots$ are also \DWPage{II}{34}integers and that $E = \pm 1$. On the other hand, for corresponding integer values of the elements we have the equation $\varphi = \varphi'$, which therefore holds \emph{identically} as well, as was to be proved.

Similar relations hold between a positive binary form
\[
lx^2 + 2mxy + ny^2
\]
and a system of points arranged in parallelograms. Take two axes inclined to one another at the angle $\theta$ determined by the equation $m = \sqrt{ln}\cos\theta$, distinguishing the axes in a consistent way, for example by choosing the second to the left of the first once we have designated a particular side of the plane as the upper side. If we take $x\sqrt{l}$, $y\sqrt{n}$ as coordinates, we get a system of points completely determined by the quadratic form, which can be viewed as the intersections of two families of equally spaced parallel lines. If the two forms then have what is called proper equivalence, so that $\alpha\delta - \beta\gamma$ in the substitution equations $x = \alpha x' + \beta y'$, $y = \gamma x' + \delta y'$ equals $+1$, the corresponding systems can be made to coincide by motion in the plane. In the other case, where $\alpha\delta - \beta\gamma = -1$, generally speaking one of the systems has to be turned over to make them coincide.

\par\Needspace{7\baselineskip}%
\DWSection{\S~2.}

Having established the connection between quadratic forms and certain geometrical figures, we now have to develop some further properties of these figures. For short, we shall call a system of points arranged in parallelograms or parallelepipeds a \emph{system of the second} or \emph{third order}, and an infinite row of equally spaced points on a straight line a \emph{system of the first order}.

The common feature of all three kinds of system is plainly this: if such a system is moved without turning, in what we shall call a translation, so that one of its points goes to the place originally occupied by another, the same happens to all its points, and the system in its new position coincides completely with the system in its original position. It is easy to show that the translation property just discussed fully characterizes all three kinds of system, \DWPage{II}{35}and that a system with this property is of the first order if it lies on a straight line and contains two points, of the second order if it lies in a plane and contains three points not on a single straight line, and finally of the third order if it contains at least four points not in a single plane.

Suppose, for example, that we have a system of points all lying on the same straight line, and that $a$ and $a'$ are two neighboring points of the system. A translation that carries $a$ to $a'$ will carry $a'$ to a point $a''$ as far from $a'$ as $a'$ is from $a$. The point $a''$ therefore belongs to the system too, and the system has no point between $a'$ and $a''$, since before the motion such a point would have been between $a$ and $a'$. Since this reasoning can be continued indefinitely in both directions, the assertion is proved.

Now let $a$ and $a'$ be two neighboring points in a plane system with the translation property, so that no point of the system lies on the segment $aa'$ between $a$ and $a'$. Since the translation from $a$ to $a'$ carries the infinite straight line $aa'$ into itself, all the points of the system on that line form a system of the first order $\ldots {''}a {'}a a a' a'' \ldots$. Since by assumption the system has at least one point outside this straight line, let $b$ be one of its points nearest the line. If we now make a translation that carries $a$ to $b$, the system of the first order goes into the new position $\ldots {''}b {'}b b b' b'' \ldots$, in which it belongs to the original system. At the same time it is clear that no point of the system can lie either between the points $\ldots {''}b, {'}b, b, b', b'', \ldots$ or between the lines $\ldots {'}b b b' \ldots$, $\ldots {'}a a a' \ldots$. Continuing in this way, we see that the whole system can be arranged in parallelograms and that we can choose $aa'b'b$ as a fundamental parallelogram of the system. Let us add that this construction plainly gives all the arrangements in parallelograms that the system allows. For we are entirely free to choose $a'$, subject only to the plainly necessary restriction that no point lie between $a$ and $a'$, and we can then choose $b$ anywhere we please on the next parallel line.

Finally, if we have a system with the translation property containing at least four points not in the same plane, then \DWPage{II}{36}draw a plane through any three of its points that do not lie on a straight line. Since any translation parallel to this plane carries it into itself, what we have just shown tells us that the points in it form a system of the second order. Arrange this system in parallelograms in any way, then take one of the other points of the system in space nearest the plane and translate the system so that an arbitrary point in the plane goes to the point already chosen outside it. By repeating this motion and its opposite, we plainly get an arrangement of the given system in parallelepipeds. It is also clear that the construction has the requisite generality, since the first plane, the arrangement of the system of the second order in it, and finally the point in the next plane can all be chosen as we please.

To close this section, let us show that no matter how we divide up a given system of the second or third order, the parallelogram or parallelepiped on which each division is based always keeps the same area or volume. This is the geometrical meaning of the proposition that equivalent forms have equal determinants. Imagine a curve that closes on itself in the plane of a system of the second order, a circle for example. Denote the area it encloses by $z$ and the number of points inside it by $s$; it does not matter whether we count the points on the boundary or not. As the radius grows, the quotient $\frac{z}{s}$ plainly tends to the area of a fundamental parallelogram, so the proposition for systems of the second order follows, since $s$ and $z$ are independent of the way the system is arranged. The assertion for systems in space follows in exactly the same way.

\par\Needspace{7\baselineskip}%
\DWSection{\S~3.}

We shall now show that a system of the second order can always be arranged according to a fundamental parallelogram whose sides are no longer than its diagonals.

I. Let $o$ be an arbitrary point of the system. The other points of the system always come in pairs at equal distances from $o$ and in opposite \DWPage{II}{37}directions. Let $p$ be one of the points of the pair whose distance from $o$ is smaller than that of every other pair. If more than one pair shares the same shortest distance, choose $p$ at will from any of them. The given system consists of infinitely many congruent and equally spaced systems of the first order, one of which is the system containing $o$ and $p$. In one of the two systems neighboring this one, take the point $q$ nearest to $o$, or, if two points are at the same shortest distance, take either one at will. The parallelogram $poqr$ so formed has the required properties, since by construction $op \leqq oq$, $oq \leqq or$, $oq \leqq os = pq$. A fundamental parallelogram that satisfies these conditions will from now on be called \emph{reduced}.

\begin{center}
\setlength{\unitlength}{1mm}
\begin{picture}(92,56)
  \linethickness{0.45pt}
  \qbezier(3.0,49.4)(46.0,49.4)(89.0,49.4)
  \qbezier(3.0,4.6)(46.0,4.6)(89.0,4.6)
  \qbezier(26.0,27.0)(46.0,27.0)(66.0,27.0)
  \qbezier(33.2,49.4)(26.0,27.0)(18.8,4.6)
  \qbezier(53.2,49.4)(46.0,27.0)(38.8,4.6)
  \qbezier(73.2,49.4)(66.0,27.0)(58.8,4.6)
  \qbezier(33.2,49.4)(46.0,27.0)(58.8,4.6)
  \qbezier(53.2,49.4)(59.6,38.2)(66.0,27.0)
  \qbezier(26.0,27.0)(32.4,15.8)(38.8,4.6)
  \linethickness{0.55pt}
  \qbezier(56.00,36.14)(49.60,38.20)(43.20,40.26)
  \qbezier(43.20,40.26)(39.60,38.20)(36.00,36.14)
  \qbezier(36.00,36.14)(36.00,27.00)(36.00,17.86)
  \qbezier(36.00,17.86)(42.40,15.80)(48.80,13.74)
  \qbezier(48.80,13.74)(52.40,15.80)(56.00,17.86)
  \qbezier(56.00,17.86)(56.00,27.00)(56.00,36.14)
  \put(12.2,51.0){\makebox(0,0)[b]{$t$}}
  \put(33.2,51.0){\makebox(0,0)[b]{$s$}}
  \put(53.2,51.0){\makebox(0,0)[b]{$q$}}
  \put(73.2,51.0){\makebox(0,0)[b]{$r$}}
  \put(24.5,26.6){\makebox(0,0)[r]{$p'$}}
  \put(47.4,28.1){\makebox(0,0)[bl]{$o$}}
  \put(67.6,26.6){\makebox(0,0)[l]{$p$}}
  \put(18.0,2.8){\makebox(0,0)[t]{$r'$}}
  \put(38.0,2.8){\makebox(0,0)[t]{$q'$}}
  \put(58.8,2.8){\makebox(0,0)[t]{$s'$}}
  \put(57.2,36.1){\makebox(0,0)[l]{$\alpha$}}
  \put(43.0,41.6){\makebox(0,0)[b]{$\beta$}}
  \put(34.6,36.0){\makebox(0,0)[r]{$\gamma$}}
  \put(35.3,18.4){\makebox(0,0)[r]{$\alpha'$}}
  \put(49.0,12.2){\makebox(0,0)[t]{$\beta'$}}
  \put(57.2,17.4){\makebox(0,0)[l]{$\gamma'$}}
\end{picture}
\end{center}

II. We now have to establish the relations between such a parallelogram and the plane system to which it belongs. If $poqr$ is a reduced parallelogram, we may assume without loss of generality that the angle $poq$ is not obtuse, since otherwise the angle at $o$ in the adjoining parallelogram of the same arrangement is acute. We may likewise assume $op \leqq oq$. Then plainly $or > oq$, and we need consider only the condition $pq \geqq oq$. With this assumed, and setting for short $op = \sqrt{l}$, $oq = \sqrt{n}$, so that $l \leqq n$, we can state the relation between our parallelogram and the whole system of points as follows: the minimum distance of a point of the system from $o$ is $\sqrt{l}$, and once a point at this distance has been chosen, the second minimum in all remaining directions, that is, outside the straight line drawn from $o$ to the first point, is $\sqrt{n}$. This holds quite generally. What we have to add now, namely that the first minimum is attained only at $p$ (if we always mention only one of two opposite points) and the second only at $q$, holds with the following exceptions: \begin{enumerate} \item[1\textsuperscript{o}.] If $op < oq$, $oq = pq = os$, the first minimum is attained only at $p$, the second at $q$ and $s$. \item[2\textsuperscript{o}.] \DWPage{II}{38}If $op = oq$, $oq < pq = os$, the minima are equal, and $p$ and $q$ can be interchanged. \item[3\textsuperscript{o}.] If finally $op = oq = pq = os$, we can choose any of the points $p, q, s$ as the first point and then any of the others as the second. \end{enumerate} \noindent To prove what we have just asserted, since opposite points are always equally far from $o$, we plainly need only show that $q$ is nearer to $o$, \emph{first}, than all the other points on the line $sqr$, apart from the point $s$, whose distance from $o$ is given by the assumption $os = pq \geqq oq$, and, \emph{second}, than all the points on the subsequent parallel lines.

Since $pq \geqq op$, $pq \geqq oq$, and the angle $poq$ is not obtuse, neither the triangle $opq$ nor the triangle $oqs$ congruent to it has an obtuse angle. The perpendicular from $o$ to $qs$ therefore meets the line between $s$ and $q$ (inclusive), which settles the first point.

If we set
\[
\cos poq = \frac{m}{\sqrt{ln}},
\]
so that $m$ is nonnegative, we have
\[
\overline{pq}^2 = l - 2m + n \geqq \overline{oq}^2 = n,
\]
and consequently
\[
2m \leqq l, \qquad 2m \leqq n, \qquad 4m^2 \leqq ln.
\]
If we also set the square of the height of our parallelogram (taking $op = \sqrt{l}$ as the base) equal to $k$, we find for the square $\varDelta$ of its area
\[
\varDelta = lk = ln - m^2 \geqq \frac{3}{4}ln,
\]
and consequently
\[
\sqrt{k} \geqq \frac{1}{2}\sqrt{3n}.
\]
Thus the second parallel line is already at least $\sqrt{3n} = oq\sqrt{3}$ away, which proves the second point as well.

III. The successive minima $\sqrt{l}$, $\sqrt{n}$ are determined by the system itself, independently of any particular arrangement, and we have just seen that they equal the lengths of the sides of the reduced parallelogram. Thus if the system allows different arrangements of this kind, the sides of the reduced parallelograms will always keep the values $\sqrt{l}$ and $\sqrt{n}$. We will therefore get all possible fundamental parallelograms if we draw \DWPage{II}{39}lines from $o$ to all the nearest points (always excluding opposite points), then on one of the nearest parallel lines in each case take the nearest point or the two nearest points. Since it has just been proved in (II.) that this nearest point or these nearest points are nearer to $o$ than all points on the subsequent parallel lines, we can dispense with the condition that the second points be taken on the first parallel line. We will thus get all the possible arrangements of the system by joining $o$ in turn to all pairs of points at which the successive minima are attained. Taking (II.) into account, we see at once that in general, and in the second of the singular cases mentioned there, there is just one such arrangement of the system, while there are two in the first exceptional case and three in the third.

In our present notation the singular cases just mentioned correspond to the assumptions $2m = l < n$, $2m < l = n$, $2m = l = n$.

\par\Needspace{7\baselineskip}%
\DWSection{\S~4.}

So far we have dealt only with properties of the geometrical figures that can be viewed as the constructive representation of familiar propositions from the theory of forms, and that were already indicated in the paper cited in the introduction. We now have a different kind of problem to solve: given a system of the second order and a specified point $o$ of that system, find the part of the plane in which each point is nearer to $o$ than to any other point of the system. The condition for a point to lie no farther from $o$ than from another point $v$ is that it lie on the same side as $o$ of the perpendicular erected at the midpoint of $ov$. We must therefore pair $o$ with each of the other points of the system and construct the convex polygon formed by all the corresponding perpendiculars. But of these infinitely many perpendiculars only a limited number come into play, since the others do not meet the polygon determined by these. We keep all our earlier assumptions, so that in the reduced parallelogram $(poqr)$ we have $op \leqq oq$, the angle $poq$ is not obtuse, and $opq$, $oqp$ are acute. Under these assumptions it is easy to prove that we need consider \DWPage{II}{40}only the six vertices $p, q, s, p', q', s'$ of the four parallelograms that meet at $o$, and that in the special case where $poq$ is a right angle, even the perpendiculars corresponding to $s$ and $s'$ merely touch the figure we are to construct, as do those corresponding to $r$ and $r'$. Draw the straight lines $pq, os, p'q', os'$, and we get the congruent triangles
\[
poq, \quad qos, \quad sop', \quad p'oq', \quad q'os', \quad s'op.
\]
If we consider only the points $p, q, s, p', q', s'$, we have to erect perpendiculars at the midpoints of the lines from $o$ to these points, that is, to carry out the same construction as if we wanted to find the centers of the circumscribed circles of those triangles. Since none of the triangles contains an obtuse angle, any two successive perpendiculars will not meet outside the corresponding triangle. We thus get the hexagon $\alpha\beta\gamma\alpha'\beta'\gamma'$, with center $o$ and equal opposite angles and sides, as the region within which each point is nearer to $o$ than to any of the points $p, q, s, p', q', s'$. It is easy to see that, with the exception of $r$ and $r'$, the perpendiculars corresponding to the other points do not meet our hexagon. Because of symmetry, we need prove this only for the points on and above the line $pop'$. For the former it is clear; for the latter it will follow from the fact that their distance from $o$ is greater than the diameter of the circle circumscribed about the hexagon. If we call the square of its radius $\varrho$, we have
\[
4\varrho\varDelta = ln(l - 2m + n),
\]
from which, since $2m \leqq l$, $2m \leqq n$, $\varDelta \geqq \frac{3}{4}ln$, it follows that
\[
4\varrho \leqq \frac{4}{3}(l - 2m + n) \leqq \frac{8}{3}n.
\]
Now, as already noted, the square of the distance from $o$ for the points of the second and subsequent parallel lines is at least $3n$, so the only points left to consider are those on $tsqr$ apart from $s, q, r$. None of them, however, is nearer to $o$ than $t$, for which the square of the distance is $4l - 4m + n$. That this is greater than $4\varrho$ is clear at once on multiplying by $\varDelta$ and then taking into account the inequalities $2m \leqq l \leqq n$\footnote{The difference $4l - 4m + n - 4\varrho$, multiplied by $\varDelta$, can be written as
\[
4m^3 + n(l^2 - m^2) + ln(l - 2m) + l(ln - 4m^2),
\]
in which the first two terms are positive and the last two are nonnegative.\Sig{K.}}. As for the point $r$, we see in the same way that the square of its distance from $o$ is $l + 2m + n > 4\varrho$, with the sole \DWPage{II}{41}exception of the case where $m = 0$, when the corresponding perpendicular merely touches. We have thus proved that every point inside the hexagon $\alpha\beta\gamma\alpha'\beta'\gamma'$, and only such a point, lies nearer to $o$ than to any other point of the system. On each side the distance from $o$ equals the distance from a second point, which for $\alpha\beta$, for example, is the point $q$, and each vertex of the figure is at the same distance from $o$ and from two other points of the system. The last assertion changes only in the special case where the angle $poq$ is a right angle. Then $\beta$ and $\gamma$ coincide, as do $\beta'$ and $\gamma'$, and the hexagon becomes a rectangle whose vertices are equidistant from $o$ and from three other points of the system.

It goes without saying that we will always get the same hexagon, whichever reduced parallelogram we base the construction on in the singular cases where there is more than one, and likewise that the hexagons or quadrilaterals corresponding to all the points of the system are congruent and cover its entire plane.

We note also that, as is easy to see, the expression
\[
\varrho = \frac{ln(l - 2m + n)}{4(ln - m^2)}
\]
decreases if we hold $l$ and $n$ constant and let $m$ increase from zero to its limit $\frac{1}{2}l$, so that
\begin{equation*}
\tag{1}
\varrho \leqq \frac{1}{4}(l + n) \leqq \frac{1}{2}n.
\end{equation*}
The following inequality also holds:
\begin{equation*}
\tag{2}
2\varDelta(n - \varrho) \geqq ln^2.
\end{equation*}
Its truth is evident at once if we multiply by two, bring everything to one side, and then substitute $\varDelta = ln - m^2$, $4\varDelta\varrho = ln(l - 2m + n)$, which turns it into $ln(n - l) + 2mn(l - 2m)\Sic{8} \geqq 0$.

\par\Needspace{7\baselineskip}%
\DWSection{\S~5.}

We now come to our real subject and have to show that every system of the third order can be arranged according to a parallelepiped whose faces are reduced parallelograms and whose edges, equal in groups of four, do not exceed its diagonals.

Fix an arbitrary point $(0)$ of the system, then choose a point $(1)$ from the pair of opposite points for which the distance from $(0)$ \DWPage{II}{42}is a minimum, or at will from any of the pairs if several attain the minimum distance. Of all the points outside the line $(01)$, again choose one of the two nearest points, $(2)$, with the same freedom to choose among different pairs that share the shortest distance. Since in the whole system, except for the points on $(01)$, no point lies nearer to $(0)$ than $(2)$, the same holds in the plane $(102)$, and for the system contained in that plane $(102)$ is a reduced parallelogram (\S~3, III.). If we now take in one of the two nearest parallel planes the point nearest to $(0)$, or one of the nearest if more than one attains the minimum, and join $(0)$ to the chosen point $(3)$, then the parallelepiped with edges $(01)$, $(02)$, and $(03)$ will satisfy the requirement, as is easy to see. First, the construction gives $(01) \leqq (02) \leqq (03)$. By the bases of the parallelepiped we shall always mean the two opposite faces that contain the two edges no longer than the third, and we shall call the other four faces lateral faces. Since we have already proved that the bases are reduced, the double inequality just noted leaves us only to show that the four diagonals of the lateral faces and the four diagonals of the solid are no shorter than $(03)$. Now these eight diagonals, as we see at once, have the same lengths as the eight segments that can be drawn from $(0)$ to the eight points surrounding $(3)$ in the plane of the upper base, if for convenience we use this phrase for the eight vertices of the four parallelograms that meet at $(3)$. That none of these segments is shorter than $(03)$ follows from the condition by which $(3)$ was chosen.

Having seen that a system of the third order can always be arranged according to a reduced parallelepiped, we now have to establish the relations between such a parallelepiped and the system, and in particular to compare the distances of the points of the system from $(0)$. We set $(01) = \sqrt{a}$, $(02) = \sqrt{b}$, $(03) = \sqrt{c}$ and keep the assumption $a \leqq b \leqq c$ throughout.

1\textsuperscript{o}. In the plane of the base, matters stand as discussed above (\S~3, II.), so that the successive minima \DWPage{II}{43}of distance here always have the values $\sqrt{a}$, $\sqrt{b}$, with some freedom in choosing the points in the singular cases mentioned there.

2\textsuperscript{o}. Let us now consider the points outside the plane of the lower base, starting with those in the plane of the upper base. Since our parallelepiped is assumed to be reduced, the segment $(03)$ is no longer than any of the eight segments drawn from $(0)$ to the points surrounding $(3)$. So the foot of the perpendicular dropped from $(0)$ to the plane of the upper base is no farther from $(3)$ than from any of those eight points. This foot therefore does not lie outside the hexagon or quadrilateral constructed in the preceding section for $(3)$. Exceptionally, if the foot falls on a side, one of those eight points can be as near to it as the point $(3)$; if the foot coincides with a vertex, two can be (three if the polygon is a rectangle). All other points of the plane are farther from it. It follows that the shortest distance (equal to $\sqrt{c}$) from $(0)$ to a point in the upper base is in general attained only at the point $(3)$, but exceptionally it can be attained at one, two, or even three other points.

3\textsuperscript{o}. To deal with the parallel planes that follow, we must find a bound for the square $h$ of the perpendicular just mentioned. Since its foot does not lie outside the hexagon belonging to $(3)$, we have, if $\varrho$ denotes the square of the radius of the circumscribed circle,
\[
h \geqq c - \varrho.
\]
But by \S~4 we also have $\varrho \leqq \frac{1}{2}b \leqq \frac{1}{2}c$, so $h \geqq \frac{1}{2}c$. Since the second parallel plane is thus already at least $\sqrt{2c}$ away, all points above the upper base are at a distance from $(0)$ greater than $\sqrt{c}$.

Putting these results together, we see that the minimum distance for the whole system has the value $\sqrt{a}$, that once a point at this distance is chosen the minimum in all remaining directions is $\sqrt{b}$, and that finally, once the second point has also been fixed, the least distance from $(0)$ among the points outside the plane determined by $(0)$ and the first two points comes to $\sqrt{c}$. But although the successive minima $\sqrt{a}, \sqrt{b}, \sqrt{c}$ are always completely determined in magnitude, the same is true of their positions only with a few readily listed \DWPage{II}{44}exceptions. If, for example, $a \leqq b$, $b < c$, the first two points must be chosen in the lower base, where the singular cases mentioned in \S~3, II. can occur. The third point lies in the upper base, where it generally has a definite position but can occupy two, three, or four different positions in singular cases. It is just as easy to see what variations can arise in the other two cases, where $a < b = c$ or $a = b = c$.

We have shown that if there is a reduced parallelepiped with edges $\sqrt{a} \leqq \sqrt{b} \leqq \sqrt{c}$, the lengths of these edges turn out to be the successive minima of the system. It follows at once that if there are several reduced parallelepipeds according to which the system can be arranged, they will all agree in their edge lengths. It is also easy to show that three lines drawn from $(0)$ to points of the system, with lengths $\sqrt{a}, \sqrt{b}, \sqrt{c}$, are always the edges of a reduced parallelepiped, as long as they do not lie in one plane. All we need is the simple consideration we have already used in a similar case (\S~3, III.). Since we thus get all the reduced parallelepipeds of the system by constructing the successive minima in every possible way, it is clear that if this can be done in only \emph{one} way (including the case where two of the quantities $\sqrt{a}, \sqrt{b}, \sqrt{c}$ are equal, or all three are equal, but the three lines are completely fixed in position and only two or all three can be interchanged), the system in space allows only \emph{one} arrangement according to a reduced parallelepiped. In all other cases there are several such arrangements, based on parallelepipeds that may all differ from one another, or some or even all of which may be congruent. (Similarly, in the two singular cases mentioned above for a system of the second order, the reduced parallelograms on which the two or three different arrangements were based were congruent to one another.)

Thus to decide whether a system of the third order allows just one or more than one arrangement according to a reduced parallelepiped, we need to know only one arrangement of the system. The former case occurs always and only \DWPage{II}{45}when the reduced parallelepiped given by this arrangement is such that all the lines that must not be shorter than others are in fact longer than those others, that is, when all the diagonals of the faces are longer than the sides of those faces, and likewise all the diagonals of the parallelepiped are longer than the edges of the solid.

\par\Needspace{7\baselineskip}%
\DWSection{\S~6.}

In transferring the results of the preceding section to ternary forms, we shall assume, for uniformity and to avoid needless distinctions, that by interchanging the indeterminate elements of a ternary form
\begin{equation*}
\tag{1}
ax^2 + by^2 + cz^2 + 2a'yz + 2b'xz + 2c'xy
\end{equation*}
or changing their signs, which does not take the form out of its class, we have put it in a shape that meets the following conditions. First, $a \leqq b \leqq c$. Second, among the coefficients $a', b', c'$, unless all three are nonzero and negative, none has a negative sign. Third, apart from the signs, if $b = c$, then $c'$ is no larger than $b'$; if $a = b$, then $b'$ is no larger than $a'$; and finally, if $a = b = c$, then neither is $c'$ larger than $b'$ nor is $b'$ larger than $a'$. As is easy to see, these conditions can always be met in only one way. Introducing them has the advantage that, just as even without them there is a completely determined parallelepiped for every ternary form, there is now also an analytic expression for every parallelepiped whose coefficients are completely determined in order and sign as well. With this assumed, we call the form (1), for which we therefore have $a \leqq b \leqq c$, \emph{reduced} if it corresponds to a reduced parallelepiped. Since the diagonals of the faces must not be shorter than their sides, we have
\[
a \pm 2c' + b \geqq b, \qquad a \pm 2b' + c \geqq c, \qquad b \pm 2a' + c \geqq c.
\]
If we set $\sigma = -1$ when $a', b', c'$ are all negative, and otherwise $\sigma = 1$, these conditions are equivalent to
\begin{equation*}
\tag{2}
a \geqq 2c'\sigma, \qquad a \geqq 2b'\sigma, \qquad b \geqq 2a'\sigma,
\end{equation*}
and only when the equality sign holds will one of the diagonals in the corresponding parallelogram equal a side. The conditions on the diagonals of the parallelepiped give
\[
a + b + c + 2a'\varepsilon + 2b'\delta + 2c'\delta\varepsilon \geqq c \qquad (\delta = \pm 1,\ \varepsilon = \pm 1),
\]
\DWPage{II}{46}where the signs in $\delta = \pm 1$, $\varepsilon = \pm 1$ may be chosen arbitrarily. Consider first the case in which none of the coefficients $a', b', c'$ is negative. Taking into account the four combinations of signs and the fact that when $a$ and $b$ are equal, $b' \leqq a'$, we see at once that our inequality is always satisfied by virtue of the conditions already found. The limiting case of equality, in which a diagonal equals the edge $\sqrt{c}$, can occur only once and only if one of the quantities $b', c'$ is zero and at the same time both the condition in (2) concerning the other of the two quantities $b', c'$ and the one containing $a'$ give the limiting case of equality. If $a', b', c'$ are negative, our inequality is always satisfied, and in such a way that the limiting case cannot occur, except when $\delta = \varepsilon = 1$. We must therefore impose the new condition
\begin{equation*}
\tag{3}
a + b + 2a' + 2b' + 2c' \geqq 0,
\end{equation*}
where again the lower sign refers to the case in which a diagonal equals the edge $\sqrt{c}$.

If the conditions (2) just derived and, when $a', b', c'$ are negative, condition (3) as well are satisfied without the limiting case of equality in any of the inequalities, the class to which the form belongs will contain no second form different from it, with or without equality signs in the defining conditions. For, as we noted at the end of the preceding section, the corresponding system of points can be arranged according to only \emph{one} reduced parallelepiped. Things are different if the upper signs do not hold in all the conditions. In that case there can be several reduced forms in the same class, and they can then be derived from one of them. It will be enough to show this for one main case. We choose the case where $b < c$.

Suppose first that $a > 2c'\sigma$. Then only the direction of the edge $\sqrt{c}$ can change, namely if there are one or more other points in the plane of the upper base whose distance from the vertex is $\sqrt{c}$. If $\xi, \eta, 1$ are the values of the elements corresponding to one such point, then directing the third edge toward it leaves all the coefficients except $a', b'$ unchanged. The former becomes $a' + c'\xi + b\eta$ and the latter $b' + a\xi + c'\eta$, as we can readily see with almost no calculation. From the preceding enumeration we now have the following values of $\xi, \eta$ \DWPage{II}{47}that satisfy the condition: if $a = 2b'\sigma$, then
\[
\xi = -\sigma, \qquad \eta = 0;
\]
if $b = 2a'\sigma$, then
\[
\xi = 0, \qquad \eta = -\sigma;
\]
if $a = 2b'$, $b = 2a'$, $c' = 0$ all hold at once, then
\[
\xi = -1, \qquad \eta = -1;
\]
and if $a', b', c'$ are negative and satisfy the equation $a + b + 2a' + 2b' + 2c' = 0$, then
\[
\xi = 1, \qquad \eta = 1.
\]
Corresponding to these four assumptions, then, $a', b'$ must be changed into
\[
a' - c'\sigma,\ b' - a\sigma(= -b'); \quad -a',\ b' - c'\sigma; \quad -a',\ -b'; \quad a' + b + c',\ a + b' + c'.
\]
We can set aside the third case and, in general, the assumption $c' = 0$, since it gives a new form that plainly coincides with the form we started from once we make the sign changes prescribed at the beginning of this section. Under each of our three other assumptions, after making the required sign changes, we get a new reduced form belonging to the same class (if it does not coincide with the original), and we get two such forms if two of our assumptions hold at once. That finishes the enumeration of the forms, since all three assumptions plainly cannot hold at once. If, still assuming $b < c$, we had had $a = 2c'\sigma$, we would have had to turn the second edge in the base if $a < b$, and, for $a = b$, also let the first edge move into the original position of the second. We would then have had to combine this one new position or these two new positions of the first two edges with all the directions of the third, including the original one.

We can easily remedy the inconvenience of having several reduced forms in the same class in singular cases, and remove these exceptions by adding certain secondary conditions for such cases to the general definition. These conditions are easy to find if, for example, we require that the last coefficient $c'$, if not completely determined, take the smallest absolute value it can have among the reduced forms of the class, and then do the same for $b'$. To give an example, let us take from the singular cases dealt with above the one in which $b < c$ and none of the three conditions (2) holds with the lower sign, but the three negative \DWPage{II}{48}values $a', b', c'$ satisfy the equation
\[
a + b + 2a' + 2b' + 2c' = 0.
\]
By what we have just said, $c'$ is determined, and there are only two reduced forms in this case. If $a'$ and $b'$ are the values of the fourth and fifth coefficients in one of them, then in the other they are $a' + b + c'$, $a + b' + c'$, or rather, since these last values are plainly positive while $c'$ is negative and we must therefore change $z$ to $-z$ to satisfy the sign convention, they are $-(a' + b + c')$, $-(a + b' + c')$. As we would expect, these values, when substituted for $a', b'$, again satisfy the equation
\[
a + b + 2a' + 2b' + 2c' = 0,
\]
and the values $a', b'$ are recovered from them in the same way that they themselves were obtained from $a', b'$. Since the fifth coefficient thus admits only the two negative values $b'$ and $-(a + b' + c')$, whose sum is $-a - c'$, we see that if we add
\[
-b' \leqq \frac{1}{2}(a + c')
\]
to the defining conditions, the class will contain just \emph{one} reduced form.

In closing the paper, let us derive from our principles a beautiful theorem that \scn{Seeber} found by induction and \scn{Gauss} proved in the notice we have mentioned so often. According to this theorem, in a reduced form the product of the first three coefficients is no greater than twice the absolute value of the determinant.

Since the absolute value of the determinant equals the square of the volume of the parallelepiped corresponding to the form, the inequality to be proved, in the notation used in \S~5, 3\textsuperscript{o}, is
\[
abc \leqq 2\varDelta h,
\]
where $\varDelta$ denotes the square of the area of the base. Set
\[
c = b + t,
\]
so that $t$ is nonnegative. If we take the inequality found in \S~5, 3\textsuperscript{o},
\[
h \geqq c - \varrho = b - \varrho + t,
\]
multiply it by $2\varDelta$, and then subtract the equation
\[
abc = ab^2 + abt,
\]
we get
\[
2\varDelta h - abc \geqq 2\varDelta(b - \varrho) - ab^2 + (2\varDelta - ab)t.
\]
By the inequality proved at the end of \S~4, $2\varDelta(b - \varrho) - ab^2$ is nonnegative, and $2\varDelta - ab \geqq \frac{1}{2}ab$ is positive. The theorem follows.

\DWRule

\par\Needspace{24\baselineskip}%
\DWItemTitle{06_mean_values}{VI}{49}{On the determination of mean values in the theory of numbers.}{By G.~Lejeune Dirichlet.\\ Abhandlungen der Königlich Preussischen Akademie der Wissenschaften, 1849, pp.~69--83.}{On the determination of mean values in the theory of numbers}

\begin{center}
\DWPage{II}{51}{\large\bfseries On the determination of mean values in the theory of numbers.\par}\vspace{0.35em}
{\small [Read to the Academy of Sciences on August~9, 1849\footnotemark.]}
\end{center}
\footnotetext{The notice about it in the report of the Academy for 1849, p.~218, says: ``Mr.~Dirichlet read a paper \emph{on the determination of mean values} in the theory of numbers.''\Sig{K.}}

Although the functions considered in the theory of numbers can hardly ever be represented by analytical expressions and seem to progress without any rule at all, the farther we follow their sequence, the more regular their mean values turn out to be. That is, there are definite, simple expressions that represent the course of these mean values with ever increasing accuracy, just as one curve comes ever closer to the course of another for which it is the asymptote. Toward the end of the fifth section of the \emph{Disquisitiones arithmeticae}, in particular, one finds several most remarkable expressions of this kind relating to the theory of quadratic forms. Since these interesting results, given there only in passing and without proof, have yet to be proved, and no methods at all are known for treating similar questions, I began several years ago to look for suitable means of doing so. But apart from a few new results, I published nothing of the work I did then\footnote{Cf. p.~351 and p.~372 of vol.~I of this edition of G.~Lejeune Dirichlet's works.\Sig{K.}}, because I saw a chance that by pursuing it I could simplify the treatment of such problems considerably further and, in particular, make it independent of integral calculus. Other investigations then drew me away from this subject for a long time. When I took it up again, I found that in many cases one can arrive at the asymptotic expression for the mean value by quite elementary arguments based on \DWPage{II}{52}a very simple transformation of a series. For now I will confine myself to a series of problems for which this method alone suffices. In a subsequent paper I will take up more difficult problems, whose solution requires combining the transformation just mentioned with other methods.

\par\Needspace{7\baselineskip}%
\DWSection{1.}

To bring out the role of the transformation on which the solution of the problems treated in this paper chiefly depends, it seems best to begin at once with one of the simplest questions, carry its solution as far as we can without the transformation, and then use it to complete the solution.

Let $f(n)$ denote the number of divisors of the integer $n$, and let us set ourselves the task of determining the so-called summatory term of this function, that is, the sum
\[
  f(1) + f(2) + \cdots + f(n) = F(n).
\]
If $s$ is an integer $\leqq n$, a unit corresponding to the divisor $s$ occurs in as many terms of our sum as there are multiples of $s$ among the numbers $1, 2, \ldots, n$. Now the number of these multiples is $\floor{\frac{n}{s}}$, if, here and throughout, we use square brackets to denote the greatest integer contained in the value within them. It follows that
\[
  F(n) = \Dsum_{1}^{n}\floor{\frac{n}{s}},
\]
where the sum runs over $s$. This equation gives us at once an approximate value, that is, an asymptotic expression for $F(n)$. Since $\frac{n}{s}$ exceeds the integer $\floor{\frac{n}{s}}$ by less than one, we have, up to an error that cannot exceed $n$,
\[
  F(n) = n\Dsum_{1}^{n}\frac{1}{s}.
\]
Now
\[
  \Dsum_{1}^{n}\frac{1}{s} = \log n + C + \frac{1}{2n} + \cdots,
\]
\DWPage{II}{53}where $C = 0.5772156\ldots$. But since the last expression for $F(n)$ already carries an error of order $n$, only the first term of the infinite series is to be retained, and we see that the equation
\[
  F(n) = n\log n
\]
is accurate only up to an error of the first order, though it is easy enough to give a bound that the error cannot exceed. Whether the function, which is of order $n\log n$, has a term of order $n$ with a constant coefficient in its asymptotic expression, or in other words whether $\frac{1}{n}F(n) - \log n$ approaches a fixed limit as $n$ grows, cannot be decided in this way.

\par\Needspace{7\baselineskip}%
\DWSection{2.}

The transformation already mentioned, which we now come to, rests on a simple observation. The terms of the series
\[
  \floor{\frac{n}{1}},\quad \floor{\frac{n}{2}},\quad \ldots,\quad \floor{\frac{n}{s}},\quad \ldots,
\]
which ends at the $n^{\text{th}}$ term, decrease very rapidly at first, but from a certain point on each term is either equal to the next or exceeds it by one. This will obviously happen as soon as the difference
\[
  \frac{n}{s} - \frac{n}{s+1} = \frac{n}{s(s+1)}
\]
is one or a proper fraction. Thus if we find the smallest integer $\mu$ satisfying $\mu(\mu+1)\geqq n$, the stated property will hold from the $\mu^{\text{th}}$ term inclusive at the latest. But since it makes no difference for our purpose whether the proposed transformation takes in one more term or one less, for simplicity we choose for $\mu$ the integer that is either equal to the root $\sqrt{n}$ or, if that root is irrational, immediately above it. Thus
\[
  \mu^2 \geqq n,
\]
and consequently $\mu(\mu+1) > n$. If we now put
\[
  \floor{\frac{n}{\mu}} = \nu,
\]
\DWPage{II}{54}where, as is easy to see, $\nu$ can differ from $\mu$ by at most 2, and let $t$ be any one of the numbers $\nu, \nu-1, \ldots, 2, 1$, we can easily find the index $s$ of the last term $\floor{\frac{n}{s}}$ with value $t$, which is therefore followed by a term with value $t-1$. The index we want is given by the two conditions
\[
  \frac{n}{s} \geqq t, \qquad \frac{n}{s+1} < t,
\]
from which it follows at once that
\[
  s \leqq \frac{n}{t}, \qquad s+1 > \frac{n}{t}, \qquad \text{i.e.,}\quad s = \floor{\frac{n}{t}}.
\]

Consider now the sum
\[
  \floor{\frac{n}{1}}\varphi(1) + \floor{\frac{n}{2}}\varphi(2) + \cdots + \floor{\frac{n}{p}}\varphi(p),
\]
where of course $p$ is taken to be greater than $\mu$ and no greater than $n$, or rather only the part of the sum that starts at the $\mu^{\text{th}}$ term:
\[
  \floor{\frac{n}{\mu}}\varphi(\mu) + \cdots + \floor{\frac{n}{s}}\varphi(s) + \cdots + \floor{\frac{n}{p}}\varphi(p).
\]
We can transform this part by bringing together in partial sums the terms for which $\floor{\frac{n}{s}}$ has the same value and then adding all the partial sums.

For greater uniformity, let us leave the term corresponding to $s=\mu$ out of the first partial sum, put it with the first $\mu-1$ terms already set apart, and set
\[
  \floor{\frac{n}{p}} = q.
\]
Then, as we have just seen, the successive partial sums extend as follows: 
\[
\hbox{\small\setlength{\arraycolsep}{2.5pt}$\begin{array}{lcclcccccccll}
  s=\mu & \text{excl.} & \text{to} & s=\floor{\frac{n}{\nu}} & \text{incl.,} & \text{and} & \text{the} & \text{corresponding} & \text{value} & \text{of} & \floor{\frac{n}{s}} & \text{is} & \nu,\\[0.5em]
  s=\floor{\frac{n}{\nu}} & \text{''} & \text{''} & s=\floor{\frac{n}{\nu-1}} & \text{''} & \text{''} & \text{''} & \text{''} & \text{''} & \text{''} & \floor{\frac{n}{s}} & \text{''} & \nu-1,\\[0.5em]
  s=\floor{\frac{n}{\nu-1}} & \text{''} & \text{''} & s=\floor{\frac{n}{\nu-2}} & \text{''} & \text{''} & \text{''} & \text{''} & \text{''} & \text{''} & \floor{\frac{n}{s}} & \text{''} & \nu-2,\\[0.3em]
  \multicolumn{13}{c}{\dotfill}\\[0.3em]
  s=\floor{\frac{n}{q+1}} & \text{''} & \text{''} & s=p & \text{''} & \text{''} & \text{''} & \text{''} & \text{''} & \text{''} & \floor{\frac{n}{s}} & \text{''} & q.
\end{array}$}
\] \noindent\DWPage{II}{55}If $\psi(s)$ denotes the summatory term of the function $\varphi(s)$, so that
\[
  \psi(s) = \sum_{h=1}^{h=s}\varphi(h),
\]
the values of the partial sums are
\begin{gather*}
  \nu\left(\psi\floor{\frac{n}{\nu}} - \psi(\mu)\right),\qquad
  (\nu-1)\left(\psi\floor{\frac{n}{\nu-1}} - \psi\floor{\frac{n}{\nu}}\right),\\[0.3em]
  (\nu-2)\left(\psi\floor{\frac{n}{\nu-2}} - \psi\floor{\frac{n}{\nu-1}}\right),\quad
  \ldots,\quad
  q\left(\psi(p) - \psi\floor{\frac{n}{q+1}}\right),
\end{gather*}
which together give the expression
\[
  -\nu\psi(\mu) + \psi\floor{\frac{n}{\nu}} + \psi\floor{\frac{n}{\nu-1}} + \cdots + \psi\floor{\frac{n}{q+1}} + q\psi(p).
\]
We thus arrive at the general transformation formula
\begin{equation}
  \Dsum_{1}^{p}\floor{\frac{n}{s}}\varphi(s)
  = q\psi(p) - \nu\psi(\mu) + \Dsum_{1}^{\mu}\floor{\frac{n}{s}}\varphi(s)
  + \Dsum_{q+1}^{\nu}\psi\floor{\frac{n}{s}}.
  \tag{$a$}
\end{equation}

The case that comes up most often when we use this equation is $p=n$ and hence $q=1$. On this assumption we have
\begin{equation}
  \Dsum_{1}^{n}\floor{\frac{n}{s}}\varphi(s)
  = -\nu\psi(\mu) + \Dsum_{1}^{\mu}\floor{\frac{n}{s}}\varphi(s)
  + \Dsum_{1}^{\nu}\psi\floor{\frac{n}{s}}.
  \tag{$b$}
\end{equation}
As we can see, the advantage of this transformation is that it reduces a series with $n$ terms, each containing an expression of the form $\floor{\frac{n}{s}}$, to two others in which the number of terms also containing $\floor{\frac{n}{s}}$ is brought down to the order of $\sqrt{n}$. A similar transformation is still possible if we replace the denominator $s$ in the expression $\floor{\frac{n}{s}}$ by an increasing function of $s$. But as we have no need of that degree of generality for our present purpose, we will confine ourselves to the more special form of series just considered.

\par\Needspace{7\baselineskip}%
\DWSection{3.}

If we now return to the problem treated in Art.~1, we find, on putting $\varphi(s)=1$ and hence $\psi(s)=s$ in equation $(b)$, that
\[
  F(n) = \Dsum_{1}^{n}\floor{\frac{n}{s}}
  = -\mu\nu + \Dsum_{1}^{\mu}\floor{\frac{n}{s}} + \Dsum_{1}^{\nu}\floor{\frac{n}{s}}.
\]
\DWPage{II}{56}If we put $\frac{n}{s}$ in place of $\floor{\frac{n}{s}}$ in the two sums, the error is only of order $\sqrt{n}$, and since to the same accuracy we also have
\[
  n\Dsum_{1}^{\mu}\frac{1}{s} = n\Dsum_{1}^{\nu}\frac{1}{s} = \tfrac{1}{2}n\log n + Cn,\qquad \mu\nu = n,
\]
it follows, up to an error of order $\sqrt{n}$, that
\[
  F(n) = n\log n + (2C-1)n.
\]

From the asymptotic expression we have just found for the function $F(n)$ it is easy to derive an expression for the mean value of the number of divisors. For greater clarity, write the equation in the form
\[
  F(n) = n\log n + (2C-1)n + \zeta\sqrt{n},
\]
where $\zeta$, though unknown, remains in absolute value below a fixed bound, which could easily be given, however large $n$ may be. Replace $n$ by $n+s$, so that $\zeta$ becomes $\zeta'$, and divide the difference of the two equations by $s$. For the arithmetic mean of the numbers of factors corresponding to the $s$ numbers $n+1, n+2, \ldots, n+s$ we get
\[
  \log(n+s) + 2C - 1 + \frac{n}{s}\log\left(1+\frac{s}{n}\right)
  + \frac{\zeta'\sqrt{n+s}-\zeta\sqrt{n}}{s}.
\]
Now let $\frac{s}{\sqrt{n}}$ grow beyond all bounds. The last term then approaches zero: that is, the difference between the arithmetic mean just mentioned and the expression made up of the other terms becomes smaller than any assignable quantity. If we add the assumption that $\frac{n}{s}$ too grows beyond all bounds, we get for the mean under these two assumptions the very simple asymptotic value
\[
  \log n + 2C.
\]
As is easy to see, this still holds if $n$, instead of denoting the number immediately preceding the sequence of $s$ numbers over which the mean is taken, coincides with one of those numbers. For if $m$ is one of them, we have $n+t=m$, with $t\leqq s$, and under the preceding assumption the difference $\log m - \log n$ approaches zero.

\par\Needspace{7\baselineskip}%
\DWSection{4.}

\leavevmode \DWPage{II}{57}The equation found above,
\[
  \Dsum_{1}^{n}\floor{\frac{n}{s}} = n\log n + (2C-1)n,
\]
in which the error is of order $\sqrt{n}$, suggests a point that we will pause over for a moment. Since on the other hand
\[
  \Dsum_{1}^{n}\frac{n}{s} = n\log n + Cn,
\]
with an error that never exceeds a fixed bound for any $n$, we have, up to an error of order $\sqrt{n}$,
\[
  \Dsum_{1}^{n}\left(\frac{n}{s} - \floor{\frac{n}{s}}\right) = (1-C)n.
\]
The arithmetic mean of the values of the difference
\[
  \frac{n}{s} - \floor{\frac{n}{s}}
\]
corresponding to $s = 1, 2, \ldots, n$ is therefore $1-C$, which is less than $\tfrac{1}{2}$. This suggests that if we divide $n$ in turn by these numbers, the remainder will more often be less than half the divisor than equal to it or greater than it. Let us try to verify this conjecture and determine the ratio in which the numbers $1, 2, \ldots, n$ fall into the two groups.

The number $s$ gives the first or the second case according as
\[
  \frac{n}{s} - \floor{\frac{n}{s}} < \tfrac{1}{2} \qquad \text{or} \qquad \geqq \tfrac{1}{2}.
\]
Thus we have
\[
  \floor{\frac{2n}{s}} - 2\floor{\frac{n}{s}} = 0 \qquad \text{or} \qquad \floor{\frac{2n}{s}} - 2\floor{\frac{n}{s}} = 1
\]
in the first and second cases, respectively, so the number of integers in the second group is given by the expression
\[
  \Dsum_{1}^{n}\floor{\frac{2n}{s}} - 2\Dsum_{1}^{n}\floor{\frac{n}{s}},
\]
whose second term has already been determined above. To \DWPage{II}{58}find the first, we use equation $(a)$, replacing $n$ by $2n$ and setting $p=n$, $q=2$, $\varphi(s)=1$, $\psi(s)=s$. This gives
\[
  \Dsum_{1}^{n}\floor{\frac{2n}{s}}
  = 2n - \mu\nu + \Dsum_{1}^{\mu}\floor{\frac{2n}{s}} + \Dsum_{3}^{\nu}\floor{\frac{2n}{s}}.
\]

Since $\mu$ is the integer immediately above $\sqrt{2n}$ and $\nu = \floor{\frac{2n}{\mu}}$, $\mu\nu$ differs from $2n$ only by a quantity of order $\sqrt{n}$, and the first two terms cancel. The value of the first sum, still neglecting quantities of order $\sqrt{n}$, is given by the equation
\[
  \Dsum_{1}^{\mu}\floor{\frac{2n}{s}} = 2n\Dsum_{1}^{\mu}\frac{1}{s} = 2n(\log\mu + C) = n\log 2n + 2Cn.
\]
The same value would hold for the second sum if it were not missing the two terms corresponding to $s=1$ and $s=2$. So to find $\Dsum_{1}^{n}\floor{\frac{2n}{s}}$, we double the expression just found and subtract $\floor{\frac{2n}{1}} + \floor{\frac{2n}{2}} = 3n$. We thus find for the number of integers in the second group
\[
  (\log 4 - 1)n,
\]
and hence for the number in the first group
\[
  (2 - \log 4)n.
\]
For large $n$, then, the number of divisors with the first property is to the number with the second as $2-\log 4$ is to $\log 4-1$.

\par\Needspace{7\baselineskip}%
\DWSection{5.}

Let us now consider the function $f(n)$ that gives the sum of the divisors of $n$, or rather, to begin with, the sum formed from it, just as in No.~1:
\[
  F(n) = f(1) + f(2) + \cdots + f(n).
\]
By reasoning much as we did there, we find
\[
  F(n) = \Dsum_{1}^{n} s\floor{\frac{n}{s}}.
\]
Equation $(b)$ then gives
\[
  F(n) = -\tfrac{1}{2}(\mu^2+\mu)\nu + \Dsum_{1}^{\mu} s\floor{\frac{n}{s}}
  + \tfrac{1}{2}\Dsum_{1}^{\nu}\left(\floor{\frac{n}{s}}^2 + \floor{\frac{n}{s}}\right).
\]

\leavevmode \DWPage{II}{59}To see the order of the quantities that we must leave out because they cannot be determined fully, consider first the first part of the last sum. If we put
\[
  \floor{\frac{n}{s}} = \frac{n}{s} - \varepsilon,
\]
where $\varepsilon$ is a positive proper fraction depending on $n$ and $s$, we have
\[
  \Dsum_{1}^{\nu}\floor{\frac{n}{s}}^2
  = \Dsum_{1}^{\nu}\frac{n^2}{s^2} - 2\Dsum_{1}^{\nu}\frac{n}{s}\varepsilon + \Dsum_{1}^{\nu}\varepsilon^2.
\]
The second and third terms, which cannot exceed orders $n\log n$ and $\sqrt{n}$, respectively, have to be left out because they contain the fraction $\varepsilon$, which cannot be expressed analytically. Hence the second part of the sum, namely $\Dsum_{1}^{\nu}\floor{\frac{n}{s}}$, which we determined above and which is of order $n\log n$, is also to be left out, although it can be given exactly down to and including the first order. Further, neglecting the first order, we have
\[
  (\mu^2+\mu)\nu = n^{\frac{3}{2}},\qquad \Dsum_{1}^{\mu} s\floor{\frac{n}{s}} = n^{\frac{3}{2}}.
\]
Thus, up to an error of order $n\log n$,
\[
  F(n) = \tfrac{1}{2}n^{\frac{3}{2}} + \tfrac{1}{2}n^2\Dsum_{1}^{\nu}\frac{1}{s^2}.
\]
Now on the other hand, by a known formula,
\[
  \Dsum_{1}^{\nu}\frac{1}{s^2} = \frac{\pi^2}{6} - \frac{1}{\nu} + \frac{1}{2\nu^2} - \cdots,
\]
and so, with terms of the first order excluded,
\[
  \tfrac{1}{2}n^2\Dsum_{1}^{\nu}\frac{1}{s^2} = \frac{\pi^2}{12}n^2 - \tfrac{1}{2}n^{\frac{3}{2}}.
\]
We finally arrive at the equation
\[
  F(n) = \frac{\pi^2}{12}n^2,
\]
in which the error does not exceed the order of $n\log n$.

If we use the expression just found to determine the mean value of $f(n)$, we find for this mean value, namely for
\[
  \frac{1}{s}\bigl(f(n+1) + \cdots + f(n+s)\bigr),
\]
\DWPage{II}{60}the asymptotic expression
\[
  \frac{\pi^2}{6}n,
\]
provided that $s$ and $n$ grow together in such a way that
\[
  \frac{n}{s} \qquad \text{and} \qquad \frac{s}{\log n}
\]
both grow beyond every finite bound. This result, however, as is easy to see, means something quite different from the one found at the end of No.~3. There the difference between the true mean value and its asymptotic expression became smaller than any given quantity. Here this holds only for the ratio of that difference to the true or approximate mean value.

\par\Needspace{7\baselineskip}%
\DWSection{6.}

In the problems treated so far, to which there seems no point in adding others that can be solved in much the same way, the function to be determined approximately was already in the form of the series $(a)$. In other cases the function is given by an equation containing such a series, with the function we want to determine appearing in its general term, so that all we know is a recurrent relation between successive values of the function. The simplest example of this kind is the function $\varphi(n)$, which counts how many of the numbers $1, 2, \ldots, n$ are relatively prime to $n$ and plays so large a part in the theory of numbers. As is well known, the expression for this function is
\[
  \varphi(n) = n\left(1-\frac{1}{a}\right)\left(1-\frac{1}{b}\right)\left(1-\frac{1}{c}\right)\cdots,
\]
where $a, b, c, \ldots$ are the distinct primes dividing $n$. But this formula does not suit our investigation, and we must take another starting point. We start from the familiar equation
\[
  \Dsum \varphi(\delta) = n,
\]
where the sum runs over all the divisors $\delta$ of $n$. If we add this equation and the corresponding ones for $n-1, n-2, \ldots, 1$, the term $\varphi(s)$, with $s\leqq n$, will occur on the left \DWPage{II}{61}as often as the sequence $1, 2, \ldots, n$ contains a multiple of $s$, that is, $\floor{\frac{n}{s}}$ times. Thus
\[
  \Dsum_{1}^{n}\floor{\frac{n}{s}}\varphi(s) = \tfrac{1}{2}n^2 + \tfrac{1}{2}n.
\]

Before we go on, let us return for a moment to formula $(b)$ and note that for some problems, including the one treated in No.~5, it saves work if the transformation takes in the whole series, although we then lose the advantage, indispensable in other cases, of bringing the number of terms down to a lower order. To get the formula modified in this way, consider that the value $t$, when $t$ can be any of the numbers $1, 2, 3, \ldots, n$, will not always occur among the terms
\[
  \floor{\frac{n}{1}},\quad \floor{\frac{n}{2}},\quad \ldots,\quad \floor{\frac{n}{s}},\quad \ldots,\quad \floor{\frac{n}{n}},
\]
because these terms decrease very rapidly at the beginning of the series. But there will always be one and only one term that is no less\Sic{9} than $t$ and is followed by another whose value is less than $t$. The index $s$ of this term must, as above, satisfy the inequalities
\[
  \frac{n}{s} \geqq t, \qquad \frac{n}{s+1} < t,
\]
from which it follows that
\[
  s = \floor{\frac{n}{t}}.
\]
Thus in general $\floor{\frac{n}{s}} = t$ from $s = \floor{\frac{n}{t+1}}$ exclusive to $s = \floor{\frac{n}{t}}$ inclusive, and the sum of all terms in which $\floor{\frac{n}{s}}$ has the value $t$ is
\[
  \left(\psi\floor{\frac{n}{t}} - \psi\floor{\frac{n}{t+1}}\right)t.
\]
This expression vanishes, and still holds, when no such terms exist, that is, when $\floor{\frac{n}{t}} = \floor{\frac{n}{t+1}}$. Adding the values of the expression for $t = 1, 2, \ldots, n$ and noting that for $t=n$ the term $\psi\floor{\frac{n}{t+1}}$ must obviously be set equal to zero, we get
\begin{equation}
  \Dsum_{1}^{n}\floor{\frac{n}{s}}\varphi(s) = \Dsum_{1}^{n}\psi\floor{\frac{n}{s}},
  \tag{$c$}
\end{equation}
\DWPage{II}{62}and this is the transformation we will now use for our problem. With it, our equation above becomes
\[
  \Dsum_{1}^{n}\psi\floor{\frac{n}{s}} = \tfrac{1}{2}n^2 + \tfrac{1}{2}n.
\]
It is soon clear that the asymptotic expression for $\psi(n)$ will have the form $\alpha n^2$, where $\alpha$ is a constant. We could initially leave this constant undetermined in the proof that follows, and the value $\alpha = \frac{3}{\pi^2}$ would then emerge as we go. But since this value too is easy to foresee, for brevity we will consider the expression $\frac{3}{\pi^2}n^2$ right away. Whatever the still unknown function $\psi(n)$ may be, we can always put
\[
  \psi(n) = \frac{3}{\pi^2}n^2 + \zeta\chi(n),
\]
where $\zeta$ also depends on $n$, and the function $\chi(n)$ is to be chosen arbitrarily subject only to remaining positive throughout, increasing with its argument, and not vanishing at the argument value $n=1$. Suppose we choose $\chi(n)$ in the stated way and then substitute in our equation for $n$ all values from $n=1$ to $n=N$. The corresponding values of $\zeta$ will all be finite. Let $A$ be the greatest of the absolute values so found for $\zeta$. With this understood, we put our equation in the form
\[
  \psi(n) = -\Dsum_{2}^{n}\psi\floor{\frac{n}{s}} + \tfrac{1}{2}n^2 + \tfrac{1}{2}n
\]
and consider the values of $n$ between $n=N+1$ and $n=2N$. Since $\floor{\frac{n}{s}}$ in the sum does not exceed $N$, we see that the part of our sum arising from substituting the second term of the expression assumed above for $\psi(n)$ is less in absolute value than
\[
  A\Dsum_{2}^{n}\chi\left(\frac{n}{s}\right).
\]
The part coming from the first term, namely
\[
  \frac{3}{\pi^2}\Dsum_{2}^{n}\floor{\frac{n}{s}}^2,
\]
\DWPage{II}{63}becomes, if we again put $\floor{\frac{n}{s}} = \frac{n}{s} - \varepsilon$,
\[
  \frac{3n^2}{\pi^2}\Dsum_{2}^{n}\frac{1}{s^2}
  - \frac{6n}{\pi^2}\Dsum_{2}^{n}\frac{\varepsilon}{s}
  + \frac{3}{\pi^2}\Dsum_{2}^{n}\varepsilon^2.
\]
Now
\[
  \Dsum_{2}^{n}\frac{1}{s^2} = \frac{\pi^2}{6} - 1 + \tau,
\]
where $\tau$ is of order $\frac{1}{n}$. Since the other two sums cannot exceed orders $\log n$ and $n$, respectively, we get an equation
\[
  \psi(n) = \frac{3}{\pi^2}n^2 + \xi
\]
in which $\xi$ is less in absolute value than
\[
  Pn\log n + A\Dsum_{2}^{n}\chi\left(\frac{n}{s}\right),
\]
where $P$ is a sufficiently large constant independent of $N$. Comparing this result, which holds from $n=N+1$ to $n=2N$, with the expression assumed above for $\psi(n)$,
\[
  \frac{3}{\pi^2}n^2 + \zeta\chi(n),
\]
we find that on this new interval the greatest absolute value of $\zeta$ does not exceed the maximum over that interval of the expression
\[
  \frac{Pn\log n}{\chi(n)} + \frac{A}{\chi(n)}\Dsum_{2}^{n}\chi\left(\frac{n}{s}\right).
\]
If we now give the function $\chi(n)$, left undetermined so far, the form of a positive power $n^{\delta}$, the expression multiplying $A$ becomes
\[
  \Dsum_{2}^{n}\frac{1}{s^{\delta}} < \Dsum_{2}^{\infty}\frac{1}{s^{\delta}} = q,
\]
and $\delta$ can be chosen between $1$ and $2$ so that the constant $q$ is a proper fraction. On the other hand, we can choose $N$ large enough that for $n\geqq N$ we have
\[
  \frac{Pn\log n}{n^{\delta}} < k,
\]
where the constant $k$ can be taken arbitrarily small. If $A'$ denotes the greatest absolute value of $\zeta$ that occurs between $n=N+1$ and $n=2N$, then
\[
  A' < Aq + k.
\]
\DWPage{II}{64}Now as $N$ grows, $k$ can become arbitrarily small, $A$ does not decrease, and $q$ remains constant, so for sufficiently large $N$ we have
\[
  A' < A.
\]
That is, the maximum that originally held up to $n=N$, namely $A$, still holds up to $2N$, and for the same reason up to $4N, 8N, \ldots$, and hence in general.

Thus
\[
  \psi(n) = \frac{3}{\pi^2}n^2,
\]
with an error that cannot exceed the order of $n^{\delta}$, where the constant $\delta$ exceeds, by however little, the value $\gamma$ given by the equation
\[
  \Dsum_{2}^{\infty}\frac{1}{s^{\gamma}} = 1.
\]
For the mean value of $\varphi(n)$ we accordingly get the expression
\[
  \frac{6}{\pi^2}n,
\]
whose meaning is clear from what precedes.

\par\Needspace{7\baselineskip}%
\DWSection{7.}

For our last example we choose the function $\varphi(n)$ that counts all possible decompositions of $n$ into two factors with no common divisor and that, as is well known, is given by the power $2^{\varrho}$, where $\varrho$ is the number of distinct primes dividing $n$. If we put once more
\[
  \Dsum_{1}^{n}\varphi(s) = \psi(n),
\]
then $\psi(n)$ is simply related to the function $F(n)$ treated in Arts.~1 and 3. For $F(n)$ clearly gives the number of pairs of numbers $x, y$ satisfying the condition $xy\leqq n$, while $\psi(n)$ gives the number of pairs of relatively prime numbers $\xi, \eta$ for which $\xi\eta\leqq n$ also holds. Now divide the pairs $x, y$ into groups, the $s^{\text{th}}$ containing the pairs $x, y$ whose greatest common divisor is $s$, so that if we put $x=\xi s$, $y=\eta s$, the numbers $\xi$ and $\eta$ are relatively prime. Dividing the inequality by $s^2$, we get
\[
  \xi\eta \leqq \frac{n}{s^2} \qquad \text{or} \qquad \xi\eta \leqq \floor{\frac{n}{s^2}}.
\]
\DWPage{II}{65}Conversely, any two relatively prime numbers $\xi, \eta$ that meet this condition give, on multiplication by $s$, two numbers $x, y$ with greatest common divisor $s$ for which $xy\leqq n$. It follows that the number of pairs in the $s^{\text{th}}$ group is given by $\psi\floor{\frac{n}{s^2}}$. We thus arrive at the equation
\[
  \Dsum \psi\floor{\frac{n}{s^2}} = F(n) = n\log n + (2C-1)n,
\]
where the sum runs from $s=1$ to $s=\floor{\sqrt{n}}$, and, as we saw above, the term left out does not exceed the order of $\sqrt{n}$. We can now easily see that the asymptotic expression for $\psi(n)$ will take the form
\[
  \alpha n\log n + \beta n,
\]
where $\alpha$ and $\beta$ are two constants yet to be determined. For if, as in the preceding article, we put in our equation
\[
  \psi(n) = \alpha n\log n + \beta n + \zeta n^{\delta},
\]
and choose $\alpha$ and $\beta$ so that the terms of order $n\log n$ and $n$ cancel, namely
\[
  \alpha = \frac{6}{\pi^2},\qquad
  \beta = \frac{6}{\pi^2}\left(\frac{12C'}{\pi^2} + 2C - 1\right),
\]
where $C$ has its earlier meaning and $C' = \Dsum_{2}^{\infty}\frac{\log s}{s^2}$, then by reasoning entirely analogous to that developed in the preceding article we find that $\zeta$ remains within a fixed bound however large $n$ may be, provided only that $\delta > \tfrac{1}{2}\gamma$, with $\gamma$ taken in the sense defined above. The expression thus found for $\psi(n)$,
\[
  \alpha n\log n + \beta n,
\]
then gives for $\varphi(n)$, in the sense specified by what we have just said, the mean value
\[
  \frac{6}{\pi^2}\left(\log n + \frac{12C'}{\pi^2} + 2C\right).
\]

The question we have just treated is related to the mean value given in Art.~301 of the \emph{Disquisitiones arithmeticae} for the number of \emph{genera} corresponding to a negative determinant $-n$. By known theorems, the expressions for the number of \emph{genera} corresponding to the 5 linear forms
\[
  n = 8h,\qquad n = 8h+4,\qquad n = 4h+2,\qquad n = 4h+1,\qquad n = 4h+3
\]
\DWPage{II}{66}are, respectively,
\[
  \varphi(n),\qquad \tfrac{1}{2}\varphi(n),\qquad \tfrac{1}{2}\varphi(n),\qquad
  \varphi(n),\qquad \tfrac{1}{2}\varphi(n).
\]

On the other hand, by making some straightforward changes in the preceding arguments, which we leave to the reader to carry out, we can find the approximate value of $\psi(n)$ when $n$ has a prescribed linear form and the sum $\Dsum \varphi(s) = \psi(n)$ runs no longer over all the numbers $1, 2, \ldots, n$, but only over those in this sequence that have that form. From this we can then deduce the mean value of $\varphi(n)$. In this way we find for the linear forms given above,
\[
  n = 8h,\qquad n = 8h+4,\qquad n = 4h+2,\qquad n = 4h+1,\qquad n = 4h+3,
\]
the following mean values of $\varphi(n)$, if for brevity we put
\[
  \log n + \frac{12C'}{\pi^2} + 2C = \varDelta:
\]

\begin{gather*}
  \frac{8}{\pi^2}\left(\varDelta - \tfrac{8}{3}\log 2\right),\qquad
  \frac{8}{\pi^2}\left(\varDelta - \tfrac{2}{3}\log 2\right),\qquad
  \frac{8}{\pi^2}\left(\varDelta + \tfrac{1}{3}\log 2\right),\\[0.3em]
  \frac{4}{\pi^2}\left(\varDelta + \tfrac{4}{3}\log 2\right),\qquad
  \frac{4}{\pi^2}\left(\varDelta + \tfrac{4}{3}\log 2\right).
\end{gather*}
By what we said above, multiplying these expressions in order by $1, \tfrac{1}{2}, \tfrac{1}{2}, 1, \tfrac{1}{2}$ gives the mean numbers of \emph{genera} of determinant $-n$ for the linear forms just listed. And since out of every 8 consecutive numbers, $1, 1, 2, 2, 2$ have these forms in order, the sum of our expressions after multiplication in turn by
\[
  1\cdot\tfrac{1}{8},\qquad \tfrac{1}{2}\cdot\tfrac{1}{8},\qquad \tfrac{1}{2}\cdot\tfrac{2}{8},\qquad
  1\cdot\tfrac{2}{8},\qquad \tfrac{1}{2}\cdot\tfrac{2}{8},
\]
that is,
\[
  \frac{4}{\pi^2}\left(\varDelta - \tfrac{1}{6}\log 2\right),
\]
is the mean number of \emph{genera} we were looking for, for determinant $-n$ taken in general, that is, no longer restricted to any particular linear form. This agrees with the result given at the place cited. That the same expression also holds for the positive determinant $n$ follows easily, incidentally, from the fact that the mean values of $\varphi(n)$ corresponding to the linear forms $4h+1, 4h+3$ coincide, while the exceptions that occur for square determinants clearly have no effect on the final result. \DWRule

\DWItemTitle{07_spherical_shell}{VII}{67}{On a new expression for finding the density of an infinitely thin spherical shell when the value of its potential is given at every point of its surface.}{By G.~Lejeune Dirichlet.\\ Abhandlungen der Königlich Preussischen Akademie der Wissenschaften, 1850, pp.~99--116.}{On the density of an infinitely thin spherical shell}

\begin{center}
\DWPage{II}{69}{\large\bfseries On a new expression for finding the density of an infinitely thin spherical shell when the value of its potential is given at every point of its surface.\par}
\vspace{0.35em}
{\small [Read to the Academy of Sciences on November~28, 1850.\footnotemark]\par}
\end{center}
\footnotetext{The report of the Academy for 1850 says about it on p.~464: ``Mr.~Dirichlet gave a talk on a new expression for the distribution of mass on the surface of a sphere when the potential is to have an arbitrarily given value at every point of the surface.''\Sig{K.}}

According to a beautiful theorem first stated and proved by \scn{Gauss}\footnote{Allgemeine Lehrsätze in Beziehung auf die im verkehrten Verhältnisse des Quadrats der Entfernung wirkenden Anziehungs- und Abstossungs-Kräfte by C.~F.~\scn{Gauss}.\footnotemark}\footnotetext{Gauss' Werke, vol.~V, p.~195.\Sig{K.}}, any surface can be covered with an infinitely thin layer of mass whose potential takes an arbitrarily prescribed value at each point of the surface, provided that this value varies continuously over the entire surface. But as the science stands, we can actually find the distribution of mass that does this only for certain special surfaces, among them, as \scn{Gauss} already noted, the whole surface of a sphere.

Let $R$ denote the radius of the sphere, $r$ the distance of any point in space from its center, $\theta$ the angle between $r$ and a fixed line, and $\varphi$ the dihedral angle between the plane through that line and $r$ and a fixed plane. The potential value given over the whole surface as a function of $\theta$ and $\varphi$ and denoted by $V$ can then be expanded in the familiar spherical harmonics. Let
\[
V = \Dsum X_n
\]
be this expansion, where the sum runs from $n = 0$ to $n = \infty$, \DWPage{II}{70}and let
\[
\varrho = \Dsum Y_n
\]
be the corresponding expansion of the density $\varrho$ to be determined. With the latter expansion we can represent the potential $v$ at every point in space\footnote{Mécanique céleste. Book III, No.~13.}. Of the two expressions for it, one valid inside and the other outside, either will serve our purpose. The first is
\[
v = 4\pi R\Dsum \frac{1}{2n+1}\left(\frac{r}{R}\right)^n Y_n.
\]
Since this expression remains valid up to $r = R$, when $v$ becomes $V$, and a function admits only \emph{one} expansion in spherical harmonics, comparison with the first series gives $Y_n = \frac{2n+1}{4\pi R} X_n$, and hence
\[
\varrho = \frac{1}{4\pi R}\Dsum (2n+1) X_n.
\]

In an earlier paper\footnote{Sur les séries dont le terme général dépend de deux angles, et qui servent à exprimer des fonctions arbitraires entre des limites données. \scn{Crelle}'s Journal, vol.~XVII.\footnotemark}\footnotetext{Vol.~I, p.~283 of this edition of G.~Lejeune Dirichlet's works.\Sig{K.}} I showed that any function given arbitrarily over the whole sphere, that is, from $\theta = 0$, $\varphi = 0$ to $\theta = \pi$, $\varphi = 2\pi$, can be expanded in a convergent series of spherical harmonics, provided only that it nowhere becomes infinite. The convergence of the series for $V$, the starting point of the solution just developed, is therefore beyond question. But the same cannot be said of the series that we assumed for the density $\varrho$ and then determined by comparison with the first series, namely $\Dsum Y_n$. For the existence of a completely determined distribution of mass corresponding to the given potential value $V$ is compatible with the density becoming infinite at particular points or along particular lines. In all such cases it remains quite uncertain whether the series still converges wherever the density remains finite and really represents the density there. It seemed to me not uninteresting to look more closely at this question, for which my earlier paper provided the means, all the more since I could expect the investigation to simplify the expression just found for $\varrho$. That expression involves a fourfold infinite operation: a double summation and a double integration. Obviously the \DWPage{II}{71}latter cannot be removed from the expression, since the density at any point must depend on all the potential values, which over the whole surface can be assumed arbitrary subject to continuity. It turns out, however, that the density can always be represented without series by a double integral, which in many cases can even be reduced to a single one.

\par\Needspace{7\baselineskip}%
\DWSection{1.}

If we put
\[
V = f(\theta, \varphi),
\]
the general term $X_n$ is, as is well known,
\[
\frac{2n+1}{4\pi}\iint f(\theta', \varphi') P_n(\cos\omega)\sin\theta'\,d\theta'\,d\varphi',
\]
where we have set
\[
\cos\omega = \cos\theta\cos\theta' + \sin\theta\sin\theta'\cos(\varphi - \varphi'),
\]
$P_n(\cos\omega)$ denotes the coefficient of $\alpha^n$ in the expansion of the radical
\[
\frac{1}{\sqrt{1 - 2\alpha\cos\omega + \alpha^2}},
\]
and the double integration extends from
\[
\theta' = 0, \qquad \varphi' = 0
\]
to
\[
\theta' = \pi, \qquad \varphi' = 2\pi.
\]
If we omit the divisor $R$, or, what amounts to the same thing, take the radius of the sphere to be one, the general term of the series representing $\varrho$ becomes
\[
\frac{(2n+1)^2}{(4\pi)^2}\iint f(\theta', \varphi') P_n(\cos\omega)\sin\theta'\,d\theta'\,d\varphi'.
\]

It will obviously suffice to examine this series for $\theta = 0$, that is, for the pole $p$ of the spherical polar coordinates $\theta$, $\varphi$. For, as in the earlier paper, the result found for the point $p$ can be transferred directly to any other point $m$ on the surface. We then have
\[
\cos\omega = \cos\theta',
\]
and $P_n(\cos\omega)$ becomes independent of $\varphi'$. If we put
\[
\frac{1}{2\pi}\int_0^{2\pi} f(\theta', \varphi')\,d\varphi' = F(\theta'),
\]
\DWPage{II}{72}so that $F(\theta')$ denotes the mean value of the potential $V$ on the circle drawn with $p$ as center and spherical radius $\theta'$, and write $\gamma$ in place of $\theta'$ to agree with the notation in the earlier paper, to which we will often refer, the general term becomes
\[
\frac{(2n+1)^2}{8\pi}\int_0^\pi F(\gamma) P_n(\cos\gamma)\sin\gamma\,d\gamma.
\]

If we split $(2n+1)^2$ into its parts $4n^2$, $4n$, $1$, the general term splits into three terms and hence the series itself into three partial series. Since the second and third of these series were already shown to converge in the earlier paper, we have only the first to deal with, whose general term is
\[
\frac{1}{2\pi} n^2 \int_0^\pi F(\gamma) P_n(\cos\gamma)\sin\gamma\,d\gamma.
\]

If we sum the first $n+1$ terms, express $P_n(\cos\gamma)$ as a definite integral by equation (3) of the earlier paper\footnote{Vol.~I, p.~291 of this edition of G.~Lejeune Dirichlet's works.\Sig{K.}}, and reverse the order of the two integrations, we get
\[
\frac{1}{\pi^2}\int_0^\pi (\cos\psi + 4\cos 2\psi + \cdots + n^2\cos n\psi)\,\Pi(\psi)\,d\psi,
\]
where, as before, we have put
\begin{gather*}
\Pi(\psi) = \sin\frac{1}{2}\psi \int_0^\psi F(\gamma)\sin\gamma\,\frac{d\gamma}{\Delta} + \cos\frac{1}{2}\psi \int_\psi^\pi F(\gamma)\sin\gamma\,\frac{d\gamma}{E},\\
\Delta = \sqrt{2(\cos\gamma - \cos\psi)}, \qquad E = \sqrt{2(\cos\psi - \cos\gamma)}.
\end{gather*}
The integrals in $\Pi(\psi)$ are, by \S~3 of the earlier paper, functions of $\psi$ that remain continuous from $\psi = 0$ to $\psi = \pi$, so $\Pi(\psi)$ has the same property.

Our present investigation also requires us to examine the derivative $\Pi'(\psi)$. Because of the denominators $\Delta$ and $E$ in the integrals, we must first transform the integrals by integration by parts before taking the derivative. Bearing in mind that $F(\gamma)$, since it comes from the continuous potential value $f(\theta, \varphi)$, is itself continuous, we find after these two operations: \DWPage{II}{73}
\begin{align*}
\Pi'(\psi) &= (F(0) - F(\pi))\sin\psi + \frac{1}{2}\cos\frac{1}{2}\psi \int_0^\psi F'(\gamma)\Delta\,d\gamma + \frac{1}{2}\sin\frac{1}{2}\psi \int_\psi^\pi F'(\gamma) E\,d\gamma \\
&\quad + \sin\frac{1}{2}\psi \sin\psi \int_0^\psi F'(\gamma)\frac{d\gamma}{\Delta} + \cos\frac{1}{2}\psi \sin\psi \int_\psi^\pi F'(\gamma)\frac{d\gamma}{E}.
\end{align*}
We now assume that $F'(\gamma)$ remains finite throughout from $\gamma = 0$ to $\gamma = \pi$. Then all the terms of $\Pi'(\psi)$, and so $\Pi'(\psi)$ itself, will be finite and continuous from $\psi = 0$ to $\psi = \pi$. This is clear for the first three terms. For the last two, reasoning much as in the passage cited above shows that the integrals they contain retain both properties as long as we assume $\psi < \pi$ for the first and $\psi > 0$ for the second. At $\psi = \pi$ for the first and $\psi = 0$ for the second, the integrals can indeed become infinite, but as is easy to see, they cannot grow beyond the respective orders
\[
\log\left(\frac{1}{\cos\frac{1}{2}\psi}\right) \qquad\text{and}\qquad \log\left(\frac{1}{\sin\frac{1}{2}\psi}\right),
\]
so the terms themselves vanish.

For what follows we also need the value of the second derivative $\Pi''(\psi)$ at the particular value $\psi = 0$. Since $\Pi'(0) = 0$, the easiest way to find this value is to let $\psi$ in the quotient $\frac{1}{\psi}\Pi'(\psi)$ become infinitely small. This gives
\[
\Pi''(0) = F(0) - F(\pi) + \frac{1}{2}\int_0^\pi F'(\gamma)\sin\frac{1}{2}\gamma\,d\gamma + \frac{1}{2}\int_0^\pi \frac{F'(\gamma)\,d\gamma}{\sin\frac{1}{2}\gamma},
\]
or, if we integrate the third term by parts,
\[
\Pi''(0) = F(0) - \frac{1}{2} F(\pi) - \frac{1}{4}\int_0^\pi F(\gamma)\cos\frac{1}{2}\gamma\,d\gamma + \frac{1}{2}\int_0^\pi \frac{F'(\gamma)\,d\gamma}{\sin\frac{1}{2}\gamma}.
\]

If, in addition to the finiteness of $F'(\gamma)$ assumed above and the resulting continuity of $\Pi'(\psi)$, there is a definite finite value for $\Pi''(0)$, or equivalently the second integral has such a value, then our series will always converge and its sum is easy to give. If for brevity we put
\[
X(\psi) = \frac{\sin(2n+1)\frac{1}{2}\psi}{2\sin\frac{1}{2}\psi} = \frac{1}{2} + \cos\psi + \cos 2\psi + \cdots + \cos n\psi,
\]
\DWPage{II}{74}the expression above for the sum of the first $n+1$ terms becomes
\[
-\frac{1}{\pi^2}\int_0^\pi \Pi(\psi) X''(\psi)\,d\psi.
\]
The term that comes out when we integrate by parts twice,
\[
\Pi(\psi) X'(\psi) - \Pi'(\psi) X(\psi),
\]
is continuous and vanishes at both endpoints, so these integrations give
\[
-\frac{1}{\pi^2}\int_0^\pi \Pi''(\psi)\frac{\sin(2n+1)\frac{1}{2}\psi}{2\sin\frac{1}{2}\psi}\,d\psi.
\]
By a known theorem, even if $\Pi''(\psi)$ becomes infinite at one or more nonzero values of $\psi$, this expression approaches the following limit as $n$ grows:
\begin{align*}
-\frac{1}{2\pi}\Pi''(0) &= -\frac{1}{2\pi} F(0) + \frac{1}{4\pi} F(\pi) + \frac{1}{8\pi}\int_0^\pi F(\gamma)\cos\frac{1}{2}\gamma\,d\gamma \\
&\quad - \frac{1}{4\pi}\int_0^\pi \frac{F'(\gamma)\,d\gamma}{\sin\frac{1}{2}\gamma}.
\end{align*}
Adding to this value the values of the other two series, as found in the earlier paper, gives for the density at $p$:
\[
\varrho = \frac{1}{4\pi}\left[F(\pi) - \int_0^\pi \frac{F'(\gamma)}{\sin\frac{1}{2}\gamma}\,d\gamma\right].
\]

It remains to see what happens to the convergence of the series for the density when the integral
\[
\int_0^\pi \frac{F'(\gamma)}{\sin\frac{1}{2}\gamma}\,d\gamma,
\]
and hence the expression just found for $\varrho$, retains a definite finite value, but the function $F'(\gamma)$ becomes infinite at one or more nonzero values of $\gamma$. From what we have seen, the only condition for convergence in this case is that the function $\Pi'(\psi)$ derived from $F'(\gamma)$ remain finite and continuous from $\psi = 0$ to $\psi = \pi$. A closer look at how $\Pi'(\psi)$ is formed now shows the following. If $F'(\gamma)$ becomes infinite in such a way that for every value $c$ at which $F'(\gamma)$ becomes infinitely large, $\sqrt{\varepsilon}\,F'(c \pm \varepsilon)$ itself becomes infinitely small when $\varepsilon$ is infinitely small, then the continuity of $\Pi'(\psi)$ holds just as in the case examined above where $F'(\gamma)$ is everywhere finite, and with it \DWPage{II}{75}the convergence of the series representing the density. If, on the other hand, the condition just stated is no longer met, divergence occurs in general. Although there is no substantial difficulty in justifying this result, doing so would take up too much space and be of too little interest for us to go into it here. To use the series with confidence, it is enough to know from the above the \emph{only} cases in which it may fail to converge. We will have an opportunity below, in fact, to show by a very simple example that divergence really does occur in one such case.

\par\Needspace{7\baselineskip}%
\DWSection{2.}

Since the previous derivation of the finite expression we found for $\varrho$ ceases to be valid when the series ceases to converge, we still need a proof of this expression that applies in all cases.

By a known theorem, the derivative $\frac{\partial v}{\partial r}$, with $\theta$ and $\varphi$ held fixed and $r$ taken to approach one, tends to two different limits according as $r < 1$ or $r > 1$ is assumed throughout. Calling these limiting values $K$ and $L$, respectively, we determine the density at the corresponding point on the surface by the equation
\[
\varrho = \frac{1}{4\pi}(K - L).
\]
The limiting values $K$, $L$ and the potential value $V$ on the surface are simply related, so we need find only one of the limiting values. Indeed, if $v$ and $v_1$ are the potentials at two points on the same radius vector whose distances from the center, $r$ and $r_1$, satisfy the equation
\[
r r_1 = 1,
\]
then, as is easy to see,
\[
v_1 = \frac{1}{r_1} v,
\]
and therefore
\[
\frac{\partial v_1}{\partial r_1} = -\frac{1}{r_1^2} v + \frac{1}{r_1}\cdot\frac{\partial v}{\partial r}\cdot\frac{\partial r}{\partial r_1} = -\frac{1}{r_1^2} v - \frac{1}{r_1^3}\cdot\frac{\partial v}{\partial r}.
\]

\leavevmode \DWPage{II}{76}We see, then, that
\[
L = -V - K,
\]
and that
\[
\varrho = \frac{1}{4\pi}(V + 2K).
\]
To find $K$ we need only the expression for $v$ valid inside the sphere,
\[
v = \frac{(1 - r^2)}{4\pi}\iint \frac{f(\theta', \varphi')\sin\theta'\,d\theta'\,d\varphi'}{(1 - 2r\cos\omega + r^2)^{\frac{3}{2}}},
\]
which is easy to prove without a series expansion. It is enough to note that as $r$ approaches its upper limit $1$, this expression goes over to $f(\theta, \varphi) = V$ by a well-known theorem that has often been discussed. On the other hand, it satisfies the partial differential equation first set up by \scn{Laplace} for $v$, since
\[
\frac{(1 - r^2)}{(1 - 2r\cos\omega + r^2)^{\frac{3}{2}}},
\]
considered as a function of the polar coordinates $r$, $\theta$, $\varphi$, is a particular integral of this equation. When $\theta = 0$, writing $\gamma$ again for $\theta'$ and keeping the earlier notation, the expression takes the simple form
\[
v = \frac{1}{2}(1 - r^2)\int_0^\pi \frac{F(\gamma)\sin\gamma\,d\gamma}{(1 - 2r\cos\gamma + r^2)^{\frac{3}{2}}}.
\]
If we differentiated the expression in this form, the limiting value of $\frac{\partial v}{\partial r}$ would be hard to determine, so it is best to integrate by parts first. This gives
\[
2v = \left(\frac{1}{r} + 1\right) F(0) - \left(\frac{1}{r} - 1\right) F(\pi) + \left(\frac{1}{r} - r\right)\int_0^\pi \frac{F'(\gamma)\,d\gamma}{(1 - 2r\cos\gamma + r^2)^{\frac{1}{2}}}.
\]
In this form there is no longer any difficulty in passing to the limit after differentiating, and the result is
\[
K = -\frac{1}{2} F(0) + \frac{1}{2} F(\pi) - \frac{1}{2}\int_0^\pi \frac{F'(\gamma)}{\sin\frac{1}{2}\gamma}\,d\gamma.
\]
Hence, bearing in mind that at the point $p$ we have
\[
V = F(0),
\]
\DWPage{II}{77}we arrive at the equation
\[
\varrho = \frac{1}{4\pi}\left[F(\pi) - \int_0^\pi \frac{F'(\gamma)}{\sin\frac{1}{2}\gamma}\,d\gamma\right],
\]
which agrees with the one derived from the series.

\par\Needspace{7\baselineskip}%
\DWSection{3.}

Transferring the result found for the point corresponding to $\theta = 0$ to an arbitrary point $m$ gives the following general rule for finding the density.

First, by integration, find the mean value of the given potential $V$ on the circle drawn on the surface with center $m$ and arbitrary spherical radius $\lambda$. If we call this $\varphi(\lambda)$, the density $\varrho$ we are looking for is given by the equation
\[
\varrho = \frac{1}{4\pi}\left[\varphi(\pi) - \int_0^\pi \frac{\varphi'(\lambda)}{\sin\frac{1}{2}\lambda}\,d\lambda\right].
\]

We may add that, by the meaning of the function $\varphi(\lambda)$, the particular value $\varphi(\pi)$ gives the potential at the opposite point to $m$. It hardly needs saying that the function $\varphi(\lambda)$ is different for each point $m$, or in other words that $\varphi(\lambda)$ contains, besides $\lambda$, the two quantities that determine the position of $m$ on the surface.

On the other hand, it may not be superfluous to guard against a mistake that can easily arise from a cursory look at the result just stated. Because the divisor under the integral sign vanishes at the lower limit, at first sight one is tempted to suppose that the integral remains finite only for particular positions of the point $m$ and in general becomes infinite, when exactly the opposite is the case. To begin with, it is easy to see from the continuity of $\varphi(\lambda)$ that the part of the integral from any positive value $\delta$, however small, to the upper limit $\pi$ always remains definite and finite, however often $\varphi'(\lambda)$ itself becomes infinite on that interval. The reason the same is true, except in singular cases, of the part running from $0$ to $\delta$ \DWPage{II}{78}is that $\varphi'(\lambda)$ is generally of the first order for small values of $\lambda$, just like the denominator. If we represent the potential value $V$ as a function $\chi(\lambda, \psi)$ of the spherical polar coordinates $\lambda$, $\psi$ with pole at the point $m$, so that
\[
\varphi(\lambda) = \frac{1}{2\pi}\int_0^{2\pi} \chi(\lambda, \psi)\,d\psi,
\]
this property is not apparent, but only because the function $\chi(\lambda, \psi)$ is not arbitrary: it must satisfy the special conditions of being periodic in $\psi$ and, for $\lambda = 0$, independent of $\psi$. On the other hand, what we said is immediately clear if we project the surface of the sphere onto an arbitrary plane, refer its points to two perpendicular axes for $t$ and $u$, and then express $V$ at each point by the coordinates $t$, $u$ of its projection. This way of representing it does indeed have the disadvantage that to cover the whole surface we must consider two functions of $t$ and $u$. But that disadvantage disappears for our purpose, since we need consider only an arbitrarily small piece of the surface containing the point $m$. Take the tangent plane at $m$ as the plane of projection and $m$ as the origin of coordinates, and put $V = \chi(t, u)$. This new function then has no condition to meet other than continuity. Since we can obviously take
\[
t = \sin\lambda\cos\psi, \qquad u = \sin\lambda\sin\psi,
\]
$\varphi(\lambda)$ takes the form
\[
\varphi(\lambda) = \frac{1}{2\pi}\int_0^{2\pi} \chi(\sin\lambda\cos\psi, \sin\lambda\sin\psi)\,d\psi,
\]
which makes the property just mentioned clear, provided the derivatives of $\chi(t, u)$ up to and including the second order have definite finite values when $t = 0$ and $u = 0$ together. For $\varrho$ to be finite, incidentally, it is not even necessary that $\varphi'(\lambda)$ be of the first order for small values of the variable. It is enough that the order of $\varphi'(\lambda)$ agree with that of any positive power of $\lambda$.

What we have said about $\varrho$ becoming infinite and the consequent divergence of the series applies much the same way to the case in which the series ceases to converge while the density remains \DWPage{II}{79}finite. This case is in fact more restricted still than the one just discussed, as is very easy to see on looking more closely at the conditions on which it depends.

\par\Needspace{7\baselineskip}%
\DWSection{4.}

To illustrate by a simple example that the series for $\varrho$ really does diverge in the exceptional cases described above, we assume that the potential value $V$ does not involve the angle $\varphi$ and is represented by $f(\theta)$. The series of spherical harmonics then take a simpler form, as is well known, and we have
\[
V = \frac{1}{2}\Dsum (2n+1) A_n P_n(\cos\theta) \quad\text{and}\quad \varrho = \frac{1}{8\pi}\Dsum (2n+1)^2 A_n P_n(\cos\theta),
\]
where the general coefficient $A_n$ is given by the equation
\[
A_n = \int_0^\pi f(\theta) P_n(\cos\theta)\sin\theta\,d\theta.
\]
If we put
\[
f(\theta) = \sqrt{\cos\theta}
\]
for $\theta < \frac{1}{2}\pi$, and
\[
f(\theta) = 0
\]
when $\theta$ lies between $\frac{1}{2}\pi$ and $\pi$, the requirement of continuity is met, and we have to evaluate the integral
\[
A_n = \int_0^{\frac{1}{2}\pi} P_n(\cos\theta)\sqrt{\cos\theta}\sin\theta\,d\theta.
\]
Since evaluating it with the known expressions for $P_n(\cos\theta)$ does not give the result directly in its simplest form, the following approach is preferable.

By the equation
\[
\Dsum P_n(\cos\theta)\alpha^n = \frac{1}{\sqrt{1 - 2\alpha\cos\theta + \alpha^2}},
\]
the integral we want is the coefficient of $\alpha^n$ in the expansion of the expression
\[
\int_0^{\frac{1}{2}\pi} \frac{\sqrt{\cos\theta}\sin\theta\,d\theta}{\sqrt{1 - 2\alpha\cos\theta + \alpha^2}},
\]
in which the proper fraction $\alpha$ may be taken as positive. By \DWPage{II}{80}substituting $t = \sqrt{\cos\theta}$ and carrying out the integration we get
\[
2\int_0^1 \frac{t^2\,dt}{\sqrt{1 - 2\alpha t^2 + \alpha^2}} = \sqrt{\frac{1}{8\alpha^3}}\left((1 + \alpha^2)\arcsin\sqrt{\frac{2\alpha}{1 + \alpha^2}} - (1 - \alpha)\sqrt{2\alpha}\right).
\]
If, to make the expansion easier, we set
\[
z = \arcsin\sqrt{\frac{2\alpha}{1 + \alpha^2}}
\]
and differentiate, we get
\[
\frac{dz}{d\alpha} = \frac{1 + \alpha}{1 + \alpha^2}\sqrt{\frac{1}{2\alpha}} = \frac{1}{\sqrt{2}}\left(\alpha^{-\frac{1}{2}} + \alpha^{\frac{1}{2}} - \alpha^{\frac{3}{2}} - \alpha^{\frac{5}{2}} + \cdots\right).
\]
Integrating and noting that $z$ vanishes with $\alpha$ gives
\[
\arcsin\sqrt{\frac{2\alpha}{1 + \alpha^2}} = \sqrt{2}\left(\alpha^{\frac{1}{2}} + \frac{1}{3}\alpha^{\frac{3}{2}} - \frac{1}{5}\alpha^{\frac{5}{2}} - \frac{1}{7}\alpha^{\frac{7}{2}} + \cdots\right).
\]
Substituting this, we find the desired expansion
\[
-\frac{1}{2}\left(\left(\frac{1}{-1} - \frac{1}{3}\right) - \left(\frac{1}{1} - \frac{1}{5}\right)\alpha - \left(\frac{1}{3} - \frac{1}{7}\right)\alpha^2 + \left(\frac{1}{5} - \frac{1}{9}\right)\alpha^3 + \cdots\right),
\]
where the signs inside the parentheses form the period of four terms
\[
+\; -\; -\; +,
\]
which can be represented by $(-1)^{\frac{1}{2}n(n+1)}$. Thus
\[
A_n = -(-1)^{\frac{1}{2}n(n+1)}\frac{2}{(2n - 1)(2n + 3)},
\]
and the series above take the form
\begin{align*}
V &= -\Dsum (-1)^{\frac{1}{2}n(n+1)}\frac{2n + 1}{(2n - 1)(2n + 3)} P_n(\cos\theta),\\
\varrho &= -\frac{1}{4\pi}\Dsum (-1)^{\frac{1}{2}n(n+1)}\frac{(2n + 1)^2}{(2n - 1)(2n + 3)} P_n(\cos\theta).
\end{align*}

From what we noted in the preceding article, it is easy to see that in our example the derivative $\varphi'(\lambda)$ becomes infinite in a way that fails to meet the condition stated at the end of Art.~1 only when the point $m$ corresponds to $\theta = 0$ or $\theta = \pi$, and then at $\lambda = \frac{1}{2}\pi$. In these cases, however, $\varphi'(\lambda)$ for small values of $\lambda$ is of order $\lambda$, so that $\varrho$ retains a definite finite value. It is just as easy to see that the density becomes infinite only at the equator, that is, for $\theta = \frac{1}{2}\pi$, because there $\varphi'(\lambda)$ is, for small $\lambda$, of order $\lambda^{-\frac{1}{2}}$. In these three cases, then, the series ceases \DWPage{II}{81}to converge. This is clear at once if we recall that $P_n(\cos\theta)$ has the values $1$ and $(-1)^n$ for $\theta = 0$ and $\theta = \pi$, respectively, whereas for $\theta = \frac{1}{2}\pi$ it vanishes when $n$ is odd and, when $n$ is even, equals the expression
\[
\frac{1\cdot 3\cdot 5\cdots(n - 1)}{2\cdot 4\cdot 6\cdots n}(-1)^{\frac{1}{2}n},
\]
which, as is well known, is of order $n^{-\frac{1}{2}}$ for large values of $n$.

In the first two cases, where $\varrho$ retains a definite finite value, the series has the character of an oscillating series: of every four consecutive terms, two have a positive sign and two a negative sign, and the terms approach one as their limit. In the third case, by contrast, all the terms have the same sign and give an infinitely large sum.

\par\Needspace{7\baselineskip}%
\DWSection{5.}

The method we used earlier to find the coefficient $A_n$ no longer applies if, while keeping the assumption $f(\theta) = 0$ for the second part of the interval, we take $f(\theta) = \cos^k\theta$ on the first, with $k$ an arbitrary positive constant. Still, the very simple form of the result for the particular value $k = \frac{1}{2}$ leads us to expect something similar in the more general case. Since the simplest expression for $A_n$ is somewhat hidden, let us spend a moment finding it. \scn{Poisson}, who in one of his papers\footnote{Connaissance des temps pour l'an 1829.} chose the function just defined as an example of expansion in spherical harmonics, leaves the coefficient $A_n$ in the form
\begin{multline*}
\frac{1\cdot 3\cdots(2n - 1)}{1\cdot 2\cdots n}\cdot\left(\frac{1}{k + n + 1} - \frac{n(n - 1)}{2(2n - 1)}\cdot\frac{1}{k + n - 1}\right.\\
\left.{}+ \frac{n(n - 1)(n - 2)(n - 3)}{2\cdot 4\cdot(2n - 1)(2n - 3)}\cdot\frac{1}{k + n - 3} - \cdots\right),
\end{multline*}
which it takes at once if we base the expansion on the ordinary expression for $P_n(\cos\theta)$. He does not notice how much this form can be simplified, something one is indeed not likely to suspect without a particular case like the one above to call attention to it. The following route to the simplest expression for $A_n$ is very short, though not elementary.

\leavevmode \DWPage{II}{82}According to \S~1 of the earlier paper\footnote{Vol.~I, pp.~292--294 of this edition of G.~Lejeune Dirichlet's works.\Sig{K.}}, the two integrals
\[
\frac{2}{\pi}\int_0^\gamma \frac{\cos n\psi\cos\frac{1}{2}\psi}{\sqrt{2(\cos\psi - \cos\gamma)}}\,d\psi, \qquad -\frac{2}{\pi}\int_0^\gamma \frac{\sin n\psi\sin\frac{1}{2}\psi}{\sqrt{2(\cos\psi - \cos\gamma)}}\,d\psi
\]
are equal, respectively, to the coefficients of $\alpha^n$ in the expansions of
\[
\frac{1}{2} + \frac{1}{2}\frac{1 + \alpha}{\sqrt{1 - 2\alpha\cos\gamma + \alpha^2}}, \qquad -\frac{1}{2} + \frac{1}{2}\frac{1 - \alpha}{\sqrt{1 - 2\alpha\cos\gamma + \alpha^2}}.
\]
Adding, we get
\[
P_n(\cos\gamma) = \frac{2}{\pi}\int_0^\gamma \frac{\cos\left(n + \frac{1}{2}\right)\psi}{\sqrt{2(\cos\psi - \cos\gamma)}}\,d\psi.
\]
Multiply this equation by $\cos^k\gamma\sin\gamma\,d\gamma$, then integrate from $\gamma = 0$ to $\gamma = \frac{1}{2}\pi$, and reverse the order of integration on the right. This gives
\[
A_n = \frac{2}{\pi}\int_0^{\frac{1}{2}\pi} d\psi\,\cos\left(n + \frac{1}{2}\right)\psi \int_\psi^{\frac{1}{2}\pi} \frac{\cos^k\gamma\sin\gamma}{\sqrt{2(\cos\psi - \cos\gamma)}}\,d\gamma,
\]
or, if we replace $\gamma$ by a new variable $t$ using the equation $\cos\gamma = t\cos\psi$, which separates the two integrations,
\[
A_n = \frac{\sqrt{2}}{\pi}\int_0^1 \frac{t^k}{\sqrt{1 - t}}\,dt \cdot \int_0^{\frac{1}{2}\pi} \cos^{k+\frac{1}{2}}\psi\cos\left(n + \frac{1}{2}\right)\psi\,d\psi.
\]
Now, by a known formula,
\[
\int_0^{\frac{1}{2}\pi} \cos^{p-1}\psi\cos q\psi\,d\psi = \frac{\Gamma(p)}{\Gamma\left(\frac{1}{2}(1 + p + q)\right)\Gamma\left(\frac{1}{2}(1 + p - q)\right)}\cdot\frac{\pi}{2^p}.
\]
In this formula the constant $p$ must be positive, and the transcendental function $\Gamma(l)$, when the argument $l$ is negative, is to be understood according to the relation $\Gamma(l + 1) = l\Gamma(l)$, or equivalently according to the definition given by \scn{Gauss}, which covers positive and negative arguments alike. Using this formula and the familiar representation of an \scn{Euler}ian integral of the first kind in terms of three of the second, \DWPage{II}{83}we can write our equation as
\[
A_n = \frac{\Gamma(k + 1)}{\Gamma\left(\frac{1}{2}(k + n + 3)\right)\Sic{11}\Gamma\left(\frac{1}{2}(k - n + 2)\right)}\cdot\frac{\sqrt{\pi}}{2^{k+1}}
\]
or as
\begin{multline*}
A_n = \frac{k(k - 1)(k - 2)\cdots(k - n + 1)}{\frac{1}{2}(k + n + 1)\cdot\left(\frac{1}{2}(k + n + 1) - 1\right)\cdots\left(\frac{1}{2}(k + n + 1) - n\right)}\\
{}\cdot\frac{\Gamma(k - n + 1)}{\Gamma\left(\frac{1}{2}(k - n + 1)\right)\Gamma\left(\frac{1}{2}(k - n + 2)\right)}\cdot\frac{\sqrt{\pi}}{2^{k+1}}.
\end{multline*}
If we substitute the known value of the second factor, $2^{k-n}\pi^{-\frac{1}{2}}$, we have
\[
A_n = \frac{k(k - 1)(k - 2)\cdots(k - n + 1)}{(k + n + 1)(k + n - 1)(k + n - 3)\cdots(k - n + 1)},
\]
where the factors in the denominator decrease by two at a time.

There is hardly any need to say that this simple expression can be checked with the greatest ease. One need only, for example, decompose it into partial fractions to see that it agrees with the expression mentioned above. If we do not want to use that expression to check it, we can use the equation
\[
(n + 1) A_{n+1, k} = (2n + 1) A_{n, k+1} - n A_{n-1, k},
\]
which follows directly from the relation between any three successive coefficients $P_n(\cos\gamma)$ of the expansion.

To simplify the expression still further, we must distinguish whether $n$ is even or odd, which gives, respectively,
\[
A_n = \frac{k(k - 2)\cdots(k - n + 2)}{(k + 1)(k + 3)\cdots(k + n + 1)}, \qquad A_n = \frac{(k - 1)(k - 3)\cdots(k - n + 2)}{(k + 2)(k + 4)\cdots(k + n + 1)}.
\]
With these expressions and the familiar formulas for the approximate values of factorials with very many factors, it is easy to see that the case $k = \frac{1}{2}$ we examined in particular above is exactly the borderline case for the divergence of the series at $\theta = 0$ and $\theta = \pi$, and that the divergence ceases as soon as $k > \frac{1}{2}$. It is different at $\theta = \frac{1}{2}\pi$: there the series continues to diverge and the density remains infinitely large unless $k > 1$.

\par\Needspace{7\baselineskip}%
\DWPage{II}{84}\DWSection{6.}

Let us now apply the finite expression found for the density to a special case. If we again take $V$ to be a function of $\theta$ alone, which we can put in the form $f(\cos\theta)$, then $\varrho$ will also depend only on the spherical distance $\theta$ of the point $m$ from the pole $p$. On the circle drawn about $m$ as center with spherical radius $\lambda$, we then have, by the fundamental formula of trigonometry,
\[
V = f(\cos\theta\cos\lambda + \sin\theta\sin\lambda\cos\psi),
\]
where $\psi$ denotes the angle between an arbitrary radius $\lambda$ and the one directed from $m$ toward $p$. Since this expression has the same value for $\psi$ and $-\psi$, we can take the integral that gives the mean value $\varphi(\lambda)$ from $\psi = 0$ to $\psi = \pi$ and then double it. Thus
\[
\varphi(\lambda) = \frac{1}{\pi}\int_0^\pi f(\cos\theta\cos\lambda + \sin\theta\sin\lambda\cos\psi)\,d\psi.
\]
Whenever $\varphi'(\lambda)$ can be represented without an integral sign, as is the case in particular if $f(z)$, or more generally still $f'(z)$, is a rational function of $z$, whether that function has the same form throughout the interval from $z = -1$ to $z = +1$ or changes from one part to another without breaking continuity, $\varrho$ can be reduced to a single integral or even expressed without an integral sign\footnote{In the general case, where $V$ involves both angles $\theta$, $\varphi$, we can always reduce $\varrho$ to a single quadrature if, on putting $x = \cos\theta$, $y = \sin\theta\cos\varphi$, $z = \sin\theta\sin\varphi$, we can represent $V$ by a function $f(x, y, z)$ of the quantities $x, y, z$ whose three first derivatives are rational functions, either integral or fractional, of $x, y, z$. Here again the form of $f(x, y, z)$ may differ in different parts of the surface, a result remarkable for how much it covers.}.

Of the cases that belong here, we will treat only the one in which
\[
f(\cos\theta) = \cos\theta
\]
for $\theta < \frac{1}{2}\pi$, and
\[
f(\cos\theta) = 0
\]
for $\theta > \frac{1}{2}\pi$. The integral then extends only over the \DWPage{II}{85}part of the interval between $\psi = 0$ and $\psi = \pi$ on which
\[
\cos\theta\cos\lambda + \sin\theta\sin\lambda\cos\psi
\]
is positive. If we assume $\theta < \frac{1}{2}\pi$, to which the case $\theta > \frac{1}{2}\pi$ is easily reduced, a simple examination of the preceding expression shows that as long as $\lambda$ is less than $\frac{1}{2}\pi - \theta$, the integral is to be taken from $\psi = 0$ to $\psi = \pi$; that for values of $\lambda$ between $\frac{1}{2}\pi - \theta$ and $\frac{1}{2}\pi + \theta$ the limits of the integral are $0$ and the angle $\psi_1$, lying between $0$ and $\pi$, determined by the equation
\[
\cos\theta\cos\lambda + \sin\theta\sin\lambda\cos\psi_1 = 0;
\]
and finally that for $\lambda > \frac{1}{2}\pi + \theta$ the integral vanishes, since the expression above is negative throughout. Thus the function $\varphi(\lambda)$ on the three intervals just distinguished is given in order by
\[
\cos\theta\cos\lambda, \qquad \frac{1}{\pi}\int_0^{\psi_1} (\cos\theta\cos\lambda + \sin\theta\sin\lambda\cos\psi)\,d\psi, \qquad 0,
\]
where in the second case, to shorten the calculation, we have put off carrying out the integration until after differentiation. In differentiating, the term due to the variation of the upper limit $\psi_1$ vanishes by the equation that determines $\psi_1$, and we get the three expressions for $\varphi'(\lambda)$:
\[
-\cos\theta\sin\lambda, \qquad \frac{1}{\pi}(-\psi_1\cos\theta\sin\lambda + \sin\psi_1\sin\theta\cos\lambda), \qquad 0.
\]
We can see from these in passing that, at least so long as $m$ stays on the hemisphere for which they hold, $\varphi'(\lambda)$ does not become infinite and is of the first order for small $\lambda$, where the first formula applies. As to the latter point, the only exception occurs for $\theta = \frac{1}{2}\pi$. In that case the two outer intervals disappear, so $\varphi'(\lambda)$ is given throughout by $\frac{1}{\pi}\cos\lambda$, which is of order zero for small $\lambda$, and so the density at the equator is infinitely large.

By the expressions found for $\varphi'(\lambda)$, the integral in the general expression for $\varrho$ splits into two integrals, the first running from $0$ to $\frac{1}{2}\pi - \theta$, and the second from $\frac{1}{2}\pi - \theta$ to $\frac{1}{2}\pi + \theta$. The first has the \DWPage{II}{86}simple value
\[
-4\cos\theta\sin\left(\frac{1}{4}\pi - \frac{1}{2}\theta\right).
\]
The second, which consists of two parts, is, if for the moment we leave aside the limits,
\[
\frac{\sin\theta}{\pi}\int \frac{\sin\psi_1\cos\lambda}{\sin\frac{1}{2}\lambda}\,d\lambda - \frac{2\cos\theta}{\pi}\int \psi_1\cos\frac{1}{2}\lambda\,d\lambda,
\]
and after integrating the last part by parts it takes the form
\[
\frac{\sin\theta}{\pi}\int \frac{\sin\psi_1\cos\lambda}{\sin\frac{1}{2}\lambda}\,d\lambda + \frac{4\cos\theta}{\pi}\int \frac{\partial\psi_1}{\partial\lambda}\sin\frac{1}{2}\lambda\,d\lambda - \frac{4}{\pi}\psi_1\cos\theta\sin\frac{1}{2}\lambda.
\]
Notice that by the equation determining $\psi_1$, at the two limits we have $\psi_1 = \pi$ and $\psi_1 = 0$, respectively. Evaluating the term without an integral sign at those limits, we get a value opposite to the one found above for the first integral. So only the first two terms remain. On substituting the expressions given by the equation for $\psi_1$,
\begin{gather*}
\sin\psi_1 = \frac{\sqrt{\sin^2\theta - \cos^2\lambda}}{\sin\theta\sin\lambda},\\
\frac{\partial\psi_1}{\partial\lambda} = -\frac{\cos\theta}{\sin\lambda}\frac{1}{\sqrt{\sin^2\theta - \cos^2\lambda}},
\end{gather*}
they take the form
\[
\frac{1}{\pi}\int \frac{\cos\lambda}{\sin\lambda\sin\frac{1}{2}\lambda}\sqrt{\sin^2\theta - \cos^2\lambda}\,d\lambda - \frac{4\cos^2\theta}{\pi}\int \frac{\sin\frac{1}{2}\lambda}{\sin\lambda}\cdot\frac{d\lambda}{\sqrt{\sin^2\theta - \cos^2\lambda}},
\]
where the integrals are to be taken from $\lambda = \frac{1}{2}\pi - \theta$ to $\lambda = \frac{1}{2}\pi + \theta$. If we introduce $z = \frac{\cos\lambda}{\sin\theta}$ as a new variable, its limits become $+1$ and $-1$, or, on changing the sign, $-1$ and $+1$. Putting this into the expression for $\varrho$ and bearing in mind that $\varphi(\pi)$ vanishes, we get
\[
\varrho = \frac{1}{2\sqrt{2}\,\pi^2}\int_{-1}^{+1}\left(\frac{2 - z\sin\theta}{1 - z^2\sin^2\theta}\cos^2\theta - z\sin\theta\right)\frac{dz}{\sqrt{(1 - z^2)(1 - z\sin\theta)}}.
\]

\leavevmode \DWPage{II}{87}This result only appears to contain a part that depends on elliptic integrals of the third kind. For the limits are two consecutive values at which the radical vanishes, so the expression, when put into the usual form, will contain only what are called complete elliptic integrals\footnote{Fundamenta nova theoriae functionum ellipticarum, auctore C.~G.~J.~\scn{Jacobi}, p.~14.\footnotemark}\footnotetext{C.~G.~J.~Jacobi's gesammelte Werke, vol.~I, p.~67.\Sig{K.}}, and thus by a beautiful theorem of \scn{Legendre} it can be reduced to integrals of the first and second kind.

To conclude, let us note how the case of the problem treated in the paper mentioned above, for a surface that differs only slightly from a sphere, can be reduced to the case of the sphere without expanding in series.

Let $r = 1 + \gamma z$ be the equation of the surface, where $\gamma$ is a small constant whose higher powers are to be neglected and $z$ denotes a function of $\theta$ and $\varphi$. Let us agree to mark by a prime the value of a function of $\theta$, $\varphi$ when $\theta$, $\varphi$ are changed to $\theta'$, $\varphi'$. Write $ds'$ for the element of the surface at $\theta'$, $\varphi'$, and let $p$ be the distance between the points on the surface corresponding to the pairs of coordinates $\theta$, $\varphi$ and $\theta'$, $\varphi'$. Then the problem requires that the equation
\[
V = \int \frac{\varrho'\,ds'}{p},
\]
in which the double integration extends over the whole surface, or from $\theta' = 0$, $\varphi' = 0$ to $\theta' = \pi$, $\varphi' = 2\pi$, hold for all values of $\theta$, $\varphi$ in the same range. If $d\sigma'$ is the element of the spherical surface corresponding to the element $ds'$ and cut out by the same radius vectors, and $q$ is the distance between the points on the sphere corresponding to $\theta$, $\varphi$ and $\theta'$, $\varphi'$, then the simplest geometric considerations give at once
\[
ds' = (1 + 2\gamma z')\,d\sigma'
\]
and
\[
p = q\left(1 + \frac{1}{2}\gamma(z + z')\right).
\]
\DWPage{II}{88}Substituting these expressions, we can write our equation as
\[
V = \int \varrho'\left(1 + \gamma\left(\frac{3}{2}z' - \frac{1}{2}z\right)\right)\frac{d\sigma'}{q},
\]
or
\[
V + \frac{1}{2}\gamma z\int \frac{\varrho'\,d\sigma'}{q} = \int \varrho'\left(1 + \frac{3}{2}\gamma z'\right)\frac{d\sigma'}{q}.
\]
The second-to-last equation shows that the integral multiplied by $\gamma$ in the last equation differs from $V$ by only a quantity of order $\gamma$. We can therefore replace it by $V$ and get the equation
\[
\left(1 + \frac{1}{2}\gamma z\right) V = \int \varrho'\left(1 + \frac{3}{2}\gamma z'\right)\frac{d\sigma'}{q},
\]
which reduces the problem to the case of the spherical surface. We see that we must multiply the given potential value by $1 + \frac{1}{2}\gamma z$, take the result as the potential on the spherical surface, and then divide the density determined on that assumption by $1 + \frac{3}{2}\gamma z$. \DWRule

\DWItemTitle{08_three_squares}{VIII}{89}{On the decomposability of numbers into three squares.}{By G.~Lejeune Dirichlet.\\ Crelle, Journal für die reine und angewandte Mathematik, vol.~40, pp.~228--232.}{On the decomposability of numbers into three squares}

\leavevmode \DWPage{II}{91}The theory of decomposing integers $n$ that are not of either of the forms $4k$, $8k+7$ into three squares with no common divisor is one of the more complicated parts of higher arithmetic if we mean to develop it fully---that is, not merely to show that the decomposition is possible, but also to determine the number of all possible decompositions. This number can be expressed either in terms of the number of binary forms of determinant $-n$, as \scn{Gauss} first showed\footnote{Disquisitiones arithmeticae, art.~292\Sic{12}.}, or independently of that number\footnote{\scn{Crelle}'s Journal, vol.~21, p.~155.\textsuperscript{1)}\par\noindent\textsuperscript{1)} P.~496 of vol.~I of this edition of G.~Lejeune Dirichlet's works.\Sig{K.}}. There are cases, however, in which all we need to assume is that a decomposition is possible. In particular, the proof of \scn{Fermat}'s theorem on polygonal numbers given by \scn{Cauchy}\footnote{Exercices de Mathématiques by \scn{Cauchy}, year 1826, p.~265.\textsuperscript{2)}\par\noindent\textsuperscript{2)} Oeuvres complètes d'Augustin Cauchy, Series~II, vol.~VI, p.~320.\Sig{K.}} and later simplified by \scn{Legendre} rests solely on the fact that every number except those just excluded is the sum of three squares. So a simple proof that the decomposition is possible seems not entirely without interest. This paper gives such a proof.

We first need the familiar theorem that every positive ternary form of determinant $-1$---that is, every expression
\begin{equation}\tag{1}
  ax^2+by^2+cz^2+2a'yz+2b'xz+2c'xy
\end{equation}
\DWPage{II}{92}whose integer coefficients satisfy the equation
\begin{equation}\tag{2}
  aa'^2+bb'^2+cc'^2-abc-2a'b'c'=-1
\end{equation}
and in addition meet the conditions that
\[
  a,\quad b,\quad c,\quad bc-a'^2,\quad ac-b'^2,\quad ab-c'^2
\]
are positive (the first and fourth of these conditions, incidentally, imply the others)---is equivalent to the form
\begin{equation}\tag{3}
  x^2+y^2+z^2.
\end{equation}
To prove this theorem, it is enough to check that for determinant $-1$ the expression (3) is the only reduced positive form.

For (1) to be a reduced form, the theorem proved at the end of the preceding paper\footnote{Vol.~II, p.~48 of this edition of G.~Lejeune Dirichlet's works. The paper cited, \emph{On the reduction of positive quadratic forms in three indeterminate integers}, is printed in vol.~40 of Crelle's Journal immediately before this paper.\Sig{K.}} requires that $abc$ be no greater than $2$. If we take $a\leqq b\leqq c$, this gives at once
\[
  a=b=1.
\]
But by the definition of reduced forms, the absolute values of $2c'$ and $2b'$ cannot exceed $a$, and that of $2a'$ cannot exceed $b$. So we get
\[
  a'=b'=c'=0
\]
and then from (2)
\[
  c=1.
\]

With this established, to show that the positive number $a$ can be decomposed it is enough to find a positive ternary form (1) of determinant $-1$ whose first coefficient is $a$. Since such a form is equivalent to (3), we can transform (3) into it, and we get
\[
  a=\alpha^2+\alpha'^2+\alpha''^2
\]
where $\alpha$, $\alpha'$, $\alpha''$ are three of the nine coefficients of the substitution and can have no common divisor. For every term of the determinant formed from those nine \DWPage{II}{93}coefficients has either $\alpha$, $\alpha'$, or $\alpha''$ as a factor, and this determinant is equal to one.

It all comes down, then, to taking $a$ as given and satisfying equation (2) with five integers $b$, $c$, $a'$, $b'$, $c'$, subject only to the further condition that $bc-a'^2$ be positive. If we take $b'=1$, $c'=0$, the equation becomes
\[
  b=a\Delta-1
\]
where we have put
\[
  \Delta=bc-a'^2.
\]
We need only show that the positive number $\Delta$ can be chosen so that $-\Delta$ is a quadratic residue modulo $b=a\Delta-1$. On that assumption we can choose $c$ and $a'$ so that $a'^2-bc=-\Delta$. We shall now show that this condition can always be met by an odd value of $\Delta$ for which, when $a$ is of the form $4k+2$, $b=a\Delta-1$ is an odd prime $p$, and when $a$ is odd but not of the form $8k+7$, it is twice such a prime $p$.

Let us begin with the second case. We have the equation
\[
  2p=a\Delta-1
\]
in which for now we assume only that $p$ is odd, not yet that it is prime. If we put $\Delta=8t+\varepsilon$, with $\varepsilon$ equal to one of $1$, $3$, $5$, $7$, we see at once that for each of the four possibilities for $a$ modulo $8$, there are two possible forms for $\Delta$ modulo that divisor, or two values of $\varepsilon$, if $p$ is to be odd as required. For each of the eight cases this gives, take the equation that follows from $2p=a\Delta-1$, namely
\[
  \Dleg{p}{\Delta}=\Dleg{-2}{\Delta}
\]
(the \scn{Legendre} symbol is used here in the extended sense introduced by \scn{Jacobi}). Apply the law of reciprocity to its left-hand side, put in the known value of $\Dleg{-2}{\Delta}$, and then multiply by $\Dleg{-1}{p}=\pm 1$, where $\pm 1$ is likewise known from the particular linear form of $p$. This gives the results: \DWPage{II}{94}
\[
\begin{array}{r@{\quad}l}
  a=8k+1, &
  \begin{cases}
    \Delta=8t+3,\quad p=4s+1,\quad \Dleg{-\Delta}{p}=+1,\\[0.35em]
    \Delta=8t+7,\quad p=4s+3,\quad \Dleg{-\Delta}{p}=-1,
  \end{cases}\\[1.6em]
  a=8k+3, &
  \begin{cases}
    \Delta=8t+1,\quad p=4s+1,\quad \Dleg{-\Delta}{p}=+1,\\[0.35em]
    \Delta=8t+5,\quad p=4s+3,\quad \Dleg{-\Delta}{p}=+1,
  \end{cases}\\[1.6em]
  a=8k+5, &
  \begin{cases}
    \Delta=8t+3,\quad p=4s+3,\quad \Dleg{-\Delta}{p}=+1,\\[0.35em]
    \Delta=8t+7,\quad p=4s+1,\quad \Dleg{-\Delta}{p}=-1,
  \end{cases}\\[1.6em]
  a=8k+7, &
  \begin{cases}
    \Delta=8t+1,\quad p=4s+3,\quad \Dleg{-\Delta}{p}=-1,\\[0.35em]
    \Delta=8t+5,\quad p=4s+1,\quad \Dleg{-\Delta}{p}=-1.
  \end{cases}
\end{array}
\]
We see that if, as assumed, $a$ is not of the form $8k+7$, the condition $\Dleg{-\Delta}{p}=1$ can always be met. That $p$ can also be prime in all eight cases is clear from the expression
\[
  p=\tfrac{1}{2}(a\Delta-1)=4at+\tfrac{1}{2}(a\varepsilon-1)
\]
in which $\tfrac{1}{2}(a\varepsilon-1)$ is odd by the choice of $\varepsilon$ and in addition has no common divisor with $a$. This expression is therefore the general term of an arithmetic progression that necessarily contains primes. Once we have a prime $p$ for which $\Dleg{-\Delta}{p}=1$, $-\Delta$ is a quadratic residue modulo $p$ and consequently modulo $2p$ as well, as was to be proved.

When $a$ is even, we put $a=4k+2$ at once, since we know in advance that the condition cannot be met for $a=4k$. Since in the equation
\[
  p=a\Delta-1
\]
we assume $\Delta$ to be odd, $p$ is of the form $4s+1$, and we get
\[
  \Dleg{-1}{\Delta}=\Dleg{p}{\Delta}=\Dleg{\Delta}{p}=\Dleg{-\Delta}{p}.
\]
We must therefore give $\Delta$ the form $4t+1$ if $\Dleg{-\Delta}{p}=1$ is to hold. This gives
\[
  p=4at+a-1
\]
and once again this expression can be equal to a prime, modulo which $-\Delta$ is then a quadratic residue.

\leavevmode \DWPage{II}{95}The method we have just developed is not limited to the case of determinant $-1$, and we shall give a second example, for determinant $-3$.

If, as before, we look for the reduced forms of this determinant, the condition
\[
  abc\leqq 6
\]
with $a\leqq b\leqq c$ gives $a$ the value $1$, while $b$ can be $1$ or $2$. Since $2c'$ and $2b'$ cannot exceed $a=1$ in absolute value, it follows that
\[
  b'=c'=0
\]
and the equation that determines the determinant reduces to
\[
  a'^2-bc=-3.
\]
Since $2a'$ cannot exceed $b$ in absolute value either, if $b=1$, we have $a'=0$ and hence $c=3$. If, on the other hand, $b=2$, we have $2a'=0$ or $2a'=\pm 2$. The first value does not satisfy the equation above, in which $bc\geqq 4$. The only choice left is $a'=\pm 1$, which gives $c=2$. Dropping the lower sign, which amounts simply to changing the sign of $z$, we thus get the two reduced forms
\begin{equation}\tag{4}
  x^2+y^2+3z^2,\qquad x^2+2y^2+2z^2+2yz.
\end{equation}
Hence every positive ternary form (1) of determinant $-3$---that is, one whose coefficients satisfy the equation
\begin{equation}\tag{5}
  aa'^2+bb'^2+cc'^2-abc-2a'b'c'=-3
\end{equation}---will be equivalent to one of the forms (4). Now consider the remainders on division by $8$ that the expressions (4) leave when we give the elements $x$, $y$, $z$ every combination of even and odd values, excluding only the case in which all three are even, since the elements are always assumed to have no common divisor. We find that the first of the forms (4) gives all possible residues modulo $8$, while the second expression never takes either of the forms $8k+5$, $4k$ for any of these combinations. If we also bear in mind that two equivalent forms always represent the same numbers, we see at once that a form of determinant $-3$ that represents a number $8k+5$ or $4k$ (which is always the case, in particular, when one of its first three coefficients, say $b$, is such a number) cannot be equivalent to the second form and so must be equivalent to the first of the forms (4).

\leavevmode \DWPage{II}{96}Suppose now that we want to prove that the given number $a$ can be represented by the first of the forms (4). Following our earlier reasoning, we again put in (5)
\[
  b'=1,\qquad c'=0,\qquad \Delta=bc-a'^2
\]
and need only show that the positive number $\Delta$ can be chosen so that $b=a\Delta-3$ is of the form $8k+5$ or $4k$ and $-\Delta$ is at the same time a quadratic residue modulo $b$. Here we restrict ourselves to numbers $a$ that have no common divisor with the determinant, that is, numbers not divisible by $3$. If we put
\[
  \Delta=8\Delta'
\]
where $\Delta'$ is to be odd and not divisible by $3$, then $b$ will be relatively prime to $\Delta'$ and will be of the form $8k+5$, leaving only the other condition to meet. From the equation $b=8a\Delta'-3$ we have at once
\[
  \Dleg{b}{\Delta'}=\Dleg{-3}{\Delta'}
\]
or, taking account of the congruence $b\equiv 1\Dmod{4}$ and using familiar theorems,
\[
  \Dleg{b}{\Delta'}=\Dleg{\Delta'}{b}=\Dleg{-\Delta'}{b}=\Dleg{-3}{\Delta'}.
\]
Multiplying by $\Dleg{8}{b}=\Dleg{2}{b}=-1$ gives
\[
  \Dleg{-\Delta}{b}=-\Dleg{-3}{\Delta'}
\]
and we see that the condition $\Dleg{-\Delta}{b}=1$ is met if we put
\[
  \Delta'=6t-1
\]
and hence
\[
  b=48at-8a-3.
\]
Since this last expression can plainly be equal to a prime, we have proved that every number not divisible by $3$ can be expressed by the form
\[
  x^2+y^2+3z^2
\]
in such a way that $x$, $y$, $z$ have no common divisor. Similar considerations can be applied to numbers divisible by $3$, for which representation requires a condition that is easy to find, and also to numbers that can be expressed by the second of the forms (4).

\medskip
\noindent\hspace*{2em}Berlin, June 1850.

\DWItemTitle{09_division}{IX}{97}{On a problem concerning division.}{By G.~Lejeune Dirichlet.\\ Bericht über die Verhandlungen der Königl.\ Preuss.\ Akademie der Wissenschaften, 1851, pp.~20--25.}{On a problem concerning division}

\begin{center}
\DWPage{II}{99}{\small [Communicated at the meeting of the Physical-Mathematical Class\\
  of the Academy of Sciences on January~20, 1851.\footnotemark]\par}
\end{center}
\footnotetext{In the reports of the Academy for 1851 the communication is introduced on p.~20 with the words: Mr.\ Lejeune Dirichlet presented the following note \emph{on a problem concerning the theory of division}.\par When it was printed on pages 151 to 154 of volume~47 of Crelle's Journal (1854), Dirichlet changed the title and the text a little. I have used this later version here almost throughout.\Sig{K.}}
\DWRule[0.18\linewidth]

In a paper\footnote{Über die Bestimmung der mittleren Werthe in der Zahlentheorie.\textsuperscript{1)}\par\noindent\textsuperscript{1)} Vol.~II, p.~49 of this edition of G.~Lejeune Dirichlet's works. The remark cited is on p.~57.\Sig{K.}} among those of 1849, it was remarked in passing that when an integer $n$ is divided by all the integers no greater than it, the remainder is less than half the divisor more often than the reverse case occurs, in which it exceeds or equals half the divisor. It was also shown there that, as $n$ increases, the ratio of the number of divisors for which the first case occurs to their total number $n$ approaches the limit $2-\log 4=0.61370\ldots$. It seems of some interest to generalize the question and to determine the number $h$ of those among the divisors $1,2,\ldots,p$, where $p\leqq n$, for which the ratio of the remainder to the divisor is less than a given proper fraction $\alpha$. Let square brackets denote the greatest integer contained in the bracketed value, so that $x-[x]$ is always zero or a positive proper fraction. It is then easy to see that the divisor $s$ does or does not have the desired property according as the difference $\floor{\frac{n}{s}}-\floor{\frac{n}{s}-\alpha}$ is equal to \DWPage{II}{100}positive one or to zero. Thus we have
\[
  h=\sum_{1}^{p}\left(\floor{\frac{n}{s}}-\floor{\frac{n}{s}-\alpha}\right)
   =\sum_{1}^{p}\floor{\frac{n}{s}}-\sum_{1}^{p}\floor{\frac{n}{s}-\alpha}
\]
where the summation sign, as everywhere in what follows, refers to $s$. In this form the expression for $h$ is not suited to numerical calculation, nor does it show how $h$ changes as $n$ and $p$ increase. The following transformation, which can be used in many other cases as well, gives it a form suited to both purposes.

Let $y=f(x)$ be a function that decreases throughout as the variable $x$ increases from $x=\mu$ to $x=p$. The inverse function $x=F(y)$ will plainly have the same character and will likewise keep decreasing as the variable $y$ increases from $y=f(p)$ to $y=f(\mu)$. Let the constants $\mu$ and $p$ be integers, put for short
\[
  [f(\mu)]=\nu,\qquad [f(p)]=q
\]
and form the sequence
\[
  [f(\mu)],\quad [f(\mu+1)],\quad \ldots,\quad [f(s)],\quad \ldots,\quad [f(p)]
\]
in which each term equals or exceeds the next. We now want to find which terms of this sequence are equal to an arbitrary integer $t$ between $q$ and $\nu$.

To do this, first find the uniquely determined index $s$ of the term whose value is $\geqq t$, while the next is $<t$. We therefore have
\[
  [f(s)]\geqq t,\qquad [f(s+1)]<t
\]
or, what amounts to the same thing,
\[
  f(s)\geqq t,\qquad f(s+1)<t.
\]
From our assumption about the function $f(x)$ it follows that
\[
  s\leqq F(t),\qquad s+1>F(t)
\]
and so
\[
  s=[F(t)].
\]
Applying this result to $t$ and $t+1$, we see that the value $t$ \DWPage{II}{101}belongs only to the terms whose index $s$ meets both conditions
\[
  s>[F(t+1)],\qquad s\leqq [F(t)].
\]
Because the sequence has a given beginning and end, this result needs a modification: for $t=\nu$ the first condition becomes $s\geqq\mu$, and for $t=q$ the second must be replaced by $s\leqq p$.

Taking this result into account, we can now easily transform the sum
\[
  \sum_{\mu+1}^{p}[f(s)]\varphi(s)
\]
in which $\varphi(s)$ denotes an entirely arbitrary function. First group all the terms in which $[f(s)]$ has one and the same value, and then add all the partial sums so formed. If we put
\[
  \sum_{1}^{s}\varphi(s)=\Psi(s)
\]
we get, for the partial sum in which $[f(s)]$ has the value $t$,
\[
\begin{array}{ll}
  t\bigl(\Psi[F(t)]-\Psi[F(t+1)]\bigr), & \text{if } q<t<\nu,\\[0.3em]
  \nu\bigl(\Psi[F(\nu)]-\Psi(\mu)\bigr), & \text{if } t=\nu,\\[0.3em]
  q\bigl(\Psi(p)-\Psi[F(q+1)]\bigr), & \text{if } t=q
\end{array}
\]
and hence
\[
  \sum_{\mu+1}^{p}[f(s)]\varphi(s)
  =q\Psi(p)-\nu\Psi(\mu)+\sum_{q+1}^{\nu}\Psi[F(s)].
\]

Now set aside the first $\mu$ terms of each of the two sums in the expression given above for $h$, and apply the formula we have just found to the remaining terms. We get
\[
  \sum_{\mu+1}^{p}\floor{\frac{n}{s}}=\sum_{q+1}^{\nu}\floor{\frac{n}{s}}+pq-\mu\nu
\]
where $\floor{\frac{n}{\mu}}=\nu$ and $\floor{\frac{n}{p}}=q$, and
\[
  \sum_{\mu+1}^{p}\floor{\frac{n}{s}-\alpha}=\sum_{q'+1}^{\nu'}\floor{\frac{n}{s+\alpha}}+pq'-\mu\nu'
\]
where we have put $\floor{\frac{n}{\mu}-\alpha}=\nu'$, $\floor{\frac{n}{p}-\alpha}=q'$.

\leavevmode \DWPage{II}{102}Denote $\nu-\nu'$ by $\delta$ and $q-q'$ by $\varepsilon$ for short, so that $\delta$ and $\varepsilon$ can take only the values $0$ or $1$. Put the last sum in the form
\[
  \sum_{q'+1}^{\nu'}\floor{\frac{n}{s+\alpha}}
  =\sum_{q+1}^{\nu}\floor{\frac{n}{s+\alpha}}
  +\varepsilon\floor{\frac{n}{q+\alpha}}
  -\delta\floor{\frac{n}{\nu+\alpha}}
\]
and substitute. This gives
\[
\begin{aligned}
  h={}&\sum_{1}^{\mu}\left(\floor{\frac{n}{s}}-\floor{\frac{n}{s}-\alpha}\right)
  +\sum_{q+1}^{\nu}\left(\floor{\frac{n}{s}}-\floor{\frac{n}{s+\alpha}}\right) \\
  &+\left(p-\floor{\frac{n}{q+\alpha}}\right)\varepsilon
  -\left(\mu-\floor{\frac{n}{\nu+\alpha}}\right)\delta.
\end{aligned}
\]

The transformation we have just made, though valid for all values of $p$, offers an advantage only when $p$ is greater than $\sqrt{n}$, and in that case it offers the greatest advantage if, as we shall do below, we choose for the number $\mu$, left arbitrary until now, one of the integers next to $\sqrt{n}$. As is easy to see, the number of divisions then needed to determine $h$ exactly is about
\[
  2\sqrt{n}-\frac{n}{p}
\]
whereas the original expression required $p$ divisions.

Let us now assume that $p$ is of a higher order than $\sqrt{n}$, that is, that $\frac{p}{\sqrt{n}}$ grows without bound with $n$, and try to find the limiting value of the ratio $\frac{h}{p}$ of the number of divisors with the desired property to their total number $p$. For this purpose we can neglect all terms in the expression for $h$ that are of lower order than $p$. Omitting the first, which is of order at most $\sqrt{n}$, and the fourth, which can contain only a bounded number of units, we get
\[
  h=\sum_{q+1}^{\nu}\left(\floor{\frac{n}{s}}-\floor{\frac{n}{s+\alpha}}\right)
  +\left(p-\floor{\frac{n}{q+\alpha}}\right)\varepsilon
\]
or, on dropping the square brackets, which plainly produces a change of order at most $\sqrt{n}$,
\[
  h=n\sum_{q+1}^{\nu}\left(\frac{1}{s}-\frac{1}{s+\alpha}\right)+\left(p-\frac{n}{q+\alpha}\right)\varepsilon.
\]

\leavevmode \DWPage{II}{103}If we change the upper limit $\nu$ to $\infty$, the sum increases by
\[
  \frac{1}{\nu+1}-\frac{1}{\nu+1+\alpha}
  +\frac{1}{\nu+2}-\frac{1}{\nu+2+\alpha}+\cdots<\frac{1}{\nu+1}
\]
which, when multiplied by $n$, is again of order at most $\sqrt{n}$. Thus we get
\[
  \lim\frac{h}{p}=\frac{n}{p}\sum_{q+1}^{\infty}\left(\frac{1}{s}-\frac{1}{s+\alpha}\right)
  +\left(p-\frac{n}{q+\alpha}\right)\frac{\varepsilon}{p}.
\]

We must now distinguish the case in which the quotient $\frac{n}{p}$, which by assumption is $\geqq 1$, grows without bound from the case in which it remains bounded.

In the first case the second term approaches zero, while the ratio of the sum in the first term to $\frac{\alpha}{q}$ approaches one. So the limit of $\frac{h}{p}$ is the same as that of $\frac{n}{pq}\alpha$, namely $\alpha$.

In the second case, where $\frac{n}{p}$ and hence also $q=\floor{\frac{n}{p}}$ remain bounded, it is convenient to put the limiting value of $\frac{h}{p}$ given directly by the last equation into a different form. In place of the sum we write the difference of two other sums, the first taken from $s=1$ to $s=\infty$ and the second to $s=q$, and then express the first by an integral. Our equation thus becomes
\[
  \lim\frac{h}{p}=\frac{n}{p}\int_{0}^{1}\frac{1-\varphi^{\alpha}}{1-\varphi}\,d\varphi
  -\frac{n}{p}\sum_{1}^{q}\left(\frac{1}{s}-\frac{1}{s+\alpha}\right)
  +\left(1-\frac{n}{p}\,\frac{1}{q+\alpha}\right)\varepsilon
\]
where the integral, which can be expressed in terms of logarithms and circular functions for any rational value of $\alpha$, is a familiar and much-studied transcendental function. If in particular we put $p=n$, then $q=1$, $q'=0$, $\varepsilon=1$, and the limiting expression becomes
\[
  \lim\frac{h}{n}=\int_{0}^{1}\frac{1-\varphi^{\alpha}}{1-\varphi}\,d\varphi.
\]

\leavevmode \DWPage{II}{104}The table of this transcendental function in \scn{Gauss}'s paper \emph{Disquisitiones generales circa seriem infinitam}\ldots{} [General investigations of an infinite series]\footnote{Gauss' Werke, vol.~III, p.~161.\Sig{K.}} makes it easy to determine the value of $\alpha$ that corresponds to a given value of the integral. We find, for example, that if the ratio of the remainder to the divisor is to be less than $\alpha$ for half the divisors $1,2,\ldots,n$, we must have $\alpha=0.384686\ldots$. \DWRule

\DWItemTitle{10_binary_forms}{X}{105}{On the composition of binary forms of the second degree.\footnotemark}{A dissertation in which the author, P.~G.~Lejeune Dirichlet, doctor of philosophy and full professor designate, invites you to hear the address that he is to give in public on May~6 at 12~o'clock, to take up his place in the Faculty of Philosophy as the rules require.\\ Berlin, Academic Press, 1851.}{On the composition of binary forms of the second degree}%
\footnotetext{When this was printed on pages 155 to 160 of volume~47 of Crelle's Journal (1854), Dirichlet changed the text a little in some places. I have used this later version here almost throughout.\Sig{K.}}%

\leavevmode \DWPage{II}{107}Several years ago now, when I set out to carry over to the theory of complex numbers the question of the number of classes of forms of the second degree corresponding to a given determinant, I had to set out the elements of the theory of forms afresh, since they had previously been developed only for real integers. I managed to give that account of the elements in a few pages, helped by certain considerations not yet used in this theory, which apply equally well to real and complex integers\footnote{Recherches sur les formes quadratiques à coefficients et à indéterminées complexes, in Crelle's Journal, vol.~XXIV\footnotemark{}.}\footnotetext{Vol.~I, p.~533 of this edition of G.~Lejeune Dirichlet's works.\Sig{K.}}. In that paper I confined the inquiry to the properties concerning the equivalence and transformation of forms and the representation of numbers by forms, the only ones needed for the question to which the paper was devoted. I did not take up the composition of forms then. The illustrious \scn{Gauss}, as is well known, treated this subject in the fifth section of the ``Disquisitiones arithmeticae'' with the greatest generality, to be sure, but with calculations so long that very few have been able to grasp the nature of composition. It was all the harder because the great mathematician, as he himself pointed out, gave synthetic proofs of the more difficult theorems for the sake of brevity, leaving out the analysis by which he had discovered them. So I think I may be confident that a new and entirely elementary account of the subject will not be unwelcome to those who practice the art of analysis.

\par\Needspace{7\baselineskip}%
\DWSection{I.}

Before we take up the composition of forms, we must set out a few facts that are either known or easily deduced from what is known.

\leavevmode \DWPage{II}{108}We will call given values $\zeta,\zeta',\zeta'',\ldots$ satisfying the congruence
\[
  u^2\equiv D
\]
for the respective moduli $m,m',m'',\ldots$ concordant if we can find a root $Z$ of the same congruence modulo $mm'm''\ldots$ such that
\[
  \zeta\equiv Z\Dmod{m},\qquad \zeta'\equiv Z\Dmod{m'},\qquad \zeta''\equiv Z\Dmod{m''},\quad \ldots.
\]

It will be enough to consider the case in which the moduli $m,m',m'',\ldots$ are odd and relatively prime to $D$.

It is easy to see that the stated congruences cannot be satisfied unless, for each prime that divides two or more of $m,m',m'',\ldots$, the corresponding values $\zeta,\zeta',\zeta'',\ldots$ are congruent to one another. If this condition holds, we can read off from the given values $\zeta,\zeta',\zeta'',\ldots$ the residues $\pi,\pi',\pi'',\ldots$ of $Z$ modulo the distinct primes $p,p',p'',\ldots$ that divide the product $mm'm''\ldots$. Now the residues $\pi,\pi',\pi'',\ldots$ are plainly roots of our congruence for the respective moduli $p,p',p'',\ldots$. So it follows from the elementary facts of the theory of congruences that there is a root $Z$, and only one, that satisfies the congruence modulo $mm'm''\ldots$ and is congruent to $\pi,\pi',\pi'',\ldots$ modulo $p,p',p'',\ldots$, respectively. And we see at once that
\[
  Z\equiv\zeta\Dmod{m},\qquad Z\equiv\zeta'\Dmod{m'},\qquad Z\equiv\zeta''\Dmod{m''},\quad \ldots.
\]

Since the constant term $D$ in our congruence is to keep the same value throughout what follows, we will for brevity denote a given root $\zeta$ corresponding to modulus $m$ by $(m,\zeta)$. With this notation we can conveniently write the root $Z$ that we get in the way just described from the given concordant roots $\zeta,\zeta',\zeta'',\ldots$, and that we will call composed of them, as follows:
\[
  (m,\zeta)(m',\zeta')(m'',\zeta'')\cdots=(mm'm''\ldots,Z).
\]
We note, moreover, that the roots $\zeta,\zeta',\zeta'',\ldots$ are always concordant if $m,m',m'',\ldots$ are pairwise relatively prime. This holds even in the case we have excluded, in which $m,m',m'',\ldots$ are not all relatively prime to $2D$. For it is clear that $Z$ is then completely determined modulo $mm'm''\ldots$ by the congruences
\[
  Z\equiv\zeta\Dmod{m},\qquad Z\equiv\zeta'\Dmod{m'},\qquad Z\equiv\zeta''\Dmod{m''},\quad \ldots,
\]
and that we also have
\[
  Z^2\equiv D\Dmod{mm'm''\ldots}.
\]

\par\Needspace{7\baselineskip}%
\DWPage{II}{109}\DWSection{II.}

For the forms of the second degree to be considered here,
\[
  ax^2+2bxy+cy^2,
\]
whose determinant is $D=b^2-ac$, we will assume that the coefficients $a,b,c$ have no common divisor, since the other cases can easily be reduced to this one. As is well known, the forms that satisfy this condition fall into two orders, according as at least one of the outer coefficients $a,c$ is odd or both are even. For brevity we will leave out the latter case, since the arguments we will use for the former apply to it as well, with the necessary changes.

If the indeterminates $x,y$ in a given form are assigned definite values that are relatively prime (as will always be understood), so that
\[
  ax^2+2bxy+cy^2=m,
\]
we will say that the number $m$ (which we will always assume to be relatively prime to $2D$) is represented by the form. If we choose integers $\xi,\eta$ such that $x\eta-y\xi=1$, it is known and easy to show that the expression
\[
  \zeta=(ax+by)\xi+(bx+cy)\eta
\]
is a root of the congruence $u^2\equiv D\Dmod{m}$, and that we always get the same root this way, however $\xi,\eta$ vary. The root $(m,\zeta)$, to which we will say that the given representation belongs, can be defined in another way, better suited to our purpose. If you multiply the equation that gave us $\zeta$ by $y$ and put $x\eta-1$ in place of the product $y\xi$, you see that
\begin{equation}\tag{1}
  ax+by\equiv -y\zeta\Dmod{m}.
\end{equation}
This congruence completely determines $\zeta$, provided $y$ is relatively prime to the modulus $m$. But if $y$ and the modulus have a greatest common divisor $\delta$ greater than one, which plainly divides $a$ as well, our congruence tells us nothing more than
\[
  \frac{ax+by}{\delta}\equiv -\frac{y}{\delta}\zeta\Dmod{\frac{m}{\delta}}.
\]
So for the prime divisors of $\delta$, if any, that do not divide $\frac{m}{\delta}$, the residues of $\zeta$ cannot be found this way. You can easily remedy this by noting that the equations given above imply
\[
  \zeta\equiv bx\eta,\qquad x\eta\equiv 1\Dmod{\delta},
\]
\DWPage{II}{110}and hence
\begin{equation}\tag{2}
  \zeta\equiv b\Dmod{\delta}.
\end{equation}
Together with the earlier formula, this now tells us exactly what the residues of $\zeta$ are modulo each divisor of $m$. We note that if $\varepsilon$ is a common divisor of $x$ and $m$, we get in the same way
\begin{equation}\tag{3}
  \zeta\equiv -b\Dmod{\varepsilon}.
\end{equation}

We add the following facts, which, though quite familiar, will be useful to have before us here.

1\textsuperscript{o}. If two forms are equivalent (properly equivalent, as we will always understand), and the first becomes the second under the substitution
\[
  x=\alpha x'+\beta y',\qquad y=\gamma x'+\delta y',
\]
where $\alpha\delta-\beta\gamma=1$, it is clear that any number $m$ that can be represented by one can also be represented by the other. And it is easy to show that two representations of the same number connected by the preceding equations belong to the same root $(m,\zeta)$. Thus the representations that belong to a given expression $(m,\zeta)$ must be assigned to an entire class, and that class will be unique.

2\textsuperscript{o}. Conversely, we can show that if two forms with the same determinant represent the same number $m$ and both representations belong to the same root $(m,\zeta)$, then the forms are equivalent.

3\textsuperscript{o}. Finally, given any root $(m,\zeta)$, there is plainly a class whose forms can represent $m$ so that the root corresponding to these representations is $(m,\zeta)$. For the form
\[
  \left(m,\zeta,\frac{\zeta^2-D}{m}\right),
\]
whose coefficients have no common divisor and in which $m$ is odd, manifestly represents $m$ when we set
\[
  x=1,\qquad y=0.
\]
This representation clearly belongs to $(m,\zeta)$.

\par\Needspace{7\baselineskip}%
\DWSection{III.}

With these preliminaries settled, let us take up our problem. Given two forms $\varphi$ and $\varphi'$ with the same determinant $D$, let $m$ and $m'$ be any two odd integers, relatively prime to $D$, that can be represented by $\varphi$ and $\varphi'$, respectively, so that the roots $(m,\zeta)$ and $(m',\zeta')$ \DWPage{II}{111}to which these representations belong are concordant. Under these assumptions, it all comes down to proving that the representations of $mm'$ belonging to the expression $(m,\zeta)(m',\zeta')$ are always given by the same form, or rather, must be assigned to the same class, however $m,m'$ vary. That is the fundamental theorem of this theory.

Let us suppose the given forms $(a,b,c)$, $(a',b',c')$ have been prepared so that the expressions $(a,b)$, $(a',b')$ are concordant. This can be done, for example, by transforming one of the two forms into an equivalent one whose first coefficient has no common divisor with the first coefficient of the other. But we must be quite clear that the analysis that follows requires nothing more than that $(a,b)$ and $(a',b')$ be concordant: $a$ and $a'$ need be relatively prime neither to one another nor to $2D$. Write $(aa',B)$ for the expression that comes from composing $(a,b)$ and $(a',b')$, so that
\[
  B\equiv b\Dmod{a},\qquad B\equiv b'\Dmod{a'},\qquad D=B^2-aa'C,
\]
where $C$ is an integer. We can plainly replace the forms by these equivalent ones:
\[
  ax^2+2Bxy+a'Cy^2=\varphi,\qquad a'x'^2+2Bx'y'+aCy'^2=\varphi'.
\]
Multiplying them first by $a$ and $a'$, respectively, and then multiplying them together, gives the equations
\begin{gather*}
  (ax+By)^2-Dy^2=a\varphi,\qquad (a'x'+By')^2-Dy'^2=a'\varphi',\\[0.3em]
  \begin{aligned}
    \bigl((ax+By)(a'x'+By')+Dyy'\bigr)^2
    &- D\bigl((ax+By)y'+(a'x'+By')y\bigr)^2 \\
    &= aa'\varphi\varphi'.
  \end{aligned}
\end{gather*}
If we now note that $D=B^2-aa'C$ gives us
\begin{equation}\tag{4}
  (ax+By)(a'x'+By')+Dyy'=aa'X+BY,
\end{equation}
where we have set
\begin{equation}\tag{5}
  X=xx'-Cyy',\qquad Y=(ax+By)y'+(a'x'+By')y=axy'+a'x'y+2Byy',
\end{equation}
the last equation, divided by $aa'$, takes the form
\begin{equation}\tag{6}
  aa'X^2+2BXY+CY^2=\varphi\varphi'=\psi.
\end{equation}

Now that we have expressed the product of the forms $\varphi$ and $\varphi'$ by the form $\psi$ with the same determinant $D$, leaving the variables indeterminate, let us suppose that both $x,y$ and $x',y'$ are assigned definite values, relatively prime in each pair, that give $\varphi=m$, $\varphi'=m'$ and satisfy the conditions stated above. This done, we must show, 1\textsuperscript{st}, that the representation of $mm'$ by the form $\psi$, \DWPage{II}{112}which we see is given by equations (5) and (6), is proper, that is, that $X$ and $Y$ have no common divisor; and 2\textsuperscript{nd}, that the root to which this representation belongs, say $(mm',Z)$, really is composed of the roots $(m,\zeta)$ and $(m',\zeta')$ to which we suppose the representations of $m$ and $m'$ belong.

1\textsuperscript{o}. To show that $X$ and $Y$ have no common divisor, let us start by supposing that a prime $p$ divides them both, and see what follows. Since $p$ must divide at least one of $m,m'$, let us suppose, as we may, that $m$ is a multiple of $p$. Now I say that $m'$ too must be divisible by $p$. For since $X$ and $Y$ are divisible by $p$, it is clear that multiplying the first of equations (5) by $-ay'$ and the second by $x'$ and adding gives an integer divisible by $p$:
\[
  (a'x'^2+2Bx'y'+aCy'^2)y=m'y.
\]
If you now suppose that $m'$ is not divisible by $p$, then $y$, and so $a$ as well, must be multiples of $p$. But then from
\[
  xx'-Cyy'=X\equiv 0\Dmod{p}
\]
and the fact that $x$ is relatively prime to $y$, we infer that $x'\equiv 0$, which makes it clear, finally, that
\[
  m'=a'x'^2+2Bx'y'+aCy'^2
\]
is a multiple of $p$. Since $p$ divides both $m$ and $m'$, equation (1) gives us
\[
  ax+By\equiv -y\zeta,\qquad a'x'+By'\equiv -y'\zeta'\Dmod{p}.
\]
When we substitute these formulas, the second of equations (5) becomes the congruence
\[
  (\zeta+\zeta')yy'\equiv 0\Dmod{p}.
\]
If $\zeta+\zeta'\equiv 0$, it would follow that $\zeta'\equiv -\zeta$, contrary to the hypothesis that the roots $\zeta$ and $\zeta'$ are concordant, in other words, that $\zeta'\equiv\zeta$. It remains to see what follows from either of the assumptions $y\equiv 0$, $y'\equiv 0$, which are entirely analogous. If $y$, and hence, by the congruence $xx'-Cyy'\equiv 0$, $x'$ as well, were divisible by $p$, then equations (2) and (3) would give us
\[
  \zeta\equiv B,\qquad \zeta'\equiv -B\Dmod{p},
\]
and just as before,
\[
  \zeta+\zeta'\equiv 0\Dmod{p}.
\]
We have thus shown that $X$ and $Y$ are relatively prime.

\leavevmode \DWPage{II}{113}2\textsuperscript{o}. To prove now that the root to which the representation of $mm'$ belongs, and which we have denoted by $(mm',Z)$, really is composed of $(m,\zeta)$ and $(m',\zeta')$, it will be enough, by symmetry, to show that $Z\equiv\zeta$ modulo any prime divisor $p$ of $m$. Since equation (1) gives
\[
  ax+By\equiv -\zeta y\Dmod{p},
\]
we easily deduce from equation (4) and the second of equations (5) the congruences
\[
  \bigl(-\zeta(a'x'+By')+Dy'\bigr)y\equiv aa'X+BY,\qquad (-\zeta y'+a'x'+By')y\equiv Y\Dmod{p}.
\]
Multiplying the second by $\zeta$ and adding it to the first, and using the formula $\zeta^2\equiv D\Dmod{m}$, we find
\[
  aa'X+BY\equiv -Y\zeta\Dmod{p}.
\]
Comparing this congruence with
\[
  aa'X+BY\equiv -YZ\Dmod{p},
\]
you see that
\[
  Z\equiv\zeta\Dmod{p}
\]
if $p$ does not divide $Y$. It remains to consider the case in which $Y$ is divisible by $p$; in this case equation (2) gives $Z\equiv B\Dmod{p}$. Now if $y$ too is a multiple of $p$, we have in the same way $\zeta\equiv B\Dmod{p}$, and hence
\[
  Z\equiv\zeta\Dmod{p}.
\]
But if $y$ is not divisible by $p$, the congruence we found above gives
\[
  a'x'+By'-\zeta y'\equiv 0\Dmod{p},
\]
from which it is easy to see that $p$ is a factor of the product $a'm'$. For
\[
  a'm'=(a'x'+By')^2-Dy'^2\equiv(a'x'+By')^2-\zeta^2 y'^2\equiv 0\Dmod{p}.
\]
We now have to distinguish two cases. Suppose first that $a'$ is not divisible by $p$. Since in this case $m'$ is divisible by $p$, we have
\[
  a'x'+By'+\zeta' y'\equiv 0\Dmod{p}.
\]
Comparing this formula with the one above, we find
\[
  (\zeta+\zeta')y'\equiv 0\Dmod{p},
\]
\DWPage{II}{114}a congruence that leads to an absurd conclusion. For since $\zeta+\zeta'$ cannot be a multiple of $p$, it would follow that $y'\equiv 0\Dmod{p}$, and so, by the equation
\[
  m'=a'x'^2+2Bx'y'+aCy'^2,
\]
that $a'\equiv 0\Dmod{p}$, contrary to our hypothesis. So this case cannot occur. In the second case, where $a'$ is divisible by $p$, the congruence
\[
  a'x'+By'-\zeta y'\equiv 0\Dmod{p}
\]
gives
\[
  (B-\zeta)y'\equiv 0\Dmod{p}.
\]
Now if $p$ does not divide $y'$, we have
\[
  \zeta\equiv B\Dmod{p},
\]
which agrees with the congruence $Z\equiv B\Dmod{p}$. But if $p$ divides $y'$ and therefore $m'$ as well, equation (2) gives
\[
  \zeta'\equiv B\Dmod{p}.
\]
From this you will infer, as before, that $\zeta\equiv B\Dmod{p}$, if you bear in mind that the roots $\zeta$ and $\zeta'$ are concordant. \DWRule

\DWItemTitle{11_rigid_body}{XI}{115}{On the motion of a rigid body in an incompressible fluid medium.\footnotemark}{By G.~Lejeune Dirichlet.\\ Bericht über die Verhandlungen der Königl.\ Preuss.\ Akademie der Wissenschaften, 1852, pp.~12--17.}{On the motion of a rigid body in an incompressible fluid medium}%
\footnotetext{In the reports of the Academy for 1852 the communication is introduced on p.~12 with the words: Mr.\ Lejeune Dirichlet read a paper on some cases in which the motion of a rigid body in an incompressible fluid medium can be determined theoretically.\Sig{K.}}%

\leavevmode \DWPage{II}{117}It seems that even in the simplest case no one has yet derived, from the general equations of hydrodynamics known since \scn{Euler}, the resistance that a rigid body encounters when moved through a fluid at rest. Or, what comes in essence to the same thing, there is no example of a purely theoretical determination of the changes that a stationary rigid body immersed in a fluid produces in the fluid's motion of translation. A distinguished mathematician\footnote{Résumé des leçons de Mécanique données à l'Ecole Polytechnique by Mr.~\scn{Navier}, p.~480.} well versed in investigations of this kind has therefore been led to think that the known methods of integration are not sufficient for this problem, even if the fluid extends to infinity and we give the rigid body the simplest shape. But this opinion is unfounded, and the problem can be treated in full when the rigid body is a sphere, or when it is an ellipsoid. Of these two cases, only the first, the simpler one, will be discussed in this announcement.

To treat the problem first in the second of the forms mentioned above, let $c$ be the radius of the stationary sphere and let its center be the origin of the rectangular axes of $x,y,z$. Let the homogeneous fluid, initially at rest and with density denoted by $\varrho$, be acted on by an accelerating force $\sigma$. At any given time $t$ this force is to have the same magnitude and direction everywhere, but it can vary arbitrarily with time, so that its components $\alpha,\beta,\gamma$ are given functions of $t$. Now denote by $p$ the pressure at the point $(x,y,z)$ after time $t$ and by $u,v,w$ the three components of velocity, and put, for short: \DWPage{II}{118}
\begin{gather*}
  r=\sqrt{x^2+y^2+z^2},\\
  \lambda=\int_{0}^{t}\alpha\,dt,\qquad
  \mu=\int_{0}^{t}\beta\,dt,\qquad
  \nu=\int_{0}^{t}\gamma\,dt,\\
  \varphi=\left(1+\frac{c^3}{2r^3}\right)(\lambda x+\mu y+\nu z).
\end{gather*}
To determine $p,u,v,w$ we then have
\begin{align*}
  u&=\frac{\partial\varphi}{\partial x}
   =\left(1+\frac{c^3}{2r^3}\right)\lambda
   -\frac{3c^3x}{2r^5}(\lambda x+\mu y+\nu z),\\
  v&=\frac{\partial\varphi}{\partial y}
   =\left(1+\frac{c^3}{2r^3}\right)\mu
   -\frac{3c^3y}{2r^5}(\lambda x+\mu y+\nu z),\\
  w&=\frac{\partial\varphi}{\partial z}
   =\left(1+\frac{c^3}{2r^3}\right)\nu
   -\frac{3c^3z}{2r^5}(\lambda x+\mu y+\nu z),\\
  \frac{1}{\varrho}p
  &=T-\frac{c^3}{2r^3}(\alpha x+\beta y+\gamma z)-\tfrac{1}{2}(u^2+v^2+w^2)
\end{align*}
where $T$ is an arbitrary quantity depending only on $t$. As \scn{Euler} already remarked, this quantity remains undetermined in every problem of hydrodynamics unless the pressure at a point on the surface of the fluid is taken as given at every instant. This indeterminacy in the expression for $p$, however, plainly does not affect the result of combining all the elementary pressure forces acting on a closed surface into a single force and a couple. On the surface of our sphere all these elementary forces have a single resultant that passes through the center. A very simple calculation gives its components as
\[
  \frac{2\pi}{3}c^3\alpha\varrho,\qquad
  \frac{2\pi}{3}c^3\beta\varrho,\qquad
  \frac{2\pi}{3}c^3\gamma\varrho
\]
and so the expression for the resultant is
\[
  \frac{2\pi}{3}c^3\varrho\sigma;
\]
we also see that it is parallel to the force $\sigma$. Thus in our case the resultant pressure exerted by the moving fluid on the surface of the rigid body depends only on the accelerating force acting at each instant, not on the velocity of the fluid. When the accelerating force ceases to act, this pressure vanishes too, $\lambda,\mu,\nu$ become constant, and the motion at once becomes steady, with $u,v,w$ no longer depending on $t$. The steady motion that sets in is always of the same kind, provided we look only at the ratios of the velocities and \DWPage{II}{119}consider only the relative positions of the paths traced by the particles of the fluid, not the absolute positions of these curves in space. These curves are all plane curves, and their planes all pass through a certain straight line that we can take as the axis of the system of curves. They lie symmetrically about it, so that the curves in any one plane generate all the others by rotation about the axis. The direction of the axis, which passes through the center of the sphere, is determined by the three angles it makes with the coordinate axes. Their cosines are equal to
\[
  \frac{\lambda}{\sqrt{\lambda^2+\mu^2+\nu^2}},\qquad
  \frac{\mu}{\sqrt{\lambda^2+\mu^2+\nu^2}},\qquad
  \frac{\nu}{\sqrt{\lambda^2+\mu^2+\nu^2}}
\]
where $\lambda,\mu,\nu$ are understood to be the values of these quantities after they have become constant. The equations of these curves take a very simple form when we introduce polar coordinates. Pass an arbitrary plane through the axis and denote by $\theta$ the angle between the axis and the radius vector $r$ drawn to any point of the plane. All the curves are then contained in the equation
\[
  (r^3-c^3)\sin^2\theta=\varepsilon r
\]
where the parameter $\varepsilon$ must range over the interval from $0$ to $\infty$ for the equation to represent all the curves in the plane. It is easy to see that for large $\varepsilon$ these curves take more and more nearly the shape of straight lines parallel to the axis, while as $\varepsilon$ decreases the shape of such a curve keeps approaching that of a semicircle continued at its two endpoints along its extended diameter.

To derive from the results just outlined the simplest case of the motion of a rigid body in a fluid at rest, let us take the sphere to be homogeneous, or at least assume that its center of gravity coincides with its center. Denote the mean density of the sphere by $\varrho'$. If we let an accelerating force with components
\[
  -\frac{\varrho}{2\varrho'}\alpha,\qquad
  -\frac{\varrho}{2\varrho'}\beta,\qquad
  -\frac{\varrho}{2\varrho'}\gamma
\]
act on every part of the sphere, the resultant pressure exerted by the fluid is canceled at every instant. We can then let the sphere be free to move without its ceasing to be at rest and without altering the motion of the fluid \DWPage{II}{120}found above. The mechanical system formed by the sphere and the fluid is of the kind called free. Suppose now that an accelerating force with components $-\alpha,-\beta,-\gamma$ acts everywhere on this system as a whole. By composition we then find the motion that ensues in our initially stationary system when the sphere is acted on by an accelerating force whose components are
\[
  -\left(1+\frac{\varrho}{2\varrho'}\right)\alpha,\qquad
  -\left(1+\frac{\varrho}{2\varrho'}\right)\beta,\qquad
  -\left(1+\frac{\varrho}{2\varrho'}\right)\gamma
\]
while no force drives the fluid. In this motion the components of velocity at time $t$ for every part of the sphere are $-\lambda,-\mu,-\nu$, while in the fluid at that same time, at the point with coordinates
\[
  x-\int_{0}^{t}\lambda\,dt,\qquad
  y-\int_{0}^{t}\mu\,dt,\qquad
  z-\int_{0}^{t}\nu\,dt
\]
the components of velocity are
\[
  u-\lambda,\qquad v-\mu,\qquad w-\nu.
\]
Thus under the accelerating force $\left(1+\frac{\varrho}{2\varrho'}\right)\sigma$, whose direction and magnitude may vary arbitrarily, the sphere moves in the resisting medium just as it would in empty space if at each instant the force were reduced in the ratio of $2\varrho'+\varrho$ to $2\varrho'$ without changing its direction. The additional force $\frac{\varrho}{2\varrho'}\sigma$ is therefore used to overcome the resistance of the fluid. But this resistance does not fit the usual conception of how a fluid medium acts on a rigid body moving in it. On that view there is already a resistance to overcome even when the motion at one instant is to remain unaltered during the next interval of time. In our case, by contrast, we have seen that the motion of the rigid body becomes straight and uniform the instant the accelerating force ceases to act. Here the resistance does not depend at all on the motion the body already has, but solely on the \emph{change} in motion to be brought about in the next interval of time. It is always equal to the same fraction of the force that would bring about that same change in empty space and is directed straight against it, which is hardly what one would have expected when the speed is to be reduced. \DWRule

\DWItemTitle{12_gauss_recip}{XII}{121}{On the first of Gauss's proofs of the law of reciprocity in the theory of quadratic residues.}{By G.~Lejeune Dirichlet.\\ Crelle, Journal für die reine und angewandte Mathematik, vol.~47, pp.~139--150.}{On the first of Gauss's proofs of the law of reciprocity}

\leavevmode \DWPage{II}{123}Of the many proofs of the fundamental theorem of the theory of quadratic congruences, the earliest, which \scn{Gauss} found as early as 1796 and published in the \emph{Disquisitiones arithmeticae (Sectio IV)}\footnote{Gauss' Werke, vol.~I, pp.~104--111.\Sig{K.}}, has always seemed particularly remarkable to me, both for the very simple idea behind it and because, so far as I know, it is the only proof in which the argument never leaves the domain of congruences of the second degree, to which the theorem essentially belongs. The other proofs, by contrast, rest on principles that seem more or less foreign to this domain\footnote{\scn{Gauss} himself assesses his first proof in a later paper (\emph{Comment. soc. Gott. vol.~XVI pag. 70})\footnotemark{} as follows: ``\emph{Sed omnes hae demonstrationes, etiamsi respectu rigoris nihil desiderandum relinquere videantur, e principiis nimis heterogeneis derivatae sunt, prima forsan excepta, quae tamen per ratiocinia magis laboriosa procedit, operationibusque prolixioribus premitur.}'' [But all these proofs, even if they seem to leave nothing to be desired in rigor, are derived from principles too foreign to the subject, except perhaps the first, which, however, proceeds by more laborious reasoning and is weighed down by longer calculations.]}\footnotetext{Gauss' Werke, vol.~II, p.~4.\Sig{K.}}. But if this beautiful proof lacks the brevity that distinguishes some of the later proofs to so high a degree, the defect is not inherent in the method. It is due instead to the incidental fact that no symbol suited to calculation is used to express certain relations that recur frequently in this approach. This made it necessary to distinguish eight different cases, each of which breaks down again into several subdivisions. By introducing the symbol first used by \scn{Legendre} in the more general sense that \scn{Jacobi} later gave it, and by making a few other simplifications that likewise leave the substance of the proof unchanged, we can shorten it \DWPage{II}{124}to the point where it seems hardly to lag behind any of the others in brevity, provided we do not overlook the fact that some of the derivations it contains are indispensable to the theory of quadratic residues even if we choose a different way to prove the law of reciprocity. I felt all the more justified in devoting a few pages to a new presentation of the subject, simplified along these lines, because experience has shown me again and again how hard the large number of separate cases makes the earlier version for beginners in mathematics.

\par\Needspace{7\baselineskip}%
\DWSection{\S~1.}

In this first section we shall give some elementary results and definitions that will be indispensable in what follows.

According as the congruence
\[
  x^2 \equiv k \Dmod{m}
\]
in which $k$ denotes a positive or negative integer, has a solution or not, we call $k$ a quadratic residue or nonresidue modulo $m$, whose sign of course makes no difference. For our purposes we may always assume that $k$ and $m$ have no common divisor. In the particularly important case where $m$ is an odd prime $p$, the symbol
\[
  \Dleg{k}{p}
\]
is to denote positive or negative one, according as $k$ is a quadratic residue or nonresidue modulo $p$.

The familiar theorem that the product $k'k''\ldots$ is a quadratic residue or nonresidue modulo $p$ according as the number of factors $k', k'', \ldots$ that are quadratic nonresidues modulo $p$ is even or odd is expressed in our notation by the equation
\[
  \Dleg{k'k''\ldots}{p} = \Dleg{k'}{p}\Dleg{k''}{p}\cdots.
\]

For the congruence
\[
  x^2 \equiv k \Dmod{p^\varpi}
\]
with $\varpi > 1$ to have a solution, the condition
\[
  \Dleg{k}{p} = 1
\]
\DWPage{II}{125}is plainly necessary, and it is also easy to prove that once this condition is met, the congruence is solvable for every value of $\varpi$.

The congruence
\[
  x^2 \equiv k \Dmod{2^\varpi}
\]
is a different matter. For $\varpi = 1$ the odd number $k$ has no condition to satisfy; if
\[
  \varpi = 2 \quad\text{or}\quad \varpi \geqq 3
\]
the necessary and sufficient condition for the congruence to be solvable is that $k$ have the corresponding form
\[
  4\mu + 1 \quad\text{or}\quad 8\mu + 1.
\]

If the modulus in our congruence is the product of powers of distinct primes, the congruence is solvable if and only if it is solvable modulo each of the prime powers.

We now want to give a more general meaning to the symbol $\Dleg{k}{p}$, which was defined above for the case where $p$ denotes an odd prime that does not divide the positive or negative number $k$. Suppose that the odd number $m$, whose sign makes no difference, has no common divisor with $k$ and is decomposed into its prime factors $p', p'', p''', \ldots$, whether equal or unequal, so that $m = p'p''p'''\ldots$. By the symbol $\Dleg{k}{m}$ we shall mean the product
\[
  \Dleg{k}{p'}\Dleg{k}{p''}\Dleg{k}{p'''}\cdots.
\]
As is easy to see, in such a symbol $k$ can be replaced by a number congruent to $k$ modulo $m$, and the two equations
\[
  \Dleg{k}{m}\Dleg{l}{m} = \Dleg{kl}{m}, \qquad \Dleg{k}{m}\Dleg{k}{n} = \Dleg{k}{mn}
\]
hold for such symbols. But we must not overlook the fact that $\Dleg{k}{m}$ no longer has the same relation to the congruence
\[
  x^2 \equiv k \Dmod{m}
\]
as it did when $m$ was prime. If the congruence has a solution, it still follows that $\Dleg{k}{m} = 1$ must hold, since by what we have shown above, all the factors whose product defines $\Dleg{k}{m}$ are then equal to \DWPage{II}{126}positive one. But plainly we cannot go the other way and infer that the congruence has a solution from the condition $\Dleg{k}{m} = 1$.

Finally, still assuming $m$ odd, let us note that the solvability of the congruence
\[
  lx^2 \equiv k \Dmod{m}
\]
when $k$ and $l$ are relatively prime to $m$, implies the equation
\[
  \Dleg{kl}{m} = 1.
\]
This is clear at once if we put the congruence in the form
\[
  (lx)^2 \equiv kl \Dmod{m}.
\]

\par\Needspace{7\baselineskip}%
\DWSection{\S~2.}

We now come to the subject of this paper itself: the criteria that distinguish, for a given positive or negative number $k$, the odd prime moduli $p$ for which $k$ is a quadratic residue from those for which it is not.

By the theorem stated above, the distinction we seek comes down to making the same distinction for the prime factors of $k$. We thus have only three cases to examine, in which $k$ is equal to one of the numbers $-1$, $2$, or to a positive odd prime $q$. For these three cases, the criteria we want are contained in the following equations, in which the odd prime $p$ is assumed to differ from $q$ and, like $q$, to be positive:
\begin{gather}
  \Dleg{-1}{p} = (-1)^{\frac{1}{2}(p-1)}, \tag{$a$} \\
  \Dleg{2}{p} = (-1)^{\frac{1}{8}(p^2-1)}, \tag{$b$} \\
  \Dleg{q}{p}\Dleg{p}{q} = (-1)^{\frac{1}{2}(p-1)\cdot\frac{1}{2}(q-1)}. \tag{$c$}
\end{gather}
According to the first of these equations,
\[
  \Dleg{-1}{p} = +1 \quad\text{or}\quad \Dleg{-1}{p} = -1
\]
according as $p$ is of the form $4\mu+1$ or $4\mu+3$; according to the second, \DWPage{II}{127}we have
\[
  \Dleg{2}{p} = 1 \quad\text{for}\quad p = 8\mu+1,\; 8\mu+7
\]
but
\[
  \Dleg{2}{p} = -1 \quad\text{for}\quad p = 8\mu+3,\; 8\mu+5;
\]
and according to the third, we always have
\[
  \Dleg{q}{p} = \Dleg{p}{q}
\]
except when both primes $p, q$ are of the form $4\mu+3$, in which case we have
\[
  \Dleg{q}{p} = -\Dleg{p}{q}.
\]

Equations $(a)$ and $(b)$ are easy to prove in certain special cases. For the first, take the case where $p$ is of the form $4\mu+3$, so that $\Dleg{-1}{p} = -1$ must hold. If this did not hold for all primes $4\mu+3$, let $p$ be the smallest for which $\Dleg{-1}{p} = 1$. We can then put
\[
  e^2 + 1 = ph
\]
and if, as we can always do, we choose $e < p$ and even, then also $h < p$, and the latter number is of the form $4\mu+3$. Thus $h$ has a prime factor $r < p$ of the same form $4\mu+3$. For this prime, the equation $e^2+1 = ph$ gives the equation
\[
  \Dleg{-1}{r} = 1
\]
contrary to our assumption.

To prove, secondly, that we always have
\[
  \Dleg{2}{p} = -1
\]
when $p$ is of one of the forms $8\mu+3$, $8\mu+5$, suppose there are primes of one of these forms for which the theorem does not hold, and denote the smallest by $p$. We can again put
\[
  e^2 - 2 = ph
\]
and if we choose $e$ odd and less than $p$, then, since
\[
  e^2 - 2 = 8\mu + 7,
\]
\DWPage{II}{128}$h$ will be of the form $8\mu+5$, $8\mu+3$ according as $p$ is of the form $8\mu+3$, $8\mu+5$, and will also be less than $p$. Now no product of prime factors all of the forms $8\mu+1$, $8\mu+7$ can give a number of the form $8\mu+3$ or $8\mu+5$. So $h$ has a prime factor $r$ of the form $8\mu+3$ or $8\mu+5$ for which, by the equation above and contrary to our assumption, we would have $\Dleg{2}{r} = 1$.

To be brief, we shall pass over the quite similar proof that $\Dleg{-2}{p} = -1$ when $p$ has either of the forms $8\mu+5$, $8\mu+7$. For the case $p = 8\mu+7$, put this last result in the form
\[
  \Dleg{2}{p}\Dleg{-1}{p} = -1
\]
and note that, by what we have proved above, since $8\mu+7$ is a special case of $4\mu+3$, we have
\[
  \Dleg{-1}{p} = -1.
\]
We thus get, for primes $p = 8\mu+7$,
\[
  \Dleg{2}{p} = 1
\]
so the theorem $(b)$ is now proved for all primes that are not of the form $8\mu+1$.

\par\Needspace{7\baselineskip}%
\DWSection{\S~3.}

Before we can set about proving in general the equations stated in the preceding section, we need to draw some consequences from them, assuming them to be true. We preface these consequences with the following observation.

To find the remainder on dividing a product of odd factors $r$,
\[
  R = \Dprod r
\]
by $4$, write each factor $r$ in the form $(r-1)+1$. In multiplying we can omit all terms in which the first terms of these binomials are multiplied by one another. Thus
\[
  R \equiv 1 + \Dsum (r-1) \Dmod{4}
\]
or, in other words, $\frac{1}{2}(R-1)$ and $\Dsum\frac{1}{2}(r-1)$ are \emph{of the same parity}, that is, both are even or both are odd.

\leavevmode \DWPage{II}{129}In the same way, from $R^2 = \Dprod r^2$, since every odd square $r^2$ is of the form $8\mu+1$, it follows that
\[
  R^2 \equiv 1 + \Dsum (r^2-1) \Dmod{64}
\]
and hence again that the numbers $\frac{1}{8}(R^2-1)$ and $\Dsum\frac{1}{8}(r^2-1)$ have the same parity.

With this observation it is now easy to derive from the above equations the following more general ones of the same form, in which $P$ and $Q$ denote any two positive odd numbers with no common divisor:
\begin{gather}
  \Dleg{-1}{P} = (-1)^{\frac{1}{2}(P-1)}, \tag{$a'$} \\
  \Dleg{2}{P} = (-1)^{\frac{1}{8}(P^2-1)}, \tag{$b'$} \\
  \Dleg{Q}{P}\Dleg{P}{Q} = (-1)^{\frac{1}{2}(P-1)\cdot\frac{1}{2}(Q-1)}. \tag{$c'$}
\end{gather}

Put $P = \Dprod p$, where $p$ runs through all the prime factors of $P$, repeated or distinct. Apply theorem $(a)$ to each $p$ and multiply all the resulting equations together. This gives
\[
  \Dleg{-1}{P} = (-1)^{\Dsum\frac{1}{2}(p-1)}
\]
which turns into equation $(a')$ when we replace the exponent by the number $\frac{1}{2}(P-1)$, which has the same parity. Theorem $(b')$ is seen to hold in the same way.

To prove equation $(c')$, decompose $Q$ as well into its prime factors $q$. The left-hand side can then be written as a product of expressions of the form $\Dleg{q}{p}\Dleg{p}{q}$, pairing each $p$ with each $q$. Replacing each such expression by its value from formula $(c)$, we get
\[
  \Dleg{Q}{P}\Dleg{P}{Q} = (-1)^{\Dsum\frac{1}{2}(p-1)\cdot\frac{1}{2}(q-1)}
\]
where the summation sign covers every pair $p, q$. The sum is therefore the product of the factors
\[
  \Dsum\frac{1}{2}(p-1) \quad\text{and}\quad \Dsum\frac{1}{2}(q-1)
\]
for which we can substitute the numbers of the same parity,
\[
  \frac{1}{2}(P-1) \quad\text{and}\quad \frac{1}{2}(Q-1).
\]
This gives equation $(c')$.

\leavevmode \DWPage{II}{130}Multiplying equations $(a')$ and $(c')$ gives
\[
  \Dleg{-Q}{P}\Dleg{P}{Q} = (-1)^{\frac{1}{2}(P-1)\cdot\frac{1}{2}(Q+1)} \quad\text{or}\quad \Dleg{-Q}{P}\Dleg{P}{-Q} = (-1)^{\frac{1}{2}(P-1)\cdot\frac{1}{2}(-Q-1)}.
\]
Thus equation $(c')$ still holds when applied to the positive number $P$ and the negative number $-Q$, and in this case it follows from $(a')$ and the original equation $(c')$. Likewise, the latter plainly follows from $(a')$ and equation $(c')$ applied to the pair $P, -Q$, and the same observation of course applies to equations $(a)$ and $(c)$, which are included in our present equations.

\par\Needspace{7\baselineskip}%
\DWSection{\S~4.}

To prove theorems $(a)$ and $(c)$ in general, we now start from the assumption that both hold up to, but not including, an arbitrary positive odd prime $q$. That is, the first holds for every positive odd prime less than $q$, and the second for any two such primes. If we can deduce from this assumption that equation $(a)$ holds for $q$ and equation $(c)$ for every pair $p, q$, as long as the positive odd prime $p$ is less than $q$, then both theorems, which are plainly true for the first primes, are proved in general.

It is easy to see that the proof we need comes down to settling the following two points.

First, we must show that if, for a suitable choice of sign in $\varpi = \pm p$, we have
\[
  \Dleg{\varpi}{q} = 1
\]
then, in keeping with equation $(c)$ applied to the pair $q, \varpi$, we must have
\[
  \Dleg{q}{\varpi} = \Dleg{\varpi}{q}(-1)^{\frac{1}{2}(q-1)\cdot\frac{1}{2}(\varpi-1)} = (-1)^{\frac{1}{2}(q-1)\cdot\frac{1}{2}(\varpi-1)}.
\]

Second, if $q$ is of the form $4\mu+1$ and $\Dleg{p}{q} = -1$, we must deduce the equation $\Dleg{q}{p} = -1$ and at the same time show that this second case occurs for every $q$ of the form $4\mu+1$. That is, among the primes $p$ less than $q$ there is always at least one that is a quadratic nonresidue modulo $q$.

\leavevmode \DWPage{II}{131}For if $q$ is of the form $4\mu+3$, equation $(a)$ has already been proved for $q$, so by the observation at the end of the preceding section it makes no difference for which of the pairs $p, q$ and $-p, q$ we prove equation $(c)$. But from
\[
  \Dleg{-1}{q} = -1
\]
it follows that
\[
  \Dleg{-p}{q} = -\Dleg{p}{q};
\]
that is, one of these pairs always falls under the first case.

If, on the other hand, $q$ is of the form $4\mu+1$, then from the assumption
\[
  \Dleg{p}{q} = 1
\]
the first case gives (putting $\varpi = p$)
\[
  \Dleg{q}{p} = 1
\]
and from the assumption
\[
  \Dleg{p}{q} = -1
\]
the second gives
\[
  \Dleg{q}{p} = -1
\]
as it should. That we also have
\[
  \Dleg{-1}{q} = 1
\]
can be seen as follows. For a prime $p$ belonging to the second case we have
\[
  \Dleg{p}{q} = -1, \qquad \Dleg{q}{p} = -1.
\]
If we had
\[
  \Dleg{-1}{q} = -1
\]
and consequently
\[
  \Dleg{-p}{q} = 1
\]
then the first case would give
\[
  \Dleg{q}{p} = 1
\]
in contradiction to the result deduced from the second case.

\leavevmode \DWPage{II}{132}Before we turn to the two points just described, we must note that our assumption at the beginning of this section plainly implies, by the way we derived equations $(a')$ and $(c')$ from equations $(a)$ and $(c)$ in the preceding section, that equation $(c')$ holds for any two relatively prime odd numbers, provided they are not both negative and all their prime factors are less than $q$.

\par\Needspace{7\baselineskip}%
\DWSection{\S~5.}

Under the condition that holds in the first case,
\[
  \Dleg{\varpi}{q} = 1
\]
we can put
\[
  e^2 - \varpi = qf.
\]
If we take $e$ even and less than $q$ in this equation, as we can always do, then $f$ will be odd, positive\footnote{In what follows, Latin letters denote numbers that are necessarily positive, while Greek letters denote numbers that can be positive or negative.} (since the absolute value $p$ of $\varpi$ is less than $q$), and also less than $q$. Our equation must be treated separately according as $f$ is or is not divisible by $\varpi$.

I. If $f$ is not divisible by $\varpi$, we have by \S~1:
\[
  \Dleg{\varpi}{f} = 1, \qquad \Dleg{qf}{\varpi} = \Dleg{q}{\varpi}\Dleg{f}{\varpi} = 1.
\]
Multiplying and applying equation $(c')$ to the pair $f, \varpi$, we get
\[
  \Dleg{q}{\varpi} = (-1)^{\frac{1}{2}(f-1)\cdot\frac{1}{2}(\varpi-1)}.
\]
On the other hand, the equation above, in which $e$ is even, tells us that
\[
  \frac{1}{2}(f-1) \quad\text{and}\quad \frac{1}{2}(q-1) + \frac{1}{2}(\varpi+1)
\]
are numbers of the same parity. Substituting the second for the first in the exponent and dropping the even number $\frac{1}{4}(\varpi^2-1)$, we get, as required,
\[
  \Dleg{q}{\varpi} = (-1)^{\frac{1}{2}(q-1)\cdot\frac{1}{2}(\varpi-1)}.
\]

\leavevmode \DWPage{II}{133}II. If $f$ contains the factor $\varpi$, put
\[
  e = \varpi\varepsilon, \qquad f = \varpi\varphi
\]
so that $\varpi$ and $\varphi$ have the same sign. From the resulting equation
\[
  \varpi\varepsilon^2 - 1 = q\varphi
\]
we get
\[
  \Dleg{\varpi}{\varphi} = 1, \qquad \Dleg{-q\varphi}{\varpi} = \Dleg{q}{\varpi}\Dleg{-\varphi}{\varpi} = 1
\]
and hence, by multiplying and applying $(c')$ to the numbers $\varpi, -\varphi$, only one of which is negative,
\[
  \Dleg{q}{\varpi} = (-1)^{\frac{1}{2}(\varpi-1)\cdot\frac{1}{2}(\varphi+1)}.
\]
Now $\frac{1}{2}(q-1)$ and $\frac{1}{2}(\varphi+1)$ plainly have the same parity, so this gives
\[
  \Dleg{q}{\varpi} = (-1)^{\frac{1}{2}(q-1)\cdot\frac{1}{2}(\varpi-1)}.
\]

\par\Needspace{7\baselineskip}%
\DWSection{\S~6.}

In the second case the assumption
\[
  \Dleg{p}{q} = -1, \qquad q = 4\mu + 1
\]
does not let us write down an equation at once, as we did in the first. We must first show that there is an auxiliary prime $p'$ less than $q$ which satisfies the condition $\Dleg{q}{p'} = -1$. If $q$ is of the form $8\mu+5$, this is not hard to show. Then $q-2$ is of the form $8\mu+3$ and so has a prime factor $p'$ of one of the forms $8\mu+3$, $8\mu+5$, which is less than $q$ and for which $q \equiv 2 \Dmod{p'}$, so that $\Dleg{q}{p'} = \Dleg{2}{p'}$, or, by \S~2, $\Dleg{q}{p'} = -1$.

It is not so easy to show that $p'$ exists when $q$ is of the form $8\mu+1$. The need to prove this for that case as well was perhaps the greatest difficulty \scn{Gauss} had to overcome in his first proof of the law of reciprocity. He arrived at it by an extraordinarily ingenious argument that comes down, in essence, to the following.

Let $2m+1 < q$, and suppose that $q$ is a quadratic residue modulo all odd primes no greater than $2m+1$. Then \DWPage{II}{134}by \S~1, and because $q = 8\mu+1$, the congruence $x^2 \equiv q$ is solvable for any modulus which, apart from an arbitrary power of $2$, contains only odd prime factors not exceeding $2m+1$. But the product
\[
  1 \pdot 2 \pdot 3 \ldots (2m+1) = M
\]
meets these conditions, and we may therefore put
\[
  k^2 \equiv q \Dmod{M}
\]
with $k$ chosen positive. We then have
\[
  (q-1^2)(q-2^2)\ldots(q-m^2) \equiv (k^2-1^2)(k^2-2^2)\ldots(k^2-m^2) \Dmod{M}.
\]
Now multiplying the right-hand side by the factor $k$, which is relatively prime to $M$, lets us write it as the product of consecutive integers
\[
  (k+m)(k+m-1)\ldots(k-m).
\]
This product is a multiple of $M$, as we can easily show by arithmetic alone, and as also follows from the fact that, when divided by $M$, it represents a number of combinations. So the left-hand side must also be divisible by $M$. Writing the quotient of this division in the form
\[
  \frac{1}{m+1} \cdot \frac{q-1^2}{(m+1)^2-1^2} \cdot \frac{q-2^2}{(m+1)^2-2^2} \cdots \frac{q-m^2}{(m+1)^2-m^2}
\]
gives an immediate contradiction if we take $m$ to be the integer just below $\sqrt{q}$, for then the quotient is a product of proper fractions. We have tacitly assumed that this choice of the number $m$ meets the condition $2m+1 < q$ on which our deduction rests. It does indeed, since $2m+1 < 2\sqrt{q}+1$, and $2\sqrt{q}+1$ is plainly less than $q$ for all primes $8\mu+1$, the smallest of which is $17$. We have thus proved that there is always a prime $p'$ less than $2m+1$ and hence less than $q$ for which $\Dleg{q}{p'} = -1$.

Note also that for our auxiliary prime $p'$ we have
\[
  \Dleg{p'}{q} = -1
\]
since the assumption $\Dleg{p'}{q} = 1$ would, by the preceding section, imply $\Dleg{q}{p'} = 1$.

\leavevmode \DWPage{II}{135}We now turn to showing that from
\[
  \Dleg{p}{q} = -1
\]
where $q = 4\mu+1$, it always follows that
\[
  \Dleg{q}{p} = -1.
\]
We can take $p$ to be distinct from the auxiliary prime $p'$, since for the latter we already know that both equations
\[
  \Dleg{p'}{q} = -1, \qquad \Dleg{q}{p'} = -1
\]
hold at once. Using these we can express our assumption by the equation
\[
  \Dleg{pp'}{q} = 1
\]
and the conclusion to be drawn from it by the equation
\[
  \Dleg{q}{pp'} = 1.
\]
The first of these equations allows us, then, to put
\[
  e^2 - pp' = q\varphi
\]
with $e$ even and less than $q$. Then $\varphi$ will be odd and, since $p < q$, $p' < q$, less than $q$ in absolute value. We now have to distinguish three cases, according as $\varphi$ is divisible by neither of the primes $p, p'$, by just one, or by both at once. Since the equation above and the one we are to deduce from it,
\[
  \Dleg{q}{pp'} = 1
\]
are symmetric in $p$ and $p'$, it makes no difference in treating the second case whether we take $p$ or $p'$ as the factor of $\varphi$.

I. If $\varphi$ is divisible by neither $p$ nor $p'$, it follows from our equation $e^2-pp' = q\varphi$ that
\[
  \Dleg{pp'}{\varphi} = 1, \qquad \Dleg{q\varphi}{pp'} = \Dleg{q}{pp'}\Dleg{\varphi}{pp'} = 1
\]
and hence, by multiplying and applying $(c')$,
\[
  \Dleg{q}{pp'} = (-1)^{\frac{1}{2}(pp'-1)\cdot\frac{1}{2}(\varphi-1)}.
\]

\leavevmode \DWPage{II}{136}But by the equation above, in which $q = 4\mu+1$, the numbers $\frac{1}{2}(pp'-1)$, $\frac{1}{2}(\varphi-1)$ are of opposite parity, that is, one of them is even, so that we must have
\[
  \Dleg{q}{pp'} = 1.
\]

II. By the symmetry just noted, we can take $\varphi$ to be divisible by $p'$. If we put
\[
  \varphi = p'\psi, \qquad e = p'g
\]
our equation $e^2-pp' = q\varphi$ becomes
\[
  p'g^2 - p = q\psi
\]
where $\psi$ is divisible by neither $p$ nor $p'$. From this last equation we get
\[
  \Dleg{pp'}{\psi} = 1, \qquad \Dleg{p'q\psi}{p} = 1, \qquad \Dleg{-pq\psi}{p'} = 1
\]
and multiplying gives
\[
  \Dleg{q}{pp'} = \Dleg{pp'}{\psi}\Dleg{\psi}{pp'}\Dleg{p'}{p}\Dleg{-p}{p'}
\]
or, if we apply equation $(c')$ to the two pairs $pp', \psi$ and $p', -p$,
\[
  \Dleg{q}{pp'} = (-1)^{\frac{1}{2}(pp'-1)\cdot\frac{1}{2}(\psi-1)+\frac{1}{2}(p+1)\cdot\frac{1}{2}(p'-1)}.
\]
Replace $\frac{1}{2}(\psi-1)$ by the number $\frac{1}{2}(p+1)$, which by the equation above has the same parity as $\frac{1}{2}(\psi-1)$, and put $\frac{1}{2}(p-1)+\frac{1}{2}(p'-1)$ in place of $\frac{1}{2}(pp'-1)$. The exponent then takes the value
\[
  \frac{1}{2}(p+1)(p'-1) + \frac{1}{4}(p^2-1)
\]
which is plainly even. Thus
\[
  \Dleg{q}{pp'} = 1.
\]

III. If in the third case we put
\[
  \varphi = pp'\psi, \qquad e = pp'g
\]
the equation $e^2-pp' = q\varphi$ becomes
\[
  pp'g^2 - 1 = q\psi
\]
from which it follows that
\[
  \Dleg{pp'}{\psi} = 1, \qquad \Dleg{-q\psi}{pp'} = \Dleg{q}{pp'}\Dleg{-\psi}{pp'} = 1
\]
and then that \DWPage{II}{137}
\[
  \Dleg{q}{pp'} = (-1)^{\frac{1}{2}(pp'-1)\cdot\frac{1}{2}(\psi+1)}.
\]
Now $\frac{1}{2}(\psi+1)$ is plainly even, so in the end we get
\[
  \Dleg{q}{pp'} = 1.
\]

Equations $(a)$ and $(c)$, and $(a')$ and $(c')$, which we derived from them, are thus proved in general.

\par\Needspace{7\baselineskip}%
\DWSection{\S~7.}

It now remains only to deal with the case of theorem $(b)$ left open above, for primes of the form $8\mu+1$.

Let $q$ be any prime of this form, and suppose that the theorem holds for all smaller primes of the same form or, what by the result already proved in \S~2 amounts to exactly the same thing, for \emph{all} primes less than $q$. If we can deduce from this assumption that $\Dleg{2}{q} = 1$, the theorem will hold without restriction. To prove this equation we shall derive a contradiction from the assumption $\Dleg{2}{q} = -1$.

Choose an auxiliary prime $p$ less than $q$ with the property that $\Dleg{p}{q} = -1$. Then by the assumption just made we have
\[
  \Dleg{2p}{q} = 1
\]
and so can put
\[
  e^2 - 2p = q\varphi.
\]
If we take $e$ odd and less than $q$, then $\varphi$ will also be odd and will be less than $q$ in absolute value. We must now distinguish the two cases in which $\varphi$ is not divisible by $p$ and in which it is.

I. In the first case we have at once
\[
  \Dleg{2p}{q\varphi} = \Dleg{2}{q}\Dleg{2}{\varphi}\Dleg{p}{q\varphi} = 1, \qquad \Dleg{q\varphi}{p} = 1
\]
and then
\[
  \Dleg{2}{q} = \Dleg{2}{\varphi}\Dleg{p}{q\varphi}\Dleg{q\varphi}{p} = \Dleg{2}{\varphi}(-1)^{\frac{1}{2}(p-1)\cdot\frac{1}{2}(q\varphi-1)}.
\]
Now equation $(b')$, in which the sign of $P$ makes no difference, and \DWPage{II}{138}which follows from $(b)$, plainly applies to the number $\varphi$, all of whose prime factors satisfy equation $(b)$. Since this gives
\[
  \Dleg{2}{\varphi} = (-1)^{\frac{1}{8}(\varphi^2-1)}
\]
the last equation, under the assumption $\Dleg{2}{q} = -1$, can be written in the form
\[
  -1 = (-1)^{\frac{1}{8}[2(p-1)(q\varphi-1)+\varphi^2-1]}.
\]
The bracketed expression plainly changes by a multiple of $16$ if we replace $q\varphi-1$ and $\varphi$ by numbers congruent to them \emph{modulo} $8$. Now from the equation above, $e^2-2p = q\varphi$, since
\[
  e^2 \equiv 1, \qquad q \equiv 1 \Dmod{8}
\]
we have at once
\[
  q\varphi - 1 \equiv -2p, \qquad \varphi \equiv 1 - 2p \Dmod{8}.
\]
So our expression is congruent \emph{modulo} $16$ to
\[
  -4p(p-1) + (1-2p)^2 - 1,
\]
hence to zero, and the right-hand side of our equation is therefore equal to positive one, contrary to the left-hand side.

II. If $\varphi$ is divisible by $p$, put
\[
  \varphi = p\psi, \qquad e = pg
\]
so that the equation above, $e^2-2p = q\varphi$, becomes
\[
  pg^2 - 2 = q\psi.
\]
From this last equation and the assumption $\Dleg{2}{q} = -1$, we have
\[
  \Dleg{2p}{q\psi} = -\Dleg{2}{\psi}\Dleg{p}{q\psi} = 1, \qquad \Dleg{-2q\psi}{p} = \Dleg{2}{p}\Dleg{-q\psi}{p} = 1
\]
and then, as before,
\[
  -1 = (-1)^{\frac{1}{8}[2(p-1)(q\psi+1)+p^2+\psi^2-2]}.
\]
Again replace the numbers $q\psi+1$ and $\psi$ by the numbers $p-1$ and $p-2$, which by the equation above are congruent to them modulo $8$. We see that the bracketed expression in the exponent is congruent \emph{modulo} $16$ to
\[
  2(p-1)^2 + p^2 + (p-2)^2 - 2 = 4(p-1)^2,
\]
hence to zero, giving the same contradiction as before. \DWRule

\DWItemTitle{13_binary_pos_det}{XIII}{139}{Simplification of the theory of binary quadratic forms of positive determinant.}{By G.~Lejeune Dirichlet.\\ Abhandlungen der Königlich Preussischen Akademie der Wissenschaften, 1854, pp.~99--115.}{Simplification of the theory of binary quadratic forms}
\DWCrossNote{Contemporary French translation by J.~Hoüel with Dirichlet's addition: \DWHistTo{14_binary_pos_det_fr}{Paper~XIV, p.~159}.}

\begin{center}
\DWPage{II}{141}{\large\bfseries Simplification of the theory of binary quadratic forms of positive determinant.\par}\vspace{0.35em}
{\small [Read to the Academy of Sciences on July~13, 1854.\footnotemark]}
\end{center}
\footnotetext{The notice about it in the report of the Academy for 1854, p.~384, says: ``Mr.~Dirichlet read a paper: \emph{On a property of continued fractions, and its use for simplifying the theory of quadratic forms of positive determinant}.''\Sig{K.}}
\DWRule[0.18\linewidth]

The more ground higher arithmetic has come to cover through the epoch-making work of \scn{Gauss} and other, later work, the more desirable it seems to ease the approach to this beautiful branch of analysis as much as possible by simplifying its elementary part. With this aim, in several earlier papers I have already prefaced my investigations with new proofs of the known theorems they require. The present paper, devoted to the theory of quadratic forms of positive determinant, has a similar simplification in view. As is well known, in its present form the theory calls for arguments that go into a great deal of detail. As the following treatment will show, these can be dispensed with.

I begin with a few remarks on continued fractions. Though not new in substance, they need to be set out here in a form suited to the use we shall make of them.

\par\Needspace{7\baselineskip}%
\DWSection{\S~1.}

A finite or infinite continued fraction such as
\[
  \alpha + \cfrac[l]{1}{\beta + \cfrac[l]{1}{\gamma + \ddots}}
\]
will be denoted in what follows by
\[
  (\alpha, \beta, \gamma, \ldots).
\]
We note at once that we have only to consider continued fractions \DWPage{II}{142}whose terms are all integers, with the natural exception of the last term if the expansion is not carried to the end: as what is called a complete quotient, this term can have any other value. Of particular importance for arithmetic investigations are continued fractions all of whose terms are positive, except that zero is also allowed for the first term. A positive irrational quantity $\omega$ can be expressed in such a continued fraction in only \emph{one} way. We shall call the representation of $\omega$ in this form, or, if $\omega$ is negative, the representation of its absolute value with a minus sign in front, the normal continued fraction expansion of $\omega$.

Our first problem is to derive the normal expansion of the irrational quantity $\omega$ from a continued fraction such as
\[
  \omega = (\alpha, \beta, \ldots, \mu, \nu, p, q, r, \ldots, u, v, \ldots)
\]
in which the terms are all positive only from $p$ onward, including $p$ itself. It is easy to see that this can be done by a series of transformations that leave the terms after a sufficiently distant $u$ untouched, and that the number of new terms that have finally replaced $\alpha, \beta, \ldots, u$ will differ from the number of the original terms by an even or odd number according as $\omega$ is positive or negative.

To see this, first take the case in which $\nu$ is not the first term. We can then replace $\mu, \nu$ and some of the terms immediately following them, leaving all the others unchanged, by new terms whose number differs from the old number by an even number. They are all positive except for the first, which may be zero or negative, so that the irregularity in the given expansion moves back at least one place. In making this partial transformation we must distinguish whether $\nu$ is zero or has a negative value $-n$. In the first case the three terms $\mu, 0, p$ are to be replaced by the single term $\mu + p$. The other case breaks down into three subdivisions:
\[
  n > 1;\qquad n = 1,\quad p > 1;\qquad n = 1,\quad p = 1.
\]
The following equations are easy to verify. \DWPage{II}{143}Use the one that corresponds to the case at hand:
\begin{align*}
  (\mu, -n, p, q, \ldots\ldots) &= (\mu-1, 1, n-2, 1, p-1, q, \ldots),\footnotemark \\
  (\mu, -1, p, q, \ldots\ldots) &= (\mu-2, 1, p-2, q, \ldots), \\
  (\mu, -1, 1, q, r, s, \ldots) &= (\mu-q-2, 1, r-1, s, \ldots).
\end{align*}
\footnotetext{That negative terms can be removed from a continued fraction was already pointed out by \scn{Lagrange} (Mém. de l'Acad. de Berlin, year 1768, p.~152)\textsuperscript{1)}; but the equation he gave for this purpose, which is the same as the first of the above, does not suffice, since in the case $n = 1$ it introduces a new negative term. If we try to remove this term by applying the same equation again, we are brought back to the original continued fraction.\par\noindent\hspace*{1.2em}\textsuperscript{1)} Oeuvres de \scn{Lagrange}, vol.~2, p.~624.\Sig{F.}}\par\vspace{-\baselineskip}

As we see, such a partial transformation changes the number of terms by $2, 0, -2$ units in the three cases, in that order. It hardly needs saying that if one of the differences
\[
  n-2,\quad p-1,\quad p-2,\quad r-1
\]
which cannot be negative under our assumptions, comes down to zero, we must replace the zero and the two neighboring positive terms by a single term equal to the sum of the latter.

By repeating this procedure we can make all terms from the second (inclusive) onward positive. If the first is then also not negative, the operation is complete and the result agrees with what we said above, since all the successive changes in the number of terms are expressed by even numbers. But if the first term has a negative value $-a$, so that the continued fraction has the form
\[
  \omega = (-a, b, c, d, \ldots)
\]
then according as $b > 1$ or $b = 1$ we must put
\[
  \omega = -(a-1, 1, b-1, c, \ldots) \quad \text{or} \quad \omega = -(a-1, c+1, d, \ldots)
\]
so the result again agrees with what we claimed earlier.

\par\Needspace{7\baselineskip}%
\DWSection{\S~2.}

I. If the two quantities $\omega, \Omega$ and the integers $\alpha, \beta, \gamma, \delta$, the first integer being nonzero, satisfy the relations
\[
  \omega = \frac{\gamma + \delta\Omega}{\alpha + \beta\Omega},\qquad \alpha\delta - \beta\gamma = 1
\]
we can always write an equation of the form
\[
  \omega = (\lambda, m, \ldots, r, \sigma, \Omega)
\]
\DWPage{II}{144}in which, of the integers $\lambda, m, \ldots, r, \sigma$, only the first and last can be zero or negative, while the intervening terms, if there are any, are positive and even in number.

By the form of the assumed equations we can change the signs of $\alpha, \beta, \gamma, \delta$ simultaneously, so we may take $\alpha$ to be positive. If $\alpha = 1$, we have at once
\[
  \omega = \frac{\gamma + (\beta\gamma + 1)\Omega}{1 + \beta\Omega} = (\gamma, \beta, \Omega).
\]
If, on the other hand, $\alpha > 1$, expand $\frac{\gamma}{\alpha}$ into a continued fraction in the usual way, choosing all the remainders in the divisions positive. We get the continued fraction
\[
  \frac{\gamma}{\alpha} = (\lambda, m, \ldots, r)
\]
in which only $\lambda$ can be zero or negative. The number of terms $m, \ldots, r$ can be taken to be even, since, if necessary, we can split the term $r$, for which we initially get a value greater than one, into $(r-1, 1)$. The convergents belonging to this continued fraction,
\[
  \frac{\lambda}{1},\quad \frac{\lambda m + 1}{m},\quad \ldots,\quad \frac{\varphi}{f},\quad \frac{\gamma}{\alpha}
\]
are in lowest terms and have positive denominators, so the last one agrees both in value and in form with $\frac{\gamma}{\alpha}$. Moreover, by a familiar theorem,
\[
  \alpha\varphi - \gamma f = 1
\]
so comparing this with the relation among $\alpha, \beta, \gamma, \delta$ gives
\[
  \beta = \alpha\sigma + f,\qquad \delta = \gamma\sigma + \varphi
\]
where $\sigma$ is an integer. The fraction $\frac{\delta}{\beta}$ can therefore be attached to the sequence of convergents by means of the new term $\sigma$, and we have
\[
  \omega = (\lambda, m, \ldots, r, \sigma, \Omega).
\]

II. For what follows we need to look more closely at the special case in which $\alpha, \beta, \gamma, \delta$ are all positive and also satisfy the conditions
\[
  \gamma \geqq \alpha,\qquad \delta > \gamma.
\]
\DWPage{II}{145}It is easy to see that in this case $\lambda$ and $\sigma$ are positive. If $\alpha = 1$, this is already part of our assumption, for in this case
\[
  \lambda = \gamma,\qquad \sigma = \beta.
\]
If instead $\alpha > 1$, at least it is clear at once that $\lambda$, which by the above is the integer immediately below $\frac{\gamma}{\alpha}$, is positive. That $\sigma$ is positive too can be seen as follows. Since $\lambda$ is positive, the numerators of the convergents formed above are positive as well and form an increasing sequence from the very first, so that $\gamma > \varphi$. Now since
\[
  \delta = \gamma\sigma + \varphi
\]
if we took $\sigma = 0$, we would have $\delta = \varphi < \gamma$, and if we took $\sigma$ to be negative, then $\delta$ would also be negative, contrary to our assumption.

For greater uniformity, let us denote the positive numbers $\lambda, \sigma$ by $l, s$. In our special case, then,
\[
  \frac{\gamma}{\alpha} = (l, m, \ldots, r),\qquad \frac{\delta}{\beta} = (l, m, \ldots, r, s),\qquad \omega = (l, m, \ldots, r, s, \Omega)
\]
where the terms $l, m, \ldots, r, s$ are all positive and even in number.

\par\Needspace{7\baselineskip}%
\DWSection{\S~3.}

As we now turn to the subject of this paper itself, let us note that all the quadratic forms
\[
  ax^2 + 2bxy + cy^2 = (a, b, c)
\]
to be considered here have the same positive determinant
\[
  D = b^2 - ac,
\]
so we need not mention this again. The positive integer $D$ is arbitrary except that it must not be a square. Thus the outer coefficients $a, c$ are always nonzero, and it is clear that once we are given the middle coefficient and one of the outer coefficients in addition to $D$, the other coefficient, and hence the form itself, is completely determined.

To each form $(a, b, c)$ we assign an equation formed from the same coefficients,
\[
  a + 2b\omega + c\omega^2 = 0.
\]
\DWPage{II}{146}Its roots,
\[
  \omega = \frac{-b \mp \sqrt{D}}{c}
\]
are always to be written as they are here, with the third coefficient $c$ unchanged in the denominator. On this understanding we can distinguish the two values of $\omega$ as the first and second roots of the form $(a, b, c)$, according as they correspond to the upper or the lower sign. It is easy to see that a form is completely determined by its determinant and one of its roots. If the same value belongs to the two forms $(a, b, c), (A, B, C)$ as the first root of both or the second root of both, we have the equation
\[
  \frac{-b \mp \sqrt{D}}{c} = \frac{-B \mp \sqrt{D}}{C}
\]
in which either the upper signs or the lower signs apply. Then the irrationality of $\sqrt{D}$ gives at once
\[
  B = b,\qquad C = c
\]
that is, the two forms are identical.

When in what follows we call two forms
\begin{equation}\tag{1}
  ax^2 + 2bxy + cy^2,\qquad AX^2 + 2BXY + CY^2
\end{equation}
equivalent, we always mean proper equivalence. The term thus includes the existence of a substitution
\begin{equation}\tag{2}
  x = \alpha X + \beta Y,\qquad y = \gamma X + \delta Y,\qquad \begin{pmatrix}\alpha, & \beta \\ \gamma, & \delta\end{pmatrix}
\end{equation}
whose coefficients satisfy the condition
\begin{equation}\tag{3}
  \alpha\delta - \beta\gamma = 1
\end{equation}
and which takes the first form into the second. Solving equation (2) for $X$ and $Y$ then gives, from any such substitution, a similar one that transforms the second form into the first.

In certain exceptional cases, as is well known, there are other substitutions besides those just discussed that take equivalent forms into one another and, instead of satisfying condition (3), satisfy the opposite condition $\alpha\delta - \beta\gamma = -1$. We expressly note here that substitutions of this latter kind are to be excluded everywhere in what follows.

\leavevmode \DWPage{II}{147}With these preliminaries settled, it is now easy to prove the following theorems.

I. ``The corresponding roots $\omega$ and $\Omega$ of the equivalent forms (1) and the coefficients of the substitution (2) always satisfy the equation
\begin{equation}\tag{4}
  \omega = \frac{\gamma + \delta\Omega}{\alpha + \beta\Omega}\text{.''}.
\end{equation}
''

Put the equation to be proved in the form
\[
  \Omega = \frac{\gamma - \alpha\omega}{\beta\omega - \delta},
\]
substitute the value of $\omega$, and rationalize the denominator. Taking account of the equations $\alpha\delta - \beta\gamma = 1$, $D = b^2 - ac$, the right-hand side becomes
\[
  \frac{-M \mp \sqrt{D}}{N}
\]
where we have put
\begin{align*}
  M &= a\alpha\beta + b(\alpha\delta + \beta\gamma) + c\gamma\delta, \\
  N &= a\beta^2 + 2b\beta\delta + c\delta^2.
\end{align*}
The expressions $M$ and $N$ agree with those we get for $B$ and $C$ when we apply substitution (2) to the first of the forms (1), so the assertion is proved.

II. ``If equation (4) holds for a pair of corresponding roots $\omega$ and $\Omega$ of the forms (1), and the integers $\alpha, \beta, \gamma, \delta$ also satisfy condition (3), then the forms are equivalent and the first is transformed into the second by substitution (2).''

By the assumption, without any further calculation, we have
\[
  \frac{-B \mp \sqrt{D}}{C} = \frac{-M \mp \sqrt{D}}{N}
\]
where either the upper signs or the lower signs apply. Consequently
\[
  B = M,\qquad C = N;
\]
that is, the form into which $(a, b, c)$ is transformed by substitution (2) coincides with the form $(A, B, C)$.

It goes without saying, too, that once equation (4) holds for one pair of roots, it also holds for the other.

\leavevmode \DWPage{II}{148}III. We shall often have to consider what are called neighboring forms, that is, forms that follow one another as in
\[
  (a, b, a'),\qquad (a', b', a'')
\]
so that the last coefficient of the first is the same as the first coefficient of the second, while their middle coefficients $b, b'$ satisfy the condition
\[
  b + b' \equiv 0 \Dmod{a'}.
\]
Such forms are always equivalent. Apply to the first the substitution $\begin{pmatrix}0, & 1 \\ -1, & \delta\end{pmatrix}$, which satisfies condition (3) without fixing $\delta$. We get a new form whose first coefficient is $a'$, while the second is $-b - a'\delta$, and so is equal to the given $b'$ if we put $\delta = -\frac{b+b'}{a'}$. For our forms, equation (4) between the corresponding roots $\omega, \omega'$ becomes
\[
  \omega = \delta - \frac{1}{\omega'},\qquad \text{or}\qquad \omega' = -\frac{1}{\omega - \delta}.
\]

\par\Needspace{7\baselineskip}%
\DWSection{\S~4.}

If, of the two roots of the form $(a, b, c)$,
\[
  \frac{-b - \sqrt{D}}{c},\qquad \frac{-b + \sqrt{D}}{c}
\]
the first is greater than one in absolute value and the second less than one, and the two roots also have opposite signs, the form is called reduced. From the first condition it follows that $b > 0$, and from the second that $b < \sqrt{D}$. The product $-ac = D - b^2$ is therefore positive, that is, the outer coefficients $a, c$ have opposite signs, and it is clear at the same time that the sign of the first root agrees with that of $a$ and is opposite to that of $c$.

If the form $(a, b, c)$ is reduced, so is the form $(c, b, a)$: plainly each root of either form is the reciprocal of the noncorresponding root of the other.

For each determinant $D$ there are only finitely many reduced forms. To find them all, for each positive $b < \sqrt{D}$ find all the positive and negative factors $c$ of $D - b^2$ that lie, in \DWPage{II}{149}absolute value, between $\sqrt{D} + b$ and $\sqrt{D} - b$, and then, for every pair $b, c$ so found, determine the first coefficient $a$ by the formula
\[
  a = -\frac{D - b^2}{c}.
\]

Keeping the notation of \S~3, III, and assuming that $(a, b, a')$ is a given reduced form, we now ask whether among its right-hand neighbors $(a', b', a'')$, whose middle coefficients are determined by the equation
\[
  b' = -b - a'\delta,
\]
there are one or more reduced forms. First note that if $(a', b', a'')$ is to be reduced, its first root $\omega'$ must have the opposite sign from the first root $\omega$ of $(a, b, a')$, since the same number $a'$ occurs as the first coefficient of one form and as the third coefficient of the other. Thus in the equation $\omega' = -\frac{1}{\omega - \delta}$, with $\omega$ standing for its first value, we must choose the arbitrary integer $\delta$ so that $\omega'$ is an improper fraction and has the opposite sign from $\omega$. This is exactly the same as requiring that $\omega - \delta$ be a proper fraction with the same sign as $\omega$. Plainly this requirement can always be met, and in only \emph{one} way: take for $\delta$ the one of the two integers immediately next to $\omega$ that lies on the same side of $\omega$ as zero. Since $\omega$ is greater than one in absolute value, this uniquely determined integer $\delta$ can never be zero, agrees in sign with $\omega$, and has an absolute value immediately below that of $\omega$. This already shows that among the forms $(a', b', a'')$ there can be no more than \emph{one} reduced form. That the form corresponding to the value of $\delta$ just defined really is reduced can be seen as follows. Let $\omega$ in our equation
\[
  \omega' = -\frac{1}{\omega - \delta}
\]
denote the second root. Then $\omega$ has the same sign as $-\delta$, since $\delta$ has the same sign as the first value of $\omega$. The denominator $\omega - \delta$, whose second part is at least one, is thus an \DWPage{II}{150}improper fraction, and so $\omega'$ is a proper fraction whose sign agrees with that of $\delta$, and hence with that of the first root $\omega$. That is, its sign is opposite to that of the first root $\omega'$, as it must be.

To express conveniently the middle coefficient $b'$ of the uniquely determined reduced form $(a', b', a'')$ neighboring the given form $(a, b, a')$ on the right, note that by what we have said, if we put $\omega - \delta = \sigma$, with $\omega$ denoting the first root, then $\sigma$ is a proper fraction with the same sign as $\omega$. Put $\omega - \sigma$ in place of $\delta$ in the equation
\[
  b' = -b - a'\delta
\]
and at the same time substitute the value of $\omega$. We get
\[
  b' = \sqrt{D} + a'\sigma.
\]
Now the proper fraction $\sigma$ has the same sign as $\omega$ and hence the opposite sign from $a'$. Thus $b'$ lies between $\sqrt{D}$ and $\sqrt{D} \mp a'$, with the upper or lower sign according as $a'$ is positive or negative. This condition, together with the congruence
\[
  b' \equiv -b \Dmod{a'},
\]
gives $b'$ easily and unambiguously.

In the same way, or more simply by using the observation above to reduce the question to the one we just treated, we can see that there is one and only one reduced form $({}'a, {}'b, a)$ neighboring the given form on the left.

\par\Needspace{7\baselineskip}%
\DWSection{\S~5.}

From a reduced form $\varphi_0$, form its right-hand neighbor $\varphi_1$, then in the same way the form $\varphi_2$ from the latter, and so on. Proceed similarly in the opposite direction, so that the reduced form $\varphi_{-1}$ is the left-hand neighbor of the given form, and so on. This gives the sequence of equivalent forms, infinite in both directions:
\[
  \ldots,\quad \varphi_{-2},\quad \varphi_{-1},\quad \varphi_0,\quad \varphi_1,\quad \varphi_2,\quad \ldots.
\]
Since there are only finitely many reduced forms of a given determinant, it is clear first of all that these forms cannot all be distinct. It is also clear, since their first coefficients are alternately positive and negative, \DWPage{II}{151}that two of these forms can be identical only when the difference of their indices is even. On the other hand, by the way the sequence is formed, each term completely determines both the one before and the one after it. So if two forms are identical, any two other forms the same distance from these in the same direction must be identical too; that is, any two other forms whose indices have the same difference as the indices of those two. Since each form therefore recurs in both directions, among the forms following $\varphi_0$ let $\varphi_{2n}$ be the first identical with it. Then the forms
\[
  \varphi_0,\quad \varphi_1,\quad \varphi_2,\quad \ldots,\quad \varphi_m,\quad \ldots,\quad \varphi_{2n-1}
\]
are all distinct. That the first cannot be identical with any of the rest is already part of our assumption. If two of the others, whose indices differ by $2h$, were identical, then by the observation we just made, $\varphi_0$ would also be identical with $\varphi_{2h}$. This plainly contradicts our assumption, since $2h < 2n$. The $2n$ forms just considered make up a period that repeats without limit in either direction. Thus two forms $\varphi_\mu, \varphi_\nu$ are identical or not according as their indices do or do not satisfy the congruence
\[
  \mu \equiv \nu \Dmod{2n}.
\]
It goes without saying, too, that we can begin the period at any of its terms, and that our sequence can also be generated by repeating the period formed from the same forms,
\[
  \varphi_m,\quad \varphi_{m+1},\quad \ldots,\quad \varphi_{2n-1},\quad \varphi_0,\quad \varphi_1,\quad \ldots,\quad \varphi_{m-1}.
\]

Since by \S~3 a form $\varphi_\nu$ and the roots $\omega_\nu$ belonging to it determine one another, the necessary and sufficient condition for two corresponding roots $\omega_\mu, \omega_\nu$ to be equal is likewise given by the congruence
\[
  \mu \equiv \nu \Dmod{2n}.
\]

Let $\delta_\nu$ further denote the greatest integer contained in the absolute value of the first root $\omega_\nu$, taken with the sign of $\omega_\nu$. Then, by \S~4, the corresponding roots $\omega_\nu, \omega_{\nu+1}$ satisfy the equation
\[
  \omega_\nu = \delta_\nu - \frac{1}{\omega_{\nu+1}}.
\]
\DWPage{II}{152}Since $\delta_\nu$ is completely determined by the first root $\omega_\nu$, the congruence
\[
  \mu \equiv \nu \Dmod{2n}
\]
implies the equation
\[
  \delta_\mu = \delta_\nu
\]
but of course not conversely.

Since it makes no difference which term of the sequence we give the index zero, to avoid unnecessary distinctions we shall assume that the first coefficients of the forms with even indices are positive. Under this assumption the sign of each first root $\omega_\nu$ and of the corresponding value $\delta_\nu$ agrees with the sign of $(-1)^\nu$, while the second root $\omega_\nu$ has the opposite sign.

Finally, we denote the absolute value of $\delta_\nu$ by $k_\nu$, so that
\[
  \delta_\nu = (-1)^\nu k_\nu
\]
and we again have $k_\mu = k_\nu$ when $\mu$ and $\nu$ are congruent modulo $2n$.

Multiply the equation above,
\[
  \omega_\nu = \delta_\nu - \frac{1}{\omega_{\nu+1}} = (-1)^\nu k_\nu - \frac{1}{\omega_{\nu+1}}
\]
and all the similar equations that follow, alternately by $\pm 1, \mp 1$, with the choice of signs depending on whether $\nu$ is even or odd. This gives
\[
  \pm\omega_\nu = k_\nu + \frac{1}{\mp\omega_{\nu+1}},\qquad \mp\omega_{\nu+1} = k_{\nu+1} + \frac{1}{\pm\omega_{\nu+2}},\quad \ldots.
\]
If we now take the corresponding roots $\omega_\nu, \omega_{\nu+1}, \omega_{\nu+2}, \ldots$ to be the \emph{first} roots, then $\pm\omega_\nu, \mp\omega_{\nu+1}, \ldots$ are positive improper fractions. Thus we have the normal purely periodic continued fraction expansion
\[
  \pm\omega_\nu = (k_\nu, k_{\nu+1}, k_{\nu+2}, \ldots)
\]
or
\[
  \omega_\nu = (-1)^\nu(k_\nu, k_{\nu+1}, \ldots, k_{2n+\nu-1};\; k_\nu, k_{\nu+1}, \ldots).
\]

In the same way, from the equation
\[
  \omega_{\nu-1} = \delta_{\nu-1} - \frac{1}{\omega_\nu}
\]
which we can write in the form
\[
  \frac{1}{\omega_\nu} = \delta_{\nu-1} - \frac{1}{\dfrac{1}{\omega_{\nu-1}}},
\]
\DWPage{II}{153}and from the similar equations preceding it, we find for the reciprocal of the second root
\[
  \frac{1}{\omega_\nu} = (-1)^{\nu-1}(k_{\nu-1}, k_{\nu-2}, \ldots, k_{\nu-2n};\; k_{\nu-1}, k_{\nu-2}, \ldots).
\]
We see that the period appearing here, whose terms can also be written as
\[
  k_{2n+\nu-1},\quad k_{2n+\nu-2},\quad \ldots,\quad k_{\nu+1},\quad k_\nu,
\]
is formed by reversing the period in the expansion of the first root.

One further point: for the sequence of numbers whose general term is $k_\mu$, a period of $2n$ terms is the shortest period of even length that can generate the sequence by repetition. For if there were a shorter period with $2m$ terms, then by the expansion found above for the first root $\omega_\nu$, $\omega_0$ and $\omega_{2m}$ would coincide, and so would $\varphi_0$ and $\varphi_{2m}$, contrary to our assumption that $2n$ is the smallest index for which $\varphi_{2n}$ is identical to $\varphi_0$.

Finally, all the reduced forms belonging to a given determinant can always be divided into periods of the kind we have considered in this section. Once we have formed the period to which a reduced form belongs, we do the same with one of the remaining forms, unless all the reduced forms are already included in the first period. The forms in the second period thus formed are distinct from one another and, obviously, from those of the first period. We go on forming new periods in this way until all the reduced forms are exhausted.

\par\Needspace{7\baselineskip}%
\DWSection{\S~6.}

We now come to the question of how to decide whether two given forms are equivalent. From any form we can easily derive an equivalent reduced form, while forms belonging to the same period are always equivalent, so all that remains is to see whether forms from different periods can be equivalent. Since each of the two forms to be compared can obviously be chosen arbitrarily within its period, we will \DWPage{II}{154}assume that both forms
\[
  \varphi_0 = (a, b, c),\qquad \Phi_0 = (A, B, C)
\]
have positive first coefficients, assign each index zero in its own period, and keep all the notation of \S~5 for the period of the first, using the corresponding capital letters for that of the second. The first roots of our forms are thus represented by the normal continued fractions
\[
  \omega_0 = (k_0, k_1, k_2, \ldots),\qquad \Omega_0 = (K_0, K_1, K_2, \ldots).
\]
Now suppose the forms are equivalent and the first goes over into the second by the substitution $\begin{pmatrix}\alpha, & \beta \\ \gamma, & \delta\end{pmatrix}$. Then by \S~3, I, we have
\[
  \alpha\delta - \beta\gamma = 1,\qquad \omega_0 = \frac{\gamma + \delta\Omega_0}{\alpha + \beta\Omega_0}.
\]
It is easy to see that $\alpha$ cannot be zero. For then we would have $\gamma = \pm 1$, and hence $A = c$, contrary to our assumption about the signs of the coefficients. So by \S~2, I, we have an equation of the form
\[
  \omega_0 = (\lambda, m, \ldots, r, \sigma, \Omega_0) = (\lambda, m, \ldots, r, \sigma, K_0, K_1, \ldots, K_\nu, \ldots),
\]
where the terms $\lambda, m, \ldots, r, \sigma$ are even in number, namely $2g$. Now if the continued fraction is put into normal form as in \S~1, then, since $\omega_0$ is positive, the number of terms counted up to a sufficiently distant term $K_\nu$ that remains unchanged will change by an even number $2h$. Here $h$ is positive or negative according as the number increases or decreases, and $h = 0$ also includes the case in which the original continued fraction is already normal. After this transformation the continued fraction must coincide with the one taken above for $\omega_0$. Thus, once the index $\nu$ passes a certain limit,
\[
  K_\nu = k_{2g+2h+\nu}.
\]
If we write $2Ni + \nu$ in place of $\nu$, where $2Ni$ is a sufficiently large multiple of $2N$, the new $\nu$ can take any positive value, zero included. If we then drop $2Ni$ from the index of $K$ and reduce $2g + 2h + 2Ni$ in the index of $k$ to its residue $2m$ modulo $2n$, we get
\[
  K_\nu = k_{2m+\nu}.
\]
\DWPage{II}{155}Thus $\Omega_0 = \omega_{2m}$ and therefore $\Phi_0 = \varphi_{2m}$, that is, the second form belongs to the period of the first and has index $2m$ in it. Forms from different periods therefore cannot be equivalent.

\par\Needspace{7\baselineskip}%
\DWSection{\S~7.}

Now that we have proved the most difficult theorem in the theory of quadratic forms of positive determinant in a simple way, it remains only to indicate briefly how our proof calls for changes in the rest of the theory at those points that depend not so much on the theorem itself as on the way it is proved.

Since the operations by which we recognize the equivalence of two forms always yield a first substitution taking one form into the other, all that remains concerning equivalence is to derive all the other transformations of one form into the other from a given one. This problem is easily reduced to the simpler one of representing all transformations of a form into itself. Here we may assume that the coefficients of the form have no common divisor, since every substitution that takes a form into itself has the same effect on the new form obtained by removing the common divisor, and conversely. Now if $(a, b, c)$ is a form whose coefficients $a, b, c$ have no common divisor, then the greatest common divisor of $a, 2b, c$, taken positive and denoted by $\sigma$, will be $1$ or $2$. The latter case, incidentally, can occur only when the determinant $D = b^2 - ac$ is of the form $4h + 1$. On this assumption, one proves\footnote{Disq. arith. p.~181 or \scn{Crelle}'s Journal, vol.~24, p.~328\textsuperscript{1)}. The proof given in the latter place holds for complex numbers, but applies word for word to real numbers if we take the symbol $\omega$ used there to mean what is denoted here by $\sigma$.\par\noindent\hspace*{1.2em}\textsuperscript{1)} Vol.~I, p.~573 of this edition of G.~Lejeune Dirichlet's works.\Sig{K.}} that all the substitutions $\begin{pmatrix}\alpha, & \beta \\ \gamma, & \delta\end{pmatrix}$ that transform the form into itself are given by the equations
\[
  \alpha = \frac{t - bu}{\sigma},\qquad \beta = -\frac{cu}{\sigma},\qquad \gamma = \frac{au}{\sigma},\qquad \delta = \frac{t + bu}{\sigma}
\]
when we put into them all integers $t, u$ that satisfy \DWPage{II}{156}the equation
\[
  t^2 - Du^2 = \sigma^2.
\]
At the same time one shows that the complete solution of this indeterminate equation can easily be derived from the solution in the smallest positive integers.

We can now use the connection between the two problems to solve the indeterminate equation, since the transformation problem can be solved directly for a reduced form. We may assume $a$ is positive in the reduced form and confine ourselves to those substitutions whose coefficients $\alpha, \beta, \gamma, \delta$ are all positive. If
\[
  \omega = (k_0, k_1, k_2, \ldots, k_{2n-1};\; k_0, k_1, \ldots)
\]
is the normal periodic continued fraction representing the first of the roots of the form $(a, b, c)$, and if $\frac{\gamma}{\alpha}, \frac{\delta}{\beta}$ denote two successive convergents of it, the second corresponding to the last term $k_{2n-1}$ of any period, then we have
\[
  \alpha\delta - \beta\gamma = 1,\qquad \omega = \frac{\gamma + \delta\omega}{\alpha + \beta\omega}.
\]
It follows from these equations by \S~3, II, on taking the forms that occur there to be identical, that the substitution with the four positive coefficients $\alpha, \beta, \gamma, \delta$ takes our form into itself. Conversely, it is easy to show that we get all substitutions of the stated kind in this way. If $\alpha, \beta, \gamma, \delta$ are the coefficients of such a substitution, then we conclude from \S~3, I, that the two equations above hold. Now put the second, which holds for both roots $\omega$, in the form
\[
  \beta\omega^2 + (\alpha - \delta)\omega - \gamma = 0.
\]
Since the first of these roots lies between $1$ and $\infty$ and the second between $-1$ and $0$, the left-hand side must be negative at $\omega = 1$ and positive at $\omega = -1$. This gives the two inequalities
\[
  \gamma - \alpha > \beta - \delta,\qquad \delta - \gamma > \alpha - \beta,
\]
from which these two new ones,
\[
  \delta > \gamma,\qquad \gamma \geqq \alpha,
\]
are easily \DWPage{II}{157}derived.\footnote{Since $\gamma$ is positive and $\alpha\delta - \beta\gamma = 1$, the first two inequalities can be transformed into the following:
\[
  (\gamma - \alpha)(\gamma + \delta) > -1,\qquad (\delta - \gamma)(\alpha + \gamma) > 1,
\]
from which, since $\gamma + \delta$ and $\alpha + \gamma$ are positive, we see directly that the two inequalities
\[
  \gamma - \alpha \geqq 0,\qquad \delta - \gamma > 0
\]
must hold.\hfill K} To see that the first holds, start from the opposite assumption $\delta \leqq \gamma$. Since $\alpha\delta > \beta\gamma$, this gives $\alpha > \beta$, or $\alpha - \beta > 0$, and then the second of the preceding inequalities gives $\delta > \gamma$. If, secondly, we assume $\alpha > \gamma$, we cannot also have $\delta > \beta$, since then $\alpha\delta$ would exceed $\beta\gamma$ by at least $3$. But $\beta - \delta \geqq 0$ implies, by the first of the preceding inequalities, $\gamma > \alpha$. Since the assumption $\alpha > \gamma$ thus leads to a contradiction, we must have $\gamma \geqq \alpha$.

All the assumptions made in \S~2, II, are therefore satisfied, and we have
\[
  \frac{\gamma}{\alpha} = (l, m, \ldots, r),\qquad \frac{\delta}{\beta} = (l, m, \ldots, r, s),\qquad \omega = (l, m, \ldots, r, s, \omega).
\]

If we substitute the expansion given above for the first root $\omega$, we get two equal and therefore identical normal continued fractions. Thus the sequence $l, m, \ldots, r, s$ must consist of one or more periods $k_0, k_1, \ldots, k_{2n-1}$, and $\frac{\gamma}{\alpha}, \frac{\delta}{\beta}$ are, as we claimed before, two successive convergents corresponding to the end of a period. Now $\alpha, \beta, \gamma, \delta$ obviously increase as we go from one period to the next, so the smallest positive coefficients of a substitution correspond to the end of the first period. It is also easy to see that the equations given above yield these coefficients from the smallest positive values of $t$ and $u$. For the first and fourth of those equations give
\[
  \alpha\delta = \frac{t^2 - b^2 u^2}{\sigma^2} = \frac{t^2 - Du^2}{\sigma^2} - \frac{acu^2}{\sigma^2} = 1 - \frac{acu^2}{\sigma^2}.
\]
Now since $-ac$ is positive, $\alpha$ and $\delta$ always have the same sign, which, by
\[
  \alpha + \delta = \frac{2t}{\sigma},
\]
is the sign of $t$. Likewise we see from the expressions for $\beta$ and $\gamma$ \DWPage{II}{158}that, unless both are zero, a case that requires $u = 0$, they agree in sign with $u$. The positive substitutions $\alpha, \beta, \gamma, \delta$ examined above thus come from positive $t, u$, and since $\beta, \gamma$ increase with $u$, the substitution expressed in the smallest numbers corresponds to the smallest positive values of $t, u$. Once that substitution has been determined from the continued fraction, we can therefore find these values from the equations
\[
  t = \frac{\sigma}{2}(\delta + \alpha),\qquad u = \frac{\sigma}{2b}(\delta - \alpha).
\]

\DWRule

\DWItemTitle{14_binary_pos_det_fr}{XIV}{159}{Simplification of the theory of binary forms of the second degree of positive determinant.}{By Mr.~G.~Lejeune Dirichlet.\\ Liouville, Journal de Mathématiques pures et appliquées, series~II, vol.~II, pp.~353--376.}{Simplification of the theory of binary forms (translated by Hoüel)}
\DWCrossNote{German original: \DWHistTo{13_binary_pos_det}{Paper~XIII, p.~139}.}

\begin{center}
\DWPage{II}{161}{\small Read to the Academy of Sciences in Berlin on July 13, 1854.\par}
{\small [Translated from the German by Mr.~\scn{Jules Hoüel}.\footnotemark]\par}
\end{center}
\footnotetext{We are happy to be able to join to Mr.~\scn{Hoüel}'s translation an \emph{addition} (to \S~VII) that the author of the memoir himself, Mr.~\scn{Dirichlet}, was kind enough to hand to us last August, and the extract from a letter that he sent us later about \S~IV.\par\noindent\hfill (\scn{J.~Liouville}.)}
\DWRule[0.18\linewidth]

The more the domain of transcendental arithmetic has grown since the memorable publication of \scn{Gauss}'s work and through the work that followed it, the more desirable it is to make this beautiful branch of analysis easier to approach by simplifying its elements. To that end, in several of my memoirs I have already prefaced my own investigations with new proofs of the known propositions on which I relied. The present work, devoted to the theory of quadratic forms of positive determinant, has a similar simplification in view. As we know, this theory in its present form calls for very detailed considerations, which, as the following exposition will show, can be dispensed with. I will begin with a few remarks on continued fractions. Though they contain nothing new, it is still useful to put them here in the form suited to the use we are going to make of them.

\par\Needspace{7\baselineskip}%
\DWSection{\S~I.}

In what follows we will denote a continued fraction
\[
  \alpha + \cfrac[l]{1}{\beta + \cfrac[l]{1}{\gamma + \ddots}}
\]
\DWPage{II}{162}with a finite or infinite number of terms by the notation
\[
  (\alpha, \beta, \gamma, \ldots).
\]
Let us first note that we will consider only continued fractions whose terms are all integers, except, of course, for the last if the expansion is not carried all the way through. In that case the last term, taken as a complete quotient, can have any value. The continued fractions that matter most in the study of numbers are those in which all the terms except the first (which may also be zero) are positive. A positive irrational quantity $\omega$ can be expressed as a continued fraction of this kind in only one way. The expression for $\omega$ in this form, or, if $\omega$ is negative, the expression for its absolute value preceded by the sign $-$, is what we will call the \emph{normal} continued fraction expansion of $\omega$.

The first problem we have to deal with is this: given a continued fraction of the form
\[
  \omega = (\alpha, \beta, \ldots, \mu, \nu, p, q, r, \ldots, u, v, \ldots),
\]
whose terms are all positive only from $p$ onward, find the normal expansion of the irrational quantity $\omega$. It is easy to show that this can be done by a series of transformations that leave untouched the terms following a sufficiently distant term $u$, and that the difference between the number of new terms finally put in place of $\alpha, \beta, \ldots, u$ and the number of original terms will be even or odd according as $\omega$ is positive or negative.

To see this, consider first the case in which $\nu$ is not the first term. We can then replace $\mu$, $\nu$, and some of the terms immediately following them, leaving all the others unchanged, by new terms whose number differs from the number of old terms by an even number and which, except for the first (which may be zero or negative), are all positive. The irregularity in the given expansion thus moves back by at least one place. In making this partial transformation, we must distinguish several cases according as $\nu$ has the value zero or a negative value $-n$. In the first case, the three terms $\mu$, $0$, $p$ must be replaced by the single term $\mu+p$. The second case breaks down into three others, according as we have
\[
  n > 1;\qquad n = 1,\quad p > 1;\qquad n = 1,\quad p = 1.
\]
\DWPage{II}{163}In these three cases we use, in order, the following three equations, which are easy to verify:
\begin{align*}
  (\mu, -n, p, q, \ldots\ldots) &= (\mu-1, 1, n-2, 1, p-1, q, \ldots),\footnotemark \\
  (\mu, -1, p, q, \ldots\ldots) &= (\mu-2, 1, p-2, q, \ldots), \\
  (\mu, -1, 1, q, r, s, \ldots) &= (\mu-q-2, 1, r-1, s, \ldots).
\end{align*}
\footnotetext{\scn{Lagrange} had already noticed (Mémoires de l'Académie de Berlin, 1768, page 152) that negative terms can be removed from a continued fraction. But the equation he gives for doing so, which is just the first of our three equations, is not enough: when $n = 1$, it introduces a new negative term, and if we try to remove it by repeating the same operation, we fall back on the continued fraction we started with.}%
We see that a partial transformation of this kind changes the number of terms, according to the case, by $2$, $0$, or $-2$ units; and it is hardly necessary to point out that when one of the differences $n-2$, $p-1$, $p-2$, $r-1$, which cannot be negative under our assumptions, becomes zero, we must replace the zero term and the two positive terms immediately before and after it by a single term equal to their sum.

By repeating this procedure, we make all the terms positive from the second onward. If the first term is then not negative, the operation is complete, and the result agrees with what was said above, since all the successive changes in the number of terms are expressed by even numbers. If, on the other hand, the first term has a negative value $-a$, so that the continued fraction has the form
\[
  \omega = (-a, b, c, d, \ldots),
\]
we replace it, according as
\[
  b > 1 \quad \text{or} \quad b = 1,
\]
by the first or the second of the two expressions
\begin{align*}
  \omega &= -(a-1, 1, b-1, c, \ldots), \\
  \omega &= -(a-1, c+1, d, \ldots).
\end{align*}
This again brings the result into agreement with the statement above.

\par\Needspace{7\baselineskip}%
\DWSection{\S~II.}

1\textsuperscript{o}. If two quantities $\omega$, $\Omega$ and the integers $\alpha$, $\beta$, $\gamma$, $\delta$, the first of which is nonzero, satisfy the relations
\[
  \omega = \frac{\gamma+\delta\Omega}{\alpha+\beta\Omega},\qquad \alpha\delta-\beta\gamma = 1,
\]
\DWPage{II}{164}we can always form an equation of the form
\[
  \omega = (\lambda, m, \ldots, r, \sigma, \Omega),
\]
in which only the first and last of the integers $\lambda$, $m$, $\ldots$, $r$, $\sigma$ can be zero or negative, while the intermediate terms, if there are any at all, are positive and even in number.

Given the form we have assumed for the two equations, we can change the signs of $\alpha$, $\beta$, $\gamma$, $\delta$ all at once, so we may assume that $\alpha$ is positive. If $\alpha = 1$, it follows at once that
\[
  \omega = \frac{\gamma+(\beta\gamma+1)\Omega}{1+\beta\Omega} = (\gamma, \beta, \Omega).
\]
If $\alpha > 1$, let us expand $\frac{\gamma}{\alpha}$ as a continued fraction by the usual method, carrying out the divisions so as always to have positive remainders. This gives the continued fraction
\[
  \frac{\gamma}{\alpha} = (\lambda, m, \ldots, r),
\]
in which the term $\lambda$ alone can be zero or negative, and the number of terms $m$, $\ldots$, $r$ can be taken to be even: for the term $r$, for which we first found a value greater than one, can, if necessary, be split into $(r-1, 1)$. The successive convergents of this continued fraction,
\[
  \frac{\lambda}{1},\quad \frac{\lambda m+1}{m},\quad \ldots,\quad \frac{\varphi}{f},\quad \frac{\gamma}{\alpha},
\]
are in lowest terms and have positive denominators, so the last of them will have not only the same value, but also the same numerator and denominator as $\frac{\gamma}{\alpha}$. We also have, by a known property,
\[
  \alpha\varphi - \gamma f = 1;
\]
comparing this relation with the one between $\alpha$, $\beta$, $\gamma$, $\delta$ gives
\[
  \beta = \alpha\sigma+f,\qquad \delta = \gamma\sigma+\varphi,
\]
where $\sigma$ is an integer. Thus the fraction $\frac{\delta}{\beta}$ can be brought into the sequence of convergents by means of the new term $\sigma$, and we have
\[
  \omega = (\lambda, m, \ldots, r, \sigma, \Omega).
\]

2\textsuperscript{o}. For what follows we must also look more closely at the particular case in which $\alpha$, $\beta$, $\gamma$, $\delta$ are all positive and at the same time satisfy the \DWPage{II}{165}conditions
\[
  \gamma \geqq \alpha,\qquad \delta > \gamma.
\]
It is easy to see that $\lambda$ and $\sigma$ are then positive. If $\alpha = 1$, this follows immediately from our assumption, since in that case $\lambda = \gamma$, $\sigma = \beta$. If, on the other hand, $\alpha > 1$, it is at least clear at once that $\lambda$, which from what precedes is equal to the integer immediately below $\frac{\gamma}{\alpha}$, must be positive. We can see that the same holds for $\sigma$ as follows. Since $\lambda$ is positive, the numerators of the convergents we formed above are positive too and increase from the first onward, so we also have $\gamma > \varphi$. Now since $\delta = \gamma\sigma+\varphi$, if we assumed $\sigma = 0$ we would have
\[
  \delta = \varphi < \gamma,
\]
and if we assumed $\sigma$ negative, $\delta$ would also be negative, contrary to our assumption.

For greater uniformity, let us write $l$, $s$ for the positive integers $\lambda$, $\sigma$. In the particular case we are considering, we will have
\[
  \frac{\gamma}{\alpha} = (l, m, \ldots, r),\qquad
  \frac{\delta}{\beta} = (l, m, \ldots, r, s),\qquad
  \omega = (l, m, \ldots, r, s, \Omega),
\]
the terms $l$, $m$, $n$, $\ldots$, $r$, $s$ all being positive and even in number.

\par\Needspace{7\baselineskip}%
\DWSection{\S~III.}

Let us now turn to the main subject of this memoir and point out first, once and for all, that all the quadratic forms
\[
  ax^2 + 2bxy + cy^2 = (a, b, c)
\]
we will consider have the same positive determinant
\[
  D = b^2 - ac.
\]
The positive integer $D$ is arbitrary, with the one restriction that it cannot be a square. Since our assumption makes the outer coefficients $a$, $c$ nonzero, it is obvious that once we know, besides $D$, the middle coefficient and one of the two outer coefficients, the other outer coefficient is completely determined, and so is the form itself.

To each form $(a, b, c)$ we will assign an equation
\[
  a + 2b\omega + c\omega^2 = 0,
\]
\DWPage{II}{166}formed with the same coefficients, whose roots we will always write in the form
\[
  \omega = \frac{-b \mp \sqrt{D}}{c},
\]
so that the third coefficient $c$ stands unchanged in the denominator. The two values of $\omega$ corresponding to the upper and lower signs will be called, to distinguish them, the \emph{first} and \emph{second} roots of the form $(a, b, c)$. It is easy to see that a form is completely determined if we know its determinant and one of its roots. For if the same quantity belongs, either as the first root of both or as the second root of both, to two forms $(a, b, c)$, $(A, B, C)$, we have the equality
\[
  \frac{-b \mp \sqrt{D}}{c} = \frac{-B \mp \sqrt{D}}{C},
\]
in which the upper signs or the lower signs must be taken together. Since $\sqrt{D}$ is irrational, it follows at once that $B = b$, $C = c$; so the two forms are identical.

When we say that two forms
\begin{equation}\tag{1}
  ax^2 + 2bxy + cy^2,\qquad AX^2 + 2BXY + CY^2
\end{equation}
are equivalent, we will always mean that they are properly equivalent. This assumption thus implies the existence of a substitution
\begin{equation}\tag{2}
  x = \alpha X + \beta Y,\qquad y = \gamma X + \delta Y,
\end{equation}
which I will denote by $\begin{pmatrix}\alpha, & \beta \\ \gamma, & \delta\end{pmatrix}$, whose coefficients satisfy the condition
\begin{equation}\tag{3}
  \alpha\delta - \beta\gamma = 1
\end{equation}
and by which the first form is changed into the second. Solving equations (2) for $X$ and $Y$, we get from such a substitution another of the same kind by which the second form is changed into the first.

As we know, in certain particular cases there are, besides the substitutions we have just discussed, others that also take one form to an equivalent form and satisfy, instead of equation (3), this one:
\[
  \alpha\delta - \beta\gamma = -1.
\]

\leavevmode \DWPage{II}{167}We expressly point out here that we exclude this latter kind of substitution altogether.

With these preliminaries in place, the following propositions are easy to prove:

1\textsuperscript{o}. Between the corresponding roots, or roots with the same name, $\omega$, $\Omega$ of the equivalent forms (1), and the coefficients of substitution (2), the relation
\begin{equation}\tag{4}
  \omega = \frac{\gamma+\delta\Omega}{\alpha+\beta\Omega}
\end{equation}
always holds.

Put the equation we want to prove in the form
\[
  \Omega = \frac{\gamma-\alpha\omega}{\beta\omega-\delta},
\]
substitute the value of $\omega$, and rationalize the denominator. By the equations
\[
  \alpha\delta - \beta\gamma = 1,\qquad D = b^2 - ac,
\]
the right-hand side becomes
\[
  \frac{-M \mp \sqrt{D}}{N}
\]
if we put
\[
  M = a\alpha\beta + b(\alpha\delta+\beta\gamma) + c\gamma\delta,\qquad N = a\beta^2 + 2b\beta\delta + c\delta^2.
\]
Now the expressions for $M$ and $N$ coincide with those for $B$ and $C$ that we get when we apply substitution (2) to the first of the forms (1), so our assertion is proved.

2\textsuperscript{o}. If equation (4) holds for a pair of corresponding roots $\omega$, $\Omega$ of the forms (1), and the integers $\alpha$, $\beta$, $\gamma$, $\delta$ at the same time satisfy condition (3), the two forms are equivalent, and substitution (2) changes the first into the second.

Under our assumption we find, without any further calculation,
\[
  \frac{-B \mp \sqrt{D}}{C} = \frac{-M \mp \sqrt{D}}{N},
\]
where we must take the upper signs or the lower signs together. Hence we have
\[
  B = M,\qquad C = N;
\]
that is, the form into which substitution (2) changes $(a, b, c)$ coincides with the form $(A, B, C)$.

\leavevmode \DWPage{II}{168}It goes without saying, moreover, that if equation (4) holds for one pair of roots, it also holds for the other.

3\textsuperscript{o}. In what follows we will often have to consider neighboring forms, that is, forms related to each other as the forms
\[
  (a, b, a'),\qquad (a', b', a'')
\]
are: the last coefficient of one equals the first coefficient of the other, while their middle coefficients $b$, $b'$ satisfy the condition
\[
  b + b' \equiv 0 \Dmod{a'}.
\]
Such forms are always equivalent. For if we apply to the first the substitution $\begin{pmatrix}0, & 1 \\ -1, & \delta\end{pmatrix}$, which satisfies condition (3), leaving $\delta$ undetermined, we get a new form whose first coefficient is $= a'$, while the second, $= -b-a'\delta$, becomes equal to the given coefficient $b'$ if we put
\[
  \delta = -\frac{b+b'}{a'}.
\]
For these two forms, equation (4) relating their corresponding roots $\omega$, $\omega'$ becomes
\[
  \omega = \delta - \frac{1}{\omega'},\quad \text{or}\quad \omega' = -\frac{1}{\omega-\delta}.
\]

\par\Needspace{7\baselineskip}%
\DWSection{\S~IV.}

If, of the two roots
\[
  \frac{-b-\sqrt{D}}{c},\qquad \frac{-b+\sqrt{D}}{c}
\]
of the form $(a, b, c)$, the first is greater than one in absolute value, the second is less than one in absolute value, and the two have opposite signs, the form is called a \emph{reduced} form. By the first condition we have $b > 0$, and by the second $b < \sqrt{D}$. The product $-ac = D - b^2$ is therefore positive, and the outer coefficients $a$, $c$ have opposite signs. It is obvious at the same time that the first root has the same sign as $a$ and the opposite sign to $c$.

If the form $(a, b, c)$ is reduced, so is the form $(c, b, a)$: this follows because each root of one form \DWPage{II}{169}is the reciprocal of the \emph{noncorresponding} root of the other.

For a given determinant $D$, there are only finitely many reduced forms. To find them all, for each value of $b < \sqrt{D}$, find all the positive or negative divisors $c$ of $D-b^2$ whose absolute values lie between $\sqrt{D}+b$ and $\sqrt{D}-b$. Then for each combination $b$, $c$ found in this way, determine the first coefficient $a$ by the formula
\[
  a = -\frac{D-b^2}{c}.
\]

Keeping the notation of \S~III, 3\textsuperscript{o}, suppose $(a, b, a')$ is a given reduced form, and let us see whether the forms $(a', b', a'')$ neighboring it by the last part, whose middle coefficients are determined by the equation
\[
  b' = -b - a'\delta,
\]
include one or more reduced forms. To do this, note first that if $(a', b', a'')$ is a reduced form, its first root $\omega'$ must have the opposite sign to the first root $\omega$ of $(a, b, a')$, since the same number $a'$ occurs in one form as the first coefficient and in the other as the third. Consequently, in the equation
\[
  \omega' = -\frac{1}{\omega-\delta},
\]
where $\omega$ is taken with its first value, we must choose the arbitrary integer $\delta$ so that $\omega'$ is greater than one in absolute value and has the opposite sign to $\omega$. This condition merely requires that $\omega-\delta$ be less than one in absolute value and have the same sign as $\omega$. It can obviously always be met, and in only one way: take $\delta$ equal to the greatest integer contained in the absolute value of $\omega$ and give it the sign of $\omega$. Since $\omega$ is greater than one in absolute value, this integer $\delta$, which is now completely determined, can never be zero. This proves that among the forms $(a', b', a'')$ there is at most one reduced form. We will now show that the form corresponding to the value of $\delta$ we have just determined really is reduced. Suppose in our equation
\[
  \omega' = -\frac{1}{\omega-\delta}
\]
\DWPage{II}{170}that $\omega$ denotes the second root. Then $\omega$ has the same sign as $-\delta$, since $\delta$ has the sign of the first value of $\omega$. The denominator $\omega-\delta$, whose second term is at least one, is therefore greater in absolute value, and consequently $\omega'$ is less than one in absolute value. Its sign is the same as that of $\delta$, and hence of the first root $\omega$, so it is opposite to that of the first root $\omega'$, as it had to be.

We can find the middle coefficient $b'$ of the reduced form $(a', b', a'')$, which is now completely determined\footnote{See below (page 375)\textsuperscript{1)} for the excerpt from a Letter from Mr.~\scn{Dirichlet}. (J.~Liouville).\par\noindent\hspace*{1.2em}\textsuperscript{1)} Page 180 of this volume.\Sig{F.}}, in a convenient way. By what precedes, if we put
\[
  \omega - \delta = \sigma
\]
(with $\omega$ denoting the first root), $\sigma$ is less than one in absolute value and has the same sign as $\omega$. Replace $\delta$ by $\omega-\sigma$ in the equation
\[
  b' = -b - a'\delta
\]
and at the same time substitute the value of $\omega$. We then have
\[
  b' = \sqrt{D} + a'\sigma.
\]
From this equation and the fact that the fraction $\sigma$ has the same sign as $\omega$, and therefore the opposite sign to $a'$, it follows that $b'$ lies between $\sqrt{D}$ and $\sqrt{D} \mp a'$, taking the upper or lower sign according as $a'$ is positive or negative. With this condition and the congruence
\[
  b' \equiv -b \Dmod{a'},
\]
we can determine the value of $b'$ easily and unambiguously.

By a similar argument, which can be made simpler still by using a remark made above to reduce the question to the one we have just dealt with, we can prove that there is one and only one reduced form $({}'a, {}'b, a)$ neighboring the given form by the first part.

\par\Needspace{7\baselineskip}%
\DWSection{\S~V.}

Given a reduced form $\varphi_0$, let us calculate the form $\varphi_1$ neighboring $\varphi_0$ by the last part. In the same way, calculate the form $\varphi_2$ neighboring $\varphi_1$, and so on. Do the same on the other side, and denote by $\varphi_{-1}$ the form neighboring the given form by the first part, and so on. This gives the following sequence of equivalent forms,
\[
  \ldots,\; \varphi_{-2},\; \varphi_{-1},\; \varphi_0,\; \varphi_1,\; \varphi_2,\; \ldots,
\]
extending indefinitely in both directions. \DWPage{II}{171}Since there are only finitely many reduced forms with a given determinant, it obviously follows that the forms in this sequence are not all different, and, since their first coefficients are alternately positive and negative, that two of them can be identical only if the difference of their indices is even. On the other hand, by the way we formed our sequence, each term completely determines the one before and the one after it. It follows that if two forms are identical, so are any two forms reached by moving the same distance in the same direction from each of them, that is, any two whose indices have the same difference as the indices of the original pair. Since each form thus recurs on both sides, let $\varphi_{2n}$ be the first form following $\varphi_0$ that is identical with $\varphi_0$. Then the forms
\[
  \varphi_0,\; \varphi_1,\; \varphi_2,\; \ldots,\; \varphi_m,\; \ldots,\; \varphi_{2n-1}
\]
are all different. In fact, we are already assuming that the first is not identical with any of the ones that follow. And if there were two identical forms among the latter with indices differing by $2h$, it would follow from our remark that $\varphi_0$ must also be identical with $\varphi_{2h}$. This obviously contradicts our assumption, since $2h < 2n$. The $2n$ forms in question thus make up a period that repeats indefinitely in both directions, so that two forms $\varphi_\mu$, $\varphi_\nu$ are identical or not according as their indices satisfy or do not satisfy the congruence
\[
  \mu \equiv \nu \Dmod{2n}.
\]
It is clear, besides, that we can start the period at any one of its terms, and that we can also get our sequence by repeating the following period, made up of the same forms:
\[
  \varphi_m,\; \varphi_{m+1},\; \ldots,\; \varphi_{2n-1},\; \varphi_0,\; \varphi_1,\; \ldots,\; \varphi_{m-1}.
\]

Since, by \S~III, a form $\varphi_\nu$ and its roots $\omega_\nu$ determine one another, the necessary and sufficient condition for two corresponding roots $\omega_\mu$, $\omega_\nu$ to be equal is also given by the congruence
\[
  \mu \equiv \nu \Dmod{2n}.
\]

Let us also denote by $\delta_\nu$ the greatest integer contained in the absolute value of the first root $\omega_\nu$, taken with the sign of $\omega_\nu$. Then \DWPage{II}{172}(\S~IV) we have between the corresponding roots $\omega_\nu$, $\omega_{\nu+1}$ the equation
\[
  \omega_\nu = \delta_\nu - \frac{1}{\omega_{\nu+1}}.
\]
Since $\delta_\nu$ is completely determined by the first root $\omega_\nu$, the congruence $\mu \equiv \nu \Dmod{2n}$ implies the equality $\delta_\mu = \delta_\nu$. But the converse does not follow.

Since we can assign index zero to any term of the sequence, to avoid unnecessary distinctions we will agree that the first coefficients of the forms with even indices are positive. Under this convention, each first root $\omega_\nu$ and the corresponding value of $\delta_\nu$ will have the sign of $(-1)^\nu$, while the second root $\omega_\nu$ will have the opposite sign.

Finally, we will denote by $k_\nu$ the absolute value of $\delta_\nu$, so that
\[
  \delta_\nu = (-1)^\nu k_\nu,
\]
and we will again have
\[
  k_\mu = k_\nu
\]
whenever $\mu$ and $\nu$ are congruent modulo $2n$.

Multiply the preceding equation
\[
  \omega_\nu = \delta_\nu - \frac{1}{\omega_{\nu+1}} = (-1)^\nu k_\nu - \frac{1}{\omega_{\nu+1}}
\]
and all the analogous equations that follow it by $\pm 1$, $\mp 1$ alternately, according as $\nu$ is even or odd. This gives
\[
  \pm\omega_\nu = k_\nu + \frac{1}{\mp\omega_{\nu+1}},\qquad
  \mp\omega_{\nu+1} = k_{\nu+1} + \frac{1}{\pm\omega_{\nu+2}},\qquad \cdots\ .
\]
If we take the corresponding roots $\omega_\nu$, $\omega_{\nu+1}$, $\omega_{\nu+2}$, $\ldots$ to be the first roots, then $\pm\omega_\nu$, $\mp\omega_{\nu+1}$, $\pm\omega_{\nu+2}$, $\ldots$ are positive quantities greater than one. We thus get the normal expansion as a purely\Sic{16} periodic continued fraction,
\[
  \pm\omega_\nu = (k_\nu, k_{\nu+1}, k_{\nu+2}, \ldots),
\]
or
\[
  \omega_\nu = (-1)^\nu (k_\nu, k_{\nu+1}, \ldots, k_{2n+\nu-1};\; k_\nu, k_{\nu+1}, \ldots).
\]

Similarly, from the equation
\[
  \omega_{\nu-1} = \delta_{\nu-1} - \frac{1}{\omega_\nu},
\]
\DWPage{II}{173}which we can write in the form
\[
  \frac{1}{\omega_\nu} = \delta_{\nu-1} - \frac{1}{\left(\dfrac{1}{\omega_{\nu-1}}\right)},
\]
and from the analogous equations preceding it, we can find the reciprocal of the second root,
\[
  \frac{1}{\omega_\nu} = (-1)^{\nu-1}(k_{\nu-1}, k_{\nu-2}\Sic{18}, \ldots, k_{\nu-2n};\; k_{\nu-1}, k_{\nu-2}, \ldots).
\]
We see that the period that appears here, whose terms can be written as follows,
\[
  k_{2n+\nu-1},\; k_{2n+\nu-2},\; \ldots,\; k_{\nu+1},\; k_\nu,
\]
is formed by reversing the order of the terms in the period for the expansion of the first root.

Note also that for the sequence of numbers with general term $k_\mu$, a period of $2n$ terms is the shortest period with an even number of terms whose repetition can produce this sequence. For if there were a shorter one with $2m$ terms, it would follow from the expansion we found for the first root $\omega_\nu$ that $\omega_0$ coincided with $\omega_{2m}$, and hence that $\varphi_0$ coincided with $\varphi_{2m}$. But we assumed that $2n$ was the smallest index that made $\varphi_{2n}$ identical with $\varphi_0$.

Finally, note that all the reduced forms with a given determinant can always be split into periods like the ones we have considered in this section. Start from a certain reduced form and calculate the period to which it belongs. If that period does not contain all the reduced forms, proceed in the same way starting from one of the remaining forms. The second period thus found consists of forms that are all different from one another and obviously different from those in the first period as well. We go on calculating new periods in this way until we have exhausted all the reduced forms.

\par\Needspace{7\baselineskip}%
\DWSection{\S~VI.}

Let us now take up the problem of deciding whether or not two given forms are equivalent. Since a reduced form equivalent to any given form is easy to find, and since, moreover, the \DWPage{II}{174}forms belonging to the same period are always equivalent, all that remains is to ask whether forms belonging to different periods can be equivalent. In looking into this, it is obvious that each of the two forms we are to compare can be chosen arbitrarily from its own period. We will therefore assume that the first coefficients of the two forms
\[
  \varphi_0 = (a, b, c),\qquad \Phi_0 = (A, B, C)
\]
are positive. We will assign each form index zero in its period, keep all the notation of \S~V for the period of the first, and use the corresponding capital letters for the period of the second. Thus the first roots of our two forms will be represented by the normal continued fractions
\[
  \omega_0 = (k_0, k_1, k_2, \ldots),\qquad \Omega_0 = (K_0, K_1, K_2, \ldots).
\]
If we now assume the two forms are equivalent and the first is changed into the second by the substitution $\begin{pmatrix}\alpha, & \beta \\ \gamma, & \delta\end{pmatrix}$, then by \S~III, 1\textsuperscript{o}, we have
\[
  \alpha\delta - \beta\gamma = 1,\qquad \omega_0 = \frac{\gamma+\delta\Omega_0}{\alpha+\beta\Omega_0}.
\]
It is easy to see that $\alpha$ cannot be zero. For then we would have
\[
  \gamma = \pm 1,
\]
and consequently
\[
  A = c,
\]
contrary to the assumption we made about the signs of the coefficients. So by \S~II, 1\textsuperscript{o}, we have an equation of the form
\[
  \omega_0 = (\lambda, m, \ldots, r, \sigma, \Omega_0) = (\lambda, m, \ldots, r, \sigma, K_0, K_1, \ldots, K_\nu, \ldots),
\]
where the terms $\lambda$, $m$, $\ldots$, $r$, $\sigma$ are even in number, namely $2g$. If we now bring this continued fraction into normal form, following \S~I, then, since $\omega_0$ is positive, the number of terms before a term $K_\nu$, from which onward the fraction undergoes no further change, will change by an even number $2h$. Here $h$ is positive or negative according as the number of terms increases or decreases, and can also be zero, as happens, for instance, if the original fraction is already in normal form. After the transformation, the continued fraction must be identical with the one representing $\omega_0$. Thus for every value of the index $\nu$ \DWPage{II}{175}beyond a certain limit we have
\[
  K_\nu = k_{2g+2h+\nu}.
\]
Write $2Ni+\nu$ instead of $\nu$, with $2Ni$ denoting a sufficiently large multiple of $2N$. The new $\nu$ can take any positive value, including zero, and by dropping $2Ni$ from the index of $K$ and reducing $2g+2h+2Ni$ in the index of $k$ to its \emph{least} residue $2m$ modulo $2n$, we will have
\[
  K_\nu = k_{2m+\nu}.
\]
Hence we get
\[
  \Omega_0 = \omega_{2m},
\]
and therefore
\[
  \Phi_0 = \varphi_{2m}.
\]
That is, the second form is contained in the period of the first, where it corresponds to the index $2m$. So forms belonging to different periods cannot be equivalent.

\par\Needspace{7\baselineskip}%
\DWSection{\S~VII.}

Now that we have given a simple proof of the most difficult proposition in the theory of forms of the second degree of positive determinant, it remains to say briefly what changes our way of proving it calls for in the rest of the theory, in those parts that depend either on the proposition itself or on the principles used to establish it.

Since the operations by which we recognize that two forms are equivalent always give us a first substitution that changes one form into the other, there is only one problem left to solve to complete what concerns the equivalence and transformation of forms: Given one transformation of a form into another, deduce all the other transformations that do the same thing. This problem easily reduces to the simpler one of finding the expression for all transformations of a form into itself. We can also assume that the coefficients of the form have no common divisor; for any substitution by which a form is transformed into itself acts in the same way on the form we get by removing the common divisor, and vice versa. Now let $(a, b, c)$ be a form whose coefficients $a$, $b$, $c$ have no common divisor. The greatest common divisor of $a$, $2b$, $c$ \DWPage{II}{176}will have absolute value $1$ or $2$, and we will denote it by $\sigma$; the case $\sigma = 2$ can occur only when the determinant $D = b^2 - ac$ is of the form $4h+1$. With that settled, we can prove\footnote{Disq. arith. page 181, or Journal de Crelle, vol.~XXIV, page 328\textsuperscript{1)}. The second of these two proofs is given for complex numbers, but it applies to real numbers without changing a word, if we suppose that the letter $\omega$ there represents what we denote here by $\sigma$.~--- See also the \emph{Addition}, page 373.\textsuperscript{2)}\par\noindent\hspace*{1.2em}\textsuperscript{1)} Vol.~I, p.~573 of this edition of G.~Lejeune Dirichlet's works.\par\noindent\hspace*{1.2em}\textsuperscript{2)} P.~178 of this volume.\Sig{F.}} that all substitutions by which a form changes into itself are given by the equations
\begin{equation}\tag{1}
  \alpha = \frac{t-bu}{\sigma},\qquad \beta = -\frac{cu}{\sigma},\qquad \gamma = \frac{au}{\sigma},\qquad \delta = \frac{t+bu}{\sigma},
\end{equation}
where for $t$, $u$ we take all the integers that together satisfy the relation
\[
  t^2 - Du^2 = \sigma^2.
\]
At the same time, we show that the complete solution of this indeterminate equation can be deduced easily from the solution expressed in the smallest positive integers.

We can now use the dependence of the two problems on each other to solve the indeterminate equation, since the transformation problem can be solved directly for a reduced form. Here we can suppose $a$ positive in the reduced form and consider only substitutions whose coefficients $\alpha$, $\beta$, $\gamma$, $\delta$ are all positive. Let
\[
  \omega = (k_0, k_1, k_2, \ldots, k_{2n-1};\; k_0, k_1, \ldots)
\]
be the normal expansion as a periodic continued fraction of the first root of the form $(a, b, c)$, and let $\frac{\gamma}{\alpha}$, $\frac{\delta}{\beta}$ denote two consecutive convergents, the second corresponding to the last term $k_{2n-1}$ of a period. We then have
\[
  \alpha\delta - \beta\gamma = 1,\qquad \omega = \frac{\gamma+\delta\omega}{\alpha+\beta\omega},
\]
and from these equations it follows by \S~III, 2\textsuperscript{o}, with the two forms there taken to be identical, that our form is changed into itself by the substitution with the four positive coefficients $\alpha$, $\beta$, $\gamma$, $\delta$. Conversely, it is easy to see that all substitutions of the kind we are discussing can be found in this way. Indeed, let $\alpha$, $\beta$, $\gamma$, $\delta$ \DWPage{II}{177}be the coefficients of such a substitution. We conclude from \S~III, 1\textsuperscript{o}, that the preceding two equalities hold. Now put the second of these equations, which both roots satisfy, in the form
\[
  \beta\omega^2 + (\alpha-\delta)\omega - \gamma = 0.
\]
The first of these roots lies between $1$ and $\infty$, and the second between $-1$ and $0$, so the left-hand side must be negative when $\omega = 1$ and positive when $\omega = -1$. This gives the two inequalities
\begin{equation}\tag{2}
  \gamma - \alpha > \beta - \delta,\qquad \delta - \gamma > \alpha - \beta,
\end{equation}
from which we readily deduce these two others\footnote{See the note on p.~157 of this volume.\Sig{F.}}:
\[
  \delta > \gamma,\qquad \gamma \geqq \alpha.
\]
The first can be verified as follows. If we started from the contrary assumption $\delta \leqq \gamma$, then since $\alpha\delta > \beta\gamma$, it would follow that $\alpha > \beta$, or $\alpha - \beta > 0$, and hence by the second of the inequalities (2) that $\delta > \gamma$. If, in the second place, we supposed $\alpha > \gamma$, we could not at the same time have $\delta > \beta$, for then $\alpha\delta$ would exceed $\beta\gamma$ by at least three units. But from $\beta - \delta \geqq 0$, it would follow by the first of the inequalities (2) that $\gamma > \alpha$. Since the assumption $\alpha > \gamma$ leads to a contradiction, we must therefore have $\gamma \geqq \alpha$.

So all the assumptions made in \S~II, 2\textsuperscript{o}, hold here, and we have
\[
  \frac{\gamma}{\alpha} = (l, m, \ldots, r),\qquad
  \frac{\delta}{\beta} = (l, m, \ldots, r, s),\qquad
  \omega = (l, m, \ldots, r, s, \omega).
\]

If we replace $\omega$ by the normal expansion assumed above for the first root, we get two normal continued fraction expansions that are equal and therefore identical. The sequence $l$, $m$, $\ldots$, $r$, $s$ must therefore consist of one or more periods like $k_0$, $k_1$, $\ldots$, $k_{2n-1}$, and $\frac{\gamma}{\alpha}$, $\frac{\delta}{\beta}$ are, as we said they would be, two consecutive convergents corresponding to the end of a period. Now since $\alpha$, $\beta$, $\gamma$, $\delta$ obviously increase as we go from one period to the next, it follows that the smallest positive values we can give the coefficients of a substitution are those corresponding to the end of the first period, and it is easy to see that these values are found by giving $t$ and $u$, in equations (1), their \emph{smallest} positive values. Indeed, the first and fourth \DWPage{II}{178}of these equations give
\[
  \alpha\delta = \frac{t^2 - b^2 u^2}{\sigma^2} = \frac{t^2 - Du^2}{\sigma^2} - \frac{acu^2}{\sigma^2} = 1 - \frac{acu^2}{\sigma^2}.
\]
Now since $-ac$ is positive, $\alpha$ and $\delta$ always have the same sign, which, because
\[
  \alpha + \delta = \frac{2t}{\sigma},
\]
is also the sign of $t$. In the same way, the expressions for $\beta$ and $\gamma$ show that these two quantities, when they are not both zero (which would mean $u = 0$), both have the same sign as $u$. The substitutions with positive coefficients $\alpha$, $\beta$, $\gamma$, $\delta$ that we seek are therefore given by positive values of $t$ and $u$. Since $\beta$ and $\gamma$ increase with $u$, the substitution expressed by the smallest possible numbers corresponds to the \emph{smallest} positive values of $t$ and $u$. Consequently, once the four coefficients have been determined with the aid of the continued fraction, $t$ and $u$ will be given by the equations
\[
  t = \frac{\sigma}{2}(\delta+\alpha),\qquad u = \frac{\sigma}{2b}(\delta-\alpha).
\]

\par\Needspace{7\baselineskip}%
\DWSection{Addition to this memoir, by the author.}

To spare the reader having to turn to the works cited in the Note to \S~VII, we will prove in a few words the formulas recalled in the passage to which that Note refers.

The necessary and sufficient conditions for the substitution
\[
  \begin{pmatrix}\alpha, & \beta \\ \gamma, & \delta\end{pmatrix}
\]
to change the form $(a, b, c)$ into itself are obviously expressed by these equations:
\begin{gather*}
  \alpha\delta - \beta\gamma = 1,\qquad a(\alpha^2-1) + 2b\alpha\gamma + c\gamma^2 = 0, \\
  a\alpha\beta + 2b\beta\gamma + c\gamma\delta = 0.
\end{gather*}
The third has been simplified by replacing $\alpha\delta$ with $\beta\gamma + 1$. Adding the last two after multiplying them by $\delta$ and $-\gamma$, and then after multiplying them by $-\beta$ and $\alpha$, and taking account of the first equation, we get this new system of equations:
\[
  \alpha\delta - \beta\gamma = 1,\qquad a(\alpha-\delta) + 2b\gamma = 0,\qquad a\beta + c\gamma = 0.
\]
It is entirely equivalent to the original system, which can be recovered from it by adding \DWPage{II}{179}the last two equations just written, after multiplying them first by $\alpha$, $\gamma$, and then by $\beta$, $\delta$. Since $a$ is nonzero, if we put $\gamma = a\psi$, the rational quantity $\psi$ is completely determined by $\gamma$, and our last two equalities can be replaced by these:
\begin{equation}\tag{1}
  \delta - \alpha = 2b\psi,\qquad \beta = -c\psi,\qquad \gamma = a\psi.
\end{equation}
Now since $\delta-\alpha$, $\beta$, $\gamma$ are integers, and the greatest common divisor of $a$, $2b$, $c$ has been denoted by $\sigma$, $\psi$ must be of the form $\frac{u}{\sigma}$, where $u$ is an integer, and we will have
\[
  \delta - \alpha = \frac{2bu}{\sigma},\qquad \beta = -\frac{cu}{\sigma},\qquad \gamma = \frac{au}{\sigma}.
\]

Now if in the equation
\[
  (\delta+\alpha)^2 = (\delta-\alpha)^2 + 4\alpha\delta = (\delta-\alpha)^2 + 4\beta\gamma + 4
\]
we substitute the preceding expressions and then multiply by $\sigma^2$, we get
\[
  [\sigma(\delta+\alpha)]^2 = 4[(b^2-ac)u^2+\sigma^2] = 4(Du^2+\sigma^2),
\]
from which we conclude that $\sigma(\delta+\alpha)$ is even. So if we put
\[
  \sigma(\delta+\alpha) = 2t,
\]
with $t$ an integer, the last equation takes the form
\begin{equation}\tag{2}
  t^2 - Du^2 = \sigma^2,
\end{equation}
and our integers $\alpha$, $\beta$, $\gamma$, $\delta$ are expressed by the following formulas:
\[
  \alpha = \frac{t-bu}{\sigma},\qquad \beta = -\frac{cu}{\sigma},\qquad \gamma = \frac{au}{\sigma},\qquad \delta = \frac{t+bu}{\sigma}.
\]

Now that we have proved that the coefficients of every substitution that changes the form $(a, b, c)$ into itself can be expressed by the preceding formulas in terms of two integers $t$ and $u$ linked by equation (2), it remains to show the converse: every integer solution $(t, u)$ of that equation gives integer values for $\alpha$, $\beta$, $\gamma$, $\delta$, and these values satisfy equations (1), which express the conditions sufficient for the substitution with coefficients $\alpha$, $\beta$, $\gamma$, $\delta$ to change the form $(a, b, c)$ into itself. The first point, which is obvious when $\sigma = 1$, is proved for $\sigma = 2$ by noting that, since $D$ and $b$ are odd in this case, $t$ and $u$ are obviously either both even or both odd. The second assertion is no harder to verify: it is enough to substitute $\alpha$, $\beta$, $\gamma$, $\delta$ in equations (1) and take account of equation (2).

\noindent\hfill (Toul, August 14, 1857).

\par\Needspace{7\baselineskip}%
\DWSection{\textnormal{\DWPage{II}{180}}Extract from a letter of Mr.~Dirichlet to Mr.~Liouville.}

``$\ldots$ Glancing through the memoir that Mr.~\scn{Hoüel} recently translated (I saw the translation in your hands at Toul), I realized that it could be made more complete without making it longer, by using a remark I had occasion to make in my lectures. So if the memoir has not yet been printed, please make the change indicated below\footnote{This Letter did not reach me until I was about to give the final order to print. To avoid a difficult rearrangement, I am keeping the old wording, which in any case was already very satisfactory. But I am adding the new version, from which our readers will benefit, in keeping with the wish of its illustrious author.\par\noindent\hfill (\scn{J.~Liouville}).}.

``The last two paragraphs of \S~IV are to be replaced by the following:

``To determine the coefficient $b'$, note that the reciprocal of the first root of the form $(a', b', a'')$ must be a quantity $\sigma$ less than one in absolute value and of the same sign as $a'$. Thus we have
\[
  \sigma = \frac{-b'+\sqrt{D}}{a'},\qquad b' = \sqrt{D} - a'\sigma;
\]
that is, $b'$ lies between $\sqrt{D}$ and $\sqrt{D}-(a')$, where $(a')$ denotes the absolute value of $a'$. This condition, together with the congruence $b' \equiv -b \Dmod{a'}$, lets us determine $b'$ unambiguously and easily.

``It can be proved in much the same way that there is always a unique reduced form neighboring the given one on the left, and this also follows from the previous case by the remark made above.

``We will finish this section by showing that we can always find a reduced form equivalent to any given form $(a, b, a')$. To do so we form the sequence of forms
\[
  (a, b, a'),\quad (a', b', a''),\quad (a'', b'', a'''),\quad \ldots,
\]
each derived from the one before it by the procedure described above. For example, the second is derived from the first by determining $b'$ from the two conditions that it satisfy the congruence $b' \equiv -b \Dmod{a'}$ and that it lie between $\sqrt{D}$ and $\sqrt{D}-(a')$. It is easy to see that from some point on the forms we get in this way are all reduced, and that this happens at the latest when we come to a form whose first coefficient does not exceed the third in absolute value. This is bound to happen, since the \DWPage{II}{181}positive integers
\[
  (a),\; (a'),\; (a''),\; \ldots
\]
cannot go on decreasing indefinitely.

``What we have to prove, then, is that a form such as
\[
  (A, B, C),
\]
with $(A) \leqq (C)$ and $B$\Sic{21} lying between $\sqrt{D}$ and $\sqrt{D}-(A)$, is a reduced form.

``By the last condition, we have
\[
  B = \sqrt{D} - A\sigma,\qquad \sigma = \frac{-B+\sqrt{D}}{A},\qquad \frac{1}{\sigma} = \frac{-B-\sqrt{D}}{C},
\]
where $\sigma$ is less than one in absolute value and has the same sign as $A$. It follows from the last two equations and the condition $(A) \leqq (C)$ that, of the two roots
\[
  \frac{-B-\sqrt{D}}{C},\qquad \frac{-B+\sqrt{D}}{C}
\]
of our form, the first is greater than one in absolute value and the second less. Since the first root is thus greater in absolute value than the second, $B$ must be positive. We then conclude from the next-to-last of the equations above, in which $\sigma$ and $A$ have the same sign, that $B < \sqrt{D}$. And it follows, finally, from the expressions for the roots, that they have opposite signs. \emph{Q.~E.~D.}''

\DWRule

\DWItemTitle{15_pos_det_property_de}{XV}{183}{On a property of quadratic forms of positive determinant.}{By Mr.~G.~Lejeune Dirichlet.\\ Bericht über die Verhandlungen der Königl.\ Preuss.\ Akademie der Wissenschaften, 1855, pp.~493--495.}{On a property of quadratic forms (from the German)}
\DWCrossNote{Dirichlet's French version: \DWHistTo{16_pos_det_property_fr}{Paper~XVI, p.~189}.}

\begin{center}
\DWPage{II}{185}{\small [Communicated at the meeting of the Physical-Mathematical Class of the Academy of Sciences on July~16, 1855.]\par}
\end{center}
\vspace{0.5em}

Since the new theorem that is the subject of this lecture is closely connected with the theory of the equation
\begin{equation*}\tag{1}
  t^2 - Du^2 = 1,
\end{equation*}
we must first say a few words about this equation. The given positive integer $D$ is not to be a square, and the only solutions we need consider here are those in positive integers $t$, $u$.

If $T$, $U$ are the smallest values satisfying equation (1), then, as is well known, all solutions of the kind just mentioned are given by the formula
\[
  (T + U\sqrt{D})^n = t_n + u_n\sqrt{D}
\]
if we let the integer $n$ take all positive values. Among these solutions there are infinitely many in which $u_n$ is divisible by an arbitrary (positive) number $S$, and the exponents $n$ for which this happens are the successive multiples of the smallest of them, $N$. Indeed, set
\[
  D' = DS^2
\]
and form the new equation
\[
  t'^2 - D'u'^2 = 1.
\]
Then it is clear that every solution of the latter, on setting
\[
  t = t',\qquad u = Su',
\]
\DWPage{II}{186}gives a solution of (1) in which $u$ is divisible by $S$, and conversely. This proves the assertion and also shows that $N$ is determined by the equation
\[
  (T + U\sqrt{D})^N = T' + U'\sqrt{D'},
\]
in which $T'$, $U'$ denote the smallest values of $t'$, $u'$.

We can give the exponent $N$ without knowing $T'$, $U'$ once we know, for each distinct prime factor $p$ of $S$, the smallest value $\nu$ for which $u_\nu$ is divisible by $p$, and also the exponent $\delta$ of the highest power of $p$ that divides $u_\nu$. Indeed, it is easy to see that if $e$ is any number divisible by $p^\varepsilon$ (where $\varepsilon$ may also be zero) and by no higher power of $p$, then under the assumption just made $p^{\delta+\varepsilon}$ is the highest power dividing $u_{\nu e}$. Thus the necessary and sufficient condition for $u_{\nu e}$ to be divisible by $p^\alpha$ is that $e$ be divisible by $p^{\alpha-\delta}$, where of course the difference $\alpha - \delta$, if negative, is to be reduced to zero.

If we now distinguish by indices the different prime factors $p$ of $S$ and their corresponding values $\nu$, $\delta$, and set
\[
  S = p_1^{\alpha_1} p_2^{\alpha_2} \ldots,
\]
then what we have just shown gives $N$ as the least common multiple of the numbers
\[
  \nu_1 p_1^{\alpha_1-\delta_1},\qquad \nu_2 p_2^{\alpha_2-\delta_2},\qquad \ldots.
\]
We see at once that if, without introducing any new primes into $S$, we let all the exponents $\alpha_1$, $\alpha_2$, $\ldots$ grow without limit, the quotient $\frac{S}{N}$ soon reaches a fixed value that no longer depends on $\alpha_1$, $\alpha_2$, $\ldots$.

The property just proved has an interesting consequence for the theory of quadratic forms of positive determinant. If we add to the assumptions already made that $D$ contains no square factor, denote by $h$ the number of classes into which the forms of determinant $D$ fall, and use $h'$ in the same sense for the determinant $D' = DS^2$, then, as was proved in an earlier paper (Recherches sur diverses applications de l'analyse \DWPage{II}{187}infinitésimale à la théorie des nombres [Investigations on various applications of infinitesimal analysis to number theory])\footnote{Vol.~I, p.~472 of this edition of G.~Lejeune Dirichlet's works.\Sig{K.}}, we have the equation
\[
  h' = h \frac{\log(T + U\sqrt{D})}{\log(T' + U'\sqrt{D'}\Sic{22})} SR.
\]
As for the factor $R$, it depends on the primes $p_1$, $p_2$, $\ldots$, but not on the exponents $\alpha_1$, $\alpha_2$, $\ldots$. Since the equation can also be written in the form
\[
  h' = h \frac{S}{N} R,
\]
it follows that from any determinant $D$ we can derive infinitely many other determinants $DS^2$ that all have the same class number. By a suitable choice of $D$ and the primes $p_1$, $p_2$, $\ldots$, we can make this unchanging number of classes agree with the number of genera, and so prove the conjecture put forward by \scn{Gauss} that the sequence of positive determinants having only one class in each genus does not come to an end, whereas there seem to be only finitely many negative determinants with the same property [Disquisitiones arithmeticae, art.~304\footnote{Gauss' Werke, vol.~I, p.~368.\Sig{K.}}].

\DWRule

\DWItemTitle{16_pos_det_property_fr}{XVI}{189}{On a property of quadratic forms of positive determinant.}{By G.~Lejeune Dirichlet.\\ Liouville, Journal de Mathématiques pures et appliquées, series~II, vol.~I, 1856, pp.~76--79.}{On a property of quadratic forms (from the French)}
\DWCrossNote{German original: \DWHistTo{15_pos_det_property_de}{Paper~XV, p.~183}.}

\begin{center}
\DWPage{II}{191}{\small [Extract from the Comptes rendus of the Academy of Berlin (July 1855), freely translated by the author.]\par}
\end{center}
\vspace{0.5em}

Since the property of quadratic forms that I intend to present in this note is closely connected with the theory of the equation
\begin{equation*}\tag{1}
  t^2 - Du^2 = 1,
\end{equation*}
I will begin with a few remarks on this equation. The given positive integer $D$ in it is assumed not to be a square, and we will consider only its solutions in positive integers $t$ and $u$.

As we know, if $T$, $U$ denote the smallest positive integers satisfying the given equation, all its positive solutions are given by the formula
\[
  (T + U\sqrt{D})^n = t_n + u_n\sqrt{D},
\]
where $n$ takes successively the integer values from $n = 1$ to $n = \infty$. Among the values thus found for $u_n$, infinitely many are divisible by any given (positive) integer $S$. It is easy to prove that if $N$ denotes the smallest index $n$ for which this condition is met, the other suitable values of $n$ form the sequence of successive multiples of $N$. To see this, let $D' = DS^2$ and consider the equation
\begin{equation*}\tag{2}
  t'^2 - D'u'^2 = 1,
\end{equation*}
which has the same form as equation (1). If we put
\[
  t = t',\qquad u = Su',
\]
we see that every solution of equation (2) gives a solution of equation (1) for \DWPage{II}{192}which $u$ is divisible by $S$, and vice versa; this justifies the assertion made above. We see, moreover, that the integer $N$ is given by the equation
\[
  (T + U\sqrt{D})^N = T' + U'\sqrt{D'},
\]
with $T'$ and $U'$ denoting the smallest positive values of $t'$ and $u'$.

The exponent $N$ can be specified without first determining $T'$ and $U'$. For each of the prime divisors $p$ of $S$, it is enough to know the smallest index $\nu$ for which $u_\nu$ is divisible by $p$ and also to know the highest power $p^\delta$ of $p$ that divides $u_\nu$. Given both of these, we can state at once the exponent of the highest power of $p$ contained in $u_{\nu e}$, where $e$ is an arbitrarily chosen integer. The exponent in question is $\delta + \varepsilon$, where $\varepsilon$, which may, of course, be zero, denotes the exponent\Sic{23} of the highest power of $p$ that divides $e$.

To see that this is true, let $\theta$ and $\eta$ be two integers satisfying equation (1), and let $p^k$ (with $k$ nonzero) be the highest power of $p$ contained in $\eta$. If we derive a new solution from this one by the formula
\[
  (\theta + \eta\sqrt{D})^m = t + u\sqrt{D},
\]
we will have
\[
  u = \eta\left(m\theta^{m-1} + \frac{m(m-1)(m-2)}{1\pdot 2\pdot 3}\theta^{m-3}\eta^2 D + \cdots\right).
\]
And since $\theta$ is not divisible by $p$, it is clear that the highest power of $p$ contained in $u$ will be $p^k$ if $m$ is not divisible by $p$, and $p^{k+1}$ if we take $m = p$. Now raising to any power can be reduced to combining the two special cases just discussed, so the result stated above is established.

From the property just proved, we see that the necessary and sufficient condition for $u_{\nu e}$ to be divisible by any power $p^\alpha$ with $\alpha > 0$ is that $e$ have the factor $p^{\alpha-\delta}$, with the exponent $\alpha - \delta$ replaced by zero if it becomes negative.

Let us now use indices to denote the distinct primes $p$ contained in $S$ and the corresponding values of $\nu$ and $\delta$, and put
\[
  S = p_1^{\alpha_1} p_2^{\alpha_2} \ldots.
\]
\DWPage{II}{193}By what precedes, the exponent $N$ we seek will be the least common multiple of the numbers
\[
  \nu_1 p_1^{\alpha_1-\delta_1},\qquad \nu_2 p_2^{\alpha_2-\delta_2},\qquad \ldots.
\]
It is easy to see that if, without introducing any new prime factors into $S$, we increase all the exponents $\alpha_1$, $\alpha_2$, $\ldots$ indefinitely, the quotient $\frac{S}{N}$ soon stops changing and keeps a value independent of $\alpha_1$, $\alpha_2$, $\ldots$.

The theorem we have just established about equation (1) has a remarkable consequence for the theory of quadratic forms of positive determinant. Let us add to the preceding assumptions the further one that $D$ has no square divisor. Denote by $h$ the number of classes into which the quadratic forms with common determinant $D$ fall, and give the letter $h'$ the analogous meaning for the determinant $D' = DS^2$. We then have the following equation,
\[
  h' = h \frac{\log(T + U\sqrt{D})}{\log(T' + U'\sqrt{D'})} SR,
\]
established in my memoir \emph{Recherches sur diverses applications de l'Analyse infinitésimale à la Théorie des Nombres} [Investigations on various applications of infinitesimal analysis to number theory], part~2\footnote{Vol.~I, p.~472 of this edition of G.~Lejeune Dirichlet's works.\Sig{K.}}. As for the quantity $R$ that occurs in it and that we did not need to speak of above, for our purpose it is enough to recall that this quantity does indeed depend on the primes $p_1$, $p_2$, $\ldots$, but not at all on the exponents $\alpha_1$, $\alpha_2$, $\ldots$. Since our equation can be written in the form
\[
  h' = h \frac{S}{N} R,
\]
we conclude from the result found above that from any positive determinant $D$ we can derive infinitely many other determinants of the form $DS^2$, all with the same number of classes. By choosing the integer $D$ and the primes $p_1$, $p_2$, $\ldots$ suitably, we can arrange, in infinitely many ways, for the fixed number of classes to coincide, throughout this infinite sequence of determinants, with the number of genera. This confirms the conjecture stated by the illustrious author of the \emph{Disquisitiones arithmeticae} \DWPage{II}{194}(\emph{see} art.~304)\footnote{Gauss' Werke, vol.~I, p.~368.\Sig{K.}}, according to which the positive determinants with only one class in each of their genera form an infinite sequence. This is an analytical phenomenon all the more remarkable because the negative determinants with the same property seem to be not only finite in number but very few. If we can trust an induction carried very far (as far as 10,000, if I am not mistaken), first by \scn{Euler}, who studied these same numbers under the name \emph{numeri idonei}, that is, numbers suited to finding very large primes, at a time when the theory of quadratic forms, founded by \scn{Lagrange}, did not yet exist, and later by \scn{Gauss}, then the negative determinants in question would number only 65, and the largest of these determinants, apart from the sign, would have the value 1848.

\DWRule

\DWItemTitle{17_series}{XVII}{195}{On a theorem about series.}{By Mr.~G.~Lejeune Dirichlet.\\ Liouville, Journal de Mathématiques pures et appliquées, series~II, vol.~I, 1856, pp.~80--81.}{On a theorem about series}

\DWRule[0.18\linewidth]

\leavevmode \DWPage{II}{197}The theorem I am going to prove in a new way is the one I used as a lemma in several earlier memoirs. The proof I gave in the first of these memoirs\footnote{Journal de Crelle, vol.~XIX.\textsuperscript{1)}\par\noindent\hspace*{1.2em}\textsuperscript{1)} Vol.~I, pp.~414--417 of this edition of G.~Lejeune Dirichlet's works.\Sig{K.}} assumes a certain condition which, though it is met in most applications of the lemma, is not indispensable, as I have already remarked elsewhere and as we will see, in any case, from what follows.

I begin with a very simple special case: if $a$ and $b$ are positive constants and $\varrho$ is a variable that is also positive, we have
\[
  \lim \varrho \sum_{n=0}^{n=\infty} \frac{1}{(b+na)^{1+\varrho}} = \frac{1}{a},
\]
the limit being taken as $\varrho$ decreases indefinitely. To prove this special case, consider the integral
\[
  \int_b^\infty \frac{dx}{x^{1+\varrho}} = \frac{1}{\varrho b^\varrho}
\]
as the area under a curve with abscissa $x$. The curve comes closer and closer \DWPage{II}{198}to the $x$-axis; if we draw parallels to that axis through the endpoints of the ordinates corresponding to $x = b$, $b+a$, and so on, we get an outer and an inner set of rectangles for our area. We conclude at once that the sum whose limit we are seeking lies between the two quantities
\[
  \frac{1}{ab^\varrho} \quad\text{and}\quad \frac{1}{ab^\varrho} + \frac{\varrho}{b^{1+\varrho}},
\]
whose common limit is $\frac{1}{a}$.

Now to pass to the general theorem, let
\[
  k_1,\quad k_2,\quad k_3,\quad \ldots,\quad k_n,\quad \ldots
\]
be positive constants arranged in order of increasing size, so that $k_n \leqq k_{n+1}$. Suppose these constants are such that, if $t$ is a positive continuous variable and $T$ is the number of terms in our sequence that do not exceed $t$, the ratio
\[
  \frac{T}{t}
\]
converges to the finite limit $\alpha$ as $t$ increases indefinitely. On this assumption, I say that the same quantity $\alpha$ will also be the limit of the sum
\begin{equation*}\tag{1}
  \varrho \sum_{n=1}^{n=\infty} \frac{1}{k_n^{1+\varrho}}
\end{equation*}
for an infinitely small value of $\varrho$.

By the assumed condition, we can take $\delta$ as small as we like and choose another number $\tau$ large enough that whenever $t$ exceeds $\tau$ we have
\[
  \alpha - \delta < \frac{T}{t} < \alpha + \delta.
\]
With that done, let $N$ be the value of $T$ corresponding to $t = \tau$, and consider at first only those terms of our series with index $n > N$. There are two possibilities for such a term $k_n$, according as
\[
  k_n < k_{n+1} \quad\text{or}\quad k_n = k_{n+1}.
\]
\DWPage{II}{199}In the first case, the value of $T$ corresponding to $t = k_n$ will be $n$, and we will have
\[
  \alpha - \delta < \frac{n}{k_n} < \alpha + \delta.
\]
In the second case, let $k_{m'}$ be the last of the terms following $k_n$ that is still equal to $k_n$, and let $k_m$ be the first of the preceding terms, looking back, whose value is less than that of $k_n$. If now we increase $t$ starting at $t = k_m$, $T$ will remain fixed at $m$ until $t$ reaches the value $k_{m'}$. Our ratio $\frac{T}{t}$ thus approaches $\frac{m}{k_{m'}}$ indefinitely, while always remaining greater than $\alpha - \delta$, and we will have
\[
  \frac{m}{k_{m'}} > \alpha - \delta.
\]
But since, by the first case, we also have
\[
  \frac{m'}{k_{m'}} < \alpha + \delta,
\]
and in addition
\[
  m < n < m',\qquad k_n = k_{m'},
\]
we conclude, as before, that
\[
  \alpha - \delta < \frac{n}{k_n} < \alpha + \delta.
\]
Writing this double inequality in the form
\[
  (\alpha - \delta)^{1+\varrho} \frac{\varrho}{n^{1+\varrho}} < \frac{\varrho}{k_n^{1+\varrho}} < (\alpha + \delta)^{1+\varrho} \frac{\varrho}{n^{1+\varrho}}
\]
and summing from $n = N+1$ to $n = \infty$, we get
\[
  (\alpha - \delta)^{1+\varrho}\pdot \varrho \Dsum \frac{1}{n^{1+\varrho}} < \varrho \Dsum \frac{1}{k_n^{1+\varrho}} < (\alpha + \delta)^{1+\varrho}\pdot \varrho \Dsum \frac{1}{n^{1+\varrho}}.
\]
Now the expression $\varrho \Dsum \frac{1}{n^{1+\varrho}}$ falls under the special case examined above if we take \DWPage{II}{200}
\[
  b = N+1,\qquad a = 1,
\]
and therefore has one as its limit. We see that the part of our sum (1) extending from $n = N+1$ to $n = \infty$ eventually stays between $\alpha - \varepsilon$ and $\alpha + \varepsilon$, where the number $\varepsilon$ is only slightly greater than $\delta$ and hence, like it, can be as small as we please. At the same time, the first part, which has only a finite number $N$ of terms, obviously converges to zero. So the limit of expression (1) is indeed $\alpha$; Q.~E.~D.

\DWRule

\DWItemTitle{18_four_squares}{XVIII}{201}{On the equation $t^2 + u^2 + v^2 + w^2 = 4m$.}{By Mr.~G.~Lejeune Dirichlet.\\ Liouville, Journal de Mathématiques pures et appliquées, series~II, vol.~I, 1856, pp.~210--214.}{On the equation of four squares}

\begin{center}
\DWPage{II}{203}{\small [Extract from a letter of Mr.~\scn{Lejeune Dirichlet} to Mr.~\scn{Liouville}.]\par}
\end{center}
\DWRule[0.18\linewidth]

Let me, dear friend, return for a moment to the conversation we had the other day about \scn{Jacobi}'s beautiful theorem on the number of decompositions of an integer into four squares. That illustrious mathematician first derived it from his elliptic series and later gave an arithmetical proof of it\footnote{Journal de Crelle, vol.~XII, page~167.\textsuperscript{1)}\par\noindent\hspace*{1.2em}\textsuperscript{1)} Jacobi's gesammelte Werke, vol.~VI, p.~245.\Sig{F.}}. Now that I have called it to mind more clearly, I will set out for you, in more detail and above all in a little more order, what I could only sketch for you the other day. As I was telling you, I have always had some trouble, and I believe I am not the only one, when I have tried to reproduce this beautiful proof without the author's text in front of me and without falling back on the operations on series of which \scn{Jacobi}'s proof, as he himself points out, is only a translation. It was this that led me quite some time ago to look for a new proof of the theorem based on other principles, but I will say nothing about it here. That proof will naturally find its \DWPage{II}{204}place in a work I have been writing for some time. For now my only purpose is to simplify \scn{Jacobi}'s proof and, above all, to make it easier to remember by bringing out as clearly as possible the arithmetical, or rather algebraic, fact on which it chiefly rests.

To avoid needless repetition, let me point out that all the integers we denote by Latin letters are positive and odd, except those denoted by $x$ and $x'$, which are not subject to that restriction.

As for the lemma from which \scn{Jacobi} starts and which determines the number of solutions of the equation
\[
  t^2 + u^2 = 2p,
\]
with $p$ assumed given, I will not reproduce here the very simple proof that \scn{Jacobi} gave, all the more because the lemma falls under a general proposition that I have had occasion to discuss elsewhere\footnote{Journal de Crelle, vol.~XXI, page~3.\textsuperscript{1)}\par\noindent\hspace*{1.2em}\textsuperscript{1)} Vol.~I, p.~463 of this edition of G.~Lejeune Dirichlet's works.\Sig{K.}}. As we know, we must make all the decompositions
\[
  p = ad
\]
of $p$ into two factors, and the number in question is the excess of the number of cases in which the first factor $a$ is of the form $4\nu + 1$ over the number in which $a$ is of the form $4\nu + 3$. So if we agree to assign to each decomposition a unit $\delta$, positive or negative according to these two cases, the number we are looking for is expressed by the sum
\[
  \Dsum \delta.
\]
With this settled, let us find the number of solutions of the equation
\begin{equation*}\tag{1}
  t^2 + u^2 + v^2 + w^2 = 4m,
\end{equation*}
in which $m$ denotes a given odd integer. To get all these solutions, we must put, in all possible ways,
\[
  4m = 2p + 2q \quad\text{or}\quad 2m = p + q,
\]
\DWPage{II}{205}and then solve, for each pair $p$, $q$, the two equations
\[
  t^2 + u^2 = 2p,\qquad v^2 + w^2 = 2q
\]
in full generality. Considering first a particular pair $p$, $q$, if we assign to each decomposition
\[
  q = bc
\]
a unit $\varepsilon = \pm 1$, which depends on $b$ in the same way as $\delta$ depends on $a$, the number of solutions of equation (1) for this pair $p$, $q$ is
\[
  \Dsum \delta \pdot \Dsum \varepsilon,
\]
or again
\[
  \Dsum \eta.
\]
The terms of this sum correspond to the different combinations we can form with the decompositions
\[
  p = ad,\qquad q = bc,
\]
and $\eta$ equals positive or negative unity according as $a$ and $b$ leave the same or different residues when divided by $4$, or, what comes to the same thing, according as $a - b$ is or is not divisible by $4$. With that understood, it is clear that the number of all the solutions of our equation (1) is again expressed by the sum
\[
  \Dsum \eta,
\]
whose terms still depend in the same way on $a$ and $b$, but now correspond to all the combinations that $a$ and $b$ present in the complete solution of the equation
\begin{equation*}\tag{2}
  2m = ad + bc.
\end{equation*}
Before going further, let us make a very simple observation that will be useful later: of the two even integers
\[
  a - b \quad\text{and}\quad c + d,
\]
\DWPage{II}{206}there is always one, and only one, that is divisible by $4$. For otherwise we would have
\[
  \text{either}\quad a \equiv b,\;\; c \equiv -d,\qquad
  \text{or}\quad a \equiv -b,\;\; c \equiv d \Dmod{4},
\]
and it would follow that $ad + bc \equiv 0 \Dmod{4}$. So we can define $\eta$ in another way, by saying that $\eta$ equals $-1$ or $+1$ according as $c + d$ is or is not divisible by $4$.

Let us now divide the solutions of equation (2) into two classes, putting in the first those for which $a = b$, and in the second all the others. The latter are paired and are obtained from each other by interchanging $a$ with $b$ and $d$ with $c$ at the same time, which leaves the value of $\eta$ unchanged. We thus see that the number $H$ of solutions of equation (1) can be written in the form
\[
  H = \Dsum \eta' + 2\Dsum \eta'',
\]
the terms $\eta'$ of the first sum, which in fact are all equal to positive unity, corresponding to the solutions of equation (2) for which $a = b$, and the terms $\eta''$ of the second sum to the solutions of the same equation that satisfy the condition $a > b$.

With this settled, we will first consider the solutions of (2) for which $a > b$. For this purpose, put
\begin{align*}
  a' &= c(x+1) + d(x+2), & c' &= a(x+1) - b(x+2), \\
  b' &= cx + d(x+1),     & d' &= -ax + b(x+1).
\end{align*}
Then we have the identity
\[
  a'd' + b'c' = ad + bc.
\]
It follows that every solution of equation (2) gives infinitely many others through the undetermined integer $x$. But we still have to see what restriction this integer must satisfy so that $a'$, $b'$, $c'$, $d'$ are odd and positive and, moreover, $a' > b'$, as in the original solution. Now each of the pairs
\[
  x,\; x+1 \quad\text{and}\quad x+1,\; x+2
\]
consists of two integers, one even, the other odd, so the first condition \DWPage{II}{207}is always met. As for the second, since we have
\[
  c' = (a-b)(x+1) - b,\qquad d' = b - (a-b)x,
\]
we see that it completely determines the integer $x$: $(a-b)x$ must be the multiple of the positive even number $a - b$ immediately below the odd number $b$. We also see that, since $x$ is not negative, $a'$ and $b'$ will be positive and, moreover, $a' > b'$. Having made sure that the expressions given above always give a unique solution subject to the same conditions as the original, let us see what solution we reach if we take the solution $a'$, $b'$, $c'$, $d'$ in turn as our starting point. To do this, in the expressions
\begin{align*}
  &c'(x'+1) + d'(x'+2), & &\phantom{-}a'(x'+1) - b'(x'+2), \\
  &c'x' + d'(x'+1),     & &-a'x' + b'(x'+1)
\end{align*}
we have to give the indeterminate $x'$ the value, completely determined by what precedes, that makes the expressions positive. On the other hand, solving the equations given above yields these:
\begin{align*}
  a &= c'(x+1) + d'(x+2), & c &= a'(x+1) - b'(x+2), \\
  b &= c'x + d'(x+1),     & d &= -a'x + b'(x+1),
\end{align*}
\emph{whose left-hand sides are positive}. We see that $x'$ coincides with $x$ and that we are brought back to the original solution $a$, $b$, $c$, $d$.

Now if we note that the two solutions so linked, each derived from the other by the same procedure, always correspond to opposite values of $\eta''$, as follows from the equation
\[
  a - b = c' + d'
\]
and the remark made above, we conclude that $\Dsum \eta''$ comes to zero, and we simply have
\[
  H = \Dsum \eta'.
\]
To evaluate this sum, all of whose terms $\eta'$ are equal to positive unity, \DWPage{II}{208}it all comes down to finding the number of solutions of the equation
\[
  a(d + c) = 2m.
\]
Now if $a$ is a fixed divisor of $m$, $\frac{m}{a} = e$ is also such a divisor, and we have to solve the equation
\[
  d + c = 2e,
\]
which has $e$ solutions. Since $a$, and consequently also $e$, must be set equal in turn to all the divisors of $m$, it follows that the number $H$ we wanted to determine is equal to the sum of the divisors of $m$.

\DWRule

\DWItemTitle{19_quad_forms_proof}{XIX}{209}{New proof of a proposition in the theory of quadratic forms.}{By Mr.~G.~Lejeune Dirichlet.\\ Liouville, Journal de Mathématiques pures et appliquées, series~II, vol.~II\Sic{26}, 1857, pp.~273--276.}{New proof of a proposition on quadratic forms}

\DWRule[0.18\linewidth]

\leavevmode \DWPage{II}{211}The proposition for which I want to give a new and very simple proof belongs to a theory set out in detail in \scn{Gauss}'s \emph{Disquisitiones arithmeticae}. I can therefore refer to that work for the terminology I will be using and go straight to what has to be done.

\begin{quote}``Given an improper substitution $\begin{pmatrix}\alpha, & \beta \\ \gamma, & \delta\end{pmatrix}$ by which the quadratic form $(a, b, c) = f$ (whose determinant is assumed nonzero) is changed into itself, we can always find another form in the same class for which twice the middle coefficient is a multiple of the first coefficient.'' \end{quote}

The assumption in the statement gives at once, in addition to the equation
\[
  \alpha\delta - \beta\gamma = -1,
\]
the following three:
\begin{align*}
  a(\alpha^2 - 1) + 2b\alpha\gamma + c\gamma^2 &= 0, \\
  a\alpha\beta + 2b\alpha\delta + c\gamma\delta &= 0, \\
  a\beta^2 + 2b\beta\delta + c(\delta^2 - 1) &= 0.
\end{align*}
The second has been simplified by substituting $\alpha\delta + 1$ for $\beta\gamma$. Adding the first two after multiplying them by $-\delta$ and $\gamma$ in that order, and then adding the last two after multiplying them by $\beta$ \DWPage{II}{212}and $-\alpha$, we get the new equations
\begin{align*}
  a[\alpha(\beta\gamma - \alpha\delta) + \delta] &= a(\alpha + \delta) = 0, \\
  c[\delta(\beta\gamma - \alpha\delta) + \alpha] &= c(\alpha + \delta) = 0.
\end{align*}
It follows that if $a$ and $c$ do not both vanish, we have
\[
  \alpha + \delta = 0.
\]
But this last equation also holds in the case we left out. For then $b$ is nonzero, and at the same time we have
\[
  \alpha\gamma = 0,\qquad \alpha\delta = 0,\qquad \beta\delta = 0.
\]
These equations are consistent with the equation
\[
  \alpha\delta - \beta\gamma = -1
\]
only if we assume simultaneously that
\[
  \alpha = 0,\qquad \delta = 0.
\]
This proves that our improper substitution is always of the form
\[
  \begin{pmatrix}\alpha, & \beta \\ \gamma, & -\alpha,\end{pmatrix}
\]
where
\[
  \alpha^2 + \beta\gamma = 1.
\]

Let us pause for a moment over the particular case in which the third coefficient $\gamma$ of this substitution vanishes. Our equations then give
\[
  \alpha = -\delta = \pm 1,\qquad 2b = \pm a\beta.
\]
We see that in this case the given form $f$ already has the required property. We conclude that if $\gamma$ is nonzero, it all comes down to finding a form equivalent to the form $f$ that can be changed into itself by an improper substitution whose third coefficient vanishes.

To this end let
\[
  \begin{pmatrix}\lambda, & \mu \\ \nu, & \varrho\end{pmatrix}
\]
\DWPage{II}{213}be the most general proper substitution, or in other words, let $\lambda$, $\mu$, $\nu$, $\varrho$ be four integers subject only to the condition
\[
  \lambda\varrho - \mu\nu = 1.
\]
Call $\varphi$ the form into which $f$ changes when we apply this substitution to it. The inverse substitution,
\[
  \begin{pmatrix}\varrho, & -\mu \\ -\nu, & \lambda\end{pmatrix},
\]
which is also proper, changes $\varphi$ into $f$.

With that settled, let us compose the three substitutions
\[
  \begin{pmatrix}\varrho, & -\mu \\ -\nu, & \lambda\end{pmatrix}
  \begin{pmatrix}\alpha, & \beta \\ \gamma, & -\alpha\end{pmatrix}
  \begin{pmatrix}\lambda, & \mu \\ \nu, & \varrho\end{pmatrix}
\]
in the order we have just written them. Since the first changes $\varphi$ into $f$, the second $f$ into $f$, and the third $f$ into $\varphi$, the composite substitution, which, moreover, is obviously improper, changes the form $\varphi$ into itself. The question therefore comes down to making the third coefficient of our composite substitution equal to zero.

To find this coefficient, let us begin by composing the first two substitutions and write down only the third and fourth coefficients of the resulting substitution. These coefficients are
\[
  \gamma\lambda - \alpha\nu,\qquad -\alpha\lambda - \beta\nu,
\]
so the coefficient we want is given by the expression
\[
  (\gamma\lambda - \alpha\nu)\lambda - (\alpha\lambda + \beta\nu)\nu = \gamma\lambda^2 - 2\alpha\lambda\nu - \beta\nu^2.
\]
Since $\gamma$ by assumption is not zero, we can multiply our expression by $\gamma$ before setting it equal to zero. This gives
\[
  \gamma(\gamma\lambda^2 - 2\alpha\lambda\nu - \beta\nu^2) = (\gamma\lambda - \alpha\nu)^2 - (\alpha^2 + \beta\gamma)\nu^2 = (\gamma\lambda - \alpha\nu)^2 - \nu^2 = 0,
\]
and consequently
\[
  [\gamma\lambda - (\alpha + 1)\nu][\gamma\lambda - (\alpha - 1)\nu] = 0.
\]
\DWPage{II}{214}We see that if, after reducing the ratio $\frac{\alpha \pm 1}{\gamma}$ (with either choice of sign) to its simplest form $\frac{\lambda}{\nu}$, we use the integers $\lambda$, $\nu$ to find two integers $\mu$, $\varrho$ satisfying the equation
\[
  \lambda\varrho - \mu\nu = 1,
\]
then applying the substitution $\begin{pmatrix}\lambda, & \mu \\ \nu, & \varrho\end{pmatrix}$ to the form $f$ changes it into an equivalent form $\varphi$ with the required property.

\begin{flushright}
Toul, August~15, 1857.
\end{flushright}

\DWRule

\DWItemTitle{20_hydrodyn_1857}{XX}{215}{Investigations on a problem of hydrodynamics.}{By G.~Lejeune Dirichlet.\\ Nachrichten von der G.~A.\ Universität und der Königl.\ Gesellschaft der Wissenschaften zu Göttingen, 1857, no.~14, August~10, pp.~205--207.}{Investigations on a problem of hydrodynamics (1857)}

\begin{center}
\DWPage{II}{217}{\small [Extract from a paper submitted to the Royal Society on July~31, 1857.\footnotemark]\par}
\end{center}
\footnotetext{In no.~14 of the Nachrichten of the Royal Society of Sciences in Göttingen the extract is introduced on page~205\Sic{27} with the words: On July~31, 1857, Prof.\ G.~Lejeune Dirichlet submitted to the Royal Society a paper with the title ``\emph{Investigations on a problem of hydrodynamics},'' of which the following is an extract.\Sig{K.}}
\DWRule[0.18\linewidth]

Although the fundamental equations of hydrodynamics have been known in the form found in textbooks since \scn{Euler}, and in another form, which we owe to \scn{Lagrange}, since the first edition of the \emph{Mécanique analytique} appeared, in every case studied so far in which the fluid changes shape during the motion, we have stopped short of deriving the complete solution of the problem from the fundamental equations and have confined ourselves to determining the motion approximately. This prompted the author of the paper to try to treat a problem of this kind with full rigor. Given the difficulty of the subject, which calls for integrating a system of nonlinear partial differential equations, he was prepared to find that such an attempt would succeed only under the simplest assumptions about the conditions that determine the motion of the fluid. He was therefore not a little surprised when, after a few unsuccessful efforts, a case presented itself that cannot count among the simpler ones, in that the mutual attraction of the elements of the fluid is taken into account, and in which, despite this circumstance, the motion can not only be understood in its general character but also, under certain restrictions, determined in detail.

The conditions for this case of motion, which the paper treats, and the corresponding general result are stated in the following theorem:

\leavevmode \DWPage{II}{218}``If a homogeneous incompressible fluid subjected at its surface to a pressure that is constant or varies only with time initially has the shape of an ellipsoid; and if, further, the initial motion can be decomposed into two simpler motions, a rotation of the fluid as a rigid body about an axis through its center of gravity and a second motion that changes the relative positions of the elements, in which the components of their velocities perpendicular to three given planes meeting at right angles at the center are proportional to their distances from the planes, then in the motion arising from such an initial state the fluid will also have, at every later time, the shape of an ellipsoid concentric with the original one, but whose axes will in general change in direction and length with time. What was assumed about the initial motion also holds for the instantaneous motion at any time, that is, it can be decomposed into two simpler motions as defined above, except that the axis of rotation and the three mutually perpendicular planes to which the component motions refer will likewise in general take a different position at every instant.''

To know completely the motion whose general character has just been described, we must determine 9~functions of time, defined by as many equations, one finite equation and 8~second-order differential equations. For these last equations, 7~first integrals can be written down in general, but they are not enough to solve the problem completely, that is, to reduce it to quadratures, unless further restrictions are placed on the initial shape and on the state of motion at the first instant, which comprises 8~arbitrary elements.

Of the cases that can be reduced to quadratures, the simplest, and the only one that can be mentioned here, is the one in which the mass initially has the shape of an ellipsoid of revolution and there are no initial velocities. The motion then consists of isochronous oscillations in which the fluid, passing through the spherical shape, alternately takes the form of a prolate and an oblate ellipsoid.

\DWRule

\DWItemTitle{21_jacobi_estate}{XXI}{219}{A notice about the scientific papers Jacobi left.}{By G.~Lejeune Dirichlet.\\ Crelle, Journal für die reine und angewandte Mathematik, vol.~42, pp.~91 and~92.}{A notice about the scientific papers Jacobi left}

\DWRule[0.18\linewidth]

\leavevmode \DWPage{II}{221}Soon after \scn{Jacobi}'s lamented death, Mrs.~Professor \scn{Jacobi} honored me with her trust by placing in my hands all the scientific papers my unforgettable friend had left. To get an overall view of them at the outset, we had to sort the great mathematician's many manuscripts by subject. This task, which I undertook together with \scn{Jacobi}'s friends here, Mr.~\scn{Borchardt} and Mr.~\scn{Joachimsthal}, was not without difficulty. The manuscripts were in great disorder, probably because he had moved several times, and we often had to hunt through different bundles for the individual sheets or leaves, usually unnumbered, that belonged together. As soon as this preliminary work is finished---we have had help with it from Mr.~\scn{Kummer} and Mr.~\scn{Rosenhain}, who are here at present---the manuscripts are to be distributed for detailed examination among those friends of the departed who have offered to undertake it. The preliminary sorting has shown that very little is quite ready for print. Most of what we have consists of several treatments of the same or closely related subjects, plainly dating from very different times, though there are no dates in the manuscripts. We will have to examine and compare these versions with the greatest care to find out which of the earlier ones the later ones have made superfluous, or what should be taken from the earlier versions and inserted where it belongs in the later ones, so that nothing essential of what the great and tireless researcher created is lost to science. The papers suitable for publication will be printed in this journal, where, with the exception of the two works published separately, ``\emph{Fundamenta nova \DWPage{II}{222}theoriae functionum ellipticarum}'' and ``\emph{Canon arithmeticus}'', almost all of \scn{Jacobi}'s work first appeared. They are to be collected later, as he himself had already begun to do by publishing the first volume of his works (Berlin: G.~Reimer, 1846).

In addition to publishing the papers \scn{Jacobi} wrote himself, his friends intend to make public the most important of the university lectures he gave in Königsberg and here. Everyone who takes an interest in the progress of the mathematical sciences knows the influence \scn{Jacobi} exerted in his calling as a university teacher as well---a calling he always pursued with particular love and the rarest success---on the great advances that mathematical studies have made in our German homeland over the past quarter century. If knowledge of higher analysis is now more widely spread among us than ever before, if numerous younger mathematicians are extending and enriching the science in the most varied directions, we owe more to him than to anyone else for this welcome development. Almost all were his students; rarely did a budding talent escape his notice, and once he had recognized it, none went without his helpful advice or his encouraging interest.

Death brought so successful a teaching career to so early an end. To preserve at least the continuing influence that the printed word can have in the absence of the living, spoken word, the friends of the departed will publish exact reproductions of his most important lectures. They are convinced that they can put no more effective means of education into the hands of students of the science than the lectures of a creative mind who made it his particular task, in every difficult investigation, to initiate his listeners into the train of thought that leads to discovery. Since \scn{Jacobi} always lectured entirely extemporaneously and without using a written draft, his papers contain nothing in his own hand that bears on his lectures, apart from a few brief notes. What they do contain, however, are very accurate lecture notes on his most significant lectures, taken by several of his most outstanding listeners. He had carefully collected these for years, partly to make it easier for himself to prepare his lectures later on, partly to use them in \DWPage{II}{223}writing the textbooks he meant to publish. With these lecture notes and others of equal accuracy that have been made available to them for this purpose, \scn{Jacobi}'s friends will be able to reproduce his most important lectures with great fidelity. Among these lectures, which will appear in separate volumes, we can for now name the following: 1\textsuperscript{o}.~those on the theory of elliptic functions, 2\textsuperscript{o}.~on cyclotomy and its applications to the theory of numbers, 3\textsuperscript{o}.~on analytical mechanics, and finally 4\textsuperscript{o}.~on the general theory of curves and surfaces. For some other, shorter lectures, it remains to be decided whether they will be printed.

\medskip
\noindent\hspace*{2em}Berlin, August~1851.

\DWRule

\DWItemTitle{22_jacobi_memorial}{XXII}{225}{Memorial address on Carl Gustav Jacob Jacobi.}{By G.~Lejeune Dirichlet.\\ Abhandlungen der Königlich Preussischen Akademie der Wissenschaften, 1852, pp.~1--27.}{Memorial address on C. G. J. Jacobi}

\begin{center}
\DWPage{II}{227}{\small [Given in the Academy of Sciences on July~1, 1852\footnotemark.]\par}
\end{center}
\footnotetext{The notice about it in the report of the Academy for 1852 says on p.~433: ``Mr.~Dirichlet then gave a memorial address on the late member of the Academy, the mathematician Jacobi.''\Sig{K.}}
\DWRule[0.18\linewidth]

As I undertake to describe the scientific achievements of the greatest mathematician to have belonged to our body as a resident member since \scn{Lagrange}, I see clearly before me the difficulty of doing justice to the full significance of this man's creations. He reached with a strong hand into almost every branch of a science that had grown beyond measure through two thousand years of work; wherever he turned his creative mind, he brought important, often deeply hidden truths to light; and by introducing new fundamental ideas into the science he raised mathematical speculation to a higher level in more than one direction. Only the conviction that such services to the science and to those who cultivate it call for the fulfillment of a duty of gratitude can silence the misgivings that come from knowing how unequal I am to the task: for on whom could that duty rest more than on me, who, like all my fellow mathematicians, have been helped so greatly by \scn{Jacobi}'s scientific work, and have learned no less from my many years of such close association with the great investigator.~---

\scn{Carl Gustav Jacob Jacobi} was born on December~10, 1804, in Potsdam, where his father was a prosperous merchant. He received his first instruction in the ancient languages and the elements of mathematics from his mother's brother, Mr.~\scn{Lehmann}, who had less to teach the lively boy than to guide him. Under his discerning guidance the boy made such rapid progress that he was admitted to the second class of the Potsdam Gymnasium before he was twelve and to the first after just \DWPage{II}{228}half a year. He stayed in that class for four full years, since he could hardly enter the university before he had turned sixteen. The mathematics lessons, which were treated entirely as a matter of memorization, held no appeal for the young pupil in the top class. His relations with his teacher were accordingly strained for a long time, but they improved in the end: the teacher had the good sense to let his unusual pupil be and allow him to work on \scn{Euler}'s ``\emph{Introductio}'' while the others recited elementary propositions they had learned with difficulty. An attempt \scn{Jacobi} made about this time to solve equations of the fifth degree, which he later mentioned in one of his papers, shows how far his mind had already developed.

More than one of those who later made a great name for themselves first tried their powers on this problem, and it is easy indeed to see what appeal this particular problem must have had for an awakening talent as long as it had not yet been proved impossible. To the fame that so many fruitless efforts had given the inquiry was added the special circumstance that the problem belonged to a field just beyond the elements and so seemed accessible without much prior knowledge.

At the university here, \scn{Jacobi} divided his time among philosophy, philology, and mathematics. By taking part in the exercises of the philological seminar, he drew the attention of our colleague \scn{Böckh}, the head of the institute, who took a great liking to the young man for his sharp and distinctive mind and singled him out for particular kindness.

He seems to have attended few lectures in mathematics, since the lectures at the university here were then too elementary to offer much to \scn{Jacobi}, who was already familiar with some of the principal works of \scn{Euler} and \scn{Lagrange}. All the more eagerly he explored the mathematical literature, seeking especially to gain a general view of the great scientific treasures in the collections of the academies. It was not in \scn{Jacobi}'s nature merely to gather knowledge: he felt the need to become \DWPage{II}{229}complete master of whatever he took up. After about two years at the university he saw that he had to make a decision and give up either philology or mathematics. Since the choice he made had such important consequences, both for him and for the science to which he devoted himself exclusively from then on, one will be glad to hear from him what determined it. He writes of it to the uncle already mentioned: ``By giving some time after all to the serious study of philology, I managed to catch at least a glimpse of the inner glory of ancient Greek life, so that at least I could not give up exploring it further without a struggle. For I have to give it up entirely for now. The enormous colossus that the works of men like \scn{Euler}, \scn{Lagrange}, and \scn{Laplace} have called into being demands the most enormous power and effort of thought, if you want to get inside its nature and not just rummage around on the outside. The urge to become its master, so that you need not fear at every moment that it will crush you, drives you on and gives you no rest until you stand on top and can see the whole work. Only then can you really work in peace on perfecting its individual parts and carry the whole great work forward as far as your powers allow, once you have grasped its spirit.''

For his doctoral dissertation \scn{Jacobi} chose a subject that had already been treated many times, the decomposition of algebraic fractions. He first proves some remarkable formulas that \scn{Lagrange} had given without proof in the Memoirs of our Academy, then goes on to a new kind of decomposition which, unlike the only kind considered until then, is not completely determined. He closes the paper with investigations into the transformation of series, in which one can already discern a new principle that he used more than once in later work.

Immediately after receiving his doctorate, \scn{Jacobi} completed his habilitation at the university and gave a course of lectures on the theory of curved surfaces and curves in space. According to one of his listeners at the time, his gift for teaching must already have been highly developed on this first appearance, and he must have known how to treat his subject with great clarity and in a way that greatly stimulated his listeners. The twenty-one-year-old \DWPage{II}{230}lecturer also showed a very early maturity of judgment in this: unmoved by the discredit a great authority had brought on the method of infinitesimals at the time, he followed this very method in his exposition and succeeded admirably in persuading his listeners that the suspect method differs from the rigorous method of the ancients only in its abridged form, but that it is precisely this form that makes it indispensable in all the more complicated questions.

The attention \scn{Jacobi} was beginning to attract led the highest educational authority to ask him to continue teaching in Königsberg, for the time being as a Privatdozent, since the newly vacant chair of mathematics there offered better prospects of advancement than Berlin did.

When \scn{Jacobi} moved to Königsberg, it was an important event for him to meet the great astronomer \scn{Bessel} in person and for the first time to see at close quarters a genius in a field so closely related to his own. Seeing the burning zeal of this extraordinary man day after day exerted a most powerful influence even on him, though he had been used from his earliest youth to demanding the greatest exertions of himself. He often spoke of that influence with gratitude in later years.

It was fortunate for \scn{Jacobi}'s career as an author that it began just when the mathematical journal was founded through whose publication our colleague \scn{Crelle} earned such great and lasting credit, not only for spreading the study of the science but also for enlivening it. \scn{Jacobi} was among the journal's earliest contributors and remained loyal to it until his death. Apart from the two separately published works ``\emph{Fundamenta nova theoriae functionum ellipticarum}'' and ``\emph{Canon arithmeticus}'', almost all his other work first appeared in Crelle's journal.

\scn{Jacobi}'s first papers already show him to be a fully accomplished mathematician, whether he looks at familiar theories from a new point of view and simplifies them substantially, as in the papers ``über \scn{Gauss}' neue Methode zur genäherten Bestimmung der Integrale'' [On Gauss's new method for the approximate evaluation of integrals] and ``über die \scn{Pfaff}'sche Methode für die Integration der partiellen Differentialgleichungen'' [On Pfaff's method of integrating partial differential equations], or takes up unsolved problems and reaches new \DWPage{II}{231}results. Of the latter kind I would mention two in particular: a paper of a few pages in which he makes known a previously unknown fundamental property of the remarkable function that \scn{Legendre} first introduced into the science and that has played so large a part in all later general investigations of attraction; and another, ``über die cubischen Reste'' [On cubic residues]. This second paper contains, to be sure, only theorems without proofs, but they are of such a kind that they cannot be the result of induction. They leave no doubt that \scn{Jacobi} must already have had new and fruitful principles at his command in the field that \scn{Gauss} had opened to mathematical speculation a quarter of a century earlier, and that belongs as much to higher algebra as to the theory of numbers. This is confirmed by a later publication in which he expressly says that he had already communicated these principles to \scn{Gauss} by letter at the time.

At the time, \scn{Jacobi} was drawn away from pursuing that subject by another undertaking, his investigations into elliptic functions, which were soon to bring him such renown and give him a place among the foremost mathematicians of the day.

For a long time fortune seemed not to favor the young mathematician in the theory of elliptic functions, though he had already tried his hand successfully in so many directions. One day a friend found him in a noticeably bad mood, asked him why, and got this answer: ``You see me just about to send this book (\scn{Legendre}'s \emph{Exercices etc.}) back to the library. I've had decidedly bad luck with it. When I've studied a major work before, it has always stirred me to thoughts of my own, and I've always come away with something for myself. This time I've come away quite empty-handed, without being inspired to so much as the slightest idea.''

If his own thoughts were a little long in coming this time, they came all the more abundantly afterward, so abundantly that, together with the thoughts \scn{Abel} was having at the same time, they led to an unexpected enlargement and a complete transformation of one of the most important branches of analysis.

Since the advance here came at the same time from two different \DWPage{II}{232}sides, I must mention \scn{Abel}'s work at the time alongside \scn{Jacobi}'s investigations. Independent of one another at first, their discoveries later interlock so closely that an account of either would hardly be intelligible without taking the other into account.

The theory of elliptic functions, with which the names of \scn{Abel} and \scn{Jacobi} are forever linked, goes back no further in its beginnings than the first half of the last century. An Italian mathematician of unusual keenness of mind, Count \scn{Fagnano} of the Papal States, made the remarkable discovery that the integral expressing an arc of the curve that occupied mathematicians so much at the time under the name of the lemniscate has properties like those of the simpler integral that represents an arc of a circle. For example, the limits of two such integrals, one of which has twice the value of the other, are related in a simple algebraic way, so that an arc of the lemniscate, though a transcendental function of a higher kind, can, like an arc of a circle, be doubled or halved by geometric construction\footnote{\scn{Fagnano}'s theorem is in the Giornale de'Letterati d'Italia, tomo 29 Anno 1718.\Sig{F.}}. A few years later \scn{Euler} found the true source of these and other similar properties in a theorem that ranks among the finest additions the science owes to this great investigator. According to \scn{Euler}'s theorem, a certain integral, more general than the one \scn{Fagnano} considered and called in our present terminology an elliptic integral of the first kind, depends on its limit in such a way that two such integrals with arbitrary limits can always be combined into a third whose limit is a simple algebraic combination of theirs, just as the sine of an arc made up of two parts can be formed algebraically from the sines of its parts. But the elliptic integral is more general than the one that expresses an arc of a circle. In its simplest form it depends not just on its limit, as the latter does, but also on another quantity that enters the function, the so-called modulus. \scn{Euler}'s theorem gave only relations between integrals with the same modulus. The first example of a connection between integrals differing in their moduli was provided by \DWPage{II}{233}a later discovery made by \scn{Landen} and, in a somewhat different form, by \scn{Lagrange}: a simple algebraic substitution can transform an elliptic integral into another of the same kind.

It is \scn{Legendre}'s lasting glory to have recognized in the discoveries just mentioned the seeds of an important branch of analysis, and to have spent half a lifetime building on those foundations a theory in its own right, embracing all integrals whose only irrationality is a square root under which the variable occurs to at most the fourth degree. \scn{Euler} had already noticed what modifications would let his theorem be extended to such integrals. Starting from the happy idea of reducing them all to fixed canonical forms, \scn{Legendre} reached the insight, which proved so important for the development of the theory, that they fall into three essentially different kinds. He then studied each kind carefully and discovered many of their most important properties, among which those of the third kind in particular lay deeply hidden and were exceedingly hard to get at. Only by the most unremitting perseverance, which kept the great mathematician returning to the subject, did he overcome difficulties that, with the means at his disposal, must have seemed scarcely surmountable.

The theory as \scn{Abel} and \scn{Jacobi} found it presented several highly puzzling phenomena that the principles then known were not enough to explain. To mention just one of them, it had been found that the degree of the equation formed with the help of \scn{Euler}'s theorem, on whose solution the division of the elliptic integral depends, is equal not to the number of parts, as in the analogous problem of the division of the circle, but to the square of that number. The meaning of the real roots, which were as many as the parts, was easy to see, whereas the more numerous imaginary roots must have seemed quite inexplicable. But before \scn{Abel} and \scn{Jacobi} no one was aware that a secret lay hidden here. It was left to them to be the first to wonder at this and similar phenomena, and in mathematics, as in other fields, that is often half a discovery already.

\leavevmode \DWPage{II}{234}Although the transformation of the theory of elliptic functions that we owe to \scn{Abel} and \scn{Jacobi} grew out of several ideas that supported one another, two of them seem to deserve the greatest weight, because they run through every part of the new theory. Earlier workers on the subject had viewed the elliptic integral of the first kind as a function of its limit. \scn{Abel} and \scn{Jacobi}, independently of one another, though the former a few months earlier, saw the need to reverse this point of view and treat the limit, together with two simple quantities that depend on it and are as inseparable from it as the sine is from the cosine, as functions of the integral. This was just how the most important properties of the transcendental functions associated with the circle had been discovered earlier, by treating the sine and cosine as functions of the arc rather than the arc as a function of them.

A second idea common to \scn{Abel} and \scn{Jacobi}, that of introducing imaginary quantities into the theory, was of still greater significance, and \scn{Jacobi} often repeated later that the introduction of imaginary quantities alone had solved all the riddles of the earlier theory. If it were not so familiar an experience that what lies closest to hand almost always presents itself last, one would find it surprising that this idea escaped \scn{Euler}. It was one of his earliest and finest achievements to treat the circular functions as exponentials with imaginary exponents and so simplify and extend their theory to such a degree that almost the whole field of analysis was substantially transformed.

When \scn{Abel} and \scn{Jacobi} introduced imaginary quantities into the functions just mentioned, which are formed by inversion from the elliptic integral of the first kind and which alone are called elliptic functions in our present terminology, they recognized that these functions partake of the nature both of circular functions and of exponential quantities. Whereas the former repeat only at real increments of the argument and the latter only at imaginary ones, elliptic functions combine both kinds of periodicity.

With these fundamental ideas to set them on new \DWPage{II}{235}ground, \scn{Abel} and \scn{Jacobi} directed their investigations toward two different parts of the theory. \scn{Abel} turned to the problems of multiplication and division of elliptic integrals. By using the principle of the double period to penetrate deeply into the nature of the roots of the equation on which division depends, he came to the wholly unexpected discovery that the general division of an elliptic integral with an arbitrary limit can always be carried out algebraically, that is, by extracting roots alone, once the special division of the so-called complete integrals is assumed to have been carried out. This special division seems possible only for particular moduli, the simplest of which is the one that corresponds to the lemniscate. In solving the problem for this case, he showed that the division of the whole lemniscate is entirely analogous to the division of the circle and can be carried out by geometric construction in the same cases in which the circle admits such a division, according to the beautiful theory \scn{Gauss} had given twenty-five years earlier.

A historical curiosity worth mentioning attaches to this last work of \scn{Abel}'s. In the introduction to the last section of the ``\emph{Disquisitiones arithmeticae}'', which is devoted to cyclotomy, \scn{Gauss} had remarked in passing that the same principle on which his cyclotomy rests can also be applied to the division of the lemniscate. And indeed \scn{Gauss}'s principle, that the roots of the equation to be solved should be arranged in a cycle so that each depends on the preceding one in the same way, is essential to \scn{Abel}'s paper on the division of the lemniscate. But while long-known properties of the trigonometric functions sufficed in cyclotomy to arrange the roots according to \scn{Gauss}'s principle, a similar arrangement in the case of the lemniscate, or even the recognition that one was possible, required an insight into the nature of the roots that only the principle of double periodicity could give. The remark just mentioned has thus become, through \scn{Abel}'s paper, incontrovertible evidence that \scn{Gauss}, far ahead of his time, had recognized the principle of the double period as early as the beginning of the century. It was only through \scn{Abel}'s later work, however, that this evidence became \DWPage{II}{236}intelligible, and so it does not detract from his or \scn{Jacobi}'s claim to the discovery.

Besides the results already mentioned concerning division, \scn{Abel}'s investigations led to another, no less important discovery. In the formulas by which he had represented the elliptic functions of a multiple of the argument in terms of the functions of the argument itself, he let the multiplier go to infinity. He found remarkable expressions for the elliptic functions in the form of infinite series as well as quotients of infinite products, a discovery perhaps of even greater significance for analysis than \scn{Abel}'s proof that the division equations can be solved algebraically.

At the same time that \scn{Abel} was carrying out these beautiful investigations, \scn{Jacobi} was working no less successfully in another part of the same field. The substitution mentioned above, by which an elliptic integral is changed into an integral of the same form, had until then been the only one of its kind. It is true that not long before \scn{Jacobi} turned to this subject, \scn{Legendre} had found a second transformation of elliptic integrals, with which he thought the subject was closed. But this second transformation was not yet known in Germany, and so it took a rare keenness of mind to conclude from \emph{one} visible link that there was an endless chain, and just as much daring to set oneself the task of finding out what that chain was like.

A happy induction, in which a subtle and entirely new idea played an essential part, led \scn{Jacobi} to conjecture that for every degree there are rational functions that can transform an elliptic integral into one of the same form. The idea was to look at transformation and multiplication from a common point of view and to treat the latter as a special case of the former. The conjecture was confirmed at once: at each degree there were enough arbitrary coefficients at his disposal to satisfy all the conditions that had to be met if the transformed integral was to agree in form with the original. But though so simple a consideration could scarcely leave \DWPage{II}{237}any doubt that the thing was possible, there was still a long step to take before he could see the inner analytic nature of the fractional expressions suited to the transformation. I cannot describe here what kind of difficulties had to be overcome or the ingenious considerations by which \scn{Jacobi} overcame them, any more than I can list all the important consequences of the complete solution of the problem. I will mention only the remarkable result of this investigation: that multiplication can always be composed of two transformations.

As \scn{Abel} and \scn{Jacobi} were thus perfecting the theory in two different directions at the same time, it seemed as though fate meant to divide equally between the young rivals the credit for the advance that was to be made. For the way each soon carried the other's discovery further left no doubt that either one, had the other not got ahead of him in part of the work, would have made the whole advance on his own.

In his investigations \scn{Jacobi} had started from the assumption that in the transformation the original variable could be expressed rationally in terms of the new one. \scn{Abel} treated the problem on the broader assumption that some algebraic equation holds between the two, and found that the problem so generalized can always be reduced to the case that \scn{Jacobi} had treated so completely.

\scn{Jacobi} was no less successful when he took up \scn{Abel}'s theory of general division. The way \scn{Abel} had solved the problem did show that the roots could always be expressed algebraically, but actually representing them required forming certain symmetric combinations of the roots, which could be done only case by case. From a new principle, which I will speak of more fully in a moment, \scn{Jacobi} derived final expressions for the roots, valid for every degree and formed directly from the data of the problem. These expressions had the further advantage over \scn{Abel}'s of being simpler in form. When \scn{Jacobi} announced the result of this work in a short note, he hoped that his improvement of the solution to the division problem would astonish \scn{Abel}, but this \DWPage{II}{238}hope went unfulfilled.~---\scn{Abel} had just died, scarcely twenty-seven years old, less than two years after the publication of his first work on elliptic functions. So early did death put an end to the brilliant career of this profound and wide-ranging mind.

\scn{Jacobi}'s further investigations into the elliptic transcendental functions, like the one just mentioned, grew out of an idea that, for the consequences it had, perhaps deserves first place among his conceptions. It was the idea of introducing into analysis, as transcendental functions in their own right, the infinite products whose quotients \scn{Abel} had used to express the elliptic functions. Once he had managed to represent these products as series---they are all, it should be said, of the same nature and can be viewed as special cases of \emph{one} transcendental function---he recognized a function that had already presented itself to French mathematicians in their investigations in mathematical physics. It had attracted little attention there, and only one of its properties had been noticed. \scn{Jacobi} examined it closely, investigated its analytic nature, and then introduced it into the theory of integrals of the second and third kinds. This not only revealed the inner connection between properties of these integrals that had been known in isolation, but also led to the important discovery that integrals of the third kind, which depend on three elements, can be expressed by means of the new transcendental function, which contains only two.

In the later exposition of the whole theory, as \scn{Jacobi} used to give it in his lectures, the study of the function just mentioned is the starting point. The whole subject gains a surprising degree of simplicity and clarity from this, and the reversal is also remarkable for having served as a model for other investigations to be mentioned later.

If one considers that the new function now governs the whole field of elliptic transcendental functions, that \scn{Jacobi} derived important theorems of higher arithmetic from its properties, and that it plays an essential part in many applications---of which I will mention here only the representation of rotational motion by means of this transcendental function, one of \scn{Jacobi}'s last and finest works---one will have to give this function the place immediately after the elementary transcendental functions that have long been part of \DWPage{II}{239}the science. Strangely enough, so important a function still has no other name than that of the transcendental function $\varTheta$, after the symbol with which it happens first to appear in \scn{Jacobi}'s work. Mathematicians would only be fulfilling a duty of gratitude if they agreed to give it \scn{Jacobi}'s name, in honor of the memory of the man whose finest discoveries include being the first to recognize the inner nature and great significance of this transcendental function.

\scn{Abel}'s work mentioned above is not this outstanding mathematician's only achievement of the first rank; it is not even his most significant. He set down his greatest discovery in a theorem that bears his name and has all the stamp of his extraordinary mind, whose distinguishing trait was to treat the questions of the science in their fullest generality.

The theorem of \scn{Euler}'s already mentioned---I am speaking here of it as a principle, not of the consequences drawn from it, which were reaching farther every day---then marked, in the field to which it belongs, the limit of the science, which \scn{Euler} himself, \scn{Lagrange}, and other predecessors of \scn{Abel}'s had tried in vain to pass. What admiration, then, must have greeted a discovery that embraced the integrals of all algebraic functions and revealed their fundamental property.

\scn{Legendre} calls \scn{Abel}'s theorem a \emph{monumentum aere perennius} [a monument more lasting than bronze], and \scn{Jacobi} described the same theorem, ``expressing as it does in simple form and without any apparatus of calculation the deepest and most comprehensive mathematical thought, as the greatest mathematical discovery of our time, although only a great work still to come, perhaps far in the future, could show its full significance''.

That work has already begun, and \scn{Jacobi} himself has played the largest part in it.

The obvious attempt to introduce the inverse functions of the \scn{Abel}ian integrals into analysis in the same way that had worked so well for the elliptic integrals soon proved impossible and led to an irreconcilable contradiction. For \scn{Jacobi} \DWPage{II}{240}saw at once that these inverse functions would have to have four or more periods, whereas an analytic function, if like the elliptic and circular functions it is to be single-valued and continuous wherever it does not become infinite, admits only two periods. So another, hidden idea was needed here if \scn{Abel}'s theorem was not to remain barren, if it was to become the basis of a great analytic theory.

After considering the subject from every side for several years, \scn{Jacobi} finally found the solution to the riddle: four or more integrals have to be considered together here, and from them, by inversion, two or more functions of as many arguments have to be formed. He announced this feat of divination in a ten-page paper, which was followed two years later by a more extensive one, in which the analytic nature of these inverse functions appeared in the clearest light.

Although the representation of these functions found later is the work not of \scn{Jacobi} but of two younger mathematicians of unusual talent, I must still mention this important advance here, since \scn{Jacobi}'s influence is unmistakable in it. Both \scn{Göpel} and \scn{Rosenhain}, taking as their model \scn{Jacobi}'s second treatment of the theory of elliptic functions mentioned above, based their beautiful work on the study of infinite series whose rule of formation is more general, but of the same kind as the rule for the series that expresses \scn{Jacobi}'s function.

Although in the account I have just given of \scn{Jacobi}'s discoveries in the field of elliptic and \scn{Abel}ian transcendental functions I have confined myself to the essentials, it has still grown so long that I must bring together in a brief survey those of \scn{Jacobi}'s achievements still to be mentioned, and must leave out many papers that deal only with individual questions and have refined the details of the science.

I have already spoken of \scn{Jacobi}'s investigations into cyclotomy and its applications to higher arithmetic as among his earliest work. In these investigations, which he based on the form that \scn{Lagrange} later gave to \scn{Gauss}'s original \DWPage{II}{241}solution of binomial equations, some of his results coincided with those of the great mathematician \scn{Cauchy}, who was engaged in similar research at the same time and mentioned the coincidence when he published a summary of his work during \scn{Jacobi}'s first stay in Paris.

There is a beautiful theorem derived from cyclotomy, which \scn{Cauchy} had also found: every prime that leaves a remainder of one when divided by a given prime or by four times that prime, on being raised to a certain power whose exponent depends only on the given prime, is represented by the so-called principal quadratic form whose determinant is the negative of the given prime. From this theorem \scn{Jacobi} drew the conjecture that this exponent must agree with the number of distinct quadratic forms corresponding to that determinant. Since the conjecture was confirmed in all the numerical examples, he had no hesitation in publishing the observation in a short note. I think I should mention here, on the strength of what \scn{Jacobi} told me, the previously unknown origin of this result as a remarkable example of perceptive induction, although it seems that a rigorous proof cannot be based on cyclotomy but requires essentially different principles, drawn from integral calculus and the theory of series, that were introduced into the science only later.

\scn{Gauss}'s second paper on biquadratic residues, which appeared in 1832, marked an epoch both for the profound idea of treating complex integers in higher arithmetic just like real ones and for the law of reciprocity it laid down, which holds between two complex primes in the theory of biquadratic residues. It prompted \scn{Jacobi} to take up his earlier investigations again, and from cyclotomy he succeeded in deriving with great simplicity the beautiful theorem of \scn{Gauss}'s just mentioned and a similar one concerning cubic residues.

Although \scn{Jacobi} wrote out in full in the years 1836--39 the investigations just mentioned and others connected with them, which I cannot even sketch, he never \DWPage{II}{242}got as far as publishing them. His hesitation came from a wish to extend some of his results, for which, occupied as he was with so much other work, he never found the leisure he needed. Some German mathematicians did, however, come to know part of his research, notably the proofs of the laws of reciprocity just mentioned, from notes taken at the lectures he gave in Königsberg in the winter of 1836--37 on cyclotomy and its application to the theory of numbers.

\scn{Jacobi} discovered another exceptionally rich source for higher arithmetic in the theory of elliptic functions, from which he derived beautiful theorems on the number of decompositions of a number into 2, 4, 6, and 8 squares, as well as others on numbers represented by several quadratic forms at once. These important additions to the science are one fruit of the introduction, already mentioned, of \scn{Jacobi}'s function into the theory of elliptic transcendental functions.

\scn{Jacobi} worked repeatedly on reducing and evaluating double and multiple integrals. I would mention in particular the simple method by which he reduces the problem of finding the surface area of an ellipsoid with unequal axes to elliptic integrals of the first and second kinds. This is a reduction that \scn{Legendre}, in one of his finest achievements, had managed only with the help of deeply hidden properties of integrals of the third kind. In another paper on this subject \scn{Jacobi} extended \scn{Euler}'s addition theorem to double integrals and soon afterward saw how \scn{Abel}'s theorem could be extended in a similar way.

Only part of \scn{Jacobi}'s work on this chapter of integral calculus has been published. A large paper on the attraction of ellipsoids, although nearly finished for a long time, has so far remained unpublished and is known only from a few occasional notes. In working on this problem he also came upon the beautiful theorem found at about the same time by \scn{Poisson}, according to which the attraction exerted on an exterior point by an infinitely thin shell bounded by two concentric, similar, and similarly situated ellipsoidal surfaces can be expressed without \DWPage{II}{243}an integral sign. \scn{Jacobi} never mentioned this publicly, though he could have called on the testimony of several mathematicians to whom he had communicated the theorem before the first announcement of \scn{Poisson}'s paper appeared.

Another piece of work by \scn{Jacobi} is connected with the investigations just discussed and cannot be left unmentioned here because of its surprising result. As is well known, \scn{Maclaurin} was the first to show that a homogeneous fluid mass can rotate uniformly about a fixed axis while keeping its outward shape if that shape is an ellipsoid of revolution. This beautiful result was later completed by d'\scn{Alembert} and \scn{Laplace}, who showed that for each value of the angular velocity below a certain limit there are two and only two such ellipsoids. \scn{Lagrange} seems to have been the first to think it possible that an ellipsoid with unequal axes could also meet the conditions for the shape to persist; at least, this great mathematician, in treating the question in his analytical mechanics, starts from formulas that hold for an arbitrary ellipsoid. He thus arrives at two equations that have to be satisfied, in which the two equatorial axes enter symmetrically. From this symmetry he concludes that the axes must be equal, whereas it follows only that they \emph{can} be equal, in which case the two equations become one and coincide with the equation first stated by \scn{Maclaurin} and discussed by d'\scn{Alembert} and \scn{Laplace}.

The author of a well-known textbook, who followed \scn{Lagrange} in his treatment of this subject and accompanied the hasty conclusion just mentioned with the word ``necessarily'', was the first to arouse \scn{Jacobi}'s suspicion. A closer look at those two equations soon showed him, to his great surprise and surely to that of all mathematicians, that an ellipsoid with unequal axes can also satisfy the conditions of equilibrium.

It was because his investigations of the attraction of ellipsoids led \scn{Jacobi} to study surfaces of the second degree that we know several interesting properties of these surfaces and a most elegant way of generating them. The limits set for me force me to leave it at this hint and to mention \scn{Jacobi}'s other papers on geometry only by \DWPage{II}{244}subject. I therefore name only his paper on a problem of elementary geometry that before him had been treated only in special cases and whose complete solution he derives from the theory of elliptic transcendental functions; his investigations into the number of bitangents of algebraic curves; and a few shorter papers in which he proves theorems on the curvature of surfaces and on shortest lines with great simplicity by purely synthetic means.

Among \scn{Jacobi}'s most important investigations are those in analytical mechanics. \scn{Hamilton} had made the interesting discovery that integrating the differential equations of mechanics can always be reduced to solving two simultaneous partial differential equations. But however remarkable this discovery must have seemed, it remained entirely barren until \scn{Jacobi} freed it of an unnecessary complication by showing that the solution sought need satisfy only one of the two partial differential equations. Using the theory thus simplified, to mention only one of its many applications, he took up the still unsolved problem of finding the geodesic line on an ellipsoid with unequal axes. With the help of an analytic instrument that had already proved very effective in his hands and is now generally known as elliptic coordinates, he succeeded in integrating the partial differential equation and so in representing the equation of the geodesic line in the form of a relation between two \scn{Abel}ian integrals. This discovery of \scn{Jacobi}'s became the foundation of one of the finest chapters of higher geometry, which German, French, and English mathematicians have vied with one another in developing.

The connection just mentioned between a system of ordinary differential equations and \emph{one} partial differential equation led him back, when he looked at it in reverse order, to the theory of partial differential equations, which he had already taken up in one of his earliest papers on \scn{Pfaff}'s method. He now found that of the whole series of systems \scn{Pfaff} requires one to integrate in succession, treating the first makes all the rest unnecessary, so that the very first step of the earlier method already takes one all the way to the goal.

\leavevmode \DWPage{II}{245}The improvement that the calculus of variations owes to \scn{Jacobi} is of a similar kind. Although the vanishing of the first variation is \emph{necessary} for a maximum or minimum to exist, this condition alone is not \emph{sufficient}; only the nature of the second variation decides whether there is a maximum, a minimum, or neither. In the theory as \scn{Jacobi} found it, after carrying out the integrations that the vanishing of the first variation required, one had to carry out further integrations to discuss the second variation. \scn{Jacobi} showed that the first integrations already contain the second, so that here too the complete solution of the problem is in hand as soon as the first step is finished.

If the tendency of modern analysis, more and more plainly, is to put thoughts in the place of calculation, there are still certain fields in which calculation keeps its rights. \scn{Jacobi}, who did so much to advance that tendency, accomplished admirable things in these fields too, thanks to his mastery of technique. Among these achievements are his papers on the transformation of homogeneous functions of the second degree, on elimination, on the simultaneous values that satisfy a number of algebraic equations, on the reversion of series, and on the theory of determinants. In this last chapter we owe to him a fully developed theory of the expressions he called functional determinants. By carrying the analogy between these expressions and derivatives a long way, he reached a general principle that he called the principle of the last multiplier. In almost all problems of integration that arise in applications, it gives a way to carry out the last integration by specifying \emph{a priori} the integrating factor needed for it.

The influence \scn{Jacobi} had on the progress of the science would be only partly apparent if I did not speak of his work as a public teacher. It was not his business to hand down again what was already settled and had been handed down to him; his lectures all ranged outside the territory of the textbooks and covered only those parts of the science in which he himself had done original work. With him that meant they offered the richest variety. What marked his lectures was not the kind of distinctness \DWPage{II}{246}that poor minds often have too, but a clarity of a higher order. Above all, he tried to set out the guiding thoughts that underlie each theory, and by removing whatever bore the appearance of contrivance, he let the solution of the problems unfold so naturally before his listeners that they could begin to hope to create something of the same kind themselves. Given the way he knew how to handle the most difficult subjects, he could rightly encourage his listeners by assuring them that in his lectures they would have only quite simple thoughts to make their own.

The success of an approach to teaching as unusual as the one I have just described, which only a creative mind has at its command, was truly extraordinary. If knowledge of the methods of analysis is now more widely spread in Germany than at any earlier time, if numerous younger mathematicians are extending and enriching the science in every direction, \scn{Jacobi} has had the largest share in so welcome a development. Almost all of them were his students. Rarely did a budding talent escape his attention, and not one, once he had recognized it, lacked his helpful advice and encouraging interest.

I have just tried to portray \scn{Jacobi} as a discoverer and in his work as a teacher. If I now venture to describe him as he appeared outside the world of science to those who stand apart from the mathematical sciences, I must say that the most characteristic thing about him was that he lived wholly in the world of thought. Thinking, which for most people, even distinguished ones, takes a special effort to set in motion, had become habitual in him and, as it were, second nature. Once something in life or in science had caught his attention, he did not rest until he had worked it into thoughts of his own. This unbroken activity of mind was united in him with so rare a memory that he could at once call to mind and make use of everything he had ever worked on.

The inexhaustible store of knowledge and thoughts of his own that was at \scn{Jacobi}'s command at any moment, a rare suppleness of mind that let him adapt to any age and any level of understanding, \DWPage{II}{247}and a peculiarly humorous way of putting things that brought them sharply into focus gave the great mathematician an unusual distinction in company as well, made all the greater by his readiness to take up scientific questions on the spot. That readiness came from the very core of his nature, which found its real satisfaction in overcoming difficulties. So there was a very special attraction for him in making scientific results intelligible by simple considerations even to people who lacked what seemed to be the indispensable background. Only he had to be sure, before making the attempt, that the people he was talking to took a real interest in the matter. But where he thought he detected thoughtless curiosity, or heard definite opinions complacently pronounced by people who had never put themselves through the hard work of thinking for themselves, he lost patience and usually ended the conversation with an ironic, not infrequently sharply dismissive remark. He has often been reproached for showing himself too conscious of his intellectual strength on such occasions. But those who judged him that way might have changed their minds had they known the price at which he had earned the right to such an awareness. A letter from 1824, that is, from a time when \scn{Jacobi} was still wholly unknown and so could have had no interest at all in painting his intellectual struggles in exaggerated colors, contains the following passage, which I give here word for word as a remarkable contribution to the portrait of this extraordinary man. \scn{Jacobi} had just turned twenty at the time and had been occupied exclusively with mathematical studies for about a year.

``It is sour work I have done, and sour work I am in the middle of. It isn't diligence or memory that gets you there; here they are the lowliest servants of pure thought in motion. But stubborn, brain-splitting thought takes more strength than the most unremitting diligence. So if by constantly practicing this kind of thinking I have gained some strength in it, do not think it came easily to me, through some happy gift of nature, say. Sour, sour work I have to get through, and the anguish of thinking has often badly shaken my health. The awareness, \DWPage{II}{248}of course, of the strength I have gained is the finest reward for the work, and in turn gives me the courage to go on and not slacken. Thoughtless people, to whom that work and that awareness are therefore quite foreign too, try to stifle this consolation, though it is the only thing that can keep you from losing heart on the difficult path. They do it by making the awareness of being one's own free self---for only in the movement of thought is a person free and at home in themselves---hateful under the name of conceit or presumption. Anyone who carries the idea of a science within them cannot help judging things by the way the human mind reveals itself in them: by that great measure, then, many things must seem slight to them that others may find quite worthy of praise. So people have often charged me too with presumption, or rather, to put it the way they praised me most handsomely when they meant to find fault, they said I was proud in the face of everything low and humble only in the face of what is higher. But that infinite measure you apply to the world within and outside yourself keeps you from overestimating yourself in any way, since you always have in sight the infinite goal and your limited strength. I will always strive to hold to that pride and that humility, indeed to grow ever prouder and ever humbler.''

\scn{Jacobi} showed in the hardest circumstances of his life that it was no mere phrase when he said he judged things by how the human mind revealed itself in them. Whatever did not touch the world of thought he really did treat, if not with indifference, then with composure. This truly philosophical composure showed itself most admirably when he had the misfortune to lose all the wealth he had inherited from his father, a loss he might have felt all the more keenly because he had been married for ten years and had a large family to provide for. Anyone who saw him then, when he had hurried to give his mother advice and practical help after a similar loss of her own, could not detect the slightest change in his spirits. He spoke of scientific matters with the same interest as ever and complained only that the unexpected journey had torn him away from an investigation that was absorbing him at the time.

I have already spoken of how \scn{Jacobi}'s devotion to thought showed itself in his recognition of \scn{Abel}'s \DWPage{II}{249}great discovery. He showed a similar feeling for everything of intellectual distinction, and the saying of an ancient writer, that people really admire only what they think they could do themselves, does not apply to him. His appreciation embraced the whole range of intellectual life, and in his own science the more someone else's discovery differed in character from his own creations, the greater \scn{Jacobi}'s delight in it. In such a case it came naturally to him to reinforce his praise by admitting that he would never have had \emph{that} thought.

It remains only for me to fill out in a few words what I said above about the outward circumstances of \scn{Jacobi}'s life.

When he began making his investigations into elliptic functions known, he was still a Privatdozent. His discoveries aroused such admiration in all those qualified to judge such matters that he was at once promoted to extraordinary professor and soon afterward to ordinary professor.

Speaking of the reception that \scn{Abel}'s and \scn{Jacobi}'s discoveries found among all their fellow mathematicians---for the two names are inseparable here---I cannot fail to mention by name the man whose many years of research particularly qualified him to appreciate the unexpected advance in its full significance. \scn{Legendre} had so often reproached his contemporaries for their lack of interest, and not long before had expressed his regret that his favorite science, deserted by everyone else, had been brought to completion, as he thought, by him alone and only after forty years of work. Yet he greeted \scn{Abel}'s and \scn{Jacobi}'s discoveries, which carried the theory far beyond the limits that the very nature of the subject had seemed to set for him, with so warm, indeed so enthusiastic an appreciation that it is hard to say whom such appreciation honored more: the young mathematicians who received it at the outset of their careers, or the noble old master who, so near the end of his own, showed himself capable of such warmth of feeling.

It was no less honorable a distinction when, soon afterward, the Paris Academy, although it had opened no prize competition on the theory of elliptic functions, awarded one of its great mathematical prizes to \scn{Abel}'s and \scn{Jacobi}'s work as the \DWPage{II}{250}most important discovery of the time and divided it between \scn{Jacobi} and \scn{Abel}'s heirs.

I must confine myself here to mentioning the marks of recognition that attended \scn{Jacobi}'s entry into his scientific career. The limits set for me do not allow me to list all the distinctions that came to him in such abundance later as well, and that could not be left out of a full biography.

In 1829 \scn{Jacobi} published his ``\emph{Fundamenta nova theoriae functionum ellipticarum}'', which contains only part of his investigations on the subject. Soon afterward he made his first major journey abroad, going by way of Göttingen to meet \scn{Gauss} in person and then on to Paris, where he stayed for several months. Besides \scn{Legendre}, with whom he had long been in close correspondence and for whom he always retained a deep reverence, \scn{Fourier} and \scn{Poisson} were gathered there at the time, along with other distinguished mathematicians who outlived \scn{Jacobi}.

It was not until 1842 that \scn{Jacobi}, who had been married since 1831 to a woman of exceptional intellectual culture, made a second journey abroad, this time in his wife's company. What prompted the journey did him too much honor for me to leave it unmentioned. The enlightened statesman then at the head of the administration in the Province of Prussia thought it would be in the interest of science for \scn{Bessel} and \scn{Jacobi} for once to accept the invitation they had so often received to take part in the annual meeting of scholars held in England. He therefore asked the King to authorize payment of the costs of such a journey, a request His Majesty, with royal munificence, was pleased to grant.

Soon after his return from this journey, \scn{Jacobi} began to show the symptoms of a disease that was, unfortunately, incurable. He was in the gravest danger for a long time, and when it had at last been averted for the moment, his doctors declared that he needed an extended stay in a southern climate to regain his strength. This pronouncement from his doctors put \scn{Jacobi} in no small difficulty, but the difficulty did not last. No sooner had the circumstances been brought to the attention of His Majesty the King by our colleague \DWPage{II}{251}\scn{Alexander von Humboldt}, whose influential mediation is never lacking when the honor of science and the welfare of those who represent it are at stake, than another act of royal generosity set aside a considerable sum for a journey to Italy.

The mild climate of Rome, where \scn{Jacobi} spent the winter, did him so much good that those who saw him there, far from taking him for someone recovering from illness, could not help being astonished at his truly extraordinary activity. In his five months there he wrote, besides several shorter papers that appeared in a scientific journal in Rome itself, an important and very long paper intended for \scn{Crelle}'s journal. He also undertook to collate the Vatican manuscripts of \scn{Diophantus}, whose work he had been studying closely for some time.

On his return home he was transferred from Königsberg to Berlin, where the comparatively mild climate, at least, seemed less likely to endanger his health. He was not attached to the university here, and his only obligation was to give lectures as far as that was compatible with the rest that his health so badly needed. His output as an author during his stay here fell scarcely short of his best period in Königsberg, as the papers he wrote here in about six years attest: they fill two thick quarto volumes.

Early in 1851 he had an attack of influenza. But he recovered quickly and began working again with great zeal, so that his friends could let themselves hope that he would long be spared to them and to the science. Then on February 11 he suddenly fell ill again. His condition gave rise at once to the gravest fears, and when after a few days it became clear that he had smallpox, which took its most malignant form in a body already undermined by his old illness, all hope vanished. On February 18, at eleven in the evening, eight days after he fell ill, he died without a struggle.

\scn{Jacobi}'s scientific career spans exactly a quarter of a century, a much shorter time, then, than that of most earlier \DWPage{II}{252}mathematicians of the first rank, and scarcely half the time over which the work of \scn{Euler} extended. It is he whom Jacobi most closely resembles, both in versatility and fruitfulness and in this, that all the resources of the science were always present to his mind and at his command at any moment.

Death took him from his work so early and so suddenly, in the fullness of his powers, and denied the science the great additions it could still have expected from \scn{Jacobi}'s untiring activity. In saying this, I am not merely assuming that in such a mind the creative power could die out only with the physical. I also have before me a series of almost finished papers to which he could have put the finishing touches himself in a short time---perhaps as they were going through the press, as he had become so fond of doing of late---and which must now be brought out by his friends as fragments, in imperfect form. While he was ill, scarcely four days before his death, he lamented the ill fortune that had hung over many of his larger works, interrupted by illness or misfortune at home. ``When I got back to work later,'' he added wistfully, ``I would rather begin something new than take up investigations again that awakened such sad memories in me. But I see that I must not wait any longer to give those older works, to which I devoted so much of my best strength, to the public if they are still to make a difference in the course of the science. Fortunately it will take only a very short time, and I hope that little time will not be denied me.'' \DWRule

\DWItemTitle{23_monatsberichte}{XXIII}{253}{Extracts from the Monthly Reports of the Academy of Sciences in Berlin.}{}{Extracts from the Monthly Reports of the Academy}

\DWRule[0.14\linewidth]

\Needspace{14\baselineskip}
\begin{center}
  {\large\bfseries On representing arbitrary functions\\
  by definite integrals, applied in particular\\
  to the function $P_n$ that occurs in the attraction of spheroids.\par}
  \vspace{0.35em}
  {\small (Monthly Report 1837, p.~79.)\footnotemark\par}
\end{center}
\footnotetext{Only the title; cf.\ vol.~I of this edition of G.~Lejeune Dirichlet's works, pp.~285~ff.\Sig{F.}}

\DWRule

\Needspace{14\baselineskip}
\begin{center}
  {\large\bfseries On some problems\\
  in which an unknown function\\
  has to be found under the integral sign.\par}
  \vspace{0.35em}
  {\small (Monthly Report 1843, p.~152.)\footnotemark\par}
\end{center}
\footnotetext{Only the title.\Sig{F.}}

\DWRule

\Needspace{14\baselineskip}
\begin{center}
  \DWPage{II}{254}{\large\bfseries Remarks on Kummer's proof of Fermat's theorem\\
  that $x^\lambda - y^\lambda = z^\lambda$ is impossible\\
  for infinitely many prime numbers $\lambda$.\par}
  \vspace{0.35em}
  {\small (Monthly Report 1847, pp.~139--141.)\par}
\end{center}
\DWRule[0.14\linewidth]

As for the second of the two assumptions on which Mr.~\scn{Kummer}'s ingenious proof rests, we can check whether it holds for each particular value of $\lambda$ by using the general theory of complex units. Some indications of this theory were given in the report for March 1846, and it will be published in one of the next issues of \scn{Crelle}'s Journal\footnote{The paper appeared in vol.~40 of the Journal, pp.~130--138.\Sig{F.}}. According to that theory, we can write down, for each $\lambda$, the general expression for all the complex units formed from $\lambda^{\mathit{th}}$ roots of unity, and the only difficulty in forming this expression lies in a numerical calculation that grows rapidly more complicated as $\lambda$ increases. Once this expression, which contains $\frac{\lambda-3}{2}$ fundamental units raised to undetermined powers, is known, we can decide quickly and without much effort whether the condition stated in assumption~(B.) is satisfied, that is, whether the expression can be congruent to a real number modulo $\lambda$ only when all the exponents are divisible by $\lambda$.

Assumption~(A.) concerns a theory that is very closely analogous to that of quadratic forms. For a number $m$ for which the congruence
\[
  \xi^2 \equiv D \Dmod{m}
\]
is solvable cannot always be represented in the form $x^2 - Dy^2$; in general, there is instead a limited number of essentially different quadratic forms that together can represent all such numbers $m$. Similar relations hold between higher congruences and their corresponding higher forms. If we consider, for example, the congruence
\[
  \frac{\xi^\lambda - 1}{\xi - 1} \equiv 0 \Dmod{m},
\]
for which \scn{Euler} had already determined all the moduli $m$ that admit a solution, \DWPage{II}{255}we find that these numbers $m$ too are not always of the form
\[
  \varphi(\alpha)\varphi(\alpha^2)\ldots\varphi(\alpha^{\lambda-1}),
\]
where
\[
  \varphi(\alpha) = x_0 + \alpha x_1 + \alpha^2 x_2 + \cdots + \alpha^{\lambda-2} x_{\lambda-2}
\]
and $x_0, x_1, \ldots, x_{\lambda-2}$ denote undetermined integers. But there are always finitely many forms that, like the one just given, can be decomposed into linear factors and that, together with it, represent all the numbers $m$ for which \scn{Euler}'s congruence is solvable. Once it was known that all units could be represented by $\frac{\lambda-3}{2}$ fundamental units, the counterpart here of the general solution of \scn{Fermat}'s equation
\[
  x^2 - Dy^2 = 1,
\]
it was natural to try to pursue the analogy between quadratic forms and these higher forms and, in particular, to determine the number of the latter by means similar to those that had settled the same question earlier in the theory of quadratic forms. This investigation, to which Mr.~\scn{Kummer} refers at the beginning of his communication, was in fact brought to a successful conclusion about three years ago with the help of a new principle that had not been needed in finding the number of forms of the second degree. It led to a result that seems remarkable in its form and is as simple as one could ever have expected for a question that embraces forms of every degree. The expression I found for the number of forms of degree $(\lambda-1)$ contains, as the analogy with quadratic forms would lead one to expect, the $\frac{\lambda-3}{2}$ fundamental units mentioned above. Once these are known, the expression provides a way to test assumption~(A.) by a fairly simple numerical calculation. But I do not venture to decide for now whether the way the fundamental units enter the expression for the number of forms will allow us to infer anything general about the relation between the two assumptions and to test Mr.~\scn{Kummer}'s conjecture, stated at the end of his letter, that the first assumption always implies the second. Only a careful examination of the expression for the number of forms from the point of view just described can decide that.

\DWRule

\Needspace{14\baselineskip}
\begin{center}
  \DWPage{II}{256}{\large\bfseries Report on Ehrenzeller's solution of numerical equations\\
  by series.\par}
  \vspace{0.35em}
  {\small (Monthly Report, February~18, 1850, p.~36.)\par}
\end{center}
\DWRule[0.14\linewidth]

Mr.~\scn{Dirichlet} reported on the letter from Mr.~\scn{Ehrenzeller} (St.~Gallen, December~21) referred to the Class, which gives a solution of numerical equations by series. The procedure agrees with the extension of \scn{Newton}'s method of approximation to the second-order term in the expansion by \scn{Taylor}'s theorem, and thus can lay no claim to novelty.

\DWRule

\Needspace{14\baselineskip}
\begin{center}
  {\large\bfseries On a new way of deriving two theorems of arithmetic\\
  from a common source.\par}
  \vspace{0.35em}
  {\small (Monthly Report 1853, p.~300.)\footnotemark\par}
\end{center}
\footnotetext{Only the title.\Sig{F.}}

\DWRule

\DWDivTitle{div2}{257}{Part II,}{%
  {\footnotesize CONTAINING}\\[0.9em]%
  PAPERS FOUND AFTER HIS DEATH.%
}

\DWItemTitle{24_biquad_zwei}{XXIV}{259}{On the biquadratic character of the number ``two.''}{By G.~Lejeune Dirichlet.\\ (From a letter of Dirichlet's to Mr.~Stern in Göttingen, Crelle's Journal für die reine und angewandte Mathematik, vol.~57, pp.~187--188.)}{On the biquadratic character of the number two}

\leavevmode \DWPage{II}{261}Let $p$ be a prime of the form $4n+1$, and let
\[
  p = a^2 + b^2,
\]
where $a$ is odd. From this equation and the one that follows from it,
\[
  2p = (a+b)^2 + (a-b)^2,
\]
applying the generalized \scn{Legendre} symbol immediately gives
\[
  \Dleg{p}{a} = 1,\qquad \Dleg{2p}{a+b} = 1,
\]
or
\[
  \Dleg{p}{a+b} = \Dleg{2}{a+b},
\]
and then, by known theorems,
\[
  \Dleg{a}{p} = 1,\qquad \Dleg{a+b}{p} = (-1)^{\frac{1}{8}[(a+b)^2 - 1]},
\]
or equivalently,
\[
  a^{\frac{1}{2}(p-1)} \equiv 1,\qquad (a+b)^{\frac{1}{2}(p-1)} \equiv (-1)^{\frac{1}{8}[(a+b)^2 - 1]} \Dmod{p}.
\]
On the other hand, raising
\[
  (a+b)^2 = a^2 + b^2 + 2ab \equiv 2ab \Dmod{p}
\]
to the power $\frac{1}{4}(p-1)$ gives
\[
  (a+b)^{\frac{1}{2}(p-1)} \equiv 2^{\frac{1}{4}(p-1)} a^{\frac{1}{4}(p-1)} \pdot b^{\frac{1}{4}(p-1)} \Dmod{p},
\]
or, if we set
\[
  b \equiv af
\]
and take the last two congruences into account,
\[
  (-1)^{\frac{1}{8}[(a+b)^2 - 1]} = (-1)^{\frac{1}{8}(p-1+2ab)} \equiv 2^{\frac{1}{4}(p-1)} \pdot f^{\frac{1}{4}(p-1)} \Dmod{p}.
\]
\DWPage{II}{262}Now, since
\[
  a^2 + b^2 = p,\qquad b^2 \equiv a^2 f^2,
\]
and thus
\[
  f^2 \equiv -1 \Dmod{p},
\]
we have
\[
  (f^2)^{\frac{1}{8}(p-1+2ab)} = f^{\frac{1}{4}(p-1)} \pdot f^{\frac{1}{2}ab} \equiv 2^{\frac{1}{4}(p-1)} \pdot f^{\frac{1}{4}(p-1)} \Dmod{p},
\]
or, dividing by $f^{\frac{1}{4}(p-1)}$,
\[
  2^{\frac{1}{4}(p-1)} \equiv f^{\frac{1}{2}ab} \Dmod{p}.
\]
This result becomes the one \scn{Gauss} gives in \S~24 of his ``\emph{theoria residuorum biquadraticorum}'' [Theory of biquadratic residues] if we multiply by $a^{\frac{1}{2}ab}$ and put $b$ back in place of $af$.

\medskip
\noindent\hspace*{2em}Göttingen, January~21, 1857.

\DWRule

\DWItemTitle{25_hydro}{XXV}{263}{Investigations on a problem of hydrodynamics.}{By G.~Lejeune Dirichlet. Completed from the papers he left by R.~Dedekind.\\ From the eighth volume of the Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen.}{Investigations on a problem of hydrodynamics}

\par\Needspace{7\baselineskip}%
\DWPage{II}{265}\DWSection{Foreword.}

A few remarks are in order at the outset about the completion and publication of this paper, which was entrusted to me in accordance with the author's last wishes. The hydrodynamic problem treated here, whose solution dates from the winter of 1856--57, was first outlined at the end of the lectures on partial differential equations in July 1857, and at the same time the main result of the whole investigation was published in a short notice in the Nachrichten von der Königl. Gesellschaft der Wissenschaften\footnote{p.~217 of vol.~II of this edition of G.~Lejeune Dirichlet's works.\Sig{F.}}. The full account was delayed, partly because the author wanted to look further into the details of the subject, partly because he was occupied with other work, until his sudden illness and untimely death made it impossible to finish. Among the papers he left on this subject, which came into my hands on July~21, 1859, I found, first of all, a manuscript worked out so carefully that it could go to press without the slightest change; but it is a great pity that even in this fragment the introduction, devoted to discussing some general properties of the fundamental equations of hydrodynamics, was left unfinished. Besides this manuscript, which in the arrangement that follows extends to near the end of \S~3, there were a great many separate sheets with formulas hastily jotted down and no text, though their meaning was easy to recognize. For the most part they repeated what had already been set out, and only rarely did they offer a lead for carrying the work further. Still, with the \DWPage{II}{266}help of these papers it was not hard to find the seven first integrals of the first order mentioned in the preliminary notice of the paper; they appear in \S~5 of the account that follows. In addition, many passages pointed to the case treated in \S~8, though I found it discussed nowhere; I have tried (in \S~6) to connect it with the other case, studied in \S~7, which, for its simplicity, was also included in the preliminary notice already mentioned. Further, as can be seen from the notes, all of which I have added, some places in the manuscript led me to carry out calculations that were more laborious than difficult. Since they may well be useful for future work, their results have been included in the paper and thus make up \S~4. Once I had worked them out, they served me in some further investigations, whose results, as far as I have got, I thought I might report in the final section. I do not hide from myself that, for all the care and love I have put into this work, a good deal could have been done more fully and better; but I did not want to delay publication any longer, all the less because I trust that this last work of the great thinker, who was not granted the chance to put his own masterly hand to the exposition, will be appreciated even in its imperfect form.

\medskip
\noindent\hspace*{2em}Zurich, November~10, 1859.

\begin{flushright}
R.~\scn{Dedekind}.
\end{flushright}

\bigskip

\leavevmode \DWPage{II}{267}In establishing the general equations that determine the motion of fluid bodies, we can start from two different points of view. On the first view, we set ourselves the task of finding the state of the moving mass at any point $(x, y, z)$ and any time $t$, that is, its density, its pressure, and the three components of its velocity, and of determining these five quantities as functions of the four variables $x, y, z, t$. To this point of view correspond the fundamental equations of hydrodynamics that we find in all the textbooks and that \scn{Euler} first wrote down\footnote{Principes généraux du mouvement des fluides (Histoire de l'Acad. de Berlin, Année 1755).}. These equations of \scn{Euler} are also the basis of a long paper that \scn{Lagrange} published more than twenty years later in the same Academy series\footnote{Mémoire sur la Théorie du mouvement des fluides (Nouveaux Mémoires de l'Acad. de Berlin, Année 1781).} and from which he later formed, with a few additions, the section of his \emph{Mécanique analytique} devoted to hydrodynamics. The most important of these additions opens that section and concerns a treatment of the subject substantially different from \scn{Euler}'s: \scn{Lagrange} sets out to follow the motion of each element of the fluid, that is, to determine the coordinates $x, y, z$, the pressure, and the density of this element from its initial coordinates $a, b, c$ and the time $t$ elapsed since the motion began\footnote{This account of the historical development of the foundations of hydrodynamics needs correcting. Besides the treatment of the subject mentioned in the text, \scn{Euler} also developed, in the \emph{Novi Commentarii Academiae Petropolitanae t.~14 pro anno 1769\Sic{29} pars prior p.~358 sqq.}, the other treatment, which determines the coordinates of an element of the fluid, as well as its pressure and density, from its initial coordinates and the time elapsed since the motion began. Neither this later paper of \scn{Euler}'s nor the one from the \emph{Histoire de l'Académie de Berlin} of 1755 was cited by \scn{Lagrange} in his \emph{Mémoire sur la théorie du mouvement des fluides} [Memoir on the theory of the motion of fluids] mentioned here. We find these citations missing from the first editions of \scn{Lagrange}'s \emph{Mécanique analytique} as well. Only in the third edition, prepared by Mr.~\scn{Bertrand}, vol.~II, Paris, 1855, p.~249, is \scn{Euler}'s paper from the \emph{Histoire de l'Acad. de Berlin} of 1755 cited (cf. the note there by Mr.~\scn{Bertrand}), but even there the paper from the \emph{Commentarii Academiae Petropolitanae} is not mentioned. The correct historical account of the foundations of hydrodynamics can already be found in a note to \scn{Hattendorff}'s edition of \scn{Riemann}'s lectures on partial differential equations (1869), p.~314.\Sig{F.}}. Curiously enough, however, \scn{Lagrange} makes no \DWPage{II}{268}use at all of the equations corresponding to this point of view. Having remarked that they are somewhat complicated, he transforms his equations into \scn{Euler}'s and then adds that the latter, being simpler, are better suited to solving particular problems. But I have to confess that \scn{Lagrange}'s preference for \scn{Euler}'s equations over his own seems to me entirely unfounded: the former have a peculiarity from which the latter are free, and which more than outweighs the advantage of the simpler form.

The peculiarity I am speaking of, which \scn{Lagrange} seems to have overlooked entirely, is that the coordinates $x, y, z$ are not independent variables in the proper sense of the word: their range is the region the moving mass occupies at each instant, and is therefore determined by the whole preceding motion. From this it is easy to see what difficulties the use of \scn{Euler}'s equations in particular problems must lead to. For we now know, though this was not yet understood when the \emph{Mécanique analytique} appeared, what an essential part the range of the variables plays in determining functions of several variables defined by partial differential equations and other conditions belonging to the particular problem. The advantage of \scn{Euler}'s form seems to be confined to the case in which the fluid mass keeps the same outward shape throughout the motion; the case of a solid body moving in an infinite fluid, incidentally, is easily reduced to this one.

That \scn{Lagrange} missed this peculiarity of the equations given by \scn{Euler} led to several inaccuracies. I think I must mention the most substantial one here, since it has found its way into all the textbooks, and errors in science are the harder to eradicate, the greater the authority that shelters them. \scn{Euler} had already observed in the paper cited above that his fundamental equations simplify greatly and reduce to one if, throughout the motion, the three components of the velocity are the partial derivatives of a single function of the three coordinates with respect to those coordinates, and the same is true of the components of the accelerating force. And \scn{Lagrange} supplemented this observation \DWPage{II}{269}with the important addition that the assumption just stated always holds of itself for the velocity components if it holds for them at the beginning of the motion and if, in addition, the components of the force satisfy the same condition at every time\footnote{Here, unfortunately, the manuscript breaks off altogether, and there was no indication anywhere of what was to follow; but there can hardly be any doubt that the intended correction was as follows. If by taking partial derivatives we eliminate the function whose partial derivatives give the components of the acting force from the first three fundamental equations given by \scn{Lagrange}, we get three results that can be integrated at once with respect to time. If we denote by $\mathfrak{A}$, $\mathfrak{B}$, $\mathfrak{C}$ the three constants of integration, which can thus depend only on $a, b, c$, then with the help of the fourth of \scn{Lagrange}'s equations, which expresses the incompressibility of the fluid, we readily find the following three equations
\begin{align*}
\frac{dv}{dz} - \frac{dw}{dy} &= \mathfrak{A}\frac{dx}{da} + \mathfrak{B}\frac{dx}{db} + \mathfrak{C}\frac{dx}{dc},\\
\frac{dw}{dx} - \frac{du}{dz} &= \mathfrak{A}\frac{dy}{da} + \mathfrak{B}\frac{dy}{db} + \mathfrak{C}\frac{dy}{dc},\\
\frac{du}{dy} - \frac{dv}{dx} &= \mathfrak{A}\frac{dz}{da} + \mathfrak{B}\frac{dz}{db} + \mathfrak{C}\frac{dz}{dc},
\end{align*}
in which $u, v, w$ denote the velocity components along the axes of $x, y, z$. From these equations it follows that if, for a given element $(a, b, c)$ of the fluid mass, the three differences on the left are initially zero, they will remain zero for that same element of mass $(a, b, c)$ throughout the motion. Thus if initially, in a region filled with fluid mass---for only in such a region do the symbols $u, v, w$ have any actual meaning---the expression $u\,dx + v\,dy + w\,dz$ is an exact differential, then the same will be true at every later time in the region that at that instant contains the same elements of the fluid mass. Thus this property of the motion belongs not so much to absolute space, as \scn{Lagrange} thought he had proved, as to the mass.~--- A further investigation of what the three first integrals mean does not belong here.}.

\par\Needspace{7\baselineskip}%
\DWSection{\S~1.}

The fundamental equations of hydrodynamics in the form given to them by \scn{Lagrange} are as follows, if we restrict ourselves to the homogeneous case and set the density equal to one:
\begin{equation*}
\tag{1}
\left\{
\begin{aligned}
\left(\frac{d^2 x}{dt^2} - X\right)\frac{dx}{da}
  + \left(\frac{d^2 y}{dt^2} - Y\right)\frac{dy}{da}
  + \left(\frac{d^2 z}{dt^2} - Z\right)\frac{dz}{da}
  + \frac{dp}{da} &= 0,\\[4pt]
\left(\frac{d^2 x}{dt^2} - X\right)\frac{dx}{db}
  + \left(\frac{d^2 y}{dt^2} - Y\right)\frac{dy}{db}
  + \left(\frac{d^2 z}{dt^2} - Z\right)\frac{dz}{db}
  + \frac{dp}{db} &= 0,\\[4pt]
\left(\frac{d^2 x}{dt^2} - X\right)\frac{dx}{dc}
  + \left(\frac{d^2 y}{dt^2} - Y\right)\frac{dy}{dc}
  + \left(\frac{d^2 z}{dt^2} - Z\right)\frac{dz}{dc}
  + \frac{dp}{dc} &= 0,\\[4pt]
\boldsymbol{\varSigma} \pm \frac{dx}{da}\,\frac{dy}{db}\,\frac{dz}{dc} &= 1.
\end{aligned}
\right.
\end{equation*}

In these equations $a, b, c$ are the initial coordinates of an arbitrary element, so the fixed range of this system of three variables is determined by the original shape of the fluid. The symbols $x, y, z$ denote the coordinates of that same element at time $t$, \DWPage{II}{270}$p$ the pressure it is under, and $X, Y, Z$, finally, the components of the accelerating force acting on it. As for the last equation, which expresses the incompressibility of the fluid, the summation sign in it stands for a determinant, as usual. We shall consider a case in which the accelerating force comes from the attraction of the whole mass, and the attraction between elements is inversely proportional to the square of their distance apart. If, then, $V$ denotes, at time $t$, the potential of the fluid at the interior point $(x, y, z)$, so that $V$ is a function of $x, y, z$ and $t$, and if $\varepsilon$ denotes the constant giving the attraction between two units of mass at unit distance, then
\[
X = \varepsilon\frac{dV}{dx}, \qquad Y = \varepsilon\frac{dV}{dy}, \qquad Z = \varepsilon\frac{dV}{dz}.
\]
On substituting these expressions, the first three equations take the following form:
\begin{equation*}
\tag{2}
\left\{
\begin{aligned}
\frac{d^2 x}{dt^2}\,\frac{dx}{da} + \frac{d^2 y}{dt^2}\,\frac{dy}{da} + \frac{d^2 z}{dt^2}\,\frac{dz}{da} - \varepsilon\frac{dV}{da} + \frac{dp}{da} &= 0,\\[4pt]
\frac{d^2 x}{dt^2}\,\frac{dx}{db} + \frac{d^2 y}{dt^2}\,\frac{dy}{db} + \frac{d^2 z}{dt^2}\,\frac{dz}{db} - \varepsilon\frac{dV}{db} + \frac{dp}{db} &= 0,\\[4pt]
\frac{d^2 x}{dt^2}\,\frac{dx}{dc} + \frac{d^2 y}{dt^2}\,\frac{dy}{dc} + \frac{d^2 z}{dt^2}\,\frac{dz}{dc} - \varepsilon\frac{dV}{dc} + \frac{dp}{dc} &= 0.
\end{aligned}
\right.
\end{equation*}

Our investigation is restricted to the assumption that the functions $x, y, z$ of the four independent variables $a, b, c, t$ that we have to determine involve the first three only linearly. We remark at once that throughout what follows, by a linear expression we mean one with no term independent of the variables. Thus we have
\begin{equation*}
\tag{3}
\left\{
\begin{aligned}
x &= la + mb + nc,\\
y &= l'a + m'b + n'c,\\
z &= l''a + m''b + n''c,
\end{aligned}
\right.
\end{equation*}
where the coefficients $l, m$ etc. depend only on the time $t$ and, by incompressibility, must satisfy the equation
\[
\theta = \boldsymbol{\varSigma} \pm lm'n'' = 1.
\]

\leavevmode \DWPage{II}{271}At $t = 0$, $x, y, z$ coincide with $a, b, c$, so that $l = m' = n'' = 1$, while the other six quantities vanish. Differentiating the equations above with respect to $t$, we get the components $u, v, w$ of the velocity:
\begin{equation*}
\tag{3\textsuperscript{a}}
\left\{
\begin{aligned}
u &= \frac{dx}{dt} = \frac{dl}{dt}\,a + \frac{dm}{dt}\,b + \frac{dn}{dt}\,c,\\[4pt]
v &= \frac{dy}{dt} = \frac{dl'}{dt}\,a + \frac{dm'}{dt}\,b + \frac{dn'}{dt}\,c,\\[4pt]
w &= \frac{dz}{dt} = \frac{dl''}{dt}\,a + \frac{dm''}{dt}\,b + \frac{dn''}{dt}\,c.
\end{aligned}
\right.
\end{equation*}
The initial values of the quantities
\begin{equation*}
\tag{4}
\left\{
\begin{array}{ccc}
\dfrac{dl}{dt}, & \dfrac{dm}{dt}, & \dfrac{dn}{dt}\\[8pt]
\dfrac{dl'}{dt}, & \dfrac{dm'}{dt}, & \dfrac{dn'}{dt}\\[8pt]
\dfrac{dl''}{dt}, & \dfrac{dm''}{dt}, & \dfrac{dn''}{dt}
\end{array}
\right.
\end{equation*}
are not altogether arbitrary, but satisfy the constraint
\[
\left(\frac{dl}{dt}\right)_0 + \left(\frac{dm'}{dt}\right)_0 + \left(\frac{dn''}{dt}\right)_0 = 0,
\]
which we get by forming $\frac{d\theta}{dt}$ and then setting $t = 0$.

We shall now show that our expressions, which contain nine unknown functions of the time $t$, represent the motion of a fluid mass whose elements attract one another according to the law of nature, provided that the mass is initially in the shape of an ellipsoid, that the initial motion follows equations (3\textsuperscript{a}), which contain eight arbitrary constants, and finally that the pressure at the surface is constant or depends only on time. If we take the origin at the center of the ellipsoid and the axes of $x, y, z$ or $a, b, c$ along its principal axes, the equation of the initial surface has the form
\begin{equation*}
\tag{5}
\frac{a^2}{A^2} + \frac{b^2}{B^2} + \frac{c^2}{C^2} = 1.
\end{equation*}

Before going further, we should note that our expressions (3) and (4) \DWPage{II}{272}satisfy the condition of continuity assumed in establishing equations (1). This condition consists essentially in requiring that the points that initially form a closed surface still form one at every later time, and that every point originally inside or outside the surface be similarly situated relative to the new surface. This follows because to every set of definite, finite values $a, b, c$ there corresponds just such a set of values $x, y, z$, and, since $\theta = 1$, conversely.

If we solve equations (3) for $a, b, c$, we get
\begin{equation*}
\tag{6}
\left\{
\begin{aligned}
a &= \lambda x + \lambda' y + \lambda'' z,\\
b &= \mu x + \mu' y + \mu'' z,\\
c &= \nu x + \nu' y + \nu'' z,
\end{aligned}
\right.
\end{equation*}
where, because $\theta = 1$, the expressions $\lambda, \lambda'$ etc. have no denominators and are the so-called minors formed from the nine quantities $l, m$ etc., so that, for example, $\lambda = m'n'' - m''n'$. Substituting the values of $a, b, c$ into the equation above, we get for the surface at time $t$ the equation
\begin{equation*}
\tag{7}
\frac{1}{A^2}(\lambda x + \lambda' y + \lambda'' z)^2
  + \frac{1}{B^2}(\mu x + \mu' y + \mu'' z)^2
  + \frac{1}{C^2}(\nu x + \nu' y + \nu'' z)^2 = 1.
\end{equation*}
Thus in a motion determined by equations (3), the surface, assumed ellipsoidal at the outset, still has at every later time the shape of an ellipsoid concentric with the original one. We can add that points which initially form an ellipsoid concentric with, similar to, and oriented in the same way as the surface will at any other time stand in a like relation to the surface at that time. We now have to show that expressions (3) satisfy equations (2) if the functions of time $l, m$ etc. that they contain are suitably chosen. For this we first have to find the potential $V$ of the mass bounded by the ellipsoid (7) at an interior point $(x, y, z)$ and then express it in terms of $a, b, c$. By a familiar theorem, the potential of an ellipsoid referred to its principal axes is, at an interior point, an expression of four terms: a constant part and three terms proportional to the squares of the coordinates. To find the potential for our ellipsoid (7), which is not referred to its principal axes, we would therefore have to solve a cubic equation to pass to these axes \DWPage{II}{273}and then express the potential for the new coordinate system in terms of $x, y, z$. In the somewhat roundabout calculation just outlined, it turns out that the result involves only symmetric combinations of the roots of the cubic equation, so that it can be written down without solving the equation. We arrive at the same result by a much shorter route if we use the method of the discontinuous factor to find the potential, since it can be applied directly to an ellipsoid referred to arbitrary axes\footnote{Ueber eine neue Methode zur Bestimmung vielfacher Integrale (Abhandlungen der Akademie der Wissenschaften zu Berlin; 1839)\footnotemark.~--- The following isolated remark was found among the papers he left: ``When \scn{Jacobi} and I were once talking about the attraction of ellipsoids, a problem to which the great mathematician had earlier given a great deal of attention, he mentioned something that had surprised him very much, namely that determining the attraction exerted on an exterior point requires solving only a single cubic equation, even when the ellipsoid is not referred to its principal axes. He asked me what happened in this respect with the method of the discontinuous factor. I was able to answer at once that the same thing happens when that method is used, and at the same time to add to \scn{Jacobi}'s remark that for an interior point no cubic equation comes in at all.'' --- Cf. the first note to \S~4.}\footnotetext{pp.~393--410 of vol.~I of this edition of G.~Lejeune Dirichlet's works.\Sig{F.}}. But since we have no need of the very complicated expression that either of these methods gives, we will not stop to derive it\footnote{It seemed advisable actually to carry out the calculation outlined here and below, which is not at all difficult; the results are given further on, in \S~4.}. It is enough to note that the potential expressed in terms of $x, y, z$ plainly consists of a constant part, giving its value at the center, together with a general homogeneous function of the second degree in $x, y, z$. The potential will take the same form in $a, b, c$ when we substitute expressions (3) for $x, y, z$. Thus
\[
V = H - La^2 - Mb^2 - Nc^2 - 2L'bc - 2M'ca - 2N'ab,
\]
where $L, M, \ldots, N'$ denote very complicated functions of $l, m, \ldots, n''$ involving elliptic integrals. Since $\frac{dV}{da}$, $\frac{dV}{db}$, $\frac{dV}{dc}$ therefore involve the variables $a, b, c$ only linearly, and the same is true of the first three terms in each of equations (2), these equations can hold independently of $a, b, c$ only if the pressure contains, apart from a part independent of $a, b, c$, only terms of the second order. Since, on the other hand, we assume that at any given time the pressure over the whole surface \DWPage{II}{274}has the same value $P$, depending only on the time, $p$ must plainly have the form
\[
p = P + \sigma\left(1 - \frac{a^2}{A^2} - \frac{b^2}{B^2} - \frac{c^2}{C^2}\right),
\]
where $\sigma$ denotes a quantity varying only with $t$. If we substitute all the expressions found above into equations (2), each of them splits into three new equations, since the terms multiplied by $a, b, c$ must vanish separately. Thus to determine the 10 functions of time $l, m, \ldots, n''$, $\sigma$, we have the following equations, which are equal in number:
\begin{equation*}
\tag{$a$}
\left\{
\begin{aligned}
l\frac{d^2 l}{dt^2} + l'\frac{d^2 l'}{dt^2} + l''\frac{d^2 l''}{dt^2} &= -2L\varepsilon + \frac{2\sigma}{A^2},\\[3pt]
m\frac{d^2 m}{dt^2} + m'\frac{d^2 m'}{dt^2} + m''\frac{d^2 m''}{dt^2} &= -2M\varepsilon + \frac{2\sigma}{B^2},\\[3pt]
n\frac{d^2 n}{dt^2} + n'\frac{d^2 n'}{dt^2} + n''\frac{d^2 n''}{dt^2} &= -2N\varepsilon + \frac{2\sigma}{C^2},\\[3pt]
m\frac{d^2 n}{dt^2} + m'\frac{d^2 n'}{dt^2} + m''\frac{d^2 n''}{dt^2} &= -2L'\varepsilon,\\[3pt]
n\frac{d^2 m}{dt^2} + n'\frac{d^2 m'}{dt^2} + n''\frac{d^2 m''}{dt^2} &= -2L'\varepsilon,\\[3pt]
n\frac{d^2 l}{dt^2} + n'\frac{d^2 l'}{dt^2} + n''\frac{d^2 l''}{dt^2} &= -2M'\varepsilon,\\[3pt]
l\frac{d^2 n}{dt^2} + l'\frac{d^2 n'}{dt^2} + l''\frac{d^2 n''}{dt^2} &= -2M'\varepsilon,\\[3pt]
l\frac{d^2 m}{dt^2} + l'\frac{d^2 m'}{dt^2} + l''\frac{d^2 m''}{dt^2} &= -2N'\varepsilon,\\[3pt]
m\frac{d^2 l}{dt^2} + m'\frac{d^2 l'}{dt^2} + m''\frac{d^2 l''}{dt^2} &= -2N'\varepsilon,\\[3pt]
\boldsymbol{\varSigma} \pm lm'n'' &= 1.
\end{aligned}
\right.
\end{equation*}
It is easy to eliminate the unknown $\sigma$ by forming a double equality from the first three of these equations; for the sake of greater symmetry, however, we shall keep the equations in their present form.

\par\Needspace{7\baselineskip}%
\DWSection{\S~2.}

Although the system we have just set up satisfies all the conditions of the problem and has as many equations as unknowns, strictly speaking these two facts do not suffice to show that the motion \DWPage{II}{275}outlined above is possible. We still have to show that from the initial values of the quantities $l, m, \ldots, n''$ and their derivatives $\frac{dl}{dt}, \ldots, \frac{dn''}{dt}$, subject to the conditions given above, our equations suffice to determine the values of $l, m, \ldots, n''$ at an arbitrary time $t$. This plainly comes down to showing that if the values of $l, m, \ldots, n''$ and their first derivatives at an arbitrary time are assumed to be finite and fully known, our equations give the values of the second derivatives $\frac{d^2l}{dt^2}, \frac{d^2m}{dt^2}, \ldots, \frac{d^2n''}{dt^2}$ at the same time. A few words will suffice to outline the calculation required here, which presents no difficulty at all. If we solve the three equations $(a)$ that contain $\frac{d^2l}{dt^2}, \frac{d^2l'}{dt^2}, \frac{d^2l''}{dt^2}$ for these quantities and proceed in the same way with the other six, we get, for each of the nine second derivatives, an expression of the form $e\sigma + f$, where $e$ and $f$, since $\theta = 1$, have no denominators and have perfectly definite finite values. It all comes down, then, to making sure that $\sigma$ has a definite finite value. We find this value from an equation of the form $e'\sigma + f' = 0$, which we get by substituting the expressions just mentioned into the equation $\frac{d^2\theta}{dt^2} = 0$. Here $e'$ and $f'$ have the same properties as $e$ and $f$ just discussed, and $e'$, being a sum of squares that cannot all vanish at once, will be nonzero\footnote{The result of carrying out this calculation is given in \S~4.}.

There is, however, one substantial remark to make about the motion our equations define, concerning the pressure exerted on the surface at each instant. For the motion to be physically possible, this pressure must in certain cases exceed a definite limit, unless we mean by an incompressible fluid one that resists not only every compression but also every force tending to pull it apart. If, as usual, we do not include this latter ability in the definition, then for the motion to be represented by the \DWPage{II}{276}equations of hydrodynamics, the pressure in the moving mass must never become negative. Now in our case
\[
p = P + \sigma\left(1 - \frac{a^2}{A^2} - \frac{b^2}{B^2} - \frac{c^2}{C^2}\right),
\]
and the expression in parentheses takes every value between $0$ and $1$ within the mass. Thus if the quantity $\sigma$, which in general can be determined only by integrating our differential equations, takes a negative value at any time, the condition is that $P$ must not fall below the absolute value of $\sigma$. Only if $\sigma$ never becomes negative is $P$ unrestricted, and only then can the motion defined by our equations take place in a vacuum and without external pressure.

Only the initial value of $\sigma$, that is, the value at $t = 0$, can be found without integration. If we set $t = 0$ in the equation $\frac{d^2\theta}{dt^2} = 0$, we get
\[
\frac{d^2l}{dt^2} + \frac{d^2m'}{dt^2} + \frac{d^2n''}{dt^2}
= \left\{
\begin{aligned}
&- 2\frac{dm'}{dt}\frac{dn''}{dt} - 2\frac{dn''}{dt}\frac{dl}{dt} - 2\frac{dl}{dt}\frac{dm'}{dt}\\
&+ 2\frac{dm''}{dt}\frac{dn'}{dt} + 2\frac{dn}{dt}\frac{dl''}{dt} + 2\frac{dl'}{dt}\frac{dm}{dt}
\end{aligned}
\right\}.
\]
The first three terms on the right can be put in the form
\[
\left(\frac{dl}{dt}\right)^2 + \left(\frac{dm'}{dt}\right)^2 + \left(\frac{dn''}{dt}\right)^2
- \left(\frac{dl}{dt} + \frac{dm'}{dt} + \frac{dn''}{dt}\right)^2,
\]
where the last square vanishes by the constraint noted earlier. On the other hand, still assuming $t = 0$, adding the first three equations $(a)$ gives
\[
\frac{d^2l}{dt^2} + \frac{d^2m'}{dt^2} + \frac{d^2n''}{dt^2}
= -2(L + M + N)\varepsilon + 2\left(\frac{1}{A^2} + \frac{1}{B^2} + \frac{1}{C^2}\right)\sigma,
\]
and since $x, y, z$ initially coincide with $a, b, c$, $V$ has the form
\[
V = H - Lx^2 - My^2 - Nz^2,
\]
so that by a familiar theorem
\[
4\pi = -\frac{d^2V}{dx^2} - \frac{d^2V}{dy^2} - \frac{d^2V}{dz^2} = 2(L + M + N).
\]
\DWPage{II}{277}Thus our equation above becomes
\begin{align*}
\left(\frac{1}{A^2} + \frac{1}{B^2} + \frac{1}{C^2}\right)\sigma
&= 2\pi\varepsilon + \frac{1}{2}\left[\left(\frac{dl}{dt}\right)^2 + \left(\frac{dm'}{dt}\right)^2 + \left(\frac{dn''}{dt}\right)^2\right]\\
&\quad + \frac{dm''}{dt}\frac{dn'}{dt} + \frac{dn}{dt}\frac{dl''}{dt} + \frac{dl'}{dt}\frac{dm}{dt}.
\end{align*}
If, for example, the initial values $(4)$ that lie off the diagonal and in symmetric positions with respect to it are equal in pairs, then the initial value of $\sigma$ is positive, and we shall see below that in this particular case the same holds throughout the motion\footnote{The proof of this assertion is given in \S~5.}.

\par\Needspace{7\baselineskip}%
\DWSection{\S~3.}

To get a simple picture of the motion considered in \S~1, it is useful to decompose the instantaneous motion represented by linear expressions into two simpler motions. We should note, however, that this decomposition serves only the purpose just stated and is of no substantial use in treating the problem fully, since in general the two component motions cannot be determined separately for the whole duration of the motion. We also note that some of the symbols used in this section have meanings different from those assigned to them in the rest of the paper. If in the expressions above for $u, v, w$ we substitute for $a, b, c$ the values $(6)$, the components take the form
\begin{equation*}
\left\{
\begin{aligned}
u &= gx + hy + kz,\\
v &= g'x + h'y + k'z,\\
w &= g''x + h''y + k''z,
\end{aligned}
\right.
\tag{1}
\end{equation*}
where $g, h$ etc. are formed by combining in a simple way the quantities $\lambda, \mu$ etc., themselves expressed in terms of $l, m$ etc., with the quantities $(4)$. It is easy to see that, because of the constraint noted above, the relation
\[
g + h' + k'' = 0
\]
always holds\footnote{The values of the coefficients $g, h, \ldots, k''$ are given in \S~4.}.

Now the instantaneous motion of a system in which, \DWPage{II}{278}as here, the velocity components $u, v, w$ of an arbitrary point with coordinates $x, y, z$ are linear functions of those coordinates can always be decomposed into two simpler motions, even apart from the relation that holds in our case among the three coefficients $g, h', k''$. In one of these component motions, if the system is referred to three suitably chosen new axes of $\xi, \eta, \zeta$, the velocity components $p, q, r$ parallel to them take the simple form
\begin{equation*}
p = a\xi, \quad q = b\eta, \quad r = c\zeta,
\tag{2}
\end{equation*}
whereas the other component motion consists of a pure rotation in which the system turns like a solid body about an axis through the origin. To see that such a decomposition is possible, we must first see what form the components $u_1, v_1, w_1$ of the motion expressed by equations $(2)$ take when we refer it to three entirely arbitrary axes of $x, y, z$. For this purpose, if we put, using the usual notation for the angles formed by the axes,
\begin{alignat*}{3}
\cos x\xi &= \alpha, &\qquad \cos x\eta &= \beta, &\qquad \cos x\zeta &= \gamma,\\
\cos y\xi &= \alpha', &\qquad \cos y\eta &= \beta', &\qquad \cos y\zeta &= \gamma',\\
\cos z\xi &= \alpha'', &\qquad \cos z\eta &= \beta'', &\qquad \cos z\zeta &= \gamma'',
\end{alignat*}
then by the familiar theorems we have
\begin{alignat*}{2}
u_1 &= \alpha p + \beta q + \gamma r, &\qquad \xi &= \alpha x + \alpha' y + \alpha'' z,\\
v_1 &= \alpha' p + \beta' q + \gamma' r, &\qquad \eta &= \beta x + \beta' y + \beta'' z,\\
w_1 &= \alpha'' p + \beta'' q + \gamma'' r, &\qquad \zeta &= \gamma x + \gamma' y + \gamma'' z.
\end{alignat*}
If we substitute the above values of $p, q, r$ in the first three equations and then replace $\xi, \eta, \zeta$ with their values given by the last three, we get
\begin{equation*}
\left\{
\begin{aligned}
u_1 &= lx + n'y + m'z,\\
v_1 &= n'x + my + l'z,\\
w_1 &= m'x + l'y + nz,
\end{aligned}
\right.
\tag{3}
\end{equation*}
where for brevity we have put
\begin{alignat*}{2}
l &= a\alpha^2 + b\beta^2 + c\gamma^2, &\qquad l' &= a\alpha'\alpha'' + b\beta'\beta'' + c\gamma'\gamma'',\\
m &= a\alpha^{\prime 2} + b\beta^{\prime 2} + c\gamma^{\prime 2}, &\qquad m' &= a\alpha''\alpha + b\beta''\beta + c\gamma''\gamma,\\
n &= a\alpha^{\prime\prime 2} + b\beta^{\prime\prime 2} + c\gamma^{\prime\prime 2}, &\qquad n' &= a\alpha\alpha' + b\beta\beta' + c\gamma\gamma'.
\end{alignat*}
\DWPage{II}{279}We see, then, that when the motion determined by $(2)$ is referred to an arbitrary system of axes, only six distinct coefficients appear in the expressions for the components, and any two coefficients in positions symmetric about the diagonal are equal. Conversely, it is easy to see that any motion defined by linear expressions of the kind just described can be referred to three new axes of $\xi, \eta, \zeta$ in such a way that the components take the simple form $(2)$ above. This follows at once from the familiar theorem that by introducing different axes the expression
\[
lx^2 + my^2 + nz^2 + 2l'yz + 2m'zx + 2n'xy
\]
can be brought to the form
\[
a\xi^2 + b\eta^2 + c\zeta^2,
\]
since the equations to be solved to meet this requirement plainly coincide with those to which our question reduces. We can therefore apply this familiar result to our investigation. By this result, $a, b, c$ are completely determined and are the three roots, always real, of \emph{one} cubic equation. We may choose any one of these roots for $a$, a second for $b$, and the third for $c$, since interchanging them has no effect other than changing the names of the axes correspondingly. If the values $a, b, c$ are distinct, the orientation of the system of axes of $\xi, \eta, \zeta$ is also completely determined. It is a little different if two of the roots or all three are equal. In the first case, if for example $a$ and $b$ are equal but differ from $c$, only the axis of $\zeta$ is fixed in direction, whereas for the other two we may take any two lines perpendicular to each other and to that axis. In this case the motion defined by equations $(2)$, already so easy to picture, becomes clearer still if we combine the first two components into a velocity along the perpendicular $h$ dropped to the third axis and of value $ah$. Finally, if the three roots $a, b, c$ are all equal, the orientation of the three mutually perpendicular axes is left entirely arbitrary; the velocity at distance $\varrho$ from the origin is everywhere radial and has the value $a\varrho$.

\leavevmode \DWPage{II}{280}As for the second kind of motion, in which the system rotates about an axis through the origin without any change in the relative positions of its parts, the velocity components $u_2, v_2, w_2$ for such a motion have the form
\begin{equation*}
u_2 = q'z - r'y, \quad v_2 = r'x - p'z, \quad w_2 = p'y - q'x,
\tag{4}
\end{equation*}
and conversely every motion determined by these expressions is a rotation of the kind described.

Thus the assertion above about the decomposition of a motion represented by equations $(1)$ will be proved if the nine coefficients in equations $(3)$ and $(4)$ can be chosen so that
\[
u = u_1 + u_2, \quad v = v_1 + v_2, \quad w = w_1 + w_2.
\]
That they always can be, and in just one way, is immediately clear from the form of these requirements. It only remains to note that, because of the relation
\[
g + h' + k'' = 0,
\]
the first of the two component motions in our case is subject to the restriction expressed by the equation
\[
a + b + c = 0,
\]
which comes from the incompressibility of the fluid.

\par\Needspace{7\baselineskip}%
\DWSection{\S~4.}

Before we go further, it will be useful to give the results of some calculations only outlined above. First among these is the expression for the potential $V$ at an arbitrary interior point $(x, y, z)$ of an ellipsoid not referred to its principal axes and bounded by the inequality
\[
Sx^2 + S'y^2 + S''z^2 + 2Tyz + 2T'zx + 2T''xy < 1.
\]
If we denote the ternary quadratic form on the left of this inequality by $F$, its adjoint form
\begin{multline*}
(S'S'' - T^2)x^2 + (S''S - T^{\prime 2})y^2 + (SS' - T^{\prime\prime 2})z^2 + 2(T'T'' - TS)yz\\
+ 2(T''T - T'S')zx + 2(TT' - T''S'')xy
\end{multline*}
by $F'$, and the positive square root of the determinant
\[
Gs^3 + G_1 s^2 + G_2 s + 1
\]
\DWPage{II}{281}of the nine quantities
\[
\begin{array}{rrr}
Ss + 1, & T''s, & T's,\\
T''s, & S's + 1, & Ts,\\
T's, & Ts, & S''s + 1
\end{array}
\]
by $\varDelta$, then either of the two methods indicated in \S~1 gives\footnote{We get the cubic equation in $s$ mentioned in the first note to \S~1 by setting the expression in braces under the integral sign $= 0$.}
\[
V = \pi \int_0^\infty \frac{ds}{\varDelta} \left\{1 - \frac{F - F's + (x^2 + y^2 + z^2)(G_1 s + Gs^2)}{\varDelta^2}\right\}.
\]

In our case the coefficients of the two forms $F$ and $F'$ depend on the functions $l, m, \ldots, n''$ and the corresponding $\lambda, \mu, \ldots, \nu''$ as follows:
\begin{alignat*}{2}
S &= \frac{\lambda^2}{A^2} + \frac{\mu^2}{B^2} + \frac{\nu^2}{C^2}; &\qquad
T &= \frac{\lambda'\lambda''}{A^2} + \frac{\mu'\mu''}{B^2} + \frac{\nu'\nu''}{C^2};\\
S' &= \frac{\lambda^{\prime 2}}{A^2} + \frac{\mu^{\prime 2}}{B^2} + \frac{\nu^{\prime 2}}{C^2}; &\qquad
T' &= \frac{\lambda''\lambda}{A^2} + \frac{\mu''\mu}{B^2} + \frac{\nu''\nu}{C^2};\\
S'' &= \frac{\lambda^{\prime\prime 2}}{A^2} + \frac{\mu^{\prime\prime 2}}{B^2} + \frac{\nu^{\prime\prime 2}}{C^2}; &\qquad
T'' &= \frac{\lambda\lambda'}{A^2} + \frac{\mu\mu'}{B^2} + \frac{\nu\nu'}{C^2}
\end{alignat*}
and
\begin{align*}
S'S'' - T^2 &= \frac{A^2 l^2 + B^2 m^2 + C^2 n^2}{A^2 B^2 C^2};\\
S''S - T^{\prime 2} &= \frac{A^2 l^{\prime 2} + B^2 m^{\prime 2} + C^2 n^{\prime 2}}{A^2 B^2 C^2};\\
SS' - T^{\prime\prime 2} &= \frac{A^2 l^{\prime\prime 2} + B^2 m^{\prime\prime 2} + C^2 n^{\prime\prime 2}}{A^2 B^2 C^2};\\[0.4em]
T'T'' - TS &= \frac{A^2 l'l'' + B^2 m'm'' + C^2 n'n''}{A^2 B^2 C^2};\\
T''T - T'S' &= \frac{A^2 l''l + B^2 m''m + C^2 n''n}{A^2 B^2 C^2};\\
TT' - T''S'' &= \frac{A^2 ll' + B^2 mm' + C^2 nn'}{A^2 B^2 C^2}.
\end{align*}
Finally,
\[
G = \frac{1}{A^2 B^2 C^2}
\]
is the value of the determinant of the nine quantities
\[
\begin{array}{rrr}
S, & T'', & T',\\
T'', & S', & T,\\
T', & T, & S''.
\end{array}
\]

To determine the values of the quantities $L, M, \ldots, N'$ that appear in the nine differential equations $(a)$, we must replace, in the expression just given for $V$, the coordinates $x, y, z$ with their expressions as functions \DWPage{II}{282}of $a, b, c$. What is remarkable about the result of this calculation is that the potential $V$ contains the functions of time $l, m, \ldots, n''$ only in the six combinations\footnote{The fact that here and in what follows the letter $P$, already used in \S~1 to denote the pressure at the surface, has an entirely different meaning is hardly likely to cause confusion.}
\begin{alignat*}{2}
P &= l^2 + l^{\prime 2} + l^{\prime\prime 2}; &\qquad P' &= mn + m'n' + m''n'';\\
Q &= m^2 + m^{\prime 2} + m^{\prime\prime 2}; &\qquad Q' &= nl + n'l' + n''l'';\\
R &= n^2 + n^{\prime 2} + n^{\prime\prime 2}; &\qquad R' &= lm + l'm' + l''m'',
\end{alignat*}
which are further related by the determinant equation
\[
PQR - PP^{\prime 2} - QQ^{\prime 2} - RR^{\prime 2} + 2P'Q'R' = 1.
\]
The values we are looking for are the following:
\begin{align*}
L &= \frac{\pi}{A^2}\int_0^\infty \frac{ds}{\varDelta^3}
   + \left(\frac{RP - Q^{\prime 2}}{B^2} + \frac{PQ - R^{\prime 2}}{C^2}\right)\frac{\pi}{A^2}\int_0^\infty \frac{s\,ds}{\varDelta^3}\\
  &\quad + \frac{P\pi}{A^2 B^2 C^2}\int_0^\infty \frac{s^2\,ds}{\varDelta^3},\\
M &= \frac{\pi}{B^2}\int_0^\infty \frac{ds}{\varDelta^3}
   + \left(\frac{PQ - R^{\prime 2}}{C^2} + \frac{QR - P^{\prime 2}}{A^2}\right)\frac{\pi}{B^2}\int_0^\infty \frac{s\,ds}{\varDelta^3}\\
  &\quad + \frac{Q\pi}{A^2 B^2 C^2}\int_0^\infty \frac{s^2\,ds}{\varDelta^3},\\
N &= \frac{\pi}{C^2}\int_0^\infty \frac{ds}{\varDelta^3}
   + \left(\frac{QR - P^{\prime 2}}{A^2} + \frac{RP - Q^{\prime 2}}{B^2}\right)\frac{\pi}{C^2}\int_0^\infty \frac{s\,ds}{\varDelta^3}\\
  &\quad + \frac{R\pi}{A^2 B^2 C^2}\int_0^\infty \frac{s^2\,ds}{\varDelta^3},\\
L' &= -\frac{(Q'R' - P'P)\pi}{B^2 C^2}\int_0^\infty \frac{s\,ds}{\varDelta^3}
    + \frac{P'\pi}{A^2 B^2 C^2}\int_0^\infty \frac{s^2\,ds}{\varDelta^3},\\
M' &= -\frac{(R'P' - Q'Q)\pi}{C^2 A^2}\int_0^\infty \frac{s\,ds}{\varDelta^3}
    + \frac{Q'\pi}{A^2 B^2 C^2}\int_0^\infty \frac{s^2\,ds}{\varDelta^3},\\
N' &= -\frac{(P'Q' - R'R)\pi}{A^2 B^2}\int_0^\infty \frac{s\,ds}{\varDelta^3}
    + \frac{R'\pi}{A^2 B^2 C^2}\int_0^\infty \frac{s^2\,ds}{\varDelta^3}.
\end{align*}
Here $\varDelta$ is the positive square root of the determinant
\begin{multline*}
\frac{s^3}{A^2 B^2 C^2}
+ \left(\frac{P}{B^2 C^2} + \frac{Q}{C^2 A^2} + \frac{R}{A^2 B^2}\right)s^2\\
+ \left(\frac{QR - P^{\prime 2}}{A^2} + \frac{RP - Q^{\prime 2}}{B^2} + \frac{PQ - R^{\prime 2}}{C^2}\right)s + 1
\end{multline*}
of the nine quantities
\[
\begin{array}{rrr}
P + \dfrac{s}{A^2}, & R', & Q',\\[1.5ex]
R', & Q + \dfrac{s}{B^2}, & P',\\[1.5ex]
Q', & P', & R + \dfrac{s}{C^2}.
\end{array}
\]

\leavevmode \DWPage{II}{283}With the help of these formulas we can now also carry out the calculation outlined in \S~2, whose purpose is to express the function $\sigma$ in terms of the quantities $l, m, \ldots, n''$ and their first derivatives. The result of this somewhat laborious but not at all difficult calculation is given by the equation
\[
\left(\frac{QR - P^{\prime 2}}{A^2} + \frac{RP - Q^{\prime 2}}{B^2} + \frac{PQ - R^{\prime 2}}{C^2}\right)\sigma
= 2\varepsilon\pi - \frac{1}{2}\Dsum \frac{dl}{dt}\frac{d\lambda}{dt},
\]
where the summation extends over all nine pairs $(l, \lambda)$, $(m, \mu)$, $\ldots$, $(n'', \nu'')$. The coefficient of $\sigma$ here can be written in the form
\[
\frac{\lambda^2 + \lambda^{\prime 2} + \lambda^{\prime\prime 2}}{A^2}
+ \frac{\mu^2 + \mu^{\prime 2} + \mu^{\prime\prime 2}}{B^2}
+ \frac{\nu^2 + \nu^{\prime 2} + \nu^{\prime\prime 2}}{C^2}
= S + S' + S'',
\]
from which it follows at once that it can never vanish, since the assumption that all nine quantities $\lambda, \mu, \ldots, \nu''$ are zero contradicts the equation
\[
\Dsum \pm \lambda\mu'\nu'' = 1.
\]

To complete our system of formulas, we also give the following expressions for the coefficients $g, h, \ldots, k''$ in the velocity components $u, v, w$:
\begin{gather*}
\begin{aligned}
g &= \frac{du}{dx} = \lambda\frac{dl}{dt} + \mu\frac{dm}{dt} + \nu\frac{dn}{dt}, &\qquad
g' &= \frac{dv}{dx} = \lambda\frac{dl'}{dt} + \mu\frac{dm'}{dt} + \nu\frac{dn'}{dt},\\
h &= \frac{du}{dy} = \lambda'\frac{dl}{dt} + \mu'\frac{dm}{dt} + \nu'\frac{dn}{dt}, &\qquad
h' &= \frac{dv}{dy} = \lambda'\frac{dl'}{dt} + \mu'\frac{dm'}{dt} + \nu'\frac{dn'}{dt},\\
k &= \frac{du}{dz} = \lambda''\frac{dl}{dt} + \mu''\frac{dm}{dt} + \nu''\frac{dn}{dt}, &\qquad
k' &= \frac{dv}{dz} = \lambda''\frac{dl'}{dt} + \mu''\frac{dm'}{dt} + \nu''\frac{dn'}{dt},
\end{aligned}\\[0.6em]
\begin{aligned}
g'' &= \frac{dw}{dx} = \lambda\frac{dl''}{dt} + \mu\frac{dm''}{dt} + \nu\frac{dn''}{dt},\\
h'' &= \frac{dw}{dy} = \lambda'\frac{dl''}{dt} + \mu'\frac{dm''}{dt} + \nu'\frac{dn''}{dt},\\
k'' &= \frac{dw}{dz} = \lambda''\frac{dl''}{dt} + \mu''\frac{dm''}{dt} + \nu''\frac{dn''}{dt}.
\end{aligned}
\end{gather*}
The condition of incompressibility then gives, first of all, the equation
\[
\frac{d\theta}{dt} = \frac{du}{dx} + \frac{dv}{dy} + \frac{dw}{dz} = 0,
\]
\DWPage{II}{284}and for the last term in the equation that determines $\sigma$ we find the expression
\begin{align*}
-\frac{1}{2}\Dsum \frac{dl}{dt}\frac{d\lambda}{dt}
&= \frac{dv}{dz}\frac{dw}{dy} - \frac{dv}{dy}\frac{dw}{dz}
 + \frac{dw}{dx}\frac{du}{dz} - \frac{dw}{dz}\frac{du}{dx}
 + \frac{du}{dy}\frac{dv}{dx} - \frac{du}{dx}\frac{dv}{dy}\\
&= \frac{1}{2}\left[\left(\frac{du}{dx}\right)^2 + \left(\frac{dv}{dy}\right)^2 + \left(\frac{dw}{dz}\right)^2\right]
 + \frac{dv}{dz}\frac{dw}{dy} + \frac{dw}{dx}\frac{du}{dz} + \frac{du}{dy}\frac{dv}{dx},
\end{align*}
which we shall use to justify the assertion made at the end of \S~2.

We may add that the rotations $p', q', r'$ about the three coordinate axes into which the instantaneous rotation can be decomposed have the values
\[
p' = \frac{1}{2}\left(\frac{dw}{dy} - \frac{dv}{dz}\right), \quad
q' = \frac{1}{2}\left(\frac{du}{dz} - \frac{dw}{dx}\right), \quad
r' = \frac{1}{2}\left(\frac{dv}{dx} - \frac{du}{dy}\right).
\]

\par\Needspace{7\baselineskip}%
\DWSection{\S~5.}

We now go on to set up seven first integrals of the first order that always hold, without any special assumptions about the initial state of motion. Three of them follow immediately from the differential equations $(a)$: we take the pairs of equations whose right-hand sides share one of the terms $-2L'\varepsilon, -2M'\varepsilon, -2N'\varepsilon$, and subtract one equation from the other in each pair. This gives
\begin{equation*}
\left\{
\begin{aligned}
&m\frac{dn}{dt} - n\frac{dm}{dt} + m'\frac{dn'}{dt} - n'\frac{dm'}{dt} + m''\frac{dn''}{dt} - n''\frac{dm''}{dt}\\
&\qquad = \mathfrak{A} = \left(\frac{dn'}{dt}\right)_0 - \left(\frac{dm''}{dt}\right)_0,\\[0.4em]
&n\frac{dl}{dt} - l\frac{dn}{dt} + n'\frac{dl'}{dt} - l'\frac{dn'}{dt} + n''\frac{dl''}{dt} - l''\frac{dn''}{dt}\\
&\qquad = \mathfrak{B} = \left(\frac{dl''}{dt}\right)_0 - \left(\frac{dn}{dt}\right)_0,\\[0.4em]
&l\frac{dm}{dt} - m\frac{dl}{dt} + l'\frac{dm'}{dt} - m'\frac{dl'}{dt} + l''\frac{dm''}{dt} - m''\frac{dl''}{dt}\\
&\qquad = \mathfrak{C} = \left(\frac{dm}{dt}\right)_0 - \left(\frac{dl'}{dt}\right)_0.
\end{aligned}
\right.
\tag{I}
\end{equation*}
If we wish to introduce the velocity components $u, v, w$ at the point $(x, y, z)$ and their partial derivatives with respect to the coordinates $x, y, z$, then with the help of the expressions given in the preceding section these integrals can easily be put in the following form\footnote{Cf. the note to the introduction.}: \DWPage{II}{285}
\begin{align*}
\frac{dv}{dz} - \frac{dw}{dy} &= \mathfrak{A}l + \mathfrak{B}m + \mathfrak{C}n,\\
\frac{dw}{dx} - \frac{du}{dz} &= \mathfrak{A}l' + \mathfrak{B}m' + \mathfrak{C}n',\\
\frac{du}{dy} - \frac{dv}{dx} &= \mathfrak{A}l'' + \mathfrak{B}m'' + \mathfrak{C}n''.
\end{align*}
From this it follows at once that the instantaneous axis of rotation is always made up of the same elements of the fluid mass, and that if the three quantities on the left vanish together at any time, that is, if there is no rotation, the same holds throughout the motion. The conditions that the initial state of motion must satisfy in this case are expressed by the equations
\[
\left(\frac{dn'}{dt}\right)_0 = \left(\frac{dm''}{dt}\right)_0, \quad
\left(\frac{dl''}{dt}\right)_0 = \left(\frac{dn}{dt}\right)_0, \quad
\left(\frac{dm}{dt}\right)_0 = \left(\frac{dl'}{dt}\right)_0,
\]
and we can see at once from the expression for the function $\sigma$ given in the preceding section that it takes only positive values throughout the motion. This proves the assertion made at the end of \S~2\footnote{We may note in passing that the three first integrals $(\mathrm{I})$ suffice to derive from the nine differential equations $(a)$ six others that contain the nine functions $l, m, \ldots n''$ only in the six combinations $P, Q, \ldots, R'$, and that in addition contain the quantity $\sigma$.}.

Furthermore, since the forces acting in our problem arise only from the mutual attraction of the elements of the fluid mass, the principle of areas gives us three integrals
\begin{align*}
\int\left(y\frac{dz}{dt} - z\frac{dy}{dt}\right)d\tau &= \mathrm{const.},\\
\int\left(z\frac{dx}{dt} - x\frac{dz}{dt}\right)d\tau &= \mathrm{const.},\\
\int\left(x\frac{dy}{dt} - y\frac{dx}{dt}\right)d\tau &= \mathrm{const.},
\end{align*}
in which the integrations are to extend over all the elements $d\tau$ of the fluid mass. If we express the coordinates $x, y, z$ in terms of the original coordinates $a, b, c$, breaking up the initial ellipsoid into infinitely small elements $d\tau = da\,db\,dc$, and take into account that
\begin{alignat*}{3}
\int a^2\,d\tau &= \frac{\mathfrak{M}}{5}\cdot A^2, &\qquad
\int b^2\,d\tau &= \frac{\mathfrak{M}}{5}\cdot B^2, &\qquad
\int c^2\,d\tau &= \frac{\mathfrak{M}}{5}\cdot C^2,\\
\int bc\,d\tau &= 0, &\qquad
\int ca\,d\tau &= 0, &\qquad
\int ab\,d\tau &= 0,
\end{alignat*}
where $\mathfrak{M}$ is short for the total mass $\frac{4\pi ABC}{3}$, these integrals take \DWPage{II}{286}the following form:
\begin{equation*}
\left\{
\begin{aligned}
&A^2\left(l'\frac{dl''}{dt} - l''\frac{dl'}{dt}\right)
 + B^2\left(m'\frac{dm''}{dt} - m''\frac{dm'}{dt}\right)
 + C^2\left(n'\frac{dn''}{dt} - n''\frac{dn'}{dt}\right)\\
&\qquad = \mathfrak{K} = B^2\left(\frac{dm''}{dt}\right)_0 - C^2\left(\frac{dn'}{dt}\right)_0,\\[0.4em]
&A^2\left(l''\frac{dl}{dt} - l\frac{dl''}{dt}\right)
 + B^2\left(m''\frac{dm}{dt} - m\frac{dm''}{dt}\right)
 + C^2\left(n''\frac{dn}{dt} - n\frac{dn''}{dt}\right)\\
&\qquad = \mathfrak{K}' = C^2\left(\frac{dn}{dt}\right)_0 - A^2\left(\frac{dl''}{dt}\right)_0,\\[0.4em]
&A^2\left(l\frac{dl'}{dt} - l'\frac{dl}{dt}\right)
 + B^2\left(m\frac{dm'}{dt} - m'\frac{dm}{dt}\right)
 + C^2\left(n\frac{dn'}{dt} - n'\frac{dn}{dt}\right)\\
&\qquad = \mathfrak{K}'' = A^2\left(\frac{dl'}{dt}\right)_0 - B^2\left(\frac{dm}{dt}\right)_0.
\end{aligned}
\right.
\tag{II}
\end{equation*}

Taking as known the expressions for the quantities $L, M, \ldots, N'$ given in the preceding section, we can also derive the preceding first integrals from our differential equations $(a)$ by a somewhat laborious calculation. What chiefly needs to be kept in mind in that calculation is that the quantities $L, M, \ldots, N'$ and $P, Q, \ldots, R'$ satisfy the following relations:
\begin{align*}
A^2(R'M' - Q'N') + B^2(QL' - P'M) + C^2(P'N - RL') &= 0,\\
A^2(Q'L - PM') + B^2(P'N' - R'L') + C^2(RM' - Q'N) &= 0,\\
A^2(PN' - R'L) + B^2(R'M - QN') + C^2(Q'L' - P'M') &= 0.
\end{align*}
Only one of them needs to be verified, since the other two can be derived from it by a simple permutation.

Finally, the seventh integral comes from the principle of vis viva, which, given the nature of the forces acting in our problem, is expressed by the equation
\[
\int\left[\left(\frac{dx}{dt}\right)^2 + \left(\frac{dy}{dt}\right)^2 + \left(\frac{dz}{dt}\right)^2\right]d\tau
= \mathrm{Const.} + \varepsilon\int V\,d\tau,
\]
in which the integrations are to extend over all the elements $d\tau$ of the moving mass. Carrying them out, as we shall outline in a moment, gives the result
\begin{equation*}
\left\{
\begin{aligned}
&\phantom{{}+{}} A^2\left[\left(\frac{dl}{dt}\right)^2 + \left(\frac{dl'}{dt}\right)^2 + \left(\frac{dl''}{dt}\right)^2\right]\\
&+ B^2\left[\left(\frac{dm}{dt}\right)^2 + \left(\frac{dm'}{dt}\right)^2 + \left(\frac{dm''}{dt}\right)^2\right]\\
&+ C^2\left[\left(\frac{dn}{dt}\right)^2 + \left(\frac{dn'}{dt}\right)^2 + \left(\frac{dn''}{dt}\right)^2\right]
\end{aligned}
\right\}
= \mathrm{Const.} + 4\varepsilon\pi \int_0^\infty \frac{ds}{\varDelta}.
\tag{III}
\end{equation*}

On the left-hand side we can use the earlier procedure, breaking up the region originally filled by the mass into infinitely small elements $d\tau = da\,db\,dc$ and integrating with respect to the \DWPage{II}{287}variables $a,\ b,\ c$. After dropping the constant factor $\frac{\mathfrak{M}}{5}$, we immediately get the expression on the left-hand side of equation~(III). On the right-hand side the same procedure would first give
\[
\int V\,d\tau = \mathfrak{M}\left(H - \frac{A^2 L + B^2 M + C^2 N}{5}\right).
\]
From the expressions in \S~4 for $L,\ M,\ N$ we can then see without difficulty that
\[
A^2 L + B^2 M + C^2 N = H = \pi \int\limits_0^\infty \frac{ds}{\mathit{\Delta}},
\]
hence
\[
\int V\,d\tau = \frac{\mathfrak{M}}{5} \cdot 4\pi \int\limits_0^\infty \frac{ds}{\mathit{\Delta}},
\]
which at once shows that the first integral~(III) is correct. But even without using the expressions for $L,\ M,\ N$, we can readily find the value of the potential of the fluid mass on itself as follows. If
\[
\frac{x^{\prime 2}}{\alpha^2} + \frac{y^{\prime 2}}{\beta^2} + \frac{z^{\prime 2}}{\gamma^2} = 1
\]
is the equation of the ellipsoid, referred to its principal axes, that bounds the fluid mass at that instant, then the value of the potential at the interior point $(x',\ y',\ z')$ is
\[
V = \pi \int\limits_0^\infty \frac{ds}{\mathit{\Delta}} \left(1 - \frac{x^{\prime 2}}{\alpha^2 + s} - \frac{y^{\prime 2}}{\beta^2 + s} - \frac{z^{\prime 2}}{\gamma^2 + s}\right),
\]
where $\mathit{\Delta}$ denotes the positive square root of the expression
\[
\left(1 + \frac{s}{\alpha^2}\right)\left(1 + \frac{s}{\beta^2}\right)\left(1 + \frac{s}{\gamma^2}\right).
\]
Now if we break up the entire mass into infinitely small elements $d\tau = dx'\,dy'\,dz'$ and recall that
\begin{gather*}
\int d\tau = \frac{4\pi\alpha\beta\gamma}{3} = \frac{4\pi ABC}{3} = \mathfrak{M}; \\
\int x^{\prime 2}\,d\tau = \frac{\mathfrak{M}}{5}\alpha^2, \quad
\int y^{\prime 2}\,d\tau = \frac{\mathfrak{M}}{5}\beta^2, \quad
\int z^{\prime 2}\,d\tau = \frac{\mathfrak{M}}{5}\gamma^2,
\end{gather*}
we first find
\[
\int V\,d\tau = \mathfrak{M}\pi \int\limits_0^\infty \frac{ds}{\mathit{\Delta}} \left(1 - \frac{1}{5}\frac{\alpha^2}{\alpha^2 + s} - \frac{1}{5}\frac{\beta^2}{\beta^2 + s} - \frac{1}{5}\frac{\gamma^2}{\gamma^2 + s}\right).
\]
\DWPage{II}{288}But now
\begin{align*}
\frac{\alpha^2}{\alpha^2 + s} + \frac{\beta^2}{\beta^2 + s} + \frac{\gamma^2}{\gamma^2 + s}
&= 3 - s\left(\frac{1}{\alpha^2 + s} + \frac{1}{\beta^2 + s} + \frac{1}{\gamma^2 + s}\right) \\
&= 3 - s\frac{d\log(\mathit{\Delta}^2)}{ds} = 3 - 2\frac{s}{\mathit{\Delta}}\frac{d\mathit{\Delta}}{ds},
\end{align*}
and so the preceding equation becomes
\[
\int V\,d\tau = \frac{\mathfrak{M}}{5}\, 2\pi \int\limits_0^\infty \frac{ds}{\mathit{\Delta}}\left(1 + \frac{s}{\mathit{\Delta}}\frac{d\mathit{\Delta}}{ds}\right).
\]
Since we can further show easily by integration by parts that
\[
\int\limits_0^\infty \frac{s\,ds}{\mathit{\Delta}^2} \cdot \frac{d\mathit{\Delta}}{ds}
= -\int\limits_0^\infty s\,\frac{d\left(\dfrac{1}{\mathit{\Delta}}\right)}{ds} \cdot ds
= \int\limits_0^\infty \frac{ds}{\mathit{\Delta}},
\]
in the end we again get
\[
\int V\,d\tau = \frac{\mathfrak{M}}{5} \cdot 4\pi \int\limits_0^\infty \frac{ds}{\mathit{\Delta}}.
\]
And here, by familiar theorems,
\begin{align*}
\mathit{\Delta}^2 &=
\begin{vmatrix}
1 + \dfrac{s}{\alpha^2} & 0 & 0 \\[0.8em]
0 & 1 + \dfrac{s}{\beta^2} & 0 \\[0.8em]
0 & 0 & 1 + \dfrac{s}{\gamma^2}
\end{vmatrix}
=
\begin{vmatrix}
Ss + 1 & T''s & T's \\[0.8em]
T''s & S's + 1 & Ts \\[0.8em]
T's & Ts & S''s + 1
\end{vmatrix} \\[0.6em]
&=
\begin{vmatrix}
P + \dfrac{s}{A^2} & R' & Q' \\[0.8em]
R' & Q + \dfrac{s}{B^2} & P' \\[0.8em]
Q' & P' & R + \dfrac{s}{C^2}
\end{vmatrix},
\end{align*}
if we use a customary notation for determinants.

Of course, equation~(III) can also be derived from the differential equations~$(a)$ without using the principle of vis viva, but then we need the expressions given in \S~4 for the quantities $L,\ M,\ \ldots,\ N'$, and besides, the calculation is very cumbersome.

\par\Needspace{7\baselineskip}%
\DWSection{\S~6.}

Given how complicated the differential equations~$(a)$ are, we are unlikely to find a complete solution of the problem except under particularly simple assumptions about the initial state of the fluid mass. In what follows, therefore, we shall deal only with such special cases. One such simple assumption is that at the \DWPage{II}{289}beginning of the motion there is complete symmetry about a particular axis, both in shape and in the state of motion; for it is clear that the same will then hold throughout the motion. For this, the mass must first of all be bounded initially by an ellipsoid of revolution, so that the axis of symmetry is one of the three principal axes of the original ellipsoid. We shall assume that it is the axis $C$, so that $B = A$. Now imagine that at each point $a,\ b,\ c$ the initial velocity, whose components are
\begin{align*}
u &= \left(\frac{dl}{dt}\right)_0 a + \left(\frac{dm}{dt}\right)_0 b + \left(\frac{dn}{dt}\right)_0 c, \\
v &= \left(\frac{dl'}{dt}\right)_0 a + \left(\frac{dm'}{dt}\right)_0 b + \left(\frac{dn'}{dt}\right)_0 c, \\
w &= \left(\frac{dl''}{dt}\right)_0 a + \left(\frac{dm''}{dt}\right)_0 b + \left(\frac{dn''}{dt}\right)_0 c,
\end{align*}
is drawn in magnitude and direction. Nothing must change under an arbitrary rotation $\varphi$ of the coordinate system about the axis of $c$. That is, if $a,\ b$ become $a\cos\varphi - b\sin\varphi$, $a\sin\varphi + b\cos\varphi$ in that order, with $c$ unchanged, then $u$ must become $u\cos\varphi - v\sin\varphi$, $v$ must become $u\sin\varphi + v\cos\varphi$, and $w$ must remain unchanged if the state of motion really is symmetric about the axis of $c$. This gives the conditions
\begin{gather*}
\left(\frac{dn}{dt}\right)_0 = 0, \quad
\left(\frac{dn'}{dt}\right)_0 = 0, \quad
\left(\frac{dl''}{dt}\right)_0 = 0, \quad
\left(\frac{dm''}{dt}\right)_0 = 0, \\
\left(\frac{dm'}{dt}\right)_0 = \left(\frac{dl}{dt}\right)_0, \quad
\left(\frac{dl'}{dt}\right)_0 = -\left(\frac{dm}{dt}\right)_0,
\end{gather*}
to which incompressibility adds
\[
\left(\frac{dl}{dt}\right)_0 + \left(\frac{dm'}{dt}\right)_0 + \left(\frac{dn''}{dt}\right)_0 = 0.
\]
The initial state of motion is therefore expressed by equations of the form
\[
u = ga + hb, \quad v = -ha + gb, \quad w = -2gc.
\]
The two component motions into which any such motion can be decomposed will therefore have the following components:
\begin{align*}
u_1 &= ga, & v_1 &= gb, & w_1 &= -2gc, \\
u_2 &= hb, & v_2 &= -ha, & w_2 &= 0.
\end{align*}
\DWPage{II}{290}As one would expect, this shows that in addition to rotating about the axis of symmetry, the particles of the fluid mass have a motion $-2gc$ parallel to it and a motion $g\sqrt{a^2 + b^2}$ perpendicular to it and directed along a line through the axis itself.

If these conditions hold for the initial state, the same symmetry will hold throughout the motion. All particles that are initially situated symmetrically with respect to the axis of $c$, that is, those for which $a^2 + b^2$ and $c$ have the same values, will stand in the same relation at every later time, so that $x^2 + y^2$ and $z$ will in turn have the same values for these particles. These properties of the linear functions $x,\ y,\ z$ of the original coordinates $a,\ b,\ c$ imply that we must always have
\begin{gather*}
n = 0, \quad n' = 0, \quad l'' = 0, \quad m'' = 0, \\
m' = l, \quad l' = -m,
\end{gather*}
so that these linear expressions take the following form:
\[
x = la + mb, \quad y = -ma + lb, \quad z = n''c.
\]
Clearly the conditions that follow from this for the initial values of the derivatives $\frac{dl}{dt},\ \frac{dm}{dt},\ \ldots,\ \frac{dn''}{dt}$ are identical with those just given. The condition of incompressibility is expressed by the equation
\[
(l^2 + m^2)n'' = 1,
\]
and so inverting the equations above gives
\[
a = ln''x - mn''y, \quad b = mn''x + ln''y, \quad c = \frac{1}{n''} z.
\]
The equation of the ellipsoid at any instant is therefore
\[
\frac{n''}{A^2}(x^2 + y^2) + \frac{z^2}{C^2 n^{\prime\prime 2}} = 1,
\]
and the velocity components have the form
\begin{align*}
u &= \frac{dl}{dt}\,a + \frac{dm}{dt}\,b
= -\frac{1}{2n''}\frac{dn''}{dt}\,x + n''\left(l\frac{dm}{dt} - m\frac{dl}{dt}\right) y, \\
v &= -\frac{dm}{dt}\,a + \frac{dl}{dt}\,b
= -n''\left(l\frac{dm}{dt} - m\frac{dl}{dt}\right) x - \frac{1}{2n''}\frac{dn''}{dt}\,y, \\
w &= \frac{dn''}{dt}\,c = \frac{1}{n''}\frac{dn''}{dt}\,z.
\end{align*}
This again expresses that the shape and the state of motion are at all \DWPage{II}{291}times symmetric about the axis of $c$ or $z$. We should note in particular that
\[
n''\left(l\frac{dm}{dt} - m\frac{dl}{dt}\right) = \tfrac{1}{2}\left(\frac{du}{dy} - \frac{dv}{dx}\right) = \omega
\]
is the measure of the instantaneous rotation about the axis of $z$.

We now have to see how our hypothesis about the nature of the motion can be made to agree with the fundamental equations~$(a)$. Under our assumption the potential $V$ at an interior point is given by the equation
\begin{align*}
V &= \pi \int\limits_0^\infty \frac{ds}{\mathit{\Delta}}\left(1 - \frac{n''(x^2 + y^2)}{A^2 + n''s} - \frac{z^2}{C^2 n^{\prime\prime 2} + s}\right) \\
  &= \pi \int\limits_0^\infty \frac{ds}{\mathit{\Delta}}\left(1 - \frac{a^2 + b^2}{A^2 + n''s} - \frac{n^{\prime\prime 2} c^2}{C^2 n^{\prime\prime 2} + s}\right),
\end{align*}
in which
\[
\mathit{\Delta} = \left(1 + \frac{n''s}{A^2}\right)\sqrt{1 + \frac{s}{C^2 n^{\prime\prime 2}}},
\]
so that for the quantities $L,\ M,\ \ldots,\ N'$ we get the following values:
\begin{gather*}
L = M = \pi \int\limits_0^\infty \frac{ds}{\mathit{\Delta}} \cdot \frac{1}{A^2 + n''s}, \quad
N = \pi \int\limits_0^\infty \frac{ds}{\mathit{\Delta}} \cdot \frac{n^{\prime\prime 2}}{C^2 n^{\prime\prime 2} + s}, \\
L' = 0, \quad M' = 0, \quad N' = 0.
\end{gather*}
It follows that four of the nine differential equations~$(a)$ are identically satisfied under our hypothesis, while the remaining five reduce to the following three essentially different equations:
\[
l\frac{d^2l}{dt^2} + m\frac{d^2m}{dt^2} = \frac{2\sigma}{A^2} - 2\varepsilon L, \quad
n''\frac{d^2n''}{dt^2} = \frac{2\sigma}{C^2} - 2\varepsilon N, \quad
l\frac{d^2m}{dt^2} - m\frac{d^2l}{dt^2} = 0.
\]
Together with the condition of incompressibility already stated, they suffice to determine the four functions $l,\ m,\ n'',\ \sigma$ completely, as is clear from the argument outlined in \S~2.

Now that we have shown our hypothesis to be admissible, we go on to solve the corresponding problem completely by reducing it to quadratures. The last of the three differential equations above has the integral (cf.~\S~5. I.)
\[
l\frac{dm}{dt} - m\frac{dl}{dt} = \left(\frac{dm}{dt}\right)_0 = \omega_0,
\]
from which it follows that the rate of rotation \DWPage{II}{292}$\omega = \omega_0 n''$ is always proportional to the length of the axis of rotation $Cn''$ of the ellipsoid. Further, differentiating the equation
\[
l^2 + m^2 = \frac{1}{n''}
\]
twice gives
\begin{align*}
l\frac{dl}{dt} + m\frac{dm}{dt} &= -\frac{1}{2n^{\prime\prime 2}}\frac{dn''}{dt}, \\
l\frac{d^2l}{dt^2} + m\frac{d^2m}{dt^2} + \left(\frac{dl}{dt}\right)^2 + \left(\frac{dm}{dt}\right)^2 &= -\frac{1}{2n^{\prime\prime 2}}\frac{d^2n''}{dt^2} + \frac{1}{n^{\prime\prime 3}}\left(\frac{dn''}{dt}\right)^2.
\end{align*}
If we square the first of these two equations and add to it the square of the preceding first integral, we get
\[
\frac{1}{n''}\left\{\left(\frac{dl}{dt}\right)^2 + \left(\frac{dm}{dt}\right)^2\right\} = \omega_0^2 + \frac{1}{4n^{\prime\prime 4}}\left(\frac{dn''}{dt}\right)^2,
\]
so that the second equation becomes
\[
l\frac{d^2l}{dt^2} + m\frac{d^2m}{dt^2} = -\omega_0^2 n'' + \frac{3}{4n^{\prime\prime 3}}\left(\frac{dn''}{dt}\right)^2 - \frac{1}{2n^{\prime\prime 2}}\frac{d^2n''}{dt^2}.
\]

In this way we can eliminate both functions $l$ and $m$ completely, and we are left with the following two differential equations for determining the functions $n'',\ \sigma$:
\[
-\frac{1}{2n^{\prime\prime 2}}\frac{d^2n''}{dt^2} + \frac{3}{4n^{\prime\prime 3}}\left(\frac{dn''}{dt}\right)^2 - \omega_0^2 n'' = \frac{2\sigma}{A^2} - 2\varepsilon L, \quad
n''\frac{d^2n''}{dt^2} = \frac{2\sigma}{C^2} - 2\varepsilon N.
\]
In them the quantities $L,\ N$ now depend only on the variable $n''$. If we eliminate $\frac{d^2n''}{dt^2}$ from these two equations by multiplying the first by $n''$, the second by $\frac{1}{2n^{\prime\prime 2}}$, and then adding, we find, after substituting the expressions for $L$ and $N$, the equation
\[
\sigma\left\{\frac{2n''}{A^2} + \frac{1}{C^2 n^{\prime\prime 2}}\right\} = 2\varepsilon\pi - \omega_0^2 n^{\prime\prime 2} + \tfrac{3}{4}\frac{1}{n^{\prime\prime 2}}\left(\frac{dn''}{dt}\right)^2,
\]
which agrees with the one given in \S~4. If instead we eliminate $\sigma$ from the two preceding equations by multiplying the second by $\frac{C^2}{n''}$, the first by $\frac{A^2}{n''}$, and then subtracting, we find the second-order differential equation
\begin{multline*}
\left(\frac{A^2}{2n^{\prime\prime 3}} + C^2\right)\frac{d^2n''}{dt^2} - \tfrac{3}{4}\frac{A^2}{n^{\prime\prime 4}}\left(\frac{dn''}{dt}\right)^2 + A^2\omega_0^2 \\
= 2\varepsilon\pi \int\limits_0^\infty \frac{s\,ds}{\mathit{\Delta}} \cdot \frac{A^2 - C^2 n^{\prime\prime 3}}{n''(A^2 + n''s)(C^2 n^{\prime\prime 2} + s)}.
\end{multline*}
\DWPage{II}{293}Multiplying it by $2\frac{dn''}{dt}$ makes it possible to integrate, with the result
\[
\left(\frac{A^2}{2n^{\prime\prime 3}} + C^2\right)\left(\frac{dn''}{dt}\right)^2 + 2A^2\omega_0^2 n'' = \mathrm{Const.} + 4\varepsilon\pi \int\limits_0^\infty \frac{ds}{\mathit{\Delta}},
\]
which is plainly none other than the integral given by the principle of vis viva.

To discuss these equations, which do in fact reduce the problem to quadratures\footnote{For once the function $n''$ has been determined, the equations above
\[(l^2 + m^2)n'' = 1, \quad l\frac{dm}{dt} - m\frac{dl}{dt} = \omega_0\]
also give the functions $l,\ m$ in the form
\[l = \frac{\cos\varphi}{\sqrt{n''}}, \quad m = \frac{\sin\varphi}{\sqrt{n''}}, \quad \varphi = \omega_0 \int n''\,dt. \qquad \mathrm{D.}\]}, it is convenient to introduce as a new variable the ratio
\[
\alpha = \frac{Cn''}{\sqrt[3]{A^2 C}} = n''\sqrt[3]{\frac{C^2}{A^2}} = n''\alpha_0
\]
of the axis of rotation $Cn''$ of the ellipsoid to the radius $D = \sqrt[3]{A^2 C}$ of the sphere whose volume equals that of the ellipsoid. Further, we put
\[
\varrho = \frac{\omega}{\sqrt{2\varepsilon\pi}} = \frac{\omega_0}{\sqrt{2\varepsilon\pi}} n'' = \frac{\varrho_0}{\alpha_0}\alpha.
\]
Finally, if we replace the variable of integration $s$ by $D^2 s$ and introduce for brevity the notation
\begin{gather*}
f(\alpha) = \int\limits_0^\infty \frac{ds}{(1 + \alpha s)\sqrt{1 + \dfrac{s}{\alpha^2}}}, \\
\frac{df(\alpha)}{d\alpha} = f'(\alpha) = \left(\frac{1}{\alpha^3} - 1\right)\int\limits_0^\infty \frac{s\,ds}{(1 + \alpha s)^2 \sqrt{\left(1 + \dfrac{s}{\alpha^2}\right)^3}},
\end{gather*}
the last three equations take the following forms:
\begin{equation}\tag{$b$}
\left\{
\begin{gathered}
\frac{\sigma}{D^2}\left(2\alpha + \frac{1}{\alpha^2}\right) = 2\varepsilon\pi(1 - \varrho^2) + \tfrac{3}{4}\left(\frac{1}{\alpha}\frac{d\alpha}{dt}\right)^2, \\
2\left(2 + \frac{1}{\alpha^3}\right)\frac{d^2\alpha}{dt^2} - \frac{3}{\alpha^4}\left(\frac{d\alpha}{dt}\right)^2 + 8\varepsilon\pi\left\{\frac{\varrho_0^2}{\alpha_0^2} - f'(\alpha)\right\} = 0, \\
\left(2 + \frac{1}{\alpha^3}\right)\left(\frac{d\alpha}{dt}\right)^2 + 8\varepsilon\pi\left\{\frac{\varrho_0^2}{\alpha_0^2}\alpha - f(\alpha)\right\} = 8\varepsilon\pi K,
\end{gathered}
\right.
\end{equation}
where $K$ denotes a constant whose value depends on $\varrho_0$, $\alpha_0$, and $\left(\frac{d\alpha}{dt}\right)_0$. For \DWPage{II}{294}the discussion itself, we first need a few properties of the function $f(\alpha)$, some of them already known. By evaluating the definite integral we get
\[
f(\alpha) = \frac{2}{\alpha\sqrt{\dfrac{1}{\alpha^3} - 1}} \operatorname{arctang} \sqrt{\frac{1}{\alpha^3} - 1}
\]
or
\[
f(\alpha) = \frac{1}{\alpha\sqrt{1 - \dfrac{1}{\alpha^3}}} \log \frac{1 + \sqrt{1 - \dfrac{1}{\alpha^3}}}{1 - \sqrt{1 - \dfrac{1}{\alpha^3}}},
\]
according as $\alpha < 1$ or $\alpha > 1$. For $\alpha = 1$ both forms take the same value $f(1) = 2$. As $\alpha$ becomes infinitely small or infinitely large, $f(\alpha)$ becomes infinitely small, and the expression for $f'(\alpha)$ above shows that $f(\alpha)$ has one and only one maximum $f(1) = 2$. Thus if $p$ lies anywhere between $0$ and $2$, the equation $f(\alpha) = p$ has two roots, one less than one, the other greater than one. We can also easily see that as $\alpha$ increases from $0$ to $1$, the function $f'(\alpha)$ steadily decreases from $+\infty$ to $0$ and then becomes negative for $\alpha > 1$. Thus for any positive value $q$ the equation $f'(\alpha) = q$ always has one and only one root, and this root is less than one. Finally, it is known from earlier investigations of the uniform rotation of a fluid mass that the function $\alpha^2 f'(\alpha)$ has a maximum $= 0.2246\ldots$.

\par\Needspace{7\baselineskip}%
\DWSection{\S~7.}

Let us first consider the special case in which there is no rotation initially, and hence none throughout the motion, so that
\[
\varrho_0 = 0.
\]
If we also assume for now\footnote{The result of the investigation in this case is given in full by \textsc{Dirichlet} in the preliminary notice of the paper\footnotemark.}\footnotetext{p.~218 of vol.~II of this edition of G.~Lejeune Dirichlet's works.\Sig{F.}} that there is no velocity at all initially, and thus that
\[
\left(\frac{d\alpha}{dt}\right)_0 = 0,
\]
\DWPage{II}{295}we have the equations
\begin{align*}
\frac{\sigma}{D^2}\left(2\alpha + \frac{1}{\alpha^2}\right) &= 2\varepsilon\pi + \tfrac{3}{4}\left(\frac{1}{\alpha}\frac{d\alpha}{dt}\right)^2, \\
2\left(2 + \frac{1}{\alpha^3}\right)\frac{d^2\alpha}{dt^2} - \frac{3}{\alpha^4}\left(\frac{d\alpha}{dt}\right)^2 &= 8\varepsilon\pi f'(\alpha), \\
\left(2 + \frac{1}{\alpha^3}\right)\left(\frac{d\alpha}{dt}\right)^2 &= 8\varepsilon\pi\{f(\alpha) - f(\alpha_0)\}.
\end{align*}

It follows from the last of these equations that throughout the motion we must have $f(\alpha) \geqq f(\alpha_0)$. Thus if initially $\alpha_0 = 1$, that is, if the original shape of the fluid mass at rest is a sphere, it follows that $\alpha = \alpha_0 = 1$ must always hold. If, on the other hand, we assume that $\alpha_0 < 1$, so that the original shape is an oblate spheroid, we find that throughout the motion we must have $\alpha_0 \leqq \alpha \leqq \alpha_1$, where $\alpha_1$ denotes the second root of the equation $f(\alpha) = f(\alpha_0)$, which we know is greater than one. In fact $\alpha$ will pass periodically through every value in the interval from $\alpha_0$ to $\alpha_1$ and back again from $\alpha_1$ to $\alpha_0$, taking the same time on each passage:
\[
\tau = \frac{1}{\sqrt{8\varepsilon\pi}} \int\limits_{\alpha_0}^{\alpha_1} d\alpha \sqrt{\frac{2 + \dfrac{1}{\alpha^3}}{f(\alpha) - f(\alpha_0)}}.
\]
To see this at once, we need only recall that $\frac{d\alpha}{dt}$ can change sign only when $\alpha = \alpha_0$ or $= \alpha_1$, and that $\frac{d^2\alpha}{dt^2}$ is positive in the first case and negative in the second. We also need to note that the value of $\tau$ above is finite, since at the limits of the definite integral the function $f(\alpha) - f(\alpha_0)$ tends to zero to the same order as $\alpha - \alpha_0$ or $\alpha - \alpha_1$. Thus the motion consists of isochronous oscillations in which the fluid passes through the spherical shape and takes the form of a prolate and an oblate ellipsoid in turn. Of course the motion would be exactly the same if the spheroid were prolate at the outset; we would only have to interchange $\alpha_0$ and $\alpha_1$.

The character of the motion remains the same even if the spheroid does not start from rest, provided the initial speed, for the given initial shape, is below a certain limit \DWPage{II}{296}determined by the condition
\[
\left(2 + \frac{1}{\alpha_0^3}\right)\left(\frac{d\alpha}{dt}\right)_0^2 < 8\varepsilon\pi f(\alpha_0).
\]
If, on the other hand, this condition is not met, so that
\[
\left(2 + \frac{1}{\alpha_0^3}\right)\left(\frac{d\alpha}{dt}\right)_0^2 \geqq 8\varepsilon\pi f(\alpha_0),
\]
then $\frac{d\alpha}{dt}$ can never vanish after a finite time. For if $k$ denotes a nonnegative constant, the integral
\[
\frac{1}{\sqrt{8\varepsilon\pi}} \int\limits_{\alpha_0}^{\alpha} d\alpha \sqrt{\frac{2 + \dfrac{1}{\alpha^3}}{f(\alpha) + k}}
\]
grows without bound as $\alpha$ increases without bound, and the integral
\[
\frac{1}{\sqrt{8\varepsilon\pi}} \int\limits_{\alpha}^{\alpha_0} d\alpha \sqrt{\frac{2 + \dfrac{1}{\alpha^3}}{f(\alpha) + k}}
\]
grows without bound as $\alpha$ decreases to zero. Thus if $\left(\frac{d\alpha}{dt}\right)_0$ is positive, $\frac{d\alpha}{dt}$ will always remain positive and approach the value
\[
\sqrt{\left(1 + \frac{1}{2\alpha_0^3}\right)\left(\frac{d\alpha}{dt}\right)_0^2 - 4\varepsilon\pi f(\alpha_0)}
\]
ever more closely, while $\alpha$ increases without bound as $t$ increases. The ellipsoid will therefore elongate without bound. If, on the other hand, $\left(\frac{d\alpha}{dt}\right)_0$ is negative, then $\frac{d\alpha}{dt}$ will always remain negative and its absolute value, like $\alpha$, will decrease indefinitely as $t$ increases without bound. The ellipsoid will therefore flatten without bound.

In all these cases, however, the function $\sigma$ never takes negative values, so these motions are physically possible without assuming any external pressure.

\par\Needspace{7\baselineskip}%
\DWSection{\S~8.}

We turn now to the case in which $\varrho_0$ is nonzero, so that there is rotation throughout the motion. By \DWPage{II}{297}the properties of the function $f(\alpha)$ and its derivative $f'(\alpha)$ stated at the end of \S~6, there is always one and only one value $\delta$ satisfying the equation
\[
f'(\delta) = \frac{\varrho_0^2}{\alpha_0^2},
\]
and $0 < \delta < 1$. If we now consider the function
\[
\psi(\alpha) = f'(\delta)\alpha - f(\alpha),
\]
we readily see that $\psi(0) = 0$ and that as $\alpha$ increases from $0$ to $\delta$ the function $\psi(\alpha)$ steadily decreases and so becomes negative, reaching at $\alpha = \delta$ its least value $\psi(\delta)$, which is therefore negative as well. As $\alpha$ increases further, $\psi(\alpha)$ also increases, and increases without bound with $\alpha$. The equations of motion now take the following forms:
\begin{gather*}
\frac{\sigma}{D^2}\left(2\alpha\Sic{30} + \frac{1}{\alpha^2}\right) = 2\varepsilon\pi(1 - f'(\delta)\alpha^2) + \tfrac{3}{4}\left(\frac{1}{\alpha}\frac{d\alpha}{dt}\right)^2, \\
2\left(2 + \frac{1}{\alpha^3}\right)\frac{d^2\alpha}{dt^2} - \frac{3}{\alpha^4}\left(\frac{d\alpha}{dt}\right)^2 + 8\varepsilon\pi\psi'(\alpha) = 0, \\
\left(2 + \frac{1}{\alpha^3}\right)\left(\frac{d\alpha}{dt}\right)^2 + 8\varepsilon\pi\psi(\alpha) = 8\varepsilon\pi[\psi(\alpha_0) + k],
\end{gather*}
where for brevity we have put
\[
\frac{d\psi(\alpha)}{d\alpha} = f'(\delta) - f'(\alpha) = \psi'(\alpha); \quad
\left(2 + \frac{1}{\alpha_0^3}\right)\left(\frac{d\alpha}{dt}\right)_0^2 = 8\varepsilon\pi k.
\]
From this it follows, first of all, that throughout the motion
\[
\psi(\alpha) \leqq \psi(\alpha_0) + k,
\]
and hence $\alpha$ must always remain below a finite limit that can be specified. Thus even the slightest initial rotation prevents the spheroid from elongating without bound.

Since, further, $\psi(\delta)$ is the algebraically least value of the function $\psi(\alpha)$, we have only three cases to distinguish, according to the value of the constant $\psi(\alpha_0) + k$.
\[
1)\qquad \psi(\alpha_0\Sic{31}) + k = \psi(\delta).
\]

Since $k$ cannot be negative, this is possible only if $k = 0$ \DWPage{II}{298}and $\alpha_0 = \delta$, that is, if
\[
\left(\frac{d\alpha}{dt}\right)_0 = 0 \quad \text{and} \quad \varrho_0^2 = \alpha_0^2 f'(\alpha_0), \quad \text{hence} \quad \alpha_0 < 1.
\]
In this case $\alpha$ must remain constant, $= \alpha_0$, so that the motion consists of the uniform rotation of an oblate spheroid of unchanging shape about its minor axis. This is the case first treated by \textsc{Maclaurin}. As is well known, the value of $\varrho_0^2$ must not exceed a certain numerical value $0.2246\ldots$; for every value of $\varrho_0^2$ below this limit there are two distinct corresponding spheroids, which coincide when $\varrho_0^2$ reaches the limiting value itself. It is also clear that the quantity $\sigma$ then has a constant positive value, so the motion is again physically possible without external pressure. Finally, it follows conversely that $\alpha$ can be constant only under the conditions of this case.
\[
2)\qquad \psi(\delta) < \psi(\alpha_0) + k < 0.
\]

Since $k$ cannot be negative, this case is possible only if
\[
\varrho_0^2 < \alpha_0 f(\alpha_0)
\]
and if, in addition, the absolute value of $\left(\frac{d\alpha}{dt}\right)_0$ does not exceed a limit depending on $\varrho_0$ and $\alpha_0$. The equation $\psi(\alpha) = \psi(\alpha_0) + k$ then has two definite roots $\alpha'$ and $\alpha'' > \alpha'$, with $0 < \alpha' < \delta$. It follows that $\alpha$ must always lie between the two limits $\alpha'$ and $\alpha''$, and in fact $\alpha$ will reach these two limiting values alternately, always after the same interval of time:
\[
\tau = \frac{1}{\sqrt{8\varepsilon\pi}} \int\limits_{\alpha'}^{\alpha''} d\alpha \sqrt{\frac{2 + \dfrac{1}{\alpha^3}}{k + \psi(\alpha_0) - \psi(\alpha)}}.
\]
At the minimum value $\alpha'$ the rate of rotation is too small for the fluid mass to keep its shape at that instant, and at the maximum value $\alpha''$ it is too large. We should also note that if the rate of rotation at the instant of greatest elongation of the spheroid exceeds a certain value, this motion is physically possible only under sufficiently strong external pressure.

\par\medskip\noindent\DWPage{II}{299}\hfill$3)\qquad \psi(\alpha_0) + k \geqq 0.$\hfill\null\par\medskip

In this case the equation $\psi(\alpha) = \psi(\alpha_0) + k$ has a single root, and so the spheroid will begin, if not from the outset then at any rate after a finite time, to flatten more and more and without bound. The remark just made about the physical possibility of the motion applies here too.

\par\Needspace{7\baselineskip}%
\DWSection{\S~9.}

The cases just treated have this peculiarity: the values of the three combinations denoted in \S~4 by \(P',\ Q',\ R'\) vanish throughout the motion. It seemed worth investigating whether, besides the cases mentioned, others are possible with the same property. Careful analysis showed that two other such motions could be made to agree with the fundamental equations \((a)\). The first is expressed by the equations
\[
\begin{gathered}
 x=la,\quad y=m'b,\quad z=n''c;\quad lm'n''=1;\\[.4em]
 l\frac{d^2l}{dt^2}=\frac{2\sigma}{A^2}-2\varepsilon\pi
 \int\limits_0^\infty\frac{ds}{\mathit{\Delta}}\cdot\frac{l^2}{A^2l^2+s},\\[.4em]
 m'\frac{d^2m'}{dt^2}=\frac{2\sigma}{B^2}-2\varepsilon\pi
 \int\limits_0^\infty\frac{ds}{\mathit{\Delta}}\cdot\frac{m^{\prime 2}}{B^2m^{\prime 2}+s},\\[.4em]
 n''\frac{d^2n''}{dt^2}=\frac{2\sigma}{C^2}-2\varepsilon\pi
 \int\limits_0^\infty\frac{ds}{\mathit{\Delta}}\cdot\frac{n^{\prime\prime 2}}{C^2n^{\prime\prime 2}+s},
\end{gathered}
\]
in which for brevity we have put
\[
 \mathit{\Delta}=\sqrt{\left(1+\frac{s}{A^2l^2}\right)
 \left(1+\frac{s}{B^2m^{\prime 2}}\right)
 \left(1+\frac{s}{C^2n^{\prime\prime 2}}\right)}
\]
\footnote{These equations occur in several places in the papers \textsc{Dirichlet} left, but without further discussion.}; here, however, the integral given by the principle of vis viva does not suffice to reduce the problem to quadratures.

The second case, which stands apart from the others in a peculiar way in the investigation, gives the beautiful result found by \textsc{Jacobi} that a triaxial ellipsoid whose axes \(A,\ B,\ C\) satisfy the condition
\[
\begin{gathered}
 \int\limits_0^\infty\frac{ds}{\mathit{\Delta}}\cdot
 \frac{1}{\left(1+\dfrac{s}{A^2}\right)\left(1+\dfrac{s}{B^2}\right)}
 =
 \int\limits_0^\infty\frac{ds}{\mathit{\Delta}}\cdot\frac{1}{1+\dfrac{s}{C^2}};\\[.4em]
 \mathit{\Delta}=\sqrt{\left(1+\frac{s}{A^2}\right)
 \left(1+\frac{s}{B^2}\right)\left(1+\frac{s}{C^2}\right)}
\end{gathered}
\]
\DWPage{II}{300}can rotate about its shortest axis \(C\) with constant angular velocity whose square is
\[
 k^2=\frac{2\varepsilon\pi}{A^2B^2}
 \int\limits_0^\infty\frac{s\,ds}
 {\mathit{\Delta}\left(1+\dfrac{s}{A^2}\right)\left(1+\dfrac{s}{B^2}\right)},
\]
so that
\[
 x=a\cos kt+b\sin kt,\quad y=-a\sin kt+b\cos kt,\quad z=c
\]
are the equations of motion.

This investigation thus also shows that a homogeneous fluid ellipsoid whose elements attract one another according to \textsc{Newton}'s law can rotate about its center of gravity like a solid body only if the motion is about a fixed axis coinciding with one of the principal axes of the ellipsoid, which is the case investigated by \textsc{Maclaurin} and \textsc{Jacobi}\footnote{This remark is taken almost word for word from a letter \textsc{Dirichlet} wrote to Mr.~\textsc{Kronecker}.}. For plainly, besides the equations \(P'=0,\ Q'=0,\ R'=0\), the conditions \(P=1,\ Q=1,\ R=1\) would also have to be satisfied, which rules out all cases apart from the two just mentioned.

The geometric meaning of the equations \(P'=0,\ Q'=0,\ R'=0\) is that the elements of the fluid mass initially on the three coordinate axes, and thus on the principal axes, continue throughout the motion to form three mutually perpendicular straight lines. On the other hand, the linear nature of the expressions for \(x,\ y,\ z\) makes it clear that particles of the fluid mass initially lying on three conjugate diameters always retain that property. So what the three equations really say is that the three principal axes of the ellipsoid are always formed by the same elements of the fluid mass. A related hypothesis naturally suggested itself, namely that the directions of the three principal axes remain unchanged at all times. In the notation introduced in \S~4, this requirement is expressed by the three equations \(T=0,\ T'=0,\ T''=0\). It is plainly fulfilled both in the first of the two cases mentioned in this section and in the case treated in detail above (in \S~6--8). In addition, however, following out this hypothesis led to a third case, \DWPage{II}{301}which makes a beautiful counterpart to \textsc{Jacobi}'s theorem just cited and can be stated as follows:

Every triaxial ellipsoid that satisfies \textsc{Jacobi}'s theorem can also keep its outward shape and \emph{position} unchanged if its elements undergo an internal motion expressed by the equations
\[
 x=a\cos kt+b\frac{A}{B}\sin kt,\quad y=-a\frac{B}{A}\sin kt+b\cos kt,\quad z=c,
\]
in which the constant \(k\) has its previous meaning. Each particle describes an ellipse with equations
\[
 \frac{x^2}{A^2}+\frac{y^2}{B^2}=\frac{a^2}{A^2}+\frac{b^2}{B^2};\quad z=c,
\]
and does so in the same way as if it were isolated and attracted toward the center of its path by a force proportional to the distance, whose magnitude at unit distance is \(k^2\). \DWRule

\par\Needspace{25\baselineskip}%
\DWItemTitle{26_abel}{XXVI}{303}{Proof of a theorem of Abel.}{By G.~Lejeune Dirichlet.\\ Liouville, Journal de Mathématiques pures et appliquées, series~II, vol.~VII, 1862\Sic{32}, pp.~253--255.}{Proof of a theorem of Abel}

\begin{center}
\DWPage{II}{305}{\small [Note by Mr.~\scn{Lejeune Dirichlet}, communicated by Mr.~\scn{Liouville}.]\par}
\end{center}
\DWRule[0.18\linewidth]

We are to prove that if the series
\[
  a_0 + a_1 + a_2 + \cdots + a_n + \cdots
\]
converges and has sum $A$, the sum of the series
\[
  a_0 + a_1\varrho + a_2\varrho^2 + \cdots + a_n\varrho^n + \cdots,
\]
which will converge à fortiori when we take the variable $\varrho$ to be positive and less than one, will tend to the limit $A$ as we let $\varrho$ tend indefinitely to one. Chatting one day with my excellent friend \scn{Lejeune Dirichlet}, whom we miss so much, I told him that I found the proof \scn{Abel} gave of this important theorem rather hard to explain (and even to understand). \scn{Dirichlet} began writing the Note below then and there, before my eyes, for no other reason than to help me. It was a great help to me, and readers will thank me for making it public. The way of proving the theorem that it presents has many applications and has often been useful to me in my lectures at the Collège de France.

I transcribe \scn{Dirichlet}'s Note word for word, adding nothing, and of course changing nothing.

``Since the series
\[
  A = a_0 + a_1 + a_2 + \cdots + a_n + \text{etc.}
\]
is assumed to converge, the sum
\[
  s_n = a_0 + a_1 + \cdots + a_n
\]
is always less than a certain constant $k$ in absolute value and tends to the limit $A$ as $n$ increases indefinitely. Now consider the series
\[
  S = a_0 + a_1\varrho + a_2\varrho^2 + \cdots + a_n\varrho^n + \text{etc.},
\]
with $\varrho$ assumed positive and less than one. If we replace \DWPage{II}{306}$a_0, a_1, a_2$, and so on, by $s_0, s_1 - s_0, s_2 - s_1$, and so on, it takes the form
\[
  S = s_0 + (s_1 - s_0)\varrho + (s_2 - s_1)\varrho^2 + \cdots + (s_n - s_{n-1})\varrho^n + \text{etc.},
\]
and then, on rearranging, this one:
\[
  S = (1 - \varrho)(s_0 + s_1\varrho + s_2\varrho^2 + \cdots + s_n\varrho^n + \cdots).
\]
There is no difficulty with this rearrangement, since all it comes down to is adding to the sum of the first $n+1$ terms the term $-s_n\varrho^{n+1}$, which vanishes for $n = \infty$.''

``Let us now see what limit $S$ converges to when the positive variable $\varepsilon = 1 - \varrho$ becomes infinitely small. To do so, split $S$ into two parts, one comprising the first $n$ terms and the other all the following terms, and let $n$ increase as $\varepsilon$ decreases, but slowly enough that the limit of $n\varepsilon$ is zero. The first part
\[
  (1 - \varrho)(s_0 + s_1\varrho + \cdots + s_{n-1}\varrho^{n-1})
\]
is less than $n\varepsilon k$ in absolute value and converges to zero. As for the second,
\[
  (1 - \varrho)(s_n\varrho^n + s_{n+1}\varrho^{n+1} + \cdots),
\]
we can put it in the form
\[
  P(1 - \varrho)(\varrho^n + \varrho^{n+1} + \cdots) = P\varrho^n = P(1 - \varepsilon)^n,
\]
where $P$ denotes a value between the largest and the smallest of the quantities $s_n, s_{n+1}, \ldots$. Now since these all converge to the limit $A$, so does $P$. On the other hand, by the assumption made above, the factor $(1 - \varepsilon)^n$ obviously converges to one. This proves that the limit of $S$, as the positive variable $\varrho < 1$ approaches one indefinitely, is the very sum $A$ of the series we considered at the outset.''

I do not think that anyone can dream of asking for further explanations now.

\DWRule

\DWDivTitle{anhang}{307}{Appendix.}{}

\DWItemTitle{27_kummer}{XXVII}{309}{Memorial address on Gustav Peter Lejeune Dirichlet.}{By E.~E.~Kummer.\\ From the Abhandlungen der Königl.\ Akademie der Wissenschaften zu Berlin, 1860.}{Memorial address on Dirichlet (E. E. Kummer)}

\begin{center}
\DWPage{II}{311}{\large\bfseries Memorial address on Gustav Peter Lejeune Dirichlet}\\[0.35em]
{\small by}\\[0.25em]
{\normalsize \scn{E. E. Kummer}.}\\[0.35em]
{\small [Read at the public meeting of the Royal Academy of Sciences on July~5, 1860.]}
\end{center}
\DWRule[0.14\linewidth]

It is not yet ten years since the three men to whom our German homeland owes a new flowering of the mathematical sciences, \scn{Gauss}, \scn{Jacobi}, and \scn{Dirichlet}, were still alive and still at work, brilliantly renewing and strengthening the old renown for deep insight into mathematical truths, both the most abstract and those realized in concrete form in nature, that \scn{Kepler} and \scn{Leibniz} above all had won for the German nation. Our Academy was then fortunate to count two of these outstanding men among its active members, \scn{Jacobi} and \scn{Dirichlet}. The two were friends, and by freely sharing their deep mathematical thoughts they spurred each other on, helped each other forward, and exerted the most lasting influence on the development of the mathematical sciences as a whole. \scn{Jacobi}'s early death was the first irreparable loss to strike the science that had come into flower in our homeland. In the memorial address he gave here eight years ago today, \scn{Dirichlet} spoke with such insight and truth of the significance of what this investigator of rare gifts had created, and of the eminent place he will hold for all time in the history of mathematics, that he raised the finest and most fitting monument to the memory of the departed. When, four years after \scn{Jacobi}, the aged \scn{Gauss} died with an undisputed reputation as the foremost mathematician of his time, this great loss to us all had a further regrettable consequence for our Academy: \scn{Dirichlet}, the only worthy successor to the great man, was called to \DWPage{II}{312}Göttingen and left the ranks of our resident members. The Academy, which could neither avert nor make good this loss, elected him an ordinary nonresident member and so preserved its right to go on regarding \scn{Dirichlet} as one of its own; for his fellow mathematicians, however, he remained the living center of their investigations and their work until death put an end to his life and labors. Our Academy, to which \scn{Dirichlet} belonged for twenty-seven years and in whose publications his imperishable masterpieces are set down, has the right to regard the scientific renown of this great mathematician as its own. It, more than any other, therefore also has the duty to preserve his memory and pay him the last academic honor in a public memorial address. The admiration I have always felt for the departed, the friendship he gave me and kept for more than twenty years, and the close relation between my own studies and his scientific work have moved me to speak before this distinguished assembly, to describe the great scientific significance of his masterpieces and at the same time to sketch in a few strokes his life and his character, which was as noble and pure as his writings. I know I can do only very imperfect justice to the task before me. This is partly a difficulty that lies in the subject itself: the true significance of the intellectual creations of great men can often be properly recognized and appreciated only later in the history of science, when they quite often become the starting points of theories that go on to flourish. But it is also due to my own weakness, for which I must ask your kind indulgence.

\scn{Gustav Peter Lejeune Dirichlet} was born in Düren on February~13, 1805. His father, a gentle, obliging, and amiable man who was the postmaster there, and his mother, a woman of lively intelligence and refined culture who is still living at a very advanced age, took great care in bringing up a boy whom nature had endowed with more than ordinary gifts. He received his first schooling at an elementary school, and when that was no longer considered sufficient for him, at a private school; he was also given special lessons in Latin so that he could later attend a Gymnasium. His great love of \DWPage{II}{313}mathematics showed itself very early. Before he was twelve, he was already spending his pocket money on mathematical books and studying them diligently, especially in the evenings, and when people told him that he could not understand them anyway, he answered: I read them until I understand them. His parents wanted him to become a merchant, but when he showed a decided dislike for it, they gave way and sent him to the Gymnasium in Bonn in 1817.

Thanks to the kindness of Professor \scn{Elvenich} in Breslau, who as a student in Bonn at the time lived in the same house as the young \scn{Dirichlet} and whom the boy's caring parents had earnestly asked to watch over and guide him, I can give the following faithful and vivid picture of the boy as he was then, at about thirteen. He stood out for his propriety and good manners, and the ease and openness of his whole manner won him the warm affection of everyone who had dealings with him. He was steady in his studies, though he devoted himself chiefly to mathematics and history. He studied even when he had no schoolwork to do, for even then his active mind was always engaged with something worth thinking about. Great events in history, notably the French Revolution, and public affairs interested him deeply. He judged these and other matters with an independence unusual at his age, from a liberal cast of mind that may have been the fruit of his upbringing at home. Everything coarse or mean always repelled him, but games and other youthful amusements, too, held almost no attraction for him, whereas he loved company and was particularly eager to take a lively part in conversations about politics and history. On the whole, his mind, whose outstanding quality was its keenness, moved on a much higher plane than is usual at that age.

\scn{Dirichlet} stayed at the Gymnasium in Bonn only two years, then left it for the Jesuit Gymnasium in Cologne, which his parents preferred for reasons I do not know. His mathematics teacher there was the man later made famous \DWPage{II}{314}by his discovery of the law of electrical resistance that bears his name, \scn{Georg Simon Ohm}. Through that teaching and his own diligent study of mathematical works, he made very considerable progress in the subject and acquired an unusually wide range of knowledge. He did not, however, neglect the other subjects, and he went through the Gymnasium course so quickly that in 1821, when he was only sixteen, he received his school-leaving certificate for university admission and returned home to discuss with his parents what profession he should choose. It was only natural that they should meet his decision to study mathematics with an earnest warning that he should secure his future in the world by studying something more practical, and they suggested law. He told them, modestly but firmly, that if they required it he would obey them, but that he could not give up his favorite study and would give it his nights at least. His parents, as sensible as they were affectionate, then yielded to their son's firm wish.

The study of mathematics at the Prussian universities and elsewhere in Germany was then in a sorry state. The lectures went little beyond elementary mathematics and were quite incapable of satisfying the longing for deeper knowledge that animated the young \scn{Dirichlet}; nor was there, apart from the one great name of \scn{Gauss}, any name in Germany that could have held a special attraction for him. In France, by contrast, and especially in Paris, mathematics was still in full bloom, and a circle of men whose great names will shine for all time in the history of the mathematical sciences were actively developing and spreading those sciences through their research and teaching. The great \scn{Laplace}, whose work on celestial mechanics had secured him first place beyond dispute, was still living there and still at work completing that book and preparing a supplement to his theory of probability. \scn{Legendre}, tireless in his work even in old age, was perfecting his theory of elliptic functions by discovering a new transformation and preparing the third edition of his work on the theory of numbers. \scn{Fourier}, who had recently completed his mathematical theory of heat, gathered a select circle of the most talented young mathematicians around him for scientific and lighthearted \DWPage{II}{315}conversation. \scn{Poisson} was enriching mechanics and mathematical physics with a series of papers of the highest value. \scn{Cauchy} was then laying the groundwork for a substantial improvement and recasting of the whole of analysis by using more rigorous methods and introducing imaginary variables. These men and a considerable number of other eminent figures in science, some of whom are still alive, worked together to make Paris the most brilliant center of the mathematical sciences.

Judging these circumstances rightly, \scn{Dirichlet} saw that this was where he could expect to gain most for his mathematical studies. His parents, whose friendships with several families had long kept them in touch with Paris, readily gave their consent, and in May 1822 he went to this seat of higher learning in the mathematical sciences, glad to know that he could now devote himself entirely to his favorite study. He attended lectures at the \emph{Collège de France} and at the \emph{Faculté des Sciences}, where his teachers were \scn{Lacroix}, \scn{Biot}, \scn{Hachette}, and \scn{Francoeur}. He also tried to attend the lectures at the \emph{École Polytechnique} as an auditor, but the attempt failed because the Prussian chargé d'affaires in Paris was unwilling, without specific authorization from the minister \scn{von Altenstein}, to undertake to secure permission from the French ministry.

Besides attending lectures and thinking through the material they offered him, \scn{Dirichlet} gave his time to the close study of the finest mathematical writings, above all \scn{Gauss}'s work on higher arithmetic: \emph{Disquisitiones arithmeticae}. It had a much greater influence on his whole mathematical education and the direction it took than his other studies in Paris. Nor did he work through it just once or even several times: throughout his life he kept bringing to mind, by reading it again and again, the wealth of deep mathematical thoughts it contains, which is why, at his house, it was never put on the bookshelf but had its permanent place on the table where he worked. What an effort it must have cost him to work his way into this extraordinary book can be \DWPage{II}{316}judged from the fact that more than twenty years after it appeared, none of the mathematicians then living had yet worked through and understood it in full. Even \scn{Legendre}, who had devoted a large part of his life to higher arithmetic, had to admit in the second edition of his work on the theory of numbers that he would gladly have enriched it with \scn{Gauss}'s results, but that this author's methods were so much his own that he could not reproduce them without making the longest detours or taking on the role of a mere translator. \scn{Dirichlet} was the first not only to understand the book in full but to open it up for others by making its rigid methods, behind which the deep thoughts lay hidden, fluid and transparent, and by replacing them at many important points with simpler ones that showed more clearly how the results arose, without sacrificing any of the full rigor of the proofs. He was also the first to go beyond it and reveal a rich store of still deeper secrets of the theory of numbers.

In its outward circumstances, \scn{Dirichlet}'s life during his first year in Paris was extremely simple and secluded. His studies, interrupted only once by an attack of naturally contracted smallpox, took up all his time, and he saw only people in a few households to which he had been recommended and a few young Germans who were staying there to study. But in the summer of 1823 this changed in a way that was of the greatest importance to his education as a whole. General \scn{Foy}, a man of lively intelligence and wide culture, was distinguished no less by his prominent position as leader of the opposition in the Chamber of Deputies and as one of its most celebrated speakers than by his brilliant military career. His house was one of the most respected and sought-after in Paris. He was then looking for a young man to tutor his children, chiefly in German language and literature, and through a friend of the Dirichlet family, Mr.~\scn{Larchet de Chamont}, our \scn{Dirichlet} was recommended to him. When they were first introduced, the young man's open and modest manner made so favorable an impression on the general that he offered him the post of tutor to his children at once, at a decent salary and with so few duties that he would have free time enough to continue the \DWPage{II}{317}studies he had begun. \scn{Dirichlet} gladly accepted, not only because he could now spare his parents any further expense, but above all because he expected that living in the house of so accomplished and distinguished a man would do much to teach him the ways of the world, in which by his own judgment he was still far behind. He was exceedingly content and happy in his new position, for Mr. and Mrs.~\scn{Foy} showed him the greatest kindness and consideration in everything and treated him as one of their own family. Teaching the children, the eldest of whom was a girl of eleven, cost him little effort; and the general's wife, who had studied German as a child but had since forgotten it altogether, took it up again under his guidance with eagerness and excellent results. She repaid his efforts in a way as pleasant as it was useful: by having him practice reading French aloud, she helped him lose his foreign accent. The greatest influence on him, however, was the general's, through the living example he gave him of an energetic, noble, and cultivated man. That influence went beyond \scn{Dirichlet}'s social polish, habits, and inclinations to his way of thinking and acting and his general outlook on life. It mattered a great deal for the rest of his life, too, that the general's house gave him his first chance to see life on a grand scale and take part in it. It was a meeting place for the foremost figures in art and science in the French capital, and there the most eminent members of the Chamber debated the great political questions to which the year 1830 was to bring the next, provisional answer.

All the new impressions he was taking in, all the duties and diversions that came with his position, did not distract \scn{Dirichlet} in the least from his mathematical studies. On the contrary, it was just then that he worked with the greatest diligence on his first paper to be made public: \emph{Mémoire sur l'impossibilité de quelques équations indéterminées du cinquième degré} [Memoir on the impossibility of some indeterminate equations of the fifth degree]. The subject of this paper is very closely connected with \scn{Fermat}'s theorem that the sum of two powers with the same exponent can never equal a power with that same exponent \DWPage{II}{318}when the powers are higher than the second. \scn{Fermat} says that he can prove this theorem, yet when \scn{Dirichlet} took it up, more than 150 years after \scn{Fermat}, it had still been proved only for third and fourth powers, despite the strenuous efforts of \scn{Euler} and \scn{Legendre}. Taken by itself, out of its scientific context, it can lay no claim to any particular value. But it acquired an unusually high importance by marking out, in the then completely unknown territory of forms of higher degree, a goal that looked near and was still far off, and so had a decisive influence on the direction the theory of numbers took in its historical development. Following the direction indicated by \scn{Fermat}'s theorem, \scn{Dirichlet} considers the sum of two fifth powers, about which nothing had yet been established. At the same time he sets himself a somewhat more general problem: to find in which cases such a sum cannot equal a given multiple of a fifth power. He clears and secures his way with some new theorems on the most general solution of the problem of making a quadratic form equal to a power, and succeeds in proving an entire class of equations of the fifth degree impossible. \scn{Fermat}'s equation for fifth powers, one of which would necessarily be divisible by five, belongs to this class only in the case where that power is also even. In the other case, where it is odd, \scn{Legendre} shortly afterward went a little further along the path \scn{Dirichlet} had opened up and showed that it too was impossible. \scn{Dirichlet} must therefore share with \scn{Legendre} the credit for carrying the proof of this historically remarkable theorem a whole step further.

It was not only the new results he had found in one of the hardest parts of the theory of numbers, but also the concision and precision of the proofs and the exceptional clarity of the exposition, that assured \scn{Dirichlet}'s first paper a brilliant success. The Paris Academy, to which he submitted it, allowed him to read it at its meeting on June~11, 1825, and at the very next meeting, on the 18\textsuperscript{th}~of the same month, Mr.~\scn{Lacroix} and Mr.~\scn{Legendre}, acting as commissioners, gave so favorable a report that the Academy resolved to include it in its collection \DWPage{II}{319}of memoirs by foreign scholars. This established \scn{Dirichlet}'s reputation as an outstanding mathematician, and from then on, as a young man who seemed to have a great future before him, he was not merely admitted to the highest scientific circles in Paris but sought out by them. He also came to know several of the most distinguished members of the Paris Academy more closely. Two in particular stand out for the considerable influence they had: \scn{Fourier} on the direction of his scientific research, and \scn{Alexander von Humboldt} on the outward course his life was to take.

\scn{Fourier} had lost none of his enthusiasm for the living exchange of scientific ideas since his youth, when he had taken an active part in founding the \emph{École Normale} and the \emph{École Polytechnique}. He felt an inner need to speak to others about the beautiful and great things he had discovered, and in \scn{Dirichlet} he found a young man to whom he could open his mathematical heart entirely, someone who not only admired him but understood him completely. He therefore brought him into the circle of outstanding young mathematicians he used to gather around him. With them he discussed, in his own lively and engaging way, his theory of heat and the new analytical methods he had devised for it, as well as all sorts of more general scientific subjects and questions. The circle included, among others, \scn{Sturm}, whose theorem on the roots of algebraic equations made him famous everywhere shortly afterward. There \scn{Dirichlet} found stimulus in many directions, but above all it was \scn{Fourier} who stirred his interest in mathematical physics, a field in which he later worked with considerable success. The \scn{Fourier} series and integrals, to which only \scn{Dirichlet}'s rigorous methods gave a true scientific foundation, likewise occupy no small place in his later work.

\scn{Alexander von Humboldt}, who was living in Paris at the time, had already heard General \scn{Foy} praise \scn{Dirichlet} as an outstanding mathematician, though he had attached no particular weight to the praise, since it had not come from a man in the field. It was only when \scn{Dirichlet}, after the favorable reception the Academy had given his paper, paid \scn{Humboldt} a visit \DWPage{II}{320}that the two became better acquainted. \scn{Humboldt} received him with the utmost kindness and consideration. Along with respect for his talent and scientific ability, he felt the warmest personal interest and affection for him, which from then on he never ceased to feel or show. At this very first visit, \scn{Dirichlet} mentioned in the course of their conversation that he intended eventually to return to his homeland. \scn{Humboldt} seized on the idea with delight and encouraged him in his resolve, assuring him that, since there were so exceedingly few distinguished German mathematicians, he could not fail to find a very good position there as soon as he wanted one. Under the circumstances of the time, when negotiations that had gone on for several years to bring \scn{Gauss} to Berlin had just had to be abandoned for want of a few hundred thalers, that assurance was not so easily made good. It soon took \scn{Humboldt}'s tireless efforts and all his influence to come even close to making it good.

The death of his much revered patron, General \scn{Foy}, in November 1825, and the influence of \scn{Alexander von Humboldt}, who soon afterward left Paris and moved to Berlin, brought \scn{Dirichlet} to a firm decision to return to his homeland. He sent the minister \scn{von Altenstein} a petition for a suitable appointment, which \scn{Humboldt} undertook to endorse and use his influence to further, and in the fall of 1826 he returned to his parents in Düren to await the outcome there.

While he was there working on a new paper, which I shall discuss in more detail shortly, \scn{Humboldt} was pursuing the matter of his appointment with the utmost zeal. He appealed personally to the minister \scn{von Altenstein} to secure an extraordinary professorship for \scn{Dirichlet} at a Prussian university, at a salary of six to eight hundred thalers. He won over the most distinguished members of our Academy so that their recommendations would reinforce his, and frequently gave \scn{Dirichlet} news of his progress and sound advice on what he should do himself. But all these efforts, which even \scn{Gauss} supported in a letter to our colleague Mr.~\scn{Encke} that the latter passed on to the Royal Ministry, could secure no more \DWPage{II}{321}than a promise of a fixed stipend of 400~thalers a year so that he might qualify as a Privatdozent in Breslau. The fixed stipend assured him a modest living for the time being, and he could count on \scn{Humboldt} to continue his efforts to find him a more suitable position, so he accepted without hesitation. In the meantime the Faculty of Philosophy at the University of Bonn had also made him a doctor of philosophy \emph{honoris causa}, which made it considerably easier for him to qualify to teach at a university.

On his way to Breslau he chose to go by way of Göttingen to meet \scn{Gauss} in person, and paid him a visit on March~18, 1827. I have been unable to learn any more about this meeting; a letter to his mother from the time says only that \scn{Gauss} received him very kindly and that the impression the great man made on him in person was much more favorable than he had expected.

In Breslau, under the statutes of the Faculty of Philosophy there, he was now required, in order to earn the \emph{venia docendi}, to give a trial lecture and take part in a colloquium before the faculty, write a dissertation, and defend it publicly in Latin. He was more than equal to these requirements as far as his subject was concerned, and he knew very well how to write clearly and correctly in Latin on a scientific subject. But he had devoted his time to higher scientific ends and had never spent it acquiring the outward skill of speaking Latin. The empty formality of a disputation in Latin was therefore both a hindrance and a great annoyance to him. Much to his satisfaction, but much to the displeasure of certain gentlemen on the faculty, once he had given his trial lecture on the irrationality of the number $\pi$, the Royal Ministry excused him from the public disputation altogether. So that he could begin his lectures at once, for without them mathematics would have gone almost entirely unrepresented there, he was also allowed to submit his Latin habilitation thesis afterward.

His teaching met with little success in the three semesters he taught in Breslau. The students there, who \DWPage{II}{322}were reluctant to venture outside the narrow circle of mathematical ideas and thoughts that had so far been handed down to them in lectures, did not readily get used to a way of teaching that was unfamiliar to them, and his modest, even rather shy manner was ill suited to impress them. On the whole, \scn{Dirichlet} was welcomed and sought out in every social circle in Breslau as a cultivated and amiable young man, but it was precisely as a mathematician that he was held in low esteem compared with his predecessor, who had written a textbook on analytic geometry. Since he himself never spoke of himself or his own scientific merits, and had no literary following to do it for him, he never attained that local or provincial celebrity which counts for more in narrower circles than general recognition by the foremost men of science.

While in Breslau, \scn{Dirichlet} wrote two papers, both prompted by \scn{Gauss}'s paper on biquadratic residues. In April 1825 the Göttinger gelehrten Anzeigen had carried a brief announcement of a series of papers on biquadratic residues and their laws of reciprocity which \scn{Gauss} intended to publish. The first had already been submitted to the Göttingen Society of Sciences, but it did not appear until three years later. The announcement gave some of \scn{Gauss}'s results, whose proofs, it said, would rest on an entirely new principle in the theory of numbers. It greatly aroused the curiosity of both \scn{Jacobi} and \scn{Dirichlet}. They tried to penetrate \scn{Gauss}'s secret by quite different routes, and both succeeded in finding a wealth of new theorems in this field of higher-power residues, although the new principle, which consisted in introducing complex integers, was still hidden from them. Using the known methods of the theory of numbers, \scn{Dirichlet} found astonishingly simple proofs of the results \scn{Gauss} had already published, which gave a complete answer to the problem of specifying all the primes for which the number two is a biquadratic residue or nonresidue. In the same way he answered the more general question for any given prime in place of two, so that only one step remained to reach the full law of reciprocity for biquadratic residues, a step that only \scn{Gauss}'s new principle made possible. In the other paper then \DWPage{II}{323}published, which \scn{Dirichlet} wrote in Latin and submitted to the Faculty of Philosophy as his habilitation thesis, he gives what was then an entirely new example of forms of arbitrarily high degree whose divisors have specified linear forms. The results of that paper can now be seen as special cases of the general theorems on the divisors of the norm forms of complex numbers formed from roots of unity.

To give some measure of the value people then attached to the first of these two papers in particular, I shall give the judgments of \scn{Bessel} and \scn{Fourier} on it. \scn{Bessel} writes of it in a letter to \scn{Humboldt}: Who would have thought that genius would succeed in reducing something that seemed so difficult to such simple considerations? The name \scn{Lagrange} could stand at the head of the paper, and no one would notice that it did not belong there. \scn{Fourier}, for his part, even placed \scn{Dirichlet}'s achievements above the great discoveries of \scn{Jacobi} and \scn{Abel} in the theory of elliptic functions, though up to that point he had of course heard of those discoveries only through \scn{Legendre}'s praises, which he took to be exaggerated. This judgment comes from a letter he wrote to \scn{Dirichlet} and from remarks he made to the friend of the \scn{Dirichlet} family mentioned above, Mr.~\scn{Larchet de Chamont}. In both he also expresses the keen wish that \scn{Dirichlet} might return to Paris, since he was destined before long to take one of the foremost places in the Academy there.

In the meantime \scn{Alexander von Humboldt} had secured \scn{Dirichlet}'s appointment as extraordinary professor at the University of Breslau and was now working to win him for our university and Academy, though his first aim was simply to get him to Berlin. A mathematics teaching post about to fall vacant at the General War School gave \scn{Humboldt} the opening he needed, and he seized it, strongly recommending \scn{Dirichlet} to General \scn{von Radowitz} and the minister of war. They could not, however, decide at once to give him the post permanently, probably because he was then only 23~years old and may have seemed too young for it. An arrangement was therefore made with the minister \scn{von Altenstein} for \scn{Dirichlet} to take a year's leave at first and teach at the War School in an interim capacity.

In the fall of 1828 he came to Berlin to take up his new post. \DWPage{II}{324}He took great pleasure in the mathematics lectures he had to give here to officers about his own age. He very much liked the company of cultivated military men, to which he had grown accustomed during his time in General \scn{Foy}'s house, and as he had also, among other things, made a thorough study of more recent military history in those days, he and his listeners had that interest as well as mathematics in common. It was only later, after he had gathered a large circle of listeners at our university who followed him with a lively scientific interest into the highest reaches of mathematics, where he most liked to work, that he began to wish to be released from teaching at the War School. That wish in turn became one of his principal reasons for moving to Göttingen.

Soon after arriving in Berlin, \scn{Dirichlet} also took the necessary steps to be allowed to lecture at our university. He did not have that right as a professor at another university, so there was nothing for him to do but qualify once more as a Privatdozent, and he applied to the Faculty of Philosophy for that purpose. In view of the scientific ability he had already shown in other ways, however, the faculty waived the requirements for habilitation, and at first he lectured here with the legal standing of a Privatdozent. He was not permanently transferred to our university as extraordinary professor until 1831, and a few months later our Academy elected him an ordinary member. That same year he married \scn{Rebecca Mendelssohn-Bartholdy}, a granddaughter of \scn{Moses Mendelssohn}. And, curiously enough, even in this \scn{Alexander von Humboldt} had an unwitting hand, for he was the one who first introduced \scn{Dirichlet} to the celebrated household of his future parents-in-law, distinguished for its intelligence and feeling for the arts.

The subsequent events of his life now recede for a long time, overshadowed by the importance of the scientific work \scn{Dirichlet} produced in his 27~years here. In the account of that work which I am now to give, I shall try to describe in broader and more general outline the advances in science it contains. I will consider his papers not one by one in the order in which they were written, but in groups according to their \DWPage{II}{325}subject matter and the ideas behind them.

\scn{Dirichlet}'s purely analytical work on infinite series and definite integrals, and on the functions that appear in these forms, grew originally out of his study of mathematical physics, especially \scn{Fourier}'s theory of heat. But in applying these general forms to problems in physics he could not rest content with using them as ready-made tools. Closer examination soon showed him that they still lacked a rigorous scientific foundation even at the most important points, and he turned first to securing those foundations. The series that proceed according to the sines and cosines of multiples of an arc, which \scn{Fourier} had used with striking success to represent the arbitrary functions that occur in the theory of heat, had thus far shown the remarkable property of always converging in every case in which the function to be expanded does not become infinite. Yet even \scn{Cauchy} had not succeeded, for all his efforts, in proving this generally and rigorously. This mathematician, no less renowned for the rigor of his methods than for their originality, had chosen to examine only the relative magnitudes of the individual terms in these series and to base his conclusions on those. That course, however, did not lead to a true understanding of this hidden property but passed quite close by it, because in certain cases the convergence of these series also depends on the particular way in which their positive and negative terms cancel one another. For this reason \scn{Dirichlet} went back to the original notion of convergence of infinite series and examined the limiting value that the sum of a number of terms approaches as that number is allowed to increase without limit. He answered the question completely by finding the exact limiting value of a simple definite integral, which, because of its many applications, has since been counted among the foundations of the theory of definite integrals.

By the same method and with the same means, \scn{Dirichlet} also carried through the more general and more complicated investigation of the convergence of the expansion in spherical harmonics of an arbitrary function of two \DWPage{II}{326}independent variables. The only further point was to choose a suitable expression for the spherical harmonics in terms of definite integrals, so that the sum of a variable number of the first terms of the expansion, whose coefficients are given as double integrals, came out as simple as possible and in a form whose limiting value could readily be found from the limiting value already found for that simple integral.

It was not only the special theory of these two kinds of series expansions that \scn{Dirichlet} found to be without a firm foundation in some essential points, but also the general theory of infinite series. It was known, to be sure, that divergent series have no definite values, but people still carried over to infinite series, rather too naively, the rules and conclusions that hold for finite series. It had never occurred to anyone that even the most elementary rule, that every algebraic sum is independent of the order of its parts, might cease to hold for sums made up of infinitely many parts. Then \scn{Dirichlet} showed that there is a class of convergent series with positive and negative terms that can take different values and can even become divergent if only the order of their terms is changed. The deeper insight thus gained into the nature of infinite expressions also came to guide the treatment of definite integrals: applied to multiple integrals whose upper limits are infinite, \scn{Dirichlet}'s observation showed that there is likewise a whole class of them in which changing the order of integration can give quite different values.

\scn{Dirichlet} took particular pleasure in treating the general theory of definite integrals in his lectures. By an arrangement and method suited to the subject, he brought together into a connected whole results that had previously stood scattered and separate, excluding all aids drawn from outside the theory itself. He also enriched the subject by devising a new and distinctive method of integration. Its main idea is to introduce a discontinuous factor that lets one go beyond the limits within which the integrations must be kept, so that any other, wider limits, and in particular limits extending to infinity, can be used in place of the \DWPage{II}{327}given ones without changing the value of the integral. In applying this method to the attraction of ellipsoids and to finding the value of a new multiple integral, he also showed that, skillfully used, it can solve certain difficult problems by a simpler route than the other known methods of integration.

While occupied with this work in analysis, \scn{Dirichlet} never ceased to keep in mind the great problems of his favorite subject, the theory of numbers, and to think about how to solve them. With a mind that sought unity everywhere, he could not leave these two realms of thought side by side without investigating their inner relations. In those relations he sought, and did indeed find, a knowledge of many deeply hidden properties of numbers. The applications of analysis to the theory of numbers that grew out of this differ essentially from all earlier attempts of the kind. In them analysis is put at the service of the theory of numbers in such a way that it no longer yields a few isolated results merely by chance, but must of necessity lead to solutions of certain general classes of arithmetical problems that are still wholly inaccessible by other means. These methods of \scn{Dirichlet}'s marked an epoch in the theory of numbers much as \scn{Descartes}'s applications of analysis did in geometry. Like analytic geometry, they too would have to be recognized as the creation of a new mathematical discipline if they extended equally to all problems in the theory of numbers, rather than only to certain classes of them.

\scn{Dirichlet}'s first application of his new method concerns the very simple theorem that every arithmetic progression whose terms do not all have a common factor contains infinitely many primes. Because of its thoroughly elementary character, this theorem is of great importance in many arithmetical investigations; in particular, in \scn{Legendre}'s first attempt at a proof of the quadratic law of reciprocity, it had been used merely as an unproved result. The distinctive way in which \scn{Euler}, by turning a product containing only the primes into a divergent infinite series, had concluded that there are infinitely many primes gave \scn{Dirichlet} the \DWPage{II}{328}idea of using infinite series and infinite products more generally. In seeking to adapt these analytical tools to the purpose of his investigation, he arrived at the fundamental theorem of his new method, which determines the limiting value of a general series of powers of positive, decreasing quantities as their common exponent approaches the limit one. To apply the method in proving the theorem on arithmetic progressions, one must expand a certain group of infinite products into infinite series. What must then be proved is that the product of these infinite series becomes infinitely large as the common exponent in all their terms approaches the limiting value one. Since the first factor of this product must, by the fundamental theorem just stated, become infinitely large, it remains only to show that the product of all the other factors cannot become zero. Although these infinite series can be summed in finite form by means of logarithms and arcs of circles, settling this important point completely presented very considerable difficulties, particularly when the common difference of the arithmetic progression is a composite number. In his first treatment of the problem \scn{Dirichlet} could overcome them only by very complicated and indirect arguments. But it was precisely this difficulty that led him to a second application of analysis to the theory of numbers, in which he made one of his most important and brilliant discoveries: how to determine the class number of quadratic forms for any given determinant. The second investigation resolved the difficulty of the first in the simplest way, for it followed at once that the product could not be zero without the class number of the quadratic forms having to be zero as well.

To determine this class number, he considers the doubly infinite sum whose general term is one divided by a power of a quadratic form, with the exponent taken infinitely close to one. This sum extends over all integer values of the two indeterminate variables, subject to certain restrictions, and over all inequivalent forms of the same determinant. It is determined in two different ways: in one, the forms representing all the classes are taken together; in the other, they are considered \DWPage{II}{329}one at a time. Since the sum has the same value for each of these classes, the total sum equals such an individual sum multiplied by the class number. In its final form, the expression thus found for the class number differs essentially for negative and for positive determinants, and in each case it reveals a surprising connection between the class number and quite different parts of the theory of numbers: for negative determinants, with quadratic residues and nonresidues, and for positive determinants, with the two solutions of \scn{Pell}'s equation that stand out above all the others, the fundamental solution, which contains the smallest numbers, and the solution that arises from the theory of cyclotomy. \scn{Dirichlet} first gave the latter solution in a short paper on solving \scn{Pell}'s equation by circular functions. No deeper insight into the connection of these seemingly quite disparate subjects with the class number and with one another has been gained since then, because no method other than \scn{Dirichlet}'s yet exists that can solve such difficult problems at all.

Although the glory of this great discovery belongs to \scn{Dirichlet} alone, in that he drew it entirely from his own mind, a certain share in it that belongs to \scn{Jacobi} and \scn{Gauss} cannot go unmentioned. Several years earlier, by comparing certain theorems of cyclotomy and of the composition of quadratic forms, \scn{Jacobi} had arrived at the class number for forms whose determinant is a negative prime, more by guessing than by deduction. A series of numerical examples he worked out confirmed his conjecture, and he had therefore published it. But it could not have influenced \scn{Dirichlet}'s discovery, because with his method he could not aim to prove a particular result already given in a finished form. He could aim only to find it, and in such a way that nothing about its form could be determined in advance. \scn{Gauss}, on the other hand, as the papers he left have shown, had long had the complete expression for the class number for negative determinants, which he had found not by induction but probably by a method like \scn{Dirichlet}'s. Yet he never published this result, any more than he published a whole series of the most important and brilliant discoveries that \scn{Abel} and \scn{Jacobi} \DWPage{II}{330}made only later and that were found in his writing desk. This seems to have been due not merely to an inexplicable peculiarity of this extraordinary man, but also, quite possibly, to his not being satisfied in every respect with the methods he had used, and preferring to give nothing rather than give something defective.

\scn{Dirichlet} did not restrict the application of his method in the theory of quadratic forms to the class number, but extended it to all related questions concerning the division of the classes into genera and orders. He thus opened up a new approach to the most interesting section of \scn{Gauss}'s \emph{disquisitiones arithmeticae}, which is also the hardest to understand because of the difficulty of its methods. Moreover, following principles similar to those he used for arithmetic progressions, he proved for quadratic forms as well that every form whose three coefficients have no common factor represents infinitely many primes.

In a later paper on the theory of quadratic forms, he treated the coefficients and variables of the form as complex integers arising from the decomposition of the sum of two squares into imaginary factors. Applying his method to these forms, he found several more new and surprising results. I must single out two of them here, which are of particular significance because they give us a deeper view of the most hidden properties of forms of higher degree. The class number of quadratic forms with complex coefficients is expressed by series that can be summed not by circular functions but by lemniscatic functions, a point that \scn{Dirichlet} unfortunately only indicated and did not work out in full. Here, then, the lemniscatic functions stand in the same relation to the solutions of the corresponding \scn{Pell} equation, or, more generally, to the units, as the circular functions do to the units of noncomplex quadratic forms. Since the forms considered here can also be understood as decomposable forms of the fourth degree in four variables, this result points more generally to a close and still unexplored connection between certain forms of higher degree and particular, specifically periodic, transcendental functions of analysis\DWPage{II}{331}. Further, \scn{Dirichlet} found that in the special case in which the determinant is a noncomplex number, the class number of these complex quadratic forms is a product of two factors, each of which gives a class number for noncomplex forms of the same determinant: one for the negative determinant, the other for the positive. This example first revealed the more general character of these expressions, which appears again in all the class numbers later determined for forms of higher degree: they consist of two essentially different integer factors, one determined by the units alone, the other by power residues relative to the determinant.

For decomposable forms of higher degree whose linear factors contain no irrationalities other than roots of unity for a prime exponent, \scn{Dirichlet} determined the class number during his stay in Italy, but unfortunately he published none of this work.

Finally, I must also mention the interesting new results that \scn{Dirichlet} found by applying his method to determine the mean values, or asymptotic laws, of the integer-valued functions that occur throughout the theory of numbers and whose values seem to follow no rule at all. These results concern the question, already taken up by \scn{Euler}, \scn{Legendre}, and \scn{Gauss}, of how frequently primes occur in the sequence of natural numbers. They concern, further, the mean values indicated by \scn{Gauss} for the class number of quadratic forms and for the number of their genera, as well as several functions that arise in the elementary theory of numbers and have to do with the divisors and remainders of numbers. Curiously, it was in this very kind of investigation, to which an analytic treatment seems particularly well suited, that \scn{Dirichlet}, through his continued efforts, managed in many cases to replace the analytic methods with purely arithmetical ones and in this way to find some further new and surprising results. I will cite just one of them here: when a given number is divided by all smaller numbers, remainders less than half the divisor occur on average much more often than those greater than half the divisor.

The investigations mentioned above, into certain forms of higher degree in several variables, led \scn{Dirichlet} to the general theory of decomposable forms of all degrees, which is essentially identical with \DWPage{II}{332}the general theory of the complex numbers that \scn{Gauss} introduced into mathematics. What he published on this important subject is admittedly limited to a few short communications, written in outline, in the Monthly Reports of our Academy. Even so, they contain not only the general guiding ideas but also solutions to the chief difficulties at the foundations of the theory. In particular, the theorems on units and the main steps of their proofs are given so fully that it should be possible to work out this part of the theory entirely in the spirit of its originator. How much mathematics would gain from a full treatment of this general theory is already clear from what \scn{Dirichlet} gave us of it. For here we find again the most essential and beautiful properties of the more specialized theories in question, including in particular those of quadratic forms. At the level of generality proper to their nature, these properties do not take on a more complicated form; on the contrary, it is only when they are stripped of the inessential features that cling to all special cases that they can be seen in their true simplicity and grandeur.

The lectures on the theory of numbers that \scn{Dirichlet} introduced at our university, the first to be given at any German university, led him also to devote particular effort to the more elementary parts of the subject and especially to simplifying \scn{Gauss}'s methods and proofs. Among the works of this kind that he not only presented orally to his students but also on occasion published elsewhere, I will mention first his new treatments of two of \scn{Gauss}'s proofs of the law of quadratic reciprocity. One is the first proof, given in the Disquisitiones. Even in \scn{Dirichlet}'s clear and apt treatment, it is less simple than other proofs of the theorem and has just one thing in its favor: it requires no tools beyond those of the theory of quadratic residues itself. The other is \scn{Gauss}'s fourth proof, derived by summing certain finite series whose absolute value is very easy to give. The whole difficulty lies in determining the corresponding sign, and \scn{Dirichlet} overcame it by summing these series by means of definite integrals. His new treatment of the theory of composition \DWPage{II}{333}of quadratic forms, published as a paper for an academic occasion, also deserves special mention. In it he derived in the simplest way the theorems that \scn{Gauss} had worked out only with a cumbersome apparatus of formulas: going to the heart of the matter, he looked not at the forms but at the numbers they were to represent. The work already mentioned on the theory of quadratic forms for complex numbers can also be counted here, since its simple methods apply throughout to ordinary quadratic forms as well, so that it serves at the same time as a simple, thorough, and systematic account of this elementary theory. Finally, there are his new proofs of the theorems on the number of decompositions of numbers into four and into three squares, and the general reduction of positive quadratic forms in three variables. This last task had first been carried out by \scn{Seeber}, in an extremely complicated way. In general, one can see that the methods \scn{Dirichlet} used in these works to simplify the theory of numbers and make it more accessible were drawn chiefly from a thorough study of the more general theories. And so the proofs of the theorems rest not on particular and incidental features, but throughout on the essential properties of the concepts in the theory of numbers with which they deal. In this way they bring us, in the particular, to an understanding of the general as well.

\scn{Dirichlet}'s work in mathematical physics and mechanics had its beginnings in \scn{Fourier}'s theory of heat, which, as I noted earlier, was also the source of his first work in analysis. But he published only one paper on the theory of heat itself, a rigorous and simple solution of a problem \scn{Fourier} had already treated: to determine the temperature distribution in an infinitely thin rod when the temperatures at its two ends are given as functions of time.

Later it was the questions \scn{Gauss} had raised and the investigations he had carried out in mathematical physics that interested him most. He chose in particular to study the theory of forces that act inversely as the squares of the distances, and he also gave lectures devoted to this subject at the university. Of the two papers he published on the subject, one solves the following problem: to find the density of an infinitely thin layer of mass \DWPage{II}{334}with which to cover the surface of a sphere so that the potential at every point on it has a given, continuously varying value. \scn{Gauss} had shown that this problem has a determinate solution for every surface, and that for the surface of a sphere the solution could also be worked out analytically. It was particularly important here to examine whether the expression for the density, expanded in spherical harmonics, converges. The expression follows easily from the corresponding one for the given value of the potential, but its convergence did not follow directly from \scn{Dirichlet}'s paper, mentioned earlier, on the convergence of series arranged in spherical harmonics, since the density might even be infinite in places. A close examination shows that the series does not in fact converge in every case. Rather, its convergence is subject to certain conditions, and when these are not met the series does indeed diverge. By carrying out the summations, he then simplifies the final result to the point where no infinite operation is needed other than a double integration. The second paper on this subject is a short one and concerns the potential as such. It gives a new definition of the potential in the sense that \scn{Dirichlet} shows that the familiar equation relating the second partial derivatives, together with certain conditions of continuity and finiteness that the potential and its first derivatives satisfy, determines the potential: no other analytic function satisfies all these conditions. Thus any expression found for a potential can be tested and verified \emph{a posteriori} by differentiation. Since then \scn{Dirichlet}'s successor as professor in Göttingen, Mr.~\scn{Riemann}, has raised this new way of defining analytic functions by conditions of continuity to a principle of analysis in its own right. It has already proved extraordinarily fruitful in his work and seems destined to open a new era in the course analysis has been pursuing of late: forcing its problems to yield not so much to calculation as to thought.

In a similar spirit, \scn{Dirichlet} carried out his investigation of the stability of equilibrium, in which he was the first to prove rigorously that every maximum of the force function really does correspond to a position of stable equilibrium. By using only the original notion of a maximum instead of the analytic rules for finding \DWPage{II}{335}the maxima of functions, he achieved not only the universal validity without exception that all earlier proofs had lacked, but also a wonderful simplicity and clarity.

In his investigations into the motion of fluids, \scn{Dirichlet} gave the first example in which the general differential equations of hydrodynamics were actually integrated. He considered the case of a sphere moving in an infinitely large mass of fluid initially at rest: arbitrary accelerating forces drive the sphere in a fixed direction, and by its motion the sphere sets the fluid itself in motion. He finds the very remarkable result, at odds with the usual ideas about the resistance of fluids, that the resistance the sphere encounters in its motion depends not on its velocity itself but only on the increment in its velocity. Thus when the accelerating forces cease to act on the sphere, the resistance vanishes too, and the sphere moves uniformly in a straight line through the fluid.

Finally, I must also mention the paper on a problem in hydrodynamics, which was \scn{Dirichlet}'s last work. It gives another example of an integration of the general equations of hydrodynamics that is not merely approximate but exact: it determines the motion of a fluid on the assumptions that its individual particles satisfy a certain condition of affinity throughout their motion and that the fluid initially has the shape of an ellipsoid. \scn{Dirichlet} proves that such a motion is indeed possible and that throughout it the fluid retains the shape of an ellipsoid, with the same center but with principal axes that vary in position and length. In the special case of an ellipsoid of revolution, all the integrations can be reduced entirely to quadratures, and the fluid undergoes isochronous oscillations, taking on alternately the shape of a prolate and of an oblate ellipsoid.

Before I turn now from \scn{Dirichlet}'s scientific work back to the account of his life, I have one more general observation to make, prompted by a comparison of his work with \DWPage{II}{336}\scn{Jacobi}'s. These two men worked at the same time for a quarter of a century to advance the mathematical sciences; they were close personal friends and carried on a lively scientific exchange. It is very striking, then, that their writings, though they often concern the same particular branches of mathematics, have scarcely any direct points of contact. With a few very minor exceptions, the particular subjects of their research are entirely different, and it is hard to find even a few examples of either using the other's results in his own investigations. This lack of connection between their writings cannot be adequately explained simply by the different starting points and directions of their mathematical studies and work. The reason, rather, is that both deliberately kept out of fields in which each acknowledged the other's superiority, and that they sought to avoid even the appearance of rivalry.

\scn{Dirichlet} and \scn{Jacobi} first met in person in 1829, when the latter came to Berlin from Königsberg to visit his relatives and friends here. They got to know each other better on a trip they took together to Halle and from there, in the company of Mr.~\scn{W. Weber}, to Thuringia. And since \scn{Jacobi} often spent his vacations in Berlin, they later had further opportunities for closer contact, both as mathematicians and as friends. Later, when \scn{Jacobi} fell dangerously ill and on his doctors' advice had to go to the milder climate of Italy to recover, \scn{Dirichlet}, who had long been planning a trip to Italy, took the opportunity to spend a winter with \scn{Jacobi} in Rome, and set out for the city with his whole family in the fall of 1843. As our colleagues Mr.~\scn{Steiner} and Mr.~\scn{Borchardt} were also spending that same winter in Rome, German mathematics was represented there at the time with great brilliance and breadth. \scn{Dirichlet} stayed in Italy for a year and a half, extended his trip to Sicily as well, and spent the next winter in Florence. On his return he found \scn{Jacobi} in Berlin, for in the meantime, by the grace and generosity of His Majesty the King, the latter had been granted leave from Königsberg and called here so that, without holding any particular office, he could take care of his health and live for science \DWPage{II}{337}alone. Their shared interest in discovering the truth and advancing the mathematical sciences remained the firm foundation of the friendship that united \scn{Jacobi} and \scn{Dirichlet} while they were both living here. They saw each other almost daily and discussed scientific questions, some more general and some more specialized. What kept these insightful discussions fresh and lively was precisely the difference between the points of view from which the two surveyed the whole range of the mathematical sciences. \scn{Jacobi}, who knew how to win the recognition he deserved in every quarter by the wonderful richness of his mind no less than by the depth of his mathematical investigations and the brilliance of his discoveries, had a far wider reputation at the time than \scn{Dirichlet}. The latter had no gift for putting himself forward, and his writings, dealing for the most part only with the hardest problems of the science, had a smaller circle of readers and admirers. No one saw more clearly than \scn{Jacobi} how far the public recognition of \scn{Dirichlet} fell short of his scientific importance, and no one else was at once more skillful and more active in setting that right and winning his friend the recognition he deserved in wider circles too. It was chiefly through his efforts, too, that our Academy kept \scn{Dirichlet} when, in 1846, the government of Baden intended to secure him for the University of Heidelberg. Two letters he addressed on this matter to \scn{Alexander von Humboldt} and to His Majesty the King give, in a few strong and telling strokes, a vivid picture of \scn{Dirichlet}'s scientific greatness and of the irreparable loss that the exact sciences in Prussia, the Academy, the university, and he himself in particular would suffer if \scn{Dirichlet} were to leave our fatherland.

That threatened loss, fortunately averted then, struck us all the harder nine years later, after \scn{Jacobi} and \scn{Gauss} had passed away.

For half a century the University of Göttingen had enjoyed the distinction of having the foremost of all living mathematicians. It was eager to retain that distinction by appointing \scn{Dirichlet} in \scn{Gauss}'s place, and began by asking him whether, and on what terms, he might be willing to accept an offer of appointment there\DWPage{II}{338}. Here \scn{Dirichlet} had a field of activity such as he could hardly expect to find again at another university. His students held him in great esteem, his colleagues had great respect and affection for him, and close family ties bound him to Berlin as well. The only thing that made him want a change in his circumstances was that teaching at the War School divided his energies, which he would gladly have devoted entirely to the university and to science. He was therefore eager to be relieved of his post at the War School and to have the university make up the loss of income. The prospect of an appointment in Göttingen gave him a sure way of achieving his aim, one way or the other. So he replied to the inquiry that he would accept an official offer of appointment from the Royal Hanoverian government unless his position here had been changed to meet his wishes by the time the offer arrived. He told his friends, who did not fail to inform the Royal Ministry, so that steps might be taken in time to avert the threatened loss to our university and the Academy. But the minister, \scn{von Raumer}, was unwilling to decide at once and wanted to wait for an official move from the Royal Hanoverian government. The government promptly sent \scn{Dirichlet} his formal offer through his friend Mr.~\scn{Weber}, a professor in Göttingen, who delivered it in person. When the minister, \scn{von Raumer}, now offered him even more than he had wanted in order to keep him here, it was too late. For \scn{Dirichlet} now regarded himself as bound by what he had said earlier, and no advantages or considerations of any kind could move him to decide otherwise.

In the fall of 1855 he moved from here to Göttingen. He settled there in a pleasantly situated house of his own with a garden and arranged things entirely to his liking. The quiet of the smaller town, which he had not enjoyed since his youth, made up well enough for the outward amenities of big-city life in Berlin. There too he found like-minded men with whom he could form closer ties, and his stature in science and in intellectual life more generally, together with the modesty and integrity of his whole character, soon won him the same general respect he had enjoyed here. At the university he found \DWPage{II}{339}a smaller circle of listeners, it is true, than the one he had left here. But his reputation as a teacher, no less firmly established than his reputation in science, drew to Göttingen many young men seeking advanced training in the mathematical sciences, and some of the university's most distinguished lecturers there also became eager listeners. So his lectures were, in proportion, no less successful there than here. And since the greater leisure he enjoyed also helped him with his mathematical research, which had always been closest to his heart, he was very content in his new position.

In the summer of 1858, when his lectures had ended, he went to Switzerland and stayed in Montreux on Lake Geneva, not so much to rest as to prepare a memorial address on \scn{Gauss} to be delivered before the Göttingen Society of Sciences, and a paper for its Memoirs. He had almost finished this paper on hydrodynamics, the one mentioned earlier, when he was suddenly stricken with an acute heart condition and hurried back at once to his family in Göttingen, where he arrived critically ill. His doctors' skill and the loving care of his family did, fortunately, carry him through the immediate danger to his life. But he had scarcely been able to get up again from his sickbed, and he still needed the utmost rest of body and mind if he was to make the hoped-for full recovery. Then his wife suddenly suffered a stroke and died within a few hours, without his being able to see her again. This unexpected blow made his illness take a turn for the worse again, and after great suffering he succumbed to it on May~5, 1859.

As a person, \scn{Dirichlet} was no less distinguished by the nobility of his character than he was in science by the depth and soundness of his mind. The integrity that filled his whole being and showed itself pure and unclouded in everything he did came from the high moral cultivation of his mind and heart. It was thus directed not toward outward honor but in everything toward true inner honor alone, for which he held a precise and strict standard within himself. The thirst for honors, which seeks outward recognition and finds more satisfaction in appearances than in substance, was entirely foreign to him. Even the scientific honors that learned bodies conferred on him, in the greatest abundance and \DWPage{II}{340}at the highest level, mattered to him for the most part only to the extent that he could see in them the approval of discerning judges and experts. They had no effect, however, on the clear judgment with which he assessed the value of his own achievements, with complete impartiality.

In science, and in the whole of his life as well, the love of truth was the moral foundation of his thinking and his actions. It held the workings of his imagination in check, kept him free from prejudice and self-deception, and let him find full satisfaction only where he could arrive at exact and perfectly certain knowledge. Truth in symbolic form was less congenial to his nature; the truths that announce themselves as results of philosophical speculation, on the other hand, seemed to him in general suspect. He used to say of philosophy that it had one essential defect: unlike mathematics, it had no unsolved problems, and so it was aware of no definite boundary within which it had actually ascertained the truth and beyond which it must, for the time being, be content to know nothing. The greater philosophy's claims to omniscience, the less truth he thought he could trust it to have grasped with perfect clarity. For he knew from his own experience in his science how hard it is to arrive at the truth, and what effort and labor it takes to advance that knowledge even a single step.

A certain shyness that had been characteristic of \scn{Dirichlet} in his youth had ripened in later years into genuine inner modesty. Even then, however, it still showed itself in some respects as a natural diffidence: in particular, he appeared in public only with great reluctance, did not like to take the floor at larger gatherings, and never gave a speech unless it was a duty he could not avoid. He never put himself forward at all, nor did he press his views or judgments on anyone. He held back even when his judgment was sought as an expert, for it was precisely in such cases that he proceeded with the greatest scrupulousness and gave a definite judgment only after considering the matter from all sides. His mind was turned more toward understanding than toward practical affairs, and any striving for influence in the world was foreign to him. And in fact, in his dealings with the world, the only influence he ever exerted was that which a noble and gifted \DWPage{II}{341}man exerts directly, without trying, in the circles to which he belongs.

In his social life and friendships \scn{Dirichlet} always showed that genuine humanity which rests on respecting each person as an individual and leaving people free to have ways and convictions of their own. He had an eye for the good qualities in others and preferred looking for them to dwelling on people's weaknesses and faults. He never made these a subject for self-satisfied mockery and took a stand against them only when they betrayed a lack of honorable feeling. He showed the same humanity in his wide-ranging scientific exchanges with the most eminent and able mathematicians at home and abroad. He preferred to keep up these relations in person rather than by letter, for he did not enjoy writing letters, whereas he liked visiting his acquaintances on his travels and they often sought him out. He always took a very lively interest in the work of others and was glad to talk with them about their particular scientific interests. He taught them by sharing the higher vantage points from which he surveyed the questions at hand, without ever making the superiority of his mind weigh on them.

Almost all the ablest of the younger German mathematicians had attended \scn{Dirichlet}'s lectures. They not only esteemed him as their teacher, to whom they owed the best part of their mathematical education, but were always devoted to him with true love and reverence. Shortly before he died, he spoke beautifully and with dignity of how much he in turn valued his students' love and how he saw it above all as the highest reward of his teaching. When he felt a little better again after one of the last severe attacks of his illness, he expressed a wish to see once more one of his dearest friends, a former student. When word reached him, the friend went to him at once and had the good fortune, on two days when the illness had eased a little, to see his beloved teacher and speak with him. As they parted, \scn{Dirichlet} said to him: It really is worth it to be a professor, if one wins such love.

His success as a teacher, measured outwardly by the number of his listeners, was, especially in the later part of his university career, \DWPage{II}{342}so great that probably no teacher of higher mathematics at a German university can match it. He owed this success to no tricks of teaching, nor to any gift for brilliant delivery, but solely to the inner clarity of his mind, which enabled him to grasp and present even the most difficult subjects in their simple truth. He spared his listeners none of the effort of thought needed for a full understanding of the subject, but he was glad to spare them and himself elaborate and time-consuming calculations, replacing them whenever he could with simple ideas. If we measure his success as a teacher by the scientific ability of the younger mathematicians who were his students and who owe their mathematical education chiefly to him, only \scn{Jacobi}'s work as a teacher can in general be judged equal to his. It may perhaps be rated even higher in one respect: \scn{Jacobi} founded a distinct mathematical school that continues to work in his spirit and in keeping with his outlook, whereas \scn{Dirichlet}'s students tend to pursue different lines of their own.

His own approach to science was so closely bound up with the distinctive qualities of his mind and character that it could not become the common property of a school. He did not care for the well-trodden paths of science that had already been made smooth. He took pleasure, rather, in making the difficulties of principle that these paths tend to skirt the subject of his thought and work. And once he had got to the bottom of them, he did not spend his time spinning out the consequences of the results he had reached, but preferred to work on from them and go deeper, where he found new difficulties to overcome. That is why his writings are not extensive and for the most part consist only of short papers in which he takes up particular problems of science and gets to the very bottom of them. Another especially characteristic feature of his approach to science is the perfect rigor and lucidity of the methods and proofs with which he establishes his results. This quality, to be sure, does no more than meet a demand inherent in the very nature of mathematics, yet even among the greatest mathematicians it is rarely found in its full purity. In analysis in particular it was only through \scn{Gauss} that it came into its own, and it is still so far from being common practice that even \scn{Jacobi}'s writings show a lack of it in \DWPage{II}{343}certain places, as he himself openly admitted.

\scn{Dirichlet} kept himself and his writings free of such shortcomings chiefly through the love of pure and perfectly certain truth that was characteristic of him, but also through the way he worked and the care with which he wrote. The clarity and precision of his thinking and the unusual power of his memory let him keep whatever he had once thought through or discovered fully present to his mind at all times, so that he had almost no need of a pen when he worked. Nor did he need any special quiet or leisure for it. On walks, on journeys, at musical performances, and indeed in any situation in which he did not himself have to speak or act, he could carry on his deep speculations as successfully as at his desk. I can give one example: after working in vain for some time on a difficult problem in the theory of numbers, he worked out its solution in the Sistine Chapel in Rome, while listening to the Easter music customarily performed there. When he had found important results, he took the greatest pains to explore from every side how they were connected with one another and with related theorems, so as to find the method of deriving them that was simplest and best suited to the nature of the subject. Only after he had succeeded in this did he set about writing up his work. He usually found it hard to bring himself to do so, but once he began he did it with the greatest care.

Of the results that \scn{Dirichlet} worked out in the last years of his life, very little has been preserved for science, because he had put off writing them up too long. Among the papers he left, the only mathematical manuscript found was that one paper on hydrodynamics, which has recently appeared in the Memoirs of the Göttingen Society. It was edited by Professor \scn{Dedekind}, to whom he himself, before he died, had entrusted its completion. From what he occasionally told individual friends about the subjects of his research, it is clear that, among other things, he had worked out in his head a complete theory of ternary indefinite forms of the second degree. He had also succeeded in taking the approximation given by the \DWPage{II}{344}asymptotic laws a whole order further for a class of functions in the theory of numbers on which we depend to determine how frequently primes occur. And he had found a perfectly rigorous mathematical proof of the stability of the system of the world. There was a great and particularly valuable discovery from the last period of his life: an entirely new, general method for treating and solving the problems of mechanics. He spoke of it just once, in the summer of 1858, and then only to one of his friends, Mr.~\scn{Kronecker}, with whom he was on the closest terms in science and in friendship. He himself had attached quite exceptional importance to this discovery and had asked Mr.~\scn{Kronecker} not to speak of it to anyone for the time being. And so only after \scn{Dirichlet}'s death did he tell his friends what he had learned from him about it. He reported in particular that the method did not aim to reduce the integrations of the differential equations in question to quadratures, since this means of solving the problems of mechanics, which \scn{Jacobi} had tried, was too limited. The procedure, rather, consisted in a step-by-step approximation, with each new step giving at the same time a fuller and more exact insight into the nature of the motions determined by the conditions of the problem. Finally, the theory of small oscillations offered some guidance in finding this method.

I will give voice to the sorrow over these losses to science, which may not be made good for a long time and whose extent we can judge well enough from the hints we have, only by recalling what \scn{Dirichlet} himself said in his memorial address on \scn{Jacobi} about the latter's unfinished works: Death, which took him from his work too soon, denied science such great gains!

\DWRule

\DWItemTitle{28_hindous}{XXVIII}{345}{Memoir on the geometry of the Hindus}{\textup{by Mr.~\scn{Chasles}.}\footnotemark}{Memoir on the geometry of the Hindus}%
\footnotetext{This is a faithful copy of a manuscript in G.~Lejeune Dirichlet's own hand. It was found among the papers he left, in the correspondence between Lejeune Dirichlet and Alexander von Humboldt, and was probably written for the historical second volume of the ``Kosmos.''\Sig{F.}}%
\DWRule[0.14\linewidth]

Mr.~\scn{Chasles} takes issue with the prevailing view that the geometrical part of the works of \scn{Brahmagupta} and of the later \scn{Bhaskara} should be taken as a complete account of Indian geometry. He sees in it instead a special theory, that of the quadrilateral in a circle. It must be admitted, to be sure, that the propositions in these writings do not form a connected chain building up from the ultimate axioms. But nothing seems to me to prove that a rigorous justification proceeding step by step, such as we admire so much among the Greeks, answered the same need in India. Rather, it may seem more in keeping with the imaginative spirit of the East not to analyze truths accessible to direct intuition any further or reduce them to simpler ones. For example, while among the Greeks the proportionality of the sides of equiangular triangles appears as the result of a long chain of inferences, in the East the same truth may have been taken as given by \emph{intuition} and hence as needing no further reduction. It is indeed clear to anyone, even someone who has never reflected on mathematics, that any figure can be enlarged or reduced to any degree without altering the ratios of its dimensions. This \emph{reduction of propositions to what can be grasped directly \DWPage{II}{346}by intuition} strikes me as a very remarkable feature of Indian geometry. A particularly striking example of this kind is the proof (the second one) that \scn{Bhaskara} gives for the Pythagorean theorem. One need only look at his figures to be convinced at a glance of a theorem for which \scn{Euclid} needs a great deal of preparation. A second feature of Indian geometry, which in a sense is the opposite of the first and contains the germ of modern mathematics, is the use of the arithmetical element, which the Greeks carefully kept out of their presentations, though probably not out of their investigations. Geometry and arithmetic appear in the East completely intermingled and lend each other support.

Although Indian geometry, as it appears in the works just named, cannot compare either in scope or in inner beauty with the magnificent edifice of the Greek school, it is not without \emph{results that seem not to have been known to the Greeks} and that are due particularly to the free use of calculation. Among these, Mr.~\scn{Chasles} singles out as hitherto entirely overlooked the elegant formula that gives the area of a \emph{quadrilateral inscribed in a circle} from its four sides. The analogous formula for the triangle, which earlier writers had regarded as a discovery peculiar to the East, is found, as Mr.~\scn{Chasles} seems to have been the first to show, in the writings of the elder \scn{Heron}, naturally in geometrical dress.

It is most remarkable (\emph{Mémoire}, p.~12) that in \scn{Brahmagupta}'s work the correct formula for the triangle and the quadrilateral is preceded by a description of another, incorrect procedure for finding the area, and that this other procedure, which \scn{Brahmagupta} expressly calls wrong, was in use both among the Romans and later on. It seems to follow that the incorrect rule originated in the West, made its way to the East, and was refuted there.

\par\nopagebreak\medskip
\noindent\hfill\scn{Dirichlet}.\par
\DWRule

\DWItemTitle{29_observations}{XXIX}{347}{Remarks on the most suitable way to combine observations for finding unknown elements.\footnotemark}{}{Remarks on the most suitable way to combine observations}%
\footnotetext{The following note seems to be a fuller version of the paper published in vol.~I, p.~281 of this edition of G.~Lejeune Dirichlet's works.\Sig{F.}}%
A problem that comes up often in applications of mathematics, especially in practical astronomy, is to find from experience the elements or constants that occur in the analytical expression of a phenomenon. If the observations we have to use were capable of absolute accuracy, the question would be purely mathematical. It would suffice to compare as many observations with the analytical law as there are unknown elements in it, and we would have the equations needed to determine the unknowns. But errors of observation are unavoidable, so this procedure, which assumes no more observations than there are elements to be found, can be taken only as a first approximation. It is natural to try to make up in the number of observations for what they lack in accuracy, and to combine them so that their errors cancel one another as far as possible. The arithmetic mean, the simplest way of combining them, has always been used by observers, but only recently has the procedure been examined more thoroughly. \scn{Lagrange} showed in 1779\footnote{Lagrange's collected papers show that this paper appeared not in 1779 but in 1770--1773, in the \emph{Miscellanea Taurinensia}, vol.~V.\Sig{F.}}, in a paper entitled ``\emph{Sur l'utilité de la méthode de prendre le milieu}'' [On the usefulness of the method of taking the mean], how, under certain \DWPage{II}{348}assumptions about the law of errors to which the individual observations are subject, one can determine the probability that the error of the arithmetic mean falls within given limits. He thus laid the first foundation for answering the question of which combination of observations deserves preference over all the others.

For my purpose I need not describe in more detail the many important investigations to which this subject later gave rise. It would be all the more unnecessary to do so since our esteemed colleague, Mr.~\scn{Encke}, to whom we owe interesting papers on this theory, has set out with great clarity, in one of them, the different points of view from which the combination of observations has been considered.~--- I therefore refer to that paper for the history and will discuss in a little more detail only the point of departure for the considerations I wish to lay before the Academy. My remarks concern the way \scn{Laplace} justifies the method of least squares in the ``\emph{Théorie analytique des probabilités}''. At the end of the chapter devoted to this investigation\footnote{Théorie analytique des probabilités, Book~II, Chap.~IV, No.~24, p.~348 (3\textsuperscript{rd} ed.); Oeuvres complètes, vol.~VII, p.~353.\Sig{F.}}, he himself puts it roughly as follows:

``If the elements we seek are already known approximately, as we can always assume, their corrections are the actual unknowns, and the equations of condition given by the observations become linear in them. If the final equations are also to be linear, the only way to combine the equations of condition is to multiply them in turn by factors, taking zero for the factors of the equations that are not to be used, and then to add them to form a final equation. A second system of factors gives a second final equation, and so on, until there are as many final equations as there are elements. Now it is clear that the factors must be chosen to make the mean error of each element, that is, the integral of each possible error multiplied by its probability, a minimum. With a small number of observations, the factors to be chosen depend on the law of errors to which the observations are subject.~--- But if the observations are very numerous, as is usually the case in astronomy, \DWPage{II}{349}this dependence disappears, and theory shows that the most advantageous factors coincide with those of the method of least squares. This method is therefore preferable to all others when the equations of condition are numerous, provided we are to use only linear final equations.''

When we use analysis to find the most advantageous system of factors, there is a further restriction besides the one just stated, which seems in a sense to be dictated by practice: the factors are to depend only on the coefficients of the elements, and not at all on the constant terms in the equations of condition, which are affected by errors of observation. If we remember that these coefficients are given entirely by the circumstances under which the observations are made, for example by the time at which they take place, we see at once, if for simplicity we restrict ourselves to one element, that \scn{Laplace}'s analytical treatment really addresses the following problem:

Observations are to be made at times fixed in advance. Which, then, of all the systems of factors specified in advance as to magnitude and order should we expect to give the best determination of the unknown element when applied?

If\footnote{The paper published in vol.~I, p.~281 of this edition of G.~Lejeune Dirichlet's works begins here (not word for word).\Sig{F.}} we chose not to accept this second restriction and instead took the actual results of the observations into account in choosing the factors, we would easily find that, however numerous the observations, the factors to be chosen still depend on the law of errors and so cannot be expressed when that law is unknown. But it would be quite wrong to conclude from this that without knowing the law of errors we cannot specify systems of factors that in general promise results as good as those of the method of least squares, whose factors, as is well known, are proportional to the coefficients of the element in the individual equations of condition. I will try to show this in the simplest case, in which we directly \DWPage{II}{350}observe the quantity to be determined and the result of the method of least squares reduces to the arithmetic mean.

Imagine a large odd number $(2n+1)$ of observations, and let $B_1, B_2, \ldots, B_{2n+1}$ denote, ordered by size, the values the observations give for the unknown $u$ to be determined. We can then take for $u$ the $B$ that occupies the middle position, or has index $n+1$. This long familiar procedure is obviously a special case of the linear treatment of the equations of condition. It takes this form if we set all the factors equal to zero except the one multiplying the $(n+1)^{\mathrm{th}}$ equation, which remains arbitrary and can, for example, be taken equal to $1$. ---

It is just as clear, however, that this system of factors is not among those that \scn{Laplace} compares in order to find the one from whose use the most advantageous result may be expected. In the method just described the factors are indeed independent in magnitude of the values $B_1, B_2, \ldots$, but when we use them we do take account of these values, which are known only after the observations have been made. The equation of condition that is multiplied by unity, that is, used by itself to determine the unknown $u$, is the one in which $B$ is in the middle of all the others when ordered by size.

\scn{Laplace} mentions this procedure (\emph{Introd.} p.~56) and adds that using it brings us indefinitely closer to the true value of $u$ as the number of observations increases, but that the arithmetic mean is preferable as the most advantageous method. This claim did not seem evident to me, because the way \scn{Laplace} justifies the arithmetic mean offers no comparison at all with this procedure and thus leaves it entirely undecided which of the two methods deserves preference. I have therefore tried to compare the two procedures in terms of the error we have to reckon with in each. For the arithmetic mean, \scn{Laplace} determined the limits within which its error falls with a given probability. For the other procedure the same method presents little difficulty and leads to a very simple result. Comparing it with the result for the arithmetic mean, we \DWPage{II}{351}find that, for the same probability, the limits of error for the results of the two methods stand in a constant ratio, that is, one independent of that probability, without its being possible to decide in general which method gives narrower limits of error. It is the ratio of two constants, both of which depend on the unknown law of errors of the observations. The constant for the arithmetic mean is expressed by an integral extending over the whole error curve, while the one for the other procedure is determined solely by the ordinate at the origin of coordinates.

\DWRule

\DWItemTitle{30_indet}{XXX}{352}{Note on a theorem of indeterminate analysis.}{}{Note on a theorem of indeterminate analysis}

\DWRule[0.14\linewidth]

I read in the summary of the sessions of the Academy of Sciences, printed in the Annales de Chimie et de Physique: ``Mr.~\scn{Lamé} presents a memoir on the impossibility of the equation $x^5 + y^5 = 2^n z^5$ in integers''. This reminds me of a theorem of the same kind that I came across more than a year ago, and here is its statement.

The equation $x^3 \pm y^3 = 2^n z^3$ is impossible in positive integers.

To prove this theorem, it is enough to prove the impossibility of these three equations
\begin{equation*}\tag{$a$}
  x^3 \pm y^3 = z^3,\qquad x^3 \pm y^3 = 2z^3,\qquad x^3 \pm y^3 = 4z^3.
\end{equation*}
For if we were to suppose $x^3 \pm y^3 = 2^n z^3$, with $n$ being $=$ or $> 3$, we would only have to put $n = 3k + r$, where $r$ is one of the numbers $0, 1, 2$. This would change the preceding equation into $x^3 \pm y^3 = 2^r(2^k z)^3$, which falls under one of equations~($a$), assumed impossible.

The impossibility of the first two of equations~($a$) has long been proved, as can be seen in the second volume of \scn{Euler}'s Algèbre or in Mr.~\scn{Legendre}'s théorie des nombres. I therefore have only the third to consider.

Suppose, if possible, that $x^3 \pm y^3 = 4z^3$. If we assume, as we may, that $x, y$ are relatively prime, they must both be odd. Putting $x = p + q$ and $\pm y = p - q$, we find that $p$ and $q$ are relatively prime integers and, moreover, that one is even and the other odd. Substituting the preceding values gives the equation $p(p^2 + 3q^2) = 2z^3$, which shows that it is $p$ that must be even, since otherwise the left-hand side would be odd. Thus $\frac{p}{2}$ is \DWPage{II}{353}an integer, and we have $\frac{p}{2}(p^2 + 3q^2) = z^3$. Two cases must now be distinguished, according as $p$ is or is not divisible by $3$.

First case.~--- If $p$ is not divisible by $3$, $\frac{p}{2}$ and $p^2 + 3q^2$ are relatively prime, and since their product is a cube, each of them must be a cube. To make $p^2 + 3q^2$ a cube in the most general way, as is known, we need only put $p = m^3 - 9mn^2$, $q = 3m^2 n - 3n^3$. From what has been said about $p$ and $q$, it is easy to see that $m$ must be relatively prime to $n$, and moreover must be even and not divisible by $3$. It follows that the three factors on the right-hand side of the equation
\[
  \frac{p}{2} = \frac{m}{2}(m + 3n)(m - 3n)
\]
are relatively prime to one another. Their product $\frac{p}{2}$ has to be a cube, so each factor must be a cube. We therefore have
\[
  \frac{m}{2} = \alpha^3,\qquad m + 3n = \beta^3,\qquad m - 3n = \gamma^3,
\]
from which we derive the equation $\beta^3 + \gamma^3 = 4\alpha^3$, which is like the first one, $x^3 \pm y^3 = 4z^3$, but expressed in much smaller numbers.

Second case. If $p$ is divisible by $3$, put $p = 3r$, and $r$ will, like $p$, be even and relatively prime to $q$. We then have $\frac{9r}{2}(q^2 + 3r^2) = z^3$. It is easy to see that the two factors on the left are relatively prime, so each of them must be a cube. To make $q^2 + 3r^2$ a cube, put, as in the first case, $q = m^3 - 9mn^2$, and $r = 3m^2 n - 3n^3$. We can check that $n$ must be relatively prime to $m$, and furthermore even. Thus $\frac{n}{2}$ is an integer and we have $\frac{9r}{2} = 27\frac{n}{2}(m + n)(m - n)$. The factors $\frac{n}{2}$, $m + n$, $m - n$ are relatively prime to one another by what we have just said about $m$ and $n$. Their product multiplied by the cube $27$ must be a cube, so each of them must be a cube. We therefore have $\frac{n}{2} = \alpha^3$, $m + n = \beta^3$, $m - n = \gamma^3$, and consequently $\beta^3 - \gamma^3 = 4\alpha^3$, an equation like the proposed one, $x^3 \pm y^3 = 4z^3$, but expressed in much smaller numbers.

We conclude from this, in the usual way, that the proposed equation is impossible.

\DWItemTitle{31_bernoulli}{XXXI}{354}{Proof of Bernoulli's theorem.\footnotemark}{}{Proof of Bernoulli's theorem}%
\footnotetext{The note above gives a faithful transcription of a manuscript that clearly was not written in a form ready for print.\Sig{F.}}%
Let $l$ denote the sum of the terms in the expansion of $(p+q)^n$ (where $p+q=1$) from the one containing $q^h$ to the one containing $q^{h'}$. It is easy to see that
\begin{equation}
  l = \frac{1}{2\pi}\int_{-\pi}^{+\pi}[p+qe^{z\sqrt{-1}}]^n e^{-(h+h')\frac{z}{2}\sqrt{-1}}\frac{\sin(h'-h+1)\frac{z}{2}}{\sin\frac{z}{2}}\,dz.
  \tag{1}
\end{equation}
This expression can be put in the following form by setting $h=b-c$, $h'=b+c$:
\begin{equation}
  l = \frac{1}{\pi}\int_0^\pi [p^2+q^2+2pq\cos z]^{\frac{n}{2}}\cos(n\psi-bz)\frac{\sin(c+\frac{1}{2})z}{\sin\frac{z}{2}}\,dz,
  \tag{2}
\end{equation}
where
\[
  \psi = \arctg\frac{q\sin z}{p+q\cos z}.
\]
From this we get
\begin{equation}
  \psi = qz - Qz^3 + \text{etc.}
  \tag{3}
\end{equation}
if for brevity we write
\[
  Q = \tfrac{1}{3}q^3 - \tfrac{1}{2}q^2 + \tfrac{1}{6}q.
\]

\begin{equation}
\left\{\begin{aligned}
  \log(p^2+q^2+2pq\cos z)^{\frac{n}{2}}
    &= -\frac{n}{2}pqz^2 + n\left(\frac{pq}{24}-\frac{p^2q^2}{4}\right)z^4 + \cdots\\
  (p^2+q^2+2pq\cos z)^{\frac{n}{2}}
    &= e^{-\frac{n}{2}pqz^2}\left(1 + n\left(\frac{pq}{24}-\frac{p^2q^2}{4}\right)z^4 + \cdots\right).
\end{aligned}\right.
\tag{4}
\end{equation}

\begin{equation}
  \frac{1}{\sin\frac{z}{2}} = \frac{2}{z}\left(1+\frac{z^2}{24}+\cdots\right).
  \tag{5}
\end{equation}

\begin{multline}
  l = \frac{2}{\pi}\int dz\,e^{-\frac{n}{2}pqz^2}\frac{\sin(c+\frac{1}{2})z}{z}\left(1+\frac{z^2}{24}+nkz^4+\cdots\right)\\
  \cos((nq-b)z-nQz^3+\cdots).
  \tag{6}
\end{multline}

\leavevmode \DWPage{II}{355}Let\footnote{From this point on, the manuscript is in German.\Sig{F.}} $nq=b$ and $c+\frac{1}{2}=\gamma\sqrt{n}$, $z=\frac{\varphi}{\sqrt{n}}$. Then we have
\begin{multline}
  l = \frac{2}{\pi}\int d\varphi\,e^{-\frac{pq}{2}\varphi^2}\frac{\sin\gamma\varphi}{\varphi}\left(1+\frac{\varphi^2}{24n}+\frac{k\varphi^4}{n}+\cdots\right)\\
  \left(1-n^2\frac{Q\varphi^6}{n^3}+\cdots\right)
  \tag{7}
\end{multline}
and
\begin{equation}
  l = \frac{2}{\pi}\int_0^\infty d\varphi\,e^{-\frac{pq}{2}\varphi^2}\frac{\sin\gamma\varphi}{\varphi}
    = \frac{2}{\sqrt{\pi}}\int_0^{\frac{\gamma}{\sqrt{2pq}}} e^{-u^2}\,du.
  \tag{8}
\end{equation}
The probability that, in a . . . . . made up of $n$ simple events, $B$ (whose probability is $q$) lies between
\[
  qn \pm \gamma\sqrt{n}
\]
is therefore
\[
  \frac{2}{\sqrt{\pi}}\int_0^{\frac{\gamma}{\sqrt{2pq}}} e^{-u^2}\,du.
\]
Or, setting $\frac{\gamma}{\sqrt{2pq}}=\beta$,
\[
  \frac{2}{\sqrt{\pi}}\int_0^\beta e^{-u^2}\,du
\]
is the probability that $\frac{Q}{n}$ lies between
\[
  q \pm \beta\sqrt{2pq}\sqrt{n}.
\]

\par\Needspace{7\baselineskip}%
\DWSection{REMARKS ON THE PRECEDING PAPER.}

1) Formula (1) can be verified as follows:
\[
  l = \frac{1}{2\pi}\int_{-\pi}^{+\pi}[p+qe^{zi}]^n e^{-(h+h')\frac{zi}{2}}\frac{\sin(h'-h+1)\frac{z}{2}}{\sin\frac{z}{2}}\,dz.
\]
To put the value given by
\[
  l = \sum_{\alpha=0}^{n}\frac{n_\alpha}{2\pi}p^{n-\alpha}q^\alpha\int_{-\pi}^{+\pi}e^{zi\alpha}e^{-(h+h')\frac{zi}{2}}\frac{\sin(h'-h+1)\frac{z}{2}}{\sin\frac{z}{2}}\,dz
\]
in another form, we set
\[
  J_\alpha = \frac{1}{2\pi}\int_{-\pi}^{+\pi}e^{zi\alpha-(h+h')\frac{zi}{2}}\frac{\sin(h'-h+1)\frac{z}{2}}{\sin\frac{z}{2}}\,dz
\]
\DWPage{II}{356}or
\[
  J_\alpha = \frac{1}{2\pi}\int_{-\pi}^{+\pi}e^{zi\alpha-(h+h')\frac{zi}{2}}\frac{e^{(h'-h+1)\frac{zi}{2}}-e^{-(h'-h+1)\frac{zi}{2}}}{e^{\frac{zi}{2}}-e^{-\frac{zi}{2}}}\,dz.
\]
Make the substitution
\[
  e^{zi} = u;
\]
then
\[
  J_\alpha = \frac{1}{2\pi i}\int u^{\alpha-1-h'}(1+u+u^2+\cdots+u^{h'-h})\,du,
\]
where we integrate around the circumference of the unit circle enclosing $u=0$.

We see from this that
\[
  J_\alpha = 0,\quad \text{if }\alpha < h\text{ or }\alpha > h'
\]
and
\[
  J_\alpha = 1,\quad \text{if }h \leqq \alpha \leqq h'.
\]
So we do indeed have
\[
  l = n_h p^{n-h} q^h + n_{h+1} p^{n-h-1} q^{h+1} + \cdots + n_{h'} p^{n-h'} q^{h'}.
\]

2) Setting
\[
  h = b - c,\qquad h' = b + c
\]
in (1) gives
\[
  l = \frac{1}{2\pi}\int_{-\pi}^{+\pi}(p+qe^{iz})^n e^{-bzi}\frac{\sin(c+\frac{1}{2})z}{\sin\frac{z}{2}}\,dz.
\]
Denoting the modulus of $p+qe^{zi}$ by $P$ and its argument by $\psi$, we find
\[
  l = \frac{1}{2\pi}\int_{-\pi}^{+\pi}(P^2)^{\frac{n}{2}}e^{n\psi i - bzi}\frac{\sin(c+\frac{1}{2})z}{\sin\frac{z}{2}}\,dz,
\]
so (2) follows:
\[
  l = \frac{1}{\pi}\int_0^\pi [p^2+q^2+2pq\cos z]^{\frac{n}{2}}\cos(n\psi-bz)\frac{\sin(c+\frac{1}{2})z}{\sin\frac{z}{2}}\,dz.
\]

3) On (6). We have
\begin{multline*}
  l = \frac{2}{\pi}\int_0^\pi dz\,e^{-\frac{n}{2}pqz^2}\frac{\sin(c+\frac{1}{2})z}{z}
      \left[1+n\left(\frac{pq}{24}-\frac{p^2q^2}{4}\right)z^4+\cdots\right]\\
      \times\left[1+\frac{z^2}{24}+\frac{7z^4}{5760}+\cdots\right]\cdot\cos((nq-b)z-nQz^3+\cdots),
\end{multline*}
and hence
\begin{multline*}
  l = \frac{2}{\pi}\int_0^\pi dz\,e^{-\frac{n}{2}pqz^2}\frac{\sin(c+\frac{1}{2})z}{z}
      \left[1+\frac{z^2}{24}+n\left(\frac{pq}{24}-\frac{p^2q^2}{4}\right)z^4+\frac{7z^4}{5760}+\cdots\right]\\
      \cdot\cos((nq-b)z-nQz^3+\cdots);
\end{multline*}
thus, to get the formula given in the text, we must set
\[
  nk = n\left(\frac{pq}{24}-\frac{p^2q^2}{4}\right) + \frac{7}{5760}.
\]

\leavevmode \DWPage{II}{357}4) In (7), $\frac{Q^2}{2}$ must replace $Q$, so the formula must read:
\begin{multline*}
  l = \frac{2}{\pi}\int_0^{\pi\sqrt{n}} d\varphi\,e^{-\frac{pq}{2}\varphi^2}\frac{\sin\gamma\varphi}{\varphi}
      \left(1+\frac{\varphi^2}{24n}+k\frac{\varphi^4}{n}+\cdots\right)\\
      \left(1-\frac{n^2Q^2\varphi^6}{2n^3}+\cdots\right).
\end{multline*}

5) In (8) it is assumed, to begin with, that $n$ is very large. To verify the second part of the equation, start from the familiar formula
\[
  \int_0^\infty e^{-x^2}\cos 2\alpha x\,dx = \frac{\sqrt{\pi}}{2}e^{-\alpha^2}.
\]
It follows that
\[
  \frac{d}{d\alpha}\int_0^\infty e^{-x^2}\frac{\sin 2\alpha x}{x}\,dx = 2\int_0^\infty e^{-x^2}\cos 2\alpha x\,dx = \sqrt{\pi}e^{-\alpha^2}.
\]
And since $\int_0^\infty e^{-x^2}\frac{\sin 2\alpha x}{x}\,dx$ vanishes for $\alpha=0$, we get
\[
  \int_0^\infty e^{-x^2}\frac{\sin 2\alpha x}{x}\,dx = \sqrt{\pi}\int_0^\alpha e^{-u^2}\,du.
\]

With $x=\varphi\sqrt{\frac{pq}{2}}$ and $\alpha=\frac{\gamma}{\sqrt{2pq}}$, this gives (8).

6) In the third line from the end of the paper, on p.~355, the letter $Q$ is used in a different sense from the one it had earlier on page~354, in eqs.~(3), (6), and (7), namely for the occurrence of $B$, that is, for the number of the $n$ trials in which the event $B$ (whose probability is $q$) occurs; $l$ is the probability that this $Q$ is at most $h'$ and at least $h$, that is, that
\[
  h = b - c \leqq Q \leqq b + c = h',
\]
or (once we have chosen $b=qn$ and $c+\frac{1}{2}=\gamma\sqrt{n}$) that $Q$ lies between the limits
\[
  qn \pm (\gamma\sqrt{n}-\tfrac{1}{2})
\]
or, with the limits rounded off,
\[
  qn \pm \gamma\sqrt{n}.
\]

For this reason, in the next-to-last line of the text, $\sqrt{n}$ belongs not in the numerator but in the denominator; $l$ is the probability that the ratio $\frac{Q}{n}$ will lie between
\[
  q \pm \frac{\gamma}{\sqrt{n}} = q \pm \frac{\beta\sqrt{2pq}}{\sqrt{n}}.
\]
\par\noindent\hfill F.\par \DWRule

\DWItemTitle{32_preisfrage}{XXXII}{358}{Prize question of the Physical-Mathematical Class of the Royal Prussian Academy of Sciences for the jubilee of the accession of King Frederick II, for the year 1844.\footnotemark}{Announced on the anniversary of the accession of Frederick~II, May~31, 1840.}{Prize question of the Royal Prussian Academy of Sciences (1844)}%
\footnotetext{As the minutes of the Physical-Mathematical Class for 1840 show, the Academy set the above prize question at the suggestion of Lejeune Dirichlet.\Sig{F.}}%
The theorem that science owes to \scn{Abel}, equally remarkable for its generality and its simplicity, seems to contain the germ of a complete theory of all integrals whose element is an algebraic function of the variable. For the simplest forms of this function, \scn{Abel}'s theorem reduces to the long-known fundamental equations of trigonometric and elliptic functions. From the scope and importance that the theory of these two kinds of transcendental functions has acquired through the repeated efforts of mathematicians, we can already infer with considerable confidence the future significance of the general theory for which \scn{Abel}'s discovery paved the way. What has been accomplished so far on the foundation he laid, chiefly by \scn{Legendre}, \scn{Jacobi}, and \scn{Richelot}, can be taken as a first, important beginning of an extensive discipline that will no doubt long give analysts material for the most comprehensive investigations. For these investigations the analogy that \DWPage{II}{359}the subject bears to similar but simpler transcendental functions, already studied so extensively, seems to offer a powerful aid. We may expect all the more success from using it since the recent complete recasting of the theory of elliptic functions has made it more like the earlier theory of circular functions.

Although the extension and enrichment of the integral calculus just mentioned, like all the more significant discoveries in analysis, came not from a single thought but from several thoughts working together and supporting one another, one of them seems to deserve the most weight, for it did more than any other to bring about this transformation and pervades every part of the new theory. Whereas earlier investigators treated the elliptic integral as a function of its amplitude, the new approach takes essentially the opposite point of view and treats the amplitude, or rather certain trigonometric combinations of it, as functions of the integral. This is just how the most important properties of the transcendental functions that depend on the circle had been found earlier, by treating sine and cosine as functions of the arc rather than the arc as a function of them. The many brilliant results of this new treatment make it most desirable to apply the same point of view to the more complicated transcendental functions that \scn{Abel} introduced into science and whose fundamental properties he established. \scn{Jacobi} has already taken a substantial step in this direction by showing that the inverse functions corresponding to the \scn{Abel}ian integrals contain two or more variables and have the remarkable property of being quadruply or more highly periodic. This result casts an entirely new light on the nature of these transcendental functions, but at the same time shows the full extent of the difficulties that stand in the way of a complete representation of these inverse functions and that must be overcome if the theory of \scn{Abel}ian transcendental functions is to reach the same level of development already attained by the theory of elliptic functions.

Convinced of the benefits that the further \DWPage{II}{360}development of this theory is bound to bring to analysis, the Royal Academy, prompted by the commemoration of the accession of Frederick II to open an extraordinary prize competition, believes it is making a choice worthy of the occasion in proposing this subject for mathematicians to work on. It therefore asks for: \begin{quote} ``A detailed investigation of the \scn{Abel}ian integrals, and especially of the functions of two or more variables that are to be taken as their inverse functions.'' \end{quote}

The Academy refrains from specifying more closely how far the investigation should go, since only the work itself can decide whether \scn{Abel}ian integrals can already be investigated successfully in their full generality, or whether one must begin by restricting oneself to particular classes of them, perhaps even to the class that comes immediately after the elliptic functions. \DWRule

\DWItemTitle{33_quadratur}{XXXIII}{361}{On squaring the circle.\footnotemark}{}{On squaring the circle}%
\footnotetext{The fragment above, in Dirichlet's own hand, seems to be a draft of a talk for a general audience that Dirichlet meant to give, or may even have given.\Sig{F.}}%
It is a most remarkable fact that, for all the great advances mathematics has made over the last few centuries---advances that have, one may say, exceeded all expectations---several questions that must have arisen in the earliest times, and in fact are almost as old as the science itself, remain undecided to this day despite every effort. ---

One of these problems is that of squaring the circle, which was already famous among the Greeks for its difficulties. The ancients sought to solve all problems by purely geometrical construction. So to solve the problem at hand, if we take it in the same sense as the Greek mathematicians did, we would have to show by what geometrical construction the side of the square having the same area as a given circle can be derived from the radius of that circle. Here the question arises whether such a derivation is possible at all. To answer it completely, we must either give the construction that yields the side or show that the side of the square cannot be determined from the radius by geometrical means. There have been many attempts to use the fruitful methods devised by modern mathematicians, which have led to so many results the ancients, with their limited means, had to regard as unattainable, to settle this question too. So far none has completely \DWPage{II}{362}succeeded. But before turning to the only satisfactory result to come out of these efforts, I need to say briefly what form the question takes when we put it into the language customary among modern mathematicians.~--- By squaring the circle we mean (as noted earlier) deriving from the radius of a given circle the side of the square that has the same area as the given circle. This derivation must be by geometrical construction, the name we give, as we know, to any combination, provided it is finite, of the following simple constructions or operations: ``Drawing a straight line through two given points'' and ``Drawing a circle whose center and radius are given''. ---

Analytic geometry shows in detail that if one line can be derived from another in the way just specified, the ratio of the two lines can be represented by an expression in which, apart from the four fundamental operations of arithmetic, the only operations are one or more extractions of square roots. Conversely, if such an expression is given, we can always find by geometrical construction a line that stands to a given line in the ratio determined by the expression. So if we wish to decide the question by calculation, it takes the following form: ``Can the ratio of the diameter to the side of the square equal in area to the circle be represented by a finite combination of the operations just described?'' Instead of this ratio we can also consider the ratio of the diameter to the circumference, since either can be derived very easily from the other, or in other words since squaring the circle and its rectification are really one and the same problem.~--- In fact, the question is usually put in this last form. What it comes down to, then, is whether the ratio of the circumference to the diameter\Sic{33}, which is denoted by $\pi$, can be represented by an expression of the kind we defined above. All the attempts made so far to answer this question, and in particular certain investigations by \scn{Lambert} that I will discuss in detail in a moment, [have] made it very probable that such a representation is impossible and that squaring the circle is therefore impossible too. But it would still be very \DWPage{II}{363}desirable to find a rigorous proof of the impossibility. For quite apart from the fact that truths with no practical applications (and these unquestionably include the proposition just presented as highly probable, that squaring the circle is impossible) interest us only insofar as we have recognized them as truths by rigorous reasoning, it has also happened quite often that something which, after repeated futile efforts, seemed most likely impossible was in the end found to be possible and actually carried out. A remarkable example is a problem that already occupied the Greek mathematicians but was solved in its full generality only in very recent times. I mean the division of the circle. Already in \scn{Euclid}'s Elements we find the geometrical construction for dividing the circle into 3, 5, and 15 parts, from which, by repeatedly bisecting the arcs, [still others can be derived].

All later attempts to carry out the division in other cases as well by geometrical construction were fruitless, and in the end it seemed to be generally believed that the cases just mentioned really were the only ones in which such a division was possible, until \scn{Gauss} showed the contrary in an equally surprising and brilliant . . . . \DWRule

\DWItemTitle{34_akadem_rede}{XXXIV}{364}{Draft of an academic speech.\footnotemark}{}{Draft of an academic speech}%
\footnotetext{On the evidence of its contents, the paper above, in Dirichlet's own hand, has been described as the draft of an academic speech; nothing could be established about when it was written.\Sig{F.}}%
Having held a public professorship for more than twenty years and found the proverb ``we learn by teaching'' borne out throughout that very long time, I think it not out of place to take this occasion to say a few words about the right way to pursue the art of analysis. If I wanted to go into the subject as fully as it seems to deserve, neither time nor strength would suffice. Let a few examples suffice to warn you of the danger of presuming to lay down a fixed order in matters you have scarcely looked at, let alone understood. Everyone knows that many mathematicians, usually following the order in which the different parts of the subject arose, have arranged the chapters so that one must ascend from each part to a higher one. They considered this order so binding that you not infrequently come across statements like these: In treating the calculus of partial differentials, one must assume that the integration of ordinary differential equations has already been completely worked out; and likewise, if a question in higher analysis is put to you, the solution of algebraic equations must be at hand. I will now try to show, with a few examples, how thoroughly the nature of things itself makes a mockery of this artificial ordering of topics and difficulties, and how much help you would have to do without if you tried to keep to such an order in your investigations in analysis.

What is \scn{Euler}'s famous discovery about the addition of the integrals we now call elliptic, if not the fundamental theorem about these integrals, drawn from a more advanced chapter? It is well known, after all, that this great man drew this remarkable truth from considering a differential equation with its variables separated. And who could doubt that the addition theorem is the true foundation of the whole theory of elliptic functions, if they consider not only that \DWPage{II}{365}almost all the discoveries of the illustrious \scn{Legendre} in this chapter were built on \scn{Euler}'s theorem, but that the same foundation also supports the remarkable truths with which the young \scn{Abel} and \scn{Jacobi}, in their first campaigns and vying without disparaging one another, enlarged this most fruitful chapter of the subject, and which won those illustrious young men such admiration from the Nestor of mathematicians? As I recall these splendid discoveries, I feel again the grief I shared with all who care about the progress of the art of analysis, when inexorable fate cut short the lives of two such great minds and took them from the whole republic of letters, the one scarcely entered into the arena, the other still engrossed in investigations so many and so great, which he was not given the chance to finish.

Another example of seeking help from branches of the subject that seem more difficult than the problem at hand comes from the illustrious \scn{Jacobi}'s investigations into the shortest lines on the surface of an ellipsoid. The problem is readily reduced to a question of mechanics by the familiar principle that a single point \emph{on a given surface}, acted on by no accelerating force, moves along a shortest line if given an initial velocity. The equations of motion that govern motion on surfaces of the second degree did not yield to the known methods of integration. So this illustrious man moved up into a higher region and, using a theorem of the illustrious \scn{Hamilton} which he had himself previously put into a simpler form, reduced the question to a single equation containing partial differentials and thus succeeded admirably in solving it. With this ingenious discovery he opened a wholly new chapter in the theory of surfaces of the second order. In developing it, men of the keenest intellect---\scn{Joachimsthal}, \scn{Chasles}, \scn{Liouville}, and \scn{Roberts}---found ample scope to exercise their powers and enrich geometry with remarkable truths.

I come now to a subject that offers as remarkable an example as you could find, if you want to show how close the ties often are between chapters of the art of analysis that at first sight seem to have hardly any connection. I mean the geometers' investigations into the division of the circle, a question we know was already under discussion in \scn{Euclid}'s time. The Alexandrians had solved the problem in the simplest cases, the only ones, it seems, that can do without modern calculation. The general question awaited the efforts of later mathematicians, and it was the great man \scn{François Viète} who first succeeded in reducing the general division of the circle to an algebraic equation. A century later the equation that determines the division of the circle was brought to the highest degree of simplicity by the work of the illustrious \scn{Cotes} and \scn{De Moivre}, who showed that the problem depends on the simplest of all equations, \DWPage{II}{366}one in which a power of the unknown equals unity. Another century later the acute \scn{Vandermonde} undertook his exceptionally ingenious investigations of Cotes's equation. Today, to be sure, we see that they were built on a very deep principle, but the mathematicians of his day seem scarcely to have heard of them. Perhaps that was because the author's exposition was a little too obscure; he had first turned to the art of analysis when he was already well along in years. The illustrious \scn{Lagrange} rescued these investigations from oblivion in the notes he added to his treatise on the numerical solution of equations. Let me take this occasion to tell you briefly of their very unusual origin, as it was once told to me by my deeply revered teacher \scn{Lacroix}, a man to whom the spread of the study of analysis owes a great deal.~--- \scn{Vandermonde}, a Dutchman, had practiced medicine for many years in his own country. Already well along in years, he was living in Paris and used to go to a certain coffeehouse where many people gathered to play chess. He saw how everyone who came there treated the celebrated mathematician \scn{Clairaut} with particular respect. Knowing nothing at all of the art of analysis himself, he asked someone whether anything remained to be done in the subject. The answer he got was that, among other things (\emph{we may add} that there were many), a general solution of algebraic equations was still wanted. Spurred by this answer, the sharp-witted man mastered the elements of algebra in a short time, devoted himself to the subject with the greatest zeal, and soon completed the investigations we mentioned above.

At last came the illustrious \scn{Gauss}'s Disquisitiones arithmeticae, the work with which its author ushered in the century and, when the practice of the art of analysis among our countrymen was already languishing and had almost died out, restored to Germany the renown that had belonged to other nations since the days of \scn{Leibniz}. In the last section of the work, to say nothing of the others, the equation for the division of the circle is solved in general, or rather, to put it more precisely, it is reduced to pure equations of lower degrees. This reduction makes it possible to carry out the division of the circle geometrically in infinitely many cases. The simplest of these, after those already known, is the division into seventeen parts. This discovery was soon on everyone's lips, even those of beginners, while the other chapters of the work, no less deserving of admiration, scarcely came to the notice of even a few mathematicians abroad. The author himself bears witness to this: more than twenty years after the book appeared, he publicly admitted that he had still not found anyone who had read it through. But I return to the subject.

The solution rests on a very unusual principle drawn from higher arithmetic. It allows the roots of the equation to be arranged in a cycle so that each depends on the preceding one in the same way. Once that is done, the reduction to \DWPage{II}{367}equations of lower degree presents no difficulty. Yet the great man was not content with this solution of the algebraic problem. Looking deeper into the subject, with his characteristic keenness of mind, he soon saw how closely the solution was bound up with the most hidden properties of numbers. He saw, too, that as algebra repaid with ample interest the help it had borrowed from higher arithmetic, the most beautiful theorems of arithmetic flowed from this rich source, theorems that seem scarcely within reach, if at all, by any other route. Following in the great man's footsteps, the illustrious mathematicians \scn{Abel}, \scn{Jacobi}, \scn{Cauchy}, \scn{Galois}, \scn{Eisenstein}, \scn{Kummer}, and \scn{Lebesgue} later made a vast discipline out of this subject, and you can hardly say whether it belongs more to algebra or to higher arithmetic. For the boundaries of the two merge so completely that there is no telling them apart. The distinguished \scn{Poinsot}'s observations on deriving primitive roots from the division of the circle belong to this same subject. But how this geometer could claim that with these observations he had given the first application of algebra to the properties of numbers, I could hardly understand, unless I assume that this acute man now and then resembles the good \scn{Homer} as \scn{Horace} paints him in the Ars poetica.

I could give other examples to show how much help for questions in analysis can be sought in what look like the most distant regions, if I chose to speak about the use of the integral calculus and series with infinitely many terms in higher arithmetic. But after the splendid discoveries I have just recalled, I am afraid it would not be fitting to speak of my own.

If I may sum up all I have said in a few words and express it as a metaphor, it seems to me that those immense endeavors and struggles, to which men of the highest genius and rare keenness of mind have given themselves for so many centuries, are not so very different from the writing of a book like no other, whose individual chapters, pages, and lines we all, every one of us, are trying to write, each as best we can. Since so many passages in the book are left for those who come after us to finish, so many pages for them to fill, nothing about the order seems to be settled. Nor will anyone presume to join the individual sentences together in such a way that \scn{Horace}'s line ``let the middle not clash with the beginning, nor the end with the middle'' could rightly be applied.

So it seems altogether fitting to apply to this book what a man of exceptional insight, who gave much thought to the human mind, expressed in these words:

La dernière chose qu'on trouve, en faisant un ouvrage, est de savoir celle qu'il faut mettre la première. [The last thing one finds out in making a work is what has to come first.] \DWRule

\DWItemTitle{35_probability}{XXXV}{368}{On a proof from the calculus of probability that goes back to Lejeune Dirichlet.}{(After a communication by J.~F.~Encke.)\footnotemark}{On a proof from the calculus of probability that goes back to Lejeune Dirichlet}%
\footnotetext{What follows, apart from the first paragraph added for orientation, is reprinted verbatim from the Astronomisches Jahrbuch for 1834, pp.~295--298; cf.~Encke, Gesammelte Abhandlungen, vol.~II, pp.~49--53.\Sig{F.}}%
{\small If we arrange the errors of observation, regardless of their signs, in order of absolute magnitude, then for $m$ observations the error with index $\frac{1}{2}(m+1)$ when $m$ is odd, or, when $m$ is even, the arithmetic mean of the errors with indices $\frac{1}{2}m$ and $\frac{1}{2}m+1$, gives an approximate value for the probable error $r$.\par}\medskip

But if, with sums of powers, a larger number of errors of observation already does so much to improve accuracy in terms of the probable limits, it must do so all the more with this way of counting. Since \scn{Gauss} gave the formula needed for this without proof in the Zeitschrift für Astronomie, vol.~I, p.~195, the following elegant proof, which I owe to a communication from my esteemed colleague, Professor \scn{Dirichlet}, will be of value here, all the more so because the theorem itself has not yet been proved elsewhere.

Let us find the probability that, in $(2n+1)$ observations, the errors are distributed so that one error lies between $t$ and $t+dt$, $n$ errors between $0$ and $t$, and $n$ errors between $t+dt$ and $\infty$. Let the probability that an error is less than $t$ be, again quite generally,
\[
  = \int_0^t \psi(\Delta)\,d\Delta = u.
\]
The probability of an error $> t+dt$ will then be
\[
  1 - \psi(t)\,dt - \int_0^t \psi(\Delta)\,d\Delta = 1 - u - \psi(t)\,dt,
\]
since the probability of an error between $t$ and $t+dt$ is $= \psi(t)\,dt$.

\leavevmode \DWPage{II}{369}Thus the compound probability of an arrangement of the errors with $n$ errors $< t$, one error between $t$ and $t+dt$, and $n$ errors $> t+dt$ is
\[
  = u^n(1-u)^n\psi(t)\,dt
\]
if we neglect second-order terms, since the result is of the first order. But there can be as many such cases or arrangements as there are permutations of $2n+1$ elements when these include $n$ identical elements of one kind (whose probability is $= u$) and $n$ identical elements of another kind (whose probability is $= (1-u)$). The probability of all possible arrangements of this kind is therefore
\[
  = \frac{1\pdot 2\pdot 3\ldots(2n+1)}{(1\pdot 2\pdot 3\ldots n)^2}u^n(1-u)^n\psi(t)\,dt = U.
\]
If we take the width $dt$ of the interval between $t$ and $t+dt$ to be constant, there is a value of $t$ at which $U$ is a maximum. Differentiating gives the equation for finding this value:
\[
  \frac{n\psi(t)}{u} - \frac{n\psi(t)}{1-u} + \psi'(t) = 0,
\]
where $\psi'(t)$ has the same meaning as $\varphi'(\Delta)$ above. For $du$, or the increment of $\int_0^t\psi(\Delta)\,d\Delta$ when the limit $t$ changes by an infinitely small amount, is equal to $\psi(t)\,dt$. We can put the last equation in the form
\[
  \frac{1}{u} - \frac{1}{1-u} + \frac{\psi'(t)}{n\psi(t)} = 0.
\]
The larger $n$ is, or the more observations we have, the smaller the last term will be. With a sufficiently large number, we can neglect it. In other words, as $n$ grows, the value of $t$ at which the maximum occurs comes closer and closer to the value given by the equation
\[
  \frac{1}{u} - \frac{1}{1-u} = 0,
\]
that is,
\[
  u = \int_0^t \psi(\Delta)\,d\Delta = \tfrac{1}{2},
\]
or, by the definition given above, to the value $r$.

Integrating $U$ between specified limits \DWPage{II}{370}gives the probability that the middle error is contained within those limits. For the limits $r-\delta$ and $r+\delta$, then, this probability is
\[
  = \frac{1\pdot 2\pdot 3\ldots(2n+1)}{(1\pdot 2\pdot 3\ldots n)^2}\int_{r-\delta}^{r+\delta} u^n(1-u)^n\psi(t)\,dt;
\]
or, since $\psi(t)\,dt = du$, we can set
\[
  \int_0^{r-\delta}\psi(t)\,dt = u',\qquad \int_0^{r+\delta}\psi(t)\,dt = u''
\]
to match the limits in $t$ and write the probability that the middle value lies between $r-\delta$ and $r+\delta$ as
\[
  = \frac{1\pdot 2\pdot 3\ldots(2n+1)}{(1\pdot 2\pdot 3\ldots n)^2}\int_{u'}^{u''} u^n(1-u)^n\,du.
\]
The more observations there are, the narrower the limits between which $t$ will lie with the same probability. So if there are enough observations, then in expanding $u'$ and $u''$ by \scn{Taylor}'s theorem we may take only the first power of $\delta$ into account. This gives
\[
  u' = \int_0^r \psi(t)\,dt - \delta\pdot\psi(r)\cdots\cdots = \tfrac{1}{2} - \delta\pdot\psi(r),
\]
and likewise
\[
  u'' = \tfrac{1}{2} + \delta\psi(r).
\]

Both this form and the way $u$ and $1-u$ occur together in the integral suggest that we can get a still more convenient form by introducing another variable in place of $u$; the best way to do this is by the equation
\[
  u = \tfrac{1}{2} + \frac{s}{2\sqrt{n}} = \tfrac{1}{2}\left(1+\frac{s}{\sqrt{n}}\right),
\]
so that
\[
  1 - u = \tfrac{1}{2} - \frac{s}{2\sqrt{n}} = \tfrac{1}{2}\left(1-\frac{s}{\sqrt{n}}\right),
\]
with the limits in $s$ found from
\[
  \delta\psi(r) = \frac{s}{2\sqrt{n}}.
\]
The integral then becomes
\[
  \frac{1\pdot 2\pdot 3\ldots(2n+1)}{(1\pdot 2\pdot 3\ldots n)^2}\cdot\frac{1}{2^{2n+1}\sqrt{n}}\int_{-2\delta\sqrt{n}\,\psi(r)}^{+2\delta\sqrt{n}\,\psi(r)}\left(1-\frac{s^2}{n}\right)^n ds,
\]
\DWPage{II}{371}or, since $s$ occurs only in even powers in the differential,
\[
  \frac{1\pdot 2\pdot 3\ldots(2n+1)}{(1\pdot 2\pdot 3\ldots n)^2}\frac{1}{2^{2n}\sqrt{n}}\int_0^{2\delta\sqrt{n}\,\psi(r)}\left(1-\frac{s^2}{n}\right)^n ds.
\]
Now let $\delta\sqrt{n}$ be a finite quantity $= \gamma$, so that the limit $\delta$ decreases in just the proportion in which $\sqrt{n}$ increases; then $s$ remains finite within the assumed limit, no matter how large $n$ becomes. But for large $n$ we can also use the expansion of logarithms in \scn{Euler}'s \emph{Introductio} to write
\[
  \left(1-\frac{s^2}{n}\right)^n = e^{-s^2},
\]
and, following \scn{Euler}, \emph{Calc. Diff. P.~II. Cap.~VI.} \S~160--162, write
\[
  \frac{1\pdot 2\pdot 3\ldots 2n}{(1\pdot 2\pdot 3\ldots n)^2} = \frac{2^{2n}}{\sqrt{n\pi}},
\]
using the limiting value that it steadily approaches as $n$ grows. The expression then becomes
\[
  \frac{2n+1}{n\sqrt{\pi}}\cdot\int_0^{2\delta\sqrt{n}\,\psi(r)} e^{-s^2}\,ds,
\]
for which we can safely write
\[
  \frac{2}{\sqrt{\pi}}\int_0^{2\delta\sqrt{n}\,\psi(r)} e^{-s^2}\,ds
\]
as the expression for the probability that, when there are many observations and all the errors are arranged in order of magnitude, the middle error $t$\Sic{34} lies \begin{center} between $r-\delta$ and $r+\delta$. \end{center} Thus this probability becomes $\frac{1}{2}$, or, in other words, we have the probable limits, when
\[
  2\delta\sqrt{n}\,\psi(r) = \varrho,
\]
that is,
\[
  \delta = \frac{\varrho}{2\sqrt{n}}\cdot\frac{1}{\psi(r)}.
\]
For the law of errors assumed above,
\[
  \psi(\Delta) = 2\varphi(\Delta) = \frac{2h}{\sqrt{\pi}}e^{-hh\Delta\Delta},
\]
the probable limits for $r$ are therefore
\[
  r \pm \frac{\varrho\,e^{h\pdot h\pdot r\pdot r}\sqrt{\pi}}{4\sqrt{n}\pdot h},
\]
\DWPage{II}{372}or, if instead of $2n+1$ we write $m$ for the number of observations and use the equation
\[
  hr = \varrho,
\]
they are
\[
  r\cdot\left\{1 \pm \frac{e^{\varrho\varrho}\sqrt{\pi}}{\sqrt{(8m)}}\right\}.
\]
The numerical value of $e^{\varrho\varrho}$ is $1.2554176$, which gives the expression
\[
  r\cdot\left\{1 \pm \frac{0.786716}{\sqrt{m}}\right\}.
\]
\DWRule

\DWItemTitle{36_gauss}{XXXVI}{373}{Correspondence between Lejeune Dirichlet and Gauss.\footnotemark}{}{Correspondence with C. F. Gauss}%
\footnotetext{Of Gauss's answers to the letters of Dirichlet printed below, only the two that are printed in Gauss's Werke, vol.~II, pp.~514--518, were available. Mr.~E.~Schering tells us that no other answers have been found among the papers of Gauss either.\Sig{F.}}%

\par\Needspace{7\baselineskip}%
\DWSection{I. LEJEUNE DIRICHLET TO GAUSS.}
\hspace*{4em}Honored Sir,

\smallskip I have the honor, sir, to present to you most respectfully my first mathematical effort as a token of my most heartfelt respect and deepest admiration. With Baron \scn{von Humboldt}'s kind recommendation, I believe I may flatter myself with the hope that you will receive and judge this first work by a young German with kindly indulgence. If you should find it not altogether unworthy of your attention, sir, I would venture to ask you most respectfully for permission to write to you from time to time and to ask you for a few hints to guide my further scientific efforts. I would count that permission the greatest good fortune, for with my fondness for the study of indeterminate analysis, there is nothing I wish for so keenly as to see the author of the immortal \emph{Disquisitiones arithmeticae} take some interest in my efforts. In devoting myself so far chiefly to higher arithmetic, I have followed my inclination entirely, without properly considering how little hope I can have, with my limited abilities, of doing anything of consequence in this difficult part of mathematics. Although I grow more aware every day of the difficulties that come with investigations of this kind, this work has \DWPage{II}{374}become too much of a habit, I would almost say too much of a passion, for me to bring myself so easily to give up what I have once begun.

Toward the end of this year I will return to my native Prussia, where I hope to receive an appointment through the kind offices of Baron \scn{von Humboldt}. I know full well the value of this great scholar's support, but I cannot help confessing that it still leaves me something to wish for. For the kind of work I will be assigned in my own country depends largely on the judgment people in Berlin pass on my paper, and so, given the slight merit of my effort, it is of the utmost importance to me that they judge it with indulgence or at least do it justice. But since even among the most distinguished mathematicians---as I have had occasion to see for myself here---very few are familiar with indeterminate analysis, I am afraid my paper will find a less favorable reception than it might if, with the same intrinsic merit, it dealt with a problem in a better-known part of the subject, such as astronomy or the integral calculus. This will excuse me to some extent, sir, for venturing to trouble you with a most humble request: that, should the occasion arise, you let one of the Berlin scholars you correspond with know your judgment of my work. I believe I may allow myself to hope, sir, that you will not refuse this favor to a young German whose fortunes your kind support would do so much to advance.

As I intend to stay in Paris a while longer, I take the liberty of offering you my services during my stay in this city. If you should care to honor me with an errand or a few lines, I also ask you, sir, to be so kind as to address your letter to my father, the postal commissioner in Düren near Aachen. \par\nopagebreak\smallskip\noindent\hspace*{2em}I remain, with the deepest respect, \par\nopagebreak\noindent\hfill sir,\hspace*{6em}\null \par\nopagebreak\noindent\hfill most obediently yours,\hspace*{4em}\null \par\nopagebreak\smallskip\noindent\hspace*{2em}Paris, May~28, 1826.\hfill\scn{G.~Lejeune Dirichlet.}\hspace*{1em}\null

\par\Needspace{7\baselineskip}%
\DWPage{II}{375}\DWSection{II. GAUSS TO LEJEUNE DIRICHLET.}
\noindent\hspace*{3em}To Monsieur\\
\hspace*{5em}Monsieur \scn{Lejeune Dirichlet}, Paris.

\smallskip I would have thanked you sooner for the paper you so kindly sent me and for the great pleasure it gave me, had I not wanted first to hear something of the outcome of what I tried to do in Berlin to further your wishes and, I may add, my own. I am now delighted to see from a letter I have received from the secretary of the Academy in Berlin that we may hope they will be willing to find you a suitable permanent position in your own country before long.

It is a pleasure to see you so devoted to the part of mathematics that has always been my favorite study, all the more so because such devotion is so rare. I wish you with all my heart a position in which you remain, as far as possible, master of your time and of the choice of your work. As soon as my \emph{Disquisitiones} appeared, other kinds of work kept me from following my own inclination nearly as much as I would have liked, and later my circumstances did the same. Instead of a second part of that work, which I once planned, I will in all likelihood have to limit myself to writing a paper on a single subject from time to time. The three papers of this kind that have appeared so far, in volume~16 of our Commentaries here and in the first and fourth volumes of the \emph{Commentationes recentiores}, deal, apart from part of the second, not with any of the subjects I had in mind for the continuation back in 1801, but with new ones. My later work of this kind likewise concerns a new subject, namely the theory of biquadratic residues, which I expect to set out in about three papers. The first will shortly be printed for the sixth volume of the \emph{Comment. rec.}, and the main materials for the rest, as well as for the analogous theory of cubic residues, can be considered essentially settled, although little of it is properly on paper yet.

\leavevmode \DWPage{II}{376}Please give my regards to Mr.~\scn{von Humboldt} if he is still in Paris, and ask him to excuse me for not writing to him myself just now. I am afraid my letter might miss him, since I hear he was planning to leave Paris. \par\nopagebreak\smallskip\noindent\hspace*{2em}With sincere esteem, \par\nopagebreak\noindent\hfill Yours most faithfully,\hspace*{4em}\null \par\nopagebreak\smallskip\noindent\hspace*{2em}Göttingen, September~13, 1826.\hfill\scn{C.~F.~Gauss.}\hspace*{1em}\null

\par\Needspace{7\baselineskip}%
\DWSection{III. LEJEUNE DIRICHLET TO GAUSS.}
\hspace*{4em}Most honored Sir,

\smallskip I would have made use sooner, sir, of the permission you so kindly gave me to write to you from time to time, to thank you for the kindness with which you received me, had I not wanted to send you at the same time a paper I began work on soon after I arrived in Breslau. What prompted this work was the announcement of your paper on biquadratic residues in your Anzeigen. The elegance of the criteria given in that announcement for deciding whether $\pm 2$ is a biquadratic residue or nonresidue of a prime $= 8n+1$---the second struck me as especially remarkable---made me want to find proofs of them myself. As soon as I had grown a little familiar with my duties here, I began working on this subject in earnest; my efforts came to nothing for a while, until I managed to derive from the first your second criterion, whose proof along the lines you chose seems to require a host of auxiliary investigations. But after this first happy success my work came to a standstill again, and for a long time I could find no suitable way to establish the first criterion. At last, toward the beginning of winter, I hit on the proof in the enclosed paper, which is so simple that one can hardly understand how it could fail to come to mind at once, as soon as \DWPage{II}{377}one knows what is to be proved. In going on with my investigations, of which my paper contains only a part, I have come upon a host of results that one would surely never have expected beforehand to have anything to do with this subject. And in the course of this work I have encountered several remarkable examples of the often wonderful connections among arithmetical truths, in which you find the chief source of the pleasure we take in investigations in indeterminate analysis.~---

Since I could assume that the readers of my paper would already be somewhat familiar with indeterminate analysis, I kept the preliminaries very brief. This led to a restriction that detracts from the generality of the investigation. For I let analogy mislead me into thinking that in the theory of biquadratic residues it was enough to find out how any prime behaves with respect to another prime of the form $4n+1$. But to answer all the questions that belong here in full, one must also find out how composite numbers, at least those that are products of two primes, behave with respect to primes of the form $4n+1$. Thus, for example, the question whether $21$ is a biquadratic residue or nonresidue of a prime of the form $84n+1$, $25$, $37$ can also be answered very easily by means of the theorems set out in the paper; but it is a different matter with primes $p$ of the form $84n+5$, $17$, $41$, which require new criteria. For the particular case just mentioned I find the following criterion.

``If we put $5p = \varphi^2 + \psi^2$ (where I assume that $\psi$ is divisible by $6$), then $21$ will be a biquadratic residue of $p = 84n+5$, $17$, $41$ if one of the numbers $\varphi$, $\psi$ is divisible by $7$; otherwise $21$ is a biquadratic nonresidue of $p$.''~---

I am now hard at work filling the gap that the error I mentioned above has left in my paper.~---

During my stay in Göttingen you were kind enough to tell me about some of the remarkable results that are the fruit of your recent work in geometry. I wanted to learn about your investigations even then, and that wish has grown quite keen since the summary of your paper in the Anzeigen gave me a clearer and fuller idea of the results you had only touched on in our conversation. This has again brought home \DWPage{II}{378}to me how desirable it would be for learned societies to follow, in publishing their proceedings, the example of the London Society, which brings out a volume every six months.~--- Even your paper on biquadratic residues still has not reached me, although I have repeatedly urged the bookseller to get it for me as quickly as possible and the volume of your Commentaries that is to contain it was already announced in the last catalog.~---

May I ask you, sir, to accept the assurance of the heartfelt respect and gratitude with which I remain, \par\nopagebreak\smallskip\noindent\hfill sir,\hspace*{6em}\null \par\nopagebreak\noindent\hfill obediently yours,\hspace*{4em}\null \par\nopagebreak\smallskip\noindent\hspace*{2em}Breslau, April~8, 1828.\hfill\scn{Lejeune Dirichlet.}\hspace*{1em}\null

\par\Needspace{7\baselineskip}%
\DWSection{IV. GAUSS TO LEJEUNE DIRICHLET.}
\indent My warmest thanks, my esteemed friend, for your kind letter and for sending me your two papers. I am glad to see how much more interest people are beginning to take these days in investigations in higher arithmetic. I very much liked the deft way you derive from the first the second [criterion for deciding] whether the number $2$ is a biquadratic residue.

Presumably the sixth volume of our Commentaries has now found its way to Breslau, so you are probably familiar by now with my \emph{Commentatio prima} on biquadratic residues; if an opportunity presents itself, I would also be glad to send you an offprint of it. I could have chosen among several ways of proving the theorem in it, but you will see why I preferred the one I gave there, chiefly because the classification of $2$ for the moduli for which it is a quadratic nonresidue (under $B$ or $D$) must count as an essential part of the theorem as a whole, one to which most of the other proofs seem not to apply.

I have planned to set out the whole investigation, for which I have \DWPage{II}{379}had all the material for 23 years now, but the proofs of the main theorems (among which the theorem in the first paper does \emph{not} yet count) for about 14 years---(though I wish and hope to be able to simplify a few things still in the latter, the proofs)---in about three papers. I have already made a start on writing the second and hope to finish it before long, unless the surveying work I have recently been assigned again causes some further delay.

I had already announced the final theorem $b \equiv \frac{1}{2}rr \Dmod{p}$ as well in the Gelehrte Anzeigen here three years ago, and pointed out the remarkable knot it still left to untie; but so far I have not heard of anyone trying. Now, a few days ago, I did succeed with the \emph{one half}, and this find gave me all the more pleasure because it is not based on induction at all---for I confess that I would not have expected this particular connection---but rests a priori on a combination of other, very \emph{intricate} and interesting investigations, already 28 years old but still not made public at all, of which there is a faint hint in the closing remark of the \emph{Disquis. Arithm.}, p.~668\footnote{\scn{Gauss}, Werke, vol.~I, p.~466.}.

What I have found is a sufficient criterion for the case in which $p$ is of the form $8n+5$.

Let $k$ be the number of classes of binary forms in each of the two genera for the determinant $-p$. The beginning of a table I worked out as far as the determinant $-3000$ is in the \emph{Disquis. Arithm.}, p.~520\footnote{art.~303.}. Note also that when $p$ has the assumed form, one always has $k = 2m+1$ if $m$ denotes the number of decompositions of $p$ into three positive squares (I say positive to exclude $0$), as \scn{Legendre} found by induction and as was first proved in the \emph{Disquisitiones Arithm.} from the theory of ternary forms. Here are some examples: 
\[
\hbox{\small\setlength{\arraycolsep}{3.5pt}$\begin{array}{@{}r r r c c c c c c c c l@{}}
\text{for } p = & 5, & 13, & 29, & 37, & 53, & 61, & 101, & 109, & 149, & 157 & \text{etc.} \\
k = & 1, & 1, & 3, & 1, & 3, & 3, & 7, & 3, & 7, & 3 & \\
m = & 0, & 0, & 1, & 0, & 1, & 1, & 3, & 1, & 3, & 1 & \\[0.1em]
& & &
\overline{\begin{array}[t]{@{}r@{}} 4 \\ 9 \\ 16 \end{array}} &
\overline{\begin{array}[t]{@{}r@{}} \phantom{00} \end{array}} &
\overline{\begin{array}[t]{@{}r@{}} 1 \\ 16 \\ 36 \end{array}} &
\overline{\begin{array}[t]{@{}r@{}} 9 \\ 16 \\ 36 \end{array}} &
\overbrace{\begin{array}[t]{@{}r@{\;\;}r@{\;\;}r@{}} 1 & 4 & 16 \\ 36 & 16 & 36 \\ 64 & 81 & 49 \end{array}} &
\overline{\begin{array}[t]{@{}r@{}} 9 \\ 36 \\ 64 \end{array}} &
\overbrace{\begin{array}[t]{@{}r@{\;\;}r@{\;\;}r@{}} 1 & 4 & 36 \\ 4 & 64 & 64 \\ 144 & 81 & 49 \end{array}} &
\overline{\begin{array}[t]{@{}r@{}} 4 \\ 9 \\ 144. \end{array}} &
\end{array}$}
\]

\leavevmode \DWPage{II}{380}On this assumption the value of $b$ that is $\equiv \frac{1}{2}rr \Dmod{p}$ is always
\[
  \equiv 2k+a-1 \equiv 4m+a+1 \Dmod{8},
\]
which completely determines the sign of $b$. Here are 22 examples; I have doubled the length of the table given at the end of the paper:
\DWTab{\begin{center}\small
\begin{tabular}{r|r|r|r||}
\multicolumn{1}{c|}{$p$} & \multicolumn{1}{c|}{$k$} & \multicolumn{1}{c|}{$a$} & \multicolumn{1}{c||}{$b$} \\
\hline
  5 & 1 & $+1$  & $+2$  \\
 13 & 1 & $-3$  & $-2$  \\
 29 & 3 & $+5$  & $+2$  \\
 37 & 1 & $+1$  & $-6$  \\
 53 & 3 & $-7$  & $-2$  \\
 61 & 3 & $+5$  & $-6$  \\
101 & 7 & $+1$  & $-10$ \\
109 & 3 & $-3$  & $+10$ \\
149 & 7 & $-7$  & $-10$ \\
157 & 3 & $-11$ & $-6$  \\
173 & 7 & $+13$ & $+2$
\end{tabular}\qquad
\begin{tabular}{||r|r|r|r}
\multicolumn{1}{||c|}{$p$} & \multicolumn{1}{c|}{$k$} & \multicolumn{1}{c|}{$a$} & \multicolumn{1}{c}{$b$} \\
\hline
181 &  5 & $+9$  & $+10$ \\
197 &  5 & $+1$  & $-14$ \\
229 &  5 & $-15$ & $+2$  \\
269 & 11 & $+13$ & $+10$ \\
277 &  3 & $+9$  & $+14$ \\
293 &  9 & $+17$ & $+2$  \\
317 &  5 & $-11$ & $+14$ \\
349 &  7 & $+5$  & $+18$ \\
373 &  5 & $-7$  & $+18$ \\
389 & 11 & $+17$ & $-10$ \\
397 &  3 & $-19$ & $-6$
\end{tabular}
\end{center}}

So one can also state the rule as follows (always assuming $p \equiv 5 \Dmod{8}$):
\begin{alignat*}{2}
\text{One has}\;\; b &\equiv a+1 \Dmod{8}, &\qquad&\text{when } m \text{ is even} \\
b &\equiv a+5 &&\text{when } m \text{ is odd.}
\end{alignat*}

I do not yet venture to guess whether an even simpler criterion is possible that would distinguish the case of even $m$ from that of odd $m$ \emph{in advance}, that is, without knowing the value of $m$ itself, since, as I said above, this connection is still quite new. In the case $p \equiv 1 \Dmod{8}$, the congruence above, $b \equiv 2k+a-1 \Dmod{8}$, still holds, but it no longer decides the sign of $b$, since both the positive and the negative value of $b$ satisfy it. For here $k$ is always even, $= 2m$ (if $m$ is defined just as above) or $= 2m+2$ if by $m$ we mean the number of decompositions of $p$ into $3$ positive unequal squares; and $b \equiv 0 \Dmod{4}$, or $b \equiv -b \Dmod{8}$. I suspect that the case $p \equiv 1 \Dmod{8}$, or $b \equiv 0 \Dmod{4}$, is altioris indaginis [a matter for deeper research], with perhaps a further gradation:
\begin{alignat*}{2}
b &\equiv 4 \Dmod{8} &\qquad&\text{easier than}\quad b \equiv 0 \Dmod{8} \\
b &\equiv 8 \Dmod{16} &&\text{easier than}\quad b \equiv 0 \Dmod{16}\quad \text{etc.}
\end{alignat*}
\par\nopagebreak\smallskip\noindent\hspace*{2em}With the highest esteem, I remain \par\nopagebreak\noindent\hfill Your devoted friend,\hspace*{3em}\null \par\nopagebreak\smallskip\noindent\hspace*{2em}Göttingen, May~30, 1828.\hfill\scn{C.~F.~Gauss.}\hspace*{1em}\null

\par\Needspace{7\baselineskip}%
\DWPage{II}{381}\DWSection{V. LEJEUNE DIRICHLET TO GAUSS.}
\indent Please accept, dear sir, my warmest thanks for so kindly allowing me to spend some time near you. Unfortunately I cannot make use of that permission during this vacation and fulfill a long-cherished wish. A few days ago I had a rather severe attack of dysentery, and now that I am beginning to recover, my family is down with the measles. I hardly need tell you how sorry I am to see my visit to Göttingen put off once more. I have been studying your works for years, and nothing could give me more pleasure or help me more than to learn from you, if you would be so kind, how the splendid methods you present in such admirable perfection in your writings first arose and took shape. Indeed, I will confess that I go so far as to hope that you will be kind enough to tell me in person about some of your theoretical investigations on magnetism and electromagnetism. And I solemnly promise in advance, should you deem me worthy of such a favor, to follow the example of Mr.~\scn{Krone}'s discretion: he has this treasure in his enviable keeping and has been willing to reveal nothing except that these investigations are closely connected with the beautiful method developed in your paper on the attraction of ellipsoids. I wonder whether you have seen in the Paris Academy's \emph{Comptes rendus} the discussion that has lately arisen over the problem I just mentioned. \scn{Poisson} seems to think his solution the only direct one and to hold that all the others merely evade the difficulty in the case of an exterior point. I must confess frankly that remarks like these make no real sense to me. Reducing a double integral to a single one by introducing new variables in which one of the integrations can be carried out seems to me no more direct than any other means, such as differentiation under the integral sign. In my view the only thing that matters is which way gets the reduction done fastest and most clearly, and on that score your treatment, which gives the attraction on interior and exterior points at a stroke, surely has a decided advantage over all the others known. If we accepted such distinctions, we would have to admit, \DWPage{II}{382}to be consistent, that in finding almost all definite integrals we had merely evaded the difficulty. But that, it seems to me, would not really be saying anything at all.

Allow me, dear sir, to send you the enclosed short paper that appeared in the latest issue of Crelle's Journal. I was led to the method sketched there, which seems to me very fruitful, by trying to prove the theorem that every arithmetic progression whose first term and difference have no common factor contains infinitely many primes. I am almost inclined to think that my method has some analogy with the investigations hinted at in the closing remark of the \emph{disq. arith.}, especially because you say that your investigations shed light on several parts of analysis, and my method is so closely connected with those remarkable trigonometric series which represent discontinuous functions and whose nature was still entirely unexplained when the \emph{disq. arith.} appeared. You may still remember that more than 10 years ago, when I was still in Breslau, you gave me a criterion for deciding the question raised at the end of your first paper on biquadratic residues (for the case in which $p = 8n+5$), and remarked that you had derived it from the investigations announced at the end of the \emph{disq. arith.} Now this criterion follows quite easily by combining two things: the theorem that for the determinant $-p$ the number of forms in each genus equals the excess of the number of quadratic residues $< \frac{p}{4}$ over the number of quadratic nonresidues $< \frac{p}{4}$, and the theory of biquadratic residues, taken only as far as I have given it in Crelle's Journal. May I, in the detailed account of my investigations on the use of series in higher arithmetic that I intend to write soon, mention that you gave me this criterion in 1828?

Allow me to ask you to hand the enclosed letter to \scn{Weber}, and please accept the assurance of my deepest admiration and warmest respect. \par\nopagebreak\smallskip\noindent\hfill Gratefully and devotedly yours,\hspace*{3em}\null \par\nopagebreak\smallskip\noindent\hspace*{2em}Berlin, Sept.~9, 1838.\hfill\scn{Dirichlet.}\hspace*{1em}\null

\par\Needspace{7\baselineskip}%
\DWPage{II}{383}\DWSection{VI. LEJEUNE DIRICHLET TO GAUSS.}
\hspace*{4em}Dear and honored Sir,

\smallskip I hope the low spirits brought on by my wife's recent ill health will excuse me for taking so long to write, much as I wanted to thank you from my heart for the extraordinarily kind and friendly welcome you gave me. Another reason I put off writing was that several of the books I wanted to consult to give you the information you asked for about what had been written so far on the surface of least area happened to be out of the library, and I had to wait for them to be returned.

As it turns out, I found nothing at all on the subject itself, but I did find investigations of other problems that differ in what they ask for but in essence come down to finding the surface of least area. These problems concern the theory of heat in the case of steady temperatures, to which, depending on whether we consider 2 or 3 dimensions, the equation
\[
(1)\quad \frac{\partial^2 u}{\partial x^2} + \frac{\partial^2 u}{\partial y^2} = 0,
\qquad\text{or}\qquad
(2)\quad \frac{\partial^2 u}{\partial x^2} + \frac{\partial^2 u}{\partial y^2} + \frac{\partial^2 u}{\partial z^2} = 0
\]
applies. If the given curve, which lies close to a plane and through which the surface of least area is to pass, projects as a rectangle or a circle, the solution is easily derived from the methods \scn{Fourier} gave in his \emph{Théorie de la Chaleur}. Even the much harder case in which the curve projects as an ellipse seems to be covered implicitly in a beautiful paper by \scn{Lamé} (Journal de \scn{Liouville}, May 1839). In it he finds a function $u$ that, inside an ellipsoid given by the equation $\left(\frac{x}{\alpha}\right)^2 + \left(\frac{y}{\beta}\right)^2 + \left(\frac{z}{\gamma}\right)^2 = 1$, satisfies the differential equation~(2) and on the surface reduces to an arbitrary function of the two coordinates that determine each point on it. If we put $\gamma = \infty$ and let the given arbitrary function become independent of $z$, we get the equation of the surface of least area whose boundary curve projects as an ellipse.

\leavevmode \DWPage{II}{384}Since my return I have spent some time on quadratic forms for complex numbers and have satisfied myself that almost all the results and methods of the $5^{\text{th}}$~section of the \emph{disq. arith.} still apply to this case, mutatis mutandis. One can also find the number of forms much as one does for real numbers, with the remarkable result that this number, which for real positive determinants is connected with cyclotomy, here stands in an analogous relation to the division of the lemniscate. These investigations have led me to a theorem that seems not unimportant for the theory of indeterminate equations of higher degree and gives a remarkable generalization of the theorem that the equation $t^2 - Du^2 = 1$ can always be solved.

If $a, b, \ldots, g, h$ are integers and the equation
\[
  s^n + as^{n-1} + bs^{n-2} + \cdots + gs + h = 0
\]
has no rational factor and at least one of its roots $\alpha, \beta, \gamma, \ldots$ is real, then we can always find integers
\[
  \lambda,\ \mu,\ \nu,\ \ldots,\ \varrho\qquad (\text{without having }\lambda = 1,\ \mu = 0,\ \nu = 0,\ \ldots)
\]
in infinitely many different ways such that, if we write for short
\[
  \lambda + \mu\alpha + \nu\alpha^2 + \cdots + \varrho\alpha^{n-1} = F(\alpha),
\]
the product
\[
  F(\alpha)F(\beta)F(\gamma)\cdots = 1.
\]
The proof of this theorem is extremely simple and can be done in two or three pages with the help of geometric reasoning.

I cannot close this letter without repeating the wish I already expressed to you in Göttingen, that you might make me happy by sending me an offprint of your beautiful investigations on the general theory of attractions. I would be most reluctant to wait until the whole of the next issue of the Resultate etc. is finished before getting to read them. In the hope that you will kindly grant my request, I remain \par\nopagebreak\smallskip\noindent\hfill Most gratefully and devotedly yours,\hspace*{4em}\null \par\nopagebreak\smallskip\noindent\hspace*{2em}Berlin, Jan.~3, 1840.\hfill\scn{Lejeune Dirichlet.}\hspace*{1em}\null

\medskip May I ask you to hand the enclosed letter to \scn{Weber}, or, if he happens to be in Leipzig, to mail it to him there?

\par\Needspace{7\baselineskip}%
\DWPage{II}{385}\DWSection{VII. LEJEUNE DIRICHLET TO GAUSS.}
\hspace*{4em}Dear Sir,

\smallskip I am late in letting you know what came of the inquiries you asked me to make about the Russian books, but I hope you will find some excuse for the delay in the success of my efforts. Like you, Privy Councilor \scn{von Varnhagen} has had great difficulty getting hold of Russian books. Most of the connections he once went to great trouble to establish for this purpose no longer exist; he has badly neglected his Russian studies for years now, and so has had no occasion to keep up his old connections. But back when he pursued Russian with great zeal, he acquired no small collection of books, which he is very happy to put at your disposal for whatever use you wish. At my request he drew up a list of the most important of these books, which I enclose. Please let me know which of these works you would like to read. I will then ask Mr.~\scn{von V.} for them at once and send them to you without delay.

I came back from my vacation trip just in time to see poor \scn{Eisenstein} at least once more. When I visited him the day after I arrived, I was alarmed at the change in him; he was so taken up with his suffering that even my attempt to tell him about you and take his mind off it for a moment came to nothing. With suffering so boundless, the death that came that same night could only seem to me a mercy for our poor friend.

I hear from \scn{Weber} that you would like to know the origins of the mathematical library that is to be sold here in March, unless---and there seems to be some chance of this---it is bought as a whole before then. The library once belonged to a Privy Councilor \scn{Heiligenstein}, who was in Paris at the beginning of the century, and later passed to his son, who is said to have been an astronomer.~--- A few other items have been added to the library to be auctioned at the same time, among them, for example, the two manuscripts of \DWPage{II}{386}yours---one is the manuscript of the \emph{Determinatio attract.}; I cannot recall the contents of the other offhand---which come from the papers \scn{Dirksen} left.

You seemed the other day to want my proof of the convergence of trigonometric series to be extended to the case where the maxima and minima of the function to be expanded can no longer be counted. At the same time you suggested that proving the theorem under this broader assumption would probably present no serious difficulties. On looking into it more closely I find your conjecture fully borne out, if we are willing to set aside certain quite exceptional cases. The proof rests entirely on the propositions that
\[
  \lim \int_0^c f(\beta)\frac{\sin k\beta}{\sin\beta}\,d\beta = \frac{\pi}{2}f(0),
  \qquad\text{and}\qquad
  \lim \int_b^c f(\beta)\frac{\sin k\beta}{\sin\beta}\,d\beta = 0,
\]
where we assume $0 < b < c \leqq \frac{\pi}{2}$ and the symbol $\lim$ refers to the positive quantity $k$ tending to infinity.

Extending these propositions to the case just mentioned, where $f(\beta)$ has infinitely many maxima and minima, is quite easy, at least for the second proposition. The same goes for the first, provided only that there are not infinitely many maxima and minima in the immediate neighborhood of $\beta = 0$. For we need only leave out the parts of the integrals within which such an accumulation of maxima and minima occurs. If we bring the limits of these partial integrals close enough together, we can arrange for the integrals to stay arbitrarily small, however large $k$ becomes. This simple observation, together with the way convergence is deduced from the propositions above, already shows that the trigonometric series used to represent an arbitrary function $\varphi(x)$ always converges, even when the maxima and minima of $\varphi(x)$ can no longer be counted, provided only that we do not assign $x$ a value in whose immediate neighborhood infinitely many maxima and minima of $\varphi(x)$ accumulate. To prove convergence for the values just excluded, we must show that the first of the propositions above still holds if $f(\beta)$ goes from increasing to decreasing and back again infinitely often between $\beta = 0$ and $\beta = \delta$, where $\delta$ is arbitrarily small. Suppose, then, that $f(\beta)$ is such that the difference $f(\beta) - f(0)$ can be represented as a product whose first factor $\varphi(\beta)$, for infinitely small $\beta$, \DWPage{II}{387}remains finite, while the second, which I assume to be positive and will call $\psi(\beta)$, has the property that the integral $\int_0^\delta \psi(\beta)\frac{d\beta}{\beta}$ itself becomes infinitely small for infinitely small $\delta$, as it does, for example, for every positive power $\beta^p$. Then we need only split $\int_0^\delta f(\beta)\frac{\sin k\beta}{\sin\beta}\,d\beta$ into the two parts
\[
  f(0)\int_0^\delta \frac{\sin k\beta}{\sin\beta}\,d\beta
  + \int_0^\delta \varphi(\beta)\sin k\beta\,\frac{\psi(\beta)}{\sin\beta}\,d\beta,
\]
of which the first, with $\delta$ fixed, tends to $\frac{\pi}{2}f(0)$ as $k$ grows, while the second, if $\delta$ is chosen small enough, always stays below an arbitrarily small quantity. This, together with the fact that $\int_\delta^c f(\beta)\frac{\sin k\beta}{\sin\beta}\,d\beta$ has limit zero, proves the first proposition, at least under the assumption we just made about $f(\beta) - f(0)$.

Forgive me this long mathematical exposition, dear sir, hardly fit for a letter. I would not have dared it if I had seen, when I started, how long it was going to be.

Please accept, my honored patron, this expression of my deep admiration and heartfelt respect. \par\nopagebreak\smallskip\noindent\hfill Gratefully\hspace*{6em}\null \par\nopagebreak\noindent\hfill and devotedly yours,\hspace*{4em}\null \par\nopagebreak\smallskip\noindent\hspace*{2em}Berlin, Feb.~20, '53.\hfill\scn{Dirichlet.}\hspace*{1em}\null

\DWItemTitle{37_kronecker}{XXXVII}{388}{Correspondence between G. Lejeune Dirichlet and Leopold Kronecker,}{communicated by Mr.~Ernst Schering.\footnotemark}{Correspondence with Leopold Kronecker}
\footnotetext{Nachrichten der K.~G.~d.~W. zu Göttingen, meeting of July~4, 1885. Mr.~Schering introduces this correspondence with the words: ``Except for the first, these letters belong to the time Dirichlet spent in Göttingen, and this local connection gives them a special interest for us. As they also mean a great deal for the history of mathematics, I asked Mr.~Kronecker for permission to print these letters and also some that he had written to Dirichlet, to which the letters just mentioned refer; I knew that Dirichlet's son had given these back to their writer after his father's death. Mr.~Kronecker kindly gave this permission, and he also allowed his letters to Dirichlet, with Dirichlet's answers to them, to be handed over to the University Library here.''\Sig{F.}}

\par\Needspace{7\baselineskip}%
\DWSection{I. DIRICHLET TO KRONECKER.}
\indent I have been so remiss toward you, dear friend, that I almost despair of gaining your forgiveness. For you, as a young man, will hardly believe what I can offer as an excuse, since you can scarcely imagine how much a person in the middle ages of life, which I entered some time ago, lacks the flexibility it takes to find their bearings quickly in things they are not already somewhat familiar with. When your first letter arrived, I was so overloaded with 13 lectures a week and other duties that the little time I could give to studying your interesting account was nowhere near enough for me to get your investigations clear in my mind. I hoped that during the holidays I would get further into the substance of your work. My preliminary efforts had at least convinced me that you had taken up an often studied \DWPage{II}{389}subject from a new and, it seemed to me, very well-chosen angle. Unfortunately, that hope came to nothing, for just after the holidays began I came down with a bout of the flu that left me unable to make any exertion for more than three weeks. Now that in the last few days I have, I believe, come a little closer to understanding your work, I hasten to tell you that I think it very desirable for you to publish a short note on your investigations, since your continued poor health unfortunately keeps you from thinking of writing them up in full for now. If this note, which you really must write so that any mathematician not unfamiliar with the subject can get a full account from it, does not exceed the limits set for papers to be included in the Academy's Monthly Report, I will gladly present it to the Academy and propose that it be included in the Report\footnote{The two letters from \scn{Kronecker} to which \scn{Dirichlet} refers in this letter have not been found among the papers \scn{Dirichlet} left. Their mathematical content is reproduced in the note that \scn{Dirichlet} presented to the Berlin Academy in June 1853 and that was printed in the Monthly Report for that month.\Sig{E.~Sch.}}.

More when I see you. I hope your stay here will not fall between May~12 and~22, or at least not entirely, as I will be accompanying my wife during those days on a visit she is to make to Karlsbad\footnote{Mr.~\scn{Kronecker} kindly tells me that at the end of May 1853 he passed through Berlin on his way to Paris, where he was going to consult a doctor, and that he personally gave \scn{Dirichlet} the manuscript of the note mentioned in the preceding footnote.\Sig{E.~Sch.}}.

With warmest regards from my wife and me to you and your wife, I remain \par\smallskip\noindent\hfill Faithfully yours, \par\smallskip\noindent Berlin, May~3, '53.\hfill\scn{Dirichlet}.

\par\Needspace{7\baselineskip}%
\DWSection{II. KRONECKER TO DIRICHLET.}
\hspace*{2em}Dear Professor,

\smallskip To my great delight I have heard from many people that you like your new home very much and have every reason to be pleased with the change, though of course it has meant so heavy a loss for us here. How \DWPage{II}{390}much that loss affects me in particular, and how deeply I feel it, I hardly need tell you, for you know yourself how very much I owe you, and you know too that my chief reason for moving to Berlin was to be nearer to you. I had meant to visit you before this month was out, so that for a couple of days at least I could have the pleasure of your company, which I have missed for so long. But \scn{Borchardt} tells me that you are leaving for Paris in just a few days and will probably spend about four to six weeks there, so I will put off my plan until after your return, provided the permission you gave me in person some time ago to visit you still stands. I will no doubt hear in time when you are back in Göttingen---if not directly from you, then indirectly through \scn{Borchardt} or other acquaintances here. Now I could of course save everything else I have to tell you until then---but who knows what all may still squeeze in between the intention and the deed---and since I think I can still count on your taking the same interest in me as before, I would like to add a few words about my mathematical life this past winter.

I have actually worked quite steadily the whole time---since I got back from the seaside---and the results I have reached have for the most part rewarded my efforts. To be sure, I have not solved the main question I came upon about a year ago, but I have gained an insight into it that I value greatly. Besides, without solving it I have achieved the original aim for which I thought I had to solve it, and so completely that in that respect I really have nothing left to wish for. I have found a method, you see, for deriving all the properties of solvable equations of prime degree, which in simplicity and rigor should meet every reasonable demand\footnote{As Mr.~\scn{Kronecker} has kindly told me, this is the method he regularly presented in his university lectures---first in the winter of 1861/62---and later published in the Berlin Academy's Monthly Report for March 1879.\Sig{E.~Sch.}}. For the method demands no higher level of mathematical understanding than the problem it solves. I will spend the summer writing all this up carefully, and the account will be rather long only \emph{because} so very many individual results come out of it, and because I must not skimp on \DWPage{II}{391}space when it comes to setting out precisely certain quite new points of view\footnote{According to a letter Mr.~\scn{Kronecker} kindly sent me, the ``points of view'' meant here are those that led him to formulate the concept denoted by the expression ``domain of rationality''.\Sig{E.~Sch.}} that are missing particularly in the fragments of \scn{Galois} and \scn{Abel}, and without which one cannot maintain the necessary rigor. In a little note I will soon publish a few quite pretty results or---to put it more accurately---pretty insights that I have gained in working with those ``methods''; in the full papers I have to write up, these things would come only at the very end, and so would not appear for about a year. In this note I will also give a representation of the most general root of an \scn{Abel}ian equation with integer coefficients as a complex number, since I have now managed to put it in so simple a form that the ``necessary preliminaries from the theory of numbers'' (as I had to put it at the end of the note presented to the Academy here in June 1853) now amount to very little.~--- While I have thus finished investigating the solvability of equations whose degree is a prime, I have also spent a good deal of time on more general work, on the one hand by investigating the solvability of equations whose degrees are not prime, and on the other by no longer confining my investigation of equations to their solvability, but extending it to finding out all the properties an equation can have at all. In this respect, it is true, I have only got as far as seeing the whole great new field in front of me, that is, knowing clearly what there is to look for; but even that, I think, is not altogether insignificant in an investigation of such generality. My weak powers will probably not suffice to solve the very precise problem I have set myself in this regard for quite some time, if they ever do. But it is surely worth spending time and effort on a single question that takes in the whole theory of algebraic equations (in one unknown quantity). I will just add that I have solved this problem for the first few degrees---up to and including the seventh---that the difficulties begin only with the 7th degree, but that even in this special case I have found \DWPage{II}{392}results that seem to me \emph{very} interesting, both for their novelty and for their wonderful connection with the theory of complex numbers. What showed me how natural these abstract algebraic investigations are was the remarkable fact that---just as all solvable and \scn{Abel}ian equations occur in the theories of transcendental analytic functions---so all the ``affects'' (to use \scn{Jacobi}'s word) that I found a priori to be the only possible ones do in fact occur in certain known equations of the 7th degree.~--- As for the \emph{solvability} of equations whose degree is an arbitrary composite number, I have made substantial progress in this investigation too, without, however, bringing it to a complete close \dots my work on equations of prime degree will set out the simple points of view that properly separate the algebra from the theory of numbers in this entire field and so bring a clarity and certainty that have been lacking everywhere until now. But I am sure you will approve, dear Professor, of my breaking off the \emph{general} investigations I mentioned to get down at last to writing up the material that has accumulated in nearly three years of work and is by now fairly considerable---if not in substance---at least in bulk. I also want to finish a few very short papers \emph{right now} to send to Mr.~\scn{Liouville}; and I would be much obliged if, when you have the chance in Paris, you would lend the weight of your word to having them accepted by the Journal as soon as possible. In the first of these papers I will explain the little thing about \scn{Bernoulli} numbers that I did more than ten years ago; in the second I will give an extremely simple way to determine the sign of $\Dsum e^{\frac{2k^2\pi i}{p}}$, suitable for lectures on cyclotomy; in the third I will give a very simple proof of the irreducibility of $1+x+x^2+\dots+x^{p-1}$; and the fourth will substantially shorten a method \scn{Kummer} used in his paper on complex numbers.~--- These, dear Professor, are my good intentions for the next few weeks---I am still putting off writing up several other things I did this winter and earlier because I do not yet think they are ripe enough---for I \DWPage{II}{393}have found in my work on solvable equations that I have to keep things warm for a long time before they are ripe enough for publication.

But I am sure I have already tried your patience as a reader too hard, and so I will at last bring these lines to a close by wishing you a very pleasant journey and sending you and your wife the warmest regards from my wife and me. \par\smallskip\noindent\hspace*{2em}With the sincerest respect and affection \par\noindent\hfill Your\hspace*{7em}\null \par\noindent\hfill grateful pupil\hspace*{2em}\null \par\smallskip\noindent Berlin, March~3, 1856.\hfill\scn{Leopold Kronecker}. \par\medskip\noindent I should add \scn{Kummer}'s very best greetings. \par\noindent\hfill The same.

\par\Needspace{7\baselineskip}%
\DWSection{III. KRONECKER TO DIRICHLET.}
\hspace*{2em}Dear Professor,

\smallskip When I wrote to you on March~3 I had already thought, it is true, that something might upset my plans to go to Göttingen---but there was nothing that gave me any particular reason to fear it. In the meantime my old complaint has been troubling me again, my little boy---unwell all last winter---needed a change of air as soon as possible---and so we have been here in Koesen for some weeks, and at the end of July I will go from here to the seaside to get my own health back on track as best I can\footnote{Mr.~\scn{Kronecker} did in fact carry out his plan to go to Göttingen that same summer of 1856.\Sig{E.~Sch.}}. Since that leaves me once again relying on letters to keep me in your thoughts, you are getting these few lines merely as a cover letter for the offprint of a little paper; I already told you on March~3 what led me to write it. I hope that in your eyes that reason will be excuse enough for the existence \DWPage{II}{394}of the enclosed trifle, if you should ever happen to glance at it\footnote{These words refer to the paper on algebra published in the Berlin Academy's Monthly Report for April 1856.\Sig{E.~Sch.}}. If you do, I will say only that the numbers $k$ defined on p.~209, and their properties, gave me more trouble than you would think from looking at them, and that in general the derivations and proofs of the results I give about \scn{Abel}ian equations presented quite a few difficulties precisely when I had to work them out in the required detail.~--- The numbers $k$ I mentioned are interesting in several respects, by the way, and there is no doubt that in certain counts of forms they play the same role as the numbers you denote by $a$ and $b$ in the theory of quadratic forms. For if we consider (to keep the meanings I gave the letters $n$ and $m$ in the little paper) forms of the $n^{\text{th}}$ degree in several variables in general, we can define those corresponding to the simplest complex numbers as follows: ``the forms are to be decomposable into linear factors, and even the cyclic functions of these linear factors are to be rational functions of the variables (that is, with rational coefficients)''. Forms of this kind of the $n^{\text{th}}$ degree with determinant $m$ are then nothing but the norm forms (and their associates) of complex numbers formed from the periods $\varpi(\varrho)$, and it is in counting these forms that the $k$'s must come in. You see that this gives a simple definition of the forms that are obviously the first ones to consider, and that none of those accidental peculiarities come in that \scn{Eisenstein} had to call on to define the cyclotomic forms of the 3rd degree in 3 variables.~--- As for my work, I have made little progress in my main pursuit, because I have had to attend to writing up a few small things. But in many directions I have run ahead of what I can prove, drawn on by hopeful prospects, and in doing so I have gained insights into the nature of equations that, if they hold up, promise to be quite new and of considerable interest. But the field I am working in is entirely new and its complications are almost more than I can manage, so I think I will need years of work before I come to rigorous results. So, dear Professor, do not expect anything from me very soon in \DWPage{II}{395}\emph{this} direction, especially since I mean to spend a good deal of time giving my older results the most careful elementary treatment. And there is no hurry, after all---provided that my health gets better rather than worse as the years go by. Now just one more thing!

While working on a little theorem about equations with integer coefficients that will probably be printed in the first issue of the Journal to appear under \scn{Borchardt}'s name, I kept coming back to your note on complex units in the Academy's Monthly Report. Allow me to say that I think your \emph{presentation} there may lead to misunderstandings, and that in my opinion it would be better to begin, in part, at the end. \emph{Suppose} we have---and you show that one can always find one---a system of units
\[
  \Phi_1(\alpha),\quad \Phi_2(\alpha),\quad \dots,\quad \Phi_{h-1}(\alpha)
\]
for which, if $\alpha'$ and $\alpha$ are conjugate and we put
\[
  \Phi_k(\alpha)\pdot\Phi_k(\alpha') = a_k \quad\text{and}\quad \log a_k = A_k,
\]
the determinant $\Dsum \pm A_1 B_2 C_3 \dots$ does not vanish. Then there are no values, not all $0$, for $m_1, m_2, \dots, m_{h-1}$ that would satisfy \emph{all} the equations
\begin{align*}
  A_1 m_1 + A_2 m_2 + \cdots + A_{h-1} m_{h-1} &= 0,\\
  B_1 m_1 + B_2 m_2 + \cdots + B_{h-1} m_{h-1} &= 0,\\
  &\vdotswithin{=}.
\end{align*}
\emph{So}
\[
  \Phi_1(\alpha)^{m_1}\Phi_2(\alpha)^{m_2}\dots\Phi_{h-1}(\alpha)^{m_{h-1}} = 1
\]
cannot hold for any integer values of $m_1, m_2, \dots, m_{h-1}$, since otherwise, because the underlying equation is irreducible, it would follow that
\begin{align*}
  \Phi_1(\alpha')^{m_1}\Phi_2(\alpha')^{m_2}\dots &= 1,\\
  \Phi_1(\beta)^{m_1}\Phi_2(\beta)^{m_2}\dots &= 1,\\
  \Phi_1(\beta')^{m_1}\Phi_2(\beta')^{m_2}\dots &= 1 \quad\text{etc.}
\end{align*}
and \emph{thus}, by multiplying these equations in pairs, we would have
\[
  a_1^{m_1}\pdot a_2^{m_2}\cdots = 1,\quad b_1^{m_1} b_2^{m_2}\cdots = 1 \quad\text{etc.}
\]
for \emph{all} $h$ equations, which is precisely what cannot happen. Consequently $\Phi_1(\alpha)$, $\Phi_2(\alpha) \dots$ form a system of independent units.

\leavevmode \DWPage{II}{396}I think reversing the order of your arguments in this way would guard against certain misreadings. The words on p.~106, ``Now if, for example, three solutions are to \dots'', and then the passage ``If one takes into account \dots'', can in turn give rise to the following impressions: \begin{enumerate} \item[1,] That for a system of independent units not a single one of the $h$ equations above can hold---whereas it is only impossible for \emph{all} of them to hold. \item[2,] One might think that the equation $a_1^{m_1} a_2^{m_2}\cdots = 1$ implies the equation $b_1^{m_1} b_2^{m_2}\cdots = 1$ and so on, whereas it is only from the fact that the equation
\[
  \Phi_1(\alpha)^{m_1}\Phi_2(\alpha)^{m_2}\cdots = 1
\]
holds that we can conclude that all the others hold. The equation $a_1^{m_1} a_2^{m_2}\cdots = 1$, that is,
\[
  \Phi_1(\alpha)^{m_1}\Phi_1(\alpha')^{m_1}\Phi_2(\alpha)^{m_2}\Phi_2(\alpha')^{m_2}\cdots = 1,
\]
tells us nothing about whether it still holds when $\alpha$ is changed to $\beta$. \end{enumerate}

I will just mention the cases in which, for a system of independent units $\Phi_1(\alpha), \dots, \Phi_{h-1}(\alpha)$, one or more of the equations
\[
  a_1^{m_1} a_2^{m_2}\cdots = 1,\quad b_1^{m_1} b_2^{m_2}\cdots = 1,\quad \dots
\]
are in fact satisfied (but of course \emph{not all} of them). If, for example, there is a unit $\Psi(\alpha)$ with analytic modulus $= 1$ that is nevertheless not a root of unity (and it is easy to show that this is \emph{possible}), then by your fundamental theorem we must have
\[
  \omega\Psi(\alpha) = \Phi_1(\alpha)^{m_1}\Phi_2(\alpha)^{m_2}\dots\Phi_{h-1}(\alpha)^{m_{h-1}},
\]
if $\Phi_1(\alpha), \dots$ are the fundamental units and $\omega$ denotes a root of unity. If we change $\sqrt{-1}$ to $-\sqrt{-1}$ in this equation, we get
\[
  \omega^{-1}\pdot\Psi(\alpha') = \Phi_1(\alpha')^{m_1}\pdot\Phi_2(\alpha')^{m_2}\dots\Phi_{h-1}(\alpha')^{m_{h-1}},
\]
and multiplying the two equations, taking into account that $\Psi(\alpha)\Psi(\alpha') = 1$, gives
\[
  1 = a_1^{m_1}\pdot a_2^{m_2}\dots a_{h-1}^{m_{h-1}},
\]
where the $m$'s are not all $0$. There is more that could be said about this, but it is not worth writing it all out, so I will leave the subject and ask you only whether you find it interesting that one can find cyclotomic solutions of the equation $x^2 + Dy^2 = 4p$ when $p \equiv 1 \Dmod{D}$. It is easy to see this as a \DWPage{II}{397}generalization of \scn{Jacobi}'s $\Psi$'s, which in his case give only the solutions of $x^2 + 3y^2 = 4p$ and $x^2 + 7y^2 = 4p$. This whole observation was just a by-product of more general considerations that otherwise have not yet proved fruitful enough.

If for greater simplicity we take $D = \lambda$ to be a prime of the form $4n+3$, then, if $\alpha^\lambda = 1$, $x^p = 1$, and $p = k\lambda + 1$, in \scn{Jacobi}'s notation we have
\[
  (\alpha, x) = x + \alpha x^g + \alpha^2 x^{g^2} + \cdots,
\]
and the product $\Dprod(\alpha^a, x)$ taken over all quadratic residues $a$ modulo $\lambda$ is easily seen to be of the form $\tfrac{1}{2}u + \tfrac{1}{2}v\sqrt{-\lambda}$, where $u$ and $v$ are integers. Now we have
\[
  \frac{u + v\sqrt{-\lambda}}{u - v\sqrt{-\lambda}} = \left(\frac{U + V\sqrt{-\lambda}}{U - V\sqrt{-\lambda}}\right)^{\frac{\Dsum b - \Dsum a}{\lambda}}
\]
if $U$ and $V$ denote the numbers in the solution of $U^2 + \lambda V^2 = 4p$. We see from this that for a given $p$ and $\lambda$ we can set up an equation of degree $\frac{\Dsum b - \Dsum a}{\lambda}$ that (if $U^2 + \lambda V^2 = 4p$ is solvable in integers) has a single rational root, from which the values of $U$ and $V$ follow at once. ---

I have---I see it to my horror---gone on far too long again, and so I ask you to forgive me. I ask you too to give my warmest regards and my wife's to your wife, and finally I ask you to continue always to show me the goodwill I value so very much. \par\smallskip\noindent\hspace*{2em}With deepest affection and respect \par\noindent\hfill Your\hspace*{7em}\null \par\noindent\hfill grateful pupil\hspace*{2em}\null \par\smallskip\noindent Koesen, June~26, 1856.\hfill\scn{Leopold Kronecker}.

\par\Needspace{7\baselineskip}%
\DWSection{IV. KRONECKER TO DIRICHLET.}
\hspace*{2em}Dear Professor!

\smallskip I have just written a couple of lines to Dr.~\scn{Dedekind}, and my old affection prompts me to send a few words to \DWPage{II}{398}you too, even at the risk that your interest in me may have cooled somewhat in the meantime. All the more so as I have little hope of seeing you again in person soon\footnote{\scn{Dirichlet} had visited Berlin in December 1856.\Sig{E.~Sch.}}, for you are always traveling west, and for many reasons I cannot come to Göttingen.~--- My mathematical work went oddly this past winter: both in writing up my algebra and in my further investigations into the affects of equations, I was interrupted all the time by things that seemed to have little to do with them, though I hardly have any reason to be unhappy about those interruptions. For I have found quite a few very interesting things, and since I feel so independent, chiefly because I am not tormented by a trace of ambition of any kind but find my pleasure solely and entirely in knowing what is true, I care little \emph{what} I spend my time on at any given moment, as long as I put it to \emph{good} use.~--- The two main episodes in my work concerned the complex multiplication of elliptic functions and the theory of ideal numbers in their greatest generality. As for the first subject, I told you my first results here back in December. In the first three months of this year I found many more results of the same kind, proved everything rigorously, and essentially finished the investigation as a whole. The little field of mathematics I explored in the process was extremely interesting to me in many ways. The elegance of the results and the simplicity of the methods of proof, the connection between analysis and the theory of numbers, the further prospects the work opens up---all this combined to spur on my enthusiasm for the investigation and then to reward it. I will briefly give the main results: 1, The moduli $k$ for which multiplication by $a + b\sqrt{-D}$ takes place are roots of a solvable equation of the $H$th degree whose coefficients are complex numbers of the form $a + b\sqrt{-D}$, where $H$ is the number of quadratic forms of determinant $-D$. 2, The equation has this feature of the equations studied by \scn{Abel}: all its roots are rational functions of a single one, and if $k$, $\theta(k)$, $\theta_1(k)$ denote such roots, then $\theta\theta_1(k) = \theta_1\theta(k)$. The number of cycles or periods that arise here in \scn{Abel}'s sense is equal to \DWPage{II}{399}\scn{Gauss}'s exponent of irregularity for $-D$. If that number $= 1$, so that the equation is what I call ``Abelian'', then the determinant is regular. I have some hope of still being able to determine whether or not the equation is Abelian, and so whether the determinant is regular or irregular. At least I can already say what form such a determination would take, and that in itself is remarkable enough. 3, From the $H$ moduli $k$ one can give the coefficients of a system of inequivalent quadratic forms of determinant $-D$ in transcendental form. 4, Certain rational functions of the irrational quantities $k$ can be taken as ideal numbers that replace the quadratic forms. These ideal numbers shed light on some peculiar features of the theory of numbers and algebra, and in this connection I will say only that they necessarily appear when one sets up the Abelian equations with complex coefficients. Their analogy with the \emph{actual} numbers $a + b\sqrt{-D}$ is also clear from the way they take their place outright in the multiplication of elliptic functions. 5, At any rate, the investigation I have described has the merit of drawing attention to the simplest expression, for calculation and in general, for the number of forms of determinant $-D$. The investigation gives, in fact, a host of recurrent formulas of the simplest kind for the numbers of forms belonging to the determinants $-D$, $-D + 1^2$, $-D + 2^2$, $-D + 3^2$, $\dots$. Many of these formulas follow quite simply from the connection between the number of forms and the number of representations as a sum of $3$ squares, and, better still, the theory gives a proof of that connection. But some of the formulas seem to me hard to prove arithmetically. Despite the effort I have spent on it, I have no idea how it can be done. Here is one of \emph{these} formulas as a sample: Let $F(m)$ be the number of forms of determinant $-m$; then
\[
  F(n) + 2F(n-1) + 2F(n-4) + 2F(n-9) + 2F(n-16) + \cdots = \Phi(n),
\]
where $\Phi(n)$ is the sum of the divisors of $n$ that are greater than $\sqrt{n}$, and where \mbox{$n \equiv 3\;\mathrm{mod.}\,4$}. 6, If $n$ is prime, then $\Phi(n) = n$, and the forms have a remarkable property that I have not yet proved and that I found by some very peculiar inductive reasoning, a property that shows that the determinants $n$, $n-1$, $n-4 \dots$ are in many respects to be considered together. If we take all the \DWPage{II}{400}reduced forms for all these determinants $-(n-r^2)$, and for each of these forms $(a, b, c)$ take the numbers to which the expression $\frac{b\pm\sqrt{-n+r^2}}{a}$, or rather $\frac{b\pm r}{a}$, is congruent modulo $n$, we get exactly all the numbers $0, 1, 2 \ldots (n-1)$. Isn't that beautiful? 7, If $D$ can be represented as a sum of three squares, one can express the number of forms in the simplest way in terms of the numbers of representations of $D-1$, $D-4$, $D-9\ldots$ as a sum of $2$ squares; since these counts depend only on the prime factors, this gives a way of calculating the number of forms that---with the help of a factor table---essentially comes down to ``reading it off''. 8, The moduli $k$ for which the modular equations have equal roots are of the kind described above. This characterizes the elliptic functions I have been considering as limiting values, so to speak, of the general ones, and specifically as ones that lie a step closer than the outermost limit, that is, the circular functions. While the latter have only multiplication, my particular elliptic functions also have transformation, but here it is itself a \emph{kind} of multiplication; multiplication is represented by the forma principalis [the principal form], and the transformations by the other forms. Haec hactenus. [So much for that.] Right now I am deep in investigations of general complex numbers of the kind whose units you have considered. I have settled the concepts of ideal numbers, reduction of forms, and so on, and have gained a very remarkable simplicity by considering things in this full generality. And it is not an \emph{empty} generality; for I am on the track of some very beautiful results, and I know fairly well how far I will get. The best of it is that one can define the notion of derived forms in general for all these decomposable forms and, I believe, also work out in general the ratio between the numbers of primitive and derived forms. For a large class (including the quadratic forms and the cyclotomic forms) I have already managed it. My investigations also give some insight into your result on the number of forms of a real determinant in the theory of complex numbers. But enough! I have run out of space, time, and probably your patience as well, so I ask you only to keep a little goodwill for me

\smallskip
\noindent\hfill Sincerely and devotedly yours,\hspace*{2em}\mbox{}\\[0.35em]
\noindent\begin{minipage}[t]{0.46\linewidth}
\hspace*{2em}Berlin, May 17, 1857.\\
\hspace*{2.8em}{\small Köthner Str. 12.}
\end{minipage}\hfill
\begin{minipage}[t]{0.46\linewidth}
\raggedleft \scn{Leopold Kronecker.}\hspace*{1em}\mbox{}
\end{minipage}

\par\Needspace{7\baselineskip}%
\DWPage{II}{401}\DWSection{V. DIRICHLET TO KRONECKER.}

\DWTab{\begin{center}
\begin{tabular}{@{}l@{\qquad}l@{}}
Dr.~\scn{Kronecker} & \\
 & \hspace*{1em}in Berlin \\
 & {\small Köthener Str. No. 12.}
\end{tabular}
\end{center}}
\medskip

Since you know from experience, dear friend, how deeply ingrained my bad habit is of answering even my dearest friends' letters very late, you will hardly be surprised that the news \scn{Borchardt} and \scn{Ehlert} brought here, that you were away from Berlin, kept me from carrying out my firm resolve to write to you during the Pentecost break. But now that I hear from \scn{Dedekind} that you are back and mean to leave Berlin again soon, I can no longer put off thanking you most warmly for your very interesting letter. I can find no better way to express the immense pleasure it gave me to hear of your beautiful discoveries than to call out to you, with the fullest conviction, \emph{macte virtute} [well done, and more of the same]. At the same time I cannot hide from you that there is a little selfishness mixed in with this pleasure, since, for all my modesty, I cannot deny myself the credit of having first introduced you to the lower reaches of one of the sciences on whose heights you now stride as a master. I say only one of these sciences on purpose, for I must declare myself entirely innocent of your algebraic greatness.

My interest in the remarkable relations you have found between quadratic forms, algebra, and elliptic functions is all the keener because I too have sometimes gone in search of similar relations. I hinted at one way of looking at the matter in \S~7 of my paper R. s. d. a., but what I said there, as I later realized, is badly obscured by the condition I assumed there, that in the double sums over $x$ and $y$ the trinomial $ax^2+2bxy+cy^2$ must be relatively prime to $D$. By removing that condition I gained a much simpler point of view, and from there I have followed the subject a good deal further. But if I read your unfortunately very brief account rightly, I think my observations \DWPage{II}{402}have hardly anything in common with your beautiful results, which seem to depend essentially on specializing the modulus, whereas my argument assumes that $k$ and the $q$ that depends on it remain unspecified. That makes me all the more eager to learn the foundation and the real starting point of your investigations. I think I can count on seeing them published soon, since you yourself consider the work essentially complete and describe it as being of moderate length.

As for me, I am now writing up the paper on hydrodynamics whose subject we touched on at Christmas. The main result can be put roughly as follows.

``If a homogeneous incompressible fluid mass whose parts attract one another according to \scn{Newton}'s law, and which is subject at its surface to a pressure that is constant or depends only on time, initially has the shape of an ellipsoid, and if, further, the initial motion can be resolved into two simpler motions, a rotation about an axis through the center with the same angular velocity for all elements of the mass, and a second motion in which all elements of the mass move relative to three given planes intersecting at right angles at the center in such a way that the components of their velocities perpendicular to each of those planes are proportional to their distances from the planes, then the surface will at any time have the shape of an ellipsoid concentric with the original one, but with axes that vary in length and direction with time. For the motion of the individual elements, the same holds as was assumed for the first instant, that is, the instantaneous motion is at every time made up of two simple motions as defined above, except that in general the axis of rotation and the three planes corresponding to these motions vary with time.''

It is easy to see that the assumed initial state of motion involves $8$ arbitrary quantities, and it is remarkable that for such an initial state one can give the general character of the ensuing motion. I say ``the general character of the motion'', for to know it completely one has to determine $9$ functions of time, defined by as many equations: one finite equation and $8$ differential equations of the $2$\textsuperscript{nd} order, for which in general $7$ first integrals \DWPage{II}{403}can be given. The complete solution can be worked out only in special cases, one of the simplest being when the ellipsoid has two equal axes and the motion begins with no initial velocity.

My equations give the solution to a problem that seems to be of some interest, even though the result is purely negative. The familiar results found by \scn{Maclaurin} and \scn{Jacobi} naturally lead to the question of when a homogeneous fluid ellipsoid whose elements attract one another according to \scn{Newton}'s law can rotate about its center of gravity like a rigid body. The answer is that this is possible only when the motion is about a fixed axis that coincides with one of the principal axes of the ellipsoid, which is the case \scn{Maclaurin} and \scn{Jacobi} studied.

Once I have taken care of something my wife asked me to do, the paper will be at an end, and so will this long letter. What she asked me to do was to ask you kindly to make my wife's excuses to your wife for her not having been able to visit her (fine style) last winter. \scn{Ehlert} can testify to how rushed my wife was during her short stay and how she managed to make only the smallest fraction of the visits she had planned.

\smallskip
\noindent\hfill Vale et mihi fave [Farewell, and think kindly of me]\hspace*{5em}\mbox{}\\[0.35em]
\noindent\begin{minipage}[t]{0.46\linewidth}
\hspace*{2em}\scn{Göttingen}, July 4, 1857.
\end{minipage}\hfill
\begin{minipage}[t]{0.46\linewidth}
\raggedleft \scn{Dirichlet.}\hspace*{2em}\mbox{}
\end{minipage}

\par\Needspace{7\baselineskip}%
\DWSection{VI. DIRICHLET TO KRONECKER.}

I hasten, dear friend, to thank you for your kind letter\footnote{This letter from Mr. \scn{Kronecker} was not found among the papers \scn{Dirichlet} left.\Sig{E.~Sch.}} and at the same time to send you the earlier one from May, as you asked. Of course you will have to return the latter to me later, as it belongs to me, but there is no hurry about that, since I have a copy made by \scn{Dedekind} at my disposal any time. I take formal note, as the lawyers say, of your kind promise to visit me, though I hope I may see you in Berlin \DWPage{II}{404}sooner still. I will take care of your request about \scn{Riemann}, whose present whereabouts I am not sure of---he was in Harzburg for quite some time---by writing to \scn{Dedekind} today and asking him to pass your request on to \scn{Riemann}.

Please give your wife my warmest regards and my wife's, and give our friends \scn{Ehlert}, \scn{Kummer}, \scn{Weierstrass}, and \scn{Borchardt}, if he is back, the most cordial greetings from

\smallskip
\noindent\hfill Faithfully yours,\hspace*{4em}\mbox{}\\[0.35em]
\noindent\begin{minipage}[t]{0.46\linewidth}
\hspace*{2em}\scn{Göttingen}, Oct. 4, 1857.
\end{minipage}\hfill
\begin{minipage}[t]{0.46\linewidth}
\raggedleft \scn{Dirichlet.}\hspace*{2em}\mbox{}
\end{minipage}

\par\Needspace{7\baselineskip}%
\DWSection{VII. KRONECKER TO DIRICHLET.}

\noindent\hspace*{6em}Dear Professor,
\smallskip

First of all, my warmest thanks for taking care of my recent request so very promptly!~--- In the meantime I have suffered a very heavy loss---my mother died in her fifty-ninth year, of a chronic illness, but so suddenly that when I hurried to Liegnitz six weeks ago at the first word, I found her already dead. I stayed on with my poor father for a few weeks, and the blow took a great deal out of me, in mind and body. After that there were various minor illnesses here in my little family---so you can imagine that my work went very slowly, and I must ask you to make allowances.

I am taking the liberty of sending you the little note I have written about my ``work on ellipt. functions'' and of enclosing three more copies for you to pass on to Messrs. \scn{Riemann}, \scn{Dedekind}, and \scn{Stern} whenever you happen to have the chance. I would need more space to excuse it than the text itself takes up; but the full account will follow so soon that I will let it explain everything itself. A few small oversights in my letter of May 17, which I am returning with this one, are corrected in the printed note. Only on two points was I actually mistaken in the \DWPage{II}{405}spring. I. At the time I had worked out a proof that the equations on which the values of the moduli depend are irreducible---and that proof is wrong. I am still convinced that those equations are irreducible, but since I cannot yet prove it, I have had for the time being to give up the conclusion about the exponent of irregularity that I based on it. That conclusion could---as long as their irreducibility is not established---be drawn only in the form of alternatives, which is neither beautiful nor simple enough to go into the enclosed note.~--- II. I was also mistaken last spring in thinking that I was more or less finished with the field of mathematical investigation in question, whereas now an abundance of new and rich material is opening up to me. This time, though, against my habit and inclination, I will go ahead and publish \emph{before} I have worked the matter out \emph{completely}; I will show in two parts of my paper that those equations are solvable and how they apply to the theory of quadratic forms of negative determinant, but I will probably put off the further applications, especially to the composition of forms.~--- I hope you will approve of your poor pupil's making do with this much---for I see at last that I can no longer, and must no longer, pursue my ideal of producing even \emph{one} paper---even in lower regions---as complete in itself as all of yours are. It is just my cross to bear that I always get into fields that call for better powers of mind than nature has given me and take more \emph{time} than I can count on, with a body that is, after all, very unreliable.~--- In writing the paper I will assume \emph{nothing} from the theory of quadr. forms, to show clearly that the ellipt. functions do all of it for themselves. But before I do that for ``composition'' too, I simply must talk to you in person, the master of all these fields. I hope you will come here over the Christmas holidays; if not---I will come to Göttingen later. \scn{Kummer}, who has made very fine progress with his proof of the law of reciprocity, asks me to send you his warmest greetings. Please give your wife, who I hope arrived there safely, my warmest regards and those of my wife, who still has not quite recovered from the flu. Finally, dear \DWPage{II}{406}Professor, I ask you yourself to continue to show me the goodwill I prize above all else

\smallskip
\noindent\hfill Faithfully and gratefully yours,\hspace*{2.5em}\mbox{}\\[0.35em]
\noindent\begin{minipage}[t]{0.46\linewidth}
\hspace*{2em}\scn{Berlin}, Dec. 2, 1857.
\end{minipage}\hfill
\begin{minipage}[t]{0.46\linewidth}
\raggedleft \scn{Leopold Kronecker.}\hspace*{1.5em}\mbox{}
\end{minipage}

\smallskip Please give \scn{Riemann} and \scn{Dedekind} my warm greetings

\noindent\hfill The same.\hspace*{5em}\mbox{}

\par\Needspace{7\baselineskip}%
\DWSection{VIII. DIRICHLET TO KRONECKER.}

\DWTab{\begin{center}
\begin{tabular}{@{}l@{\qquad}l@{\qquad}l@{}}
 & Dr.~\scn{Kronecker} & \\
 & \hspace*{1.5em}(of Berlin) & at present \\
 & & \hspace*{1em}in \\
postpaid & & Ilsenburg.
\end{tabular}
\end{center}}
\noindent\hfill Göttingen, July 23, '58.\hspace*{1em}\mbox{}
\smallskip

Since you said the other day at the railway station in Harzburg\footnote{In July \scn{Dirichlet} spent a few days visiting Mr. \scn{Kronecker}, who was spending the summer in Ilsenburg. On \scn{Dirichlet}'s return journey to Göttingen, Mr. \scn{Kronecker} accompanied him by carriage from Ilsenburg to Harzburg.\Sig{E.~Sch.}}, dear friend, that you would like to know the starting point of my investigations into the connection between quadratic forms of negative determinant and elliptic functions, I will give you my basic formula in a few words for the special case where the determinant is the negative of a prime $p$ of the form $4n+3$, as well as I can without going into long explanations for which I have no time. I have already hinted at this connection in the second part of my paper R. s. d. a. etc., but there things are complicated because the representations leave out the numbers that have a common divisor with the determinant. If we drop that assumption, the formula for the special case just mentioned reads as follows in \scn{Jacobi}'s notation:
\[
\frac{k}{\sqrt{p}} \frac{K}{\pi} \Dsum \Dleg{s}{p} \sin\operatorname{am}\, s \frac{4K}{p}\Sic{37}
= \Dsum q^{\frac{1}{2}(ax^2+2bxy+cy^2)} + \text{etc.}
\]

The sum on the left runs from $s=1$ to $s=p-1$, \DWPage{II}{407}and the double sums on the right are taken over all pairs $x, y$ for which the particular quadratic form $(a, b, c)$ (of the first kind, or proprie primitiva [properly primitive]) takes an odd value. The condition just stated could easily be dropped, though, if one brought in the forms of the second kind as well. Each double sum can now, as I noted in the passage I mentioned, be split into a finite number of products, each of two single sums of the form
\[
\Dsum_{x=-\infty}^{x=\infty} q^{(\delta x+\varepsilon)^2},
\]
where $\delta$ and $\varepsilon$ are rational numbers. But as follows easily from the properties of $\varTheta$ given by \scn{Jacobi}, though as far as I know no one has pointed this out before, every such single sum can be put in the form
\[
\sqrt{\frac{K}{\pi}}\Sic{38}\,\varphi(k),
\]
where $\varphi(k)$ is an algebraic function of the modulus $k$ belonging to $q$. Now since, on the other hand, each of the $\sin\operatorname{am}$ terms on the left is also an algebraic function of $k$, the equation expresses a relation between algebraic functions of $k$, which is left free to vary. One can therefore say that the \emph{whole} theory of forms of negative determinant and of the numbers they can represent comes down to relations between the roots of algebraic equations and must be derivable from those relations. This rapprochement is all the more remarkable because so far not a trace of a similar connection has been found for forms of positive determinant.

Since our recent conversation on the ride from Ilsenburg to Harzburg, I have managed to pin down much more closely the sum $\Dsum_{s=1}^{s=n} \Dsqleg{n}{s}$, where $[\;]$, as in \scn{Gauss}, denotes the greatest integer, and which I could previously give only to within an error of order $\sqrt{n}$. Finding the means to do this, which in all likelihood will apply to the cases that follow as well, gives me great pleasure, to be sure, but it comes at an awkward time: it is drawing me away from finishing the paper on hydrodynamics, which really must be finished at last.

\leavevmode \DWPage{II}{408}Please give my warmest regards to your wife, to the other ladies in Ilsenburg, and to Dr.~\scn{Benzler}.

\smallskip
\noindent\begin{minipage}[t]{0.55\linewidth}
\hspace*{2em}\scn{Borchardt} must be better, since he meant to visit my wife in Charlottenburg.
\end{minipage}\hfill
\begin{minipage}[t]{0.40\linewidth}
\vspace*{0.4em}
Faithfully yours,\\[0.35em]
\hspace*{3em}\scn{Dirichlet.}
\end{minipage}

\par\Needspace{7\baselineskip}%
\DWSection{IX. DIRICHLET TO KRONECKER.}

\noindent\hfill Göttingen, July 31, 1858.\hspace*{1em}\mbox{}
\smallskip

Since I wrote to you a week ago yesterday, dear friend, I have had a letter from my wife in Prussia from which it \emph{seems} that she did not see \scn{Borchardt}, who had said he meant to visit her in Charlottenburg. I am afraid, then, that our friend's condition may have worsened again, so please tell me in a word or two what you have heard about him from Berlin. A letter from \scn{Heine} that came in yesterday does not say a word about your having summoned him to the Harz; I suppose that will not happen at all now, since from what you told me the other day your departure for Helgoland must be just around the corner.

With my warmest regards to your wife

\smallskip
\noindent\hfill Your devoted\hspace*{4em}\mbox{}\\[0.35em]
\mbox{}\hfill \scn{Dirichlet.}\hspace*{2em}\mbox{}

\par\Needspace{7\baselineskip}%
\DWSection{X. KRONECKER TO DIRICHLET.}

\noindent\hfill Ilsenburg, Sunday, August 1, 1858.\hspace*{1em}\mbox{}
\smallskip

Dear Professor, I have just received your letter of yesterday and hasten to give you news of our friend \scn{Borchardt}, whom I saw in Braunschweig a week ago today. I must tell you in a few words how it happened that I saw him without being able to keep our arrangement. The fairly settled fine weather on the Monday after you left here prompted me to go ahead with my plan to spend several days on a trip to the Brocken and the Lower Harz. Weather \DWPage{II}{409}and other delays kept me away from here until a week ago Saturday. In the meantime I had not written to \scn{Borchardt} or to \scn{Heine}, since from \scn{Kummer}'s earlier report on how \scn{Borchardt} was, I thought his departure would be put off for quite some time yet. To my surprise, when I got back here on Saturday I found word from \scn{Borchardt} that he would arrive in Braunschweig at noon on Sunday. It was quite impossible by then to let you know in time, especially since I knew you would be lecturing again on Monday, so even if \scn{Borchardt} had waited longer in Braunschweig it would have done no good. So I went over by myself on Sunday and was with \scn{Borchardt} from 1 to 8 o'clock. Naturally he was very sorry to have missed your visit---and perhaps \scn{Heine}'s too---through circumstances that it might in part have been in my power to prevent. But now, dear Professor, you have all the facts to pronounce your own verdict on me. So much for any excuses I may have; as for \scn{Borchardt}, I did find him very weak and run-down, but I hope all the same that he will have safely completed his journey to the Isle of Wight, which he was making in short daily stages accompanied by a capable servant. He also expects to meet his cousin \scn{Hellborn}, now Mrs.~\scn{Sussmann}, and her husband on the Isle of Wight, so he will feel all the less alone there. As I heard from Berlin a few days ago, \scn{Borchardt} had another slight attack only a few weeks ago, and it is from then that his real improvement dates; until then the illness had been running a rather slow course, but it had shown no real sign of letting up.~--- \scn{Borchardt} means to spend about 5 weeks in England and, if he is well by then, to go to Sorrento for a while as well. The two stretches of coast are rather far apart, it is true---but steam trains and steamships go fast. I will not learn \scn{Borchardt}'s address on the Isle of Wight until I get to Helgoland, where I plan to go the day after tomorrow with my son \scn{Ernst}, and where (to judge by a letter from Berlin yesterday) \scn{Weierstrass} and \scn{Kummer} may follow me.

After all this personal news, let me thank you most warmly for your kind letter of July 23 and tell you how very flattered I feel that you told me so promptly \DWPage{II}{410}and, even more, how immensely what you wrote interested me. Your progress in evaluating $\Dsum \Dsqleg{n}{s}$ really is so splendid that no other consideration should be allowed to spoil your pleasure in it. Nor, surely, will any misgivings keep you from pursuing these investigations further, for their pull is too strong. And after all, with a mind as wide-ranging as yours, it can hardly be difficult to write up finished investigations on the side even while working in altogether different fields. That is just the advantage our great men have: they not only \emph{have} an abundance of ideas, but that abundance does not keep them from making use of them.~--- I will put your beautiful observations on ellipt. functions to proper use as soon as I get back to Berlin. I will work out the transformation you indicated of $\Dsum q^{\frac{1}{2}(ax^2+2bxy+cy^2)}$ into products of two single sums $\Dsum q^{(\delta x+\varepsilon)^2}$ and in particular try to determine the rational numbers $\delta$ and $\varepsilon$. They probably depend \emph{directly} on the coefficients of the forms, at least in such a way that---while the left side of your main equation plainly contains algebraic functions that depend on the modular equation of the $p$th order---the right side will contain algebraic functions that come from modular equations of other orders. Relations of this sort are of the greatest interest to me algebraically---we know some already, to be sure, but those that follow from your equation are certainly quite different from the ones already known. And the consequences of your equation for the theory of numbers must be quite different from the ones \emph{I} drew from the theory of ellipt. functions. But I believe your equation will still yield interesting results when one gives the modulus $k$ one of the special numerical values I singled out for study. Of course all my ideas and intentions along these lines are still very indefinite---Ilsenburg is not a good climate for mathematical studies---but from Berlin I hope to show my gratitude for the valuable things you have told me. My dear wife sends you her very warmest regards, and for my part I ask you to continue to give me the friendship I value so very much.

\smallskip
\noindent\hfill Faithfully yours,\hspace*{5em}\mbox{}\\[0.35em]
\mbox{}\hfill \scn{Kronecker.}\hspace*{3em}\mbox{}

\leavevmode \DWPage{II}{411}My best greetings to your son \scn{Ernst} and my warmest regards to your mother and to Messrs.~\scn{Weber}, \scn{Listing}, and \scn{Riemann}. One more request: please do not tell anyone else about the ideas I shared with you on the algebra of the future, especially about using \scn{Jacobi}'s linear equations for $\sqrt{M}$. I would like first to see for myself whether my speculations come to anything.

\smallskip
\noindent\hfill The same.\hspace*{6em}\mbox{}

\DWRule

\DWItemTitle{38_humboldt}{XXXVIII}{412}{From the correspondence between Alexander von Humboldt and G. Lejeune Dirichlet.}{}{From the correspondence between Alexander von Humboldt and G. Lejeune Dirichlet}%
{\small\indent Several of \scn{A.~von Humboldt}'s letters to \scn{G.~Lejeune Dirichlet} show that Dirichlet contributed to Kosmos. Here is what \scn{Humboldt} says in a letter that must have been written shortly before the second volume went to press, so around 1847:\par}\smallskip

``I write you these lines in the midst of a great deal of idle and futile bustle; but it would be unfeeling and ungrateful of me not to tell you, my dear and esteemed friend, how touched I am by the time you had to sacrifice to answer my request. You have satisfied me, and satisfied me perfectly, on the only point that could find a place in my historical sketch. You have done it with that restraint and precision in expressing ideas that are so characteristic of everything that comes from your pen. I do not name you, since that would make you ``the Minister responsible'', but I have put the passages in quotation marks, which, as I said on p.~XIV of the preface, indicates that the sentence is borrowed from one of my friends. Since you are less of an Indophile than I am---family duty, in my case---you cherish the mischievous hope that one day someone will discover some fragment of Diophantus that will give us what so far we find only among the Indians. I hope that this bit of malice will not succeed, and if I knew as much mathematics as I do not know, I would also put in the balance of probabilities the distinctive character of the analysis, the local flavor of the Indian algebraists, poets in meter and colorists in symbols. Do not let these sentences make you fear that I have added anything to the sacramental sentence. I took good care not to.''

\medskip{\small\DWPage{II}{413}This letter seems to refer to the following passage in Kosmos (vol.~II, p.~262):

``In the algebraic works of the Indians we find the general solution of indeterminate equations of the first degree and a more developed treatment of those of the second than in the writings of the Alexandrians that have come down to us; there can therefore be no doubt that, had the works of the Indians become known to Europeans two centuries earlier and not only in our own day, they would necessarily have furthered the development of modern analysis.''\par}

\par\Needspace{7\baselineskip}%
\DWSection{A.~VON HUMBOLDT TO G.~LEJEUNE DIRICHLET.}
\indent Here, my dear friend and colleague, is the question I told you long ago I would ask, about naming the days of the week by using periodic series. The ancients (as in the Somnium Scipionis and in a famous passage of \scn{Dio Cassius}; \scn{Ideler}, vol.~I, p.~179) counted the planets in this order:
\DWTab{\begin{center}
\begin{tabular}{ll}
Saturn & \DWSaturn\\
Jupiter & \DWJupiter\\
Mars & \DWMars\\
Sun & \DWSun\\
Venus & \DWVenus\\
Mercury & \DWMercury\\
Moon & \DWMoon
\end{tabular}
\end{center}}

But the Jews put the planetary names of the 7-day week in this order:
\DWTab{\begin{center}
\begin{tabular}{llll}
Sabbath, & Saturday,  & Dies Saturni  & \DWSaturn\\
         & Sunday,    & Dies Solis    & \DWSun\\
         & Monday,    & Dies Lunae    & \DWMoon\\
         & Tuesday,   & Dies Martis   & \DWMars\\
         & Wednesday, & Dies Mercurii & \DWMercury\\
         & Thursday,  & Dies Jovis    & \DWJupiter\\
         & Friday,    & Dies Veneris  & \DWVenus
\end{tabular}
\end{center}}

There are 2 common solutions to the problem of how the second series arises from the first.

a) According to \scn{Dio Cassius}'s explanation, if you start counting the hours of day and night from the first hour of the day, dedicating the first to Saturn, the second to Jupiter, and the third to Mars, then the last of the 24 hours will be Mars, and the first of the day after the Sabbath \DWPage{II}{414}will be Sunday, will fall to \DWSun; the third day begins with an hour ruled by \DWMoon . . . \scn{Ideler}, I, p.~179.

b) According to \scn{Letronne}, the solution is that eccentric circles in the zodiac (for example, in \scn{Bianchini}'s Roman zodiac, which I wrote a great deal about 30 years ago because, in the later age of the Caesars, it combined Greek signs of the zodiac with Tartar-Kirghiz ones) place 12 signs below 36 decans. The 36 decans, three to each sign, are named after planets in the order of the first table. Take a look at \scn{Clarac}\Sic{40}, Musée de Sculpture, p.~832, and you will see that there the first planet in the sign gives the day of the week its name:
\DWTab{\begin{center}
\begin{tabular}{lccc}
Leo & \DWSaturn & \DWJupiter & \DWMars\\
Virgo & \DWSun & \DWVenus & \DWMercury\\
Libra & \DWMoon & \DWSaturn & \DWJupiter\\
Scorpio & \DWMars & \DWSun & \DWVenus\\
\multicolumn{1}{c}{.} & . & . & .
\end{tabular}
\end{center}}

So the days of the week are named
\DWTab{\begin{center}
\DWSaturn\enspace \DWSun\enspace \DWMoon\enspace \DWMars\qquad .\quad .\quad .
\end{center}}

Now my question is: how can I show, briefly and arithmetically, that using the periodic series with 7 and 24 leads to exactly the same result as distributing the same periodic series in threes among 12 signs?

I will follow this question with another that interests me less. \scn{Titius}'s silly law of planetary distances (often wrongly called \scn{Bode}'s) goes like this:
\[
  4.\quad 4+3.\quad 4+6.\quad 4+12.\quad 4+24.\quad 4+48
\]
That is, if Saturn's distance from the Sun is 100:
\DWTab{\begin{center}
\begin{tabular}{@{}lcccccc@{}}
of & Mercury & Venus & Earth & Mars & small planets & Jupiter\\[3pt]
   & $\dfrac{4}{100}$ & $\dfrac{7}{100}$ & $\dfrac{10}{100}$ & $\dfrac{16}{100}$ & $\dfrac{28}{100}$ & $\dfrac{52}{100}$
\end{tabular}
\end{center}}
\noindent \scn{Gauss} has already said that it is a crazy series that starts with 4, since Mercury should not be 4 but $4 + 1\frac{1}{2}\Sic{41} = 5\frac{1}{2}$. Now \scn{Mädler} calls this empirical law a \emph{geometric} progression, and \scn{Bode} calls it a \emph{harmonic} law. It is certainly neither. Prof.~\scn{Titius} had a dim idea of doubling from Mercury, not from the Sun: $3.\;\; 6.\;\; 12.\;\; 24.\,.\,.$, and by feeling his way he found for Mercury the constant quan\DWPage{II}{415}tity 4, which, added to each term of the series, disfigures the geometric progression and gives roughly the actual distances. Is that right? Isn't a harmonic progression one in which the first term is to the third as the difference between the first and second terms is to the difference between the second and third?
\begin{gather*}
  a.\quad b.\quad c.\quad d\\*
  a : c = b - a : c - b
\end{gather*}
Where, then, in \scn{Titius}'s series
\[
  4.\quad 7.\quad 10.\quad 16.\quad .\quad 
\]
is there anything of the sort, as \scn{Bode} would have it? $4 : 10 = 3 : 3$. Nonsense.

Do not smile too much at how little I know! As for the dim idea of doubling, let me remind you of the actual distances of the planets from the Sun.
\DWTab{\begin{center}
\begin{tabular}{rl}
Mercury & 8 million geogr.\ miles\\
Venus & 15\\
Earth & 20.6!!\\
Mars & 31.5\\
small planets & 56\\
Jupiter & 107.5 bene\\
Saturn & 197 bene\\
Uranus & 396 bene\\
Neptune & 620.8 bad.
\end{tabular}
\end{center}}
\par\smallskip\noindent\hfill With heartfelt friendship\hspace*{5em}\null \par\smallskip\noindent Berlin, Sunday night, $2^{\mathrm{h}}\frac{3}{4}$\hfill\scn{A.~v.~Humboldt.}

\par\Needspace{20\baselineskip}%
\DWSection{G.~LEJEUNE DIRICHLET TO A.~VON HUMBOLDT.}
\indent According to two of the three hypotheses proposed for the origin of the planetary names of the days of the week, the names arose as follows: from the order of the planets
\DWTab{\begin{center}
\begin{tabular}{p{4.6em}l}
Saturn & $a$\\
Jupiter & $b$\\
Mars & $c$
\end{tabular}
\end{center}}
\DWPage{II}{416}
\DWTab{\begin{center}
\vspace{-1.1em}\begin{tabular}{p{4.6em}l}
Sun & $d$\\
Venus & $e$\\
Mercury & $f$\\
Moon & $g$
\end{tabular}
\end{center}}
one forms the periodic series
\begin{flalign*}
  &\quad\text{(1.)} & a\;b\;c\;d\;e\;f\;g,\quad a\;b\;c\enspace\text{etc.} & &,
\end{flalign*}
and in that series one always takes a term and then skips two. This gives the new periodic series
\begin{flalign*}
  &\quad\text{(2.)} & a\;d\;g\;c\;f\;b\;e,\quad a\;d\enspace\text{etc.} & &,
\end{flalign*}
whether the skipping of 2 terms came from using the musical fourth, as in \scn{Dio Cassius}'s first explanation, or whether, as \scn{Letronne} thinks, each successive group of three terms from the first series above was written into a sign of the zodiac and only the first was used to name a day of the week. According to the third hypothesis (\scn{Dio Cassius}'s second explanation), the successive days of the week are named after the planets that rule the first hour of the day, so 23 terms must be skipped each time. Now in a periodic series like (1.) it obviously makes no difference whether one skips a given number of terms or that number plus any multiple of the number of terms in the period (here 7), so skipping $23$ ($= 3 \cdot 7 + 2$) must give exactly the same result as skipping 2; that is, it must give the series (2.) as above.

As for \scn{Bode}'s claim that \scn{Titius}'s series is harmonic, I can only say that I know the term harmonic progression in no sense other than the one Your Excellency has given, and that \scn{Klügel} gives no other either. \par\smallskip\noindent\xleaders\hbox to 2.2em{\hss---\hss}\hfill\null\par\smallskip \noindent\hfill Your Excellency's\hspace*{7em}\null \par\noindent\hfill most devoted servant\hspace*{4.5em}\null \par\smallskip\noindent\hspace*{2em}Wednesday, May~26, '51.\Sic{42}\hfill\scn{Dirichlet.}

\medskip{\small \scn{Humboldt} used the remarks on the naming of the days of the week in Kosmos, where he discusses the question. On pp.~474~ff. of the third volume of Kosmos, the two preceding letters are reprinted almost word for word.

In the following letter, \scn{A.~von Humboldt} tells \scn{Dirichlet} that he has used what Dirichlet sent him.\par}

\par\Needspace{14\baselineskip}%
\DWSection{\textnormal{\DWPage{II}{417}}A.~VON HUMBOLDT TO G.~LEJEUNE DIRICHLET.}
\begin{center}
My dear friend!
\end{center}

I am in a great hurry to send a proof back to Stuttgart so I can finish this wretched $3^{\text{rd}}$ vol., all astronomy. Would you be so kind as to take a quick look at pages 10 and 11\footnote{The page numbers probably refer to the manuscript of Kosmos.\Sig{F.}} to see whether I have understood your explanation of the agreement between the two methods, that of the planetary hours and that of the 36 decans? If you prescribe any changes, give them to me in German and send everything back with the note in your own hand.

\DWRule

\DWItemTitle{39_dedekind_note}{XXXIX}{418}{Remark on Dirichlet's Works, vol.~I, p.~348, line 7.}{By Mr.~R.~Dedekind.}{Remark on Dirichlet's Works, vol.~I, p.~348, line 7 (R. Dedekind)}%
\indent For a prime with $p \equiv 5 \Dmod{8}$, the two numbers $h$ and $k$ satisfying the equation
\[
  h^2 - pk^2 = -4
\]
are not always odd, as is asserted here; they may also both be even. The latter case occurs for the first time for $p = 37$, where $h = -12$ and $k = 2$. The method of solving \scn{Pell}'s equation by cyclotomy grew out of the investigations of the arithmetic progression and of the class number of binary quadratic forms of positive determinant, and that assertion would have corrected itself in the paper \emph{Recherches sur diverses applications de l'analyse infinitésimale à la théorie des nombres} [Investigations on various applications of infinitesimal analysis to number theory] if \scn{Dirichlet} had returned there to the individual cases. The lecture course he gave in Göttingen in the winter of 1856--1857 also broke off before this point was settled, and I did not notice the error until I worked up those lectures for publication.

Let $T$, $U$, $T'$, $U'$, $T''$, $U''$ denote the least natural numbers satisfying the equations
\[
  T^2 - pU^2 = 1, \qquad T'^2 - pU'^2 = 4, \qquad T''^2 - pU''^2 = -4,
\]
and set the fundamental unit
\[
  \frac{T'' + U''\sqrt{p}}{2} = \varepsilon.
\]
Then it is clear at once that
\[
  \frac{T' + U'\sqrt{p}}{2} = \varepsilon^2, \qquad T' \equiv U' \equiv T'' \equiv U'' \Dmod{2}.
\]
\DWPage{II}{419}If we further put
\[
  T + U\sqrt{p} = \varepsilon^{2m},
\]
\scn{Dirichlet} shows (vol.~1, pp.~470--471) that $m = 1$ or $= 3$, according as the numbers $T'$, $U'$ (and hence also $T''$, $U''$) are even or odd. And if $n$ and $n'$ are the class numbers (denoted there by $h$ and $h'$) of the forms of the first and second kind belonging to the determinant $p$, it follows at the same time that
\[
  mn = 3n'.
\]

According to \S~11 of the same paper (vol.~I, p.~495, where we are to put $P = p$, $Y_1 = g = pk$, $Z_1 = -h$), the class number $n$ is determined by the equation
\[
  (T + U\sqrt{p})^n = \left(\frac{-h + k\sqrt{p}}{2}\right)^6,
\]
and since the numbers $-h$ and $k$ are always positive (vol.~I, pp.~371--372), it follows from this that
\[
  \frac{-h + k\sqrt{p}}{2} = \varepsilon^{n'}.
\]

The numbers $h$, $k$ will therefore certainly be \emph{even} if the numbers $T''$, $U''$, and thus $T'$, $U'$ as well, are even, that is, if $m = 1$ and hence $n = 3n'$. In the \emph{Disquisitiones Arithmeticae} (Art.~256. VI)---a passage \scn{Dirichlet} cites for comparison at the end of \S~8 (vol.~I, p.~473)---\scn{Gauss} notes that this case $n = 3n'$ occurs for the primes $p = 37$, $101$, $197$, $269$, $349$, $373$, $389$, $557$ (and for no other prime below $600$). Indeed, for example, we find
\begin{align*}
  -h &= 12, & k &= 2, & n' &= 1, & n &= 3 \quad\text{for } p = 37\\*
  -h &= 20, & k &= 2, & n' &= 1, & n &= 3 \quad\text{for } p = 101.
\end{align*}

The equation above for the class number $n$ gives at once the general criterion that \emph{the numbers $h$, $k$ are even if and only if $n$ is divisible by $3$}. As just discussed, this certainly happens when $m = 1$, since then $n = 3n'$. But the same can happen in the other case $m = 3$, $n = n'$ even though the numbers $T'$, $U'$, $T''$, $U''$ are odd, and the smallest prime $p$ for which this occurs is $229$. The exceedingly laborious calculation of the functions $Y$, $Z$ gives
\[
  -h = 3420, \quad k = 226 \quad\text{for } p = 229;
\]
\DWPage{II}{420}we reach the same result by a much shorter route by listing the reduced forms, which gives
\[
  T'' = 15, \quad U'' = 1, \quad n = n' = 3.
\]
\par\smallskip\noindent\hfill\scn{R.~Dedekind.}

\DWRule

\DWItemInline{40_weber}{XXXX}{420}{Remark by Mr.~Heinrich Weber.}{}{Remark by Mr.~Heinrich Weber}%
\indent In a conversation in Heidelberg in the early seventies, \scn{Kirchhoff} told the undersigned that \scn{Dirichlet} had had the solution to the problem of determining the distribution of static electricity on the surface of a conducting cube---he had heard it from him directly---and that this too, like so much else, was lost to us. Nothing more could be found out about it. \par\smallskip\noindent\hspace*{2em}Strassburg, March 1897. \par\smallskip\noindent\hfill\scn{H.~Weber.}\par

\DWItemTitle{41_translations}{XXXXI}{421}{List of the translations of papers by Dirichlet that were not included in the Collected Works.}{}{List of translations that were not included}%
\begingroup
\parskip=2.5pt%

\addvspace{6pt}{\noindent\leftskip=3.2em\llap{I.\enspace}Démonstration de cette proposition: Toute progression arithmétique, dont le premier terme et la raison sont des entiers sans diviseur commun, contient une infinité de nombres premiers.\par}
\nobreak{\leftskip=4.4em\small\noindent \scn{Liouville}, Journal de Mathématiques, series~I, vol.~IV, pp.~393--422 (translation by \scn{Terquem}).\par}
\nobreak{\leftskip=4.4em\small\noindent Vol.~I, pp.~313--342 of this edition of \scn{G.~Lejeune Dirichlet}'s works.\par}

\addvspace{6pt}{\noindent\leftskip=3.2em\llap{II.\enspace}Recherches sur la théorie des nombres complexes.\par}
\nobreak{\leftskip=4.4em\small\noindent \scn{Liouville}, Journal de Mathématiques, series~I, vol.~IX, pp.~245--269 (translation by \scn{Faye}).\par}
\nobreak{\leftskip=4.4em\small\noindent Vol.~I, pp.~509--532 of this edition of \scn{G.~Lejeune Dirichlet}'s works.\par}

\addvspace{6pt}{\noindent\leftskip=3.2em\llap{III.\enspace}Note sur la stabilité de l'équilibre.\par}
\nobreak{\leftskip=4.4em\small\noindent \scn{Liouville}, Journal de Mathématiques, series~I, vol.~XII, pp.~474--478 (translation by \scn{Kopp}).\par}
\nobreak{\leftskip=4.4em\small\noindent \DWHistTo{01_stability}{Vol.~II, pp.~3--8} of this edition of \scn{G.~Lejeune Dirichlet}'s works.\par}

\addvspace{6pt}{\noindent\leftskip=3.2em\llap{IV.\enspace}Sur la réduction des formes quadratiques à trois indéterminées entières.\par}
\nobreak{\leftskip=4.4em\small\noindent \scn{Liouville}, Journal de Mathématiques, series~II, vol.~IV, pp.~209--232 (translator not named).\par}
\nobreak{\leftskip=4.4em\small\noindent \DWHistTo{05_ternary_crelle}{Vol.~II, pp.~27--48} of this edition of \scn{G.~Lejeune Dirichlet}'s works.\par}

\addvspace{6pt}{\noindent\leftskip=3.2em\llap{V.\enspace}Sur la détermination des valeurs moyennes dans la théorie des nombres.\par}
\nobreak{\leftskip=4.4em\small\noindent \scn{Liouville}, Journal de Mathématiques, series~II, vol.~I, pp.~353--370 (translation by \scn{Hoüel}).\par}
\nobreak{\leftskip=4.4em\small\noindent \DWHistTo{06_mean_values}{Vol.~II, pp.~49--66} of this edition of \scn{G.~Lejeune Dirichlet}'s works.\par}

\addvspace{6pt}{\noindent\leftskip=3.2em\llap{VI.\enspace}Sur une nouvelle formule pour la détermination de la densité d'une couche sphérique infiniment mince, quand la valeur du potentiel de cette couche est donnée en chaque point de la surface.\par}
\nobreak{\leftskip=4.4em\small\noindent \scn{Liouville}, Journal de Mathématiques, series~II, vol.~II, pp.~57--80 (translation by \scn{Hoüel}).\par}
\nobreak{\leftskip=4.4em\small\noindent \DWHistTo{07_spherical_shell}{Vol.~II, pp.~67--88} of this edition of \scn{G.~Lejeune Dirichlet}'s works.\par}

\addvspace{6pt}{\noindent\leftskip=3.2em\llap{VII.\enspace}Sur la possibilité de la décomposition des nombres en trois carrés.\par}
\nobreak{\leftskip=4.4em\small\noindent \scn{Liouville}, Journal de Mathématiques, series~II, vol.~IV, pp.~233--240 (translation by \scn{Hoüel}).\par}
\nobreak{\leftskip=4.4em\small\noindent \DWHistTo{08_three_squares}{Vol.~II, pp.~89--96} of this edition of \scn{G.~Lejeune Dirichlet}'s works.\par}

\DWPage{II}{422}%

\addvspace{6pt}{\noindent\leftskip=3.2em\llap{VIII.\enspace}Sur un problème relatif à la division.\par}
\nobreak{\leftskip=4.4em\small\noindent \scn{Liouville}, Journal de Mathématiques, series~II, vol.~I, pp.~371--376 (translation by \scn{Hoüel}).\par}
\nobreak{\leftskip=4.4em\small\noindent \DWHistTo{09_division}{Vol.~II, pp.~97--104} of this edition of \scn{G.~Lejeune Dirichlet}'s works.\par}

\addvspace{6pt}{\noindent\leftskip=3.2em\llap{IX.\enspace}De la composition des formes binaires du second degré.\par}
\nobreak{\leftskip=4.4em\small\noindent \scn{Liouville}, Journal de Mathématiques, series~II, vol.~IV, pp.~389--398 (translation by \scn{Lebesgue}).\par}
\nobreak{\leftskip=4.4em\small\noindent \DWHistTo{10_binary_forms}{Vol.~II, pp.~105--114} of this edition of \scn{G.~Lejeune Dirichlet}'s works.\par}

\addvspace{6pt}{\noindent\leftskip=3.2em\llap{X.\enspace}Sur la première démonstration donnée par \scn{Gauss} de la loi de réciprocité dans la théorie des résidus quadratiques.\par}
\nobreak{\leftskip=4.4em\small\noindent \scn{Liouville}, Journal de Mathématiques, series~II, vol.~IV, pp.~401--420 (translation by \scn{Hoüel}).\par}
\nobreak{\leftskip=4.4em\small\noindent \DWHistTo{12_gauss_recip}{Vol.~II, pp.~121--138} of this edition of \scn{G.~Lejeune Dirichlet}'s works.\par}

\addvspace{6pt}{\noindent\leftskip=3.2em\llap{XI.\enspace}Éloge de \scn{Charles-Gustave-Jacob Jacobi}.\par}
\nobreak{\leftskip=4.4em\small\noindent \scn{Liouville}, Journal de Mathématiques, series~II, vol.~II, pp.~217--243 (translation by \scn{Hoüel}).\par}
\nobreak{\leftskip=4.4em\small\noindent \DWHistTo{22_jacobi_memorial}{Vol.~II, pp.~225--252} of this edition of \scn{G.~Lejeune Dirichlet}'s works.\par}

\addvspace{6pt}{\noindent\leftskip=3.2em\llap{XII.\enspace}Sur le caractère biquadratique du nombre 2, extrait d'une lettre adressée à M.~\scn{Stern}.\par}
\nobreak{\leftskip=4.4em\small\noindent \scn{Liouville}, Journal de Mathématiques, series~II, vol.~IV, pp.~367--368 (translation by \scn{Hoüel}).\par}
\nobreak{\leftskip=4.4em\small\noindent \DWHistTo{24_biquad_zwei}{Vol.~II, pp.~259--262} of this edition of \scn{G.~Lejeune Dirichlet}'s works.\par}
\endgroup

\DWItemTitle{42_errata_b1}{}{errata}{List of misprints in volume I.}{}{List of misprints in volume I}%
\noindent\makebox[2.8em][l]{Page}\makebox[2.2em][r]{26}, line 7 from the bottom, should read:
\[
  (dd' \pm aee')^2 - a(d'e \pm de')^2\Sic{43} = l^{2n},
\]
\noindent\makebox[2.8em][l]{Page}\makebox[2.2em][r]{27}, line 6 from the bottom, should read:
\[
  D'^2 - aE'^2 = k,
\]
\noindent\makebox[2.8em][l]{Page}\makebox[2.2em][r]{289}, in formula (2), should read:
\[
  \frac{n(n-1)}{2(2n-1)} \quad\text{instead of}\quad \frac{n(n-1)}{2(2n-2)}.
\]

\DWRule

\ReadEnd

\newgeometry{left=23mm,right=23mm,top=26mm,bottom=20mm,headheight=16pt,headsep=11pt}
\begingroup\color{Ink}\pagestyle{appendix}\setlength{\parindent}{0pt}\setlength{\parskip}{5pt}\raggedbottom
\bookmark[dest=\DWDocNS-notation,level=0]{Appendix}
\ApxTitle{notation}{Notation}{Reading the notation}
Both languages keep the signs of the print of 1897. The page numbers here lead to the original. From there a page number in the margin leads to the English.

\DSub{Letters}
The print stresses words by spacing their letters. In this edition they are set in \emph{italics}, in both languages. Names are in small capitals, as in the print.

\DSub{Numbers and congruences}
$(\mathrm{mod.}\,m)$ is today's $(\mathrm{mod}\ m)$. The signs $\leqq$ and $\geqq$ mean ``at most'' and ``at least''. $\Dleg{p}{q}$ is the symbol of Legendre and, for composite $q$, of Jacobi (\PO{93}, \PO{124}). Square brackets give the greatest integer contained in a number, so that $\floor{\frac{n}{s}}$ is the number of multiples of $s$ up to $n$ (\PO{52}, \PO{99}). In the French papers round brackets around a single letter mean the numerical value, so that $(b)$ is $|b|$ (\PO{180}). Gauss and Kronecker still write $rr$ for $r^2$.

\DSub{Quadratic forms and continued fractions}
$(a,b,c)$ is the form $ax^2+2bxy+cy^2$, with an even middle term, and its determinant is $D=b^2-ac$ (\PO{145}). For the ternary form
\[ax^2+by^2+cz^2+2a'yz+2b'xz+2c'xy\]
the determinant is $aa'^2+bb'^2+cc'^2-abc-2a'b'c'$, a negative number for a positive form (\PO{31}). A continued fraction is written in one line (\PO{141}, \PO{162}):
\[(\alpha,\beta,\gamma,\ldots)=\alpha+\frac{1}{\beta+\dfrac{1}{\gamma+\ddots}}\]

\DSub{Sums, determinants, derivatives}
$\Dsum$ and $\Dprod$ are the sum and the product. A sum with a double sign is a determinant: $\boldsymbol{\varSigma}\pm lm'n''$ is the determinant with the rows $l,m,n$; $l',m',n'$; $l'',m'',n''$ (\PO{270}). In paper~XXV a plain $d$ stands for partial derivatives too, so that $\frac{dx}{da}$ is taken at a fixed time (\PO{269}); other papers write $\partial$ (\PO{11}). The index $0$ at a derivative means its value at the beginning of the motion (\PO{284}). $\operatorname{arc\,tg}$ is the arctangent.

\DSub{The planets}
In Humboldt's letter on the days of the week (\PO{413}, \PO{414}) the old signs stand for Saturn \DWSaturn, Jupiter \DWJupiter, Mars \DWMars, the Sun \DWSun, Venus \DWVenus, Mercury \DWMercury\ and the Moon \DWMoon.

\DSub{Letters that change their meaning}
Dirichlet uses the same letters for different things, sometimes within one paper. The \Link{\DWDocNS-symbols}{table of symbols} says, paper by paper and page by page, what they stand for.

\ApxTitle{glossary}{Glossary}{Glossary}
The terms as the texts have them, with the page of the print on which the original and its English stand together. Either word leads to its page. The last column names one or two English works in which a program found the English term, in their machine-read text; they are listed at the end, each with a link to a free copy or to its publisher. A dash means that the term was found in none of the fourteen works, and that the wording is ours. For a translation into another language, the original and the page are the place to start.
\par\medskip
{\sffamily\bfseries\footnotesize\GCols{Original}{English}{Page}{Also in}}

\begingroup\setlength{\parskip}{0pt}
\GSec{Numbers and forms}
\GLine{höhere Arithmetik}{higher arithmetic}{91}{Smith, Chrystal}
\GLine{arithmétique transcendante}{transcendental arithmetic}{161}{Dickson III}
\GRem{Number theory. The first is his and Gauss's name for it, the second stands in the French papers.}
\GEnd
\GLine{Zahlentheorie}{theory of numbers}{49}{Smith, Mathews}
\GEnd
\GLine{binäre Form}{binary form}{26}{Smith, Dickson I}
\GLine{ternäre Form}{ternary form}{23}{Smith, Dickson II}
\GEnd
\GLine{positive Form}{positive form}{23}{Smith, Mathews}
\GLine{unbestimmte Form}{indefinite form}{343}{Smith, Mathews}
\GEnd
\GLine{forme du second degré}{form of the second degree}{175}{---}
\GEnd
\GLine{Determinante}{determinant}{23}{Smith, Mathews}
\GLine{déterminant}{}{161}{}
\GRem{Of the form $(a,b,c)$ it is $b^2-ac$.}
\GEnd
\GLine{erster Coefficient}{first coefficient}{148}{Smith, Mathews}
\GLine{mittlerer Coefficient}{middle coefficient}{148}{Smith, Mathews}
\GLine{dritter Coefficient}{third coefficient}{149}{Mathews, Dickson II}
\GEnd
\GLine{äussere Coefficienten}{outer coefficients}{145}{Dickson II, Dickson III}
\GLine{coefficients extrêmes}{}{165}{}
\GEnd
\GLine{équivalence propre}{properly equivalent}{166}{Smith, Mathews}
\GLine{aequivalentes proprie}{}{110}{}
\GEnd
\GLine{proprie primitiva}{properly primitive}{407}{Smith, Mathews}
\GRem{In the middle of Kronecker's German the Latin stays, with our English in brackets.}
\GEnd
\GLine{Classe}{class}{23}{Smith, Mathews}
\GLine{classe}{}{194}{}
\GEnd
\GLine{Anzahl der Classen}{number of classes}{186}{Smith, Mathews}
\GLine{Classenanzahl}{class number}{187}{Mathews, Dickson II}
\GEnd
\GLine{genus}{genus}{187}{Smith, Mathews}
\GLine{genres}{genera}{194}{Smith, Mathews}
\GEnd
\GLine{reducirte Form}{reduced form}{26}{Smith, Mathews}
\GLine{forme réduite}{}{170}{}
\GEnd
\GLine{benachbarte Form}{neighboring form}{148}{Dickson III}
\GLine{forme contiguë}{}{168}{}
\GRem{Two forms that follow one another, the last coefficient of the one being the first of the other.}
\GEnd
\GLine{erste Wurzel}{first root}{146}{Smith, Dickson III}
\GLine{zweite Wurzel}{second root}{149}{Smith, Mathews}
\GEnd
\GLine{gleichnamige Wurzeln}{corresponding roots}{151}{Smith, Mathews}
\GLine{ungleichnamige Wurzel}{noncorresponding root}{148}{---}
\GLine{racines correspondantes}{corresponding roots}{167}{Smith, Mathews}
\GRem{First with first and second with second, or first with second.}
\GEnd
\GLine{Substitutionscoefficienten}{coefficients of the substitution}{33}{Mathews, Dickson III}
\GEnd
\GLine{Kettenbruch}{continued fraction}{142}{Smith, Mathews}
\GLine{fraction continue}{}{162}{}
\GEnd
\GLine{normale Kettenbruch-Entwickelung}{normal continued fraction expansion}{142}{---}
\GLine{développement normal}{}{162}{}
\GRem{All its terms are positive integers, the last one greater than 1.}
\GEnd
\GLine{rein periodisch}{purely periodic}{152}{Dickson I}
\GLine{périodique}{}{172}{}
\GEnd
\GLine{Näherungswerth}{convergent}{156}{Smith, Mathews}
\GLine{réduite}{}{164}{}
\GEnd
\GLine{vollständiger Quotient}{complete quotient}{142}{Smith, Dickson I}
\GLine{quotient complet}{}{162}{}
\GEnd
\GLine{echter Bruch}{proper fraction}{99}{Mathews, Dickson I}
\GEnd
\GLine{irreductibel}{in lowest terms}{144}{Smith, Mathews}
\GLine{irréductible}{}{164}{}
\GRem{Of a fraction. Of an equation: irreducible.}
\GEnd
\GLine{relative Primzahlen}{relatively prime}{60}{Smith, Mathews}
\GLine{premiers entre eux}{}{352}{}
\GEnd
\GLine{Primfactor}{prime factor}{125}{Smith, Mathews}
\GLine{facteur premier}{}{193}{}
\GEnd
\GLine{Divisor}{divisor}{52}{Smith, Mathews}
\GLine{Theiler}{}{64}{}
\GLine{diviseur}{}{169}{}
\GEnd
\GLine{kleinstes gemeinschaftliches Vielfache}{least common multiple}{186}{Smith, Mathews}
\GLine{plus petit multiple commun}{}{193}{}
\GEnd
\GLine{Rest}{remainder}{57}{Smith, Mathews}
\GRem{Of a division; in the theory of residues: residue.}
\GEnd
\GLine{quadratischer Rest}{quadratic residue}{93}{Smith, Mathews}
\GLine{Nichtrest}{nonresidue}{124}{Mathews, Dickson I}
\GEnd
\GLine{cubischer Rest}{cubic residue}{241}{Smith, Mathews}
\GLine{biquadratischer Rest}{biquadratic residue}{241}{Smith, Mathews}
\GLine{biquadratischer Charakter}{biquadratic character}{259}{Smith, Dickson III}
\GEnd
\GLine{Reciprocitätsgesetz}{law of reciprocity}{93}{Smith, Mathews}
\GLine{Fundamentaltheorem}{fundamental theorem}{123}{Smith, Dickson I}
\GRem{The second is Gauss's name for the same law.}
\GEnd
\GLine{Hülfsprimzahl}{auxiliary prime}{133}{---}
\GEnd
\GLine{gleichartig}{of the same parity}{128}{Smith, Dickson I}
\GLine{ungleichartig}{of opposite parity}{136}{---}
\GEnd
\GLine{unbestimmte Gleichung}{indeterminate equation}{156}{Smith, Mathews}
\GLine{équation indéterminée}{}{176}{}
\GEnd
\GLine{unbestimmte Analysis}{indeterminate analysis}{373}{Smith, Dickson I}
\GLine{analyse indéterminée}{}{352}{}
\GEnd
\GLine{Fundamentalauflösung}{fundamental solution}{329}{Smith, Mathews}
\GEnd
\GLine{Darstellung}{representation}{82}{Smith, Mathews}
\GEnd
\GLine{Zerlegung}{decomposition}{91}{Smith, Mathews}
\GLine{Zerfällung}{}{64}{}
\GLine{décomposition}{}{203}{}
\GEnd
\GLine{quadratischer Factor}{square factor}{186}{Smith, Mathews}
\GLine{diviseur carré}{square divisor}{193}{Smith, Mathews}
\GEnd
\GLine{arithmetische Reihe}{arithmetic progression}{94}{Smith, Dickson I}
\GEnd
\GLine{Polygonalzahlen}{polygonal numbers}{91}{Mathews, Dickson I}
\GEnd
\GLine{numeri idonei}{numeri idonei}{194}{---}
\GRem{Euler's ``suitable numbers''. The Latin stays.}
\GEnd
\GLine{theoria numerorum complexorum}{theory of complex numbers}{107}{Smith}
\GRem{Numbers $a+bi$ with whole $a$ and $b$.}
\GEnd
\GLine{complexe ganze Zahlen}{complex integers}{241}{Smith, Dickson I}
\GEnd
\GLine{complexe Einheit}{complex unit}{254}{Smith, Dickson II}
\GLine{Fundamentaleinheiten}{fundamental units}{254}{Smith, Dickson II}
\GLine{unabhängige Einheiten}{independent units}{395}{Smith}
\GEnd
\GLine{Wurzel der Einheit}{root of unity}{254}{Smith, Dickson I}
\GEnd
\GLine{Kreistheilung}{cyclotomy}{223}{Mathews, Dickson II}
\GRem{The theory. Where the geometry is meant: division of the circle (p. 235).}
\GEnd
\GLine{cyklometrisch}{cyclotomic}{396}{Mathews, Dickson I}
\GRem{Kronecker's word.}
\GEnd
\GLine{ideale Zahlen}{ideal numbers}{398}{Smith, Dickson II}
\GEnd
\GLine{Normform}{norm form}{394}{---}
\GLine{zerlegbare Form}{decomposable form}{400}{Dickson II, Dickson III}
\GEnd
\GLine{Composition der Formen}{composition of forms}{405}{Smith, Mathews}
\GLine{composita}{composed}{108}{Smith, Mathews}
\GEnd
\GLine{concordantes}{concordant}{108}{Smith, Dickson II}
\GEnd
\GLine{Irregularitäts-Exponent}{exponent of irregularity}{399}{Smith, Mathews}
\GEnd
\GLine{derivirte Formen}{derived forms}{400}{Smith, Mathews}
\GEnd
\GSec{Points in space}
\GLine{parallelepipedisch geordnete Punkte}{points arranged in parallelepipeds}{24}{---}
\GRem{What is called a lattice today.}
\GEnd
\GLine{parallelogrammatisches System}{parallelogram system}{24}{---}
\GEnd
\GLine{Elementarparallelepipedon}{elementary parallelepiped}{24}{---}
\GLine{Grundparallelepipedon}{fundamental parallelepiped}{25}{Dickson III}
\GLine{Grundparallelogramm}{fundamental parallelogram}{35}{Dickson III}
\GEnd
\GLine{System erster Ordnung}{system of the first order}{34}{---}
\GLine{dritter Ordnung}{third order}{34}{Smith, Dickson I}
\GRem{Points on a line, in a plane, in space.}
\GEnd
\GLine{Verschiebung}{translation}{34}{Smith, Mathews}
\GLine{Verschiebbarkeit}{translation property}{34}{---}
\GRem{The system falls on itself when it is moved without being turned.}
\GEnd
\GLine{dreikantige Ecke}{trihedral angle}{31}{Dickson II, Kellogg}
\GLine{Scheitel}{vertex}{31}{Smith, Mathews}
\GEnd
\GLine{Kante}{edge}{42}{Smith, Dickson I}
\GLine{Seitenflächen}{faces}{42}{Smith, Dickson II}
\GEnd
\GLine{Inhalt}{area or volume}{36}{Smith, Mathews}
\GEnd
\GLine{successive Minima}{successive minima}{29}{---}
\GEnd
\GLine{Nebenbedingungen}{side conditions}{26}{---}
\GLine{secundäre Bedingungen}{secondary conditions}{47}{---}
\GEnd
\GLine{Gegenpunkt}{opposite point}{32}{Smith}
\GEnd
\GSec{Mean values and series}
\GLine{mittlerer Werth}{mean value}{56}{Whittaker--Watson, Chrystal}
\GEnd
\GLine{asymptotischer Ausdruck}{asymptotic expression}{52}{Mathews, Dickson I}
\GLine{asymptotische Gesetze}{asymptotic laws}{331}{Smith}
\GEnd
\GLine{summatorisches Glied}{summatory term}{52}{---}
\GRem{The sum $f(1)+\cdots+f(n)$, called the summatory function today.}
\GEnd
\GLine{Reihenumformung}{transformation of a series}{52}{Whittaker--Watson, Chrystal}
\GLine{Transformationsgleichung}{transformation formula}{55}{Dickson III}
\GEnd
\GLine{Zeiger}{index}{54}{Whittaker--Watson, Chrystal}
\GEnd
\GLine{Accent}{prime}{87}{Smith, Mathews}
\GRem{The stroke at a letter.}
\GEnd
\GLine{Partialsummen}{partial sums}{54}{Kellogg, Smith}
\GLine{Partialreihen}{partial series}{72}{---}
\GEnd
\GLine{eckige Klammern}{square brackets}{52}{Smith, Dickson I}
\GRem{$[x]$ is the greatest integer contained in $x$.}
\GEnd
\GLine{recurrirend}{recurrent}{60}{Mathews, Dickson I}
\GEnd
\GLine{Facultäten}{factorials}{83}{Whittaker--Watson, Chrystal}
\GEnd
\GLine{Combinationsanzahl}{number of combinations}{134}{Chrystal, Dickson I}
\GLine{Versetzungen}{permutations}{369}{Whittaker--Watson, Chrystal}
\GEnd
\GLine{absoluter Werth}{absolute value}{48}{Whittaker--Watson, Chrystal}
\GLine{numerischer Werth}{}{47}{}
\GEnd
\GSec{Analysis}
\GLine{Stetigkeit}{continuity}{7}{Whittaker--Watson, Chrystal}
\GLine{Unterbrechung der Stetigkeit}{break in continuity}{19}{---}
\GEnd
\GLine{unendlich klein}{infinitely small}{19}{Chrystal, Lamb}
\GLine{infiniment petit}{}{12}{}
\GEnd
\GLine{Differentialquotient}{derivative}{19}{Whittaker--Watson, Kellogg}
\GLine{Derivirte}{}{73}{}
\GLine{coefficient différentiel}{}{11}{}
\GLine{dérivée}{}{14}{}
\GEnd
\GLine{partielle Differentialgleichung}{partial differential equation}{76}{Whittaker--Watson, Chrystal}
\GEnd
\GLine{vollständiges Differential}{total differential}{5}{Whittaker, Routh}
\GLine{}{exact differential}{269}{Lamb, Whittaker}
\GRem{The first of a function that has to vanish, the second of an expression $u\,dx+v\,dy+w\,dz$.}
\GEnd
\GLine{theilweise Integration}{integration by parts}{72}{Whittaker--Watson, Kellogg}
\GLine{intégration par parties}{}{13}{}
\GEnd
\GLine{particuläres Integral}{particular integral}{76}{Whittaker--Watson, Chrystal}
\GEnd
\GLine{Integralgleichungen}{first integrals}{266}{Whittaker--Watson, Kellogg}
\GRem{Not the integral equations of today.}
\GEnd
\GLine{Quadratur}{quadrature}{84}{Whittaker--Watson, Chrystal}
\GRem{To carry out an integration.}
\GEnd
\GLine{Grenze}{limit}{53}{Whittaker--Watson, Chrystal}
\GLine{Grenzwerth}{limiting value}{75}{Whittaker--Watson, Chrystal}
\GLine{limite}{limit}{13}{Whittaker--Watson, Chrystal}
\GEnd
\GLine{convergiren}{converge}{73}{Whittaker--Watson, Chrystal}
\GLine{Convergenz}{convergence}{74}{Whittaker--Watson, Chrystal}
\GEnd
\GLine{Transcendente}{transcendental function}{103}{Whittaker--Watson, Chrystal}
\GEnd
\GLine{Kreisfunctionen}{circular functions}{103}{Whittaker--Watson, Chrystal}
\GEnd
\GLine{elliptisches Integral der ersten Gattung}{elliptic integral of the first kind}{232}{Whittaker--Watson, Kellogg}
\GLine{zweiten Gattung}{second kind}{242}{Whittaker--Watson, Chrystal}
\GLine{dritten Gattung}{third kind}{87}{Whittaker--Watson, Chrystal}
\GEnd
\GLine{elliptische Functionen}{elliptic functions}{232}{Whittaker--Watson, Kellogg}
\GLine{Modul}{modulus}{232}{Whittaker--Watson, Chrystal}
\GEnd
\GLine{Vervielfältigung}{multiplication}{235}{Whittaker--Watson, Chrystal}
\GLine{Theilung}{division}{235}{Whittaker--Watson, Chrystal}
\GLine{Transformation}{transformation}{236}{Whittaker--Watson, Chrystal}
\GRem{Of elliptic integrals and functions.}
\GEnd
\GLine{Theilung der Lemniscate}{division of the lemniscate}{235}{Dickson II}
\GLine{Lemniscatenfunctionen}{lemniscatic functions}{330}{---}
\GEnd
\GLine{umgekehrte Functionen}{inverse functions}{239}{Chrystal, Kellogg}
\GLine{einwerthig}{single-valued}{240}{Whittaker--Watson, Chrystal}
\GLine{doppelte Periode}{double period}{235}{---}
\GEnd
\GLine{Abel'sche Transcendenten}{Abelian integrals}{359}{---}
\GLine{Abel'sches Theorem}{Abel's theorem}{239}{Whittaker--Watson, Chrystal}
\GEnd
\GLine{Modulargleichung}{modular equation}{400}{Smith, Dickson II}
\GLine{complexe Multiplication}{complex multiplication}{398}{Smith, Dickson III}
\GEnd
\GLine{Partikularisirung des Moduls}{specializing the modulus}{402}{---}
\GEnd
\GLine{Functional-Determinanten}{functional determinants}{245}{Kellogg}
\GLine{Princip des letzten Multiplicators}{principle of the last multiplier}{245}{Whittaker}
\GEnd
\GLine{kürzeste Linie}{shortest line}{244}{Thomson--Tait}
\GLine{geodätische Linie}{geodesic line}{244}{Smith}
\GEnd
\GLine{Variationsrechnung}{calculus of variations}{245}{Lamb, Whittaker}
\GEnd
\GSec{Potential}
\GLine{Potential}{potential}{8}{Kellogg, Routh}
\GLine{potentiel}{}{11}{}
\GEnd
\GLine{attraction}{attraction}{11}{Kellogg, Routh}
\GLine{composantes}{components}{11}{Kellogg, Routh}
\GEnd
\GLine{Dichtigkeit}{density}{19}{Kellogg, Routh}
\GLine{densité}{}{11}{}
\GEnd
\GLine{Massenvertheilung}{distribution of mass}{20}{Kellogg, Thomson--Tait}
\GLine{Massenschicht}{layer of mass}{69}{---}
\GEnd
\GLine{Kugelschale}{spherical shell}{69}{Kellogg, Routh}
\GEnd
\GLine{Kugelfunctionen}{spherical harmonics}{69}{Kellogg, Routh}
\GEnd
\GLine{Flächenwinkel}{dihedral angle}{69}{Smith, Dickson II}
\GLine{sphärische Polarcoordinaten}{spherical polar coordinates}{71}{Lamb}
\GLine{Radiusvector}{radius vector}{75}{Routh, Thomson--Tait}
\GEnd
\GLine{permanenter Wärmezustand}{steady state of temperature}{20}{Kellogg}
\GEnd
\GLine{auf sich selbst bezogenes Potential}{potential of the fluid mass on itself}{287}{---}
\GEnd
\GLine{discontinuirlicher Factor}{discontinuous factor}{273}{Whittaker--Watson}
\GRem{His own device: a factor that is 1 inside a region and 0 outside.}
\GEnd
\GSec{Mechanics and fluids}
\GLine{materielle Punkte}{material points}{5}{Thomson--Tait}
\GEnd
\GLine{Wirkung und Gegenwirkung}{action and reaction}{5}{Whittaker}
\GEnd
\GLine{Bedingungsgleichungen}{constraints}{5}{Lamb, Whittaker}
\GLine{}{equations of condition}{348}{Merriman}
\GRem{The first ties coordinates together, the second is given by an observation.}
\GEnd
\GLine{lebendige Kraft}{vis viva}{5}{Lamb, Whittaker}
\GRem{Twice the kinetic energy.}
\GEnd
\GLine{Kräftefunction}{force function}{334}{Kellogg}
\GEnd
\GLine{Princip der Flächen}{principle of areas}{285}{---}
\GEnd
\GLine{Gleichgewichtslage}{position of equilibrium}{6}{Whittaker, Thomson--Tait}
\GLine{stabil}{stable}{8}{Lamb, Whittaker}
\GLine{unstabil}{unstable}{8}{Lamb, Whittaker}
\GEnd
\GLine{kleine Schwingungen}{small oscillations}{6}{Lamb, Whittaker}
\GLine{isochron}{isochronous}{218}{Lamb, Thomson--Tait}
\GEnd
\GLine{beschleunigende Kraft}{accelerating force}{117}{---}
\GLine{Kräftepaar}{couple}{118}{Lamb, Whittaker}
\GLine{Schwerpunkt}{center of gravity}{119}{Lamb, Whittaker}
\GEnd
\GLine{Axe der augenblicklichen Rotation}{instantaneous axis of rotation}{285}{Lamb, Whittaker}
\GLine{Winkelgeschwindigkeit}{angular velocity}{243}{Lamb, Whittaker}
\GEnd
\GLine{fortschreitende Bewegung}{motion of translation}{117}{Lamb, Whittaker}
\GLine{Theilbewegung}{component motion}{218}{---}
\GEnd
\GLine{incompressibel}{incompressible}{115}{Lamb, Whittaker}
\GLine{flüssiges Medium}{fluid medium}{115}{---}
\GLine{widerstehendes Mittel}{resisting medium}{120}{Whittaker}
\GEnd
\GLine{flüssige Masse}{fluid mass}{243}{Lamb, Thomson--Tait}
\GLine{Druck}{pressure}{117}{Lamb, Whittaker}
\GLine{Oberfläche}{surface}{118}{Lamb, Whittaker}
\GEnd
\GLine{Incompressibilität}{incompressibility}{269}{Lamb, Thomson--Tait}
\GLine{Continuitätsbedingung}{condition of continuity}{272}{Lamb}
\GEnd
\GLine{Rotationsellipsoid}{ellipsoid of revolution}{243}{Lamb, Whittaker}
\GLine{abgeplattet}{oblate}{218}{Lamb, Thomson--Tait}
\GLine{verlängert}{prolate}{218}{Lamb, Whittaker}
\GEnd
\GLine{dreiaxiges Ellipsoid}{triaxial ellipsoid}{299}{---}
\GLine{ungleichaxiges Ellipsoid}{ellipsoid with unequal axes}{242}{---}
\GEnd
\GLine{Hauptaxen}{principal axes}{271}{Lamb, Whittaker}
\GLine{conjugirte Durchmesser}{conjugate diameters}{300}{Whittaker, Routh}
\GEnd
\GLine{partielle Determinanten}{minors}{272}{Smith, Dickson I}
\GLine{adjungirte}{adjoint form}{280}{Dickson III}
\GEnd
\GSec{Observations and probability}
\GLine{Wahrscheinlichkeit}{probability}{348}{Merriman, Chrystal}
\GLine{zusammengesetzte Wahrscheinlichkeit}{compound probability}{369}{---}
\GLine{einfaches Ereigniss}{simple event}{355}{Merriman}
\GEnd
\GLine{Beobachtungsfehler}{errors of observation}{347}{Merriman, Chrystal}
\GLine{mittlerer Fehler}{mean error}{348}{Merriman, Thomson--Tait}
\GLine{wahrscheinlicher Fehler}{probable error}{368}{Merriman, Thomson--Tait}
\GLine{Fehlergrenzen}{limits of error}{351}{Merriman}
\GEnd
\GLine{Methode der kleinsten Quadrate}{method of least squares}{348}{Merriman, Thomson--Tait}
\GLine{arithmetisches Mittel}{arithmetic mean}{347}{Chrystal, Whittaker--Watson}
\GEnd
\GLine{Potenzensummen}{sums of powers}{368}{Dickson I}
\GEnd
\GLine{Quadratur des Kreises}{squaring the circle}{362}{Chrystal, Whittaker--Watson}
\GLine{Rectification}{rectification}{362}{Klein, Chrystal}
\GEnd
\GLine{dem Kreise eingeschriebenes Viereck}{quadrilateral inscribed in a circle}{346}{---}
\GEnd
\GSec{Kronecker's algebra}
\GLine{auflösbar}{solvable}{390}{Dickson III, Klein}
\GLine{Primzahlgrad}{prime degree}{390}{---}
\GEnd
\GLine{Abel'sche Gleichungen}{Abelian equations}{392}{Smith, Mathews}
\GEnd
\GLine{Rationalitäts-Bereich}{domain of rationality}{391}{Dickson III, Klein}
\GRem{Kronecker's word for what others call a field.}
\GEnd
\GLine{Affecte}{affects}{392}{---}
\GRem{Jacobi's word for what is special about an equation.}
\GEnd
\GSec{The Academy and the university}
\GLine{Abhandlung}{paper}{5}{}
\GLine{Mémoire}{memoir}{165}{}
\GRem{``Memoir'' in the papers written in French.}
\GEnd
\GLine{Monatsbericht}{Monthly Report}{29}{}
\GRem{Of the Academy. In a citation the title stays in German.}
\GEnd
\GLine{Nachlass}{the papers he left}{345}{}
\GEnd
\GLine{Vorlesung}{lecture}{185}{}
\GLine{Vortrag}{talk}{69}{}
\GRem{In a letter or an address also ``delivery'' (p. 342).}
\GEnd
\GLine{Privatdocent}{Privatdozent}{230}{}
\GLine{Habilitationsschrift}{habilitation thesis}{323}{}
\GLine{ausserordentlicher Professor}{extraordinary professor}{323}{}
\GEnd
\GLine{Preisfrage}{prize question}{358}{}
\GEnd
\GLine{bon à tirer}{the final order to print}{180}{}
\GEnd
\GLine{Hochgeehrter Gönner}{Dear Sir}{381}{}
\GRem{The forms of address of the time are given respectfully and no more stiffly than a letter of today.}
\GEnd
\GSec{Works named in the last column}
{\fontsize{9}{10.6}\selectfont
\noindent\parbox[t]{.17\linewidth}{\strut Smith}\parbox[t]{.83\linewidth}{\raggedright\hyphenpenalty=10000\strut H. J. S. Smith, Report on the Theory of Numbers (1859--1865), in \Ext{https://archive.org/details/collectedmathema01smituoft}{\emph{Collected Mathematical Papers}}, vol.~I, Oxford 1894.\strut}\par
\noindent\parbox[t]{.17\linewidth}{\strut Mathews}\parbox[t]{.83\linewidth}{\raggedright\hyphenpenalty=10000\strut G. B. Mathews, \Ext{https://archive.org/details/theoryofnumbersp00math}{\emph{Theory of Numbers}}, Part~I, Cambridge 1892.\strut}\par
\noindent\parbox[t]{.17\linewidth}{\strut Dickson I}\parbox[t]{.83\linewidth}{\raggedright\hyphenpenalty=10000\strut L. E. Dickson, \Ext{https://archive.org/details/historyoftheoryo01dick}{\emph{History of the Theory of Numbers}}, vol.~I, Washington 1919.\strut}\par
\noindent\parbox[t]{.17\linewidth}{\strut Dickson II}\parbox[t]{.83\linewidth}{\raggedright\hyphenpenalty=10000\strut L. E. Dickson, \Ext{https://archive.org/details/historyoftheoryo02dickuoft}{\emph{History of the Theory of Numbers}}, vol.~II, Washington 1920.\strut}\par
\noindent\parbox[t]{.17\linewidth}{\strut Dickson III}\parbox[t]{.83\linewidth}{\raggedright\hyphenpenalty=10000\strut L. E. Dickson, \Ext{https://archive.org/details/historyoftheoryo03dickuoft}{\emph{History of the Theory of Numbers}}, vol.~III, Washington 1923.\strut}\par
\noindent\parbox[t]{.17\linewidth}{\strut Chrystal}\parbox[t]{.83\linewidth}{\raggedright\hyphenpenalty=10000\strut G. Chrystal, \Ext{https://archive.org/details/algebraelementar02chryuoft}{\emph{Algebra}}, Part~II, 2nd ed., London 1906.\strut}\par
\noindent\parbox[t]{.17\linewidth}{\strut Lamb}\parbox[t]{.83\linewidth}{\raggedright\hyphenpenalty=10000\strut H. Lamb, \Ext{https://archive.org/details/hydrodynamics02lambgoog}{\emph{Hydrodynamics}}, 4th ed., Cambridge 1916.\strut}\par
\noindent\parbox[t]{.17\linewidth}{\strut Whittaker}\parbox[t]{.83\linewidth}{\raggedright\hyphenpenalty=10000\strut E. T. Whittaker, \Ext{https://doi.org/10.1017/CBO9780511608797}{\emph{A Treatise on the Analytical Dynamics of Particles and Rigid Bodies}}, 2nd ed., Cambridge 1917.\strut}\par
\noindent\parbox[t]{.17\linewidth}{\strut Whittaker--Watson}\parbox[t]{.83\linewidth}{\raggedright\hyphenpenalty=10000\strut E. T. Whittaker and G. N. Watson, \Ext{https://doi.org/10.1017/CBO9780511608759}{\emph{A Course of Modern Analysis}}, 3rd ed., Cambridge 1920.\strut}\par
\noindent\parbox[t]{.17\linewidth}{\strut Kellogg}\parbox[t]{.83\linewidth}{\raggedright\hyphenpenalty=10000\strut O. D. Kellogg, \Ext{https://archive.org/details/foundationsofpot033485mbp}{\emph{Foundations of Potential Theory}}, Berlin 1929.\strut}\par
\noindent\parbox[t]{.17\linewidth}{\strut Routh}\parbox[t]{.83\linewidth}{\raggedright\hyphenpenalty=10000\strut E. J. Routh, \Ext{https://archive.org/details/treatiseonanalyt02routiala}{\emph{A Treatise on Analytical Statics}}, vol.~II, Cambridge 1922.\strut}\par
\noindent\parbox[t]{.17\linewidth}{\strut Thomson--Tait}\parbox[t]{.83\linewidth}{\raggedright\hyphenpenalty=10000\strut W. Thomson and P. G. Tait, \Ext{https://archive.org/details/treatisnatphil02kelvrich}{\emph{Treatise on Natural Philosophy}}, Part~II, Cambridge 1912.\strut}\par
\noindent\parbox[t]{.17\linewidth}{\strut Merriman}\parbox[t]{.83\linewidth}{\raggedright\hyphenpenalty=10000\strut M. Merriman, \Ext{https://archive.org/details/textbookonmethod00merruoft}{\emph{A Text-Book on the Method of Least Squares}}, 8th ed., New York 1910.\strut}\par
\noindent\parbox[t]{.17\linewidth}{\strut Klein}\parbox[t]{.83\linewidth}{\raggedright\hyphenpenalty=10000\strut F. Klein, \Ext{https://archive.org/details/famousproblemsof00kleiiala}{\emph{Famous Problems of Elementary Geometry}}, translated by W. W. Beman and D. E. Smith, Boston 1897.\strut}\par
}
\endgroup
\ApxTitle{symbols}{Symbols, paper by paper}{Symbols, paper by paper}
What the letters stand for, with the pages on which they do so. Today's names for things, such as Legendre polynomial, are used where they help. An AI model made the table; another compared each of its rows with the papers.
\par

\begingroup\setlength{\parskip}{0pt}
\SymPaper{I}{On the stability of equilibrium}
\SymItem{\PO{5}, \PO{7}--\PO{8}}{$m, v, C$}{Each particle mass, its velocity, and the arbitrary constant in the \emph{vis viva} integral; on pp.~7--8, $m$ is also reused as the second positive coordinate bound in $l, m, n, \ldots$.}
\SymItem{\PO{5}--\PO{8}}{$\lambda, \mu, \nu, \ldots$}{Independent generalized coordinates describing the configuration of the mechanical system, shifted on pp.~6--8 so that equilibrium lies at $0, 0, \ldots$.}
\SymItem{\PO{5}--\PO{8}}{$\varphi(\lambda, \mu, \nu, \ldots)$}{Coordinate function (force function) in $\sum m v^2 = \varphi(\lambda, \mu, \nu, \ldots) + C$, normalized on p.~7 so that $\varphi(0, 0, 0, \ldots) = 0$.}
\SymItem{\PO{7}--\PO{8}}{$v_0$, $\lambda_0$, $\mu_0$, $\nu_0$, $\ldots$}{Initial velocities and generalized coordinates defining the initial state of the system.}
\SymItem{\PO{7}--\PO{8}}{$l, m, n, \ldots$; $-p$}{Small positive bounds for $|\lambda|, |\mu|, |\nu|, \ldots$, and the negative value of $\varphi$ of smallest absolute value $p > 0$ on the boundary where at least one coordinate attains its bound.}
\SymItem{\PO{8}}{$t$}{A single variable of which $\lambda, \mu, \nu, \ldots$ become functions. With $\lambda = \sin t$ it gives the closing counterexample to the claim that positions of stable and unstable equilibrium alternate.}
\SymPaper{II}{On a general way of verifying the expression for the potential of any mass, homogeneous or heterogeneous}
\SymItem{\PO{11}--\PO{16}}{$m$; $x, y, z$}{Arbitrary point in three-dimensional space and its rectangular coordinates.}
\SymItem{\PO{11}--\PO{16}}{$v, v', u$}{Newtonian potential of the mass, a putative second function sharing conditions (1)--(3), and their difference $u = v' - v$.}
\SymItem{\PO{12}}{$\varrho$}{Finite density of the mass at the point $(x, y, z)$, taken to be zero outside the mass.}
\SymItem{\PO{12}, \PO{16}}{$(a),\; \Delta x$}{Equation label for Poisson's equation $\partial^2 v/\partial x^2 + \partial^2 v/\partial y^2 + \partial^2 v/\partial z^2 = -4\pi\varrho$, and positive or negative infinitesimal increment in the one-sided difference quotient.}
\SymItem{\PO{13}}{$a, k$}{Half-side length of the cube $[-a, a]^3$ sent to $\infty$, and positive constant independent of $a$ bounding $a^3 |u\,\partial u/\partial x|$ on the boundary faces.}
\SymItem{\PO{14}--\PO{16}}{$\alpha, \beta, \gamma$; $\lambda$}{Principal semiaxes of the homogeneous ellipsoid and, on p.~15, the smallest of those three semiaxes.}
\SymItem{\PO{14}--\PO{16}}{$\sigma, l$}{Unique positive root of $x^2/(\alpha^2+\sigma) + y^2/(\beta^2+\sigma) + z^2/(\gamma^2+\sigma) = 1$ for an exterior point, and the strictly positive auxiliary sum $l$ in equations~(b).}
\SymItem{\PO{14}--\PO{16}}{$s, D, \Delta$}{Integration variable in the ellipsoidal potential integrals, the radical $D = \sqrt{(1+s/\alpha^2)(1+s/\beta^2)(1+s/\gamma^2)}$, and its value $\Delta$ at $s = \sigma$.}
\SymPaper{III}{On the characteristic properties of the potential of a mass spread over one or more finite surfaces}
\SymItem{\PO{19}}{$v$; $x, y, z$}{Potential of a mass distributed over one or more finite surfaces, expressed in rectangular coordinates.}
\SymItem{\PO{19}}{$v, v', v''$; $\varepsilon$}{Values of the potential at a point on the surface and at the two points along the normal on either side at infinitely small positive distance $\varepsilon$.}
\SymItem{\PO{19}}{$\varrho$}{Surface density at the point on the surface; the quotient $(v'+v''-2v)/\varepsilon$ tends to $-4\pi\varrho$.}
\SymPaper{IV}{On the reduction of positive quadratic forms in three indeterminate integers}
\SymItem{\PO{24}--\PO{26}}{$(0), (1), (2), (3)$}{Chosen lattice origin and the three successively selected minimal lattice points spanning the reduced fundamental parallelepiped.}
\SymItem{\PO{24}--\PO{25}}{$(01), (02), (03)$}{Straight lines and edge lengths joining $(0)$ to $(1)$, $(2)$, and $(3)$, ordered by $(03) \geqq (02) \geqq (01)$.}
\SymItem{\PO{25}}{$(012),\; (013),\; (023)$}{Lattice plane determined by $(0), (1), (2)$, and the two adjacent face parallelograms determined by $(0), (1), (3)$ and $(0), (2), (3)$.}
\SymPaper{V}{On the reduction of positive quadratic forms in three indeterminate integers}
\SymItem{\PO{30}--\PO{34}, \PO{45}--\PO{48}}{$a, b, c$; $a', b', c'$; $x, y, z$; $\varphi$}{Coefficients, indeterminates, and value of the positive ternary quadratic form $ax^2+by^2+cz^2+2a'yz+2b'xz+2c'xy = \varphi$. On p.~32, however, $a', b', c'$ are the coefficients of the squares in the transformed form $\varphi'$, a change of meaning that Kronecker points out in a note; in \S~6 they again have their first meaning.}
\SymItem{\PO{31}}{$-D$}{Determinant of the ternary form ($aa'^2+bb'^2+cc'^2-abc-2a'b'c' = -D$), negative for positive-definite forms ($D > 0$).}
\SymItem{\PO{31}}{$\lambda, \mu, \nu$}{Face angles of the trihedral angle defined by $\cos\lambda = a'/\sqrt{bc}$, $\cos\mu = b'/\sqrt{ac}$, $\cos\nu = c'/\sqrt{ab}$.}
\SymItem{\PO{31}--\PO{34}}{$\alpha$, $\beta$, $\gamma$, $\alpha'$, $\beta'$, $\gamma'$, $\alpha''$, $\beta''$, $\gamma''$; $E$}{Entries of the linear substitution (3) and its $3\times 3$ determinant $E$ in (4), with $E = \pm 1$ for integral equivalence.}
\SymItem{\PO{34}, \PO{37}--\PO{41}}{$l, m, n$; $\theta$}{Coefficients of the positive binary form $lx^2+2mxy+ny^2$ with $m = \sqrt{ln}\cos\theta$; in \S\S~3--4, $l \leqq n$ are squared side lengths $op = \sqrt{l}$, $oq = \sqrt{n}$ of a reduced parallelogram and $m \geqq 0$ satisfies $\cos poq = m/\sqrt{ln}$.}
\SymItem{\PO{35}}{$\ldots {''}a {'}a a a' a'' \ldots$}{Doubly infinite one-dimensional lattice of equidistant points on a line, using pre-primes to the left of $a$ and post-primes to the right (and analogously for $b$).}
\SymItem{\PO{36}}{$z, s$}{Area enclosed by a closed curve (for example a circle) in the plane of the lattice, and number of lattice points inside it. As the curve grows, $z/s$ tends to the area of a fundamental parallelogram.}
\SymItem{\PO{36}--\PO{41}}{$o$; $p, q, r, s, t$; $p', q', r', s'$}{Reference lattice point $o$, reduced parallelogram $poqr$ and neighboring lattice points in the p.~37 figure, together with opposite points $p', q', r', s'$.}
\SymItem{\PO{38}--\PO{41}, \PO{48}}{$k, \varDelta$}{Squared altitude $k$ of the reduced parallelogram on base $\sqrt{l}$ and squared area $\varDelta = lk = ln - m^2 \geqq (3/4)ln$; on p.~48, $\varDelta$ denotes the squared base area of the reduced parallelepiped.}
\SymItem{\PO{40}--\PO{43}, \PO{48}}{$\alpha\beta\gamma\alpha'\beta'\gamma'$; $\varrho$}{Six vertices of the planar Dirichlet--Voronoi hexagon around $o$ (degenerating to a rectangle when $m = 0$) and squared circumradius $\varrho$ satisfying $4\varrho\varDelta = ln(l - 2m + n)$.}
\SymItem{\PO{41}--\PO{44}, \PO{48}}{$(0), (1), (2), (3)$; $\sqrt{a}$, $\sqrt{b}$, $\sqrt{c}$; $h$}{Origin and lattice points defining edges $(01)=\sqrt{a} \leqq (02)=\sqrt{b} \leqq (03)=\sqrt{c}$ of a reduced parallelepiped, and squared perpendicular height $h$ of $(0)$ to the upper base plane ($h \geqq c - \varrho$).}
\SymItem{\PO{45}--\PO{48}}{$\sigma$; $\delta, \varepsilon$; $\xi, \eta$; $t$}{$\sigma = -1$ when $a', b', c'$ are all negative, otherwise $\sigma = 1$; $\delta = \pm 1$ and $\varepsilon = \pm 1$ are the independent signs in the condition on the diagonals of the parallelepiped. $\xi, \eta, 1$ are the values of $x, y, z$ at another point of the upper base at distance $\sqrt{c}$ from the vertex (pp.~46--47), and $t = c - b \geqq 0$ on p.~48.}
\SymPaper{VI}{On the determination of mean values in the theory of numbers}
\SymItem{\PO{52}--\PO{56}, \PO{58}--\PO{60}, \PO{64}--\PO{65}}{$f(n), F(n)$}{Arithmetic function and its summatory function $F(n) = f(1) + \cdots + f(n)$: $f(n)$ is the number of divisors of $n$ in \S\S~1, 3, and 7, and the sum of the divisors of $n$ in \S~5 (pp.~58--60).}
\SymItem{\PO{52}--\PO{65}}{$\floor{\frac{n}{s}}$}{Square-bracket floor notation $[n/s]$ for the greatest integer contained in $n/s$ (defined explicitly on p.~52).}
\SymItem{\PO{52}--\PO{53}, \PO{56}--\PO{58}, \PO{65}--\PO{66}}{$C, C'$}{Euler's constant $C = 0.5772156\ldots$ and the logarithmic Dirichlet series constant $C' = \sum_{s=2}^\infty (\log s)/s^2$ (introduced on p.~65).}
\SymItem{\PO{53}--\PO{59}}{$\mu, \nu$; $p, q$}{Hyperbola-method cutoff $\mu = \lceil\sqrt{n}\rceil$ ($\mu^2 \geqq n$), complementary bound $\nu = [n/\mu]$, upper index $p$ ($\mu < p \leqq n$), and $q = [n/p]$. In \S~4 (p.~58), $\mu$ and $\nu$ are taken relative to $2n$.}
\SymItem{\PO{54}--\PO{55}, \PO{60}--\PO{66}}{$\varphi(s), \psi(s)$}{Arbitrary arithmetic function and its summatory function $\psi(s) = \sum_{h=1}^s \varphi(h)$ in \S\S~2 and 6 (eqs.~(a)--(c)); specialized to Euler's totient in \S~6 (pp.~60--64) and to $2^\varrho$ (coprime two-factor decompositions) in \S~7 (pp.~64--66).}
\SymItem{\PO{55}, \PO{58}, \PO{60}--\PO{61}}{$(a), (b), (c)$}{Equation labels: (a) is the general transformation of $\sum \floor{\frac{n}{s}}\varphi(s)$ (p.~55), (b) its special case $p = n$, $q = 1$ (p.~55), and (c) the form that takes in the whole series, $\sum_{s=1}^n \floor{\frac{n}{s}}\varphi(s) = \sum_{s=1}^n \psi\floor{\frac{n}{s}}$ (p.~61).}
\SymItem{\PO{56}, \PO{62}--\PO{65}}{$\zeta, \zeta'$; $\xi$}{Bounded error coefficient $\zeta$ (and shifted $\zeta'$ at $n+s$ on p.~56) multiplying $\sqrt{n}$, $\chi(n)$, or $n^\delta$; on p.~63, $\xi$ denotes the unscaled remainder $\psi(n) - (3/\pi^2)n^2$ (distinct from scaled $\zeta$ and from the coprime pair $\xi, \eta$ in \S~7).}
\SymItem{\PO{59}, \PO{63}}{$\varepsilon, \tau$}{Fractional part $\varepsilon = n/s - [n/s]$ (pp.~59, 63) and tail remainder $\tau = \sum_{s=2}^n s^{-2} - (\pi^2/6 - 1) = O(1/n)$ (p.~63).}
\SymItem{\PO{62}--\PO{65}}{$\chi(n)$; $A, A', P, q, k$; $\delta, \gamma$}{$\chi(n)$ is a positive increasing function that measures the error $\zeta\chi(n)$ of $\psi(n)$, later taken as $n^\delta$; $A$ and $A'$ are the largest values of $|\zeta|$ for $n \leqq N$ and for $N < n \leqq 2N$. $P$ and $k$ are constants in the estimates, $q = \sum_{s=2}^\infty s^{-\delta} < 1$, and $\gamma$ is defined by $\sum_{s=2}^\infty s^{-\gamma} = 1$.}
\SymItem{\PO{64}--\PO{66}}{$\varrho$; $\xi, \eta$; $\alpha, \beta$; $\varDelta$; $h$}{Number of distinct prime divisors $\varrho$ of $n$ ($\varphi(n)=2^\varrho$), coprime pair $\xi, \eta$ with $\xi\eta \leqq n$, asymptotic constants $\alpha, \beta$ for $\psi(n)$, abbreviation $\varDelta = \log n + 12C'/\pi^2 + 2C$, and integer parameter $h$ in the five linear forms $8h, 8h+4, 4h+2, 4h+1, 4h+3$.}
\SymPaper{VII}{On a new expression for finding the density of an infinitely thin spherical shell when the value of its potential is given at every point of its surface}
\SymItem{\PO{69}--\PO{87}}{$R, r, \theta, \varphi$}{Radius of the sphere ($R$, normalized to $1$ from Section~1 onward), radial distance from the center ($r$), polar angle ($\theta$), and azimuthal dihedral angle ($\varphi$).}
\SymItem{\PO{69}--\PO{88}}{$V, v, \varrho$}{Prescribed surface potential $V = f(\theta, \varphi)$, spatial potential $v$ (interior or exterior), and surface mass density $\varrho$ of the infinitely thin spherical shell.}
\SymItem{\PO{69}--\PO{72}, \PO{76}, \PO{79}--\PO{83}}{$X_n, Y_n, P_n(\cos\omega)$}{Degree-$n$ spherical surface harmonics in the expansions of $V$ and $\varrho$, and Legendre polynomial $P_n$ (coefficient of $\alpha^n$ in $(1 - 2\alpha\cos\omega + \alpha^2)^{-1/2}$). Here $\omega$ is the angle between the directions $(\theta, \varphi)$ and $(\theta', \varphi')$.}
\SymItem{\PO{71}--\PO{77}}{$F(\theta'), F(\gamma)$}{Azimuthal mean value $(1/2\pi)\int_0^{2\pi} f(\theta', \varphi')\,d\varphi'$ of the potential $V$ on the circle of spherical radius $\theta'$ (renamed $\gamma$ to match Vol.~I, paper~XIX) around the pole $p$.}
\SymItem{\PO{72}--\PO{74}}{$\Pi(\psi), \Delta, E$}{Auxiliary continuous integral function $\Pi(\psi)$ and radicals $\Delta = \sqrt{2(\cos\gamma - \cos\psi)}$ and $E = \sqrt{2(\cos\psi - \cos\gamma)}$ from Dirichlet's integral for $P_n$; $\Pi'(\psi)$ and $\Pi''(\psi)$ denote its first and second derivatives.}
\SymItem{\PO{73}--\PO{74}}{$X(\psi)$}{Dirichlet kernel $\sin((2n+1)\psi/2)/(2\sin(\psi/2)) = 1/2 + \cos\psi + \cdots + \cos n\psi$.}
\SymItem{\PO{75}--\PO{76}}{$K, L$; $r_1, v_1$}{Interior ($r \to 1^-$) and exterior ($r \to 1^+$) limiting values of $dv/dr$, and Kelvin-inverted radial distance $r_1 = 1/r$ with potential $v_1 = v/r_1$.}
\SymItem{\PO{77}--\PO{78}, \PO{80}, \PO{84}--\PO{86}}{$\lambda$, $\varphi(\lambda)$, $\chi(\lambda,\psi)$, $t$, $u$}{Spherical radius $\lambda$ around an arbitrary point $m$, azimuthal mean potential $\varphi(\lambda)$ (reusing $\varphi$ locally), local polar potential $\chi(\lambda, \psi)$, and tangent-plane coordinates $(t, u) = (\sin\lambda\cos\psi, \sin\lambda\sin\psi)$.}
\SymItem{\PO{84}--\PO{86}}{$\psi$, $\psi_1$}{In Section~6, $\psi$ is the angle at $m$ between the radius $\lambda$ and the direction toward the pole $p$. The angle $\psi_1$ between $0$ and $\pi$, given by $\cos\theta\cos\lambda + \sin\theta\sin\lambda\cos\psi_1 = 0$, is the upper limit of the integral over $\psi$ when $\frac{1}{2}\pi - \theta < \lambda < \frac{1}{2}\pi + \theta$.}
\SymItem{\PO{79}--\PO{83}}{$A_n, A_{n,k}$}{Zonal expansion coefficient $\int_0^\pi f(\theta)\,P_n(\cos\theta)\sin\theta\,d\theta$ for $f(\theta) = \sqrt{\cos\theta}$ (Sec.~4) and $\cos^k\theta$ (Sec.~5) on the upper hemisphere; $A_{n,k}$ exposes the exponent $k$ in the recurrence on p.~83.}
\SymItem{\PO{87}--\PO{88}}{$\gamma$, $z$, $ds'$, $d\sigma'$, $p$, $q$}{Small perturbation constant $\gamma$ and angular profile $z(\theta, \varphi)$ of the nearly spherical surface $r = 1 + \gamma z$, surface elements $ds'$ (perturbed surface) and $d\sigma'$ (unit sphere), and chord distances $p$ (perturbed surface) and $q$ (unit sphere), reusing $\gamma, z, p$ locally.}
\SymPaper{VIII}{On the decomposability of numbers into three squares}
\SymItem{\PO{91}--\PO{96}}{$a, b, c, a', b', c'$}{Integer coefficients of the positive ternary quadratic form $ax^2 + by^2 + cz^2 + 2a'yz + 2b'xz + 2c'xy$, with Gaussian determinant $aa'^2 + bb'^2 + cc'^2 - abc - 2a'b'c'$ equal to $-1$ in (2) and $-3$ in (5).}
\SymItem{\PO{92}--\PO{93}}{$\alpha, \alpha', \alpha''$}{Three of the nine unimodular substitution coefficients carrying $x^2 + y^2 + z^2$ into the constructed ternary form, giving the primitive decomposition $a = \alpha^2 + \alpha'^2 + \alpha''^2$.}
\SymItem{\PO{93}--\PO{96}}{$\Delta, \Delta'$}{Positive auxiliary $2\times 2$ minor $\Delta = bc - a'^2$ in $b = a\Delta - 1$ (pp.~93--94) and $b = a\Delta - 3$ (p.~96), and its odd factor $\Delta' = \Delta/8$ indivisible by $3$ on p.~96.}
\SymItem{\PO{93}--\PO{94}}{$p, \varepsilon, k, t, s$}{Odd prime $p$ in $2p = a\Delta - 1$ or $p = a\Delta - 1$, residue $\varepsilon \in \{1, 3, 5, 7\}$ for $\Delta = 8t + \varepsilon$, and integer parameters $k, t, s$ in the linear congruence forms modulo $4$ and $8$.}
\SymItem{\PO{93}--\PO{96}}{$\Dleg{p}{\Delta}$, $\Dleg{-\Delta}{p}$}{Legendre symbol in Jacobi's extended sense (composite odd denominators $\Delta, \Delta'$) alongside prime denominators $p$ or $b$.}
\SymPaper{IX}{On a problem concerning division}
\SymItem{\PO{99}--\PO{104}}{$n, p, \alpha, h$}{Positive integer dividend $n$, upper divisor bound $p \leqq n$, proper fraction threshold $\alpha \in (0, 1)$, and count $h$ of divisors $s \in \{1, \ldots, p\}$ whose remainder $r$ satisfies $r/s < \alpha$.}
\SymItem{\PO{99}--\PO{103}}{$[x], \floor{\frac{n}{s}}$}{Greatest integer contained in the enclosed real value (Dirichlet's square-bracket floor notation, with $x - [x] \in [0, 1)$).}
\SymItem{\PO{100}--\PO{103}}{$f(x), F(y), \mu, \nu, q$}{Strictly decreasing function $y = f(x)$ on $[\mu, p]$, its inverse $x = F(y)$, integer split point $\mu$ (later chosen adjacent to $\sqrt{n}$), and integer floor bounds $\nu = [f(\mu)]$ and $q = [f(p)]$.}
\SymItem{\PO{101}}{$\varphi(s), \Psi(s)$}{Arbitrary weight function $\varphi(s)$ and its partial sum $\Psi(s) = \sum_{k=1}^s \varphi(k)$ in Dirichlet's summation-by-parts identity.}
\SymItem{\PO{101}--\PO{103}}{$\nu'$, $q'$, $\delta$, $\varepsilon$}{Shifted floor bounds $\nu' = [n/\mu - \alpha]$ and $q' = [n/p - \alpha]$, and their $\{0, 1\}$-valued differences $\delta = \nu - \nu'$ and $\varepsilon = q - q'$.}
\SymItem{\PO{103}}{$\varphi$}{Integration variable in the digamma integral $\int_0^1 (1 - \varphi^\alpha)/(1 - \varphi)\,d\varphi$, reusing $\varphi$ locally from the weight function $\varphi(s)$ on p.~101.}
\SymPaper{X}{On the composition of binary forms of the second degree}
\SymItem{\PO{108}--\PO{114}}{$D$}{Determinant $b^2 - ac$ of the binary quadratic forms considered, held fixed as the constant term in $u^2 \equiv D$.}
\SymItem{\PO{108}--\PO{114}}{$(m,\zeta)$}{Abbreviation for a root $\zeta$ of $u^2 \equiv D \pmod m$ associated with modulus $m$ (odd and prime to $D$).}
\SymItem{\PO{108}, \PO{111}}{$(m,\zeta)(m',\zeta')(m'',\zeta'')\cdots=(mm'm''\ldots,Z)$}{Composition notation for the unique root $Z$ modulo $mm'm''\ldots$ formed from mutually concordant roots $\zeta,\zeta',\zeta'',\ldots$.}
\SymItem{\PO{109}--\PO{110}}{$a,b,c$; $x,y$; $\xi,\eta$}{Coprime coefficients and relatively prime indeterminates of $ax^2+2bxy+cy^2=m$, with auxiliary integers satisfying $x\eta - y\xi = 1$.}
\SymItem{\PO{109}--\PO{110}}{$\delta,\ \varepsilon$}{Greatest common divisor of $y$ and $m$ in (2), and a common divisor of $x$ and $m$ in (3); distinct from the substitution coefficient $\delta$ in $1^\circ$ on p.~110.}
\SymItem{\PO{110}--\PO{111}}{$\varphi,\ \varphi',\ \psi$}{Two given forms $(a,b,c)$, $(a',b',c')$ of determinant $D$ and their composed form $aa'X^2+2BXY+CY^2 = \varphi\varphi'$ in (6).}
\SymItem{\PO{111}--\PO{114}}{$B,C$; $X,Y$; $Z$}{Composed middle coefficient ($D=B^2-aa'C$), bilinearly defined indeterminates in (5), and root $(mm',Z)$ of the representation of $mm'$ by $\psi$.}
\SymItem{\PO{110}--\PO{114}}{$m, m'$; $x, y$; $x', y'$; $p$}{In Section~III, $m$ and $m'$ are odd integers, relatively prime to $D$, represented by $\varphi$ and $\varphi'$ for the relatively prime values $x, y$ and $x', y'$. The letter $p$ is a prime, in $1^\circ$ a supposed common divisor of $X$ and $Y$, in $2^\circ$ any prime divisor of $m$.}
\SymPaper{XI}{On the motion of a rigid body in an incompressible fluid medium}
\SymItem{\PO{117}--\PO{120}}{$c$; $x,y,z$; $r$}{Radius of the sphere, rectangular coordinates with origin at the sphere's center, and radial distance $r = \sqrt{x^2+y^2+z^2}$.}
\SymItem{\PO{117}--\PO{120}}{$\varrho,\ \varrho'$}{Constant density of the homogeneous incompressible fluid and mean density of the sphere, respectively.}
\SymItem{\PO{117}--\PO{120}}{$\sigma$; $\alpha,\beta,\gamma$}{Spatially uniform accelerating force (body force per unit mass) acting on the fluid and its time-dependent coordinate components.}
\SymItem{\PO{117}--\PO{120}}{$p$; $u,v,w$; $T$}{Fluid pressure at $(x,y,z)$ at time $t$, Eulerian velocity components, and arbitrary function $T$ of $t$ alone in the pressure expression.}
\SymItem{\PO{118}--\PO{120}}{$\lambda,\mu,\nu$; $\varphi$}{Time integrals $\int_0^t \alpha\,dt, \int_0^t \beta\,dt, \int_0^t \gamma\,dt$ and velocity potential $\varphi = (1 + \frac{c^3}{2r^3})(\lambda x+\mu y+\nu z)$.}
\SymItem{\PO{119}}{$\theta,\ \varepsilon$}{Angle $\theta$ between the axis of the steady motion and the radius vector $r$, in a plane through the axis, and parameter $\varepsilon$ ($0 < \varepsilon < \infty$) of the curves $(r^3-c^3)\sin^2\theta = \varepsilon r$ traced by the particles of the fluid.}
\SymPaper{XII}{On the first of Gauss's proofs of the law of reciprocity in the theory of quadratic residues}
\SymItem{\PO{126}--\PO{138}}{$p,\ q$}{Two different positive odd primes. From \S~4 on, $q$ is the prime for which the theorems are to be proved, on the assumption that they hold for all smaller primes, and $p$ is a prime less than $q$.}
\SymItem{\PO{124}--\PO{138}}{$\Dleg{k}{p},\ \Dleg{k}{m}$}{Legendre symbol for an odd prime $p \nmid k$ and Jacobi's generalized product symbol for an odd integer $m$ (sign of $m$ immaterial, $\gcd(k,m)=1$).}
\SymItem{\PO{124}--\PO{125}}{$\varpi$}{Integer exponent in the prime-power moduli $p^\varpi$ and $2^\varpi$ in \S~1; distinct from the signed odd prime $\varpi = \pm p$ in \S~4--\S~5 (pp.~130--133).}
\SymItem{\PO{125}--\PO{137}}{$\mu$}{Generic integer parameter in linear residue-class forms $4\mu+1$, $4\mu+3$, and $8\mu+1, 8\mu+3, 8\mu+5, 8\mu+7$.}
\SymItem{\PO{126}--\PO{138}}{$(a),(b),(c)$; $(a'),(b'),(c')$}{Supplementary laws for $-1$ and $2$ and quadratic reciprocity for odd primes $p,q$, with their Jacobi-symbol extensions for coprime positive odd $P,Q$.}
\SymItem{\PO{128}--\PO{129}}{$R = \Dprod r$; $\Dsum$}{Product of odd factors $r$ and product/summation operators ($\varPi$, $\varSigma$) used in the modulo $4$ and modulo $64$ parity lemmas.}
\SymItem{\PO{130}--\PO{133}}{$\varpi = \pm p$; $e,f$; $\varepsilon,\varphi$}{Signed prime with $\Dleg{\varpi}{q}=1$, positive integers $e,f$ in $e^2-\varpi=qf$ ($e$ even, $<q$), and quotients $e=\varpi\varepsilon, f=\varpi\varphi$ in Case II; per p.~132 footnote, Latin letters are positive and Greek letters may have either sign.}
\SymItem{\PO{133}--\PO{134}}{$m,\ M,\ k$}{Integer $m = \lfloor\sqrt{q}\rfloor$ with $2m+1<q$, factorial modulus $M = 1\pdot 2\pdot 3\ldots(2m+1)$, and positive solution $k$ of $k^2 \equiv q \pmod M$ in Gauss's $8\mu+1$ lemma.}
\SymItem{\PO{133}--\PO{138}}{$p'$; $\varphi,\psi$; $g$}{$p'$ is an auxiliary prime less than $q$ with $\Dleg{q}{p'}=\Dleg{p'}{q}=-1$ (\S~6). $\varphi$ is the odd number, positive or negative, in $e^2-pp'=q\varphi$ (\S~6) and $e^2-2p=q\varphi$ (\S~7); when it has the factor $p'$, $pp'$, or $p$, this factor is taken out of $\varphi$ and $e$, which leaves $\psi$ and the positive number $g$.}
\SymPaper{XIII}{Simplification of the theory of binary quadratic forms of positive determinant}
\SymItem{\PO{141}--\PO{157}}{$(\alpha, \beta, \gamma, \ldots)$}{Finite or infinite continued fraction $\alpha + 1/(\beta + 1/(\gamma + \cdots))$ with integer partial quotients (except possibly a final complete quotient); normal when all terms after the first are positive and the first is $\ge 0$.}
\SymItem{\PO{142}--\PO{143}}{$\omega$; $\mu$, $\nu$, $p$, $q$, $r$, $\ldots$, $u$, $v$}{Irrational quantity expanded with all terms positive from $p$ onward ($p$ inclusive); $\nu = 0$ or $\nu = -n < 0$ is the last nonpositive term, and terms after a sufficiently remote $u$ stay untouched during normalization.}
\SymItem{\PO{143}--\PO{158}}{$\alpha$, $\beta$, $\gamma$, $\delta$; $\lambda, \sigma$; $l, s$}{Integers with $\alpha \ne 0$ and $\alpha\delta - \beta\gamma = 1$ linking $\omega = (\gamma+\delta\Omega)/(\alpha+\beta\Omega) = (\lambda, m, \ldots, r, \sigma, \Omega)$; in \S~2 II ($\gamma \ge \alpha, \delta > \gamma$), positive $\lambda, \sigma$ are renamed $l, s$. From \S~3 on, $\alpha, \beta, \gamma, \delta$ are the coefficients of a substitution.}
\SymItem{\PO{144}--\PO{145}}{$\frac{\varphi}{f}$, $\ \frac{\gamma}{\alpha}$}{The last two convergents, in lowest terms with positive denominators, of the continued fraction $\gamma/\alpha = (\lambda, m, \ldots, r)$, in which the number of terms $m, \ldots, r$ is even. They satisfy $\alpha\varphi - \gamma f = 1$.}
\SymItem{\PO{145}--\PO{157}}{$(a, b, c),\ D = b^2 - ac$}{Binary quadratic form $ax^2 + 2bxy + cy^2$ and its fixed positive non-square determinant $D$; $(A, B, C)$ denotes a second (equivalent) form in $X, Y$.}
\SymItem{\PO{146}--\PO{157}}{$\omega = \frac{-b \mp \sqrt{D}}{c}$, $\ \Omega$}{First (upper sign $-$) and second (lower sign $+$) roots of $a + 2b\omega + c\omega^2 = 0$, always written with the unaltered third coefficient $c$ as denominator; $\Omega$ denotes the like-named root of $(A, B, C)$.}
\SymItem{\PO{146}--\PO{155}}{$(1), (2), (3), (4)$; $\bigl(\begin{smallmatrix}\alpha, & \beta \\ \gamma, & \delta\end{smallmatrix}\bigr)$; $M, N$}{Labels for the pair of forms (1), substitution (2) with coefficient matrix, proper-equivalence condition $\alpha\delta - \beta\gamma = 1$ (3), and root relation $\omega = (\gamma+\delta\Omega)/(\alpha+\beta\Omega)$ (4); $M, N$ denote the transformed middle and third coefficients.}
\SymItem{\PO{148}--\PO{150}}{$(a, b, a'), (a', b', a'')$; $({}'a, {}'b, a)$; $\delta, \sigma$}{Right-neighboring forms with $b+b' \equiv 0 \pmod{a'}$ and unique left-neighboring reduced form $({}'a, {}'b, a)$; $\delta = -(b+b')/a'$ is the signed integer part of the first root $\omega$, and $\sigma = \omega - \delta$ is its signed fractional remainder in \S~4.}
\SymItem{\PO{150}--\PO{157}}{$\varphi_\nu$, $\omega_\nu$, $\delta_\nu$, $k_\nu$; $2n$}{Doubly infinite sequence of neighboring reduced forms of even period $2n$ (with positive first coefficients for even indices), their roots $\omega_\nu$, signed integer parts $\delta_\nu = (-1)^\nu k_\nu$ of first roots, and positive partial quotients $k_\nu = |\delta_\nu|$.}
\SymItem{\PO{154}--\PO{155}}{$\Phi_0$, $\Omega_0$, $K_\nu$, $2N$; $2g, 2h, 2m$}{Capital-letter counterparts for the period (length $2N$) of the second reduced form in \S~6; $2g$ is the length of $(\lambda, m, \ldots, r, \sigma)$, $2h$ the even shift in term count upon normalization, and $2m \equiv 2g+2h+2Ni \pmod{2n}$.}
\SymItem{\PO{155}--\PO{158}}{$\sigma$; $t, u$}{Positive greatest common divisor $\sigma = \gcd(a, 2b, c) \in \{1, 2\}$ of a primitive form $(a, b, c)$ ($\sigma = 2$ only if $D \equiv 1 \pmod 4$), distinct from $\sigma$ in \S~2 and \S~4; $t, u$ are integer solutions of $t^2 - Du^2 = \sigma^2$.}
\SymPaper{XIV}{Simplification of the theory of binary forms of the second degree of positive determinant}
\SymItem{\PO{161}--\PO{177}}{$(\alpha, \beta, \gamma, \ldots)$; $(l, m, \ldots, r, s, \Omega)$}{Continued-fraction notation in Hoüel's translation; in \S~II 2$^\circ$ (p.~165) the prose lists the even-length block of positive partial quotients as $l, m, n, \ldots, r, s$.}
\SymItem{\PO{163}--\PO{179}}{$\alpha, \beta, \gamma, \delta$}{Integers with $\alpha\delta - \beta\gamma = 1$. In \S~II, where $\alpha$ is not zero, they link two quantities by $\omega = (\gamma+\delta\Omega)/(\alpha+\beta\Omega)$; from \S~III on they are the coefficients of a substitution that changes one form into another or into itself.}
\SymItem{\PO{165}--\PO{181}}{$(a, b, c),\ D = b^2 - ac$; $(1), (2), (3), (4)$}{Binary form of the second degree with positive non-square determinant $D$. The equation tags (1)--(4) of \S~III (pp.~166--168) match paper~XIII, with $\omega, \Omega$ termed corresponding (\emph{correspondantes}) or like-named roots.}
\SymItem{\PO{168}--\PO{170}}{$(a, b, a'), (a', b', a'')$; $({}'a, {}'b, a)$; $\delta, \sigma$}{Forms neighboring by the last part (\emph{par la dernière partie}) and by the first part (\emph{par la première partie}); in \S~IV, $\delta$ is the signed integer part of the first root $\omega$, and $\sigma = \omega - \delta$ is its signed fractional remainder.}
\SymItem{\PO{170}--\PO{177}}{$\varphi_\nu$, $\omega_\nu$, $\delta_\nu$, $k_\nu$; $\Phi_0, \Omega_0, K_\nu$; $2n, 2N$}{Period of $2n$ reduced forms and positive quotients $k_\nu = |\delta_\nu|$ (with the misprint $k_{r-2}$ for $k_{\nu-2}$ on p.~173), and capital-letter period notation (length $2N$) for the second form in \S~VI.}
\SymItem{\PO{176}--\PO{179}}{$\sigma$; $t, u$; $(1), (2)$}{Positive $\sigma = \gcd(a, 2b, c) \in \{1, 2\}$ and solutions $(t, u)$ of $t^2 - Du^2 = \sigma^2$; unlike paper~XIII \S~7, paper~XIV numbers the automorphism formulas as (1) (p.~176) and the inequalities $\gamma-\alpha > \beta-\delta,\; \delta-\gamma > \alpha-\beta$ as (2) (p.~177).}
\SymItem{\PO{179}}{$\psi = \frac{u}{\sigma}$; $(1), (2)$}{Auxiliary rational parameter defined by $\gamma = a\psi$ in the addition of August 14, 1857, yielding system (1) ($\delta-\alpha = 2b\psi,\; \beta = -c\psi,\; \gamma = a\psi$) and the Pell-type equation (2) ($t^2 - Du^2 = \sigma^2$) on p.~179.}
\SymItem{\PO{180}--\PO{181}}{$(a'),\ (a),\ (A),\ (C)$}{Parentheses around a single letter denoting absolute value ($(a') = |a'|$) in Dirichlet's Letter to Liouville; p.~181 prints $(B)$ by slip where signed $B$ is required.}
\SymItem{\PO{180}--\PO{181}}{$\sigma = \frac{-b'+\sqrt{D}}{a'}$, $\ \sigma = \frac{-B+\sqrt{D}}{A}$}{Reciprocal of the first root of $(a', b', a'')$ (resp. $(A, B, C)$) in Dirichlet's Letter to Liouville ($|\sigma|<1$, same sign as $a'$ resp. $A$); a fourth local use of $\sigma$ in paper~XIV, distinct from \S~II, \S~IV, and \S~VII/Addition.}
\SymItem{\PO{180}--\PO{181}}{$(a, b, a')$, $(a', b', a'')$, $\ldots$; $(A, B, C)$}{Reduction chain formed by iterating $b' \equiv -b \pmod{a'}$ with $\sqrt{D}-(a') < b' < \sqrt{D}$, guaranteed to reach a reduced form $(A, B, C)$ once $|A| \le |C|$.}
\SymPaper{XV}{On a property of quadratic forms of positive determinant}
\SymItem{\PO{185}--\PO{187}}{$D, D', S$}{Positive non-square integer (assumed squarefree on p.~186), scaled determinant $D' = DS^2$, and arbitrary positive integer factor $S$.}
\SymItem{\PO{185}--\PO{187}}{$T, U$; $T', U'$; $t_n, u_n$}{Smallest positive integer solutions of $t^2 - Du^2 = 1$ and $t'^2 - D'u'^2 = 1$, and the $n$-th positive solution defined by $(T + U\sqrt{D})^n = t_n + u_n\sqrt{D}$.}
\SymItem{\PO{185}--\PO{187}}{$N$; $p$, $\nu$, $\delta$, $\alpha$, $\varepsilon$}{Smallest positive exponent $N$ with $S$ dividing $u_N$; prime factor $p$ of $S$, smallest index $\nu$ with $p$ dividing $u_\nu$, exponent $\delta$ of the highest power of $p$ dividing $u_\nu$, exponent $\alpha$ of $p$ in $S$, and $p$-adic valuation $\varepsilon$ of $e$ (subscripted $1, 2, \ldots$ for the distinct primes in $S$).}
\SymItem{\PO{186}--\PO{187}}{$h, h', R$}{Numbers of classes of quadratic forms of determinants $D$ and $D' = DS^2$, and the factor $R$ depending on the primes $p_1, p_2, \ldots$ but not on the exponents $\alpha_1, \alpha_2, \ldots$.}
\SymPaper{XVI}{On a property of quadratic forms of positive determinant}
\SymItem{\PO{191}--\PO{193}}{$D, D', S$; $T, U$; $T', U'$}{Positive non-square integer (squarefree on p.~193), scaled determinant $D' = DS^2$, arbitrary positive integer $S$, and smallest positive integer solutions of (1) and (2).}
\SymItem{\PO{191}--\PO{193}}{$N$; $p$, $\nu$, $\delta$, $\varepsilon$, $\alpha$}{Smallest index $N$ with $S$ dividing $u_N$; prime divisor $p$ of $S$, smallest index $\nu$ with $p$ dividing $u_\nu$, highest exponent $\delta$ with $p^\delta$ dividing $u_\nu$, exponent $\varepsilon$ for $e$ (the print calls it `power' on p.~192, see the list of misprints), and exponent $\alpha$ of $p$ in $S$.}
\SymItem{\PO{192}}{$\theta, \eta, k, m$}{Auxiliary integer solution $(\theta, \eta)$ of (1) with $p^k$ ($k \neq 0$) the highest power of $p$ dividing $\eta$, and exponent $m$ in the binomial-expansion proof $(\theta + \eta\sqrt{D})^m = t + u\sqrt{D}$.}
\SymItem{\PO{193}}{$h, h', R$}{Class numbers for determinants $D$ and $D' = DS^2$, and the prime-dependent factor $R$ in $h' = h\,(S/N)\,R$.}
\SymPaper{XVII}{On a theorem about series}
\SymItem{\PO{197}--\PO{198}, \PO{200}}{$a, b, \varrho$}{Positive constants $a, b$ (specialized to $a = 1, b = N + 1$ on p.~200) and positive variable $\varrho$ tending to zero in the model series $\varrho \sum_{n=0}^{\infty} (b + na)^{-1-\varrho}$.}
\SymItem{\PO{198}--\PO{200}}{$k_n, t, T, \alpha$}{Positive constants in increasing order ($k_n \leqq k_{n+1}$), continuous positive variable $t$, count $T$ of terms not exceeding $t$, and finite limit $\alpha = \lim_{t\to\infty} T/t$.}
\SymItem{\PO{198}--\PO{200}}{$\delta$, $\tau$, $N$, $\varepsilon$}{Arbitrarily small tolerance $\delta$, cutoff $\tau$ above which $|T/t - \alpha| < \delta$, value $N$ of $T$ at $t = \tau$, and slightly larger tolerance $\varepsilon > \delta$ in the last step of the proof (p.~200).}
\SymItem{\PO{199}}{$m, m'$}{Indices bracketing a tied value $k_n = k_{n+1}$: $k_m$ is the nearest preceding term strictly less than $k_n$ and $k_{m'}$ is the last following term still equal to $k_n$.}
\SymPaper{XVIII}{On the equation $t^2 + u^2 + v^2 + w^2 = 4m$}
\SymItem{\PO{204}--\PO{208}}{$t, u, v, w$; $m, p, q$}{Positive odd integers in $t^2 + u^2 + v^2 + w^2 = 4m$, split via $2m = p + q$ into $t^2 + u^2 = 2p$ and $v^2 + w^2 = 2q$.}
\SymItem{\PO{204}--\PO{208}}{$a, b, c, d$; $\delta, \varepsilon, \eta$}{Positive odd integers in $p = ad$, $q = bc$, and $2m = ad + bc$; signs $\delta, \varepsilon = \pm 1$ according as $a, b \equiv 1$ or $3 \pmod{4}$, and $\eta = \delta\varepsilon = \pm 1$ according as $4$ divides $a - b$ or $c + d$.}
\SymItem{\PO{206}--\PO{208}}{$H, \eta', \eta''$}{Number $H$ of positive odd solutions of (1), decomposed as $H = \Dsum \eta' + 2\Dsum \eta''$ into terms $\eta' = +1$ for $a = b$ and terms $\eta''$ for $a > b$.}
\SymItem{\PO{206}--\PO{208}}{$a', b', c', d'$; $x, x'$; $e$}{$a', b', c', d'$ is a second solution of $2m = ad + bc$, formed from a solution with $a > b$ by means of an integer $x$; the same step with $x'$ leads back to the first. $x$ and $x'$ may be even or zero and are fixed by the condition that all the numbers be positive, which gives $x' = x \geqq 0$. On p.~208, $e = m/a$ is the complementary divisor in $d + c = 2e$.}
\SymPaper{XIX}{New proof of a proposition in the theory of quadratic forms}
\SymItem{\PO{211}--\PO{214}}{$f = (a, b, c), \varphi$}{Binary quadratic form $ax^2 + 2bxy + cy^2$ of nonzero determinant and the properly equivalent form $\varphi$ obtained from $f$ under the proper substitution $(\lambda, \mu;\, \nu, \varrho)$.}
\SymItem{\PO{211}--\PO{214}}{$\bigl(\begin{smallmatrix}\alpha, & \beta \\ \gamma, & \delta\end{smallmatrix}\bigr)$}{Improper self-substitution of $f$ ($\alpha\delta - \beta\gamma = -1$), proved to have $\delta = -\alpha$ and $\alpha^2 + \beta\gamma = 1$, with $\gamma$ called its third coefficient.}
\SymItem{\PO{212}--\PO{214}}{$\bigl(\begin{smallmatrix}\lambda, & \mu \\ \nu, & \varrho\end{smallmatrix}\bigr)$}{General proper substitution ($\lambda\varrho - \mu\nu = 1$) transforming $f$ into $\varphi$, with inverse proper substitution $(\varrho, -\mu;\, -\nu, \lambda)$ transforming $\varphi$ into $f$.}
\SymItem{\PO{213}}{$\gamma\lambda^2 - 2\alpha\lambda\nu - \beta\nu^2$}{Third coefficient of the composed improper self-substitution of $\varphi$, factored after multiplication by $\gamma$ as $[\gamma\lambda - (\alpha+1)\nu][\gamma\lambda - (\alpha-1)\nu] = 0$.}
\SymPaper{XXII}{Memorial address on Carl Gustav Jacob Jacobi}
\SymItem{\PO{239}}{$\varTheta$}{Jacobi's theta function, the only mathematical symbol in the memorial address.}
\SymPaper{XXIII}{Extracts from the Monthly Reports of the Academy of Sciences in Berlin}
\SymItem{\PO{253}}{$P_n$}{Legendre polynomial occurring in the attraction of spheroids (in the 1837 Monthly Report title; cross-referenced to Vol.~I, p.~285 ff.).}
\SymItem{\PO{254}--\PO{255}}{$\lambda$; $x,y,z$}{Odd prime exponent in Fermat's equation $x^\lambda - y^\lambda = z^\lambda$ and its integer unknowns. The roots of unity are $\lambda$-th roots, $\lambda$ is the modulus in Kummer's assumption (B), and the higher forms have degree $\lambda - 1$.}
\SymItem{\PO{254}--\PO{255}}{$\frac{\lambda-3}{2}$}{Number of fundamental units generating all complex units built from $\lambda$-th roots of unity.}
\SymItem{\PO{254}--\PO{255}}{$\xi, D, m$}{Indeterminate, quadratic determinant parameter, and modulus in the congruences $\xi^2 \equiv D \pmod{m}$ and $(\xi^\lambda - 1)/(\xi - 1) \equiv 0 \pmod{m}$.}
\SymItem{\PO{254}--\PO{255}}{$x, y$}{Indeterminate integers in the principal quadratic form $x^2 - Dy^2$ and in Fermat's (Pell's) equation $x^2 - Dy^2 = 1$.}
\SymItem{\PO{255}}{$\alpha$; $\varphi(\alpha)$; $x_0$, $x_1$, $\ldots$, $x_{\lambda-2}$}{Primitive $\lambda$-th root of unity $\alpha$, linear form $\varphi(\alpha) = x_0 + \alpha x_1 + \cdots + \alpha^{\lambda-2} x_{\lambda-2}$ with integer indeterminates $x_0, \ldots, x_{\lambda-2}$, and its norm form $\varphi(\alpha)\varphi(\alpha^2)\cdots\varphi(\alpha^{\lambda-1})$.}
\SymPaper{XXIV}{On the biquadratic character of the number ``two''}
\SymItem{\PO{261}--\PO{262}}{$p, n$}{Prime modulus of the form $4n+1$ and its integer parameter $n$.}
\SymItem{\PO{261}--\PO{262}}{$a, b$}{Integer summands in $p = a^2 + b^2$, with $a$ odd (hence $b$ even), also giving $2p = (a+b)^2 + (a-b)^2$.}
\SymItem{\PO{261}}{$\Dleg{p}{a}$, $\ \Dleg{2p}{a+b}$, $\ \Dleg{a}{p}$, $\ \Dleg{a+b}{p}$}{Generalized Legendre (Jacobi) symbols for odd denominators $a$, $a+b$, and prime modulus $p$.}
\SymItem{\PO{261}--\PO{262}}{$f$}{Integer satisfying $b \equiv af \pmod{p}$ and hence $f^2 \equiv -1 \pmod{p}$, yielding the biquadratic character congruence $2^{(p-1)/4} \equiv f^{ab/2} \pmod{p}$.}
\SymPaper{XXV}{Investigations on a problem of hydrodynamics}
\SymItem{\PO{267}--\PO{301}}{$a, b, c$; $x, y, z$; $t$}{Initial (Lagrangian) coordinates of a fluid element, its spatial coordinates at time $t$, and the time elapsed since the start of motion.}
\SymItem{\PO{269}--\PO{277}, \PO{283}--\PO{285}, \PO{291}--\PO{299}}{$p, P, \sigma$}{Pressure $p$ in the fluid, pressure $P$ at its surface, and the function $\sigma$ in $p = P + \sigma(1 - a^2/A^2 - b^2/B^2 - c^2/C^2)$; $P$ and $\sigma$ depend only on the time.}
\SymItem{\PO{269}--\PO{300}}{$X, Y, Z$; $V, \varepsilon$}{Components of the accelerating force, potential $V$ of the fluid mass at an interior point, and attraction $\varepsilon$ between two units of mass at unit distance, so that $X = \varepsilon\,dV/dx$, etc.}
\SymItem{\PO{269}, \PO{284}--\PO{285}}{$\mathfrak{A}$, $\mathfrak{B}$, $\mathfrak{C}$}{Constants of integration in the three equations for the rotation of the fluid elements. In the footnote on p.~269 they depend on $a, b, c$; in the integrals (I) of \S~5 they have the same value for the whole mass.}
\SymItem{\PO{269}--\PO{274}, \PO{283}--\PO{284}}{$\boldsymbol{\varSigma}\pm$, $\Dsum$}{Determinant summation sign in $\theta = \boldsymbol{\varSigma}\pm lm'n'' = 1$ and $\Dsum\pm\lambda\mu'\nu'' = 1$, and nine-term sum $\Dsum (dl/dt)(d\lambda/dt)$ over paired entries $(l,\lambda),\ldots,(n'',\nu'')$.}
\SymItem{\PO{270}--\PO{277}, \PO{281}--\PO{286}, \PO{289}--\PO{293}, \PO{299}}{$l, m, n$; $l', m', n'$; $l'', m'', n''$}{Nine time-dependent coefficients of the homogeneous linear map $(a,b,c) \mapsto (x,y,z)$, initialized at $l=m'=n''=1$ with zero off-diagonals.}
\SymItem{\PO{270}--\PO{276}, \PO{283}}{$\theta$}{Jacobian determinant $\boldsymbol{\varSigma}\pm lm'n''$ of the linear deformation map, constrained to $\theta = 1$ by incompressibility.}
\SymItem{\PO{269}, \PO{271}, \PO{277}--\PO{280}, \PO{283}--\PO{285}, \PO{289}--\PO{291}}{$u, v, w$; $u_1, v_1, w_1$; $u_2, v_2, w_2$}{Velocity components $dx/dt, dy/dt, dz/dt$, decomposed in \S~3 and \S~6 into pure irrotational strain $(u_1,v_1,w_1)$ and pure rigid rotation $(u_2,v_2,w_2)$.}
\SymItem{\PO{271}--\PO{301}}{$A, B, C$}{Principal semiaxes of the initial ellipsoid $a^2/A^2 + b^2/B^2 + c^2/C^2 = 1$; specialized to $B=A$ (oblate/prolate spheroid) in \S\S~6--8 and to a triaxial ellipsoid with smallest axis $C$ in \S~9.}
\SymItem{\PO{272}, \PO{277}, \PO{281}--\PO{284}}{$\lambda$, $\lambda'$, $\lambda''$; $\mu, \mu', \mu''$; $\nu, \nu', \nu''$}{Signed cofactors (partial determinants) of $l,\ldots,n''$ giving the inverse linear map $a = \lambda x + \lambda' y + \lambda'' z$, etc.\ (e.g.\ $\lambda = m'n'' - m''n'$).}
\SymItem{\PO{273}--\PO{276}, \PO{281}--\PO{288}, \PO{291}--\PO{292}}{$H$; $L, M, N, L', M', N'$}{Center value $H$ and quadratic-form coefficients of the interior potential $V = H - La^2 - Mb^2 - Nc^2 - 2L'bc - 2M'ca - 2N'ab$ in initial coordinates.}
\SymItem{\PO{277}--\PO{280}, \PO{283}}{$g, h, k$; $g', h', k'$; $g'', h'', k''$}{Spatial velocity-gradient coefficients in $u = gx + hy + kz$, etc., satisfying $g + h' + k'' = 0$ ($g, h$ also specialized in \S~6, p.~289).}
\SymItem{\PO{278}--\PO{280}}{$\xi, \eta, \zeta$; $p, q, r$; $a, b, c$; $\alpha$, $\beta$, $\gamma$, $\dots$}{Local \S~3 notation: principal strain axes $(\xi,\eta,\zeta)$, principal velocity components $(p,q,r)=(a\xi,b\eta,c\zeta)$, principal strain rates $(a,b,c)$ with $a+b+c=0$, and direction cosines $\alpha,\ldots,\gamma''$.}
\SymItem{\PO{278}--\PO{279}}{$l, m, n, l', m', n'$}{Local \S~3 notation for the six distinct entries of the symmetric strain-rate tensor in $(u_1,v_1,w_1)$, distinct from the global deformation coefficients.}
\SymItem{\PO{279}}{$h, \varrho$}{Local \S~3 geometric distances: perpendicular distance $h$ to the $\zeta$-axis when $a=b\neq c$, and radial distance $\varrho$ from the origin when $a=b=c$.}
\SymItem{\PO{280}, \PO{284}}{$p', q', r'$}{Components of instantaneous rigid-body rotation about the $x,y,z$ axes in $u_2 = q'z - r'y$, etc., satisfying $p' = \tfrac{1}{2}(dw/dy - dv/dz)$, etc.}
\SymItem{\PO{280}--\PO{281}, \PO{283}, \PO{288}, \PO{300}}{$F, F'$; $S, S', S'', T, T', T''$}{Ternary quadratic form $F = Sx^2 + S'y^2 + S''z^2 + 2Tyz + 2T'zx + 2T''xy$ of the instantaneous ellipsoid and its adjoint form $F'$; $T=T'=T''=0$ in \S~9 expresses fixed principal-axis directions.}
\SymItem{\PO{280}--\PO{282}, \PO{286}--\PO{288}, \PO{291}--\PO{293}, \PO{299}--\PO{300}}{$\varDelta$; $s$; $G, G_1, G_2$}{Variable of integration $s$, from $0$ to $\infty$, in the elliptic integrals, and positive square root $\varDelta$ of the determinant $Gs^3 + G_1 s^2 + G_2 s + 1$.}
\SymItem{\PO{282}--\PO{283}, \PO{285}--\PO{286}, \PO{288}, \PO{299}--\PO{300}}{$P, Q, R$; $P', Q', R'$}{The six combinations $P = l^2+l'^2+l''^2,\ldots$, $P' = mn+m'n'+m''n'',\ldots$ ($P$ is not the surface pressure of \S~1). In \S~9 the equations $P'=Q'=R'=0$ say that the principal axes always consist of the same fluid elements.}
\SymItem{\PO{285}--\PO{288}}{$d\tau, \mathfrak{M}$; $\mathfrak{K}$, $\mathfrak{K}'$, $\mathfrak{K}''$}{Fluid volume/mass element $d\tau$, total mass $\mathfrak{M} = \tfrac{4}{3}\pi ABC$, and three angular-momentum constants $\mathfrak{K}, \mathfrak{K}', \mathfrak{K}''$ from the principle of areas (II).}
\SymItem{\PO{287}--\PO{288}}{$x', y', z'$; $\alpha, \beta, \gamma$}{Local \S~5 coordinates along the instantaneous principal axes and instantaneous semiaxes $\alpha, \beta, \gamma$ (with $\alpha\beta\gamma = ABC$) in the self-potential evaluation.}
\SymItem{\PO{291}--\PO{293}}{$\omega, \omega_0$; $\varphi$}{Instantaneous rotation rate $\omega = \tfrac{1}{2}(du/dy - dv/dx) = \omega_0 n''$ about the symmetry axis in \S~6 (opposite in sign to $r'$ in \S~4), its initial value $\omega_0 = (dm/dt)_0$, and angle $\varphi = \omega_0\int n''\,dt$ in Dedekind's footnote~D.}
\SymItem{\PO{293}--\PO{299}}{$D, \alpha, \alpha_0$; $\varrho, \varrho_0$}{Radius $D = \sqrt[3]{A^2 C}$ of the sphere with the same volume, ratio $\alpha = Cn''/D = n''\alpha_0$ of the axis of rotation to $D$, and dimensionless rate of rotation $\varrho = \omega/\sqrt{2\varepsilon\pi} = (\varrho_0/\alpha_0)\alpha$. The index $0$ marks the values at $t = 0$.}
\SymItem{\PO{293}--\PO{298}}{$f(\alpha), f'(\alpha)$; $K$; $p, q$}{Axisymmetric potential integral $f(\alpha) = \int_0^\infty ds/((1+\alpha s)\sqrt{1+s/\alpha^2})$, its derivative $f'(\alpha)$, energy constant $K$ in (b), and local arbitrary parameters $p \in (0,2)$, $q > 0$ on p.~294.}
\SymItem{\PO{295}--\PO{299}}{$\tau$; $\alpha_1$; $\delta$, $\psi(\alpha)$, $k$, $\alpha'$, $\alpha''$}{Time $\tau$ in which $\alpha$ passes from one extreme value to the other (half a period); in \S~7 these are $\alpha_0$ and the second root $\alpha_1$ of $f(\alpha) = f(\alpha_0)$, in \S~8 they are $\alpha' < \delta < \alpha''$. In \S~8, $\delta$ is the root of $f'(\delta) = \varrho_0^2/\alpha_0^2$, with $0 < \delta < 1$, $\psi(\alpha) = f'(\delta)\alpha - f(\alpha)$, and $k \geqq 0$ is given by $8\varepsilon\pi k = (2 + 1/\alpha_0^3)(d\alpha/dt)_0^2$.}
\SymItem{\PO{300}--\PO{301}}{$k$}{Constant angular velocity of the triaxial Jacobi ellipsoid (p.~300) and internal elliptic-circulation frequency parameter of the stationary Dedekind ellipsoid (p.~301), distinct from $k$ in \S\S~3--4 and \S\S~7--8.}
\SymPaper{XXVI}{Proof of a theorem of Abel}
\SymItem{\PO{305}--\PO{306}}{$a_0$, $a_1$, $\ldots$, $a_n$, $\ldots$; $A$}{Terms of the given convergent series and its sum $A$.}
\SymItem{\PO{305}--\PO{306}}{$\varrho$}{Positive real variable less than unity ($0 < \varrho < 1$) tending indefinitely to $1$.}
\SymItem{\PO{305}--\PO{306}}{$s_n, k$}{Partial sum $s_n = a_0 + a_1 + \cdots + a_n$ and uniform constant bound $k$ satisfying $|s_n| < k$.}
\SymItem{\PO{305}--\PO{306}}{$S$}{Power series sum $S = a_0 + a_1\varrho + a_2\varrho^2 + \cdots = (1 - \varrho)(s_0 + s_1\varrho + s_2\varrho^2 + \cdots)$.}
\SymItem{\PO{306}}{$\varepsilon, n$}{Infinitely small positive difference $\varepsilon = 1 - \varrho$ tending to $0$ and split index $n$ growing slowly enough that $n\varepsilon \to 0$.}
\SymItem{\PO{306}}{$P$}{Intermediate value between the greatest and smallest of $s_n, s_{n+1}, \ldots$, representing the tail sum as $P\varrho^n = P(1 - \varepsilon)^n$.}
\SymPaper{XXX}{Note on a theorem of indeterminate analysis}
\SymItem{\PO{352}--\PO{353}}{$x, y, z, n, k, r$}{Positive integers in $x^3 \pm y^3 = 2^n z^3$, exponent $n = 3k + r$ with remainder $r \in \{0, 1, 2\}$, reducing the theorem to the three equations (a) with multipliers $1, 2, 4$.}
\SymItem{\PO{352}--\PO{353}}{$p, q, r$}{Relatively prime integers of opposite parity defined by $x = p + q$, $\pm y = p - q$ (with $p$ even); in the second case ($3 \mid p$), $r = p/3$ is even and prime to $q$, reusing $r$ from p.~352.}
\SymItem{\PO{353}}{$m, n$; $\alpha, \beta, \gamma$}{Coprime integer parameters giving a cube representation of $p^2 + 3q^2$ (or $q^2 + 3r^2$) via $m^3 - 9mn^2$ and $3m^2n - 3n^3$, and cube roots $\alpha, \beta, \gamma$ yielding the descent equations $\beta^3 \pm \gamma^3 = 4\alpha^3$.}
\SymPaper{XXXI}{Proof of Bernoulli's theorem}
\SymItem{\PO{354}--\PO{357}}{$p, q, n, h, h', l$}{Probabilities $p$ and $q$ of two complementary events ($p + q = 1$), number $n$ of trials, and sum $l$ of the terms of $(p + q)^n$ from the one with $q^h$ to the one with $q^{h'}$.}
\SymItem{\PO{354}--\PO{357}}{$b, c, z, \psi$}{Midpoint $b = (h+h')/2$ and half-width $c = (h'-h)/2$ of the summation range, real integration angle $z$, and phase $\psi = \operatorname{arctg}((q\sin z)/(p + q\cos z))$.}
\SymItem{\PO{354}--\PO{357}}{$Q$}{In eqs.~(3), (6), and (7) (pp.~354--355), the cubic expansion coefficient $(1/3)q^3 - (1/2)q^2 + (1/6)q$; reused on p.~355 (third-to-last line of Dirichlet's text) for the count of occurrences of event $B$ in $n$ trials (noted by Fuchs in Remark~6, p.~357).}
\SymItem{\PO{354}--\PO{357}}{$k$}{Coefficient in $1 + z^2/24 + nkz^4 + \cdots$ in eq.~(6), left undefined in Dirichlet's draft and supplied by Fuchs in Remark~3 (p.~356) via $nk = n(pq/24 - p^2q^2/4) + 7/5760$.}
\SymItem{\PO{355}, \PO{357}}{$\gamma, \varphi, \beta, u$}{Scaled half-width $\gamma = (c + 1/2)/\sqrt{n}$, rescaled integration variable $\varphi = z\sqrt{n}$, dimensionless bound $\beta = \gamma/\sqrt{2pq}$, and real variable $u$ in the Gaussian error integral (8).}
\SymItem{\PO{355}--\PO{356}}{$n_\alpha, J_\alpha, u$}{In Fuchs's Remark~1, binomial coefficient $n_\alpha = \binom{n}{\alpha}$, indicator integral $J_\alpha$ ($1$ for $h \leqq \alpha \leqq h'$, $0$ otherwise), and unit-circle contour variable $u = e^{zi}$ (distinct from $u$ in eq.~(8)).}
\SymItem{\PO{356}--\PO{357}}{$P$; $x, \alpha$}{In Fuchs's Remarks~2 and 5, modulus $P = |p + qe^{zi}|$ (p.~356), and auxiliary integral variable $x = \varphi\sqrt{pq/2}$ and parameter $\alpha = \gamma/\sqrt{2pq}$ (p.~357, distinct from summation index $\alpha$ in Remark~1).}
\SymPaper{XXXIII}{On squaring the circle}
\SymItem{\PO{362}}{$\pi$}{Ratio of the circumference of a circle to its diameter (the print turns the ratio round, see the list of misprints). The question is whether it can be expressed by the four operations of arithmetic and square roots.}
\SymPaper{XXXV}{On a proof from the calculus of probability that goes back to Lejeune Dirichlet}
\SymItem{\PO{368}--\PO{372}}{$m, n, r$}{Total number of observations $m$ (taken odd as $m = 2n+1$ in the proof) and the probable error $r$ defined by $\int_0^r \psi(\Delta)\,d\Delta = 1/2$.}
\SymItem{\PO{368}--\PO{371}}{$\Delta$, $t$, $\psi(\Delta)$, $\varphi(\Delta)$}{Absolute error $\Delta$, threshold $t$, folded absolute-error density $\psi(\Delta) = 2\varphi(\Delta)$ on $[0, \infty)$, and symmetric signed-error density $\varphi(\Delta) = (h/\sqrt{\pi})e^{-h^2\Delta^2}$.}
\SymItem{\PO{368}--\PO{370}}{$u, u', u'', U$}{Cumulative probability $u = \int_0^t \psi(\Delta)\,d\Delta$, endpoint values $u', u''$ at $t = r \mp \delta$, and differential probability $U = ((2n+1)!/(n!)^2)\, u^n(1-u)^n \psi(t)\,dt$ that the middle error lies in $[t, t+dt]$.}
\SymItem{\PO{369}}{$\psi'(t), \varphi'(\Delta)$}{Logarithmic derivatives $d\psi(t)/(\psi(t)\,dt)$ and $d\varphi(\Delta)/(\varphi(\Delta)\,d\Delta)$, not the ordinary derivatives. They occur in the equation for the value of $t$ at which $U$ is greatest.}
\SymItem{\PO{370}--\PO{371}}{$\delta, s, \gamma$}{Half-width $\delta$ of the interval $[r-\delta, r+\delta]$, standardized integration variable $s$ defined by $u = (1/2)(1 + s/\sqrt{n})$, and finite scaling constant $\gamma = \delta\sqrt{n}$.}
\SymItem{\PO{371}--\PO{372}}{$\varrho$}{Positive constant solving $(2/\sqrt{\pi})\int_0^\varrho e^{-s^2}\,ds = 1/2$ ($\varrho \approx 0.4769363$, $e^{\varrho^2} \approx 1.2554176$), fixing the probable limits via $2\delta\sqrt{n}\,\psi(r) = \varrho$.}
\SymItem{\PO{371}--\PO{372}}{$h$}{Precision parameter in the Gaussian error law $\psi(\Delta) = (2h/\sqrt{\pi})e^{-h^2\Delta^2}$, linked to the probable error by $hr = \varrho$.}
\SymPaper{XXXVI}{Correspondence between Lejeune Dirichlet and Gauss}
\SymItem{\PO{377}}{$5p = \varphi^2 + \psi^2$}{Sum-of-two-squares decomposition of $5p$ with $6$ dividing $\psi$ in Dirichlet's criterion for whether $21$ is a biquadratic residue of a prime $p = 84n + 5, 17, 41$.}
\SymItem{\PO{379}--\PO{380}}{$p, k, m, a, b, r$}{Prime $p = a^2 + b^2$ (principally $p \equiv 5 \pmod{8}$), class number $k$ per genus of determinant $-p$, count $m$ of decompositions of $p$ into three positive squares ($k = 2m + 1$), and the $r$ in Gauss's theorem $b \equiv \frac{1}{2}rr \pmod{p}$, which the letter does not explain, $b \equiv 2k + a - 1 \pmod{8}$.}
\SymItem{\PO{383}}{$u$; $x, y, z$; $\alpha, \beta, \gamma$}{Solution $u$ of Laplace's equation in $2$ or $3$ variables; in Lamé's paper it holds inside the ellipsoid $(x/\alpha)^2 + (y/\beta)^2 + (z/\gamma)^2 = 1$ and has given values on its surface. For $\gamma = \infty$, with values independent of $z$, it gives the surface of least area whose boundary projects as an ellipse.}
\SymItem{\PO{384}}{$s$; $a, b, \ldots, g, h$; $\alpha$, $\beta$, $\gamma$, $\ldots$}{Indeterminate, integer coefficients, and roots (at least one real) of an irreducible monic polynomial equation of degree $n$ in Dirichlet's 1840 announcement of the unit theorem.}
\SymItem{\PO{384}}{$\lambda$, $\mu$, $\nu$, $\ldots$, $\varrho$; $F(\alpha)$}{Nontrivial integer coefficients and algebraic integer $F(\alpha) = \lambda + \mu\alpha + \cdots + \varrho\alpha^{n-1}$ satisfying the unit norm equation $F(\alpha)F(\beta)F(\gamma)\cdots = 1$.}
\SymItem{\PO{386}--\PO{387}}{$f(\beta)$, $\varphi(\beta)$, $\psi(\beta)$, $k$, $b$, $c$, $\delta$}{Integrand in the Dirichlet-kernel limit ($0 < b < c \leqq \pi/2$, $k \to \infty$), small cutoff $\delta$, and local factorization $f(\beta) - f(0) = \varphi(\beta)\psi(\beta)$ with bounded $\varphi$ and $\int_0^\delta \psi(\beta)\,d\beta/\beta \to 0$.}
\SymPaper{XXXVII}{Correspondence between G.~Lejeune Dirichlet and Leopold Kronecker}
\SymItem{\PO{392}}{$\Dsum e^{\frac{2k^2\pi i}{p}}$}{Quadratic Gauss sum modulo an odd prime $p$ whose sign determination Kronecker proposes to treat in a brief note for Liouville's \emph{Journal}.}
\SymItem{\PO{394}}{$n, m, k, \varpi(\varrho)$}{Degree $n$, determinant $m$, auxiliary parameters $k$ (from Kronecker's April 1856 \emph{Monatsbericht}, p.~209), and Gaussian periods $\varpi(\varrho)$ generating norm forms of degree $n$.}
\SymItem{\PO{395}--\PO{396}}{$\Phi_k(\alpha)$, $\Psi(\alpha)$, $a_k$, $A_k$, $m_k$, $\omega$}{System of $h - 1$ independent or fundamental units at root $\alpha$ (with conjugate $\alpha'$), products $a_k = \Phi_k(\alpha)\Phi_k(\alpha')$, logarithms $A_k = \log a_k$, integer exponents $m_k$, unit $\Psi(\alpha)$ of analytic modulus $1$, and root of unity $\omega$.}
\SymItem{\PO{397}}{$(\alpha, x)$, $\lambda$, $p$, $u$, $v$, $U$, $V$, $a$, $b$}{Jacobi resolvent $(\alpha, x) = x + \alpha x^g + \alpha^2 x^{g^2} + \cdots$ for prime $\lambda = 4n + 3$ and $p = k\lambda + 1$, residue product $\Dprod(\alpha^a, x) = (1/2)(u + v\sqrt{-\lambda})$ over quadratic residues $a$ (non-residues $b$), and integer solution of $U^2 + \lambda V^2 = 4p$.}
\SymItem{\PO{398}--\PO{400}}{$k$, $H$, $-D$, $\theta(k)$, $F(m)$, $\Phi(n)$, $(a, b, c)$}{Elliptic moduli $k$ that admit complex multiplication by $a + b\sqrt{-D}$, number $H$ of quadratic forms of determinant $-D$, and rational functions $\theta, \theta_1$ that give further roots $k$, with $\theta\theta_1(k) = \theta_1\theta(k)$. $F(m)$ is the number of forms of determinant $-m$, $\Phi(n)$ the sum of the divisors of $n$ greater than $\sqrt{n}$, and $(a, b, c)$ a reduced form.}
\SymItem{\PO{406}--\PO{407}, \PO{410}}{$k$, $K$, $q$, $p$, $\Dleg{s}{p}$, $\sin\operatorname{am}$, $\delta$, $\varepsilon$, $\varphi(k)$}{Modulus $k$ (left variable), complete elliptic integral $K$, and $q$ of the elliptic functions in Jacobi's notation, prime $p = 4n + 3$, Legendre symbol $\Dleg{s}{p}$, rational numbers $\delta, \varepsilon$ in $\Dsum q^{(\delta x + \varepsilon)^2}$, and algebraic function $\varphi(k)$. The print has $4K/\pi$ for $4K/p$ on p.~406 and $\sqrt{K/a}$ for $\sqrt{K/\pi}$ on p.~407.}
\SymItem{\PO{407}, \PO{410}--\PO{411}}{$\Dsum_{s=1}^{s=n} \Dsqleg{n}{s}$; $\sqrt{M}$}{Divisor summatory function using Gauss's greatest-integer bracket $[n/s]$ in Dirichlet's divisor problem (pp.~407, 410); Jacobi's multiplier radical $\sqrt{M}$ in Kronecker's closing note on the algebra of the future (p.~411).}
\SymPaper{XXXVIII}{From the correspondence between Alexander von Humboldt and G.~Lejeune Dirichlet}
\SymItem{\PO{413}--\PO{414}}{\DWSaturn,  \DWJupiter,  \DWMars,  \DWSun,  \DWVenus,  \DWMercury,  \DWMoon}{Traditional astronomical glyphs for Saturn, Jupiter, Mars, Sun, Venus, Mercury, and Moon in Humboldt's planetary-order, weekday, and 36-decan zodiac tables.}
\SymItem{\PO{415}}{$a, b, c, d$}{Consecutive terms of a harmonic progression satisfying $a : c = b - a : c - b$, contrasted by Humboldt with the Titius--Bode planetary distance sequence.}
\SymItem{\PO{415}--\PO{416}}{$a, b, c, d, e, f, g$}{Cyclic letter labels for Saturn through Moon in Dirichlet's periodic series (1.) and every-third-term weekday series (2.), showing that skipping $23 = 3\cdot 7 + 2$ terms matches skipping $2$.}
\SymPaper{XXXIX}{Remark on Dirichlet's Works, vol.~I, p.~348, line 7}
\SymItem{\PO{418}--\PO{420}}{$p$, $h$, $k$, $T$, $U$, $T'$, $U'$, $T''$, $U''$, $\varepsilon$}{Prime $p \equiv 5 \pmod{8}$, cyclotomic solution $h^2 - pk^2 = -4$, least natural-number solutions of $T^2 - pU^2 = 1$, $T'^2 - pU'^2 = 4$, and $T''^2 - pU''^2 = -4$, and fundamental unit $\varepsilon = (T'' + U''\sqrt{p})/2$.}
\SymItem{\PO{419}--\PO{420}}{$m$, $n$, $n'$, $Y$, $Z$, $Y_1$, $Z_1$, $g$}{Exponent $m \in \{1, 3\}$ in $T + U\sqrt{p} = \varepsilon^{2m}$, class numbers $n$ and $n'$ of forms of the first and second kind for determinant $p$ ($mn = 3n'$), and cyclotomic polynomials $Y, Z$ evaluated at $1$ with $Y_1 = g = pk$ and $Z_1 = -h$.}
\endgroup
\ApxTitle{misprints}{Misprints of the print}{Misprints of the print}
A small circle\,\Ring\ in the texts leads to this list. The original keeps the reading of the print, and the English has the reading that is meant. Select an expression to go back to the original (print) or to the English (meant). Where only the form of a German or French word is wrong, the English has no circle and the link opens the page. Each place was looked up in two copies of the volume, those in Michigan and in Zurich, and in the first printing where we had one. Punctuation, and letters damaged in one copy only, are not listed.
\par\medskip
{\sffamily\bfseries\footnotesize\MisCols{}{Page}{Print}{Meant}{Reason}}

\begingroup\setlength{\parskip}{0pt}
\SymPaper{FRONT}{Contents of the volume}
\MisItem{1}{VIII}{e-sic-1}{Bd.\ 47 \ldots\ (1857.)}{(1854.)}{Volume 47 of Crelle's journal is of 1854.}
\MisItem{2}{VIII}{e-sic-2}{Tome I, p.\ 273--276}{Tome II}{The paper is in the second volume of the series, of 1857; volume I is of 1856.}
\MisItem{3}{IX}{e-sic-3}{Tome VII \ldots\ (1863.)}{(1862.)}{Volume VII of the second series is of 1862.}
\SymPaper{IV}{On the reduction of positive quadratic forms in three indeterminate integers}
\MisItem{4}{24}{e-sic-4}{Unterformationen}{Transformationen}{There is no such word; what is meant is the passage from one form to an equivalent one, perhaps `Umformungen'.}
\MisItem{5}{24}{e-p24}{Paares, für welche}{Paares, für welches}{The word belongs to `Paar'; the paper that follows has the same sentence with `für welches' (pp.~36--37).}
\SymPaper{V}{On the reduction of positive quadratic forms in three indeterminate integers}
\MisItem{6}{32}{e-sic-6}{$\alpha\sqrt{a'},\ \alpha'\sqrt{a'},\ \alpha''\sqrt{a'};$ \ldots}{$\alpha\sqrt{a},\ \alpha'\sqrt{b},\ \alpha''\sqrt{c};$ \ldots}{In the first space the coordinates are $x\sqrt a,\ y\sqrt b,\ z\sqrt c$, and equations (3) give $x=\alpha$, $y=\alpha'$, $z=\alpha''$ for $x'=1$, $y'=z'=0$; likewise for $\beta$ and $\gamma$.}
\MisItem{7}{33}{e-sic-7}{$E\sqrt{a'b'c'}$}{$E\sqrt{abc}$}{This is the determinant of the nine coordinates just given, with the right roots.}
\MisItem{8}{41}{e-sic-8}{$ln(l-2m)+2mn(n-l)$}{$ln(n-l)+2mn(l-2m)$}{The two brackets have changed places. The substitution described in the sentence gives the right-hand form.}
\SymPaper{VI}{On the determination of mean values in the theory of numbers}
\MisItem{9}{61}{e-sic-9}{nicht grösser als $t$}{nicht kleiner als $t$}{The next term is the first that is less than $t$, so this one is not.}
\SymPaper{VII}{On a new expression for finding the density of an infinitely thin spherical shell when the value of its potential is given at every point of its surface}
\MisItem{10}{79}{e-p79}{Kugelfunctionreihen}{Kugelfunctionenreihen}{A syllable is missing.}
\MisItem{11}{83}{e-sic-11}{$\Gamma(\frac{1}{2}(k+n-3))$}{$\Gamma(\frac{1}{2}(k+n+3))$}{The next line has the factors $\frac12(k+n+1)$, $\frac12(k+n+1)-1$, \ldots, which come from $\Gamma(\frac12(k+n+3))$.}
\SymPaper{VIII}{On the decomposability of numbers into three squares}
\MisItem{12}{91}{e-sic-12}{art. 229}{art. 292}{Article 292 counts the decompositions into three squares; article 229 is about the characters of a form. The digits have changed places, already in the first printing of 1850.}
\SymPaper{IX}{On a problem concerning division}
\MisItem{13}{102}{e-p102}{nicht überschreiten}{nicht überschreitet}{The subject is singular. The first printing of 1854 has the same.}
\SymPaper{XIV}{Simplification of the theory of binary forms of the second degree of positive determinant}
\MisItem{14}{162}{e-p162}{positve}{positive}{}
\MisItem{15}{171}{e-p171}{celles-ici}{celles-ci}{So in the first printing of 1857.}
\MisItem{16}{172}{e-sic-16}{périodique par}{périodique pure}{So in the first printing of 1857.}
\MisItem{17}{173}{e-p173}{anologues}{analogues}{}
\MisItem{18}{173}{e-sic-18}{$k_{r-2}$}{$k_{\nu-2}$}{The letter looks like an $r$ in both copies we saw; perhaps a broken $\nu$.}
\MisItem{19}{178}{e-p178}{est aussi signe de $t$}{est aussi le signe de $t$}{So in the first printing of 1857.}
\MisItem{20}{179}{e-p179}{remplacées pas}{remplacées par}{}
\MisItem{21}{181}{e-sic-21}{$(B)$}{$B$}{Round brackets mean the numerical value. But the condition is used with the sign, as $B=\sqrt D-A\sigma$, and only later is $B$ found to be positive.}
\SymPaper{XV}{On a property of quadratic forms of positive determinant}
\MisItem{22}{187}{e-sic-22}{$\log(T'+U'\sqrt D)$}{$\log(T'+U'\sqrt{D'})$}{$T'$, $U'$ belong to the determinant $D'=DS^2$. The French version, p.~193, has it right.}
\SymPaper{XVI}{On a property of quadratic forms of positive determinant}
\MisItem{23}{192}{e-sic-23}{$\delta+\varepsilon$, $\varepsilon$, \ldots\ désignant la puissance}{$\delta+\varepsilon$, $\varepsilon$, \ldots\ désignant celui de la puissance}{$\varepsilon$ is the exponent, not the power. The first printing of 1856 has `est $\delta+\varepsilon$, si $\varepsilon$, qui peut d'ailleurs se réduire à zéro, désigne celui de la puissance la plus élevée'.}
\MisItem{24}{193}{e-p193}{formes quadratique}{formes quadratiques}{}
\MisItem{25}{194}{e-p194}{abstraction fait du signe}{abstraction faite du signe}{So in the first printing of 1856.}
\SymPaper{XIX}{New proof of a proposition in the theory of quadratic forms}
\MisItem{26}{209}{e-sic-26}{Série II, Tome I, 1857}{Série II, Tome II, 1857}{As on p.~VIII.}
\SymPaper{XX}{Investigations on a problem of hydrodynamics}
\MisItem{27}{217}{e-sic-27}{auf Seite 105}{auf Seite 205}{The extract stands on pages 205 to 207, as the title of the paper says.}
\SymPaper{XXII}{Memorial address on Carl Gustav Jacob Jacobi}
\MisItem{28}{233}{e-p233}{überwindlieh}{überwindlich}{}
\SymPaper{XXV}{Investigations on a problem of hydrodynamics}
\MisItem{29}{267}{e-sic-29}{pro anno 1759}{pro anno 1769}{Volume 14 of the \emph{Novi Commentarii} is for the year 1769.}
\MisItem{30}{297}{e-sic-30}{$2a+\frac{1}{\alpha^2}$}{$2\alpha+\frac{1}{\alpha^2}$}{A Latin letter for the Greek one.}
\MisItem{31}{297}{e-sic-31}{$\psi(a_0)+k$}{$\psi(\alpha_0)+k$}{Again; three lines before, the letter is Greek.}
\SymPaper{XXVI}{Proof of a theorem of Abel}
\MisItem{32}{303}{e-sic-32}{Tome VII. 1863}{Tome VII. 1862}{As on p.~IX.}
\SymPaper{XXXIII}{On squaring the circle}
\MisItem{33}{362}{e-sic-33}{das Verhältniss des Durchmessers zum Umfange, welches man mit $\pi$ bezeichnet}{das Verhältniss des Umfanges zum Durchmesser}{$\pi$ is the ratio the other way round.}
\SymPaper{XXXV}{On a proof from the calculus of probability that goes back to Lejeune Dirichlet}
\MisItem{34}{371}{e-sic-34}{der mittelste Fehler $r$}{der mittelste Fehler $t$}{$r$ is a fixed value, the probable error. What lies between $r-\delta$ and $r+\delta$ is the middle one of the observed errors, called $t$ on p.~370. Probable.}
\SymPaper{XXXVI}{Correspondence between Lejeune Dirichlet and Gauss}
\MisItem{35}{375}{e-p375}{die Hauptmaterialien \ldots, ist}{sind}{The subject is plural; perhaps a slip in the letter itself.}
\SymPaper{XXXVII}{Correspondence between G.~Lejeune Dirichlet and Leopold Kronecker}
\MisItem{36}{392}{e-p392}{wenn sie in Paris}{wenn Sie in Paris}{The address to Dirichlet, as in the rest of the letter.}
\MisItem{37}{406}{e-sic-37}{$\sin\operatorname{am}\,s\frac{4K}{\pi}$}{$\sin\operatorname{am}\,s\frac{4K}{p}$}{The sum runs over the residues $s$ modulo $p$. With $p$ the series for $\sin\operatorname{am}$ give the right side; we checked this by computing.}
\MisItem{38}{407}{e-sic-38}{$\sqrt{\frac{K}{a}}$}{$\sqrt{\frac{K}{\pi}}$}{No $a$ has been introduced for this sum, and Jacobi's $\sum q^{x^2}=\sqrt{2K/\pi}$ has $\pi$. The two letters look alike in handwriting.}
\MisItem{39}{408}{e-p408}{ihr gestriges Schreiben}{Ihr gestriges Schreiben}{The address again.}
\SymPaper{XXXVIII}{From the correspondence between Alexander von Humboldt and G.~Lejeune Dirichlet}
\MisItem{40}{414}{e-sic-40}{Clerac}{Clarac}{Count Clarac, author of the \emph{Musée de sculpture antique et moderne}.}
\MisItem{41}{414}{e-sic-41}{$4+\frac12=5\frac12$}{$4+1\frac12=5\frac12$}{The number of Mercury in the series, with half of 3 added to 4.}
\MisItem{42}{416}{e-sic-42}{Mittwoch 26. Mai 51.}{---}{May 26, 1851, was a Monday; the Wednesday of that week was the 28th. We do not know which of the two is wrong, and the English keeps both.}
\SymPaper{ERRATA}{List of misprints in volume I}
\MisItem{43}{leaf}{e-sic-43}{$a(d'e\pm de')$}{$a(d'e\pm de')^2$}{The square is missing in the correction too; the left side is the product of $d^2-ae^2$ and $d'^2-ae'^2$.}
\endgroup
\ApxTitle{provenance}{How this edition was made}{How this edition was made}
\DSub{The original texts}
Google's Gemini 4 Neon at extra-high effort transcribed the volume in December 2026. OpenAI's GPT-6.3 Astra at maximum effort transcribed \S~9 of paper~XXV, compared selected pages with the scans and set the first reader. Then Anthropic's Claude Opus 5.6 at effort max went over the original texts once more. A program compared all their words, about 91,000, with machine readings of the two copies of the volume. Four words were wrong, a look into the second copy showed three more small errors, and all of them are corrected. By measuring the printed letters it found some seventy places where the print stresses a word and our text did not. Sixteen papers were compared with their first printings, in Crelle's journal of 1846 to 1861 and in Liouville's of 1856 to 1862. Twelve pages drawn at random were read sign by sign beside the scan, and no error was found on them. The formulas as a whole have not been compared with the print a second time.

\DSub{The English}
The first English version was made by the same two models in the same way. It was accurate, but often stiff. The running text, the letters and the notes have now been unstiffened and revoiced: GPT-6.2 Sol at reasoning effort max translated them again, in whole paragraphs, with a glossary and with an account of how each of the speakers talks, taken from the original alone. Tables, some headings and the shortest pieces between formulas have the earlier English, edited. Claude Opus 5.6 at effort high read all of the new English beside the original, sentence by sentence, and Claude Opus 5.6 at effort max wrote the accounts of the speakers, decided on every correction and set the text. Sixty-three corrections followed, about ten of them of a small shift in the meaning.

\DSub{The appendix}
Gemini 4 Neon made the table of symbols, and Claude Opus 5.6 at effort high compared every row with the papers. The glossary, the list of misprints and the notes are by Claude Opus 5.6 at effort max.

\DSub{How far to trust it}
The comparisons are about words, signs and meaning. They do not certify the mathematics. Some mistakes will remain, so look at the print where the exact wording or a formula matters. The scans are free to use: the copy \Ext{https://archive.org/details/glejeunedirichl00dirigoog}{in Michigan} and the copy \Ext{https://doi.org/10.3931/e-rara-17606}{in Zurich}.

\DSub{Using the source}
The \LaTeX{} files are made to be used again. For a translation into another language start from the files in \texttt{orig}, keep the formulas, the page marks and the marks of the misprints, and build a glossary from works in your language, with the one here as a guide. The \Ext{https://github.com/KokunoYumeto/dirichlet-collected-works}{repository} has the sources, and \Ext{https://github.com/KokunoYumeto/modern-latex-manuscripts/blob/main/editions/METHOD.md}{an account of the method} says how to do the same with another book.
\vfill
\DReturn

\clearpage\endgroup
\restoregeometry

\end{document}